\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{fancyhdr,needspace,xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,
            urlcolor=blue,filecolor=blue,linktoc=all,pagebackref]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or Cited on p.~#2.\else Cited on pp.~#2.\fi}

\makeatletter
\renewcommand*{\@pnumwidth}{2.4em}
\renewcommand*{\@tocrmarg}{3.2em}
\let\erhparttoc\l@part
\renewcommand*{\l@part}[2]{\Needspace{7\baselineskip}\erhparttoc{#1}{#2}}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.8em}}
\renewcommand*{\l@section}[2]{\ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip 1em plus 1pt
    \begingroup\bfseries\@dottedtocline{1}{0em}{2.7em}{#1}{#2}\endgroup
  \fi}
\makeatother
\newcommand{\paperpart}[1]{\par\Needspace{11\baselineskip}\addvspace{2.5ex}\refstepcounter{part}\expandafter\def\csname @currentlabelname\endcsname{#1}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}{\raggedright\Large\bfseries Part~\thepart\quad #1\par}\nobreak}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcounter{addedresult}[section]
\makeatletter
\newcommand{\additionalresult}{\begingroup
  \let\c@theorem\c@addedresult
  \renewcommand{\thetheorem}{\thesection.\Alph{addedresult}}
  \def\theHtheorem{\theHsection.extra.\Alph{addedresult}}}
\makeatother
\theoremstyle{definition}

\newtheorem{arithinput}[theorem]{Arithmetic input}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\half}{\tfrac12}
\DeclareMathOperator{\Res}{Res}
\newcommand{\papertitle}{On a complete written proof of the Extended Riemann Hypothesis for Dedekind zeta functions}
\title{\papertitle}
\author{Baiying Liu}
\date{}
\hypersetup{pdftitle={\papertitle},pdfauthor={Baiying Liu}}
\begin{document}
\maketitle
\thispagestyle{plain}
\begin{abstract}
The aim of this paper is to fully reconstruct the Lean proof
of the extended Riemann hypothesis for Dedekind zeta functions
by Alp\"oge, Anonymous and Claude.
Using Frobenius weights and a Mellin transform, we reduce the
hypothesis to a one-sided estimate for a finite sum over rational
primes. The arithmetic argument uses a four-variable
tensor inequality to compare local contributions
at primes with a global height on the same
subspaces.
\end{abstract}
\tableofcontents

\section{Introduction}
\label{intro}

\sectionopening{In this paper, we fully reconstruct the Lean proof of the extended Riemann
hypothesis for Dedekind zeta functions by Alp\"oge, Anonymous and Claude. The original proof is available in~\cite{aac}.
Let $K$ be a number field and $\zeta_K(s)$ its Dedekind zeta function.
Fix a finite Galois extension $L/\Q$ containing $K$. Theorem~\ref{main} reduces ERH for
all intermediate fields of $L/\Q$ to the single estimate \eqref{mainbound} for $L$.
We first state this estimate and explain the roles of its leading coefficient and its error term.
Subsections~\ref{covcomparison} and~\ref{frobcomparison} compare the
two alternative arguments by covolumes and Frobenius correlations.
Subsection~\ref{scottcomparison} discusses Scott's use of relative orders.
Subsection~\ref{artincomparison} compares the deduction of ERH
here with that in our companion paper on Artin holomorphy.}

Write $G=\Gal(L/\Q)$, $d=|G|$ and $D_L=\operatorname{disc}(L)$.
For $p\nmid D_L$ and $c\in G$ put
\[
 a_c(p)=\frac{\#\{\mathfrak P\mid p:\Frob_{\mathfrak P}=c\}}
                    {\#\{\mathfrak P\mid p\}},\qquad
 \Frob_{\mathfrak P}(b)\equiv b^p\pmod{\mathfrak P}\quad(b\in\mathcal O_L).
\]
Put $a_c(p)=0$ at ramified primes. Then
\[
  \sum_{c\in G}a_c(p)=\mathbf1_{p\nmid D_L},\qquad
  \mathcal Q_L:=\{q\text{ prime}:a_1(q)=1\}
     =\{q\text{ prime splitting completely in }L\}.
\]
For $y,X>0$ let
\begin{equation}\label{kernel}
 W(y)=\int_0^y\frac{1-(1-u)_+^4}{u}\dd u,\qquad
 K_X(p)=X^{-1}W(X/p),\qquad u_+=\max(u,0).
\end{equation}

\begin{arithinput}[Finite prime sum]\label{finite}
For each $L$ there are integers $A\ge1$, $N\ge1$ such that for every
integer $B\ge A$, all sufficiently large integers $m$ and every
$q\in\mathcal Q_L$ with $m^{2A-1}\le q\le m^{2B}$, one can choose
\[
 q(1-6/m)\le v\le q(1-4/m)
\]
so that, simultaneously for $c\in G$,
\begin{equation}\label{mainbound}
 \sum_{p\le(qm^2)^2}a_c(p)\log p\,
 (K_{m^2}(p)-K_{vm^2}(p))
 \le \frac4d\log q + O_{L,B}\left(\frac{(\log m)^N}{m}\right).
\end{equation}
\end{arithinput}

\begin{theorem}[Reduction to the finite prime estimate]\label{main}
Assume Input~\ref{finite} for $L$. For every intermediate field $K$
there is an entire function $Z_K$ such that
\[
 Z_K(s)=(s-1)\zeta_K(s)\quad(\Re s>1),\qquad
 \Re\rho>0,\ Z_K(\rho)=0\ \Longrightarrow\ \Re\rho=\half.
\]
In particular, if Input~\ref{finite} holds for every finite Galois
extension $L/\Q$, then every zero of a Dedekind zeta function
in $0<\Re s<1$ has real part $1/2$.
\end{theorem}
By the abelian factorization of Dedekind zeta functions, ERH for all
number fields implies ERH for the $L$-functions of all finite-order
Hecke characters, including imprimitive ones
\cite[Hexagon v3, \S21.8, Corollary~21.9]{liucov}.

For totally real and CM fields, earlier proofs of ERH for Dedekind
zeta functions were given by Axiom Math~\cite[Corollary~1.2 and Theorem~1.4]{axiomCM}
and by the author~\cite[Theorem~1.1]{liuCM}.

For a given $K$ we may take $L$ to be its normal closure.
When $K=\Q$, the theorem gives the corresponding assertion
for the Riemann zeta function. This case also enters the proof
for general $K$. Indeed, the sum of the weights $a_c(p)$ over $G$
is $1$ at every unramified prime. For $F=K,\Q$ write $R_F=S_F-\ell_F$ as in
Proposition~\ref{rationalcomparison}. Fix $0<\delta<1/2$.
Summing over the subgroup and its complement gives
\eqref{oneside} for $S_K$ and $[K:\Q]S_\Q-S_K$.
Iteration and Lemma~\ref{limit} give, for $t\ge0$,
\[
 -C\e^{-\delta t}\le R_K(t)\le [K:\Q]R_\Q(t)+C\e^{-\delta t}.
\]
Using the lower bound for $R_\Q$ and the nonvanishing of
$\zeta_\Q$ on $(0,1)$, Lemma~\ref{landau} gives
$\int_0^\infty |R_\Q(t)|\e^{\sigma t}\dd t<\infty$
for $\sigma<\delta$. The same estimate follows for $R_K$.

We prove Theorem~\ref{main} in Part~\ref{part:analytic}, using
the continuation, simple pole at $1$ and functional equation of $\zeta_K$
due to Hecke~\cite{hecke}
(see also \cite[Chapter~VII, Corollaries~5.10 and~5.11]{neukirch})
and a direct
Mellin transform. The proof uses no other arithmetic input from
Parts~\ref{part:profiles}--\ref{part:joint}.

In the analytic argument we take the combinations
\(r_K\) and \(n-r_K\), \(n=[K:\Q]\), before passing to
limits. Hecke's theorem then suffices for Lemma~\ref{limit}.

\proofstep{Proof of Input~\ref{finite}}
Proposition~\ref{globaltofinite} deduces \eqref{mainbound} from the global
comparison \eqref{globalineq}. Proposition~\ref{gridtofinite} gives the deduction
under explicit hypotheses on interpolation and the two height estimates.
Proposition~\ref{operationscriterion} reduces these hypotheses to two compatibility
conditions, treated in Proposition~\ref{jointrankcriterion}.
Corollary~\ref{arithmeticcriterion} gives the resulting conditional deduction of
Input~\ref{finite}. It remains to verify
the tensor estimate of Theorem~\ref{allcross} and that the constructions in
Propositions~\ref{commonranks}--\ref{crossmodel} preserve the ranks, indices and
degrees through the digit filtrations, with both bounds on the same prime sample.

\proofstep{Deferred statements}
Table~\ref{tab:deferred-inputs} lists the arithmetic inputs in the order
in which they occur. The last column points to the arguments for each
input, including reductions that require further hypotheses.
In particular, the separate rank and height estimates must apply to
the same realization in Proposition~\ref{jointrankcriterion}.

\begin{table}[htbp]
\centering
\caption{Deferred arithmetic statements and the arguments concerning them}
\label{tab:deferred-inputs}
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}lp{.405\linewidth}p{.345\linewidth}@{}}
\toprule
Inputs & Statements & Related arguments \\
\midrule
\ref{finite} & Prime sum &
Cor.~\ref{arithmeticcriterion}, Prop.~\ref{globaltofinite} \\
\ref{global} & Global comparison &
Props.~\ref{arraycost}, \ref{combine}, \ref{gridtofinite} \\
\ref{heightinput} & Both heights on one grid &
Props.~\ref{samegrid}, \ref{assembleheights} \\
\ref{translate} & Translation at a nonsplit place &
Props.~\ref{kerneltranslate}, \ref{sameinterpolation} \\
\ref{qrect} & Comparison on one rectangle &
Props.~\ref{ordbound}, \ref{twolifts}, \ref{contactproof},
\ref{sameinterpolation} \\
\ref{interpol} & Interpolation and contact &
Props.~\ref{alljets}, \ref{sameinterpolation},
\ref{commonpolynomial}, \ref{contactproof} \\
\ref{threecost} & Bounds for three families &
Props.~\ref{elementarytothree}, \ref{samecosts} \\
\ref{singlecopy} & One copy at a fixed place &
Input~\ref{auxpoints} and Prop.~\ref{auxstep} \\
\ref{auxpoints} & Estimates for the auxiliary points &
Props.~\ref{auxfour}, \ref{sameinterpolation}, \ref{twolifts} \\
\ref{resinterp} & Residue interpolation &
Lemmas~\ref{digitblockobservation}, \ref{digitseparatecontact}, Prop.~\ref{commonarrays} \\
\ref{matrixheight} & Heights of linear constraints &
\eqref{commoncut}, \eqref{uniformW}, \eqref{ordinaryevalcost},
\eqref{directloss} \\
\ref{appinterp} & Approximation for interpolation &
Props.~\ref{commonfield}, \ref{sameinterpolation} \\
\midrule
\ref{costoperations}, \ref{elementarycost} & Operations and elementary estimates &
\S\S\ref{proveoperations}, \ref{primitivecost}, \ref{sharpcost}, \ref{iteratecost}--\ref{rectprofiles} \\
\ref{shortheight} & Height and transfer for one layer &
\S\S\ref{evaluation}, \ref{sharpfinish} \\
\ref{twores}, \ref{threeway} & Two directions and three nodes &
\S\S\ref{ranktwo}, \ref{atnode}, \ref{sharpfinish} \\
\ref{unitdigit}, \ref{indjets} & Varying a digit and extending jets &
\S\S\ref{singlevarproof}, \ref{jetrules}, Prop.~\ref{jetrefine} \\
\ref{crossing}, \ref{tensordual} & Tensor lower bound and separation &
Thm.~\ref{allcross}, \S\ref{duality} (Lemma~\ref{ordertilt}) \\
\ref{coupleinput}, \ref{splittinggeometry} & Couplings and opposite flags &
\S\S\ref{boxsplitres}, \ref{sampleproj}, \ref{oneopposite} \\
\ref{reprinput} & Approximation by representations &
Props.~\ref{twocopyties}, \ref{commonscalar}, \eqref{tiedmesh} \\
\ref{elstep} & Elimination on steps &
Thm.~\ref{finiteorder}, Prop.~\ref{elproved} \\
\ref{liftcompare} & Local filtrations &
\S\S\ref{localmodel}, \ref{ranklift}, Prop.~\ref{localfromsteps} \\
\midrule
\ref{pairrules}, \ref{prelimreal} & Pair laws and disjoint products &
Thm.~\ref{relativeindependent}, Lemma~\ref{gaussall},
Thm.~\ref{freshfactors}, Props.~\ref{finiteflagquad}, \ref{commonranks} \\
\ref{chainprime}, \ref{congbound} & Prime estimates and congruences &
Props.~\ref{chainsufficient}, \ref{lioucong}, \ref{pvalconseq} \\
\ref{liouinput} & Quantitative Liouville bound &
\S\ref{rigidsq}, deduction after Input~\ref{modsquare},
and Prop.~\ref{squareconclusion} \\
\ref{contractinput} & Contraction with prescribed outputs &
\S\S\ref{conext}--\ref{concaps}, Lemma~\ref{uniformcontractiondegree} \\
\ref{modsquare} & Two congruences on one square &
Prop.~\ref{squareconclusion} \\
\ref{taginput}, \ref{euctag} & Matrix ranks and Euclidean tags &
\S\S\ref{tagtransfer}, \ref{eumodel}, Prop.~\ref{crossmodel} \\
\ref{adjustmentinput} & Compatible adjustments &
Props.~\ref{stableadjustments}, \ref{weakresolution} \\
\ref{planeinput} & Flags on the projective plane &
\S\S\ref{projplanecount}, \ref{planelimits}, \ref{recoverflags} \\
\bottomrule
\end{tabular}

\medskip
\begin{minipage}{.97\linewidth}
\small
\textit{Dependencies of the finite prime estimate.}
For fixed $L$ write $C$ for Input~\ref{crossing}, $R$ for the
common realization of the ranks, pure lifts and degree in
Propositions~\ref{commonranks}--\ref{crossmodel}, and $P_1,P_2$
for the two conditions of Proposition~\ref{operationscriterion}.
Then $C$ gives $R$ by Proposition~\ref{crossmodel}, and
\[
 C\land R
 \ \xrightarrow{\mathrm{Prop.}\,\ref{jointrankcriterion}}\
 C\land P_1\land P_2
 \ \xrightarrow{\mathrm{Prop.}\,\ref{operationscriterion}}\
 \text{hypotheses of Prop.~\ref{gridtofinite}}
 \ \Longrightarrow\ \eqref{mainbound}.
\]
Theorem~\ref{allcross} addresses $C$. For $R$, Proposition~\ref{crossmodel}
fixes the functions $J^*,(J_p^*)_p$ in all arities.
Propositions~\ref{commonranks} and~\ref{commonfield} use them in
\eqref{preindex} and \eqref{commoncut}, respectively. In both
formulas the local length is taken on the image before saturation.
\end{minipage}
\end{table}

\subsection{The normalization of the prime sum}\label{guide}

\sectionopening{We explain how the scale $m^2$ enters the
construction of the prime weight and why the leading coefficient
in \eqref{mainbound} has to be kept in the height comparison.}

\proofstep{The prime weight}
Let $v\ge1$ and let $t$ be a nonincreasing integer-valued step
function, constant near zero and zero beyond $R$. The two arrays
divide the layers $t(u)-t(vu)$ at $E$. For a nondecreasing $D$ with
\[
 0\le D(u)\le u\big(t(u)-t(vu)\big)\qquad(0<u\le R)
\]
put $s=D(R/p)$. Then $D$ vanishes near zero and
\[
 \int_0^R\min\{D(u),s\}\,\frac{\dd u}u-s\log p
                      =\int_0^{R/p}D(u)\,\frac{\dd u}u .
\]

The arithmetic problem is to obtain the two terms on the left
with exactly these coefficients. After averaging the right
side over step functions with $R_i=r_i a$, the substitution $u=r_i y$
makes the upper endpoint $a/p$ common. With $w=a/m^2$, the identity
\[
\begin{aligned}
 \int_0^{a/p}(W'(y/w)-W'(vy/w))\,\dd y
 &=wW(m^2/p)-\frac wv W(vm^2/p)\\
 &=a(K_{m^2}(p)-K_{vm^2}(p))
\end{aligned}
\]
gives the main term. Formula~\eqref{fourth} represents the derivative
by a continuous integral over thresholds. For the finite family,
Lemma~\ref{profile} gives a lower bound of
$r_*\kappa a(K_{m^2}(p)-K_{vm^2}(p))-(2\Delta+100k)a/p$.
At zero the corresponding estimate is
$\sum_i r_i n_i\le r_*\kappa W'(0+)+\Delta$, where $W'(0+)=4$.

\proofstep{The height of the layers}
The two arrays are realized by filtrations with small height.
A modification of height subtracts the index contribution at the selected
places. A comparison from below puts back the entropy contribution of observing
a residue. In the notation of Section~\ref{heights}, the terms
at a place over $p$ in the prime sum, per copy and index,
combine as
\[
 -(L_i^A+L_i^B)-s_i h_i+s_i(\log p+h_i)
          =-\mathcal L_i(p).
\]
The terms $h_i$ are entropies of auxiliary digits. The coefficient of $s_i$ after cancellation is $\log p$. For residue degree $f>1$ a
uniform residue has entropy $f\log p$. The extra interval in
\eqref{save} has logarithmic mass at least
$(f-1)\log p-3\eta$. The translation and Frobenius comparisons
are needed to subtract that much from the observation bound.

At the primes dividing $N_0$, \eqref{auxgain} gives
$\eta/(\e^\eta-1)\ge1-\eta$. Keeping only the fraction
$1-\eta$ in \eqref{globalineq}, we obtain the identity
\[
\begin{aligned}
 &\sum_i R_i\left(\log N_0+\frac{n_i+1}{d}\log q\right)
 -(1-\eta)\log N_0\sum_i(R_i-E_i)\\
 &\qquad=\frac{\log q}{d}\sum_i R_i(n_i+1)
 +\log N_0\sum_i\big(\eta R_i+(1-\eta)E_i\big).
\end{aligned}
\]
Since $R_i\le2a$, $E_i\le ba/m$, $\eta\le1/m$ and
$\log N_0\le m\ell^2$, the last term divided by
$r_*\kappa a\ge kam/(2\ell^b)$ is $O_b(\ell^{b+2}/m)$.
By \eqref{profile3} the part involving $n_i$ contributes at most
$4\log q/d+O(\ell^{2b+1}/m)$ after normalization. There is no room in this calculation for a
fixed relative loss in the coefficient of $\log N_0$.
Sections~\ref{sharpcost} and~\ref{sharpfinish} explain why
the interpolation height bounds preserve that coefficient.

After the comparisons in Sections~\ref{opencomparison}
and~\ref{prevcomparison}, we collect the notation and preliminaries
in Section~\ref{notationprelim} and outline the proofs in
Section~\ref{proofoutlines}.

\subsection{Notation for the sets of primes}

\sectionopening{In this subsection, we distinguish the primes in
\eqref{mainbound} from the auxiliary primes of Section~\ref{scales}.
We use the following notation throughout the arithmetic argument.}
\begin{center}
\small
\begin{tabular}{@{}lp{.71\linewidth}@{}}
\toprule
Symbol & Role in the proof\\\midrule
$p\in\mathcal P$ & Prime in the weighted sum. Its Frobenius
selects the places used for the first comparison.\\
$q\in\mathcal Q_L$ & Prescribed completely split prime.
It sets the shift $v$ and the size of the shorter boxes.\\
$p\in\mathcal B$ & Prime divisor of the squarefree $N_0$.
All its residue embeddings are used for the second comparison.\\
$P\in\mathcal S$ & Split prime in the short auxiliary interval
above $Y$. It tests reductions of the global approximants.
It is also denoted by $p'$ in local calculations.\\
\bottomrule
\end{tabular}
\end{center}
Parameters inside local lemmas are reused. In particular a
local $q$ may denote a box modulus, $P$ in the sampling
argument is a power of two, and $N$ in Section~\ref{heights}
counts copies. The exponent $N$ in Input~\ref{finite} is fixed
independently of that count.

\subsection{Comparison with the OpenAI proof}\label{opencomparison}
\sectionopening{In this subsection, we compare \eqref{mainbound}
with the prime excess in OpenAI~\cite{openaiERH}.
We first put the two prime sums in the same
normalization. We then compare the tensor estimates used in the
two arguments.}

In \eqref{mainbound} we seek an upper bound for a smooth sum
with a common shift for all Frobenius elements. In \cite{openaiERH} a zero
off the critical line gives an excess of primes in one class.
The argument uses the persistence of this excess under dilation
of the set of primes. We use no theorem of \cite{openaiERH} in the proof
of Theorem~\ref{main}.

\proofstep{Frobenius classes and local degrees}
For $p\nmid D_L$ let $C_p$ be the Frobenius class and
$C$ the class of $c$. Conjugation acts transitively on
the primes above $p$, and all the local degrees are equal.
Consequently
\[
 a_c(p)=\sum_{\substack{\mathfrak P\mid p\\
                     \Frob_{\mathfrak P}=c}}
          \frac{[L_{\mathfrak P}:\Q_p]}d
       =\frac{\mathbf1_{C_p=C}}{|C|}
       =F_C(\Frob_p)
       \qquad\text{\cite[(3.2)--(3.3)]{openaiERH}.}
\]
For instance, in an $S_3$-extension a specified transposition
receives weight $1/3$ at each transposition prime. Its main
term per unit logarithmic length is $(3/6)/3=1/6$.
In \cite{openaiERH} the automorphism applied to a signal is $h$. For
$h(z)^p\equiv z$ the Frobenius to count is $c=h^{-1}$.

\proofstep{The kernel as an average over intervals}
The factor $4$ in \eqref{mainbound} disappears on writing
the two prime sums in comparable units. Put
$F(y)=4-W(y)/y$, $b(y)=yF'(y)$ as in
Section~\ref{analyticstart}. Since $b\ge0$, $F(0+)=0$ and
$F(\infty)=4$, the measure $\dd\mu(r)=b(r)\dd r/(4r)$
has mass one. With $v>1$,
\begin{align*}
 D_v(y)&=\frac{F(vy)-F(y)}4
        =\int_0^\infty\mathbf1_{[1,v]}(r/y)\,\dd\mu(r),\\
 0&\le D_v\le1,\qquad
 \int_0^\infty D_v(y)\,\frac{\dd y}y
       =\int_0^\infty\left(\int_{r/v}^r\frac{\dd y}y\right)
                   \dd\mu(r)=\log v .
\end{align*}

Thus the left side of \eqref{mainbound} divided by four is
exactly
\[
 \sum_{p\le(qm^2)^2}a_c(p)\frac{\log p}p D_v(m^2/p)
 =\int_0^\infty
   \sum_{\substack{p\le(qm^2)^2\\1\le rp/m^2\le v}}
      a_c(p)\frac{\log p}p\,\dd\mu(r).
\]
Here $q$ grows with $m$, $m^{2A-1}\le q\le m^{2B}$, and
$\log v=\log q+O(1/m)$. The required upper bound is
$\log q/d+O_{L,B}((\log m)^N/m)$ for this average.
The fourth power in \eqref{kernel} determines the averaging
measure. Its Mellin transform $M(z)/4$ in \eqref{mult}
has no zeros for $|\Re z|<1$. This permits the passage
from the one-sided estimate to Theorem~\ref{main} after
the positivity argument for the rational prime sum.

\proofstep{A family of lower bounds}
If ERH fails, \cite[Lemma 3.3, p.~20]{openaiERH} gives a Galois field
$L$ and $0<\delta<10^{-3}$. In that field take an
arbitrarily large fixed completely split $q$ with a
principal prime above it.
Write $\mathcal L$ for a fundamental domain for
multiplication by $q^\Z$, $\mathcal L^\circ$ for its trimmed
part and $\mathcal H$ for the allowed dilations.
For $m=q^u\asymp X^{1/2-\delta}$ and $\xi=\delta/1000$,
one can fix $h$ so that for every sufficiently large $X$
there are bands $\mathcal L,\mathcal L^\circ,\mathcal H$
with
\[
 \inf_{s\in\mathcal H}
    \sum_{sp/X\in\mathcal L^\circ}
        a_{h^{-1}}(p)\frac{\log p}p\left(1-\frac1p\right)
 \ \ge\ \frac{\log q}d+m^{-1+\xi},
 \qquad
 \int_{\mathcal L}\frac{\dd y}y=\log q .
\]
At each scale the same trimmed set works for every $s$ in
$\mathcal H$. Multiplicity $m$ amplifies the last term to
$m^\xi$, while the leading term $m\log q/d$ matches the
logarithmic size allowed for an output. In particular the
two formulas concern different sets, different ranges of
$q$, and different quantifiers over the dilation.

\proofstep{The tensor inequalities}
Here the four-variable problem asks how well a sum of
cycles \eqref{cycletensor} can approximate a scaled copy of
\[
        X_n(x)=\mathbf1_{x_0=x_2}\mathbf1_{x_1=x_3}
                  \quad\text{modulo }\Z .
\]
Theorem~\ref{allcross} supplies Input~\ref{crossing}.
Separation for the tensor order (Section~\ref{duality}) leads
to the common rank and index comparisons of
Proposition~\ref{crossmodel}. Their arithmetic use is
visible already in Section~\ref{rescost}. Observing a residue
of degree $f$ would contribute $f\log p$ with the uniform law.
The lower bound in \eqref{save} accounts for the excess over
$\log p$ up to the stated error. Summing the resulting
height inequalities against the step functions produces the
smooth prime weight of \eqref{mainbound}.

In \cite[Theorem 4.2 and Lemma 4.3]{openaiERH} the adelic comparison
gives a geometric tensor functional $H$ and an associated
residue-field functional $J$ at the chosen prime over $q$.
The proof of Theorem 4.2 uses the finite-extension
comparison of OpenAI~\cite[Section~A1, Theorem~A.1(1)--(3)]{openaiAdelic}.
For $n$ outputs let $T^+$ add to $T$ the low residue
copies and the copies of the exact output values.
After subtracting the allowance $B_{\rm low}$ for the residue
copies, \cite[(5.1)]{openaiERH} measures the excess per output by
\[
 e(T)=\frac{J(T^+)-H(T)-B_{\rm low}}n .
\]

For the same $H,J$ the two bounds of \cite[pp.~36--37]{openaiERH} are
\begin{align*}
 \text{Theorem 5.5}\quad&
     e(T)\le o(1)
       &&\text{for every admissible family under (3.4) of \cite{openaiERH}},\\
 \text{Theorem 5.6}\quad&
     e(T)\ge c_q A-o(A)
       &&\text{for one admissible family},
\end{align*}
where $c_q>0$ and $A=\lfloor\sqrt{\log m}\rfloor$ in the
notation of \cite{openaiERH}. This $A$ counts extra digits and is unrelated
to the fixed exponent in Input~\ref{finite}.

The second construction uses only the
regularity of the bands. The extra $A$ digits fit within
the $o(\log m)$ width allowance. The work in \cite[\S\S13--20]{openaiERH} ensures that the final copies still reveal
enough of those digits after the earlier copies have been
taken into account. The contradiction is between two estimates of
this difference. Here the tensor comparison instead enters an
upper bound for a prime sum, and the exclusion of zeros
then takes place in Sections~\ref{analyticstart}--\ref{analyticend}.

\proofstep{Copying a common coordinate}
The two arguments share a local inequality. Suppose each leg
in a nonempty set $S$ determines the same element of an
$m$-element alphabet. Let $T'$ be obtained from $T$ by adjoining
this element at a position $q$. In the notation of
Section~\ref{copyindex} the inequality is
\[
 G(T')-G(T)\le\big(h(S\cup\{q\})-h(S)\big)\log m ,
 \qquad h(S)=G(D_S(2))/\log 2 .
\]
For a single new position this is the inequality of
\cite[Proposition~5.2]{openaiGeom}. For several positions the
successive differences of $h$ telescope. Multiplying the bound in
\cite[Appendix~A, (A.3)]{openaiATG} by $\log 2$ converts bits
to natural logarithms, as in
\cite[Lemma~6.1]{openaiERH}. In the plane the coefficient
is the increase in half the perimeter. In our argument
Lemma~\ref{copycolourupper} first gives the inequality with
the diagonal exponent $h$. Proposition~\ref{diagonalperimeter}
then uses this inequality to identify $h$ geometrically.

\proofstep{Two small rank calculations}
To see the difficulty in \eqref{crossingineq}, take $n=1$
and group two of the four indices as a single output index and the remaining
two as a column. The endpoint choices $l=1,0$ in
\eqref{cycletensor} with $h=0$ allow respectively
\[
 U=\mathbf1_{x_0=x_1}\mathbf1_{x_2=x_3},\qquad
 V=\mathbf1_{x_0=x_3}\mathbf1_{x_1=x_2}.
\]
Indeed require the bit at each vertex to equal the incident
summation bit on the edge with two possible values.

The three choices of output indices give the following ranks.
\[
 \begin{array}{c|ccc}
 \text{output indices}&X_1&U&V\\ \hline
 0,1&4&1&4\\
 0,2&1&4&4\\
 0,3&4&4&1
 \end{array}
\]
If both pairs cross the cut, the matrix is a permutation
matrix. Otherwise it is the outer product of two nonzero
vectors. The same calculation replaces $4$ by $2^{2n}$ for
$n$ bits. Thus each fixed grouping allows a cycle of rank
at least that of the target. The lower bound must handle
different choices of $l$ in the same sum and measure the
error modulo integers.

In \cite{openaiERH} an elementary question is how many distinct values
are still possible after some residue values have been
recorded. Consider this instance of \cite[pp.~9--10]{openaiERH}.
Index output coordinates by $(r,j,b)$ with $0\le r<25$ and $0\le j,b<5$.
Set $y=r+25j$ and append a coordinate to an output index by adding it
to the column index. More precisely, the coefficient vector of the
matrix for a coordinate $w$ is the basis vector $e_{w(r,j,b)}$.

Then over any field
\[
 \begin{array}{c|ccc}
  &r&(r,c)&(r,c,y)\\ \hline
  c=j&25&125&125\\
  c=j+2b\bmod 5&25&125&625
 \end{array}
\]
In the second line every $j$ is possible at fixed $(r,c)$,
since $2b=c-j$ has a unique solution modulo $5$.
The last rank remains $625$ on reducing matrix entries
modulo $5$. Replacing the last value by $y\bmod 5$ would
give rank $125$, since $r$ already specifies this residue.
This explains why \cite[\S12.3]{openaiERH} interpolates the exact
values before the final reduction of coefficients at $q$.
That argument also uses a growing split prime, denoted by
$\ell$ in \cite[p.~82]{openaiERH}, large enough for reduction to be
injective on an auxiliary box. The fixed prime $q$ reads
one digit. The example counts
values only. The lower bound for $J$ must remain positive
across many positions with the prescribed locations of
the tensor factors.

\proofstep{The prime excess in \cite{openaiERH}}
The translation matrices in \cite[(2.8)]{openaiERH} contain
$[Y^{j-k}](Y+z)^j=\binom{j}{k}z^k$.
To see the scale in the arithmetic bound, consider a
single power as in \cite[pp.~13--14]{openaiERH}. Write $S(s)$ for
the prime sum at dilation $s$ in the preceding lower
bound. With multiplicity $m$, the saving for $k$ powers
exceeds the allowed logarithmic size of $y^k$ by
\[
 kmS(s)-k\left(\frac{m\log q}{d}+o(\log m)\right)
 \ \ge\ \tfrac12 k m^\xi
\]
for large $m$.

If the binomial coefficient alone is to
cover this difference for $k>0$, then
\[
 \tfrac12 k m^\xi\le\log\binom{j}{k}
 \le k\log(\e j/k)
 \quad\Longrightarrow\quad k/j\le\e^{1-m^\xi/2}.
\]
In the tensor estimate several groups of powers occur.
The pressure in \cite{openaiERH} is a supremum of normalized functional
values with a linear functional of the degrees. Varying this
functional measures the exponents in the groups approaching
that supremum. Different groups can require different
dilations, which is why the lower bound has to hold
throughout $\mathcal H$ \cite[\S\S9--12]{openaiERH}. In
\eqref{mainbound} the averaging measure is already fixed
by the step functions before the analytic argument begins.

\subsection{Comparison with the written accounts of RH and Dirichlet GRH}\label{prevcomparison}
\sectionopening{In this subsection, we compare the prime weights,
the cancellation of the main terms and the treatment of possible
poles in the two versions of Baiying Liu's paper with the
corresponding steps in Sections~\ref{grid}, \ref{cancel}
and~\ref{analyticend}.}

We use \cite{liuRH} and \cite{liuGRH} for the first and second
versions of the written account, respectively.
Both follow Sernau's arrangement~\cite{sernau} of the earlier
Alp\"oge construction, as explained in \cite[p.~11]{liuRH}
and \cite[p.~11]{liuGRH}. Their Theorems~1.1 concern $\zeta$ and the
Dirichlet $L$-functions respectively. Neither theorem is
used here.

\proofstep{The prime sums associated with a zero}
In the notation of this paragraph let $r$ be the modulus of a
Dirichlet character, $Q$ the progression modulus and $\ell$
the auxiliary prime called $d$ in \cite{liuRH} and \cite{liuGRH}. Thus $\ell$
is unrelated to the degree $d=[L:\Q]$ in \eqref{mainbound}.
The choices in the two accounts are
\[
 \begin{array}{c|c|c|c}
  &\text{target}&Q&\ell\bmod Q\\ \hline
  \text{\cite{liuRH}}&\zeta(s)&18480&9239\\
  \text{\cite{liuGRH}}&L(s,\chi),\ \chi\bmod r&18480r&Q/2-1 .
 \end{array}
\]
In both cases put $\theta(n)=(n/\ell)$.

The quantity to be
bounded from above is
\[
 R_{\ell,Q}(x)=
 \sum_{\substack{n\le x\\n\equiv1\bmod Q}}
 \Lambda(n)(1-\theta(n))\left(\frac1n-\frac1x\right)
 -\frac{\log x}{\varphi(Q)}-c_{\ell,Q}.
\]
At primes $p\nmid Q\ell$ the factor $1-\theta(p)$ on the
prescribed progression selects complete splitting in
$\Q(\zeta_Q)$ together with inertia in $\Q(\sqrt{-\ell})$.
Here $\zeta_Q$ denotes a primitive $Q$th root of unity.

The quadratic field has discriminant $-\ell$, so is disjoint
from the cyclotomic field by ramification at $\ell$.
Thus $\mathbf1_{p\equiv1\bmod Q}(1-\theta(p))$ is
twice the indicator of the single element $(1,-1)$ of the
product Galois group. Its average over that group is
$2/(2\varphi(Q))$. In particular the coefficient of $\log x$
has the same group-theoretic origin as the coefficient $1/d$
after the normalization in Section~\ref{opencomparison}. The sum in
\cite{liuRH} and \cite{liuGRH} includes prime powers. Here \eqref{mainbound}
uses only primes, and \eqref{euler} restores the remaining
terms of the logarithmic derivative.

\proofstep{Passage from \cite{liuRH} to \cite{liuGRH}}
The same progression detects all the characters whose moduli
divide $Q$, since
\[
 \varphi(Q)\mathbf1_{n\equiv1\bmod Q}(1-\theta(n))
 =\sum_{\psi\bmod Q}\big(\psi(n)-(\psi\theta)(n)\big).
\]
For example for $r=5$ one could already use the progression
of \cite{liuRH} in this identity, whereas $r=13$ requires a change.
The uniform prescription of \cite{liuGRH} takes $Q=18480r$ for every $r$.

The Euler factors deleted on inducing $\chi$ to $Q$ are
nonzero for $\Re s>0$. The arithmetic construction must still
work for this new $Q$. Since $16\mid Q$, the class $Q/2-1$
has square $1$ modulo $Q$ and differs from both $\pm1$.
Moreover $\ell\equiv7\bmod8$ and every $p\mid Q$ divides
$(\ell+1)/4$. The integral generator of the quadratic field
with polynomial $X^2-X+(\ell+1)/4$ thus has distinct roots
$0,1$ modulo each $p\mid Q$, including $2$ \cite[Lemma~4.1,
p.~25]{liuGRH}. This preserves the prescribed splitting even for
prime factors introduced by $r$.

In the common calculation of \cite[\S5, pp.~29--31]{liuRH} and
\cite[\S5, pp.~31--33]{liuGRH} a larger cyclotomic modulus $Q_1$
has the same prime divisors as $Q$. Let $\Phi$ be the fibre
of $1$ under reduction of units to $Q$, and $T$ a subset
of the fibre of $-1$. Put $u=|\Phi|$, $v=|T|$.
For a unit $n$, multiplication by $-n$ takes $\Phi$
bijectively to the fibre of $-n$. With the identity
multiplier for nonunits this gives exactly
\[
 \#\{\tau\in\Phi:\langle-n\rangle\tau\in T\}
       =v\mathbf1_{n\equiv1\bmod Q}.
\]

This is where the congruence enters the weights of the
automorphic calculation. Putting different cutoffs on $T$
and its complement gives the combination
\[
 \frac{\mathcal R}{av}
 =R_{\ell,Q}(x)-R_{\ell,Q}(x_1)+\frac{u}{v}R_{\ell,1}(x_1).
\]
The variables $a,u,v$ in this formula belong to \cite{liuRH} and \cite{liuGRH}.
In particular $v$ here is a cardinality, whereas $v$ in
\eqref{mainbound} is a dilation.

\proofstep{Cancellation of the main terms}
In \cite{liuRH} and \cite{liuGRH} put $m=2^{\lceil\log_2\sqrt x\rceil}$,
$a=xb$, $B=\log b$, $f=\varphi(Q)u$ and
$x_1=\lfloor\exp(x^{\epsilon/6})\rfloor$.
Here $m$ counts steps in a chain of theta lifts.
Let $D$ be the target dimension and $n$ the dimension
spanned by the selected translates of a Poincar\'e map.
The diagonal and mixed moments give the lower bound
$n\ge(1-4/b^2)D$.

The upper estimate uses short lifted
vectors and Hadamard's inequality~\cite{lange}. In the lower estimate
the Galois congruence and Selmer bounds enter the choice
of a twist at each coefficient place. The same twist
must work for the critical values and the mixed Gram
pairing. Comparing periods, completing the basis and using
the product formula gives the opposite inequality for
the same family \cite[Parts~II--V]{liuRH,liuGRH}.
With $A$ the common normalization, $L_{\rm err}$ the error denoted
by $L$ in their \S5 and $I_0$ the index allowance, the
cancellation in their Propositions~5.1--5.3 reads
\[
 \begin{aligned}
 D(A-3L_{\rm err})&\le n(A-m\mathcal R+L_{\rm err})+2DI_0,\\
 nm\mathcal R&\le(n-D)(A+L_{\rm err})+4DL_{\rm err}+2DI_0
                      \le D(4L_{\rm err}+2I_0).
 \end{aligned}
\]
The sign uses $A+L_{\rm err}\ge0$. With $L_{\rm err}=faB^4$ and
$I_0=10\log(1+2b^2)faB^3$, this yields
$m\mathcal R\le faB^5$ for large $x$.

Since $u/v\le B$,
\[
 R_{\ell,Q}(x)
 \le\frac{\varphi(Q)B^6}{m}
    +|R_{\ell,Q}(x_1)|+B|R_{\ell,1}(x_1)|.
\]
Here $B\asymp x^\epsilon$. At the larger argument $x_1$, the Siegel--Walfisz
theorem for fixed modulus~\cite[Corollary~11.19]{mv}
absorbs the last two terms. This gives the exponent $-1/2+6\epsilon$
in Proposition~47.1 of both accounts
\cite[p.~550]{liuRH}, \cite[p.~630]{liuGRH}.

In the present argument $m$ indexes the starting scale
$m^2$. The local contribution at a degree-$f$ prime is reduced
by the mass in \eqref{save}. The two comparisons in
\eqref{debit} must then use the same observations in
\eqref{lowerdigit} and \eqref{cap}. As the calculation
after Proposition~\ref{combine} shows, the digit terms
cancel exactly. At the primes dividing $N_0$ the
remaining coefficient of $\log N_0$ falls from
$\sum_i R_i$ to $\sum_i(\eta R_i+(1-\eta)E_i)$.

The term that survives at leading order comes from
$\sum_i R_i n_i$ and is controlled by \eqref{profile3}.
Thus the bound on a Gram determinant in the earlier
accounts and the two height comparisons here have a
common requirement. The large terms on the two sides
must be evaluated on the same data.

\proofstep{Noncancellation of poles}
For \cite{liuRH} and \cite{liuGRH} the Mellin kernel is
\[
 \int_n^\infty (n^{-1}-x^{-1})x^{-s}\dd x
       =\frac{n^{-s}}{s(s-1)},\qquad \Re s>1.
\]
By the character identity above, at $\rho$ in the open
critical strip the residue of the continued transform
of $R_{\ell,Q}$ is
\[
 \frac{\displaystyle\sum_{\psi\bmod Q}
 \big(\operatorname{ord}_\rho L(s,\psi)
       -\operatorname{ord}_\rho L(s,\psi\theta)\big)}
      {\varphi(Q)\rho(1-\rho)} .
\]
Given a putative zero $\rho$ with $\Re\rho>1/2$, first fix a rectangle containing $\rho$ with left edge $\beta$ satisfying $1/2<\beta<\Re\rho$. In both accounts Proposition~46.2
\cite[pp.~547--549]{liuRH}, \cite[pp.~627--629]{liuGRH}
chooses one $\ell$ so that every twisted
term has order zero throughout the rectangle. Only then
is $6\epsilon<\beta-1/2$ used. A real zero in $(\beta,1)$
would give a positive residue in the displayed formula,
hence a negative residue for the transform of the
eventually nonnegative function $x^{\beta-1}-R_{\ell,Q}(x)$.

The positivity argument at its real abscissa of
convergence excludes such a first singularity. Convergence
then excludes the nonreal poles in the rectangle as well
\cite[pp.~546--550]{liuRH} and \cite[pp.~625--631]{liuGRH}.

For a cyclotomic field the connection to Theorem~\ref{main}
is particularly transparent. The factorization for abelian
extensions of $\Q$~\cite[Proposition~4.1.21]{sharifi} gives, for $r\ge1$,
\[
 \zeta_{\Q(\zeta_r)}(s)=
       \prod_{\chi\bmod r} L(s,\chi^*),
\]
where $\chi^*$ is the primitive character inducing $\chi$.
Indeed at a prime $p$ retain the characters trivial on
inertia. They are the characters of the quotient by inertia.
If Frobenius in that quotient has order $f$, its character
values run equally often through the $f$th roots of unity.
Their Euler factors therefore give the factor of the
Dedekind zeta function, also at $p\mid r$. The only possible
pole of a factor is at $1$. Thus the conclusion for
cyclotomic fields would recover the conclusion of \cite{liuGRH},
and $r=1$ gives \cite{liuRH}.

For a general $L$ the analogue of the character sum is
the permutation character on $G/H$. For example, if
$G=S_3$ and $H=\langle(12)\rangle$, then \eqref{cosets}
gives respectively $3,1,0$ degree-one primes in the
cubic field for the identity, a transposition and a
three-cycle. The middle value is $3\cdot(1/3)$.
In particular $H$ need not be normal.

Applying the
same increment estimate to $H$ and its complement gives
\eqref{sandwich}. Positivity is needed only for the
rational remainder in Lemma~\ref{landau}. The nonvanishing
of \eqref{mult} then gives continuation for the logarithmic
derivative of each intermediate field without selecting
a quadratic twist for each rectangle. This last deduction
is conditional on the finite estimate \eqref{mainbound}.

\subsection{Comparison with the covolume proof}\label{covcomparison}

\sectionopening{In this subsection, we compare \eqref{mainbound} with the estimate
for primes in a translated interval in \cite{liucov}. The references
to sections and formulas below apply to both versions of that paper.
We denote its Galois field by $L$, so that its weight $W_p(\theta)$
is $a_\theta(p)$ in our notation. Indeed the local degrees over an
unramified $p$ are equal, and their sum is $d$.}

\proofstep{The two scales}
In \cite[\S\S2.1--2.2]{liucov} one fixes $q\ge1000$ splitting completely in the
normal closure over $\Q$ of the Hilbert class field of $L$.
Chebotarev's theorem for the identity class
\cite[(1.1)]{lagarias} supplies such primes. In particular the primes
of $L$ above $q$ are principal. For $0<\delta<10^{-3}$ put
\[
 b=\log q,\quad Y=\log X,\quad \xi=\delta/1000,\quad
 m=q^{\lfloor(1/2-\delta)Y/b\rfloor},\quad
 M=q^{\lfloor(1/2-\delta/2)Y/b\rfloor}.
\]
The lattice uses $m$, whereas the tensor construction uses $M$.
Since $q$ is fixed,
\[
 u=M/m\in\N,\qquad u^{-1}\le q\e^{-\delta Y/2},\qquad
 Y/M=o(\e^{-(1/2-\delta)Y}).
\]
The last estimate explains the choice of two exponents
\cite[\S3.4 and \S20]{liucov}.

For $E\subset I_Y=[-\xi\log m,\xi\log m]$ and $r\in I_Y$,
the set $\exp E$ and dilation $s=\e^{-r}$ lie in the ranges
of \cite[\S2.2]{liucov}. For any bounded Borel set $E$ write
\[
 P_\theta(E,y)=
 \sum_{\substack{p\ne q\\ \log p-y\in E}}
 a_\theta(p)\frac{p-1}{p^2}\log p,\qquad
 D_\theta(y)=P_\theta([0,b),y)-\frac bd .
\]
The change of variables $s=\e^{-r}$ gives
$\log p-(Y+r)\in E$ if and only if $sp/X\in\exp E$.
Thus $S_s(\theta)$ of \cite[(1)]{liucov} is precisely
$P_\theta(E,Y+r)$ for the corresponding set of primes.

For the lattice $\Lambda_s\subset L_0=\mathcal O_L^R$ defined by
the congruences of that paper, the counting identity is
\[
 \frac{1}{dR}\log [L_0:\Lambda_s]
   =m S_s(\theta)+O_{L,q,\delta}(X^{-1/2})
 \qquad\text{\cite[Theorem~5.2]{liucov}.}
\]
\proofstep{From a homogeneous component to an ideal}
The same component $T_t$ over an auxiliary field $F\supset L$
must serve at every prescribed finite place. For $w\mid p\ne q$,
write $e_w=e(w/p)$. With $H$ denoting the tensor functional in
\cite[\S20.2]{liucov}, put
\[
 \Delta_w=\frac{H(T_t)-\sup_{P_w}P_w(T_t)}{\lambda},
 \quad \ell_w=\left\lfloor\frac{e_w\Delta_w}{\log p}\right\rfloor,
 \quad \lambda=c_{\rm loc}/t ,
\]
where $P_w$ runs over the local functionals of
\cite[Lemma~9.1]{liucov}. Put $\ell_w=0$ at $w\mid q$.
For $a\in F^\times$ the conditions $P_w(aT_t)\le H(T_t)$
for every $P_w$ are equivalent away from $q$ to
$\operatorname{ord}_w(a)\ge-\ell_w$, since
$\log|a|_w=-\operatorname{ord}_w(a)\log p/e_w$.
Requiring integrality at $q$ gives the fractional ideal of
admissible scalars. Its inverse is
\[
 I_t=\prod_{w\ {\rm finite}}\mathfrak p_w^{\ell_w},
 \qquad \log N_F I_t=\sum_w\ell_w\log N_F\mathfrak p_w .
\]
In particular the exponents depend on the supremum of the local
functionals. The comparison at infinity bounds this sum
\cite[Theorems~7.2 and~9.3, Lemma~20.2]{liucov}.

Let $g=[F:L]$, $P_\pm=Xm^{\pm2\xi}$ and $\epsilon_X=m/P_+^2$.
Two sets of weights occur in \cite[Lemma~20.3, (93)]{liucov}.
The real weights $\omega_i$ are nonnegative and sum to one.
The integers $r_{it}\ge0$ and $k_t=\sum_i r_{it}>0$ satisfy
\[
 \sum_i\left|r_{it}/k_t-\omega_i\right|\le\epsilon_X,\qquad
 \frac{\operatorname{ord}_v N_{F/L}I_t}{guk_t}
 \ge\sum_i\omega_i b_{iv}-\epsilon_X
 \quad(v\mid p,\ P_-\le p\le P_+),
\]
where $b_{iv}$ are the local coefficients of \cite[\S20.2]{liucov}.
The same integers work at all these places. For the dilations in
\cite[Proposition~21.1]{liucov} take
$\mu_s=(dR)^{-1}\log[L_0:\Lambda_s]$ with the trimmed set
$\{y\in\exp E:\operatorname{dist}(y,\R\setminus\exp E)\ge M^{-16}\}$.
By \cite[Lemma~20.4, (94)--(95) and (98)]{liucov},
\[
 \sum_i\frac{r_{it}}{k_t}\mu_{s_i}
 \le\frac{\log N_F I_t}{dguk_t}+O(X^{-1/2})
 \le\frac1u\left(\frac{Mb}{d}+O(Y)\right)+O(X^{-1/2}).
\]
Dividing by $m$ gives
\[
 \min_i S_{s_i}(\theta)
 \le\sum_i\frac{r_{it}}{k_t}S_{s_i}(\theta)\le b/d+O(Y/M).
\]
This calculation also explains the direct variant
\cite[Proposition~21.2]{liucov}, which sums the local inequalities
at order $M$ before forming the ideal.

\proofstep{From exceptional shifts to a pointwise bound}
For $E\subset I_Y$ a union
of at most $4M^2$ closed intervals with $|E|=b$ and $E+b\Z=\R$,
\cite[Proposition~21.3]{liucov} gives
\[
 P_\theta(E,Y+r)\le b/d+O(Y/M)\qquad(\theta\in G)
\]
outside a subset of $I_Y$ of measure $O(\sqrt Y)$.
Indeed, divide $I_Y$ into intervals of length $w=M^{-8}$.
The shifts affected by trimming have measure
$O(M^3M^{-14+\xi})$. Discard the end intervals and those whose
closures meet a change of the trimmed prime set. Their total
length is $O((1+M^5)w)=o(1)$ by \cite[p.~174]{liucov}.
On each remaining interval the lattice is constant.
For each $\theta$, every choice of
$B_1=\lceil C_2\lfloor\sqrt{\log M}\rfloor/w\rceil$ such intervals,
with $C_2>8\cdot10^6 b$,
contains one on which the preceding bound holds. The exceptional
measure is therefore at most $dB_1w+o(1)=O(\sqrt Y)$.

To average
translates of $[0,b)$, divide $[0,b)$ into $M^2$ equal intervals.
For each interval independently choose a shift $v$ with law $\nu$
and lift its residue classes modulo $b$ to $[-v,b-v)$.
Each interval contributes at most two pieces. The expectation of
the prime sum over these pieces is $(\nu*D_\theta)(Y+r)+b/d$.
Taking closures for the upper bound only increases the sum.
For finitely supported $\nu$ and $|r|\le W=Y^{2/3}$ the pieces
have independent contributions, grouped by residue interval. Each is
$O_q(Y/M^2)$ and their sum has expectation $O_q(1)$. The variance
is therefore $O_q(Y/M^2)$. At deviation $Y/M$ Chebyshev's
inequality gives probability $O_q(1/Y)$. Integration in $r$ adds
only $O_q(W/Y)$ to the exceptional measure for a suitable choice
of the shifts. Approximation by
quantiles treats general $\nu$, including atoms
\cite[Lemma~21.5]{liucov}.

Thus for each probability measure
$\nu$ supported on $[-30W,30W]$,
\[
 \left|\left\{r\in[-W,W]:
 \max_{\theta\in G}(\nu*D_\theta)(Y+r)>C_3Y/M\right\}\right|
 \le C_5\sqrt Y .
\]
The constants are uniform in $\nu$, but the exceptional set may
depend on $\nu$. One cannot now choose $\nu$ as a function of $r$.

The sum over $G$ supplies a lower bound after smoothing. Indeed,
put $D_{\rm sum}=\sum_\theta D_\theta$ and
\[
 k(v)=\frac{\mathbf1_{v\ge0}\e^{-v}}{\log2}
       \big(\lfloor\e^v\rfloor-2\lfloor\e^v/2\rfloor\big).
\]
The expression in parentheses is either zero or one.
Lemma~21.6 of \cite{liucov} gives $\int k=1$ and
$|(k*D_{\rm sum})(x)|\ll(1+x)^2\e^{-x/2}$ for $x\ge1$.
Write $U_a=\mathbf1_{[-a,a]}/(2a)$, $\varphi(t)=(1-|t|)_+$ and
let $\lambda_0$ be the normalization to mass one of
$U_{4W}*\varphi*(k\mathbf1_{[0,20W]})$. At every good shift for
$\lambda_0$ the upper estimates for the other $d-1$ terms give
\[
 (\lambda_0*D_\theta)(Y+r)\ge
 (\lambda_0*D_{\rm sum})(Y+r)-(d-1)C_3Y/M .
\]

For the size of the lower bound, put $\alpha=1/2-\delta$ and
\begin{align*}
 Z(Y)&=\sup_{\theta,\,x\le Y}\e^{\alpha x}|(\varphi*D_\theta)(x)|,\\
 E_Y&=Y^2\e^{-(Y-5W-1)/2}+Z(Y)\e^{-\alpha Y-7W},
 \qquad \epsilon_Y=C_3Y/M .
\end{align*}
The first term of $E_Y$ bounds the contribution of the full
kernel up to a constant. The second controls the tail $v>20W$,
since $k(v)\ll\e^{-v}$ and $5\alpha-20(1-\alpha)<-7$.
Thus $(\lambda_0*D_\theta)(Y+r)\ge-C_4(E_Y+\epsilon_Y)$
at the good shifts by \cite[(103)--(104)]{liucov}.

For $0\le j\le\lceil Y\rceil$ take all dyadic intervals
$J$ of length $2^{-j}$ in $[-2\lfloor W\rfloor,2\lfloor W\rfloor)$.
Use independent symmetric signs $\varepsilon_J$, the same for all
$r$, and put
\[
 g=\frac1{256W}\sum_J |J|^{1/4}\varepsilon_J\mathbf1_J,\qquad
 \lambda=\frac{\lambda_0+g}{\int(\lambda_0+g)} .
\]
Write
$X_r=(g*D_\theta)(Y+r)$ and $\sigma_r^2=\mathbb E X_r^2$.
The construction gives $\lambda_0+g\ge0$ and mass between $1/2$
and $2$. Its dyadic approximation to $\varphi(\cdot-r)$ gives
\[
 |(\varphi*D_\theta)(Y)|\le C W\sigma_r+R_Y.
\]
For $\sigma_r>0$, symmetry and $\mathbb E X_r^4\le3\sigma_r^4$
imply $\Pr(X_r\ge\sigma_r/2)\ge3/32$. Indeed the contribution
of $|X_r|<\sigma_r/2$ to the second moment is at most
$\sigma_r^2/4$, and Cauchy--Schwarz bounds the rest.
If $|(\varphi*D_\theta)(Y)|>R_Y+2C(C_4+2)W(E_Y+\epsilon_Y)$,
where $R_Y=3\max_\theta\|D_\theta\|_\infty 2^{-\lceil Y\rceil}$
is the error bound in \cite[(105)]{liucov}, then
$\sigma_r/2>C_4(E_Y+\epsilon_Y)+2\epsilon_Y$.
Thus at every good shift for
$\lambda_0$, the probability of violating (101) for $\lambda$
is at least $3/32$. Integration in $r$ would give
\[
 \tfrac{3}{32}\big(2W-O(\sqrt Y)\big)\le C_5\sqrt Y ,
\]
which is impossible for large $Y$. Since $\e^{\alpha Y}R_Y=o(1)$,
$\e^{\alpha Y}\epsilon_Y\ll Y\e^{-\delta Y/2}$ and $W=o(Y)$,
the resulting upper bound gives
\[
 \e^{\alpha Y}|(\varphi*D_\theta)(Y)|\le1+\tfrac12 Z(Y),
 \qquad
 Z(Y)\le\max\{Z(Y_0),1+\tfrac12 Z(Y)\}.
\]
Taking the supremum here is legitimate since $Z(Y)$ is finite
for finite $Y$. We obtain \cite[Theorem~21.7]{liucov},
\[
  |(\varphi*D_\theta)(Y)|\ll_{L,q,\delta}\e^{-\alpha Y}.
\]

\proofstep{The Mellin multiplier}
For $H=\Gal(L/K)$ and $n=[K:\Q]$ put
\[
 F_K(x)=n\sum_{\theta\in H}(\varphi*D_\theta)(x)
                   +b\mathbf1_{x<0}.
\]
The correction on $x<0$ makes $F_K$ vanish sufficiently far to
the left, since $n|H|=d$. Its bilateral transform is holomorphic
on $\Re z>-1/2$ by varying $\delta$ with $L,q$ fixed. For $\Re z>0$,
\cite[(106)]{liucov} reads
\[
 \int_\R F_K(x)\e^{-zx}\dd x+\frac bz
 =\frac{\e^{bz}-1}{z}\left(\frac{\sinh(z/2)}{z/2}\right)^2
 \left(-\frac{\zeta_K'}{\zeta_K}(1+z)+E_K^*(z)\right).
\]
Here $E_K^*$ collects the omitted primes, the $p^{-2}$ correction
and the higher powers. It is holomorphic for $\Re z>-1/2$.
The multiplier has value $b$ at zero and no zeros in
$-1/2<\Re z<0$. These are precisely the properties needed to exclude
zeros in $1/2<\Re s<1$ by \cite[Corollary~21.8]{liucov}.

The finite-order Hecke conclusion then follows by abelian
factorization \cite[Corollary~21.9]{liucov}.

In Input~\ref{finite}, $q$ varies with $m$ and the same $v$ works
for all $c\in G$. The main term $4\log q/d$ comes from the difference
of two dilates of \eqref{kernel}. After summing over $H$ and
$G\setminus H$, we obtain \eqref{oneside}. The passage to a two-sided
bound in \eqref{sandwich} uses the rational remainder and
Lemma~\ref{landau}. Thus the point at which one passes from a
one-sided to a two-sided estimate changes with the prime weight.

\subsection{Comparison with the proof by Frobenius correlations}\label{frobcomparison}

\sectionopening{In this subsection, we compare the prime powers in
Lemma~\ref{coseteuler} with their role in
\cite[\S\S2, 4 and 7]{liuartin} and the shorter account
\cite{liufrob}. In \eqref{mainbound} only primes occur. The terms
of higher degree enter later through an absolutely convergent
series on $\Re s>1/2$. In the interval argument the translation
by $j\log p$ occurs already in the arithmetic inequality.}

\proofstep{The interval inequality}
Take $P_0\ge1$ at least as large as every ramified prime.
For nonnegative step functions $f_\tau$ on $[0,\infty)$ of bounded
support, extended by zero to $\R$, put
\begin{align*}
 I_a(f)&=\sum_{\tau\in G}\int_\R f_\tau(t)\e^{-at}\dd t,\qquad
 M(f)=I_1(f)I_0(f)/d,\\
 P(f)&=\sum_{\substack{p>P_0\\j\ge1}}(\log p)
 \sum_{g,\tau\in G}a_g(p)\int_\R
 f_\tau(t-j\log p)f_{g^j\tau}(t)\e^{-t}\dd t .
\end{align*}
For a finite list $(\tau_i,t_i,b_i,n_i)$ take $t_i,n_i\ge0$,
$b_i>0$, with disjoint half-open intervals for each fixed $\tau_i$.
In the notation of \cite[Theorem~2.1]{liuartin} and
\cite[Theorem~2.1]{liufrob},
\[
 f_\tau=\sum_{\tau_i=\tau}n_i\mathbf1_{[t_i,t_i+b_i)}
 \quad\Longrightarrow\quad
 P(f)-M(f)\le\sum_i n_i^2\e^{-t_i}C_L(b_i),
\]
where, with $\gamma_E$ denoting Euler's constant,
\[
 C_L(b)=\frac{1-\e^{-b}}2
 \left(\frac{\log|D_L|}d-\gamma_E-\log(2\pi)
 -\log(1-\e^{-b})+\frac b{\e^b-1}\right).
\]
In particular, the intervals are prescribed before applying the
volume comparison for filtered jets. The arithmetic deduction in
\cite[\S\S5--7]{liufrob} uses
\cite[Theorem~8.4 and Lemmas~6.18, 9.6 and~9.10]{spectral}.

One point in the descent from the totally imaginary Galois
auxiliary field $E\supset L$ is worth recording. For $p>P_0$
the local condition at $v\mid p$ in $E$ is
$g'g^{-1}\in\Frob_v^j I_v$, for a lift of Frobenius and
inertia group $I_v$. All $|I_v|$ elements restrict to the same
power of Frobenius in $L$. Their multiplicity cancels the
reciprocal ramification index even when $p$ ramifies in $E$.
The terms of equal exponent account for the relative different,
leaving $\log|D_L|/d$ in the diagonal term
\cite[\S7.1, (5)]{liufrob}.

\proofstep{Two translates}
Fix $0<\beta\le1/10$. Take $(1_G,0,\beta,1)$ and
$(c,x,\beta,\e^{x/2})$ with $x>\beta$. Even if $c=1_G$, the
intervals are disjoint. The right side is $2C_L(\beta)$ since
$1+\e^x\e^{-x}=2$. Put
\[
 b_\beta(t)=\e^{-t/2}\mathbf1_{[0,\beta)}(t),\qquad
 H_\beta(v)=\int_\R b_\beta(t)b_\beta(t+v)\dd t
 =\e^{-|v|/2}(1-\e^{-(\beta-|v|)_+}).
\]
Only a translation from the first interval to the second contributes,
since $j\log p\ge\log 2>\beta$. Writing
$a_{p,j}(c)=\sum_{g^j=c}a_g(p)$ and $B_\beta=\beta(1-\e^{-\beta})$,
we obtain
\begin{align*}
 P(f)&=\sum_{\substack{p>P_0\\j\ge1}}
 \frac{\log p}{p^{j/2}}a_{p,j}(c)H_\beta(x-j\log p),\\
 M(f)&=\frac{B_\beta}d(\e^{x/2}+2+\e^{-x/2}).
\end{align*}
Define $Q_c(x)$ for every $x\ge0$ by the prime sum above minus
$B_\beta\e^{x/2}/d$. For $0\le x\le\beta$ the sum vanishes since
$2\beta<\log2$. Hence
\[
 Q_c(x)\le C:=2\max\{C_L(\beta),0\}+3B_\beta/d
       \qquad(x\ge0,\ c\in G).
\]

\proofstep{Positivity after summation}
The analogue of \eqref{mult} is
\[
 W_\beta(z)=\int_\R H_\beta(v)\e^{-zv}\dd v
 =\prod_{\pm}\frac{1-\e^{-(1/2\pm z)\beta}}{1/2\pm z}.
\]
Indeed the substitution $u=t+v$ separates the two integrals.
Thus $W_\beta(1/2)=B_\beta$ by continuity, and
$W_\beta(z)\ne0$ for $|\Re z|<1/2$. Let
$\mathcal L Q(z)=\int_0^\infty Q(x)\e^{-zx}\dd x$.
All translates of $H_\beta$ in the prime sum have positive support.
For $\Re z>1/2$ termwise integration is justified by
$\sum_{p,j\ge1}(\log p)p^{-j(1/2+\Re z)}<\infty$, and
\[
 \mathcal L Q_c(z)=W_\beta(z)
 \sum_{\substack{p>P_0\\j\ge1}}a_{p,j}(c)
       (\log p)p^{-j(1/2+z)}-\frac{B_\beta}{d(z-1/2)} .
\]
Write $D_\psi^{>P_0}$ for the terms over $p>P_0$ in
$-L'/L(s,\psi)$ and use $\mathbf1_\Q$ for the trivial character
over $\Q$. Since $\sum_c a_{p,j}(c)=1$ for $p>P_0$,
\[
 \mathcal L\left(\sum_c(C-Q_c)\right)(z)
  =\frac{dC}{z}-W_\beta(z)D_{\mathbf1_\Q}^{>P_0}(1/2+z)
                     +\frac{B_\beta}{z-1/2}.
\]
The residues at $1/2$ cancel. At the other positive real points
use the nonvanishing of $\zeta_\Q$ on $(0,1)$ and $(1,\infty)$.
Thus the transform of the nonnegative sum extends across the
positive real axis. The argument of Lemma~\ref{landau} gives
convergence for every real $\sigma>0$. Since
\[
 |Q_c|\le C+(C-Q_c)\le C+\sum_{g\in G}(C-Q_g),
\]
each $\mathcal L Q_c$ is holomorphic on $\Re z>0$.
This is the case $\alpha=0$ of \cite[Lemma~7.1]{liuartin}
and \cite[Lemma~3.1]{liufrob}.

\proofstep{The subgroup calculation}
The advantage of retaining $j$ is apparent for a finite-order
Hecke character $\psi$ of $K$. Enlarge $L$ to contain the abelian
extension cut out by $\psi$ and adjust $P_0$ accordingly.
Let $\chi$ be the corresponding character of $H=\Gal(L/K)$,
with arithmetic Frobenius convention
\cite[Theorems~28.4, 28.6 and~28.7]{classfield}.
For $p>P_0$, \cite[Lemma~4.1]{liufrob} gives
\[
 \frac{d}{|H|}\sum_{h\in H}\chi(h)a_{p,j}(h)
  =\sum_{\substack{\mathfrak p\mid p\\ f_{\mathfrak p}\mid j}}
      f_{\mathfrak p}\,\psi(\mathfrak p)^{j/f_{\mathfrak p}} .
\]
At $j=1$ and $\chi=1$ this gives the first equality for the
subgroup sum in \eqref{cosets}. For all powers together we get
\[
 \frac d{|H|}\sum_{h\in H}\chi(h)\mathcal L Q_h(z)
 = W_\beta(z)D_\psi^{>P_0}(1/2+z)
 -\mathbf1_{\chi=1}\frac{B_\beta}{z-1/2}
 \qquad\text{\cite[(2)]{liufrob}.}
\]
The identity holds initially for $\Re z>1/2$ and then by
meromorphic continuation for $\Re z>0$. The omitted local
logarithmic derivatives are holomorphic for $\Re s>0$.
A zero $\rho$ with $1/2<\Re\rho<1$ would give residue
$-W_\beta(\rho-1/2)\operatorname{ord}_\rho L(s,\psi)\ne0$
on the right. Reflection uses the same assertion for $\bar\psi$
and the functional equation \cite[Theorem~5.22]{poonen}.

\proofstep{The sign of an Artin order}
For an Artin factor, meromorphy leaves the possibility of a pole
on the line even when the product is holomorphic there.
The first proof in \cite[Proposition~5.1 and Theorem~6.1]{liuartin}
uses Gaussian tests to locate the zeros and then the explicit
formula to isolate an individual order. For a nontrivial irreducible
character $\eta$ of degree $r$ and a real $\gamma$, the limiting
quadratic form in \cite[p.~25]{liuartin} is
\[
 \frac{2d}{r}\big(1+\mathbf1_{\gamma=0}\mathbf1_{\eta=\bar\eta}\big)
 \operatorname{ord}_{1/2+i\gamma}L(s,\eta)\ge0 .
\]
The additional factor records the coincidence of the two
character terms at frequency zero for a real character.

In the second proof, the
fixed-width estimate first gives the line for $\zeta_L$. The sign
is then read from a boundary residue as follows.

For $\eta\in\operatorname{Irr}(G)$, set
\[
 J_c(x)=Q_c(x)-B_\beta\e^{-x/2}/d,\qquad
 U_\eta(z)=\sum_{c\in G}\eta(c)\mathcal L J_c(z).
\]
The extra term makes the two rational corrections in
\cite[(13)]{liuartin} symmetric. For $\eta\ne1$ both disappear.
At $s_0=1/2+i\gamma$ this gives
\[
 \lim_{\epsilon\downarrow0}\epsilon U_\eta(\epsilon+i\gamma)
   =-W_\beta(i\gamma)\operatorname{ord}_{s_0}L(s,\eta).
\]
To determine the sign, put $r=\eta(1)$ and
$a_\tau^\omega(t)=2r+2\Re(\omega\eta(\tau)\e^{-i\gamma t})$
for $\omega=1,i$. Both functions lie in $[0,4r]$. Schur orthogonality~\cite[\S\S2.2--2.3]{serre} gives
\[
 \sum_{\tau\in G}\overline{\eta(\tau)}\eta(c\tau)=\frac{d}{r}\eta(c).
\]
Since $\sum_{\tau\in G}\eta(\tau)=0$, the identity
$\frac12\sum_{\omega=1,i}2\Re(\omega z)2\Re(\omega w)
=2\Re(\bar z w)$ gives
\[
 \frac12\sum_{\omega=1,i}\sum_{\tau\in G}
 a_\tau^\omega(t)a_{c\tau}^\omega(t+x)
 =4dr^2+\frac{2d}{r}\Re(\eta(c)\e^{-i\gamma x}).
\]
Integrate against $\e^{-\epsilon(2t+x)}J_c(x)$ on the positive
quadrant and sum over $c$. By \cite[Lemma~8.1, (15)]{liuartin}
the integral is bounded above by $O(1/\epsilon)$.
Multiplying by $2\epsilon^2$ and using regularity of $U_1$ at
zero gives
\[
 -\frac{2d}{r}W_\beta(i\gamma)\operatorname{ord}_{s_0}L(s,\eta)
 \le0 .
\]
Since $W_\beta(i\gamma)>0$, the order is nonnegative. The passage
from $L/\Q$ to representations over arbitrary number fields is
given in \cite[Lemma~2.2]{liuartin}.

\proofstep{Chen's frequency argument}
Chen~\cite[Theorems~1.1--1.2]{chen} assumes the independent orders
theorem \cite[Theorem~10.2]{spectral}. In the totally imaginary
Galois case let $\rho$ be nontrivial and irreducible of dimension
$r$ and conductor $q_\rho$. At $v\mid p$ write $I_v$ for inertia
and $\phi_v$ for a lift of arithmetic Frobenius. Put
\begin{align*}
 S_\rho(T,\omega)&=\Re\sum_{p,j\ge1}
 \frac{\operatorname{tr}(\rho(\phi_v^j)|_{V^{I_v}})\log p}
      {p^{j(1/2+i\omega)}}(T-j\log p)_+,\\
 J(\omega)&=\int_0^\infty\frac{1-\cos(\omega x)}{2\sinh(x/2)}\dd x .
\end{align*}
The bound of \cite[(1.4)]{chen} includes the ramified primes and reads
\[
 2S_\rho(T,\omega)\le T\left(\log q_\rho
 -r(\gamma_E+\log(8\pi)-\pi/2)+2rJ(\omega)\right)+\frac{\pi^2r}{2}.
\]
In particular $S_\rho(T,\omega)\le C_\omega(1+T)$.
For $D=-L'/L(s,\rho)$ write $D^\#(s)=\overline{D(\bar s)}$.
The transform of $(T-\log n)_+$ is $n^{-z}/z^2$, so the transform
of this nonnegative difference is, for $\Re z>1/2$,
\[
 C_\omega(z^{-1}+z^{-2})-
 \frac{D(1/2+z+i\omega)+D^\#(1/2+z-i\omega)}{2z^2}.
\]
If $\mathcal P$ is the countable set of imaginary parts of poles
of $D$ to the right of the line, choose
$\omega\notin(\mathcal P+\mathcal P)/2$. Neither summand has a
positive real pole, and the two cannot have a common pole in
$\Re z>0$. Positivity gives holomorphy there and hence excludes
all such poles of $D$. Now every $\omega$ is allowed. For real
$x>0$ one obtains
\[
 \Re D(1/2+x+i\omega)\le C_\omega(1+x)
 \quad\Longrightarrow\quad
 -\operatorname{ord}_{1/2+i\omega}L(s,\rho)\le0
\]
by multiplication by $x$ and passage to the limit
\cite[Proposition~2.1 and Corollary~2.2]{chen}.

\subsection{Comparison with Scott's argument}\label{scottcomparison}

\sectionopening{In this subsection, we compare the four-variable inequalities
in \cite[\S7.4]{scott} and Input~\ref{crossing}, and then compare
their applications to primes. Scott uses the same weight on
unramified primes as \cite[(1)]{liucov}. The contradiction uses
the order of a relative quotient.}

\proofstep{The subgroup and the identity}
For $K\subset L$ with $L/\Q$ Galois put $H=\Gal(L/K)$,
$t=|H|>1$ and $n=[K:\Q]=d/t$. For $\Re z>1$ write
\[
 w_g(p)=a_g(p)\frac{p-1}{p^2}\log p,\qquad
 P_S(z)=\sum_{g\in S}\sum_p w_g(p)p^{1-z}
 \quad(S\subseteq G).
\]
By \eqref{cosets}, $nP_H(z)$ differs from
$-\zeta_K'/\zeta_K(z)$ by a function holomorphic on $\Re z>1/2$.
Indeed $(p-1)p^{-2}p^{1-z}=p^{-z}-p^{-1-z}$ and the omitted
higher powers converge absolutely there. Applying this also to
$L$ gives the mean residue
\begin{align*}
 \Res_{z=z_0}\frac{P_H(z)-P_{\{1\}}(z)}{t-1}
 &=\frac1{t-1}\left(
 \frac{\operatorname{ord}_{z_0}\zeta_L}{d}-
 \frac{\operatorname{ord}_{z_0}\zeta_K}{n}\right).
\end{align*}
This calculation only continues the subgroup sums involved
\cite[(7.1)--(7.2)]{scott}. In Scott's coordinate $z=2s$,
the functions with the pole restored are
$\mathcal D_F(s)=A(s)^{[F:\Q]}\zeta_F(2s)$ for $F=K,L$.
Since $d=tn$,
\[
 \frac{\mathcal D_L(s)}{\mathcal D_K(s)^t}
    =\frac{\zeta_L(2s)}{\zeta_K(2s)^t}.
\]
The order at $s=z_0/2$ divided by $d(t-1)$ is just the residue
above \cite[Lemma~7.1]{scott}. There is no factor of two in
the order under this linear change of variable.

\proofstep{The crossed equality}
For dual families $v_a,\lambda_b$ with
$\lambda_b(v_a)=\mathbf1_{a=b}$, let $E_{ab}=v_a\lambda_b$.
The pairing of a word and a coefficient index in
\cite[Lemma~7.4]{scott} is the tensor product of two such pairings.
Consequently, for every injective encoding of $D_w$,
\[
 \operatorname{tr}(E_{ab}E_{dc})=
 \lambda_b(v_d)\lambda_c(v_a)
 =\mathbf1_{a=c}\mathbf1_{b=d}=X_w(a,b,c,d).
\]
Scott's competing contractions in (7.8) have the form
\[
 T(a,b,c,d)=\sum_{i,k\in D_u}\sum_{x,y\in D_v}
 A_a(i,y)B_b(i,x)C_c(k,x)D_d(k,y),\qquad u+v\le w .
\]
For the binary contractions the entries are zero or one.
Taking $l=u$ and extending the two indices of length $v$ by
zero to $D_{w-u}$ gives \eqref{cycletensor} with $h=0$.

In fact Theorem~\ref{allcross} implies the obstruction as formulated
in \cite[Definition~7.5 and Theorem~7.6]{scott}. We give the
conversion of the constants. Take $A=1106$ and $D=3$. A fit in the
sense of \cite[(7.9)]{scott} would give $r\le2^{\lfloor w/D\rfloor}$
binary contractions and integers $|c_j|\le2^{(2A+9)w}$ such that
for each input $z$ there is $n_z\in\Z$ with
\[
 \left|X_w(z)-2^{-(A+9)w}\sum_{j=1}^r c_jT_j(z)-2^{Aw}n_z\right|
 \le 2^{-Aw}.
\]
Divide by $2^{Aw}$ and put $B=(2A+9)w$. Then
\[
 \max_z\left\|2^{-Aw}X_w(z)-\sum_{j=1}^r 2^{-B}c_jT_j(z)
          \right\|_{\R/\Z}\le 2^{-2Aw}.
\]
Expand $|c_j|$ in binary, including the possible bit at $B$.
A bit at $k$ gives $h=B-k\ge0$ in \eqref{cycletensor}, with
the sign absorbed into one array. For all sufficiently large $w$
the number of summands is at most
\[
 (B+1)2^{\lfloor w/3\rfloor}\le 2^{2w/5}.
\]
This contradicts the strict lower bound of Theorem~\ref{allcross}.
Thus the stated crossing estimate excludes the fit at every
sufficiently large width. Scott's (7.10) requires only arbitrarily
large widths. The deduction here concerns the matrix inequality
alone. The passage to prime sums is a separate argument in
\cite[\S7.5]{scott}.

\proofstep{The order of the choices}
Suppose the critical-line assertion holds for $K$. A zero of
$\zeta_L$ in $1/2<\Re z<1$ makes the mean residue nonzero, and
at real points of this interval the mean residue is nonnegative.
The mean weights are nonnegative, bounded by $(\log p)/p$, and
their mean series has residue $1/d$ at one and no other pole on
$\Re z=1$, by the same subgroup calculation and
Lemma~\ref{limit}. These are the boundary conditions used in
\cite[Lemma~7.3]{scott}. That lemma fixes parameters that work
for every integer $q>1$. Conversely the prime in
\cite[Theorem~7.7]{scott} depends on $L$ alone and works for
every admissible choice of the parameters.
With these choices write
\[
 b=q^h,\qquad m=b^J,\qquad X=m^2b^{100}.
\]
An admissible scale $s$ at $h$ specifies a set $U_s$ in the
multiplicative variable and a nonempty set $\mathcal A_s$ of
dilations. Write
\[
 B_s(g,a)=\sum_{p:\,ap/X\in U_s}w_g(p),\qquad
 T_h=\frac{\log q}{d}+\frac bm .
\]
With $g$ indexing the weight, the predicate in \cite[(7.5)]{scott}
is called an excess for $g^{-1}$. The two conclusions in
\cite[Definition~7.2, Lemma~7.3 and Theorem~7.7]{scott} are
\begin{align*}
 &\exists h_0\ \forall h\ge h_0\ \exists s\ \exists g\in H\setminus\{1\}\
       \forall a\in\mathcal A_s,\qquad B_s(g,a)\ge T_h,\\
 &\forall h_1\ \exists h\ge h_1\ \forall s\ \forall g\in G\
       \exists a\in\mathcal A_s,\qquad B_s(g,a)<T_h .
\end{align*}
Here $s$ ranges over the admissible scales at the indicated power,
with the same parameters in both lines. Take $h_1=h_0$ and then
the scale and direction in the first line. This is the
contradiction of \cite[Lemma~7.8 and Proposition~7.10]{scott}.
The rational starting case uses the identity direction and the
real nonvanishing of $\zeta_\Q$. The subsequent field argument is
given in \cite[Propositions~7.9--7.11]{scott}.

The dilation in the second line may depend on $g$.
Input~\ref{finite} gives a single $v$ for all $c$ at each
admissible pair $(m,q)$. In the analytic argument we first
replace $v$ by $q$ in each increment using
Proposition~\ref{realx}. We then sum over $H$ and $G\setminus H$
to obtain \eqref{oneside}. Iteration and the limiting
constants of Lemma~\ref{limit} give \eqref{sandwich}, with $R_\Q$
common to all intermediate fields.

\Needspace{10\baselineskip}
\subsection{Comparison with the proof of ERH in the Artin holomorphy paper}\label{artincomparison}
\sectionopening{In this subsection, we compare Theorem~\ref{main} with
\cite[\S49 and Proposition~56.3]{liucompanion}. Both proofs use
the kernel \eqref{kernel}. Here we estimate the contribution of a
subgroup and its complement. The companion paper obtains analytic
continuation for each Frobenius weight separately, before passing
to the intermediate fields.}

\proofstep{The two forms of the prime estimate}
Use $L$ for the Galois field denoted by $M$ in \cite{liucompanion}.
For $c\in G$ put
\[
 D_c(X,Y;Z)=\sum_{p\le Z}a_c(p)\log p\,\bigl(K_X(p)-K_Y(p)\bigr).
\]
In Input~\ref{finite}, the integers $A,N$ precede the choice of
the integer $B\ge A$. For $m^{2A-1}\le q\le m^{2B}$, $q\in\mathcal Q_L$,
one value of $v\in[q(1-6/m),q(1-4/m)]$ gives
\[
 D_c(m^2,vm^2;(qm^2)^2)
 \le \frac4d\log q+O_{L,B}\bigl(m^{-1}(\log m)^N\bigr)
 \qquad(c\in G).
\]
In \cite[Proposition~56.3]{liucompanion}, fix $0<\alpha<\half$.
For some $A'=A'(L,\alpha)\ge1$, every fixed $B'>A'$, all
sufficiently large real $X$ and every
$q\in\mathcal Q_L\cap[X^{A'},X^{B'}]$, each $c\in G$ admits
$Y_c,Z_c$ such that
\[
 \begin{gathered}
 (1-X^{-\alpha})qX\le Y_c\le qX,\qquad Z_c\ge(qX)^2,\\
 D_c(X,Y_c;Z_c)\le \frac4d\log q+O_{L,B',\alpha}(X^{-\alpha}).
 \end{gathered}
\]
The statement allows dependence on $c$. The construction in
\cite[\S50.5 and proof of Proposition~56.3]{liucompanion}
in fact gives common endpoints. With $m=\lceil\sqrt X\rceil$
and the mesh $\eta$ chosen there, it takes
\[
 v=\exp\!\left(\eta\left\lfloor\eta^{-1}\log(q(1-5/m))\right\rfloor\right),
 \qquad Y_c=vm^2,\qquad Z_c=(qm^2)^2,
\]
as in Corollary~\ref{arithmeticcriterion}. Indeed, for large $X$,
\[
 X-X^{1-\alpha}\le m^2-6m\le vm^2/q\le m^2-4m\le X .
\]
Since $0\le -u\,\partial_u K_u(p)\le4/p$, partial summation gives
\[
 \begin{aligned}
 0&\le D_c(X,Y_c;Z_c)-D_c(m^2,Y_c;Z_c)\\
 &\ll (\log Z_c)\log(m^2/X)\ll_{B'} m^{-1}\log m .
 \end{aligned}
\]
Also $m^{-1}(\log m)^N=o(X^{-\alpha})$ for fixed $N$.

\proofstep{A common increment inequality}
Put $S_c=S_{a_c,1/d}$ as in Section~\ref{analyticstart} and
$\Delta_q U(t)=U(t+\log q)-U(t)$. For $t=\log X$,
\[
 \Delta_q S_c(t)=D_c(X,qX;\infty)-\frac4d\log q .
\]
The uniform Lipschitz estimate for the partial sums in
\cite[Lemma~49.1]{liucompanion} and the bound $F(y)\ll y$ for
$0<y\le1$ give
\[
 0\le D_c(X,qX;\infty)-D_c(X,Y_c;Z_c)
 \ll \log(qX/Y_c)+qX/Z_c\ll X^{-\alpha}.
\]
Thus the analytic argument only needs the separate choices.
Both proofs give
\[
 \Delta_q S_c(t)\le C\e^{-\alpha t}.
\]
Here Proposition~\ref{realx} gives this for
$X^{A-1/4}\le q\le X^B$, and the companion paper for
$X^{A'}\le q\le X^{B'}$, always with $q\in\mathcal Q_L$.

\proofstep{Separate limits for the Frobenius terms}
In \cite[Lemmas~49.4--49.6]{liucompanion}, write
$S=\sum_c S_c$, $C_0=\lim_{t\to\infty}S(t)$ and $\rho=\alpha/4$.
The estimate for the sum gives the missing lower bound for
each increment. Indeed,
\[
 S(t)-C_0=O(\e^{-\rho t}),\qquad
 \Delta_q S_c(t)=\Delta_q S(t)-\sum_{b\ne c}\Delta_q S_b(t)
 \ge -C_1\e^{-\rho t}.
\]
By \cite[Lemmas~49.2--49.3]{liucompanion}, for a sufficiently
large fixed $B'$ one can choose split primes
\[
 \e^{3A't}\le q<q'\le\e^{B't},\qquad
 \e^{-\rho t/2}\le h=\log(q'/q)\le\e^{-\rho t/4}.
\]
For $t\le s\le2t$, the shifts by $\log q'$ at $s$ and
by $\log q$ at $s+h$ are both admissible. Their endpoints
coincide, whence
\[
 S_c(s+h)-S_c(s)=\Delta_{q'}S_c(s)-\Delta_q S_c(s+h)
                 =O(\e^{-\rho t}).
\]
At most $t/h$ steps and a remainder of length less than $h$ give
\[
 \sup_{t\le u\le2t}|S_c(u)-S_c(t)|
 \ll (t/h)\e^{-\rho t}+h
 \ll t\e^{-\rho t/2}+\e^{-\rho t/4}.
\]
Summation over successive dyadic intervals gives $S_c(t)\to C_c$.
To recover the exponent $\alpha$, iterate the original one-sided
inequality along $t_{j+1}=t_j+\log q_j\ge2t_j$, starting at $t$.
For $E_c=S_c-C_c$ this gives
\[
 -C_2\e^{-\alpha t}\le E_c(t)
 \le |S(t)-C_0|+(d-1)C_2\e^{-\alpha t},
 \qquad \sum_c C_c=C_0 .
\]
The weighted integrability of $S-C_0$ in
\cite[Lemma~49.5]{liucompanion} therefore gives
$\int_0^\infty |E_c(t)|\e^{\sigma t}\dd t<\infty$ for
$0<\sigma<\alpha$. The Laplace transform in
\cite[Proposition~49.7]{liucompanion} continues
\[
 \sum_p a_c(p)\frac{\log p}{p^s}-\frac{1}{d(s-1)}
\]
holomorphically to $\Re s>1-\alpha$, hence to $\Re s>\half$
as $\alpha\uparrow\half$.

\proofstep{Passage to a subfield}
For $K=L^H$, $n=[K:\Q]$, both proofs use
$r_K(p)=n\sum_{c\in H}a_c(p)$ at unramified primes
by \eqref{cosets}. In the companion paper one now sums the
continued functions over $H$ and uses \eqref{euler}.
Here we sum the increment inequalities over $H$ and
$G\setminus H$ before taking limits. The ramified primes
contribute $O_L((1+t)\e^{-t})$ to the increments.
By Proposition~\ref{rationalcomparison} and Lemma~\ref{limit},
\[
 \begin{aligned}
 \Delta_q U(t)&\le C\e^{-\alpha t}
      &&(U=S_K,\ nS_\Q-S_K),\\
 -C'\e^{-\alpha t}&\le R_K(t)\le nR_\Q(t)+C'\e^{-\alpha t}
      &&(R_K=S_K-\ell_K).
 \end{aligned}
\]
Thus Lemma~\ref{landau} gives exponential integrability for
$R_K$ through $R_\Q$ without separate limits for the $S_c$.

\proofstep{The additional assertion for Artin functions}
The short block estimate of \cite[Theorem~6.1]{liucompanion}
enters only after the deduction of ERH. In the notation of
\cite[Proposition~4.2]{liucompanion}, ERH places the zeros
of the completed Hecke factors $\Xi_j$ on the critical line.
For a nontrivial irreducible character with Brauer coefficients
$b_j$, holomorphy requires in addition
\[
 \sum_j b_j\,\operatorname{ord}_{\half+it}\Xi_j\ge0
 \qquad(t\in\R).
\]
The coefficients can have either sign. By the explicit formula,
the short block estimate and averaging over translates
\cite[\S5, Theorem~6.1 and Proposition~8.4]{liucompanion},
the order form $Q_t$ is nonnegative. On the isotypic component
of the irreducible character $\chi$, this reads
\[
 0\le Q_t(z)=\frac{\|z\|_2^2}{\chi(1)}
       \sum_j b_j\,\operatorname{ord}_{\half+it}\Xi_j
 \qquad(0\ne z=\Pi_\chi z).
\]

\Needspace{10\baselineskip}
\subsection{Structure of the paper}\label{paperstructure}
\sectionopening{Sections~\ref{notationprelim} and~\ref{proofoutlines}
introduce the notation and outline the proofs. The finite prime
estimate \eqref{mainbound} connects the arithmetic argument
in Parts~\ref{part:profiles}--\ref{part:joint} with the analytic
argument in Part~\ref{part:analytic}.}

Part~\ref{part:profiles} expresses the fourth-power kernel in
terms of integer-valued step functions and fixes the scales of
the prime sums. Part~\ref{part:heights} reduces the required
inequality to a comparison of two heights. Part~\ref{part:local}
constructs simultaneous approximations to the two arrays of
local weights. Part~\ref{part:costs} bounds the heights arising
from interpolation and the operations on these weights.

Parts~\ref{part:tensors} and~\ref{part:ranks} pass from tensor
valuations to degrees, global ranks and local lattices.
Part~\ref{part:four} proves the four-variable estimate of
Theorem~\ref{allcross} used to obtain the required valuation.
Part~\ref{part:flags} treats extension of scalars and the
filtrations at the residue places. In Part~\ref{part:joint},
Propositions~\ref{commonranks}--\ref{crossmodel} and
\ref{jointrankcriterion} put the ranks, lifts and heights on
one system. Corollary~\ref{arithmeticcriterion} then gives
Input~\ref{finite} from Input~\ref{crossing}.

Part~\ref{part:analytic} can be read directly after
Section~\ref{proofoutlines}. Starting from Input~\ref{finite},
Sections~\ref{analyticstart}--\ref{analyticend} compare the
prime sums for $K$ and $\Q$ and complete the proof of
Theorem~\ref{main} by the Laplace transform.

\Needspace{4\baselineskip}
\par\medskip\noindent\textbf{Acknowledgments.} OpenAI Codex (GPT-6.3 Astra, Medium-Ultra) and Anthropic Claude (Opus 5.5, Fable 5.2, Medium-High) assisted with drafting, checking references, reasoning, and auditing.

\Needspace{10\baselineskip}
\section{Notation and preliminaries}
\label{notationprelim}

\sectionopening{In this section, we collect the conventions used in passing from a
rational prime to the places above it, from a filtration to its
rank function, and from a rational subspace to its integral images.
Lemma~\ref{weightdifference} fixes the normalization of \eqref{mainbound}~(\S\ref{intro}).}

\proofstep{Fields and places}
We write $\mathcal O_K$ for the ring of integers of $K$ and
$D_K$ for its discriminant when no argument is displayed.
For a nonzero prime ideal $\mathfrak p$ of $\mathcal O_K$ over $p$,
put
\[
 N\mathfrak p=\#(\mathcal O_K/\mathfrak p)=p^{f_{\mathfrak p}},
 \qquad p\mathcal O_K=\prod_{\mathfrak p\mid p}
                         \mathfrak p^{e_{\mathfrak p}} .
\]
Thus $\sum_{\mathfrak p\mid p}e_{\mathfrak p}f_{\mathfrak p}
=[K:\Q]$ by \cite[Theorem~3.34]{milne}. Unless otherwise specified, logarithms are natural.

For $a\in L$ its house is $\max_{\sigma:L\hookrightarrow\C}|\sigma a|$.
The local length at $\mathfrak P$ in $L$ is counted in units of
the residue field. The corresponding weight is $\log N\mathfrak P/d$.
For example, for $0\ne a\in\mathcal O_L$,
\[
 \sum_{\mathfrak P}\frac{\log N\mathfrak P}{d}
       \operatorname{ord}_{\mathfrak P}(a)
       =\frac1d\log|N_{L/\Q}(a)|.
\]
This sum includes the ramified primes. The convention $a_c(p)=0$
at such primes concerns the Frobenius sums only.

Let $H=\Gal(L/K)$, $n=[G:H]$ and
$r_K(p)=\#\{\mathfrak p\subset\mathcal O_K:\mathrm N\mathfrak p=p\}$.
The degree-one terms in the logarithmic derivative give
$D_K(s)=\sum_p r_K(p)(\log p)p^{-s}$ for $\Re s>1$.

\additionalresult
\begin{lemma}[Degree-one primes]\label{initialcosets}
For $p\nmid D_L$, choose $\mathfrak P\mid p$ and put
$g=\Frob_{\mathfrak P}$. If $C(g)$ is the conjugacy class of $g$, then
\[
 a_c(p)=\frac{\mathbf1_{c\in C(g)}}{|C(g)|},\qquad
 r_K(p)=\#(G/H)^g=n\sum_{c\in H}a_c(p).
\]
\end{lemma}
\begin{proof}
The map $\sigma\mapsto\sigma\mathfrak P$ has fibres of constant
size, and $\Frob_{\sigma\mathfrak P}=\sigma g\sigma^{-1}$
by the conjugacy law for Frobenius~\cite[8.14]{milne}.
This gives the first formula.

Fix a reduction map $\mathcal O_L\to\overline{\mathbb F}_p$
at $\mathfrak P$. For $p\nmid D_L$ the reduced embeddings
give a bijection
\[
 G/H\xrightarrow{\ \sim\ }
 \operatorname{Hom}_{\mathbb F_p}
   (\mathcal O_K/p\mathcal O_K,\overline{\mathbb F}_p),
 \qquad uH\longmapsto (a\mapsto u(a)\bmod\mathfrak P).
\]

For every $\mathfrak p\mid p$ in $K$, choose $\mathfrak P'$
above it in $L$. Since
\[
 1=e(\mathfrak P'/p)
  =e(\mathfrak P'/\mathfrak p)e(\mathfrak p/p),
\]
we have $p\nmid\operatorname{disc}(K)$ by
\cite[Theorem~3.35]{milne}.
Indeed the determinant of the matrix of the embeddings of
an integral basis has square equal to the discriminant of $K$,
a unit at $\mathfrak P$. Hence the $n$ reductions are distinct.
Write $f_{\mathfrak p}=[\mathcal O_K/\mathfrak p:\mathbb F_p]$.
Under the decomposition
$\mathcal O_K/p\mathcal O_K\simeq
\prod_{\mathfrak p\mid p}\mathbb F_{p^{f_{\mathfrak p}}}$,
the $p$-power map acts by $uH\mapsto guH$ and has a cycle
of length $f_{\mathfrak p}$ for each factor.
Thus
\[
 r_K(p)=\#(G/H)^g
  =\frac1{|H|}\sum_{\sigma\in G}\mathbf1_H(\sigma^{-1}g\sigma)
  =\frac{|G|}{|H|}\frac{|C(g)\cap H|}{|C(g)|}.
\]
\end{proof}\endgroup

\proofstep{The prime weight}
For $X>0$ put $t=\log X$. With $W,K_X$ as in \eqref{kernel},
write $F(y)=4-W(y)/y$ in the analytic argument.

\begin{lemma}\label{weightdifference}
For $X,v,y>0$ we have
\[
 K_X(p)-K_{vX}(p)=\frac{F(vX/p)-F(X/p)}p,\qquad
 W'(y)=\frac{1-(1-y)_+^4}{y}.
\]
In particular $K_X(p)\ge K_{vX}(p)$ for $v\ge1$.
\end{lemma}
\begin{proof}
Substitute the definition of $F$ in the difference of the
two kernels and differentiate the integral in \eqref{kernel}.
Since $W'(y)=4\int_0^1(1-ry)_+^3\dd r$ is nonincreasing,
its average $W(y)/y$ over $[0,y]$ is nonincreasing as well.
\end{proof}

We shall use
\[
 T_a(t)=\sum_p a(p)\frac{\log p}{p}F(\e^t/p),\qquad
 S_K(t)=T_{r_K}(t)-4t,\qquad R_K(t)=S_K(t)-\ell_K,
\]
where $\ell_K=\lim_{t\to\infty}S_K(t)$ is obtained in
Lemma~\ref{limit}. The variable $z$ in the Mellin transform
corresponds to $s=1+z$ in the Dirichlet series.

\proofstep{Ranks and sections}
In an ordinary vector space $E$ of dimension $D>0$ put
$r(U)=\dim U/D$. Use this same denominator on $E^a$,
so that $r(E^a)=a$. The identities used in the general
rank spaces include
\[
 \begin{aligned}
 r(U+V)+r(U\cap V)&=r(U)+r(V),\\
 r(TU)&=r(U)-r(U\cap\ker T),\\
 \partial(U,V)&=r(U+V)-r(U\cap V).
 \end{aligned}
\]
For $B\subset A$ a subspace in $A/B$ is represented by
$B\subset U\subset A$ and has rank $r(U)-r(B)$.
A word is a finite expression obtained from specified
subspaces by the allowed linear operations. For example
\[
 \{x:\exists y\in V,\ Tx=Sy\}=T^{-1}(SV).
\]
The equality follows by projection of the space of solutions
in $(x,y)$. Section~\ref{rankgraphs} treats such projections
in all finite powers, with the same normalization.

\proofstep{Integral images}
Write $U^\circ$ for the pure lift of a rational subspace
at a prime $p$. In the ordinary model this is the intersection
of the $\Q_p$-span with the standard $\Z_p$-lattice.
The distinction between $TU^\circ$ and $(TU)^\circ$
already appears for $T=p^a$ on a line, $a\ge0$. Modulo
$p^j$, the lengths of their images are
\[
       (j-a)_+,\qquad j,\qquad
       j-(j-a)_+=\min(j,a).
\]
Thus the limiting difference is $a$, although the map
has rank one over $\Q_p$. In the general construction it
is the ordinary image that must be retained in measuring
this difference. See Sections~\ref{ranklift} and~\ref{localrays}.

\proofstep{Flags and observations}
A flag $x$ has decreasing upper steps $x(t)$. In a splitting
with weights $\alpha_i$ and masses $r_i$, its step at $t$
contains the summands with $\alpha_i\ge t$. For two flags
take a common splitting and denote the two weights by
$\alpha_i,\beta_i$. Thus
\[
 |x|^2=\sum_i r_i\alpha_i^2,\quad
 (x,y)_0=\sum_i r_i\alpha_i\beta_i,\quad
 d(x,y)^2=\sum_i r_i(\alpha_i-\beta_i)^2 .
\]
The weights of $x\boxplus y$ in this splitting are
$\alpha_i+\beta_i$. For general flags one integrates
against the joint law determined by $r(x(s)\cap y(t))$.
A common splitting for a pair does not give one for a
third flag. We keep the parentheses in iterated sums
until a regrouping identity has been proved.

For a finite observation $X$ of law $(p_i)_i$ set
$\mathsf H(X)=-\sum_{p_i>0}p_i\log p_i$. Write $[X]$
for the centered flag of the partition into its fibres.
In the normalization of \eqref{normalrank}, if $Y$ is
a function of $X$, the two entropy intervals have lengths
$\mathsf H(X)$ and $\mathsf H(Y)$ and the second lies in
the first. Consequently
\[
 |[X]|^2=\mathsf H(X),\qquad
 ([X],[Y])_0=\mathsf H(Y),\qquad
 d([X],[Y])^2=\mathsf H(X)-\mathsf H(Y).
\]
These formulas specify the normalization required of the
construction. The simultaneous realization is treated in
Proposition~\ref{commonranks}.

\proofstep{Tensors and interpolation}
In the tensor argument $F(T;y)$ denotes a valuation of
the tensor $T$ with positions $y$. An ordinary restriction
$S\preceq T$ applies a linear map at each leg. For example
$D_{\{i,j\}}(q)$ has entries $1_{a_i=a_j}$ on two alphabets
of size $q$. Its product with $D_{\{i,j\}}(q')$ is
$D_{\{i,j\}}(qq')$ after identifying the pairs of letters.
For Euclidean positions the required value is
$|y_i-y_j|\log q$. The orders $\preceq_{\rm a}$ and
$\preceq_3$ concern sums of dyadic contractions modulo
$\Z$. Their different requirements on the power are
compared in \eqref{twocounts}.

For a list of flags at distinct points of a projective line
we write $\mathcal Y=\mathcal B((z_v)_v)$ for the interpolating
family, $\mathcal Y_s$ for its saturated evaluation, and
$J_{s,t}\mathcal Y$ for the jet of length $t$. At level
$q=p^j$ with $qt$ integral this uses $qt$ coefficients,
with ranks divided by $qt$ for $t>0$.

To see the role of
saturation, let $T$ be a local parameter and consider
the polynomial column $(T,T^2)$. Its value at $T=0$ is
zero. Its saturated line has generator $(1,T)$, with
value $(1,0)$ there. The same division has to be made
at a prescribed node in Lemma~\ref{nodeformula}.

\Needspace{10\baselineskip}
\section{Outlines of the proofs}
\label{proofoutlines}

\sectionopening{In this section, we separate the analytic and arithmetic
arguments. Sections~\ref{analyticstart}--\ref{analyticend} deduce
nonvanishing in $\Re s>1/2$ from \eqref{mainbound}.
The arithmetic argument seeks a single $v$ for all
$c\in G$. We explain how the two height estimates enter this choice.}

\proofstep{From the finite sum to a one-sided estimate}

\additionalresult
\begin{lemma}[Truncation of the increment]\label{incrementtail}
If $a$ is bounded, $X=\e^t$, $1\le v\le q$ and $Y=qX\ge2$, then
\[
 T_a(t+\log v)-T_a(t)
 =\sum_{p\le Y^2}a(p)\log p\big(K_X(p)-K_{vX}(p)\big)
   +O(\|a\|_\infty/Y).
\]
\end{lemma}
\begin{proof}
For $0<y\le1$,
\[
 W'(y)=4-6y+4y^2-y^3,\qquad F(y)=O(y).
\]
By Lemma~\ref{weightdifference} the omitted sum is
bounded in absolute value by a constant times
\[
 \|a\|_\infty Y\sum_{j\ge0}
   \frac{\vartheta(2^{j+1}Y^2)}{(2^jY^2)^2}
 \ll \|a\|_\infty/Y,
 \qquad \vartheta(u)=\sum_{p\le u}\log p\ll u .
\]
For the last estimate one may use the explicit Chebyshev bound
$\vartheta(u)<1.01624u$ for $u>0$~\cite[Theorem~9]{rosser}.
\end{proof}\endgroup

In fact the analytic implication requires only $B=A$, and
allows a separate $v_c$ in the indicated interval for each $c$.
Indeed, by the uniform derivative bound and
Lemma~\ref{incrementtail}, for $m=\lceil\sqrt x\rceil$,
\[
\begin{aligned}
 &T_{a_c}(\log(qx))-T_{a_c}(\log x)\\
 &\quad=\sum_{p\le(qm^2)^2}a_c(p)\log p
      \big(K_{m^2}(p)-K_{v_cm^2}(p)\big)+O(m^{-1}).
\end{aligned}
\]
Here $|\log(v_c/q)|+|\log(m^2/x)|\ll m^{-1}$ uniformly in $c$,
and Lemma~\ref{limit} supplies a split prime between
$x^{A-1/4}$ and $x^A$ for every sufficiently large $x$.

For $K=L^H$, use Lemma~\ref{initialcosets}. Multiply the inequalities for $c\in H$
by $n=[G:H]$ and add. The main term is
\[
          \frac{4n|H|}{d}\log q=4\log q .
\]
This is precisely the increment of $4t$. The sum over
$G\setminus H$ has main term $4(n-1)\log q$ after the
same multiplication. At each ramified prime the missing increment is
$O_L((1+t)\e^{-t})$ uniformly in $q$, since
$0\le F(q\e^t/p)-F(\e^t/p)\le4-F(\e^t/p)$.
Thus \eqref{oneside} holds both for
$S_K$ and for $nS_\Q-S_K$.

\proofstep{The zero-free half-plane}
Fix $0<\delta<1/2$. For $m=\lceil\e^{t/2}\rceil$ the
error $(\log m)^N/m$ is $O_\delta(\e^{-\delta t})$.
Choose the successive split primes by Lemma~\ref{limit}
and put $t_{j+1}=t_j+\log q_j$, starting with $t_0=t$.
Then $t_{j+1}\ge(1+A-1/4)t_j$. Summing the two
inequalities up to $t_j$ and letting $j\to\infty$ gives
\[
 -C\e^{-\delta t}\le R_K(t)\le n R_\Q(t)+C\e^{-\delta t}.
\]
Only the lower bound is immediate for $R_\Q$. Apply
the positivity argument to $R_\Q(t)+C\e^{-\delta t}$.
The absence of real zeros of $\zeta(s)$ in $(0,1)$
is used precisely at this point.

More precisely, \eqref{sandwich} and Lemma~\ref{landau}
give $\int_0^\infty|R_K(t)|\e^{\sigma t}\dd t<\infty$
for $\sigma<\delta$. In \eqref{lap} use
$S_K=R_K+\ell_K$ and $M(0)=4$. This continues
$D_K(1+z)-1/z$ across the imaginary axis to
$\Re z>-\delta$. In \eqref{euler} the terms of
residue degree or prime power greater than one already
converge normally for $\Re s>1/2$. Hence the
logarithmic derivative has no pole at a zero in
$\Re s>1-\delta$. Let $\delta$ increase to $1/2$
and apply the functional equation. The multiplier
\eqref{mult} is nonzero throughout the strip in which
we divide by it.

\proofstep{The arithmetic estimate}
We describe the proof in the order in which
its objects have to be chosen.
It suffices to prove \eqref{globalineq} with the height bounds
in \eqref{costs}, by Proposition~\ref{globaltofinite}.
The left side of \eqref{globalineq} measures a sum of
local index contributions. The right side involves a global height.
The point of the construction is to compare them on
the same subspaces.

\proofstep{The four-variable inequality}
For $x_i\in D_u=\{0,\ldots,2^u-1\}$ put
$X_u(x)=1_{x_0=x_2}1_{x_1=x_3}$. A summand in
\eqref{cycletensor} joins consecutive vertices of
the square; $X_u$ joins opposite vertices. The
comparison concerns the error modulo $\Z$ after
multiplication of $X_u$ by $2^{-Cu}$. For example
an error estimate for one entry is of no use if
the choice of the four maps depends on that entry.

The argument in Part~\ref{part:four} uses two orders.
For the first, a hypothetical family of tensor comparisons
gives two computations with the same auxiliary data.
Subtracting them gives a matrix approximating a multiple
of the identity modulo $\Z$. The upper bound on its rank
contradicts \eqref{terminalrank}. A failed comparison
then gives four positions violating \eqref{treefour}.

For the arithmetic application the cubic valuation on the
Euclidean plane and \eqref{cubefail} suffice. For all sufficiently
large $u$ they give \eqref{crossingineq} with $C=1106$ and
$J\le2^{u/100}$. Put $u=200m$ in Lemma~\ref{cycleopening}.
Opening the $2^m$ sectors in each of at most $2^m$ contractions
would give at most $2^{2m}=2^{u/100}$ summands. Thus
\[
 N(221200,m)>2^m\qquad(m\ \text{sufficiently large}).
\]
Now the accuracy exponent is fixed. The bounded case of
Proposition~\ref{failedpowers} gives a valuation for the
unrestricted order, and Proposition~\ref{gapplanarvaluation}
gives the plane used in Part~\ref{part:tensors}.

Proposition~\ref{onesizecross} gives the stronger estimate
of Theorem~\ref{allcross} at every size. In this case
$u=5m$ suffices by \eqref{fixedfive}, giving the separation
of Corollary~\ref{planeunrestricted}.

\proofstep{Ranks and heights from a common valuation}
Choose the valuation before specifying a prime.
The global limit \eqref{globaltype} is a function of
a matrix, its column partition filtrations and their shifts.
Varying the shifts recovers the ranks of images of
steps. At a prime, appending identity columns as in
\eqref{precision} gives lengths at specified depths.
For a map $T$ on a word $U$ the local loss is read
from the difference between the length for the pure
lift of $TU$ and that for $TU^\circ$. One takes the
difference before summing with weights $\log p$.

The simultaneous choice matters here. Pointwise
convergence at all primes would allow a loss
$1/\log p_j$ at a single prime $p_j\to\infty$.
Its weighted sum would always be one. The construction
in Proposition~\ref{crossmodel} uses the joint entropy
bound. Theorem~\ref{indexexchange} and its binary specialization
\eqref{binaryindexlimit} control the full weighted error for each word. The height
inequalities are then imposed together. Restriction
of scalars and averaging over $G$ give \eqref{hregular}
and the local term in \eqref{commoncut}.

\proofstep{From one residue digit to several}
First work in the space $\mathcal C_p$ generated
by the residue observations. For a scalar variable
$E$ the initial flag is $[E]$. Proposition~\ref{commonscalar}
constructs $X_\gamma(E)$ for a variable step function $\gamma$,
with $X_1(E)=[E]$. The induction for several digits
uses the scalar construction with backgrounds fixed
by the preceding digits. The several-digit argument
uses $p\ge7$, as in Section~\ref{digitlift}.

At a grading there is a particular difficulty at the
old interpolation nodes. For the notation in
Theorem~\ref{realjetbudget}, equality of the two
squared norms gives
\[
 FY=Y',\qquad D_Y-D_{Y'}=\sum_i T_{a_i}(Y),
 \qquad T_{a_i}(Y)\ge0 .
\]
All the loss may therefore occur at those very nodes.
One must also compare the defects. In the scalar case
\eqref{subsetdefect} computes them on each spectral
cell. For the digit step the corresponding comparisons
are \eqref{arraydefect} and \eqref{carryalljets}.
Only after identifying the evaluations does one include
the flags in $\mathcal D_p$ to compare them with the
reductions of rational words.

\proofstep{Simultaneous approximation of the two arrays}
Use the split primes $P\in\mathcal S$ with masses
$(\log P)/\Lambda$. The separate grids approximate
the individual flags, whereas the grouped construction
bounds the heights of the two sums. The tolerances
in these arguments differ. Proposition~\ref{samecosts}
uses the same height and the same weighted set of
primes for both. At a place of residue degree $f$
the translation argument has to recover the contribution of
the $f-1$ extra residue digits, as in \eqref{save}.

The two approximations may use different auxiliary
observations. In \eqref{bothreturns} both estimates
have been brought back to $\nu$ before one subtracts
the lower bound for the digit terms. Their cancellation
gives \eqref{globalineq}. The remaining contribution
from $\log N_0$ and the coefficient of $\log q$ are
then those calculated in Section~\ref{guide}.
Proposition~\ref{gridtofinite} concludes the arithmetic
reduction with logarithmic exponent $2b+8$.
The exponents $b,b'$ are fixed before the upper prime
exponent $B$. The precision of the interpolations can
depend on $B$, by Section~\ref{powercheck}. This deduction
requires the simultaneous hypotheses of
Proposition~\ref{operationscriterion}.

\paperpart{The prime sum and the integer-valued step functions}\label{part:profiles}

\section{The fourth power in the finite prime sum}\label{grid}
\sectionopening{In this section, we reduce Input~\ref{finite} to a comparison
on a finite logarithmic grid. We first compute the prime weight
associated with an integer-valued step function. We then average over the
step functions to obtain the derivative of the function $W$ in
\eqref{kernel}. Section~\ref{cancel} treats the resulting sum of
local contributions.}

\subsection{Parameters and step functions}
\sectionopening{In this subsection, we specify the geometric grid and the three simultaneous approximation bounds used to recover the weight in Input~\ref{finite}.}

Fix $m,q$ in the range of Input~\ref{finite}. Let $b\ge1$ be a fixed
integer and $2\le\ell\ll_{L,B}\log m$. Use a grid
\[
 u_i=\beta\e^{i\eta}\quad(0\le i\le J),\quad
 0<\eta\le 1/m,\quad J\eta\le2\ell,\quad
 v=\e^{h\eta},\quad h\le J\le2h,
\]
where $\beta>0$, $h,J$ are integers and $v$ satisfies the bounds in
Input~\ref{finite}. Write
\[
 j_0=\beta v,\quad w=j_0m^b,\quad M=mw,\quad a=m^2w,\qquad
 m/\ell^b\le\kappa\le m.
\]
Also put
\[
 f(y)=W'(y)=\frac{1-(1-y)_+^4}{y}.
\]

Here $a$ is a scale, distinct from the weights $a_c(p)$.
Fix an integer $k\ge1$. For $1\le i\le k$ choose $r_i\in[1/2,2]$ with
$R_i=r_i a$ and $E_i\in[M/b,bM]$ both grid points,
$j_0\le E_i\le R_i$. Let $t_i$ be a nonincreasing
step function with values in $\Z_{\ge0}$, constant on each $(u_j,u_{j+1}]$,
with
\[
 t_i|_{(0,j_0]}=n_i\le2m,\qquad
 t_i|_{(E_i,R_i]}=1,\qquad t_i|_{(R_i,\infty)}=0.
\]
We take $v>2m^{b+2}$ as in Section~\ref{scales}, so $R_i<vj_0$.

Let $F_i$ be measurable on $[j_0,\infty)$,
with $uF_i(u)$ nondecreasing there,
$F_i(u')\le F_i(u)+10$ for $j_0\le u\le u'$, and
\[
 0\le F_i(u)\le\min(m,bM/u),\qquad
 F_i(u)\le t_i(u)\quad(j_0\le u\le R_i).
\]
Write $r_*=\sum_i r_i$, $\Delta=k\ell^b$. The simultaneous approximations
needed below are
\begin{align}
 \sum_i r_iF_i(r_i u)&\ge r_*\kappa f(u/w)-\Delta,
       &&u\ge2j_0,\label{profile1}\\
 \sum_i r_it_i(r_i u)&\le r_*\kappa f(u/w)+\Delta,
       &&u\ge2j_0,\label{profile2}\\
 \sum_i r_i n_i&\le4r_*\kappa+\Delta .\label{profile3}
\end{align}
The coefficient in \eqref{profile3} is
$f(0+)=\lim_{y\downarrow0}(1-(1-y)^4)/y=4$.

\subsection{Local truncation}
\sectionopening{In this subsection, we compare the truncated sum at $p$ with an integral and use \eqref{profile1} and \eqref{profile2} to recover the difference of the two prime weights.}

For a single index suppress subscripts and set
\[
 D(u)=u\big(F(\max(u,j_0))-t(vu)\big)_+,\qquad
 b_j=t(u_{j+1})-t(vu_{j+1}) .
\]
Here $F$ denotes the measurable function $F_i$ and $t$ the
integer-valued step function $t_i$.
For $p\ge32bm$, let $y=R/p$. Choose $s=D(y)$, allowing $s=0$
if $D(y)<\theta$, where $\theta\ge0$. The local sum is
\begin{align}
 \mathcal L(p)={}&
 \sum_{\substack{0\le j<J\\ u_j<E,\ u_j\ge3E/p}}
 \eta\min(b_j u_j,s)
 +\sum_{\substack{0\le j<J\\ E\le u_j<R,\ u_j\ge3R/p}}
 \eta\min(u_j,s)-s\log p .\label{local}
\end{align}
The first sum uses the difference $t(u)-t(vu)$, which is
identically one on the cells in the second sum.

\begin{lemma}\label{depth}
For $p\ge32bm$ and $s$ chosen as above,
\[
 \mathcal L(p)\ge
 \int_0^{R/p}D(u)\frac{\dd u}{u}
 -4nE/p-\theta\log(R/\beta)-2\eta sJ\eta .
\]
\end{lemma}
\begin{proof}
On $(0,j_0]$ the factor $(F(j_0)-t(vu))_+$ is nondecreasing.
On $[j_0,\infty)$ we have $D(u)=uF(u)$ since $vj_0>R$.
Thus $D$ is nondecreasing. It vanishes on $(0,\beta]$, and for
$0<u\le R$,
\[
 D(u)\le u(t(u)-t(vu)).
\]
For $u\le j_0$ use $F(j_0)\le n$, and above $j_0$ use $F(u)\le t(u)$.

If $s=0$ was chosen by truncation, the integral is at most
$\theta\log(R/\beta)$. Otherwise monotonicity gives the identity
\[
 \int_0^R\min(D(u),s)\frac{\dd u}{u}
 =\int_0^{R/p}D(u)\frac{\dd u}{u}+s\log p .
\]
On the $j$th cell the difference $t(u)-t(vu)$ equals $b_j$, since
multiplication by $v$ shifts the index by $h$ and $t=0$ beyond the grid.
On $(E,R]$ this difference equals one. No such cell is discarded, since
$4R/p\le E$. Discarded cells below $E$ lie in $(0,4E/p]$ for large $m$,
and contribute at most $4nE/p$. On every retained cell
\[
 \min(b_j u,s)\le \e^\eta\min(b_j u_j,s)
 \le \min(b_j u_j,s)+2\eta s .
\]
Integrating over the logarithmic length $\eta$ and summing proves the claim.
\end{proof}

\begin{lemma}\label{profile}
For each $p$,
\[
 \sum_i\int_0^{R_i/p}D_i(u)\frac{\dd u}{u}
 \ge r_*\kappa a(K_{m^2}(p)-K_{vm^2}(p))
       - (2\Delta+100k)a/p .
\]
\end{lemma}
\begin{proof}
After the substitution $u=r_i y$ the common endpoint is $a/p$.
For $y\ge2j_0$ the summed integrand with respect to $\dd y$ is at least
\[
 \sum_i r_i(F_i(r_i y)-t_i(vr_i y))
 \ge r_*\kappa(f(y/w)-f(vy/w))-2\Delta .
\]
For $0<y<2j_0$, compare $\max(r_i y,j_0)$ with $2r_i j_0$.

By the allowed increase of $10$ and \eqref{profile1},
\[
 \sum_i r_i F_i(\max(r_i y,j_0))
 \ge r_*\kappa f(2j_0/w)-\Delta-10r_*
 \ge r_*\kappa f(y/w)-\Delta-22r_* .
\]
Here $0\le 4-f(z)\le6z$ follows by integrating
$1-(1-tz)_+^3\le3tz$ for $0\le t\le1$.
For $vy\ge2j_0$ use \eqref{profile2}, and for $vy<2j_0$ use
\[
 \sum_i r_it_i(vr_i y)\le\sum_i r_i n_i
 \le r_*\kappa f(vy/w)+\Delta+12r_* .
\]
Here $\kappa j_0/w\le1$. Thus the total error per unit length is
at most $2\Delta+34r_*\le2\Delta+100k$.
Finally
\[
 \int_0^{a/p}(f(y/w)-f(vy/w))\dd y
 =wW(m^2/p)-\frac wv W(vm^2/p)
 =a(K_{m^2}(p)-K_{vm^2}(p)).
\]
\end{proof}

\section{Construction of the integer-valued step functions}\label{construction}
\sectionopening{In this section, we prove the shape requirements of Section~\ref{grid}. The choice of
step functions matters because the arithmetic argument must control the height bounds
of these same functions.}

\subsection{The distribution of the levels}
\sectionopening{In this subsection, we integrate the continuous distribution of levels to obtain the normalized function $f$ in \eqref{profile1}~(\S\ref{grid}).}

Let $M_0=4\lfloor m/4\rfloor$, $B_0=M_0/4-1$, $H=6\log M_0$.
For $x,y>0$ and $\tau\ge0$ define
\begin{align*}
 I(x,y)&=\int_0^{y/2}\left(1-2u-\frac{4x}{M_0u}\right)_+^2\frac{\dd u}u,\\
 A_\tau(y)&=\frac1y\left|\{x>0:I(x,y)>\tau\}\right|.
\end{align*}
Here $|\cdot|$ is Lebesgue measure.

\additionalresult
\begin{lemma}[Distribution of the levels]\label{levelintegral}
For fixed $\tau\ge0$, $A_\tau(y)$ is nonincreasing and
$yA_\tau(y)$ is nondecreasing on $(0,\infty)$. Moreover
\begin{equation}\label{fourth}
 0\le A_\tau(y)\le\frac{M_0}8\min(1,1/y,\e^{-\tau}),\qquad
 \int_0^\infty A_\tau(y)\dd\tau=\frac{M_0}{96}f(y).
\end{equation}
\end{lemma}
\begin{proof}
The first monotonicity follows by setting $x=yv$, $u=yt$,
since $1-2yt-4v/(M_0t)$ decreases with $y$.
The second follows by increasing the upper limit of $I(x,y)$.
As $x$ increases, $I(x,y)$ decreases to zero. Thus
$\{x>0:I(x,y)>\tau\}$ is an initial interval, possibly empty.
The integrand in $I(x,y)$
vanishes unless $4x/M_0<u<\min(1,y)/2$, so
\[
 I(x,y)>\tau\quad\Longrightarrow\quad
 x<\tfrac18 M_0\min(1,y),\qquad x<\tfrac18 M_0y\e^{-\tau},
\]
using $I(x,y)\le\log^+(M_0y/(8x))$. Tonelli's theorem~\cite[Theorem~2.37(a)]{folland} gives
\begin{align*}
 \int_0^\infty A_\tau(y)\dd\tau
 &=\frac1y\int_0^{y/2}\int_0^\infty
       \left(1-2u-\frac{4x}{M_0u}\right)_+^2\dd x\,\frac{\dd u}u \\
 &=\frac{M_0}{12y}\int_0^{y/2}(1-2u)_+^3\dd u
 =\frac{M_0}{96y}\big(1-(1-y)_+^4\big).
\end{align*}
\end{proof}\endgroup

\subsection{Quadratic bounds for the iterates}
\sectionopening{In this subsection, we approximate the quadratic integrand underlying \eqref{fourth} by an iteration indexed by nonnegative integers with explicit upper and lower bounds.}

For $2\le l\le B_0$ put
\[
 e=\frac1{2(l+1)},\qquad
 \gamma=\left(1+\frac4{l+1}-\frac{4ly}{M_0}\right)_+,\qquad
 N_l=\left\lceil 2(l+4)^2\log(24(l+4)^4)\right\rceil .
\]
Start with $z_i^{(0)}=0$ for $i\ge0$. At every step set
$z_{-1}=z_0+\gamma$ and replace $z$ by
\[
 (\mathcal T z)_i=\frac12\left[
 \left(\frac{z_{i-1}+z_i}2-e\right)_+
 +\left(\frac{z_i+z_{i+1}}2-e\right)_+\right]\qquad(i\ge0).
\]
Denote the $N_l$th iterate by $z_i(l,y)$.

\begin{lemma}\label{iteration}
For every $i\ge0$,
\[
 (\gamma-4ei-3e)_+^2\le8e z_i(l,y)\le(\gamma-4ei)_+^2 .
\]
\end{lemma}
\begin{proof}
Write $\gamma/(4e)+1/2=n+\vartheta$ with $n$ integral and
$0\le\vartheta<1$. A fixed point is
\[
 z_i^*=2e\left((1-\vartheta)(n-i-1)_+^2+
                    \vartheta(n-i)_+^2\right).
\]
If $n=0$ then $\gamma<2e$ and zero is fixed. For $n\ge1$ the quadratic
formula at $-1$ gives $z_{-1}^*=z_0^*+\gamma$.
For $0\le i\le n-2$ both inner expressions before taking positive parts
are nonnegative, and the second difference is $4e$.
At $i=n-1$ the two positive parts are $4e\vartheta$ and zero.
At $i\ge n$ they vanish. For $i<n$, put $a_0=n-i-1\ge0$. Then
\[
 z_i^*/(2e)=(a_0+\vartheta)^2+\vartheta(1-\vartheta).
\]
Using $0\le\vartheta(1-\vartheta)\le1/4$ gives
$(\gamma-4ei-2e)_+^2\le8e z_i^*\le(\gamma-4ei)_+^2$,
also valid for $i\ge n$.

By monotonicity $0\le z^{(j)}\le z^*$. On $0\le i<n$ the difference
$h_i=z_i^*-z_i^{(j)}$ after one step is at most
$(h_{i-1}+2h_i+h_{i+1})/4$ with $h_{-1}=h_0$ and $h_n=0$.
For $P=n+2$, $b_i=P^2-(i+1/2)^2$, one has $b_{-1}=b_0$,
$b_n>0$, $b_i\ge1$ for $i<n$, and
\[
 (b_{i-1}+2b_i+b_{i+1})/4=b_i-1/2
 \le(1-1/(2P^2))b_i .
\]
Induction bounds $8e h_i$ by $\gamma^2 b_i\exp(-j/(2P^2))$.
Since $P\le l+4$ and $\gamma\le7/3$, at $j=N_l$ this is at most
$(7/3)^2/(24(l+4)^2)\le e^2$.
Use $(u-e)_+^2\le u^2-e^2$ for $u\ge e$ and nonnegativity otherwise.
\end{proof}

\subsection{Counting the levels and sampling them on the grid}
\sectionopening{In this subsection, we count the levels of the iterates in Lemma~\ref{iteration} and sample them on the grid of Section~\ref{grid}.}

With $e_l=1/(2l+2)$ define
\[
 C_i(y)=\sum_{l=2}^{B_0}\log(1+1/l)\,8e_l z_i(l,y),\qquad
 T_\tau(y)=\max\big(1,\#\{0\le i<M_0:C_i(y)>\tau\}\big).
\]
The iteration preserves decrease in the index and is monotone in $\gamma$,
so $C_i$ decreases in both $i$ and $y$.

\begin{lemma}\label{levels}
For $y>0$ and $\tau\ge0$,
\[
 A_\tau(y)\le T_\tau(y)\le A_\tau(y)+6,\qquad
 T_\tau(y)=1\quad(y\ge M_0/3).
\]
\end{lemma}
\begin{proof}
For $j\ge1$ split the integral $I(jy,y)$ at the points $2ly/M_0$,
$2\le l\le B_0+1$. Below the first point the integrand vanishes.
On the $l$th interval the expression inside the positive part is at most
$1-4ly/M_0-2j/(l+1)$, which is at most $\gamma-4ej-3e$.

In the reverse direction, if $\gamma-4e(j+5)>0$ then
\[
 \frac{4ly}{M_0}+\frac{2j+6}{l+1}<1,\qquad
 \frac{4y}{M_0}+\frac{2j}{l(l+1)}\le\frac6{l+1}.
\]
The latter follows by division of the first inequality by $l$.
Consequently $\gamma-4e(j+5)\le1-4(l+1)y/M_0-2j/l$,
a lower bound on that interval. Its logarithmic length is
$\log(1+1/l)$. Lemma~\ref{iteration} gives
\[
 C_{j+5}(y)\le I(jy,y)\le C_j(y).
\]
If $T=T_\tau(y)$, $C_T(y)\le\tau$ since the upper bound in
Lemma~\ref{iteration} vanishes at $i=M_0$.

Thus $I(Ty,y)\le\tau$.
For $T\ge7$ we also have $I((T-6)y,y)\ge C_{T-1}(y)>\tau$.
These inequalities give the two bounds by monotonicity in $x$.
For $y\ge M_0/3$ every $\gamma$ vanishes since $l\ge2$.
\end{proof}

Let $P\ge m$ be a power of two, $\tau_j=jH/P$ for $0\le j\le P$,
and take $P$ choices of $r_\alpha\in[3/4,2]$ with grid endpoints
$R_\alpha=r_\alpha a$, $2M/3\le E_\alpha\le bM$ as above.
Use $k=P^2$ indices $i=(\alpha,j)$, $0\le j<P$, and set
\[
 \kappa=\frac{M_0}{96H},\qquad
 F_i(u)=A_{\tau_{j+1}}\left(\frac{u}{r_\alpha w}\right),\qquad
 n_i=T_{\tau_j}(y_0),\quad 0<y_0\le\min_\alpha\frac{j_0}{r_\alpha w}.
\]
Take $y_0=1/(2k_0)$ with an auxiliary integer $k_0$.
Use the value $n_i$ through $j_0$, then on a cell $(u_l,u_{l+1}]$
with $j_0\le u_l<R_\alpha$ use
$T_{\tau_{j+1}}(u_l/(r_\alpha w))$, and set $t_i=0$ above $R_\alpha$.

\begin{proposition}\label{sample}
On the grid of Section~\ref{grid}, with the endpoints and levels
chosen above, the step function conditions hold for large $m$
provided $b\ge2$, $\ell\ge\log m$ and $m\eta\le1$.
\end{proposition}
\begin{proof}
The monotonicities in Lemma~\ref{levelintegral} give the conditions on $F_i$,
including $uF_i(u)\le r_\alpha w M_0/8$. Both arguments of $T_\tau(y)$
increase at the first change, so $t_i$ is nonincreasing.
Since $E_\alpha/(r_\alpha w)\ge m/3$, Lemma~\ref{levels} gives height
one on the last interval. It also gives $F_i\le t_i$ through $R_\alpha$.

For each $y>0$, left and right Riemann averages of $A_\tau(y)$ differ
by at most $M_0/(8P)$. The integral past $H$ divided by $H$ is at
most $M_0\e^{-H}/(8H)$. Thus by \eqref{fourth}
\[
 \frac1P\sum_{j=0}^{P-1}A_{\tau_{j+1}}(y)=\kappa f(y)+O(1),
 \qquad \frac1P\sum_{j=0}^{P-1}T_{\tau_j}(y)\le\kappa f(y)+O(1).
\]
The second estimate holds also at the right endpoints $\tau_{j+1}$.
If $u\ge2j_0$ and $r_\alpha u\le R_\alpha$, the grid point used for
$t_i(r_\alpha u)$ after rescaling lies between $\e^{-\eta}u/w$ and
$u/w$.

Since $yf(y)$ is increasing, replacing $f(u/w)$ by its value
there contributes at most $4(\e^\eta-1)$, which is $O(1)$ after multiplication
by $\kappa$. For $r_\alpha u>R_\alpha$ the upper bound is automatic.
Multiplying by $r_\alpha$ and summing proves \eqref{profile1} and
\eqref{profile2}. Take $y=y_0$ and $f(y_0)\le4$ for \eqref{profile3}.
The $O(k)$ errors are bounded by $k\ell^b$ eventually, and
$m/\ell^b\le\kappa\le m$.
\end{proof}

The proof supplies the shape of the functions for each admissible choice
of endpoints. Bounding their arithmetic heights is a separate issue.

\section{Cancellation of the auxiliary modulus}\label{cancel}
\sectionopening{In this section, we use the step functions of Section~\ref{construction}
to pass from Input~\ref{global} to Input~\ref{finite}. The terms
involving $\log N_0$ cancel up to the contribution of the short
intervals of lengths $E_i$.}

Put $Z=(qm^2)^2$, $\mathcal P=\{p:32bm\le p\le Z\}$, and
$\lambda_p=a_c(p)\log p$. Enlarge $\ell$ if necessary so that
$\ell\ge\log Z$. Suppose $T\ge Z$, $\theta=\beta/T$, and choose
$s_i(p)=D_i(R_i/p)$ if this is at least $\theta$ and zero otherwise.
In particular
\[
 0\le s_i(p)\le D_i(R_i/p)\le mR_i/p\le2ma/p .
\]

\begin{arithinput}[Global comparison]\label{global}
Fix $L$. Suppose there are integers $A,b\ge1$ such that,
for every integer $B\ge A$ and all sufficiently large
integers $m$ depending on $L,B$, the following holds.
For each $q\in\mathcal Q_L\cap[m^{2A-1},m^{2B}]$ there exist
a grid as in Section~\ref{grid}, with $v$ in the interval
of Input~\ref{finite}, and $k\ge1$ sets of data
$(r_i,E_i,R_i,n_i,t_i,F_i)$ with a common $\kappa$
satisfying all the conditions of that section, in particular
\eqref{profile1}--\eqref{profile3}. There also exist $T\ge Z$
and a positive integer $N_0$ with $\log N_0\le m\ell^2$.
Use $\theta=\beta/T$ and the $s_i(p)$ specified above.
All these choices precede that of $c\in G$.
For each $c$ there are bounds $U,V$ satisfying
\begin{align}
 U&\le\sum_i R_i\left(\log N_0+\frac{n_i+1}{d}\log q+O(\ell)\right)
      +O(ka\ell^b),\qquad V\ll ka\ell^b,\label{costs}\\
 \sum_{p\in\mathcal P}\lambda_p\sum_i\mathcal L_i(p)
 &\le U+V-(1-\eta)\log N_0\sum_i(R_i-E_i)
   +O(ka\ell^{b+6}).\label{globalineq}
\end{align}
The constants may depend on $L,B$.
\end{arithinput}

\begin{proposition}\label{globaltofinite}
Input~\ref{global} implies Input~\ref{finite} with $N=2b+8$.
\end{proposition}
\begin{proof}
The estimates $\sum_{\mathcal P}\lambda_p\ll T$ and
$\sum_{\mathcal P}\lambda_p/p\ll\ell$ follow from the Chebyshev bound~\cite[Theorem~9]{rosser}.
The three errors of Lemma~\ref{depth}, after summation for one index,
are bounded respectively by
\[
 O(n_i E_i\ell),\qquad O(\beta J\eta),\qquad
 O(\eta J\eta\,ma\ell).
\]
Their sum is $O_b(a\ell^2)$ since $E_i\le ba/m$ and $\eta m\le1$.
Lemma~\ref{profile} contributes $O(ka\ell^{b+1})$. Consequently
\begin{align*}
 r_*\kappa a\sum_{p\in\mathcal P}\lambda_p(K_{m^2}(p)-K_{vm^2}(p))
 &\le \sum_{p\in\mathcal P}\lambda_p\sum_i\mathcal L_i(p)
       +O_b(ka\ell^{b+1}).
\end{align*}
Inserting \eqref{costs} into \eqref{globalineq}, the entire coefficient
of $\log N_0$ is bounded by
\[
 \sum_i\{\eta R_i+(1-\eta)E_i\}\ll_b ka/m.
\]
Its product with $\log N_0$ is $O_b(ka\ell^2)$.

The remaining main term
by \eqref{profile3} is at most
\[
 \frac{a\log q}d\sum_i r_i(n_i+1)
 \le \frac{4r_*\kappa a}d\log q+O(ka\ell^{b+1}).
\]
Since $r_*\kappa a\ge kam/(2\ell^b)$, the error after division satisfies
\[
 \frac{ka\ell^{b+6}}{r_*\kappa a}
 \le\frac{2\ell^{2b+6}}m\ll_{L,B}\frac{(\log m)^{2b+8}}m .
\]
This proves the estimate on $\mathcal P$. For $p<32bm$,
$W(m^2/p)\ll_b1+\log m$ by \eqref{kernel},
so the additional contribution is $O_b((1+\log m)/m)$.
\end{proof}

\proofstep{Size of the errors in the comparison}
Let $C_0$ denote the field parameter and $c_0$ the fixed exponent.
With $C_0\le\ell$, $z=dm\ell^2\le m\ell^3$, $\log(\beta T)\le\ell$,
$\varepsilon=m^{-2}$ and $s^*(p)=2ma/p$, the error is bounded by
\begin{align*}
 &\sum_{p\in\mathcal P}\lambda_p\sum_i
 \left(\frac{3\beta}T+10^4 C_0^2\varepsilon s^*(p)\sqrt z
 +3\eta s_i(p)+2c_0m\ell\,\frac{E_i}p\right)\\
 &\hspace{20mm}+
 k\left(2\cdot10^4 C_0^2\varepsilon a\sqrt z\log N_0+2a+10\beta\right)\\
 &\ll_{b,c_0}ka\left(1+\frac{\ell^{9/2}}{\sqrt m}
                       +\ell+\ell^2+\frac{\ell^{11/2}}{\sqrt m}\right).
\end{align*}
Indeed the two sums over primes are bounded as above, and
$\log N_0\le m\ell^2$. This proves the required error estimate without
absorbing any term proportional to $kam\log q$.

\section{Three sets of primes and the choice of scales}\label{scales}
\sectionopening{In this section, we specify the roles of the prescribed split prime
$q$ and the two auxiliary sets $\mathcal B$ and $\mathcal S$.
For the scales chosen below, $32bm\le q\le Z$, so $q$ also
belongs to $\mathcal P$. The primes dividing $N_0$ are
unramified and larger than $Z$. A third set, denoted by $\mathcal S$,
consists of split primes in a short interval chosen together with
generators in $\mathcal O_L$. We give the argument for the latter first.
The unconditional part of
Lemma~\ref{limit} below is used throughout this section.}

\begin{lemma}\label{many}
For every large $X$ there is $U\asymp_L X$ with
\[
 \sum_{\substack{U<p\le2U\\p\in\mathcal Q_L}}\log p\gg_L U .
\]
\end{lemma}
\begin{proof}
Lemma~\ref{limit} gives
\[
 \lim_{X\to\infty}\bigl(T_{r_L}(\log(2X))-T_{r_L}(\log X)\bigr)=4\log 2.
\]
For fixed $D\ge2$ the part with $p<X/D$ is
\[
 \ll_L X^{-1}\sum_{p<X/D}(\log p)(1+\log(X/p))
 \ll_L (1+\log D)/D .
\]
The part with $p>DX$ is $\ll_L X\sum_{p>DX}(\log p)/p^2\ll_L D^{-1}$.
Fix $D$ large. In the intervening interval the terms are nonnegative
and bounded by $4d\log p/p$, and only completely split primes contribute
once $X/D>|D_L|$. Cover $[X/D,DX]$ by the intervals $(U,2U]$ with
$U=2^jX/(2D)$, $0\le j\le\lceil\log_2(D^2)\rceil$.
One of them has contribution $\gg_L1$. Since on this
interval each summand is at most $4d(\log p)/U$, the
assertion follows.
\end{proof}

\begin{proposition}[Simultaneous small perturbations]\label{cluster}
Fix $a_0>0$. There exist $C>1$ and an integer $m_0\ge1$ depending
only on $L$ with the following property. For all sufficiently large $X$
and $X^{-a_0/(3d)}\le\zeta\le1$, there are a split prime
$X^{a_0}\le Y\le X^{a_0+1}$, a prime $\mathfrak a$ above $Y$,
$H_0\in\mathcal O_L$ and $\mathcal S\subset\mathcal Q_L\cap(Y,(1+\zeta)Y]$
such that
\begin{align*}
 m_0\mathfrak a&\subset (H_0),\qquad
 C^{-1}Y^{1/d}\le|\sigma H_0|\le CY^{1/d}\quad(\sigma:L\hookrightarrow\C),\\
 \Lambda&=\sum_{P\in\mathcal S}\log P\ge C^{-1}\zeta^{d+1}Y.
\end{align*}

For each $P\in\mathcal S$ there are $\mathfrak P\mid P$ and $u_P\in\mathcal O_L$
such that
\[
 H_0\notin\mathfrak P,\quad
 \max_\sigma|\sigma u_P|\le\zeta Y^{1/d},\quad
 H_0+m_0u_P\in\mathfrak P\setminus\mathfrak P^2.
\]
\end{proposition}
\begin{proof}
Choose a dyadic interval $(U,2U]$ as in Lemma~\ref{many} with
$X^{a_0}\le U\ll_L X^{a_0}$, increasing its input by a fixed factor.
For every split $P$ there choose $\mathfrak P\mid P$.

Fix an integral basis $\omega_1,\ldots,\omega_d$ of $\mathcal O_L$.
For a nonzero integral ideal $\mathfrak b$ put $h=\lfloor(N\mathfrak b)^{1/d}\rfloor$.
Then
\[
 \#\left\{\sum_j t_j\omega_j: t_j\in\{0,\ldots,h\}\right\}
 =(h+1)^d>N\mathfrak b .
\]
Two distinct sums agree modulo $\mathfrak b$. Their difference $H$
satisfies
\begin{equation}\label{smallideal}
 0\ne H\in\mathfrak b,\qquad
 \max_\sigma|\sigma H|\le h\sum_j\max_\sigma|\sigma\omega_j|
 \ll_L(N\mathfrak b)^{1/d}.
\end{equation}
Take $H_P$ from \eqref{smallideal} for $\mathfrak b=\mathfrak P$. As
$P\mid |N_{L/\Q} H_P|\ll_L P$, every conjugate has size
$\asymp_L P^{1/d}$ and $(H_P)=\mathfrak P\mathfrak b_P$ with
$N\mathfrak b_P\le C_1$ fixed. Take $m_0=\lceil C_1\rceil!$.
Then $m_0\mathcal O_L\subset\mathfrak b_P$, so
$m_0\mathfrak P\subset(H_P)$. For $P>C_1$ the valuation at
$\mathfrak P$ is exactly one.

Group these primes according to the following three data.
\begin{enumerate}
\item The residue of $H_P$ modulo $m_0\mathcal O_L$.
\item A box of side $m_0\zeta U^{1/d}/2$ containing $H_P$ in the
$d$ real coordinates of the Minkowski embedding.
\item The integer $\lfloor P/(\zeta U)\rfloor$.
\end{enumerate}
There are $O_L(\zeta^{-d-1})$ possibilities, so one class has
logarithmic mass $\gg_L\zeta^{d+1}U$. Let $Y$ be its smallest prime.
Removing $Y$ contributes $O(\log U)$, negligible because
$\zeta^{d+1}U\ge X^{a_0(1-(d+1)/(3d))}$.
For the remaining primes take
\[
 H_0=H_Y,\qquad \mathfrak a=\mathfrak P_Y,\qquad u_P=(H_P-H_Y)/m_0.
\]
The box condition gives the required bound even
for a complex coordinate. The interval condition gives $P-Y\le\zeta U$.
Finally $P$ cannot divide $|N H_Y|=Y N\mathfrak b_Y$.

Indeed the three numbers of possibilities are respectively
$m_0^d$, $O_L(\zeta^{-d})$ and $O(\zeta^{-1})$.
In the box comparison use real and imaginary parts at
each complex place. The difference in the complex coordinate
is bounded by $\sqrt2$ times the side length.
Also $1-(d+1)/(3d)\ge1/3$, so the discarded weight
$\log Y$ is negligible uniformly in $\zeta$.
\end{proof}

For every chosen $\mathfrak P$ the completion $L_{\mathfrak P}$ is
$\Q_P$ because $P$ splits completely. Thus the reductions
$\iota_{P,j}:\mathcal O_L\to\Z/P^j\Z$ are compatible, and
$\iota_{P,1}(H_0+m_0u_P)=0$ while $\iota_{P,2}(H_0+m_0u_P)\ne0$.
The probability weights used on $\mathcal S$ are $\log P/\Lambda$.

\subsection{The order of the choices}
\sectionopening{In this subsection, we choose the scales so that Proposition~\ref{cluster} applies to both approximation problems with the same set of primes.}

We record explicit scale separations. They allow fixed exponents in the
arithmetic estimates to be chosen before $m$ tends to infinity. Write
$b'$ for a fixed positive integer controlling the mesh and the family
size, $c_0$ for the comparison exponent and $c_H$ for the exponent in
the construction of local approximations. Increase them to at least one.
Set $A=b+b'+3$ and fix $B\ge A$.
For $m^{2A-1}\le q\le m^{2B}$ put
\begin{align*}
 \eta&=(50m^{b'+1})^{-1},&
 h&=\left\lfloor\eta^{-1}\log(q(1-5/m))\right\rfloor,\qquad v=\e^{h\eta},\\
 J&=h+\left\lceil\eta^{-1}\log(4m^{b+2})\right\rceil .
\end{align*}
Then $q(1-6/m)\le v\le q(1-4/m)$ by $\e^{-\eta}\ge1-\eta$.
Also $\log q-\log v\le7/m$, $J\le2h$ and
$4m^{b+2}v\le\e^{J\eta}\le8m^{b+2}q$ for large $m$.

Write $Z_*=m^{4B+4}$, so that $Z=(qm^2)^2\le Z_*$.
Take $T=m^D$ with $D>(4B+5)d+2B+b+b'+8$. In particular
\[
 (4Z_*)^d,\ J,\ \e^{J\eta},\ 2m^{b+2}v,\ bm^{b+1}v\le T,\qquad
 T^{-1}\le\eta .
\]
The following construction gives one choice of powers satisfying the
size conditions, with a margin in the exponents. Let
$c_*\ge\max(b',c_0,c_H,2)$, $e_0=T^{-2c_*}$, $T'=T^{2c_*}$.
Choose $\tau=T^{-r}$ with $r> 4(2c_*+1)+2c_*^2$.

Choose $\beta=T^s$ with $s>r+2c_*^2+b'c_0$, and
$\mathcal G=T^g$ with $g>(s+2c_*)c_*+s+b'+10$.
Hence
\[
 \beta^{-1}\le\tau\le\min\{(e_0/T)^4,(T')^{-c_H}\},
 \quad (T')^{c_*}\le\beta,\qquad(\beta T')^{c_*}\le\mathcal G.
\]
Apply Proposition~\ref{cluster} with $X=T$, $\zeta=(T')^{-c_*}$,
and $a_0$ so large that
\[
 a_0>6dc_*^2+2c_*^2(d+1)+2000d(g+2c_*)+(s+2c_*)c_*+2 .
\]
Then $Y,\Lambda\ge\max\{(\mathcal G/e_0)^{1000},(\beta T')^{c_*}\}$
and $Y^{1/d}\ge\mathcal G^{1000}$.
All logarithms of these scales are $O_{L,B}(\log m)$.

Fix $D_1$ sufficiently large. For all large $m$,
\[
 \ell=D_1\log m,\qquad J\eta\le2\ell,\qquad
 \max\{\log(2Y),\log(\beta T')\}\le\ell,\qquad \ell^b\le m.
\] The two approximation problems have lengths $1$ and $2m$
and the same prime set, with $2m\log(2Y)\le T$.

\subsection{The two moduli}
\sectionopening{In this subsection, we construct the two moduli and specify which parameters in Proposition~\ref{commonq} can be fixed before choosing $q$ and $c$.}

Fix a positive integer $m_1$ and put
$W_0=(2Y(\beta T')^{c_*})^{2m+2}$.

\additionalresult
\begin{lemma}[Squarefree auxiliary modulus]\label{auxmodulus}
For all large $m$ there is a squarefree product
$N_0=\prod_{Q\in\mathcal B}Q$ of primes $Z_*<Q\le4Z_*$ such that
\[
 W_0\le N_0\le4Z_*W_0 .
\]
\end{lemma}
\begin{proof}
Put $\vartheta(x)=\sum_{p\le x}\log p$. Since $Z_*$ is an integer and
$\log W_0=O_{L,B}(m\log m)=o(Z_*)$, it suffices to prove
\begin{equation}\label{fourthetacheck}
 \vartheta(4n)-\vartheta(n)\ge 2n\log 2-O(\sqrt n\log n).
\end{equation}
For $n\ge2$ put $j=\lceil n/2\rceil$. Every prime in $(j,n]$
divides $\binom{2j}{j}$, whence
$\vartheta(n)-\vartheta(j)\le 2j\log2$.
Iteration gives $\vartheta(n)\le2n\log2+O(\log n)$.
On the other hand,
\[
 \operatorname{ord}_p\binom{4n}{2n}
 =\sum_{k\ge1}\left(\left\lfloor\frac{4n}{p^k}\right\rfloor
                  -2\left\lfloor\frac{2n}{p^k}\right\rfloor\right).
\]
Each summand is zero or one. Thus
\[
 4n\log2-\log(4n+1)
 \le\log\binom{4n}{2n}
 \le\vartheta(4n)+O(\sqrt n\log n),
\]
since only primes $p\le2\sqrt n$ contribute beyond the first power,
each by at most $\log(4n)$. Subtracting the upper bound for $\vartheta(n)$ gives \eqref{fourthetacheck}.
Multiply the primes in increasing order until the product reaches $W_0$.
All these primes are unramified for large $m$.
\end{proof}\endgroup

Choose $N_0$ as in Lemma~\ref{auxmodulus}. The constant $m_1$ is
the integer attached to the field construction and need not be the
integer $m_0$ of Proposition~\ref{cluster}.

Since $q\le Z\le Z_*<Q$ for $Q\mid N_0$ prime,
$(q,N_0)=1$. The stopping rule depends on $Y$ and $Z_*$
but is independent of $q$ and $c$. We retain this same
squarefree product at both depths.
For $0\le n\le2m$ set
\begin{align*}
 e(n)&=\left\lceil\log_2(T^{c_0}q^{(n+1)/d})\right\rceil,\qquad
 v_1=\lceil T^{c_0}\rceil,\\
 Q(n)&=m_1N_0\,2^{e(n)}v_1,\qquad Q_*=Q(2m),\qquad
 v_i'=2^{e(2m)-e(n_i)} .
\end{align*}
Thus $Q(n_i)v_i'=Q_*$ and
\begin{align}
 \log Q(n)&\le\log N_0+(n+1)d^{-1}\log q+(2c_0+3)\ell,\label{logq}\\
 \log Q_*&=O_{L,B}(m\log m)\le m\ell^2 .\notag
\end{align}
The first inequality follows by rounding the two factors upwards by
at most a factor of two each and using $\log(4m_1)\le3\ell$
for large $m$.

Consequently $\sum_i R_i\log Q(n_i)+O(ka\ell^b)$
satisfies the upper bound for $U$ in \eqref{costs}.
The lower bounds $Q_*\ge(2Y)^{2m}(\beta T')^{c_H}$ and
$Q(n)\ge 2Y(\beta T')^{c_H}$ follow from $N_0\ge W_0$.
Also $Q(n)\ge\exp(\ell^b)$ eventually. This construction addresses
the size constraints. Existence of the arithmetic approximations with
these moduli is addressed separately.

\begin{proposition}[Choices common to the split primes]\label{commonq}
Fix $L$ and the exponents in the comparison, with $b\ge2$, $b'\ge39$.
For every fixed $B\ge A$ and all sufficiently large $m$ the data displayed below
can be used simultaneously for all $q\in\mathcal Q_L$ with
$m^{2A-1}\le q\le m^{2B}$ and all $c\in G$.
\[
 T,\ell,\eta,e_0,\tau,\beta,\mathcal G,\quad
 (Y,\mathfrak a,H_0,\mathcal S,(\mathfrak P,u_P)_{P\in\mathcal S}),
 \quad\mathcal B,N_0 .
\]

For the endpoints obtained by the two roundings in
Lemma~\ref{roundends} with a fixed law $\pi$, the quantities
\[
 \frac{E_\alpha}{j_0},\quad\frac{R_\alpha}{j_0},\quad
 r_\alpha,\quad n_i,\quad x\mapsto t_i(j_0x),\quad
 x\mapsto F_i(j_0x)\quad(x\ge1)
\]
are likewise independent of $q$ and $c$.
\end{proposition}
\begin{proof}
For the two roundings let $P$ denote the least power of two
at least $m^6$ and take the same probability law $\pi$,
independently of $q,c$. Here $P$ counts samples, whereas
the index in $(\mathfrak P,u_P)_{P\in\mathcal S}$ runs over
split primes. Since $b'\ge39$, we have $\eta\le m^{-40}$.
The choice of $D$ in Section~\ref{scales} gives
\[
 k=P^2<4m^{12}\le T,\qquad 2a/\beta=2m^{b+2}v\le T.
\]
For $p\in\mathcal P$ the rule of Section~\ref{cancel} gives
$s_i(p)=0$ or $\beta/T\le s_i(p)\le2ma/p\le2a$.
At the auxiliary primes the coefficient is $2a\ge\beta/T$.
Thus every positive coefficient belongs to $[\beta/T,\beta T]$.
Choose $D_1$ also at least $4B+4$. Then
\[
 \log Z\le\log Z_*\le\ell,\qquad
 dm\ell^2=dD_1^2m(\log m)^2\le T
\]
for all sufficiently large $m$. In the later application
we fix the exponents as in Section~\ref{powercheck} before
choosing $D_1$.

The lower bound on $D$ uses $B$ alone once the field and exponents
are fixed. Apply Proposition~\ref{cluster} once, with
$X=m^D$ and $\zeta=T^{-2c_*^2}$.

The upper bounds for $\log Y$
and $J\eta$ are $(a_0+1)D\log m$ and
$\log(8m^{b+2+2B})$. Thus one $D_1$ works in $\ell=D_1\log m$.
The stopping condition for $N_0$ uses only $W_0,Z_*$.
The bound $p\le Z$ applies to the first
set of places only. For $p\mid N_0$ we have, uniformly in $q$,
\[
 Z\le Z_*<p\le4Z_*,\qquad
 p^d\le T,\qquad
 \frac{pE_i}{R_i}\ge\frac{Z_*}{2bm}>3 .
\]
Consequently the lower endpoint of every cell between
$E_i$ and $R_i$ is at least $3R_i/p$. Moreover
\[
 \log N_0\le\log W_0+\log(4Z_*)\ll_{L,B}m\log m.
\]
Thus neither the local sum at these places nor the
estimate for their total weight requires $p\le4Z$.

For $p\in\mathcal P$ one has $p^d\le T$ and
$pE_i/R_i\ge p/(2bm)\ge16$.
For $Q\in\mathcal B$ one has $Q\ne q$,
$Q^d\le(4Z_*)^d\le T$ and $QE_i/R_i>3$.
The only total weight needed from the latter set is
$\sum_{Q\in\mathcal B}\log Q=\log N_0$.

For the second assertion divide the grid by $j_0=\beta\e^{h\eta}$.
Then
\[
 u_{h+l}/j_0=\e^{l\eta},\qquad
 (w,M,a)/j_0=(m^b,m^{b+1},m^{b+2}),\qquad
 J-h=\lceil\eta^{-1}\log(4m^{b+2})\rceil .
\]
Both unrounded endpoints divided by $j_0$ depend only on these
ratios, $\delta=m^{-40}$ and the quantiles of $\pi$. Rounding a
ratio $x$ upwards gives $\exp(\eta\lceil\eta^{-1}\log x\rceil)$.
Take $k_0=\lceil m^{b+2}\rceil$ and $y_0=1/(2k_0)$
in Proposition~\ref{sample}, as in the inner layers of
Proposition~\ref{arraysclose}. Indeed
$y_0\le1/(2m^b)\le j_0/(r_\alpha w)$.
The levels on
successive cells now use only $\e^{l\eta}/(r_\alpha m^b)$, and
$F_i(j_0x)=A_{\tau_{j+1}}(x/(r_\alpha m^b))$.
\end{proof}

The shift in $t_i(u)-t_i(vu)$, the factor $2^{e(n)}$ in $Q(n)$
and the choice of the places of Frobenius $c$ are made afterwards.

\paperpart{Heights and residue observations}\label{part:heights}

\section{The comparison of two heights}\label{heights}
\sectionopening{In this section, we deduce Input~\ref{global} from
Input~\ref{heightinput}. We keep the two approximations together.
Estimating them separately
would lose a logarithm in the local contribution. The height
inequalities are hypotheses in this deduction.}

\subsection{Places counted with multiplicity}
\sectionopening{In this subsection, we sum over residue embeddings with multiplicity to compute the contribution of the auxiliary primes to \eqref{globalineq}~(\S\ref{cancel}).}

At an unramified rational prime \(p\), consider the \(d\)
\(\mathbb F_p\)-algebra maps
\(\mathcal O_L/p\mathcal O_L\to\overline{\mathbb F}_p\).
Write \(\iota\) for their composites with reduction on
\(\mathcal O_L\), and put \(\omega_\iota=(\log p)/d\).
Take the following disjoint sets.
\[
 \mathcal P_1=\{\iota:p\in\mathcal P,\ \iota(c x)=\iota(x)^p
                  \text{ for all }x\in\mathcal O_L\},\qquad
 \mathcal P_2=\{\iota:p\in\mathcal B\}.
\]
In $\mathcal P_1$ omit ramified primes. For every function $g$,
\begin{equation}\label{overplaces}
 \sum_{\mathcal P_1}\omega_\iota g(p)=\sum_{\mathcal P}\lambda_p g(p),
 \qquad \sum_{\mathcal P_2}\omega_\iota=\log N_0 .
\end{equation}
For $p$ unramified, each $\mathfrak P\mid p$ contributes exactly
$f_p=[\mathcal O_L/\mathfrak P:\mathbb F_p]$ embeddings.
The condition on $c$ says $\Frob_{\mathfrak P}=c$. Thus
\[
 \sum_{\substack{\iota\in\mathcal P_1\\ \iota\text{ over }p}}
 \omega_\iota
 =\frac{f_p\log p}{d}\#\{\mathfrak P\mid p:\Frob_{\mathfrak P}=c\}
 =a_c(p)\log p\qquad(p\in\mathcal P).
\]
At $p\in\mathcal B$ all $d$ embeddings occur, giving $\log p$.

For $s\ge0$ denote by $L_i^A(p,s)$ the second positive sum in
\eqref{local} and by $L_i^B(p,s)$ the first. Write $s_{i,\iota}=s_i(p)$
on $\mathcal P_1$ and $s_{i,\iota}=a_2=2a$ on $\mathcal P_2$.
For $p\in\mathcal B$ we have $pE_i\ge3R_i$ and $a_2\ge R_i$.
Consequently all cells between $E_i$ and $R_i$ contribute at full height,
\begin{equation}\label{auxgain}
 L_i^A(p,a_2)=\frac{\eta}{\e^\eta-1}(R_i-E_i)
 \ge(1-\eta)(R_i-E_i),\qquad L_i^B(p,a_2)\ge0 .
\end{equation}
Here $1-\eta\le\e^{-\eta}$ and $1-\e^{-\eta}\le\eta$.
This is the source of the negative term in \eqref{globalineq}.

\subsection{Four independent digits in an integral basis}
\sectionopening{In this subsection, we use the moduli of Section~\ref{scales} to decompose each coordinate into four independent digits and identify those retained by the shorter modulus.}

Put $M_i=N_0\,2^{e(n_i)}$. In an integral basis of $\mathcal O_L$ take
$N$ independent copies of a uniform vector $X_i\in(\Z/Q_*\Z)^d$ for
each $i$, all jointly independent. In a single coordinate use canonical
representatives to write
\begin{equation}\label{digits}
 X_i=x_0+m_1\big(x_1+M_i(x_2+v_1 x_3)\big),\qquad
 0\le x_j<b_j',\quad (b_0',b_1',b_2',b_3')=(m_1,M_i,v_1,v_i').
\end{equation}
Successive Euclidean division gives a bijection, so the digits are
independent uniforms.

The shorter modulus retains $x_0,x_1,x_2$.
The two extra variables used for the comparison are $x_3$ and
$(x_2,x_0)$, coordinatewise. Their pair is equivalent to the record
$(x_2+v_1x_3,x_0)$, whose alphabet has size
\[
 |\mathcal D_i|=(m_1v_1v_i')^d,\qquad h_i=\log|\mathcal D_i|.
\]
Here and below we use $x_1$ also for the algebraic integer with these
middle coordinates. At $\mathcal P_1$ the observation is
$(\iota(x_1),x_2+v_1x_3,x_0)$, and at $\mathcal P_2$ it is
$(x_1\bmod N_0,x_2+v_1x_3,x_0)$ in integral coordinates.
In particular $\iota(x_1)$ need
not take only $p$ values. The eventual entropy contribution $\log p$ for this part
requires a separate estimate.

\subsection{The height functional}
\sectionopening{In this subsection, we define the height and the operations on filtrations used to compare the two estimates in Input~\ref{heightinput}.}

We describe the numerical data used in the argument. We work
with filtrations $y$ with real parameter $t$ and subobjects $y(t)$.
We divide the degree after restriction of scalars by $d$.
We also average these normalized
degrees over the $d$ Galois conjugates, as in
\eqref{hregular}. We write $\deg_L=-h_L$ for the
result throughout. The averaging preserves the local index
sum by reindexing its prime ideals.

The height and its modification are
\[
 H(y)=-\int_\R\deg_L y(t)\dd t,\qquad
 B_\nu(y)=\sum_\iota\omega_\iota b_\iota(y,\nu_\iota),\qquad
 H_\nu(y)=H(y)-B_\nu(y).
\]
For an intermediate flag $y$ of possibly nonzero mean
use $b_\iota(y,\nu_\iota)=b_\iota(y^\circ,\nu_\iota)$,
where $y^\circ$ translates the weights by minus their
mean. Indeed the two-flag law gives
\[
 d(y,z)^2=d(y^\circ,z^\circ)^2+
           (\operatorname{mean}(y)-\operatorname{mean}(z))^2,
 \qquad
 (y\boxplus z)^\circ=y^\circ\boxplus z^\circ .
\]

The ordinary height is unchanged since the two extreme
steps have degree zero. Thus rounding to a prescribed mesh
can be done before centering in the height estimates.
A rational approximation of range $R$ and height at most $B$ has
finitely many rational steps, mean zero, $y(-R)=\top$, $y(t)=\bot$
for $t>R$, and $H(y)\le B$. A distance tolerance allows a point within
the given distance of such an approximation. For a finite observation
$X$ write $[X]$ for the filtration attached to its partition into fibres.

In the metric cone put
\[
 |x|=\operatorname{dist}(x,0),\qquad
 (x,y)_0=\tfrac12(|x|^2+|y|^2-\operatorname{dist}(x,y)^2),\qquad
 x\boxplus y=2\operatorname{mid}(x,y).
\]
This last operation is used with explicit parentheses. No general
associativity or bilinearity is required.

\subsection{Numerical hypotheses extracted from the height argument}
\sectionopening{In this subsection, we deduce \eqref{globalineq}~(\S\ref{cancel}) from the two height estimates, keeping the coefficient of $\log q$ explicit.}

Fix $c_1\ge100$ larger than the fixed exponents for the two constructions.
Write
\[
 T_1=T^{20},\quad T_2=T^{20c_1+2},\quad N=\lceil T_1^{c_1}\rceil,
 \quad \rho=\lceil T_2^{10}\rceil,\quad
 \epsilon=m^{-2},\quad z=dm\ell^2 .
\]
Suppose $k,z\le T$ and $\beta$ is a sufficiently large fixed power
of $T$ relative to $c_1$. The comparison exponent $c_0$ in
Section~\ref{scales} may be increased after $c_1$ is fixed.

Let
\[
 s_\iota^*=\begin{cases}2ma/p&\iota\in\mathcal P_1,\\
                    2a&\iota\in\mathcal P_2,\end{cases}
 \qquad
 \mathcal M=\sum_{\iota\in\mathcal P_1\cup\mathcal P_2}
                   \omega_\iota s_\iota^* .
\]
Below, unrestricted sums over $\iota$ use this union. Let $\Phi_1$ be
the filtration of all $x_3$ digits and $\Phi_2$ that of all $(x_2,x_0)$
digits. Let $F_*$ be the filtration of the joint observation at
$\mathcal P_2$. At a place in $\mathcal P_1$ take the weighted sum
of the individual observation filtrations with coefficients $s_{i,\iota}$,
one for each copy. At a place in $\mathcal P_2$ take $a_2 F_*$.
The corresponding local images are denoted by $\nu_\iota$.

\begin{arithinput}[Height estimates]\label{heightinput}
For one and the same choice of the step functions in
Section~\ref{construction}, the moduli and the observations, suppose the
following estimates hold. Assume the two upper bounds \eqref{costs} for $U,V$. The global inequality will be deduced separately.
Let $C_0\in[1,\ell]$ be the field constant.
\begin{enumerate}
\item There are two approximations $y_A,y_B$ with
\begin{align}
 H_\nu(y_j)&\le N\left(U_j-\sum_\iota\omega_\iota\sum_i
                 L_i^j(p,s_{i,\iota})\right)+\mathcal E,\quad j=A,B,
 \label{debit}\\
 U_A&=U,\qquad U_B=V,\notag\\
 \mathcal E&\ll Nk\sum_\iota\omega_\iota
       (\beta/T_1+C_0\epsilon s_\iota^*\sqrt z)+\beta .\notag
\end{align}
\item The two digit filtrations satisfy the joint lower bound
\begin{equation}\label{lowerdigit}
 B_\nu(\Phi_1)+B_\nu(\Phi_2)\ge
   N\sum_\iota\omega_\iota\sum_i s_{i,\iota}h_i .
\end{equation}

The digit bijection identifies the
logarithms $h_i$ but by itself gives no inequality for $B_\nu$.
\item There is a point $Y_*=\widehat y\boxplus S$ such that
\begin{align}
 b_\iota(Y_*,\nu_\iota)
 &\le N\sum_i\left[s_{i,\iota}(\log p+h_i+3\eta)
       +400m\log(\beta T_2)E_i/p\right]+\beta/T_2
       &&(\iota\in\mathcal P_1),\label{cap}\\
 (Y_*,F_*)_0&\le N\sum_i h_i+kN/T_2,\qquad |Y_*|^2\le T_2^9.
 \label{pair}
\end{align}
Here $S$ is built from a random variable independent of the given
observations.
\item The following lower estimate is required for these points:
\begin{align}
 0\le{}& H_\nu(y_A)+H_\nu(y_B)-B_\nu(\Phi_1)-B_\nu(\Phi_2)
       +\sum_{\mathcal P_1}\omega_\iota b_\iota(Y_*,\nu_\iota)\notag\\
 &+\sum_{\mathcal P_2}\omega_\iota a_2
       \left((Y_*,F_*)_0+\frac{|Y_*|^2}{2\rho}\right)
       +\mathcal E',\label{lowerheight}\\
 \mathcal E'&\ll\beta+NC_0^2 k(\epsilon+T_1^{-1})\sqrt z\,\mathcal M .
 \notag
\end{align}
We derive this bound below by combining the approximation and lower estimates.
\end{enumerate}
\end{arithinput}

\begin{proposition}\label{combine}
Input~\ref{heightinput} implies \eqref{globalineq}.
\end{proposition}
\begin{proof}
Insert \eqref{debit}, \eqref{lowerdigit}, \eqref{cap} and \eqref{pair}
into \eqref{lowerheight}. The entire contribution of the $h_i$ is
\begin{align*}
 &-N\sum_\iota\omega_\iota\sum_i s_{i,\iota}h_i
 +N\sum_{\mathcal P_1}\omega_\iota\sum_i s_{i,\iota}h_i
 +Na_2\sum_{\mathcal P_2}\omega_\iota\sum_i h_i=0 .
\end{align*}

On $\mathcal P_1$ the remaining $s_{i,\iota}\log p$ combines with
$-L_i^A-L_i^B$ to give $-\mathcal L_i(p)$. On $\mathcal P_2$ use
\eqref{auxgain} and \eqref{overplaces}. After division by $N$ the total
error is bounded by a constant times
\begin{align*}
 &\frac{2\mathcal E+\mathcal E'}{N}
 +\sum_{p\in\mathcal P}\lambda_p
   \left(3k\eta\,\frac{2ma}p+
      400m\log(\beta T_2)\sum_i\frac{E_i}p+\frac{\beta}{NT_2}\right)\\
 &\hspace{10mm}+a_2\log N_0\left(\frac{k}{T_2}+\frac{T_2^9}{2N\rho}\right).
\end{align*}

By the Chebyshev bound, partial summation and $\lambda_p\le\log p$,
\[
 \sum_{\mathcal P}\lambda_p\ll Z,\qquad
 \sum_{\mathcal P}\frac{\lambda_p}{p}\ll1+\log Z\ll\ell .
\]
As $\log N_0\le m\ell^2$ and $\log(\beta T_2)\ll_{c_1}\ell$, $\mathcal M\ll ma\ell^2$, and
$\sum_\iota\omega_\iota\ll T$. Using $T_1=T^{20}$,
$z\le m\ell^3$ and $C_0\le\ell$, we obtain
\[
 \frac{2|\mathcal E|+|\mathcal E'|}{N}
 \ll k\beta\,\frac{T}{T_1}+\frac{\beta}{N}
     +ka\frac{\ell^{11/2}}{\sqrt m}.
\]
The other errors from the first set of places are
\[
 \ll ka\eta m\ell+ka\ell^2+\frac{\beta T}{NT_2},
\]
and those from the second set are
$\ll ka m\ell^2/T_2$, since $\rho\ge T_2^{10}$.
As $\beta\le a$ and $\ell^{7/2}=o(\sqrt m)$, all these
bounds together give $O_{L,B}(ka\ell^2)$.
\end{proof}

\proofstep{The coefficients before normalization}
For this calculation alone put
\[
 \begin{gathered}
 A_j=\sum_{\mathcal P_j}\omega_\iota\sum_i
       L_i^A(p,s_{i,\iota}),\qquad
 B_j=\sum_{\mathcal P_j}\omega_\iota\sum_i
       L_i^B(p,s_{i,\iota}),\qquad
 D_j=\sum_{\mathcal P_j}\omega_\iota\sum_i s_{i,\iota}h_i,\\
 C=\sum_{\mathcal P_1}\omega_\iota\sum_i s_{i,\iota}\log p,\qquad
 R=\sum_i R_i,\quad E=\sum_i E_i,\quad W_*=\sum_i R_i n_i .
 \end{gathered}
\]
These are per copy.

In the two upper bounds of \eqref{debit}
the two contributions are $N(A_1+A_2)$ and $N(B_1+B_2)$.
The lower bound \eqref{lowerdigit} subtracts at least
$N(D_1+D_2)$, whereas the two positive terms in
\eqref{lowerheight} contribute at most $N(C+D_1)$ and $ND_2$
apart from the errors. With $e_H$ the total error before
division by $N$, the resulting inequality is
\[
 N\big((A_1+B_1-C)+(A_2+B_2)\big)\le N(U+V)+e_H.
\]
Both $D_j$ have canceled exactly. By \eqref{local}, \eqref{overplaces} and
\eqref{auxgain},
\[
 A_1+B_1-C=\sum_{p\in\mathcal P}\lambda_p\sum_i\mathcal L_i(p),
 \qquad A_2+B_2\ge(1-\eta)(R-E)\log N_0.
\]

Let $P$ be the sum in \eqref{mainbound} restricted to
$\mathcal P$, $M_*=r_*\kappa a$ and $q_*=(\log q)/d$.
Write $e_P,e_U$ for upper errors in
\[
 M_*P\le A_1+B_1-C+e_P,\qquad
 U+V\le R\log N_0+(W_*+R)q_*+e_U,
\]
given by the proof of Proposition~\ref{globaltofinite}
and by \eqref{costs}. Since $W_*\le4M_*+a\Delta$ by
\eqref{profile3}, we obtain
\[
 \begin{split}
 M_*(P-4q_*)\le{}&
 \big(\eta R+(1-\eta)E\big)\log N_0
 +(a\Delta+R)q_*\\
 &+e_U+e_P+e_H/N .
 \end{split}
\]
Indeed $m\eta\le1$, $R\le2ka$, $mE\le bka$ and
$\log N_0\le m\ell^2$ bound the first term by
$(2+b)ka\ell^2$.

For $B',C'\ge0$ a bound $C'kaB'$ for the
whole right side gives
\[
 P\le4q_*+2C'B'\ell^b/m
\]
by $2M_*\ell^b\ge kam$. Here $e_P\ll ka\ell^{b+1}$, $e_U\ll ka\ell^b$ and
$e_H/N\ll ka\ell^2$. In particular one may use the looser
$B'=\ell^{b+6}$ in \eqref{globalineq} without changing the
coefficient $4/d$ of $\log q$.

\subsection{Derivation of the combined lower bound}
\sectionopening{In this subsection, we track the errors in adding rational approximations to obtain sufficient conditions for \eqref{lowerheight}.}

We specify sufficient estimates for \eqref{lowerheight}.
Put $\delta_0=T_2^{-20}$, let $r_\nu$ be the weighted sum of distances
of $\nu_\iota$ from their origins and suppose
\[
 r_\nu\le\sqrt{kNz}\,\mathcal M,\qquad
 E=4C_0(\epsilon+1/T_1)\sqrt{kN},\qquad E_0=T_2^{-5}\sqrt{kN}.
\]
Write $p_A,p_B$ for the points approximated by $y_A,y_B$ within $E$,
and suppose
\[
 \operatorname{dist}((p_A\boxplus(p_B\boxplus\Phi_1))\boxplus\Phi_2,
                    \widehat y)\le E_0 .
\]

The first estimate uses the following addition rule. Given a centered rational $x$ of range $R_x$
and a centered $u$ with a rational approximation of range $R_u$, height
at most $B_u$ and error $e_u$, there exists a centered rational $v'$ with
$R_{v'}\le2D$, $D=R_x+R_u+4$, satisfying
\begin{align*}
 \operatorname{dist}(v',x\boxplus u)&\le e_u+8\delta_0,\\
 H_\nu(v')&\le H_\nu(x)+B_u-B_\nu(u)+
 C_0D\log(2D/\delta_0)+(e_u+8\delta_0)r_\nu .
\end{align*}
Use the rule also for the empty set of places with the same $v'$.
Suppose both $y_j$ have range at most $R$ and height at most $B$,
and each $\Phi_j$ admits an approximation of range $R$, height $B_1$
or less and error at most $\delta_0$. Increase $R$ to at least one.

Apply the rule to $(y_B,\Phi_1)$, then to $(y_A,v'_1)$ with $v'_1$
the first output, then to $(v'_2,\Phi_2)$. In the middle step use
$e_u=0$, $B_u=H(v'_1)$, so $B_u-B_\nu(u)=H_\nu(v'_1)$.
The three values of $D$ are bounded by $2R+4,5R+12,11R+28$.
Thus the final range is at most $R'=22R+56$, and the height at most
$B'=2B+2B_1+100C_0R\log(100R/\delta_0)$. For the final point $y$,
\begin{align*}
 H_\nu(y)&\le H_\nu(y_A)+H_\nu(y_B)-B_\nu(\Phi_1)-B_\nu(\Phi_2)\\
 &\qquad+2B_1+100C_0R\log(100R/\delta_0)+30\delta_0r_\nu,\\
 \operatorname{dist}(y,\widehat y)&\le 2E+30\delta_0+E_0 .
\end{align*}
The distance assertion uses the one-variable Lipschitz bound for
$\boxplus$ obtained from midpoint convexity of distance and the
factor two in the definition.

Second, we need the inequality
\begin{align*}
 0\le{}&H_\nu(y)+B_2+\sum_{\mathcal P_1}\omega_\iota b_\iota(Y_*,\nu_\iota)
 +\sum_{\mathcal P_2}\omega_\iota a_2
 \left((Y_*,F_*)_0+\frac{|Y_*|^2}{2\rho}\right)\\
 &+100C_0^3R'\log^2\!\left(\frac{100C_0R'(B'+B_2+3)}{\delta_0}\right)
 +10C_0(2E+31\delta_0+E_0)r_\nu .
\end{align*}
Here $B_2$ bounds the height of the approximation to $\rho F_*$.
This estimate has additional geometric hypotheses on the filtrations.
We use it only for the specified family.

To check the error, take $R$ at most the maximum of
$(Nm^{b'}T_1)^{c_1}$ and $T_2^{c_1+110}$, with
$B_1,B_2\le(NT_2)^{c_1+2}$, $B\le N\mathcal G+R+\beta T_2^{c_1}$.
In this use of the independent perturbation, take $R$ also to bound
the ranges of the approximants to $S$ and $\rho F_*$, and $B$ also
to bound the ordinary height of the approximant to $S$. The respective
range bounds $O(T_2^7)$ and $3T_2^{14}$ and the height bound
$\mathcal G$ in Section~\ref{finalsizes} permit these choices.
The two approximation errors are at most $\delta_0$.

These are polynomial sizes, with $\log(B'+B_2+3)=O(\log T)$.
We can take $c_0$ so large that $R,B_1,B_2\le T^{c_0/2}$,
then $\beta\ge T^{c_0}$ absorbs all terms independent of $r_\nu$ in
the two error expressions. The others satisfy
\[
 (30\delta_0+10C_0(2E+31\delta_0+E_0))r_\nu
 \ll NC_0^2 k(\epsilon+1/T_1)\sqrt z\,\mathcal M .
\]
Substitution proves \eqref{lowerheight} under these hypotheses.

\section{Local pairings and the lower estimate}\label{geometry}
\sectionopening{In this section, we give the geometry needed for the preceding deductions. Throughout
this section the existence of the filtered spaces with the stated
properties is an input. In particular ordinary vector space addition
cannot be substituted for the midpoint operation.
Lemma~\ref{twice} explains the two applications of \eqref{boxheight}.}

\subsection{Filtrations and rays}
\sectionopening{In this subsection, we express the pairing with a ray as a limit of squared distance differences and estimate the change in the pairing when $\rho u$ is added to $x$ in \eqref{rhodiff}.}

For a lattice of rank one with rank function $\operatorname{rk}$,
a filtration $y$ is decreasing and satisfies
\[
 y(t)=\bigwedge_{s<t}y(s),\qquad
 \bigvee_t y(t)=\top,\qquad\bigwedge_t y(t)=\bot,
 \qquad \int_\R |t|\left|\operatorname{rk}y(t)-\mathbf1_{t\le0}\right|\dd t<\infty .
\]
Here rank one means $\operatorname{rk}(\top)=1$. The ranks of proper
subobjects may be real numbers between zero and one. Its mean is the
integral of $\operatorname{rk}y(t)-\mathbf1_{t\le0}$.

For a centered point $x$, let $\gamma_x(t)$ be the local image of $tx$
and $o=\gamma_x(0)$. Suppress the place in the following formulas.
We use the convention
\begin{equation}\label{buse}
 b(x,n)=\lim_{t\to\infty}
 \frac{\operatorname{dist}(o,\gamma_x(t))^2-
       \operatorname{dist}(n,\gamma_x(t))^2}{2t}.
\end{equation}
The sign gives a positive
value when $n$ lies on the forward ray.

Assume the local space is CAT$(0)$, the ray has speed $|x|$, and
the map $\jmath(x)=\gamma_x(1)$ is distance nonincreasing on centered
points. We use the cone identities
\[
 |x\boxplus u|^2=|x|^2+|u|^2+2(x,u)_0,\qquad
 (x,tu)_0=t(x,u)_0\quad(t\ge0).
\]
\begin{lemma}\label{pairlemma}
For centered $x,u$ one has
\[
 (x,u)_0\le b(x,\jmath(u)),\qquad
 |b(x,n)|\le |x|\operatorname{dist}(o,n).
\]
For $a\ge0$ and $\rho>0$ one has
\begin{align}
 b(x\boxplus\rho u,\jmath(au))-b(\rho u,\jmath(au))
 &\le a\left((x,u)_0+\frac{|x|^2}{2\rho}\right).\label{rhodiff}
\end{align}
\end{lemma}
\begin{proof}
Put $r=\operatorname{dist}(o,n)$.

For $0<t<T$ and $\lambda=t/T$ the CAT$(0)$ inequality gives
\[
 d(n,\gamma_x(t))^2\le
 (1-\lambda)r^2+\lambda d(n,\gamma_x(T))^2
 -\lambda(1-\lambda)T^2|x|^2 .
\]
Rearranging, we obtain
\[
 \frac{t^2|x|^2+r^2-\operatorname{dist}(n,\gamma_x(t))^2}{2t}
 \ge
 \frac{T^2|x|^2+r^2-\operatorname{dist}(n,\gamma_x(T))^2}{2T}.
\]
The triangle inequalities bound both sides in absolute value by $r|x|$.
Thus the limit exists and agrees with \eqref{buse}. For $n=\jmath(u)$
and every $t>0$, nonexpansion gives
\[
 \operatorname{dist}(\jmath(u),\gamma_x(t))^2\le
 \operatorname{dist}(u,tx)^2=|u|^2+t^2|x|^2-2t(x,u)_0 .
\]

Hence the decreasing quotient stays above $(x,u)_0$. Passing to
the limit and using the upper bound at $t=1$ yields
\begin{equation}\label{metricbound}
 (x,u)_0\le b(x,\jmath(u))\le
 \tfrac12\big(|x|^2+|u|^2-\operatorname{dist}(\jmath(x),\jmath(u))^2\big).
\end{equation}
On the same ray
$b(\rho u,\jmath(au))=a\rho|u|^2$. The estimate
\[
 |x\boxplus\rho u|\,|u|
 \le\frac{|x\boxplus\rho u|^2}{2\rho}+\frac{\rho|u|^2}{2}
 =\rho|u|^2+(x,u)_0+\frac{|x|^2}{2\rho}
\]
proves \eqref{rhodiff}.
\end{proof}

\subsection{Entropy of the retained digits}
\sectionopening{In this subsection, we compute the entropies of the independent digits in \eqref{digits}~(\S\ref{heights}) to obtain the contribution to \eqref{lowerdigit}.}

The two additional properties of the observation map needed here are
as follows. Write $\mathsf H(X)=-\sum_x\Pr(X=x)\log\Pr(X=x)$,
with $0\log0=0$.
\begin{enumerate}
\item The points $[X]$ are centered. If $A$ is a function of $X$,
then $([A],[X])_0=\mathsf H(A)$.
\item For independent $X_j$ and $A_j$ functions of the respective
$X_j$, the joint point $[(A_j)_j]$ is the sum of $[A_j]$ in the
independent factors, and the metric on these factors is the
square root of the sum of squared distances.
\end{enumerate}
Write $\boxplus_j$ for the finite sum on these factors.

\begin{lemma}\label{digitsproof}
Under the two observation properties and Lemma~\ref{pairlemma},
\eqref{lowerdigit} holds. Also $r_\nu\le\sqrt{kNz}\,\mathcal M$.
\end{lemma}
\begin{proof}
At each place let $X_j'$ denote the actual observation of copy $j$
in \eqref{digits}, and $s_j$ its coefficient. Independence is preserved
because each observation depends on just one input vector. For any
$A_j$ read from $X_j'$,
\[
 b\left([(A_j)_j],\jmath\left(\mathop{\boxplus}_j s_j[X_j']\right)\right)
 \ge\left([(A_j)_j],\mathop{\boxplus}_j s_j[X_j']\right)_0
 =\sum_j s_j\mathsf H(A_j).
\]

The equality follows by expanding the three squared distances.
At $\mathcal P_2$ all $s_j=a_2$ so the sum inside $\jmath$ is $a_2 F_*$.
Both $x_3$ and $(x_2,x_0)$ can be read from $X_j'$ by division with
remainder. Their entropies are $d\log v_i'$ and $d\log(v_1m_1)$.
Add the two inequalities, sum over $N$ copies and multiply by
$\omega_\iota$. This proves \eqref{lowerdigit}.

Finally $\mathsf H(X_j')\le d\log Q_*\le z$, since $X_j'$ is a
function of the full input. The squared distance to the origin of the
local point is
$\sum_j s_j^2\mathsf H(X_j')\le kNz(s_\iota^*)^2$.
Take square roots before summing in $\iota$.
\end{proof}

\subsection{Eliminating the intermediate height}
\sectionopening{In this subsection, we apply \eqref{boxheight} twice to eliminate the height of the intermediate sum.}

A filtration of mesh $\delta$ is constant on each
$((j-1)\delta,j\delta]$, $j\in\Z$. One of the hypotheses on the
degree says that for finite rational
filtrations of mesh $\delta$ and range at most $R$, $0<\delta\le R$,
\begin{equation}\label{boxheight}
 H_\nu(x\boxplus y)\le H_\nu(x)+H_\nu(y)+C_0R\log(2R/\delta).
\end{equation}
This is the case of \eqref{jointbox} with empty additional set of primes. We also use
preservation of the mesh under $\boxplus$, addition of range bounds
and means, and invariance of $H_\nu$ under centering.
Write $B_j$ temporarily for the part of $B_\nu$ over $\mathcal P_j$.

\begin{lemma}\label{twice}
Let $S_1,y_1,f_1,S_1\boxplus y_1$ be admissible for \eqref{boxheight}.
Suppose $H(S_1)-M'\le H((S_1\boxplus y_1)\boxplus f_1)$. Then
\begin{align*}
 0\le{}& M'+2C_0R\log(2R/\delta)-B_\nu(S_1)+H_\nu(y_1)\\
 &+B_1(S_1\boxplus y_1)+H(f_1)-B_2(f_1)
   +B_2((S_1\boxplus y_1)\boxplus f_1).
\end{align*}
\end{lemma}
\begin{proof}
For $u=S_1\boxplus y_1$, apply \eqref{boxheight} first with all places,
then with $\nu$ restricted to $\mathcal P_2$. With $D=C_0R\log(2R/\delta)$,
\begin{align*}
 H(u)-B_1(u)-B_2(u)&\le H(S_1)-B_\nu(S_1)+H_\nu(y_1)+D,\\
 H(u\boxplus f_1)-B_2(u\boxplus f_1)&\le H(u)-B_2(u)+H(f_1)-B_2(f_1)+D .
\end{align*}
Adding eliminates $H(u)-B_2(u)$. Use the assumed lower bound.
\end{proof}

\subsection{Rounding and the addition rule}
\sectionopening{In this subsection, we round the jumps of a filtration to a common mesh and bound the change in the height comparison \eqref{boxheight}.}

Assume the metric on a fixed flag is the weighted Euclidean metric of
its jump parameters, with weights the rank drops, and that degree
vanishes at $\top,\bot$. Given a finite rational filtration $x$ of range
$R$, take $0<\delta\le1$. For $\theta\in[0,\delta)$ set
\[
 x_\theta(t)=x(\delta\lceil t/\delta\rceil-\theta).
\]

\additionalresult
\begin{lemma}[Rounding without height increase]\label{heightmeshrule}
There exists $\theta\in[0,\delta)$ such that $x_\theta$ has
mesh $\delta$, range at most $R+2\delta$ and
\[
 H(x_\theta)\le H(x),\qquad
 |\operatorname{mean}(x_\theta)-\operatorname{mean}(x)|
 \le\operatorname{dist}(x_\theta,x)\le2\delta .
\]
\end{lemma}
\begin{proof}
A jump at $a$ moves to $\delta\lfloor(a+\theta)/\delta\rfloor$.
Writing $w_a$ for its rank drop gives
\[
 |\operatorname{mean}(x_\theta)-\operatorname{mean}(x)|^2
 \le \operatorname{dist}(x_\theta,x)^2
 \le\delta^2\sum_a w_a=\delta^2
\]
by Cauchy--Schwarz. Each jump moves by at most $\delta$, giving
the range bound. Since the two extreme steps have degree zero,
the following sum has only finitely many nonzero terms.
\[
 \delta^{-1}\int_0^\delta H(x_\theta)\dd\theta
 =-\sum_{j\in\Z}\int_0^\delta\deg_L x(j\delta-\theta)\dd\theta=H(x).
\]
Hence $H(x_\theta)\le H(x)$ for some $\theta$.
\end{proof}\endgroup

For later use, if $J$ is a subset of the places then
\begin{equation}\label{lipschitz}
 |B_J(x)-B_J(y)|\le r_{\nu,J}\operatorname{dist}(x,y),\quad
 r_{\nu,J}=\sum_{\iota\in J}\omega_\iota\operatorname{dist}(\nu_\iota,o).
\end{equation}
Indeed in a CAT$(0)$ space the absolute value of
\[
 d(a,d')^2+d(b,c')^2-d(a,c')^2-d(b,d')^2
\]
is bounded by $2d(a,b)d(c',d')$. This is the Cauchy--Schwarz
inequality of Berg and Nikolaev~\cite{berg}. We recall the proof.
The two midpoint
inequalities for the midpoints of the diagonals first bound the sum of
the squares of the diagonals of a quadrilateral by the sum of the
squares of its sides.

Thus the displayed absolute value is bounded by
$d(a,b)^2+d(c',d')^2$, using both orders of $c',d'$.
Subdivide $[a,b]$ into $m'$ equal pieces and $[c',d']$ into $n'$.
Telescoping over the rectangles gives the bound
$(n'/m')d(a,b)^2+(m'/n')d(c',d')^2$.
Optimize over positive rational ratios. Apply this inequality to the
two rays at time $t$ and to $o,\nu_\iota$, divide by $2t$, and take
the limit. We use that centering is distance nonincreasing.

For the addition rule apply Lemma~\ref{heightmeshrule}
to $x$ and the rational approximation to $u$ separately.
Write $a',b'$ for the rounded flags of common mesh $\delta_0$.
Their sum has range at most $D$. Let $v'$ be its centering.
Then $R_{v'}\le 2D$. Since $x\boxplus u$ is centered and
centering is nonexpanding,
\[
 \operatorname{dist}(v',x\boxplus u)
 \le \operatorname{dist}(a'\boxplus b',x\boxplus u)
 \le 2\delta_0+e_u+2\delta_0\le e_u+8\delta_0.
\]
Apply \eqref{boxheight} to $a',b'$, using
\[
 H_\nu(a')\le H_\nu(x)+2\delta_0 r_\nu,\qquad
 H_\nu(b')\le B_u-B_\nu(u)+(e_u+2\delta_0)r_\nu .
\]
This proves the stated rule, including the claim for the empty set.

\subsection{Projection away from an independent observation}
\sectionopening{In this subsection, we use independence to control the pairing errors introduced by replacing the point in Lemma~\ref{twice} by an approximation.}

We state explicitly the input needed to use Lemma~\ref{twice} when
$y$ approximates $\widehat y$ within $E'$.
In this paragraph let $R,B$ be the common range and height bounds for
$y$ and the approximation to $S$. Let the approximation to $\rho F_*$
have range $R$ and height bound $B_f$. Let the latter two errors be at most
$\xi\le1$, $\xi>0$. Take $C_0\ge100$, $R\ge1$, $B,B_f\ge0$ and set
\[
 \delta=\frac{\xi}{10(B+B_f+3)},\quad R_0=2C_0R+4,\quad R_1=2R_0+2 .
\]

For a group of coordinate symmetries let $\Pi$ denote metric projection
to the fixed point set. This set is closed and convex by uniqueness
of geodesics and contains the origin. In a complete CAT$(0)$ space
the projection exists and is nonexpanding
\cite[Proposition~II.2.4]{bridson}. A filtration supported on a finite set of
coordinates is fixed by changes to the other coordinates.
\begin{enumerate}
\item After relabelling the independent observations on disjoint
coordinates, the approximants to $\widehat y,\rho F_*$ can be given
support disjoint from the approximant to $S$. Relabellings preserving
the observations preserve the relevant heights and local pairings.

The projections of $\widehat y,\rho F_*$ are zero.
\item For a rational approximation $u$ of range $R$ and height bound
$B_u$, there is a rational $u_1$ of mesh $\delta$ and range $C_0R+2$
using additional coordinates outside any specified finite set, with
\begin{align*}
 |\Pi u_1|&\le3\delta,\qquad
 \operatorname{dist}(u_1,u)\le C_0|\Pi u|+3\delta,\\
 H_\nu(u_1)&\le H_\nu(u)+C_0R\log(2R/\delta)
                       +(C_0|\Pi u|+3\delta)r_\nu .
\end{align*}

This includes the same inequality for ordinary height. The $3\delta$
accounts for a perturbation of size $\delta$ followed by rounding.
\item For the rounded approximation $S_0$ to $S$ there is $S_1$
of mesh $\delta$, range $R_0+1$, within $\xi$ of $S_0$, with support
disjoint from that of the first two approximants. For every rational
$x$ on their coordinates of mesh $\delta$, range $R_0$ and
$|\Pi x|\le\xi/(B+3)$,
\[
 H(S_1)\le H(S_1\boxplus x)+C_0+C_0R_0\log^2(2R_0/\delta).
\]
\end{enumerate}
Here $\Pi$ refers to the full group of finite coordinate
permutations on uniform refinements as in \eqref{projcoord},
including the constant direction before centering. By
\eqref{projcoord} and \eqref{mixedsupport},
\[
 \Pi(y_1\boxplus f_1)=\Pi y_1+\Pi f_1,\qquad
 (S_1\boxplus y_1)\boxplus f_1=S_1\boxplus(y_1\boxplus f_1).
\]
The two corrected flags may have overlapping supports. Choose the
support to be avoided by $S_1$ after making both corrections.
The assumptions on $\Pi$ and support are substantive. In particular
the last height inequality does not follow from \eqref{boxheight},
which has the other direction.

Apply the second property to $y$ and to the approximation to $\rho F_*$
to obtain $y_1,f_1$. The two original projection norms are at most
$E',\xi$ by nonexpansiveness of projection. Then
\begin{align*}
 \operatorname{dist}(y_1,\widehat y)&\le (C_0+1)E'+3\delta,\\
 \operatorname{dist}(f_1,\rho F_*)&\le(C_0+1)\xi+3\delta,\qquad
 \operatorname{dist}(S_1,S)\le2\xi+2\delta .
\end{align*}
In the third property take $x=y_1\boxplus f_1$, permissible since
$6\delta\le\xi/(B+3)$. Use Lemma~\ref{twice} with range $R_1$ and
$M'=C_0+C_0R_0\log^2(2R_0/\delta)$.

Write $\nu_\iota=\jmath_\iota(t_\iota)$, where $t_\iota$
is the sum, with the specified nonnegative coefficients, of
the centered observation flags before reduction. For each such
flag $X$, extension from the rational model fixes $X$ under
$\Gal(L/\Q)$. This group is transitive on the invariant atoms
$A_j$ of Lemma~\ref{invdecomp}. Hence $(X,e_{A_j})_0$ is
independent of $j$ and
\[
 \sum_j(X,e_{A_j})_0=\operatorname{mean}(X)=0 .
\]
By \eqref{projcoord} we have $\Pi X=0$ and $\Pi t_\iota=0$.
The input blocks for $S$ and $t_\iota$ are disjoint. Therefore
Lemma~\ref{pairlemma} and \eqref{exactdisjoint} give
\[
 b_\iota(S,\nu_\iota)\ge(S,t_\iota)_0
       =(\Pi S,\Pi t_\iota)_0=0 .
\]
By \eqref{lipschitz} we may replace $S_1$ by
$S$, $S_1\boxplus y_1$ by $Y_*$ and $f_1$ by $\rho F_*$ in the local
terms. For the last two terms supported on $\mathcal P_2$, apply
\eqref{rhodiff}. We obtain
\begin{align*}
 0\le{}&H_\nu(y)+B_f+B_1(Y_*)+
 \sum_{\mathcal P_2}\omega_\iota a_2
       \left((Y_*,F_*)_0+\frac{|Y_*|^2}{2\rho}\right)\\
 &+O\left(C_0^3 R\log^2\!\left(\frac{100C_0R(B+B_f+3)}{\xi}\right)
               +C_0(E'+\xi)r_\nu\right).
\end{align*}
Indeed the height errors are bounded by
$M'+2C_0R_1\log(2R_1/\delta)+2C_0R\log(2R/\delta)$.

Put $d_y=(C_0+1)E'+3\delta$,
$d_f=(C_0+1)\xi+3\delta$ and $d_S=2\xi+2\delta$.
The term $-B_\nu(S_1)$ contributes at most $d_S r_\nu$,
and the first-set term at most $(d_S+d_y)r_{\nu,\mathcal P_1}$.
For the second-set difference the error is at most
$(d_S+d_y+2d_f)r_{\nu,\mathcal P_2}$ before \eqref{rhodiff}.
Including the correction to $y$, the total is bounded by
\[
 (2(d_S+d_y+d_f)+C_0E'+3\delta)r_\nu
 \le10C_0(E'+\xi)r_\nu .
\]
Here $\delta\le\xi/30$ and $C_0\ge100$.
Write $L_0=\log(100C_0R(B+B_f+3)/\xi)$. Then
$R_0\le3C_0R$, $R_1\le5C_0R$, so every logarithm in the
ordinary height error is at most $L_0$, with $L_0\ge1$.
Hence
\[
 M'+2C_0R_1\log(2R_1/\delta)+2C_0R\log(2R/\delta)
 \le100 C_0^3 R L_0^2 .
\]
Now take $(R,B,B_f)=(R',B',B_2)$ from the preceding addition
argument, $E'=2E+30\delta_0+E_0$ and $\xi=\delta_0$.
Here $B_2$ denotes the height bound used before Lemma~\ref{twice}.

\section{The entropy contribution of observing a residue}\label{rescost}
\sectionopening{Fix $\iota\in\mathcal P_1$ and write $f=\operatorname{ord}(c)$.
The residue field has $p^f$ elements. An entropy bound alone would
allow $f\log p$ in \eqref{cap}~(\S\ref{heights}). We reduce this bound by
$(f-1)\log p$ up to a grid error. We separate the metric argument
from the construction of the points.}

\subsection{Moving an observation by an isometry}
\sectionopening{In this subsection, we compare the pairings of one observation with a point and its isometric image in the cone of Section~\ref{geometry}.}

In a CAT$(0)$ metric cone as in Section~\ref{geometry}, suppress the
subscript on the pairing. For arbitrary points,
\begin{equation}\label{super}
 (a,x\boxplus y)\ge(a,x)+(a,y),\qquad
 |(a,x)-(a,y)|\le |a|\,\operatorname{dist}(x,y).
\end{equation}
Indeed apply the midpoint inequality with test point $a$ and endpoints
$x,y$. The squared norm of their midpoint is
$(|x|^2+|y|^2)/2-\operatorname{dist}(x,y)^2/4$ by the cone identity.
Cancel these terms and use homogeneity. The second inequality follows
from the quadrilateral estimate used in \eqref{lipschitz}.
Also $(x,x\boxplus y)=|x|^2+(x,y)$ by the distance from $x$ to the
midpoint.

\Needspace{6\baselineskip}
\begin{lemma}\label{move}
Let $g$ be an isometry fixing $0,F$ and preserving $\boxplus$. Suppose
\begin{align*}
 P&=(y\boxplus u)\boxplus F=(y\boxplus F)\boxplus u
       =y\boxplus(u\boxplus F),\\
 (F,y)&=(F,u)=(F,y\boxplus u)=0,\qquad
 (u,y\boxplus F)=(u,y).
\end{align*}
Suppose $g$ moves $y\boxplus F$ and $u\boxplus F$ by at most $\xi$ each,
and $(y,u)\le(u,gy)+e$. Then
\begin{equation}\label{moved}
 \operatorname{dist}(P,gP)^2\le 2e+2\xi(|P|+|u|).
\end{equation}

Suppose also that $a,D,C,Z$ satisfy
\begin{align*}
 D\boxplus C&=F,\qquad
 \operatorname{dist}(ga\boxplus Z,D\boxplus Z)\le\delta,\qquad
 (P,D\boxplus Z)=(P,D)+(P,Z),\\
 (F,a)&\ge0,\qquad(y,C),(u,C)\ge0,\qquad
 (F,C)\ge |F|^2-K,\qquad (u,a)\ge V_0 .
\end{align*}
Then
\begin{equation}\label{moveineq}
 (y,a)\le K-V_0+|a|\sqrt{2e+2\xi(|P|+|u|)}+\delta |P|.
\end{equation}
\end{lemma}
\begin{proof}
The compatibility identities give
\[
 |P|^2=|y|^2+|F|^2+|u|^2+2(y,u),\qquad
 (P,y\boxplus F)=|y|^2+|F|^2+(y,u).
\]

Apply \eqref{super} twice, first to $P$, then to $gP$ with the other
parenthesization. This gives
\begin{align*}
 (gP,P)&\ge (gP,y\boxplus F)+(gP,u)\\
 &\ge (P,y\boxplus F)-\xi |P|+(u,gy)+(u,g(u\boxplus F))\\
 &\ge |P|^2-e-\xi(|P|+|u|).
\end{align*}
This proves \eqref{moved}. Next
\begin{align*}
 (y,a)+V_0&\le (P,a)=(gP,ga)
 \le(P,ga)+|a|\operatorname{dist}(P,gP),\\
 (P,ga)+(P,Z)&\le(P,ga\boxplus Z)
 \le (P,D)+(P,Z)+\delta |P|,\\
 (P,D)&\le(P,F)-(P,C)\le |F|^2-(F,C)\le K .
\end{align*}
In the last line $(P,F)=|F|^2$ and
$(P,C)\ge(y,C)+(u,C)+(F,C)$. Cancellation proves \eqref{moveineq}.
\end{proof}

The term $V_0$ comes from a second point $u$ whose pairing with the
\emph{same} observation is large. Both pairings must share the upper
bound $K$. In particular a bound on $(y,u)$ alone would not suffice.

\subsection{Auxiliary coordinates and the compensating interval}
\sectionopening{In this subsection, we choose an interval of auxiliary coordinates whose logarithmic length compensates for the excess $(f-1)\log p$ in the estimate leading to \eqref{cap}~(\S\ref{heights}).}

Put $\mathcal T=T_2$, $T_3=\mathcal T^{30}$ and $n=2m$. We take
$\beta\ge\mathcal T^{39}$ and increase $c_0$ if necessary before choosing
the powers in Section~\ref{scales}. Index the $kN\le\mathcal T$ copies
by $\alpha=(i,\lambda)$, $1\le\lambda\le N$. Set $E_i=u_{I_i}$ and
write the two heights of cell $l$ as
\[
 A_i(l)=\mathbf1_{E_i\le u_l<R_i},\qquad
 B_i(l)=\mathbf1_{u_l<E_i}\big(t_i(u_{l+1})-t_i(vu_{l+1})\big).
\]
Thus $0\le B_i\le n$. A height $b$ on this cell means the indicator
of $0\le r<b$, $u_l<\mu\le u_{l+1}$, with $r\in\Z_{\ge0}$.
The original coordinate has at $\sigma\in G$ the height
\[
 \mathbf1_{\sigma=1}A_i(l)+\mathbf1_{\sigma=c}B_i(l).
\]
For $c=1$ both summands
belong to the same coordinate.

For each pair $(\iota,\alpha)$ adjoin $2n+1$ independent vectors,
independent also of the original vectors. Denote position zero by the
original middle vector $x_1$, common to all $\iota$ for this copy.
At position $j\ge1$ take a uniform vector in $d$ coordinates modulo
\[
 D_p^{n+3}\left\lfloor\frac{M_i}{D_p^{n+3+j}}\right\rfloor,\qquad
 D_p=p^{\min\{a\ge0:p^a\ge(\beta\mathcal T)^3\}} .
\]
These are positive since $D_p<p(\beta\mathcal T)^3$ and $N_0$ may
be taken larger than $D_p^{3n+4}$ by the choice of $c_*$.
Extend the grid by $\lceil\eta^{-1}\log\mathcal T\rceil$ cells.

For $c=1$ all new weight functions are zero. Otherwise put
\[
 L_i=\max(0,I_i-\lfloor\eta^{-1}\log(p/4)\rfloor)
\]
and replace $A_i,B_i$ at position $j$ by
\begin{align*}
 A_{i,j}(l)&=\mathbf1_{j\le n}A_i(l),\\
 B_{i,j}(l)&=
 \begin{cases}
 (B_i(l)-j)_+&j\le n,\ l<L_i,\\
 B_i(l)&j\le n,\ l\ge L_i,\\
 0&j>n,\ l<L_i,\\
 (B_i(l)-(j-n-1))_+&j>n,\ l\ge L_i .
 \end{cases}
\end{align*}
The last weight function
vanishes. In each of the first $n$ transitions only the $c$ component
can change, by at most one layer, on cells contained in
$[\beta,5E_i/p]$. Indeed if $L_i>0$ then
$u_{L_i}\le 4\e^\eta E_i/p$. The other useful inequality is
$u_{L_i}\ge4E_i/p$, also valid for $L_i=0$.

To compensate for the residue degree, put $Q=p^{f-1}$ and $b_Q=\lfloor\eta^{-1}\log Q\rfloor$.
Use just the single layer $r=0$ on cells
\[
 I_i+1\le l<I_i+b_Q-1 .
\]
The enlarged grid contains them since $Q\le T$.
The layer lies in $E_i\e^\eta<\mu\le E_i Q\e^{-\eta}$.
Its logarithmic mass is
\begin{equation}\label{save}
 m_i'=\int\mathbf1_{\text{layer}}(0,\mu)\frac{\dd\mu}{\mu}
 =\eta(b_Q-2)_+\ge(f-1)\log p-3\eta .
\end{equation}
Indeed $0\le\log Q-\eta b_Q<\eta$, and deleting the two
end cells removes at most $2\eta$. Thus
\[
 f\log p-m_i'\le\log p+3\eta,\qquad f=1\ \Longrightarrow\ m_i'=0.
\]

\subsection{From the metric estimate to the local bound}
\sectionopening{In this subsection, we combine Lemma~\ref{move} with the length estimate \eqref{save} to reduce the local bound to comparisons of successive observations.}

Let $\mathcal Y=Y\boxplus S$ denote the sum formed from the middle
vectors and the auxiliary vectors with the indicated weight functions. Write
$V$ here for the record of all extra digits in \eqref{digits}, so
$Y_*=\mathcal Y\boxplus[V]$. Fix $\iota$ and write $s_\alpha=s_{i,\iota}$.
At this place let $\pi$ assign to each copy one of its positions.
With $X_{\alpha,j}$ the vector in position $j$, put
\[
 \mathcal F(\pi)= b_\iota\left(\mathcal Y,
  \jmath_\iota\left(\mathop{\boxplus}_\alpha
       s_\alpha [\iota(X_{\alpha,\pi(\alpha)})]\right)\right).
\]

The vectors are read in the fixed integral basis. Denote the constant
choice by $\boldsymbol j$. At the terminal choice $\pi_*=\boldsymbol n$
if $c\ne1$ and $\pi_*=\boldsymbol 0$ otherwise, let $y$ be the
reduction of $\mathcal Y$ to the residue cone and $A_\alpha$ the
residue observation filtrations in that cone. Put $s_*=\max_\alpha s_\alpha$. Set $t_\alpha=s_\alpha/s_*$
if $s_*>0$ and $t_\alpha=0$ otherwise. In both cases write
$a'=\boxplus_\alpha t_\alpha A_\alpha$, so that
$s_*a'=\boxplus_\alpha s_\alpha A_\alpha$.

\begin{proposition}\label{transfers}
The following sufficient conditions imply \eqref{cap}.
\begin{enumerate}
\item Removing the extra digits and comparing with the residue cone
give, respectively,
\begin{align}
 b_\iota(Y_*,\nu_\iota)&\le \mathcal F(\boldsymbol 0)+
       \sum_{\alpha=(i,\lambda)}s_\alpha h_i,\label{remove}\\
 \mathcal F(\pi_*)&\le s_*(y,a')_0+2\mathcal T^3 .\label{reducecone}
\end{align}
\item If $c\ne1$ and $\pi'$ advances one copy $\alpha=(i,\lambda)$
from $j$ to $j+1$, $0\le j<n$, then
\begin{equation}\label{onestep}
 \mathcal F(\pi)\le\mathcal F(\pi')+
  16\log(\beta\mathcal T^{61})\,5E_i/p+\beta\mathcal T^{-50}.
\end{equation}
\item The hypotheses of Lemma~\ref{move} hold for $a=a'$ with
\begin{align*}
 K&=\sum_\alpha t_\alpha f\log p,\qquad
 (u,A_\alpha)_0\ge m_i'-T_3^{-4},\qquad |a'|\le\mathcal T,\\
 e&\le 3\mathcal T^{-28},\qquad
 2\xi(|P|+|u|),\ \delta |P|\le T_3^{-10}.
\end{align*}

For $c=1$ take $u=0$.
\end{enumerate}
\end{proposition}
\begin{proof}
By \eqref{super} we can take $V_0=\sum_\alpha t_\alpha(m_i'-T_3^{-4})$.

Here $u$ and the $A_\alpha$ are fixed simultaneously.
The auxiliary comparisons proving the individual lower
bounds may vary with $\alpha$. We have
\[
 0\le\log Q-m_i'
  =\log Q-b_Q\eta+\eta\min(2,b_Q)<3\eta.
\]
Hence \eqref{moveineq} and \eqref{save} yield
\begin{align*}
 (y,a')_0&\le\sum_\alpha t_\alpha(\log p+3\eta)
 +\mathcal T T_3^{-4}+\mathcal T\sqrt{6\mathcal T^{-28}+T_3^{-10}}+T_3^{-10}\\
 &\le\sum_\alpha t_\alpha(\log p+3\eta)+\mathcal T^{-10}.
\end{align*}
As $s_*\le\beta\mathcal T$, the loss in \eqref{reducecone} including
$s_*\mathcal T^{-10}$ is at most $\beta/(4\mathcal T)$.

In the application we have $|\mathcal Y|\le\mathcal T^3$
by counting the components of the combined middle and auxiliary
lists. Indeed there are at most $dkN(1+dZ(2n+1))\ll_L\mathcal T$
components, each of norm at most $2\sqrt{\mathcal T}$
by \eqref{normJ}. We use only the triangle inequality
for this combined list.
For the test at $\pi_*$ the observations belong to
independent blocks. At every addition the two summands are
orthogonal both before and after reduction, and their norms
are preserved. Thus their distance is unchanged and
nonexpansion carries their midpoint to the midpoint of the
images. By induction and dilation the reduction of the
whole test is $s_*a'$. Applying \eqref{redfirst} once to
$\mathcal Y$ and this test gives an error at most
$|\mathcal Y|/\sqrt{12}\le\mathcal T^3/\sqrt{12}$,
independent of $s_*$.
Since $\beta\ge\mathcal T^{39}$ and $s_*\le\beta\mathcal T$,
\[
 2\mathcal T^3+s_*\mathcal T^{-10}
 \le \frac{\beta}{\mathcal T}
       (2\mathcal T^{-35}+\mathcal T^{-8}).
\]

For $c\ne1$, advance all copies once, then repeat until position $n$.
The new coordinates are distinct at every stage. Since
$80\log(\beta\mathcal T^{61})\le200\log(\beta\mathcal T)$,
\[
 \mathcal F(\boldsymbol 0)-\mathcal F(\pi_*)\le
 400mN\log(\beta\mathcal T)\sum_i E_i/p+
 nkN\beta\mathcal T^{-50}.
\]
The last term is at most $\beta/(2\mathcal T)$. For $c=1$ the
difference is zero. Now use \eqref{remove}.
\end{proof}
The computation of $m_i'$ does not by itself construct $u$.
It remains to justify the correlation and the pointwise lower
bounds for the same $u$, as well as the comparison hypotheses above.

\section{Resampling a vector with prescribed residue}\label{resample}
\sectionopening{In this section, we reduce the lower bound $(u,A_\alpha)_0\ge m_i'-T_3^{-4}$
in Proposition~\ref{transfers} to an estimate for translations in
$\ker\iota$. Only $c\ne1$ is needed. Put $\mathfrak p=\ker\iota$,
$\Gamma=D_p$ and $s=\Gamma^2$. For an integer $H>0$ let
$B_H=\{0,\ldots,H-1\}^d$, identified with representatives in
$\mathcal O_L$ by our integral basis. Use $[x]_H$ for reduction into
this box. Write $\|x\|_\infty$ for the maximum absolute coordinate
and $\operatorname{house}(x)$ for the largest absolute value of its
conjugates.}

\begin{lemma}\label{shortpi}
There is $\pi\in\mathfrak p$ with $\operatorname{house}(\pi)\ll_L p$
and $(\pi,p^a)=\mathfrak p$ for every integer $a\ge1$.
\end{lemma}
\begin{proof}
Modulo $p$ prescribe $0$ at $\mathfrak p$ and $1$ at all other
primes above $p$. Take the representative in $B_p$ by the Chinese
remainder theorem. If it lies in $\mathfrak p^2$, add $p$.
Unramifiedness gives $\operatorname{ord}_{\mathfrak p}(p)=1$.
The resulting element has order exactly one at $\mathfrak p$ and
zero at the other primes above $p$. This proves the ideal equality,
and the coordinate bound gives the house bound.
\end{proof}

\subsection{Three translations preserving the residue}
\sectionopening{In this subsection, we use three translations subject to Input~\ref{translate} to resample a uniform vector while preserving its residue.}

Take the modulus $H$ at position $n$ of a fixed copy, so
$\Gamma^2\mid H$. In this subsection use a lower threshold $H_0\ge2$
for admissible moduli, with $H\ge H_0\Gamma^4$ and
$d\log H\le\mathcal T$. Choose $H_0$ at least as large as the
minimum required by the approximation theorem.
For example if $H_0=(2Y)^n(\beta T_3)^{c_F}$ for a fixed exponent $c_F$,
we can impose these conditions by increasing $c_*$ in
Section~\ref{scales}. Indeed $H\ge M_i/(2\Gamma^n)$ for
$M_i\ge 2\Gamma^{2n+3}$, and
$\Gamma\le(\beta\mathcal T)^4$.
The factor $(\beta T')^{c_*(n+2)}$ in $W_0$ dominates
$4(\beta T_3)^{c_F}\Gamma^{n+4}$ for large enough fixed $c_*$.
Also $d\log H\le d\log Q_*\le\mathcal T$.

For independent uniform vectors $\mathbf X$ let $u(\mathbf X)$
denote the reduction of the filtration for the one-layer weight functions
in \eqref{save} at automorphism $c$. Allow changes in a single
coordinate $X$ and in its modulus. We use the following property.
Here and below the unchanged inputs also belong to the list
of \eqref{save}. We allow the independent boxes at the different
positions of this list. Every side length $q$, including those
of the two active inputs and the auxiliary variable, satisfies
\[
 q\ge H_0=\left\lceil(2Y)^n(\beta T_3)^{c_F}\right\rceil,
 \qquad d\log q\le\mathcal T .
\]
The list has at most $kN\le\mathcal T$ inputs before adjoining
the extra variable. We use the same choices of
Lemma~\ref{onegridchoice} on every occurrence of a given
input with its prescribed weights. We take the point and
the approximant for a zero array to be zero, as permitted by
\eqref{gridexp}. Thus adding a term of weight zero leaves
the sum unchanged, since $v\boxplus0=v$.

\begin{arithinput}[Translation estimate]\label{translate}
Let $X$ be uniform on $B_h$. Take $Z$ uniform on $B_r$ independently
of $\mathbf X$, where $r\Gamma\le2h$. Replace $X$ by $X'$ uniform
on $B_{h'}$ independently of the unchanged coordinates. Assume
$H_0\le r,h,h'\le H$. If $b\in\mathcal O_L$ satisfies
\[
 \iota(cb)=0,\qquad \log(1+\operatorname{house}(b))\le T_3^2,
 \qquad \Pr(X'\ne X+bZ)\le\tau/4 ,
\]
where $cb$ denotes the action of $c$ on $b$, then
\[
 \operatorname{dist}(u(\mathbf X'),u(\mathbf X))\le 8T_3^{-9}.
\]
\end{arithinput}

\begin{lemma}\label{resampling}
Assume Input~\ref{translate}. Write $\mathbf X=(X,\mathbf X_-)$
with $X$ uniform on $B_H$ independently of $\mathbf X_-$.
If $\iota(X)$ is independent of
$(W,\mathbf X_-)$, there is a uniform $\widetilde X$ on $B_H$,
independent of $(W,\mathbf X_-)$, with
\[
 \iota(\widetilde X)=\iota(X),\qquad
 \operatorname{dist}\big(u(\widetilde X,\mathbf X_-),
                         u(X,\mathbf X_-)\big)\le24T_3^{-9}.
\]
We allow adjoining independent finite random variables.

Let $\mathcal F$ be the $\sigma$-algebra of all original data,
including $(X,W,\mathbf X_-)$, before adjoining the fresh
independent variables $R_1,R,Z$. The construction gives
\[
 \Pr(\widetilde X=x\mid\mathcal F)
 =\frac{p^f}{H^d}\mathbf1_{\iota(x)=\iota(X)}
 \qquad (x\in B_H).
\]
\end{lemma}
\begin{proof}
Put
\[
 H_1=s\lfloor H/(s\Gamma)\rfloor,\qquad r=s\lfloor H/s^2\rfloor .
\]

Then
\[
 H/(2\Gamma)\le H_1\le H/\Gamma,\qquad H/(2s)\le r\le H/s.
\]
Both are multiples of $s$ and at least $H_0$.
Take $R_1,R,Z$ uniform on $B_{H_1/s},B_r,B_{H/s}$, respectively,
independent of one another and of all old data. Write
$X=X_0+sX_3$ with $X_0\in B_s$. Define
\begin{align*}
 X_1&=X_0+sR_1,& Z_1&=[X_3-R_1]_{H/s},\\
 X_2&=[X_1+\pi R]_{H_1},&
 \widetilde X&=[X_2+sZ]_H .
\end{align*}
The pair $(X_1,Z_1)$ is uniform on $B_{H_1}\times B_{H/s}$
and independent of $\mathbf X_-$. Indeed, conditional on
$\mathbf X_-$ the digits $X_0,X_3$ are independent uniforms.
Given $X_0,R_1$, subtraction of $R_1$ permutes the possible values
of $X_3$ modulo $H/s$, and $(X_0,R_1)\mapsto X_1$ is a bijection. Also $X_2$ is uniform on
$B_{H_1}$ by translation, independently of $\mathbf X_-$.

Condition on the old data and $R_1$. Modulo $s$ the variable $\pi R$
is uniform on $(\pi,s)/(s)=\mathfrak p/(s)$ by Lemma~\ref{shortpi},
since multiplication by $\pi$ is a homomorphism with equal fibres.
Consequently $X_2\bmod s$ is uniform on the coset prescribed by
$\iota(X)$. Adding $sZ$ modulo $H$ lifts this to the uniform law on
the entire fibre in $B_H$. That law depends on the old data only
through $\iota(X)$. This proves the asserted independence and
uniformity, even if $W$ determines the position of $X$ within its fibre.

Indeed, fix the old data and $R_1$. For a compatible $x$ the
congruence $\pi R\equiv x-X\bmod s$ has $r^dp^f/s^d$ solutions
in $B_r$. Each determines exactly one $Z\in B_{H/s}$ such that
$X_2+sZ\equiv x\bmod H$. Dividing by $r^d(H/s)^d$ gives the
asserted conditional probability, independent of $R_1$.
In particular the new fibre index is uniform conditionally on
all the old data, even though the digit permutation above was
used conditionally only on $\mathbf X_-$.

It remains to control the use of representatives. We have
\begin{align*}
 \Pr(X\ne X_1+sZ_1)&\le d H_1/H,\\
 \Pr(X_2\ne X_1+\pi R)&\le d\max_{x\in B_r}\|\pi x\|_\infty/H_1
                \ll_L p r/H_1,\\
 \Pr(\widetilde X\ne X_2+sZ)&\le d H_1/H .
\end{align*}
For the first line a wrap occurs only when some coordinate of
$X_3$ is smaller than the corresponding coordinate of $R_1$.
For the other two lines condition on the translation in the second
line and on $X_2$ in the third, and count the boundary coordinates.
All three bounds are $O_L(p/\Gamma)\le\tau/4$ for large $m$,
since $\tau\beta\ge1$ and $\Gamma\ge(\beta\mathcal T)^3$.
Both coefficients $s,\pi$ are killed by $\iota$ after applying $c$,
as $\iota(cb)=\iota(b)^p$, and both satisfy the house restriction.
Finally $(H/s)\Gamma,r\Gamma\le2H_1$.
The ordered data $(X_{\rm old},X_{\rm new},Z_{\rm aux},b)$
for the three applications are
\[
 (X_1,X,Z_1,s),\quad (X_1,X_2,R,\pi),\quad
 (X_2,\widetilde X,Z,s).
\]
In each case the old side length is $H_1$. In the first
case, conditional on $(X_0,R_1,\mathbf X_-)$, the variable
$Z_1$ is uniform on $B_{H/s}$. Thus it is independent
of $(X_1,\mathbf X_-)$. The second and third auxiliary
variables are independent of their respective old tuples
by construction. In all three cases the new vector is
uniform independently of $\mathbf X_-$.
Apply
Input~\ref{translate} from $X_1$ to $X$, from $X_1$ to $X_2$ and
from $X_2$ to $\widetilde X$. The triangle inequality gives the result.
\end{proof}

To verify the independence assertion of Lemma~\ref{resampling}
directly, use the additive groups
\[
 A=\mathcal O_L/(H),\quad D=\mathcal O_L/(s),\quad
 C=\mathcal O_L/\mathfrak p,\qquad A\xrightarrow{\rho}D
 \xrightarrow{\chi} C .
\]
Regard $B_r,B_{H/s}$ as groups modulo their respective side
lengths. The maps $f(a)=\pi a\bmod s$ and $g(z)=sz\bmod H$
have images $\ker\chi$ and $\ker\rho$ respectively. Fix the old
data and $R_1$.

For $R=a$ let $Y_a$ be the representative $X_2$
viewed in $A$. Since $s\mid H_1$,
$\rho Y_a=\rho X+f(a)$. For an arbitrary test $k$ on $A$,
\[
 \sum_{a\in B_r}\sum_{z\in B_{H/s}} k(Y_a+g(z))
 =\sum_{a\in B_r}\sum_{z\in B_{H/s}} k(X+d_a+g(z))
 =:t(\chi\rho X),\qquad \rho d_a=f(a).
\]
Indeed the inner sum is unchanged by shifting its argument by
any element of $\ker\rho$. If $\rho X$ changes by $f(a_0)$,
translate the outer index by $a_0$.

Thus $t$ is well defined
even when the lifts $d_a$ are chosen separately. Summing over
$X\in A$ gives
$\sum_{x\in A}t(\chi\rho x)=r^d(H/s)^d\sum_{x\in A}k(x)$.
For every test $b$ on $(W,\mathbf X_-,R_1)$ we therefore have
\[
 \mathbb E[b\,k(\widetilde X)]
 =\frac{\mathbb E[b\,t(\iota(X))]}{r^d(H/s)^d}
 =\mathbb E[b]\,\frac{1}{H^d}\sum_{x\in A}k(x).
\]
The second equality uses independence only for the residue of $X$.
The equality of the two residues still holds pointwise.

\subsection{Removing the fibre from the pairing}
\sectionopening{In this subsection, we apply Lemma~\ref{resampling} one coordinate at a time to remove the contribution of the fibre from the local pairing.}

We can now state the geometric properties
separately. Write $\mathfrak r$ for reduction to the residue cone,
$U(\mathbf X)$ for the global point with reduction $u(\mathbf X)$.
Suppose it is a sum of parts $U_\gamma(X_\gamma)$ such that
\[
 (U_\alpha(X),[X])_0\ge m_i'-T_3^{-5},\qquad
 (U_\gamma(X_\gamma),[X])_0=0\quad(\gamma\ne\alpha).
\]
The individual normalization is proved in
Section~\ref{listmass}. Since reduction is nonexpanding
and preserves the two norms, polarization gives
\[
 (u(\mathbf X),\mathfrak r[X])_0
 \ge (U(\mathbf X),[X])_0
 \ge \sum_\gamma (U_\gamma(X_\gamma),[X])_0 ,
\]
where the last inequality follows by \eqref{super}.
Consequently
\begin{equation}\label{fullmass}
 (u(\mathbf X),\mathfrak r[X])_0\ge m_i'-T_3^{-5}.
\end{equation}

Since $p\mid H$, each fibre in $B_H$ of $\iota$ has $H^d/p^f$
elements. Number each fibre and let $W$ be the index of $X$ in it.
The resulting bijection gives
\[
 \Pr(\iota(X)=a,W=j)=H^{-d}=p^{-f}\frac{p^f}{H^d},
 \quad a\in\mathrm{im}\,\iota,\quad 1\le j\le H^d/p^f.
\]
Thus $\iota(X)$ and $W$ are independent and determine $X$.
We shall choose the opposite filtration $W^-$ of $[W]$
on the independent factor specified below. We need the
following identities, the last
when $(\widetilde X,\mathbf X_-)$ depends only on the complementary block
in these coordinates.
\begin{align*}
 A_\alpha&=\mathfrak r[X]\boxplus\mathfrak r(W^-),&
 |\mathfrak r(W^-)|^2&=\mathsf H(W),\\
 (u(\widetilde X,\mathbf X_-),\mathfrak r(W^-))_0&=0.
\end{align*}

The first identity cancels the independent factor $[W]$ in
$[X]=[\iota(X)]\boxplus[W]$ after reduction. It requires compatibility
of the opposite filtration with reduction.
The fibre index of $\widetilde X$ in Lemma~\ref{resampling}
is uniform conditionally on the old data.
First identify the enlarged sample space with the product
of the old coordinates $(\iota(X),W,\mathbf X_-)$, the new
fibre index and a remaining uniform coordinate, by numbering
the equal conditional fibres. Choose the opposite on the $W$
factor of this product and transport the entire decomposition
back along this bijection. The old observations are unchanged.
The comparison tuple is a function of the other factors.
Indeed $\widetilde X$ is determined by $\iota(X)$ and the new
index. Under these identities,
Lemma~\ref{resampling} and
$\mathsf H(W)\le d\log H\le\mathcal T$ imply
\[
 (u(\mathbf X),\mathfrak r(W^-))_0\ge-24T_3^{-9}\sqrt{\mathcal T}.
\]

Using \eqref{super} and \eqref{fullmass} gives
\[
 (u(\mathbf X),A_\alpha)_0\ge
 m_i'-T_3^{-5}-24T_3^{-9}\sqrt{\mathcal T}\ge m_i'-T_3^{-4}.
\]
The comparison variable $\widetilde X$ and the auxiliary
opposite can be chosen separately for each coordinate.
The point $u(\mathbf X)$ is unchanged, so the inequalities
hold simultaneously.

\section{The random translation and its correlation}\label{shear}
\sectionopening{In this section, we identify the auxiliary points $F,D,C,Z$ of Lemma~\ref{move}.
For this section assume the observation identities of
Section~\ref{geometry} in the residue cone, and equivariance under
permutations of the finite probability space preserving its measure.
Thus such permutations act by isometries, preserve $\boxplus$ and
carry each filtration constructed from variables to that constructed
from the transformed variables.}

For each copy let $X_\alpha$ denote the vector in the terminal position
$\pi_*$, with modulus $H_\alpha$. Take fresh independent uniforms
$W_\alpha\in B_\omega$ with $p\mid\omega$ and
$d\omega/H_\alpha\le\tau/4$. Let $g$ act on observations by the change
\[
 X_\alpha\longmapsto [X_\alpha+W_\alpha]_{H_\alpha},
\]
fixing the other inputs including the $W_\alpha$. Conditional on
these latter variables this is a permutation with inverse given by
subtraction.

In the residue cone put
\[
 F=[(W_\alpha)_\alpha],\quad Z=[(X_\alpha)_\alpha],\quad
 D=\mathop{\boxplus}_\alpha t_\alpha[\iota(W_\alpha)] .
\]
For each $\alpha$ number the equal fibres of $\iota$ on $B_\omega$,
and let $R_\alpha$ be the number of $W_\alpha$ within its fibre.
Put
\[
 C=\mathop{\boxplus}_\alpha
 \left((1-t_\alpha)[\iota(W_\alpha)]\boxplus[R_\alpha]\right).
\]
All $2kN$ factors here are independent, and every residue is uniform
on the field of $p^f$ elements.

In the product of these rays,
\begin{equation}\label{complement}
 gF=F,\quad D\boxplus C=F,\quad
 (F,C)_0=|F|^2-\sum_\alpha t_\alpha f\log p,\qquad
 (F,a')_0=0 .
\end{equation}
The last equality uses independence of $W$ and $X$. This realizes the
constant $K$ in Lemma~\ref{move}.

\begin{lemma}\label{wrapped}
Suppose $p^f\le\e^{T_3}$ and $0<\tau\le1$. Put
$h(x)=-x\log x-(1-x)\log(1-x)$. Then
\[
 \operatorname{dist}(ga'\boxplus Z,D\boxplus Z)
 \le 2kN\sqrt{h(\tau/4)+(\tau/4)T_3}.
\]
If $p\mid H_\alpha$ for every $\alpha$, this distance is zero.
\end{lemma}
\begin{proof}
For a single copy abbreviate
\[
 A=\iota([X+W]_H),\qquad B=\iota(X)+\iota(W).
\]
The two variables agree unless there is a wrap, of probability
$\le d\omega/H$. When $p\mid H$ they agree even on that event.

Put $I=\mathbf1_{A\ne B}$ and $\theta=\Pr(I=1)$. Since $I$
is determined by the pair and $A=B$ when $I=0$,
\[
 \mathsf H(A\mid B)
 =\mathsf H(I\mid B)+\mathsf H(A\mid I,B)
 \le h(\theta)+\theta\log(p^f).
\]
The same bound holds with $A,B$ interchanged. By the observation identities
\[
 \operatorname{dist}([A],[(A,B)])^2
 =\mathsf H(A,B)-\mathsf H(A)=\mathsf H(B\mid A).
\]
Pass through $[(A,B)]$ and use monotonicity of $h$ up to $1/2$.
This bounds the distance between $[A]$ and $[B]$ by twice the square
root in the statement.

Also $B$ is independent of $X$ since $\iota(W)$ is uniform. The
partitions $(X,B)$ and $(X,\iota(W))$ agree. It follows that
\[
 [X]\boxplus t[B]=[X]\boxplus t[\iota(W)]\qquad(0\le t\le1).
\]
Indeed each side follows the geodesic from $[X]$ to the common joint
partition, at parameter $t$, in its own independent product.
First replace every $[A_\alpha]$ by $[B_\alpha]$
inside the original parenthesization of $ga'$, leaving
$Z$ unchanged. By contraction this contributes at most
\[
  2\sum_\alpha t_\alpha
      \sqrt{h(\tau/4)+(\tau/4)T_3}.
\]
The pairs $(X_\alpha,B_\alpha)$ now have product law
both within and across copies. Regroup in that product,
apply the single-copy identity, and regroup back in the
product of the $X_\alpha$ and $\iota(W_\alpha)$.
\end{proof}
For $c\ne1$ the terminal moduli are multiples of $p$.
For $c=1$ we may use the displayed error. In particular for
$\tau\le T_3^{-40}$ and $|P|\le 3\mathcal T^3$ it contributes at most
$T_3^{-10}$ after multiplication by $|P|$, since
$h(x)\le x\log(\e/x)$ and $kN\le\mathcal T$.
The exponent in $\tau=T^{-r}$ may be increased before choosing $\beta$.

\subsection{Successive changes of the terminal observation}
\sectionopening{In this subsection, we sum the errors in \eqref{swap} as the observation in each copy moves from position $n$ to position $2n+1$.}

Assume $c\ne1$. For a selection $\pi$ from positions $n$ through
$2n+1$, write
\[
 \mathcal R(\pi)=
 (y,u((X_{\alpha,\pi(\alpha)})_\alpha))_0 .
\]
Thus $\mathcal R(\boldsymbol n)=(y,u)_0$. Throughout these moves
$y$ is fixed.
Suppose $\pi'$ advances one copy to an unused position with
modulus at most the old modulus divided by $\Gamma$. Suppose the
weight function drops by at most one layer in just one component $\sigma$,
only within $[l,h]$, and the mass in \eqref{save} is supported in
$[l',h']$. With $Q=p^{f-1}$ the two sets of separation conditions are
\begin{equation}\label{sep}
 \begin{array}{c|ccc}
 \sigma&\multicolumn{3}{c}{\text{required inequalities}}\\ \hline
 1&l\le l'&Qh\le p^f l/2& h'\le \e^{-\eta}lQ\\
 c&h\le\e^{-\eta}l'&Qh\le p^f l/2&h'\le hQ .
 \end{array}
\end{equation}
We take as a hypothesis the corresponding comparison
\begin{equation}\label{swap}
 \mathcal R(\pi)\le\mathcal R(\pi')+\mathcal T^{-30}.
\end{equation}

\begin{lemma}\label{tailmoves}
Under \eqref{swap},
\[
 \mathcal R(\boldsymbol n)\le \mathcal R(\boldsymbol{2n+1}) +(n+1)kN\mathcal T^{-30}.
\]
\end{lemma}
\begin{proof}
For all moves take $l'=E_i\e^\eta$, $h'=E_iQ\e^{-\eta}$.
The modulus condition follows from
$\Gamma\lfloor x/\Gamma\rfloor\le\lfloor x\rfloor$.
From $n$ to $n+1$ only $A_i$ disappears, so use the first line
with $l=E_i$, $h=R_i$. In fact $R_i/E_i\le 2bm\le p/16$.
For the next $n$ moves only the $c$ component changes. Use
$l=u_{L_i}$ and $h=E_i$. Here $pl\ge4E_i$, as required by the
second line. Advance one copy at a time. There are $kN$ applications
per move and the positions used for different copies are distinct.
\end{proof}

\subsection{The zero weight function and the inverse translation}
\sectionopening{In this subsection, we combine Lemma~\ref{tailmoves} with inverse translation to obtain the correlation estimate required by Lemma~\ref{move}.}

Write $H=H_\alpha$ at position $n$, $H'$ for the modulus of the
same copy at $2n+1$, and set
\[
 s_0=\Gamma^{n+3},\qquad \omega=s_0\Gamma .
\]
Here $s_0$ differs from the earlier $s=\Gamma^2$. We use
\begin{equation}\label{ratios}
 s_0\mid H,H',\qquad H'\Gamma\le H,\qquad
 (H/s_0)\Gamma\le 2H',\qquad d\omega/H\le\tau/4 .
\end{equation}
In fact for $j\le 2n+1$ the modulus at $j\ge1$ lies between
$M_i/(2\Gamma^j)$ and $M_i/\Gamma^j$ as soon as
$M_i\ge2\Gamma^{3n+4}$.

The first three assertions follow, using
$\Gamma\ge2$ for the second. The last follows from
$2d\Gamma^{2n+4}/M_i\le\tau/4$ for sufficiently large $c_*$.
Likewise $H/s_0,H'\ge H_0$ and
$\log(1+s_0)\le T_3^2$. We use Input~\ref{translate} with this same
lower threshold throughout.
Indeed, writing $H_j$ for the modulus at position $j\ge1$, we have
\[
 \min\left\{\min_{1\le j\le2n+1}H_j/\Gamma^4,\ H/s_0\right\}
 \ge\frac{M_i}{2\Gamma^{2n+5}}
 \ge\frac{M_i}{2\Gamma^{3n+4}}\ge H_0
\]
by Section~\ref{powercheck}.

The last inequality uses
$M_i\ge(2Y)^{n+2}(\beta T')^{c_*(n+2)}$,
$\Gamma\le(\beta T')^4$ and $T_3\le T'$.
Thus the threshold works also when the starting position of
Lemma~\ref{resampling} is changed during a move.

\begin{proposition}\label{correlation}
Suppose that a zero weight function gives the zero part, that
$|y|\le\mathcal T^3$, and that Input~\ref{translate} and
\eqref{swap} hold. For the above $g$ and $u=u((X_\alpha)_\alpha)$,
\[
 (y,u)_0\le (u,gy)_0+3\mathcal T^{-28}.
\]
\end{proposition}
\begin{proof}
For each $\alpha$ put $X^-=[X_\alpha-W_\alpha]_H$. The vector
$X^-$ is uniform in $B_H$, and its reduction modulo $s_0$ is
independent of \emph{all} original vectors because $s_0\mid\omega$.

Write $X^-=A+s_0B$, $A\in B_{s_0}$. Take a new independent uniform
$R\in B_{H'/s_0}$ for each copy and put
\[
 X^0=A+s_0R,\qquad Z'=[B-R]_{H/s_0}.
\]
Write $D=H/s_0$, $D'=H'/s_0$ and let $\mathcal X$ be the tuple of
all inputs before adjoining the shifts and the new uniforms.
Two counts are needed. First, for every value $x$ of $\mathcal X$,
\[
 \Pr(A=a,R=r\mid\mathcal X=x)
   =\frac{(\omega/s_0)^d}{\omega^d(D')^d}
   =(H')^{-d}.
\]

Here the numerator counts the shifts in a fixed class modulo $s_0$.
These conditional counts multiply over the copies. Second, without
conditioning on $\mathcal X$, $X^-$ is uniform by translation for
each fixed shift. Hence
\[
 \Pr(A=a,R=r,Z'=z)
 =\Pr(X^-=a+s_0[z+r]_D,R=r)
 =H^{-d}(D')^{-d}=(H'D)^{-d}.
\]
This gives the product law of $(X^0,Z')$. A coordinate wraps
precisely when $B_j<R_j$ in that coordinate, of probability
$(D'-1)/(2D)$ since $D'\le D$. Therefore
\[
 \Pr(X^-\ne X^0+s_0Z')
 =1-\left(1-\frac{D'-1}{2D}\right)^d
 \le dH'/H\le d/\Gamma\le\tau/4 .
\]

The first count makes the tuple of $X^0$ independent of $\mathcal X$.
The second count and independence across copies show that while
changing the $X^0$ to $X^-$ one at a time, each $Z'$ is independent
of the current collection before its own change.
For the index $\alpha$ being changed put
$\mathcal D_\alpha=(X_\alpha,W_\alpha,R'_\alpha)$,
where $R'_\alpha$ denotes the new independent uniform
of side $H'_\alpha/s_0$. The current entry at $\gamma\ne\alpha$
is a function of $\mathcal D_\gamma$. The tuples
$\mathcal D_\gamma$ are jointly independent, and the
second count gives independence of $X_\alpha^0$ and
$Z'_\alpha$ within $\mathcal D_\alpha$. Thus
$Z'_\alpha$ is independent of the entire current tuple. The old, new and
auxiliary side lengths are respectively
$H'_\alpha,H_\alpha,H_\alpha/s_0$.
Here $h=H'$, $h'=H$, $r=H/s_0$. Thus $r\Gamma\le2h$
and $H_0\le r,h,h'\le H$. Since $s_0$ is a rational
integer divisible by $p$, we have
\[
 \iota(c(s_0))=0,\qquad
 \log(1+\operatorname{house}(s_0))=\log(1+s_0)\le T_3^2.
\]
The choices in \S\ref{powercheck} give
$d/\Gamma\le d/\beta^3\le\tau/4$ for large $m$.
The new entry is independent of the unchanged entries.
Its independence of $Z'$ is not required.

Apply
Input~\ref{translate} with $b=s_0$, using \eqref{ratios}, to get
\[
 \operatorname{dist}(u(\mathbf X^0),u(\mathbf X^-))
 \le 8kN T_3^{-9}.
\]

Write $\mathcal I_y$ for the original inputs other than
the positions $2n+1$ of the chosen place. Their omitted
arrays vanish, so every permutation preserving $\mathcal I_y$
fixes $y$ by Lemma~\ref{onegridchoice} and equivariance
of reduction. Given $\mathcal I_y$, the original last
positions have the same joint product law as $\mathbf X^0$,
by the first count above. On the common finite uniform
refinement match their fibres for each value of $\mathcal I_y$.
This gives
\[
 \mathcal R(\boldsymbol{2n+1})=(y,u(\mathbf X^0))_0.
\]
Independently of this matching, the original translation
satisfies $u(\mathbf X^-)=g^{-1}u$. Consequently
\[
 \mathcal R(\boldsymbol{2n+1})\le
 (gy,u)_0+8kN T_3^{-9}|y|.
\]
Use Lemma~\ref{tailmoves} and
$(n+1)kN\mathcal T^{-30}+8kN T_3^{-9}|y|\le3\mathcal T^{-28}$.
\end{proof}
For $c=1$ the choice $u=0$ gives the correlation with zero error.
The other requirements of Lemma~\ref{move} include approximate
invariance of $y\boxplus F$ and $u\boxplus F$ under $g$, as well as
the specified compatibility identities. These do not follow from the
permutation argument alone.

\section{The contribution of a split prime}\label{splitcost}
\sectionopening{The target at the auxiliary places is a global pairing, the first
bound of \eqref{pair}. In this section we explain the exponent
$(n_i+1)/d$ in \eqref{logq}. The relevant prime is the prescribed
split prime $q$, even though the observed modulus $N_0$ is prime to
$q$. We suppress $i$ when treating a single copy.}

\subsection{The rectangles and their translation ideal}
\sectionopening{In this subsection, we decompose the columns into rectangles and use Lemma~\ref{shortpi} to construct short representatives in the resulting product ideal modulo $N_0$.}

Write $E_i=u_I$, $R_i=u_{J_i}$. Set $b(l)=t_i(u_{l+1})$, extended by zero for $l\ge J_i$, and
$D=n_i+1$. For $0\le r<n_i$ let
$h_r=\min\{l\ge0:b(l)\le r\}$. Then
\begin{equation}\label{rectangles}
 B_i(l)=\sum_{r=0}^{n_i-1}
 \mathbf1_{\max(0,h_r-h)\le l<\min(h_r,I)} .
\end{equation}
Indeed $b(l)>r$ iff $l<h_r$. Subtract the corresponding formula
at $l+h$ and restrict to $l<I$.

Take these $n_i$ rectangles at
automorphism $c$, then the rectangle $[I,J_i)$ at $1$.
Each has length at most $h$, since $I\ge h$ and $J_i\le2h$.
The ratio of the endpoints on the original scale is at most
\[
 \e^{h\eta}=v\le q(1-\mathcal T^{-1}).
\]
Denote by $\mathcal C_r$ the partial weight function after the first $r$
rectangles, beginning at $\mathcal C_0=0$. Thus $\mathcal C_D$
is exactly the combined weight function in Section~\ref{rescost}, also when
$c=1$.

At each cell we count the rectangles already inserted and use
the initial segment of layers of this cardinality, as in
Section~\ref{rescost}. Thus a rectangle meeting a cell of
height $w$ adds layer $w$, independently of its index in
\eqref{rectangles}.

To translate these rectangles, fix a prime $\mathfrak q$ over $q$. In reverse order let $\sigma_k$
be the automorphism of rectangle $D-k$ for $0\le k<D$, numbering the
rectangles from one. Put $\mathfrak q_k=\sigma_k^{-1}\mathfrak q$.
As in Lemma~\ref{shortpi} choose $\pi_k$ of house $O_L(q)$ with order
one at $\mathfrak q_k$ and zero at every other prime above $q$.
For a power $U=q^e$, $e\ge1$, put
\[
 s=U^2,\qquad S=s^D,\qquad
 P_k=\prod_{j=k}^{D-1}\pi_j,\qquad
 \Delta=\sum_{k=0}^{D-1}s^kP_k,\qquad \mathfrak a=(\Delta,S).
\]

The symbols $S,\Delta$ are local to this section.
\begin{lemma}\label{qideal}
We have
\[
 \mathfrak a=\prod_{k<D}\mathfrak q_k,\qquad \mathrm N\mathfrak a=q^D.
\]
Every class $z\bmod N_0\mathcal O_L$
has a representative $b_z\in\mathfrak a$ with
\begin{equation}\label{shortrep}
 \|b_z\|_\infty\ll_L N_0 q^{D/d}.
\end{equation}
\end{lemma}
\begin{proof}
At $\mathfrak l\mid q$ put $a_{\mathfrak l}=\#\{k:\mathfrak q_k=\mathfrak l\}$.

Then
\[
 \operatorname{ord}_{\mathfrak l}(s^kP_k)
 =2ek+a_{\mathfrak l}-\#\{j<k:\mathfrak q_j=\mathfrak l\}
 \ge a_{\mathfrak l}+(2e-1)k .
\]
Only $k=0$ attains $a_{\mathfrak l}$. Since
$\operatorname{ord}_{\mathfrak l}S=2eD$ we obtain the ideal equality.
Complete splitting gives $\mathrm N\mathfrak q_k=q$.

By pigeonholing the box $B_{\lfloor q^{D/d}\rfloor+1}$ modulo
$\mathfrak a$, find $0\ne b\in\mathfrak a$ with
$\|b\|_\infty\le q^{D/d}$. Since $(q,N_0)=1$,
$\mathfrak a+N_0\mathcal O_L=\mathcal O_L$. The Chinese remainder
theorem~\cite[Tag~00DT]{stacks} gives a lift $b_z'\in\mathfrak a$ of each $z$. Translate
$b_z'$ by $N_0 b\mathcal O_L$ into the fundamental parallelepiped
spanned by $N_0 b e_j$ for an integral basis $(e_j)$. Multiplication
by $b$ is invertible over $\Q$ and its matrix entries are
$O_L(\|b\|_\infty)$. This gives \eqref{shortrep}.
\end{proof}
This is where taking a $d$th root is justified. It applies to the
norm of the whole product ideal, without any requirement that its
individual prime factors be principal.

\subsection{Independent observations after translation}
\sectionopening{In this subsection, we use the representatives in \eqref{shortrep} to couple translated observations with independent ones and estimate the probability of wraparound.}

Choose positive integers $B_0,R'$ with $U\mid B_0$ and put
\[
 M_k=s^{D-k}B_0\quad(0\le k\le D),\qquad
 L_k=M_k/U=U M_{k+1}\quad(k<D),\qquad H=S R'.
\]
Here $M_0$ is a rounded version of the middle modulus $M_i$,
and $M_k$ in this section uses the rectangle index $k$.
Take independent uniforms $X_k\in B_{L_k}$ and $Z\in B_{B_0}$.
Define the variables recursively by
\[
 \Xi_D=Z,\qquad \Xi_k=[X_k+s\Xi_{k+1}]_{M_k}\quad(k=D-1,\ldots,0).
\]
Each $\Xi_k$ is uniform in $B_{M_k}$ by descending induction.
Indeed $s\mid L_k$, so $X_k$ supplies the uniform remainder modulo
$s$, and $\Xi_{k+1}$ supplies the uniform quotient after translation.

For each $1\le j\le J_*$ take fresh independent uniforms
$V_j\in B_H$, $Z_j\in B_{B_0}$ and let $g_j$ act by
\begin{equation}\label{gq}
 X_k\longmapsto [X_k+P_k V_j]_{L_k},\qquad Z\longleftrightarrow Z_j .
\end{equation}
This preserves the uniform product measure. Use $g_j$ on functions
by substitution. Put $A=[\Xi_0]_{N_0}$, where brackets with a modulus
denote representatives, and $[A]$ without a modulus denotes the
observation filtration.

\begin{lemma}\label{coupled}
If $C_L q\le U$ and $C_L q H\le B_0$ with a sufficiently large field
constant, one can construct independent uniforms $A_j\in B_{N_0}$
satisfying
\begin{equation}\label{inderror}
 \Pr(g_j A\ne A_j)\ll_L D/U+N_0q^{D/d}/M_0 \quad(1\le j\le J_*).
\end{equation}
\end{lemma}
\begin{proof}
First ignore wraps at the moduli $L_k$ and put
\[
 T'_j=\left[\sum_{k<D}s^kX_k+\Delta V_j+S Z_j\right]_{M_0}.
\]
Since $s^k M_k=M_0$, the intermediate reductions in the recursion
have no effect on its value modulo $M_0$. For a fixed $j$ the
probability of any wrap in \eqref{gq} is at most
\[
 \sum_{k<D} d\frac{\max_{x\in B_H}\|P_k x\|_\infty}{L_k}
 \ll_L\sum_{k<D}\frac{(C_L q)^{D-k}H}{U^{2(D-k)-1}B_0}
 \ll_L D/U .
\]
Thus $g_j \Xi_0=T'_j$ outside this event.

Condition on the $X_k$. The variables $T'_j$ are then independent
uniforms on the same coset of $\mathfrak a/(M_0)$.
Indeed $S\mid H$, so $\Delta V_j\bmod S$ is uniform on
$\mathfrak a/(S)$ and $SZ_j$ supplies a uniform lift.
Unconditionally each $T'_j$ is uniform in $B_{M_0}$ by the preceding
recursion with $Z_j$ in place of $Z$, followed by the independent
translation $\Delta V_j$.

We give a direct coupling. Take new independent uniforms
$z_j\in B_{N_0}$ and set
\[
 T''_j=[T'_j+b_{z_j}]_{M_0},\qquad A_j=[T''_j-z_j]_{N_0}.
\]
Conditional on the $X_k$, the joint law of $(T''_j)_j$ is unchanged
from that of $(T'_j)_j$ and independent of $(z_j)_j$, because each
$b_{z_j}\in\mathfrak a$. The $A_j$ are therefore independent uniforms.
If adding $b_{z_j}$ does not wrap, $A_j=[T'_j]_{N_0}$. By the
unconditional uniformity of $T'_j$, this last wrap has probability
at most $d\max_z\|b_z\|_\infty/M_0$. Apply Lemma~\ref{qideal}.
\end{proof}
This argument estimates each disagreement
separately. It needs no bound on the probability that some $j$ fails.

\proofstep{A permutation giving the joint coupling}
The randomization in Lemma~\ref{coupled} can be realized
by a permutation of one product box, even if the map
$x\mapsto[x]_{N_0}$ does not descend to a homomorphism
on $\mathcal O_L/(M_0)$. Choose decompositions
$b_z=\Delta a_z+S c_z$ in $\mathcal O_L$ by
Lemma~\ref{qideal}. At a fixed value $z=z_j$ put
\[
 \widehat V_j=[V_j+a_z]_H,\quad
 t_j=(V_j+a_z-\widehat V_j)/H,\quad
 \widehat Z_j=[Z_j+c_z+(H/S)\Delta t_j]_{B_0}.
\]

The last shift is integral. Recover $V_j$ from
$\widehat V_j$ by subtraction, then $t_j$, then $Z_j$.
Modulo $M_0=SB_0$ one has
\[
 \Delta\widehat V_j+S\widehat Z_j
 \equiv \Delta V_j+SZ_j+b_z .
\]
Let $\omega$ denote all original variables and
$\sigma_{\mathbf z}$ this simultaneous permutation
fixing the $X_k$. Write $F_j(\omega)=[T'_j]_{N_0}$.
The map
\[
 (\omega,\mathbf z)\longmapsto
 \big(\widehat\omega,\mathbf A\big)
  =\big(\sigma_{\mathbf z}\omega,\,
                F(\sigma_{\mathbf z}\omega)-\mathbf z\big)
\]
is bijective. Its inverse first subtracts $\mathbf A$
from $F(\widehat\omega)$ in the product of the residue
groups, then applies $\sigma_{\mathbf z}^{-1}$.

Thus $\mathbf A$ is uniform on the full product and
independent of $\widehat\omega$. Since
$b_z\equiv z\bmod N_0$, we also have the marginal bound
\[
 \Pr(A_j\ne g_j A)\le
 \Pr(F_j(\omega)\ne g_j A)+
 \frac{1}{N_0^d}\sum_{z\in B_{N_0}}
    \left[1-\prod_{\nu=1}^d
      \left(1-\frac{|(b_z)_\nu|}{M_0}\right)_+\right].
\]
Indeed, for fixed $z$ the product is the exact fraction of
the uniform box $B_{M_0}$ on which adding $b_z$ does not
wrap. This gives \eqref{inderror} by \eqref{shortrep},
with no factor $J_*$.

\subsection{Averaging at the split place}
\sectionopening{In this subsection, we average the coupled observations of Lemma~\ref{coupled} and bound the resulting pairing at the split place.}

Let $\jmath_q,b_q$ refer to the local space at $\mathfrak q$.
The following geometric property follows from
\eqref{stepjoins} and \eqref{localraycontract}.
For independent observation points $x,z$, including joint observations
in disjoint sets of independent variables, assume
\begin{equation}\label{obsflat}
 \operatorname{dist}(\gamma_x(t),\gamma_z(t))
 =t\operatorname{dist}(x,z)\qquad(t\ge0).
\end{equation}
We assume also that changes of variables act equivariantly on the
local space and preserve the origin.

\begin{lemma}\label{indavg}
For independent finite observations $A_1,\ldots,A_b$ of entropy
$\le T_0$ and a local point $v_0$, under \eqref{obsflat} one has
\[
 \sum_{j=1}^b b_q([A_j],v_0)\le
 \sqrt{bT_0}\operatorname{dist}(v_0,o).
\]
\end{lemma}
\begin{proof}
The image of the midpoint of $tx,tz$ is the midpoint of their images.
Indeed nonexpansion bounds the two half distances from above, and
\eqref{obsflat} forces equality.

Apply the midpoint inequality to
$v_0$ at time $2t$. Since $t(x\boxplus z)$ is that midpoint,
\begin{align*}
 t^2|x\boxplus z|^2-\operatorname{dist}(v_0,\gamma_{x\boxplus z}(t))^2
 \ge{}&\tfrac12\big(4t^2|x|^2-\operatorname{dist}(v_0,\gamma_x(2t))^2\big)\\
 &+\tfrac12\big(4t^2|z|^2-\operatorname{dist}(v_0,\gamma_z(2t))^2\big).
\end{align*}
Divide by $2t$ and let $t\to\infty$. Thus
\[
 b_q(x\boxplus z,v_0)\ge b_q(x,v_0)+b_q(z,v_0).
\]
Induct using the joint observation and apply Lemma~\ref{pairlemma}
with the norm $\sqrt{\sum_j\mathsf H(A_j)}$.
\end{proof}

For the application put $T_0=\mathcal T$, $T_0'=T_0^{20}$,
$J_*=\lceil T_0^8\rceil$. Choose $U$ to be the least power of $q$
above $T_0^a$ for a sufficiently large fixed $a\ge80$.
For the subsequent interpolation we take $a=20001$
as in Section~\ref{powercheck}, so
$U\ge (T_0')^{1000}$. For the averaging alone it
suffices that $U\ge T_0^{80}$ and $U\ge C_Lq$.

Given $M_i=N_0 2^{e(n_i)}$, take
\[
 B_0=U\lfloor M_i/(SU)\rfloor,\qquad M_0=SB_0.
\]
In particular $0\le M_i-M_0<SU$. We can arrange
\begin{equation}\label{qsizes}
 M_i-M_0\le T_0^{-50}M_i,\qquad
 N_0 q^{D/d}/M_0\le T_0^{-50},\qquad C_L q H\le B_0 .
\end{equation}

By the definition of $e(n_i)$ in Section~\ref{scales},
$M_i\ge N_0T^{c_0}q^{D/d}$. Thus the first bound implies the second
for $c_0>51(20c_1+2)$, since $T_0=T^{20c_1+2}$.
For the two remaining bounds take
$R'=\lceil Y^{2m}(\beta T_0')^{c_F}\rceil$ for any prescribed fixed
$c_F$, with $c_*$ chosen sufficiently large relative to $a,c_F,c_1$.
Indeed $q\le T_0$, $U\le T_0^{a+1}$, $D\le2m+1$ and
$T'\ge T_0'$ for sufficiently large $c_*$. Hence
\[
 \frac{M_i}{S^2R'}\ge
 \frac{(2Y)^{2m+2}(\beta T')^{c_*(2m+2)-c_F}}
      {2Y^{2m}T_0^{4(a+1)(2m+1)}} .
\]
Increasing $c_*$ before choosing $\beta$, we may make this
at least $T_0^{100}q$. As $S\ge U$ and $R'\ge1$, this gives
$SU/M_i\le T_0^{-100}$ and $B_0=M_0/S\ge M_i/(2S)\ge C_LqH$
for large $m$.

Write $\mathcal J_r(X;M)$ for the sum over automorphisms of the parts
associated to $\mathcal C_r$ evaluated at a uniform vector modulo $M$.
The construction of these parts is required to be simultaneous for
the comparisons that follow. Set
\[
 B=\mathcal J_D(\Xi_0;M_0),\qquad
 B'=\mathop{\boxplus}_{1\le k<D,\ \sigma\in G}
       \mathcal J_{D-k,\sigma}(\Xi_k;M_k),\qquad
 X_*=\mathop{\boxplus}_{0\le k<D,\ \sigma\in G}
       \mathcal J_{D-k,\sigma}(X_k;L_k).
\]
In particular
$A=[\Xi_0]_{N_0}$. Use the order of summation of the
construction for sums of parts of dependent variables.

\begin{proposition}[Averaging at the split place]\label{qaverage}
Assume the observation and cone properties above, $Dd\le T_0$,
$d\log M_i\le T_0$, \eqref{qsizes} and the following bounds.
\begin{align}
 |X_*|&\le2Dd\sqrt{T_0},\qquad
 ([A],B')_0\ge-Dd\kappa_0,\qquad
 Dd\kappa_0\le 1/(16T_0),\label{qnorm}\\
 \operatorname{dist}(\jmath_q(\beta(B\boxplus B')),\jmath_q(\beta X_*))
 &\le \beta(D/T_0'+20e'),\label{qbig}\\
 \operatorname{dist}(\jmath_q(\beta g_j X_*),\jmath_q(\beta X_*))
 &\le\beta(2D/T_0'+20De'),\qquad 0\le e'\le(T_0')^{-2}.\label{qsmall}
\end{align}
Then for sufficiently large $T_0$,
\[
 ([A],B)_0\le 1/(2T_0).
\]
\end{proposition}
\begin{proof}
Let $v_0=\jmath_q(\beta X_*)$.

The Lipschitz bounds are
\[
 |b_q(x,v)-b_q(x',v')|\le
 \operatorname{dist}(x,x')\operatorname{dist}(v,o)
 +|x'|\operatorname{dist}(v,v').
\]
The first term follows from \eqref{lipschitz} and the second by the
triangle inequality for distances in \eqref{buse}, after dividing
the difference of squares by $2t$ and taking the limit.
By \eqref{super}, Lemma~\ref{pairlemma} and \eqref{qbig},
\[
 \beta\big(([A],B)_0-Dd\kappa_0\big)
 \le b_q([A],v_0)+\sqrt{T_0}\,\beta(D/T_0'+20e').
\]

By equivariance $b_q([A],v_0)=b_q([g_j A],g_j v_0)$.
For the coupling of Lemma~\ref{coupled}, the disagreement probability
is $\le T_0^{-40}$ by \eqref{qsizes}. As in Lemma~\ref{wrapped},
\[
 \operatorname{dist}([g_j A],[A_j])\le
 2\sqrt{h(T_0^{-40})+T_0^{-40}T_0}\le T_0^{-18}.
\]
Use \eqref{qsmall}, average over $j$, and apply Lemma~\ref{indavg}.
Since $\operatorname{dist}(o,v_0)\le\beta |X_*|$, this gives
\begin{align*}
 ([A],B)_0
 &\le Dd\kappa_0+\sqrt{T_0}(3D/T_0'+20(D+1)e')\\
 &\qquad +\left(\sqrt{T_0/J_*}+T_0^{-18}\right)|X_*|\\
 &\le (16T_0)^{-1}+O(T_0^{-2}).
\end{align*}
\end{proof}

\subsection{Returning to the original modulus}
\sectionopening{In this subsection, we estimate the change in the pairing of Proposition~\ref{qaverage} when the modulus $M_0$ is replaced by $M_i$.}

We record explicitly which stability estimate is needed in passing
from $M_0$ back to $M_i$. Couple uniform $X\in B_{M_i}$ and
$X'\in B_{M_0}$ by retaining $X$ when it lies in $B_{M_0}$ and
sampling $X'$ afresh otherwise. Then $X'$ is uniform and
\[
 \Pr(X\ne X')=1-(M_0/M_i)^d\le dT_0^{-50}.
\]
Suppose the pairing for a uniform input depends only on its law and
that the construction satisfies the following comparison
for these two choices. With
$B_i^*=\mathcal J_D(X;M_i)$ and $B_0^*=\mathcal J_D(X';M_0)$,
\begin{align}
 ([\, [X]_{N_0}\,],B_i^*)_0
 &\le ([\, [X']_{N_0}\,],B_0^*)_0+
 40d e'\sqrt{T_0'}+4T_0^{-10}(|B_i^*|+|B_0^*|),\label{qstable}\\
 |B_i^*|+|B_0^*|&\le5T_0^2 .\notag
\end{align}
For large $T_0$ the error is at most
\[
 40d(T_0')^{-3/2}+20T_0^{-8}<\frac1{2T_0}
\]
by $e'\le(T_0')^{-2}$. Hence Proposition~\ref{qaverage} implies
\begin{equation}\label{singlepair}
 ([\, [X]_{N_0}\,],B_i^*)_0\le T_0^{-1}.
\end{equation}
The small probability of disagreement alone controls the observation
points. Stability of the $\mathcal J$ construction is a separate issue.

Finally suppose the points from the middle vectors, the extra digits
and the independent auxiliary family lie in the corresponding metric
product. Then
\[
 (Y_*,F_*)_0=\sum_{\alpha=(i,\lambda)}
 \left((B_{i,\lambda}^*,[\, [X_{i,\lambda}]_{N_0}\,])_0+h_i\right)
 \le N\sum_i h_i+kN/T_2 .
\]
Indeed the auxiliary family pairs with zero, and each extra digit
record pairs with itself. If
$|S|\le T_2^4$ and the middle sum has norm $\le T_2^3$, then
$|Y_*|^2\le T_2^8+T_2^6+kNz\le T_2^9$ for large $T_2$.
Thus \eqref{pair} follows with these additional bounds.

\subsection{Two recursions for a single local comparison}
\sectionopening{In this subsection, we reduce \eqref{qbig} and \eqref{qsmall} to a comparison on one rectangle by two recursions over the coordinates.}

The two metric estimates \eqref{qbig} and \eqref{qsmall} can be
reduced to changes in one coordinate. We state the common hypothesis
explicitly. Write $\nu(x)=\jmath_q(\beta x)$ and let
$\mathcal J(\mathbf V)$ denote the sum over $k<D$ and $\sigma\in G$
of the parts for vector $V_k$ with weight function $\mathcal C_{D-k}$
and its specified modulus. The ordering is kept fixed.

Thus
$\mathcal J(\mathbf X)=X_*$. For the first recursion use
$V_k=\Xi_k$. For the other two take $a=0,1$ and set
\begin{equation}\label{smallrec}
 V_D^{(a)}=aV_j,\qquad
 V_k^{(a)}=[X_k+\pi_k V_{k+1}^{(a)}]_{L_k}.
\end{equation}
Write $W$ for the fresh uniform $V_j$ of \eqref{gq}.
In both small recursions the underlying terminal observation is $W$, with
coefficient $a\pi_{D-1}$ in the last transition, even when $a=0$.
Conditional on $W$ and all later original inputs, each
$V_k^{(a)}$, $k<D$, is uniform in $B_{L_k}$ by translation.
At fixed $W$ the inverse is
$X_k=[V_k^{(a)}-\pi_kV_{k+1}^{(a)}]_{L_k}$.
For $a=0$ the observation remains $W$ although $V_D^{(0)}=0$.

\begin{arithinput}[Comparison on one rectangle]\label{qrect}
For each of the three vector families $\mathbf V$ above let
\[
 Q_k(\mathbf V)=\mathcal J(X_0,\ldots,X_{k-1},V_k,\ldots,V_{D-1})
 \qquad(0\le k\le D).
\]
Assume
\begin{equation}\label{qrectstep}
 \operatorname{dist}(\nu(Q_{k+1}(\mathbf V)),\nu(Q_k(\mathbf V)))
 \le\beta/T_0'\qquad(0\le k<D).
\end{equation}
The modulus follows the vector in this formula.
\end{arithinput}

In each comparison the reference variable
$X_k$ is independent of the earlier $X$'s and of all later inputs.
It is replaced, up to a small exceptional probability, by
$X_k+bV_{k+1}$, with $b=s$ or $\pi_k$ and
$\sigma_k(b)\in\mathfrak q$. For \eqref{smallrec} at $k=D-1$
use $b=a\pi_{D-1}$ with the extra uniform $V_j$.
The weight function at $k$ exceeds that at $k+1$ precisely by rectangle
$D-k$ at $\sigma_k$, with zero weight function at $D$.

For layer indicators
$f_k(r,\mu)$ and $f_{k+1}(r,\mu)$ in this component,
\begin{equation}\label{interlace}
 f_k(r+1,\mu)\le f_{k+1}(r,\mu)\le f_k(r,\mu).
\end{equation}
If their difference is nonzero, $\mu$ lies in an interval $(l,h']$
with
\[
 \beta\le l\le h'\le\beta T_0',\qquad
 h'/l\le v\le q(1-1/T_0').
\]
Indeed only the layer at the old height changes. The ratio is bounded
by the length estimate following \eqref{rectangles}. Thus the strict
margin in the choice of $v$ is used in the local comparison.

For the large recursion the probability that $X_k+s\Xi_{k+1}$
leaves $B_{M_k}$ is at most $d L_k/M_k=d/U$, by conditioning on
$X_k$. For one coordinate $x$ of $X_k$ the possible quotient
digits producing a wrap are precisely the last
$\lfloor x/s\rfloor$ of the $M_{k+1}$ digits.
Thus their conditional probability is at most
$L_k/(sM_{k+1})=1/U$.
For \eqref{smallrec} and $k<D-1$ the probability of a wrap
is $O_L(q L_{k+1}/L_k)=O_L(q/U^2)$. For $k=D-1$ it is
$O_L(q H/L_{D-1})=O_L(1/U)$.
The size ratios $L_k/M_{k+1}=U$ and $L_k/L_{k+1}=U^2$ explain why
two different moduli occur at each level. These checks concern the
inputs to the local comparison. They do not prove \eqref{qrectstep}.

\begin{proposition}\label{qtriangular}
Use the choices of $U,B_0,H$ in \eqref{qsizes}, with
$U\ge C_Lq$, and fix $0\le e'\le (T_0')^{-2}$.
Assume Input~\ref{qrect}, nonexpansion of $\jmath_q$,
equivariance of the parts and of $\jmath_q$ under
measure-preserving permutations acting by isometries, and
the following two properties of the parts.
\begin{enumerate}
\item Regrouping $\mathcal J(\boldsymbol\Xi)$ as $B\boxplus B'$
contributes at most $20e'$ in distance.
\item At the small moduli, two collections of independent uniforms
that disagree in each coordinate with probability at most $2Dd/U$
give points at distance at most $20e'$.
\end{enumerate}
Then \eqref{qbig} and \eqref{qsmall} hold.
\end{proposition}
\begin{proof}
By telescoping, the distance from $\nu(\mathcal J(\mathbf V))$ to
$\nu(X_*)$ is at most $D\beta/T_0'$ in all three cases. Regrouping
the first gives \eqref{qbig}.

For the second claim let $\gamma$ be the triangular permutation
$X_k\mapsto V_k^{(0)}$ fixing the fresh vectors. Then
$\gamma X_*=\mathcal J(\mathbf V^{(0)})$, whereas $\gamma g_j X_*$
uses $[V_k^{(0)}+P_k V_j]_{L_k}$ in coordinate $k$.
Compare these last inputs with $V_k^{(1)}$.
As long as $V_{k+1}^{(1)}=V_{k+1}^{(0)}+P_{k+1}V_j$
as representatives, the corresponding congruence at level $k$ follows
from $\pi_k P_{k+1}=P_k$, with $P_D=1$.

The failure of equality of representatives at a level can arise
from a wrap in $V_k^{(0)}+P_kV_j$. Since $V_k^{(0)}$ is uniform and
independent of $V_j$, the sum of these probabilities is bounded by
\[
 \sum_{k<D}d\,\max_{x\in B_H}\|P_k x\|_\infty/L_k\le 2Dd/U
\]
on increasing the fixed constant in Lemma~\ref{coupled}.
Apply property 2. Since $\gamma$ acts by an isometry,
\begin{align*}
 \operatorname{dist}(\nu(g_jX_*),\nu(X_*))
 &\le 20e'\beta+
 \sum_{a=0}^1\operatorname{dist}(\nu(\mathcal J(\mathbf V^{(a)})),\nu(X_*))\\
 &\le20e'\beta+2D\beta/T_0' .
\end{align*}
This implies \eqref{qsmall} since $D\ge1$.
\end{proof}

\section{Polynomial jets and loss of rank under reduction}\label{jets}
\sectionopening{In this section, we study the comparison in Input~\ref{qrect}.}

The method uses
homogeneous polynomials in two variables. Here we give the rank
arguments, conditional on the indicated properties of the ambient
spaces and their reduction maps. A finite-dimensional model is to
take subspaces of $E^e$ for a fixed vector space $E$, with
$\operatorname{rk}=\dim/\dim E$. The general construction allows
continuous ranks. Use rank one for a single coefficient and the sum
of the ranks on a product.

We use rank-nullity, the dimension
formula for sums and intersections, and continuity of rank on
directed joins. These joins are taken in the complete rank
lattice of Section~\ref{rankgraphs}.
We also use the usual kernel and image rules for scalar matrices on
these objects. For example, the kernel of evaluation at a point
consists of multiples of the linear form vanishing at that point.

\subsection{Saturation}
\sectionopening{In this subsection, we compute the ranks of saturated jets and show how saturation after reduction affects the defect entering Lemma~\ref{defectsum}.}

Index polynomials of degree $e-1$ by their $e$ coefficients in
$X^iY^{e-1-i}$, $0\le i<e$. A saturated family $\mathcal B$ consists
of subobjects $\mathcal B_e$ of the coefficient objects, with
$\mathcal B_0=0$, such that for every nonzero linear form $l$,
\[
 l^{-1}\mathcal B_{e+1}=\mathcal B_e.
\]
The inverse denotes inverse image under multiplication.
At a point $x$ let $E_x$ be the join of the evaluation images over
all degrees. Use coordinates $X-xY,Y$ at finite $x$ and $Y,-X$ at
infinity. Let $J_x(r)$ be the join of the images of the first $r$
coefficients in these coordinates, padded by zero for short polynomials.
In particular these are coefficients of powers in a local coordinate,
with no factorial denominators. The images increase with $e$ by
multiplication by the second coordinate.

\begin{lemma}\label{saturation}
Write $b_e=\operatorname{rk}\mathcal B_e$. Then
\begin{align*}
 \rho&=\sup_e(b_{e+1}-b_e)=\operatorname{rk} E_x,\\
 D(\mathcal B)&=\sup_e(e\rho-b_e)=\lim_{e\to\infty}(e\rho-b_e),\qquad
 \operatorname{rk} J_x(r)=r\rho .
\end{align*}
\end{lemma}
\begin{proof}
The kernel of evaluation at $x$ on $\mathcal B_{e+1}$ is a copy of
$\mathcal B_e$ by saturation. Thus the successive differences are
increasing and bounded by $1$. This proves the first two formulas.
The kernel of the first $r$ coefficients on $\mathcal B_{e+r}$ is
a copy of $\mathcal B_e$, by division $r$ times. Its image has rank
$b_{e+r}-b_e\to r\rho$.
\end{proof}

Assume $D(\mathcal B)<\infty$. Reduce the individual $\mathcal B_e$
to $A_e$ at the given place. We assume this preserves rank and order,
is compatible with direct products, and carries a constraint by an
integral matrix into the constraint by the reduced matrix. For example
\[
 \operatorname{red}(B\cap M^{-1}C)\subset
 \operatorname{red}(B)\cap\overline M^{-1}\operatorname{red}(C).
\]
Assume the $A_e$ are stable under multiplication by linear forms.

Write $\overline{\mathcal B}$ for their saturation, obtained by
adjoining all inverse images of $A_{e+m}$ under multiplication by
products of $m$ nonzero linear forms. Take the directed
join of these subobjects in each fixed length, ordering the products
by divisibility. For multiplication by a nonzero linear form $l$,
inverse image commutes with this join by continuity in rank.

The products divisible by $l$ are cofinal, which proves saturation. For any such
product $P$ the image of $P^{-1}A_{e+m}$ after multiplication by
all degree $t$ monomials lies, after applying $P$, in $A_{e+m+t}$.
In particular the rank parameter of the saturation is still $\rho$.
Here are details of this last assertion.

For a fixed $x$ and fixed $P$, let $W=P^{-1}A_{e+m}$.
Multiplying $W$ by the $t+1$ monomials of degree $t$ gives a sum
of rank at least $(t+1)\operatorname{rk}(\operatorname{ev}_x W)$.
Indeed in coordinates at $x$ order the monomials by their exponent
of the vanishing form. In descending order, each new summand adds at
least the rank of the corresponding leading coefficient.

Multiplication
by $P$ is injective, so this bound is at most
$b_{e+m+t}\le (e+m+t)\rho$. Let $t\to\infty$ at fixed $e,P$. Evaluation in length $e$
commutes with the directed join over $P$ by rank continuity.
Taking the join over $e$ now gives the upper bound $\rho$.
The opposite inequality follows from $\operatorname{rk}\overline{\mathcal B}_e
\ge b_e$ and $b_e/e\to\rho$.
Thus $0\le D(\overline{\mathcal B})\le D(\mathcal B)$.

\subsection{The defect of the jets before saturation}
\sectionopening{In this subsection, we compare the ranks before saturation with those of Lemma~\ref{saturation} and bound the total loss over a finite set of points.}

At a residue point $x$ let $J_x^0(r)$ be the jets of $A_e$ joined
over $e$, before saturation. Put
\begin{equation}\label{defect}
 o_x(\mathcal B,r)=r\rho-\operatorname{rk}J_x^0(r).
\end{equation}
The distinction
between $J_x^0$ and the jets of $\overline{\mathcal B}$ is essential.

\begin{lemma}\label{defectsum}
The defect is nonnegative, nondecreasing in $r$ and satisfies, for
any finite set $V$ of distinct residue points,
\[
 D(\overline{\mathcal B})+\sum_{x\in V}o_x(\mathcal B,r)
 \le D(\mathcal B).
\]
\end{lemma}
\begin{proof}
Inclusion in the saturated jets proves nonnegativity.
Truncation from $r+1$ to $r$ has kernel of rank $\rho$ on the
saturated jets by Lemma~\ref{saturation}. Its restriction has kernel
of rank at most $\rho$. Consequently
\[
 o_x(\mathcal B,r+1)-o_x(\mathcal B,r)
 =\rho-\big(\operatorname{rk}J_x^0(r+1)
            -\operatorname{rk}J_x^0(r)\big)\ge0 .
\]
Put $Q=r|V|$. The simultaneous jet map on
$\overline{\mathcal B}_{e+Q}$ has kernel of rank
$\operatorname{rk}\overline{\mathcal B}_e$, by division by the
product of the $r$th powers of the distinct vanishing forms.
On $A_{e+Q}$ each component image lies in $J_x^0(r)$. Consequently
\[
 b_{e+Q}\le \operatorname{rk}\overline{\mathcal B}_e
       +Q\rho-\sum_{x\in V}o_x(\mathcal B,r).
\]
Subtract from $(e+Q)\rho$ and take the limit.
\end{proof}

\subsection{Filtered intersections of jets and integration}
\sectionopening{In this subsection, we integrate the bounds for filtered jet intersections and apply Lemma~\ref{defectsum} to account for the loss at finite points and at infinity.}

Let $z$ be an integral filtration, $z(-n)=\top$, $z(n+1)=\bot$,
constant on $(j-1,j]$ for integer $j$. Set
\begin{align*}
 W_n(z)&=\prod_{j=0}^{2n-1}z(n-j),\\
 I_x(\mathcal B,z)&=\operatorname{rk}(J_x(2n)\cap W_n(z))-n\rho,\\
 P(E,z)&=\sum_{j=0}^{2n-1}\operatorname{rk}(E\cap z(n-j))
                   -n\operatorname{rk}E .
\end{align*}

\begin{lemma}\label{jetintersection}
For every point $v$ one has
\[
 I_x(\mathcal B,z)\le P(E_x,z),\qquad
 I_x(\mathcal B,z)-D(\mathcal B)\le P(E_v,z).
\]
If $x$ has integral coordinates in the chosen chart with reduction
$\bar x$, and $r\ge 2n$, then
\[
 I_x(\mathcal B,z)\le I_{\bar x}(\overline{\mathcal B},\bar z)
                              +o_{\bar x}(\mathcal B,r).
\]
\end{lemma}
\begin{proof}
In the first inequality filter by the number of initial zero
coefficients. In the $j$th quotient the leading coefficient belongs
to $E_x$ by saturation and to $z(n-j)$ by the imposed constraint.
This argument passes to directed joins by continuity of rank and
the dimension formula.

For the second inequality it suffices to treat $v\ne x$.
Inside $\mathcal B_e$, $1\le e\le 2n$, impose the conditions that
coefficient $j$ at $x$ belong to $z(n-j)$ for $0\le j<e$. Call the
result $C_e$. Evaluation at $v$ has image in $E_v\cap z(n-e+1)$
since the coefficient constraints are nested. Its kernel is obtained
from $C_{e-1}$ by multiplying by the linear form vanishing at $v$.
Indeed the constant coefficient of that form in the chart at $x$ is
nonzero.

In division, the $j$th coefficient is a linear combination
of the first $j+1$ old coefficients, hence still lies in $z(n-j)$.
With $C_0=0$, this proves
\[
 \operatorname{rk} C_{2n}\le\sum_{j=0}^{2n-1}
                 \operatorname{rk}(E_v\cap z(n-j)).
\]
On the other hand $\mathcal B_{2n}$ embeds in $J_x(2n)$ with
codimension $2n\rho-b_{2n}\le D(\mathcal B)$, giving the lower
bound
\[
 \operatorname{rk}C_{2n}\ge I_x(\mathcal B,z)+n\rho-D(\mathcal B).
\]

Finally let $M$ be the matrix of the jet map of length $2n$ in
degree $e-1$. Write $L=M\mathcal B_e$, $L'=\overline M A_e$.
The matrix is integral by the coordinate choice. Reduction of the
preimage constraint and rank-nullity give
\[
 \operatorname{rk}L-\operatorname{rk}(L\cap W_n(z))
 \ge\operatorname{rk}L'-\operatorname{rk}(L'\cap W_n(\bar z)).
\]
Take the limit in $e$, use $\operatorname{rk}J_x(2n)=2n\rho$,
and enlarge $J^0_{\bar x}(2n)$ to the saturated jets in the
intersection on the right. This gives the claimed error for $r=2n$.
Apply monotonicity for larger $r$.
\end{proof}

Let $\mathcal B(t)$ be a decreasing left-continuous
family taking finitely many values, each saturated
and of finite defect. On the two tails take the full
and zero families, respectively. Write
\begin{align*}
 D&=\int_\R D(\mathcal B(t))\dd t,&
 O_x(r)&=\int_\R o_x(\mathcal B(t),r)\dd t,\\
 I_x(z)&=\int_\R \big(I_x(\mathcal B(t),z)
                  -\mathbf1_{t<0}\operatorname{mean}(z)\big)\dd t .
\end{align*}
These integrands have bounded support.

Let $H_x$ be the filtration
obtained by evaluating the saturated reduction at $x$. Assume that
the pairing of two finite filtrations is the integral of their
intersection ranks with both zero-filtration terms subtracted. In
particular for an integral $z$ as above,
\[
 (H_x,z)_0=\int_\R
 \big(P(H_x(t),z)-\mathbf1_{t<0}\operatorname{mean}(z)\big)\dd t .
\]
This follows by writing $\operatorname{mean}(z)$ as a sum over unit
intervals and expanding the two centered indicators in the rank
integral. Assume reduction preserves ranks of the steps, hence means.

Let $V$ be a set of distinct finite residue points, with lifts
$\tilde v$. For integral $z,z_v$ of range at most $n$ and $r\ge2n$,
Lemmas~\ref{defectsum} and \ref{jetintersection} yield
\begin{align}
 I_\infty(z)-D+\sum_{v\in V}O_v(r)&\le(H_w,\bar z)_0
                     &&(w\in V),\label{inftyjet}\\
 I_{\tilde v}(z_v)&\le (H_v,\bar z_v)_0+O_v(r)
                     &&(v\in V).\label{finitejet}
\end{align}
Indeed, at infinity the error of reduction is at most $O_\infty(r)$.
Apply the second inequality of Lemma~\ref{jetintersection} to the
saturated reduction, then use Lemma~\ref{defectsum} with
$V\cup\{\infty\}$. At a finite point use the first inequality instead.

\section{The inequality at the endpoints of a rectangle}\label{rectangle}
\sectionopening{In this section, we compare the endpoint terms for one change
of rectangle in Input~\ref{qrect}. The estimates of
Section~\ref{jets} allow us to express the loss in terms of ranks.}

In one step of Input~\ref{qrect} write $T_*=T_0'$ and $[l,h']$
for the scale interval of the changed rectangle. We give the
calculation for any number $Q$ of distinct finite residue points
satisfying
\begin{equation}\label{margin}
 \beta\le l\le h'\le\beta T_*^2,\qquad
 \lambda=h'/l\le Q(1-1/T_*),\qquad Q\le T_* .
\end{equation}
For the split place take the $q$ points with lifts
$0,\ldots,q-1$, so $Q=q$. The new index $K=\lceil T_*^{60}\rceil$
counts interpolation conditions and is unrelated to the number of
copies used earlier.

\proofstep{The mass of a changed layer}
Multiply the layer indicators by $\beta$. For each coordinate $j$
let $M(j)$ be the mass obtained by summing over the automorphisms
and the layers and integrating with $\dd\mu/\mu$. Denote the changed
coordinate and its successor by $0,1$, the earlier
coordinates by $\mathcal A_2$ and the other later coordinates by
$\mathcal A_1$. Include the last zero weight function. By \eqref{interlace}
the difference of the scaled weight functions at $0,1$ is nonnegative
in the distinguished component and zero elsewhere.

Let $d_r(\mu)$
be this difference on layer $r$ and put
\begin{align*}
 D_1&=\sum_r\int_0^\infty d_r(\mu)\dd\mu,\qquad
 M_{\rm tot}=\sum_j M(j),\\
 L(t,\mathcal A)&=t\left(M(1)+\sum_{j\in\mathcal A}M(j)\right)
 +\sum_r\int_0^\infty d_r(\mu)\min(t,\mu)\frac{\dd\mu}{\mu}.
\end{align*}

\additionalresult
\begin{lemma}[Cancellation at the two endpoints]\label{endpointbalance}
For the difference of layers supported on $[l,h']$ and $\lambda=h'/l$,
\begin{equation}\label{rectidentity}
 L(h',\mathcal A_1)-D_1+\lambda L(l,\mathcal A_2)=h'M_{\rm tot}.
\end{equation}
\end{lemma}
\begin{proof}
On the support of $d_r$, $\min(h',\mu)=\mu$ and $\min(l,\mu)=l$.
Thus the integral terms at $h'$ and $l$ are respectively
$D_1$ and $l(M(0)-M(1))$. Dividing the left side of \eqref{rectidentity}
by $h'$ gives
\[
 M(1)+\sum_{j\in\mathcal A_1}M(j)
 +M(1)+\sum_{j\in\mathcal A_2}M(j)+M(0)-M(1)=M_{\rm tot}.
\]

\end{proof}\endgroup

\proofstep{Using all residue points}
Write $X$ for the input at the changed coordinate, uniform in $B_N$,
and $U_1$ for the input at its successor. Let $T_1^{\rm obs}$ record
the underlying uniforms of the later coordinates and $T_2^{\rm obs}$
those of the earlier ones, so that $X,T_1^{\rm obs},T_2^{\rm obs}$
are independent and $U_1$ is read from $T_1^{\rm obs}$.
In the last transition of \eqref{smallrec} take $U_1=V_j$
and multiplier $a\pi_{D-1}$, even when $a=0$.
In the large recursion the tail records the original
uniforms ending in $Z$, not just their recursive images. Set
\[
 F_1=[T_1^{\rm obs}],\qquad
 F_{2,v}=[([X+b_v U_1]_N,T_2^{\rm obs})],\quad
 F=[(X,T_1^{\rm obs},T_2^{\rm obs})].
\]
Here $b_v$ is the multiplier in the original coordinates and
$\tilde v=\sigma(b_v)$ is the lift of $v$ in the distinguished
component $\sigma$, as in Section~\ref{nonsplit}. Fix $T_1^{\rm obs}$.
Translation of $X$ by $b_v U_1$ modulo $N$ is a permutation
of $B_N$, with inverse given by subtraction.
Thus the two observations defining $F_1,F_{2,v}$ are independent
and together determine the observation defining $F$. In particular
$\bar F_1\boxplus\bar F_{2,v}=\bar F$ whenever reduction respects
this independent product. In the split case we take
$b_v=\tilde v\in\{0,\ldots,q-1\}$.

\begin{arithinput}[Interpolation estimates]\label{interpol}
For each change of rectangle considered here and each fixed
place, one can choose a single decreasing filtration by saturated
polynomial families as in Section~\ref{jets}, an error
$0\le E\le\beta^2 T_*^{30}$ and integral tests $z,(z_v)_{v\in V}$
of common range bound $n'$ such that, for every $v\in V$,
\begin{align}
 D&\le K D_1+E,\qquad |H_v|\le E/3,\label{jetdegree}\\
 I_\infty(z)&\ge K L(h',\mathcal A_1)-2E,\qquad
 I_{\tilde v}(z_v)\ge K L(l,\mathcal A_2)-2E,\label{jetlow}\\
 \operatorname{dist}(\bar z,h'\bar F_1)&\le3,\qquad
 \operatorname{dist}(\bar z_v,l\bar F_{2,v})\le3,\label{jetround}\\
 (H_v,\bar F)_0&\le K M_{\rm tot}+E/(\beta T_*^2).\label{jettop}
\end{align}
\end{arithinput}
One way \eqref{jettop} arises is through the opposite $F^-$.
If $\bar F\boxplus\overline{F^-}=0$, then \eqref{super} gives
$(H_v,\bar F)_0\le-(H_v,\overline{F^-})_0$. We bound the
latter using a sum of pairings with the $K$ interpolation data.

\begin{proposition}\label{ordbound}
Under Input~\ref{interpol}, the product identity for $\bar F$ and
\eqref{margin}, for $T_*\ge100$,
\[
 0\le O_v(r)\le\beta^2T_*^{40}\quad(v\in V,\ r\ge1).
\]
\end{proposition}
\begin{proof}
By monotonicity it suffices to treat $r\ge2n'$.
Write $\Sigma=\sum_{v\in V}O_v(r)$. Fix $w\in V$.
By \eqref{inftyjet} and \eqref{finitejet}, with the rounding losses
bounded using $3|H_w|\le E$,
\begin{align*}
 K(L(h',\mathcal A_1)-D_1)-4E+\Sigma
 &\le h'(H_w,\bar F_1)_0,\\
 K L(l,\mathcal A_2)-3E-O_w(r)
 &\le l(H_w,\bar F_{2,w})_0.
\end{align*}
Multiply the second line by $\lambda$ and add.

By \eqref{super} the
right side is at most $h'(H_w,\bar F)_0$. Lemma~\ref{endpointbalance}
and \eqref{jettop} cancel the terms of size $Kh'M_{\rm tot}$, giving
\[
 \Sigma\le\lambda O_w(r)+(5+3\lambda)E.
\]
Average in $w$ and apply \eqref{margin} to get
\[
 (1-\lambda/Q)\Sigma\le(5+3\lambda)E,\qquad
 O_v(r)\le\Sigma\le T_*(5+3T_*)E\le\beta^2 T_*^{40}.
\]
\end{proof}

\section{Comparing two lifts of the same residue}\label{lifts}
\sectionopening{In this section, we compare two lifts of the same residue.
Write $p$ for the rational prime in
this section, so $p=q$ in the application to Section~\ref{splitcost}.
Normalize the valuation at the unramified place by $v(p)=1$.}

\subsection{Length lost by evaluation}
\sectionopening{In this subsection, we bound the sum of the evaluation losses along an arithmetic progression in terms of the jet defect \eqref{defect}~(\S\ref{jets}).}

For an object $E$ let
$E^\circ$ denote its integral part. Write
$\ell(A:B)$ for the normalized length of $A/(A\cap B)$.
We use additivity on successive quotients, monotonicity, preservation
of inclusions by integral parts and
\[
 \ell(E^\circ:p^a E^\circ)=a\operatorname{rk}E\qquad(a\in\N).
\]
For $E'\subset E$ we use the same formula on
$E^\circ/(E')^\circ$ with rank $\operatorname{rk}E-\operatorname{rk}E'$.

\additionalresult
\begin{lemma}[Length at successive precisions]\label{lengthprecisions}
For $a,w\in\N$ and a sublattice $A\subset L$ of a pure lattice,
\begin{align*}
 \ell(A:p^aL)&\ge a\operatorname{rk}((A+pL)/pL),\\
 \ell(L:A+p^{aw}L)&\le w\ell(L:A+p^aL).
\end{align*}
\end{lemma}
\begin{proof}
The $i$th layer of the image of $A$ modulo
$p^a$ contains
\[
 (p^i A+p^{i+1}L)/p^{i+1}L\simeq (A+pL)/pL,\qquad 0\le i<a,
\]
under the identification of the successive layers by
multiplication on lifts. This gives the lower bound on summing.
For the upper bound each of the $w$ maps
\[
 L/(A+p^aL)\longrightarrow
 (A+p^{ia}L)/(A+p^{(i+1)a}L),\quad x\longmapsto p^{ia}x
 \quad (0\le i<w),
\]
is well defined and onto. Sum their length bounds. These
calculations use the pure lattice quotients of
Sections~\ref{rankgraphs} and~\ref{localrays}.
\end{proof}\endgroup

For a saturated family $\mathcal B$ and a lift $s$ let $E_s$ be its
evaluation object. Put $L_e(s)=\operatorname{ev}_s(\mathcal B_e^\circ)$
and define
\begin{equation}\label{loss}
 \lambda_s(\mathcal B,a)=\inf_e
 \ell\big(E_s^\circ:L_e(s)+p^a E_s^\circ\big),\quad
 \Lambda_s(a)=\int_\R\lambda_s(\mathcal B(t),a)\dd t .
\end{equation}
At integral truncation this is the local contribution.
It vanishes on the full and zero families. For the interpolating
steps generated by $W_e$ in Section~\ref{poly}, the evaluation
object and the jet object of length $h\ge1$ are already obtained
over the coefficient field in length $e+h-1$ for $e\ge1$,
by \eqref{finitejetlength}. Their integral parts are taken
\emph{after} forming these objects. The image of the integral
part of a coefficient space may be smaller, which is why
\eqref{loss} still takes an infimum.

\begin{lemma}\label{newton}
For $r\ge1$, $a\in\N$ and $u$ integral at the place,
\[
 \sum_{i=0}^{r-1}\lambda_{u+pi}(\mathcal B,a)
 \le 2r^2\rho+a\,o_{\bar u}(\mathcal B,r).
\]
\end{lemma}
\begin{proof}
Use $T=X-u$ in the affine chart. Divide by the monic polynomial
$\prod_{i=0}^{r-1}(T-pi)$ and keep the remainder of degree $<r$.
This is an integral linear map whose reduction is the first $r$
coefficients at $\bar u$. The evaluations at $u+pi$ factor through
it by the matrix $V=((pi)^j)_{0\le i,j<r}$.
Writing $b=p^{r-1}(r-1)!$, we have
\[
 bV^{-1}\text{ integral},\qquad
 w=v(b)=r-1+\sum_{j\ge1}\lfloor (r-1)/p^j\rfloor\le2r.
\]
Indeed the Lagrange denominators are
$(-1)^{r-1-i}p^{r-1}i!(r-1-i)!$, each dividing $b$.
This uses a common denominator for the inverse matrix.

If $a\le w$ the bound follows from $\lambda_s\le a\rho$.
Otherwise let $r_e$ be the rank of the image of $A_e$ under the
$r$-jet map at $\bar u$. Write $O$ for the ambient unit lattice, $A$ for the
image of $\mathcal B_e^\circ$ under the remainder map.
Let $P_i=E_{u+pi}^\circ$ and write $M$ for the remainder
matrix in the variable $X-u$. In the chosen component,
\[
 \ell(A:pO^r)
   =\operatorname{rk}\big(\iota(M)R_\iota(\mathcal B_e)\big)
   =r_e .
\]
Indeed the image modulo $p$ splits into the images for
the residue embeddings over this prime, as in the proof of
\eqref{embedloss}. Their ranks agree by \eqref{frobregular},
and the component length is divided by the residue degree.
The reduced matrix is Taylor truncation at $\bar u$,
acting on the reduced coefficient space before saturation.
Only $M\bmod\mathfrak p$ enters this calculation. For
$u$ integral at $\mathfrak p$ choose a matrix over
$\mathcal O_L$ lifting this reduction entry by entry.
The difference maps the local unit lattice into $pO^r$
since the place is unramified. The integral matrix
calculation in the proof of \eqref{embedloss} therefore
gives the same length at precision one.

The matrix $bV^{-1}$ acts
on the ambient power $O^r$. It need not preserve the
product of the $P_i$. For $a>w$ it gives
\[
 \ell(VA:p^aO^r)\ge\ell(bA:p^aO^r)
 =\ell(A:p^{a-w}O^r)\ge(a-w)r_e
\]
by Lemma~\ref{lengthprecisions}. On the other hand
$P_i\cap p^a O=p^aP_i$ by \eqref{componentpure}.
Projection to all coordinates therefore gives
\[
 \ell(VA:p^aO^r)
 \le\sum_{i<r}\ell(L_e(u+pi):p^aP_i)
 =ra\rho-\sum_{i<r}\ell(P_i:L_e(u+pi)+p^aP_i).
\]
Taking the infimum separately in each loss gives
\[
 \sum_{i<r}\lambda_{u+pi}(\mathcal B,a)\le ra\rho-(a-w)r_e .
\]
Let $e\to\infty$ and use $r_e\to r\rho-o_{\bar u}(\mathcal B,r)$.

Explicitly, the bound in the limit is
\[
 wr\rho+(a-w)o_{\bar u}(\mathcal B,r)
 \le 2r^2\rho+a\,o_{\bar u}(\mathcal B,r).
\]
\end{proof}

Suppose $\mathcal B(t)$ is full for $t\le-KR_0$ and zero for
$t>KR_0$. Take $a=2(R_0+1)$.
Integrate the estimate on $(-KR_0,KR_0]$, where
$\rho\le1$, and take a minimum over the $r$ lifts
only after integration.
This gives $s=u+pi$ for some $0\le i<r$ with
\begin{equation}\label{goodlift}
 \Lambda_s(a)\le4r K R_0+\frac{2(R_0+1)}r O_{\bar u}(r).
\end{equation}
Here $K R_0$ bounds the sum of the ranges at the interpolation points.

\subsection{An integral filtration test}
\sectionopening{In this subsection, we use integral filtrations to compare evaluations at two points, retaining the valuation of their difference in the pairing defined by \eqref{buse}~(\S\ref{geometry}).}

Let $z$ be integral of range $R$ and put $a=2R$.
Take distinct $s,t$ integral at the place in the chosen affine chart,
with $w=v(s-t)\ge1$. Put $U_i=z(R-i)$ for $0\le i<a$ and
$U_i=\top$ for $i\ge a$. Write $L(z,w)$ for the lattice generated by
the $p^{wi}U_i^\circ$, $0\le i\le a$. We use the uncentered lattice
here. Centering will subtract $w\operatorname{mean}(z)$ from the
corresponding degree per unit rank.

\begin{lemma}\label{evloss}
With $I_t$ the intersection of jets at $t$,
\[
 \ell(E_s^\circ:L(z,w))
 \le w\big(R\rho-I_t(\mathcal B,z)+\lambda_s(\mathcal B,2R)\big).
\]
\end{lemma}
\begin{proof}
Write $J=J_t(a)$ and let $N$ denote multiplication by the local
variable modulo its $a$th power. We have $NJ\subset J$ by closure
under multiplication by linear forms. Set
\[
 F_i=J\cap\prod_{j=0}^{a-1}U_{i+j}\quad(0\le i\le a).
\]

Then
\[
 F_a=J,\qquad F_i\subset F_{i+1},\qquad NF_{i+1}\subset F_i.
\]
Evaluate these truncated polynomials at $s-t$ modulo $L(z,w)$.
The image of $F_0^\circ$ is zero. Multiplication by $s-t$ takes
the image of $F_{i+1}^\circ$ into that of $F_i^\circ$, since the
omitted last term belongs to $p^{wa}\top^\circ\subset L(z,w)$.
Thus each successive image quotient is killed by $p^w$.
The quotient at step $i$ is a quotient of
\[
 F_{i+1}^\circ/(F_i^\circ+p^wF_{i+1}^\circ),
\]
whose length is $w(\operatorname{rk}F_{i+1}-\operatorname{rk}F_i)$
by the length rule for nested integral parts.
Summing, the length of the image of $J^\circ$ is at most
\[
 w(\operatorname{rk}J-\operatorname{rk}F_0)
 = w(R\rho-I_t(\mathcal B,z)).
\]
Every polynomial
in $\mathcal B_e^\circ$ evaluates modulo $L(z,w)$ through these
truncated coefficients, since the chart change is integral.
Passing from $L_e(s)$ to $E_s^\circ$ contributes at most
$\ell(E_s^\circ:L_e(s)+p^{wa}E_s^\circ)$.
Take the infimum in $e$ and use the second inequality of
Lemma~\ref{lengthprecisions} with $a=2R$.
\end{proof}

Suppose the local pairing on these lattices is computed by integrating
the degree of intersection. More precisely, if
$Y_s$ is the evaluation filtration and $Y_s^\circledast$ its centered
part, the formula needed is
\begin{align}
 b(Y_s^\circledast,\jmath(w z^\circledast))
 =\int_\R\big[ w(R-\operatorname{mean}(z))\rho(t')
 -\ell(E_s(t')^\circ:L(z,w))\big]\dd t'.\label{localdegree}
\end{align}
The integrand vanishes at a full step by the centering term.
Lemma~\ref{evloss} therefore gives
\begin{equation}\label{offeval}
 b(Y_s^\circledast,\jmath(z^\circledast))\ge
 I_t(z)-\operatorname{mean}(z)\operatorname{mean}(Y_s)-\Lambda_s(2R).
\end{equation}
Indeed the first two terms obtained after division by $w$ are the
integral of $I_t(\mathcal B(t'),z)-\operatorname{mean}(z)\rho(t')$.
Also $v\mapsto b(Y_s^\circledast,v)$ is concave on geodesics.

To see this, write \eqref{buse} as the limit of
$|Y_s^\circledast|(T|Y_s^\circledast|-
\operatorname{dist}(v,\gamma_{Y_s^\circledast}(T)))$
by factoring the difference of squares. Distance is convex, so the
limit is concave. Its value at the origin is zero. Hence the pairing
at time $1$ is at least $1/w$ times the pairing at time $w$.

\subsection{A common nearby evaluation}
\sectionopening{In this subsection, we use \eqref{goodlift} to compare two lifts through a common evaluation and specify the interpolation data needed for \eqref{qrectstep}~(\S\ref{splitcost}).}

Put $K=\lceil T_*^{60}\rceil$ as before and choose $R_0\in\N$
with $R_0\le3\beta T_*^6$. Assume the family of Input~\ref{interpol}
has range at most $KR_0$. By Lemma~\ref{saturation} all evaluations
$Y_s$ have the same step ranks and hence the same mean and norm.
Write
\[
 y_s=K^{-1}Y_s^\circledast,\qquad |y_s|=r_0\le R_0 .
\]
For the desired lifts $t,t'$ assume the following additional
interpolation inequality, for $u=t,t'$ and any integral test $z$
of range $R_0+1$:
\begin{equation}\label{contact}
 I_u(z)-\operatorname{mean}(z)\operatorname{mean}(Y_u)
 \ge K r_0^2-K r_0\operatorname{dist}(z^\circledast,y_u).
\end{equation}
This requires the evaluation points to
avoid the interpolation points.

\begin{proposition}\label{twolifts}
Let $\bar t=\bar t'=v\in V$. Under \eqref{contact} and
\eqref{localdegree}, for every $r\ge1$,
\begin{equation}\label{twoliftbound}
 \operatorname{dist}(\jmath(y_t),\jmath(y_{t'}))^2
 \le 4\left(4R_0+8r R_0+\frac{4(R_0+1)}{rK}O_v(r)\right).
\end{equation}
\end{proposition}
\begin{proof}
Choose $s$ as in \eqref{goodlift} with $u=t$. For $u=t$ or $t'$
round the jumps of $Y_u/K$ down to integers to obtain $z$ with
$\operatorname{dist}(z^\circledast,y_u)\le1$.

This follows in the
fixed flag metric since centering is orthogonal projection there.
If $u\ne s$, combine \eqref{offeval} and \eqref{contact}.
The two means of the evaluations agree, so homogeneity gives
\[
 b(y_s,\jmath(z^\circledast))\ge
 r_0^2-r_0-\Lambda_s(2R_0+2)/K.
\]
Moving the test to $\jmath(y_u)$ contributes at most another $r_0$.
Use the upper bound of \eqref{metricbound} to obtain
\[
 \operatorname{dist}(\jmath(y_s),\jmath(y_u))^2
 \le4R_0+2\Lambda_s(2R_0+2)/K .
\]
The same bound holds trivially for $u=s$. Apply the triangle
inequality through $s$, then \eqref{goodlift}.
\end{proof}

In a single change of variables let the two multipliers be $b,b'$,
both vanishing after application of $\sigma_k$ and reduction at
$\mathfrak q$. The comparison uses $t=\sigma_k(b)$ and
$t'=\sigma_k(b')$, with $b'=0$ for the recursions above.
The interpolation family is required to have
\begin{equation}\label{interpolmatch}
 \operatorname{dist}(\jmath(y_t),\nu(Q_k))\le\beta/T_*^9,\qquad
 \operatorname{dist}(\jmath(y_{t'}),\nu(Q_{k+1}))\le\beta/T_*^9 .
\end{equation}

For the split comparison take $T_*=T_0'$, $Q=q$,
$t=\sigma_k(b_k)$ and $t'=0$. In either recursion assume
\eqref{jetdegree}--\eqref{jettop} and \eqref{interpolmatch}
for one family whose nodes avoid $t,t'$ over the field. Then
Proposition~\ref{contactproof} gives \eqref{contact} at both
points. At the fixed place they reduce to $0$.
Use \eqref{localdegree} from \eqref{raydegree}.
For $T_*\ge100$ and $\beta\ge T_*^{200}$ take
$r=\lceil\beta/T_*^{10}\rceil$. Then
$\beta/T_*^{10}\le r\le2\beta/T_*^{10}$.
By Propositions~\ref{ordbound} and~\ref{twolifts},
\[
\begin{aligned}
 d(\jmath(y_t),\jmath(y_{t'}))^2
 &\le16R_0+32rR_0+
       \frac{16(R_0+1)}{rK}O_0(r)\\
 &\le48\beta T_*^6+(192+64)\beta^2 T_*^{-4}
 \le304\beta^2 T_*^{-4}.
\end{aligned}
\]
Thus \eqref{interpolmatch} gives \eqref{qrectstep}, since
\[
 d(\nu(Q_k),\nu(Q_{k+1}))
 \le18\beta T_*^{-2}+2\beta T_*^{-9}
 \le\beta/T_*.
\]
The family may depend on $k$ and on the recursion.
The normalized points in $Q_k$ and $Q_{k+1}$ remain fixed.

\section{Constructing the filtered polynomial family}\label{poly}
\sectionopening{In this section, we address \eqref{contact} and the degree part of
Input~\ref{interpol}. We continue to assume the rank and filtration
rules above. In the finite-dimensional model all
saturations in this section are saturations inside a vector space
of polynomials. For the continuous rank setting we specify the
properties needed of these operations.}

\subsection{Conditions at the interpolation points}
\sectionopening{In this subsection, we impose the Taylor coefficient conditions required for \eqref{interpolmatch}~(\S\ref{lifts}) and compute the eventual growth of the ranks.}

Let $a_1,\ldots,a_K$ be distinct finite points in characteristic
zero. For \eqref{interpolmatch} they can be chosen among the integers
$-K-2,\ldots,-1$, avoiding $t,t'$ since there are two spare points.
At $a_i$ prescribe an integral filtration $z_i$ of range $R_i$,
where $R_i\le R_0$. Write $R=\sum_i R_i$ and $\mu_i=\operatorname{mean}(z_i)$.
In this section $R_i$ refer only to the interpolation data.

Put $W_0=0$. For $e\ge1$ let $W_e$ consist of the
polynomials of degree $<e$ satisfying
\begin{equation}\label{polypres}
 [T^j]f(a_i+T)\in z_i(R_i-j)\qquad(1\le i\le K,\ 0\le j<2R_i).
\end{equation}
Zero coefficients beyond the degree cause no constraint. For a point
$x$ off the $a_i$, evaluation on $W_e$ has kernel $(X-x)W_{e-1}$
by triangular division. The leading coefficient satisfies the same
rank formula by evaluation at infinity. Hence
\[
 r_e=\operatorname{rk}W_e-\operatorname{rk}W_{e-1}
   =\operatorname{rk}\operatorname{ev}_x W_e,\qquad 0\le r_e\le1.
\]
Multiplication by scalar polynomials preserves the conditions with
the degree adjusted.

The inclusions $W_e\subset W_{e+1}$ give $r_e\le r_{e+1}$ by
evaluation at the same $x$. For $e\ge2R$ simultaneous Taylor
expansion is onto the product of jet spaces by the Chinese
remainder theorem. The codimension imposed at $a_i$ is
\[
 \sum_{j=0}^{2R_i-1}\big(1-\operatorname{rk}z_i(R_i-j)\big)
 =R_i-\mu_i .
\]
Adding over $i$ gives
\begin{equation}\label{hilbert}
 \operatorname{rk} W_e=e-\sum_i(R_i-\mu_i)=e-R+\sum_i\mu_i .
\end{equation}

For a real $b$ let $e=\max(0,R-\lceil b\rceil+1)$.
Use the saturated family $\mathcal B(b)$ generated by $W_e$.
For $e=0$ this is the zero family. Otherwise, in
length $m\ge e$, put
\[
 M_m=\sum_{i=0}^{m-e} X^i W_e
\]
in the affine chart, padding each summand to length $m$.
Use $M_m=0$ for $m<e$. Take the directed saturation of $M$
by products of nonzero linear forms as in Section~\ref{jets}.

The same construction works over any infinite coefficient field,
using distinct points rational over that field of the projective line. Choose the
point at infinity off the prescribed points and any additional
point required to be finite. A change of local parameter and
trivialization acts on the first $r$ coefficients by an invertible
lower triangular matrix. Since the permitted subobjects increase
with the coefficient index, both this matrix and its inverse preserve
the conditions. In particular the residue calculations use the
ambient infinite field of Section~\ref{realinterp}, even when the
points themselves belong to its prime field.

Fix a point $x$ off the nodes. Use a chart in which $x$ and
all nodes are finite, possible over the infinite fields here.
For $m>e$ the kernel of evaluation on $M_m$ is
$(X-x)M_{m-1}$. Indeed, write a polynomial in the kernel as
\[
 \sum_{i=0}^{m-e}(X^i-x^i)f_i+\sum_{i=0}^{m-e}x^i f_i,
                  \qquad f_i\in W_e .
\]
After division by $X-x$ the first sum belongs to $M_{m-1}$.
The second sum lies in $W_e$ and vanishes at $x$, so its
quotient belongs to $W_{e-1}\subset W_e$. The reverse
inclusion follows by multiplication. These substitutions are
finite linear operations as in Section~\ref{rankgraphs}.
Evaluation on $M_m$ has image $\operatorname{ev}_x W_e$, whence
\[
 \operatorname{rk}M_m=\operatorname{rk}W_e+(m-e)r_e
                         \qquad(m\ge e).
\]

Write $A^{(e)}$ for the saturation generated by $W_e$.
Multiplication by either homogeneous coordinate carries
$W_e$ into $W_{e+1}$. Dividing in $A^{(e+1)}$ shows that
$W_e\subset A^{(e+1)}_e$, whence
$A^{(e)}\subseteq A^{(e+1)}$ by saturation.

It follows that $\rho(\mathcal B(b))=r_e$. Indeed the monomial
estimate of Section~\ref{jets} applied to $P^{-1}M_{n+\deg P}$
bounds the rank of its evaluation by
$\lim_{t\to\infty}\operatorname{rk}M_{n+\deg P+t}/(t+1)=r_e$.
Take the directed joins and use the reverse bound from $W_e$.
For any $h\ge1$, successive division on $M_{e+h}$ gives
\[
 \operatorname{rk}J_{x,h}(M_{e+h})
       =\operatorname{rk}M_{e+h}-\operatorname{rk}M_e=h r_e ,
\]
where $J_{x,h}$ takes the first $h$ Taylor coefficients.
By Lemma~\ref{saturation} this image is already the full jet
space of $\mathcal B(b)$ at $x$. It is generated over the
truncated local ring by the jets of $W_e$, since the multipliers
of degree at most $h$ realize every scalar jet of length $h$.
This argument uses a spare point only for division on $M$.
The rank formula for the saturated family holds at every point.

Let $Y_x(b)$ be the evaluation of $\mathcal B(b)$ at $x$.
Off the interpolation points this is $\operatorname{ev}_x W_e$.
At every point its rank is $r_e$ by saturation, taking $r_0=0$.
The family decreases with $b$, and is zero for $b>R$ and full for
$b\le-R$. For fullness use the multiples of
$\prod_i(X-a_i)^{2R_i}$ in $W_{2R+1}$ and saturate.
In particular $\operatorname{mean}(Y_x)=\sum_i\mu_i$ by
\eqref{hilbert}. The defect $D(\mathcal B(b))$ is finite since its
space of length $m\ge e$ has rank at least
$\operatorname{rk}W_e+(m-e)r_e$ for $e\ge1$.

\subsection{The degree and the sum of the jet intersections}
\sectionopening{In this subsection, we integrate the rank identity for simultaneous jet conditions and use Lemma~\ref{jetintersection} to bound the defect in \eqref{jetdegree}~(\S\ref{rectangle}).}

\additionalresult
\begin{lemma}[Simultaneous jet conditions]\label{jointjetconditions}
For a saturated family $\mathcal A$ of rank parameter $\rho$ and
finite defect, one has
\begin{equation}\label{rr}
 \lim_{m\to\infty}
 \left(\operatorname{rk}(\mathcal A_m\cap W_m)-(m-R)\rho\right)
 =\sum_i I_{a_i}(\mathcal A,z_i)-D(\mathcal A).
\end{equation}
\end{lemma}
\begin{proof}
By division at the distinct nodes the simultaneous jet map on
$\mathcal A_m$, $m\ge2R$, has kernel of
rank $\operatorname{rk}\mathcal A_{m-2R}$. Its image has rank
tending to $2R\rho$ and is contained in $\prod_i J_{a_i}(2R_i)$,
which has exactly this rank. Write $U_m$ for the image,
$J=\prod_i J_{a_i}(2R_i)$ and $C=\prod_i W_{R_i}(z_i)$. Then
\[
 0\le\operatorname{rk}(J\cap C)-\operatorname{rk}(U_m\cap C)
 \le 2R\rho-\operatorname{rk}U_m\longrightarrow0.
\]
By the definition of $I_{a_i}$,
\[
 \operatorname{rk}(J\cap C)=R\rho+\sum_i I_{a_i}(\mathcal A,z_i).
\]
Adding $\operatorname{rk}\mathcal A_{m-2R}=(m-2R)\rho-D(\mathcal A)+o(1)$
proves \eqref{rr}.
\end{proof}\endgroup

Apply Lemma~\ref{jointjetconditions} with $\mathcal A=\mathcal B(b)$.
For $m\ge e\ge1$,
\[
 \operatorname{rk}(\mathcal A_m\cap W_m)=
 \operatorname{rk} W_e+(m-e)r_e .
\]
The space $M_m$ of polynomial multiples is contained in
$\mathcal A_m\cap W_m$ and has the indicated rank.
For the upper bound evaluate at $x$ off the interpolation points.
The image has rank at most $r_e$, while the kernel divides into
$\mathcal A_{m-1}\cap W_{m-1}$. Repeat down to $e$.
Since the steps of $Y_x$ are nested,
\[
 P(Y_x(b),Y_x)=\sum_{j=1}^{2R}\min(r_e,r_j)-Rr_e
   =\operatorname{rk} W_e+(R-e)r_e .
\]
The same identity holds for the two tails by \eqref{hilbert}.
Integrating \eqref{rr} in $b$, subtracting the same mean on both
sides on $b<0$, gives
\begin{equation}\label{interenergy}
 |Y_x|^2=\sum_i I_{a_i}(z_i)-D.
\end{equation}

By the upper bound in Lemma~\ref{jetintersection},
$I_{a_i}(z_i)\le(Y_{a_i},z_i)_0\le |Y_x|\,|z_i|$, since the
norm depends only on the ranks. Consequently
\begin{equation}\label{degreeproof}
 D\le \tfrac12\left(K\sum_i|z_i|^2-|Y_x|^2\right).
\end{equation}
Indeed $2|Y_x||z_i|\le K^{-1}|Y_x|^2+K|z_i|^2$.
If a number $M_2$ satisfies
\[
 K^2|z_i|^2\le K^2 M_2+E,\qquad
 |Y_x|^2\ge K^2 M_2-2K D_1-E ,
\]
then $D\le K D_1+E$. This gives the first inequality
of \eqref{jetdegree}. The bound on $|H_v|$ and the two
norm estimates just used remain to be verified for the
chosen data.

\subsection{A lower bound for the pairing after reduction}
\sectionopening{In this subsection, we restrict \eqref{polypres} to a coefficient subspace to bound the pairing of the reduced filtration from below.}

Fix a subobject $C$ of the coefficient space. The constraints
\eqref{polypres} restricted to coefficients in $C$ give for $m\ge2R$
\[
 \operatorname{rk}(W_m\cap C^m)=(m-R)\operatorname{rk}C+
                      \sum_i P(C,z_i).
\]
This follows from the same simultaneous jet map used for
\eqref{hilbert}, now on $C^m$.
Reduce the spaces $W_m\cap C^m$ and evaluate at any finite residue
point $v$.

We give sufficient conditions for the following inequality:
\begin{equation}\label{oppositered}
 \sum_i (z_i,z)_0\le (H_v,\bar z)_0 .
\end{equation}
Put $d_m=\operatorname{rk}(W_m\cap C^m)$ and $d_0=0$.
For $m\ge1$ the rank of the image of the leading coefficient on
$W_m\cap C^m$ equals $d_m-d_{m-1}$ by dropping the top coefficient.
Multiply this space by $1,X,\ldots,X^j$ and take the sum. Its rank
is at least $(j+1)(d_m-d_{m-1})$ by taking leading coefficients
in increasing degrees.

This sum lies in
$\mathcal B(R-m+1)_{m+j}\cap C^{m+j}$.
After reduction it lies in
$\overline{\mathcal B}(R-m+1)_{m+j}\cap\bar C^{m+j}$
and retains its rank. The intersection on the latter side is the
degree piece of a saturated family. Its evaluation is contained
in $H_v(R-m+1)\cap\bar C$. Divide by $m+j$ and let $j\to\infty$
to obtain
\[
 d_m-d_{m-1}\le\operatorname{rk}(H_v(R-m+1)\cap\bar C).
\]
Summing from $1$ to $2R$ gives
$\sum_i P(C,z_i)\le P(\bar C,H_v)$.

Apply this to $C=z(t)$ and integrate, subtracting the common
negative-tail term since $\operatorname{mean}(H_v)=\sum_i\mu_i$.
This proves \eqref{oppositered} for finite $z$, and by continuity
for limits when reduction is nonexpanding. In particular it supplies
the pairing comparison used after Input~\ref{interpol}.

\subsection{Differentiation away from the interpolation points}
\sectionopening{In this subsection, we multiply the divided derivatives by powers of a polynomial vanishing at the finite nodes to preserve \eqref{polypres} and prove \eqref{contact}~(\S\ref{lifts}).}

We prove \eqref{contact} by a coefficient calculation valid in
every characteristic. Given $z$,
define a filtration on $m$ coefficients by
\[
 L_m(z)(a)=\prod_{j=0}^{m-1} z(a-j).
\]
Thus $L_m(0)$ is the order of vanishing filtration.
For a finite point $x$ off the interpolation points let
$J_m(b)=J_x(\mathcal B(b),m)$ denote the filtration on the
$m$-jets. In particular
\begin{equation}\label{jetnorm}
 |J_m|^2=m|Y_x|^2,\quad
 \deg J_m=m\operatorname{mean}(Y_x),\quad
 \operatorname{dist}(L_m(z),L_m(z'))=\sqrt m\,\operatorname{dist}(z,z').
\end{equation}
Here $\deg$ denotes the first moment for the rank measure
of mass $m$. In particular the constant part of $J_m$ is
$\operatorname{mean}(Y_x)$ and
\[
 |J_m^\circledast|^2=m\bigl(|Y_x|^2-\operatorname{mean}(Y_x)^2\bigr).
\]
The first two statements follow from
$\operatorname{rk}J_m(b)=m\operatorname{rk}Y_x(b)$, and the third
uses the product metric.

\begin{lemma}\label{derivative}
For $K\ge2$ and every $b$, in any characteristic,
\[
 J_m(b)\subset \prod_{j=0}^{m-1}Y_x(b-(K-2)j).
\]
\end{lemma}
\begin{proof}
Send one prescribed node to infinity, keeping $x$ finite.
In each degree the change of chart acts on the local expansion
by substitution of a parameter of order one and multiplication
by a unit. Both it and its inverse preserve the nested conditions
of \eqref{polypres}. With the new finite nodes $a_i$ put
\[
 P(X)=\prod_{i=1}^{K-1}(X-a_i),\qquad
 D_j f(X)=P(X)^j[T^j]f(X+T).
\]
At a finite node $a_i$, a term of order $h$ in $f$ gives zero
for $h<j$, and otherwise has order at least $h-j+j=h$ after
applying $D_j$. At infinity the term $X^{e-1-h}$ maps to a
polynomial of degree at most
\[
 e-1-h-j+(K-1)j=e+(K-2)j-1-h .
\]

It thus has order at least $h$ in the reversed coefficients
of length $e+(K-2)j$. This proves
$D_j W_e\subseteq W_{e+(K-2)j}$. For
$e=R-\lceil b\rceil+1\ge1$ evaluate at $x$ and divide by
$P(x)^j\ne0$. Truncated polynomial multiples preserve the
resulting nested conditions, so jet generation gives the claim.
The same triangular argument returns to the original chart.
The case $e\le0$ is empty.
\end{proof}
No factorials have been inverted. If $K=1$, retain the finite
node $a_1$ and take $P=X-a_1$. Then
$P^j[T^j]f(X+T)\in W_e$ for $f\in W_e$, since the degree
does not increase and the order at $a_1$ does not decrease.
This implies the weaker shift $j$.

We use the rule for two finite filtrations that $A\boxplus B$ has
step at $t$ given by the join of $A(a)\cap B(b)$ for $a+b\ge t$.
Its mean is the sum of the means by the two-chain rank
formula \eqref{gridflag}. This calculation uses only the
intersections and their ranks, without choosing complements.
Under this rule
\begin{equation}\label{jetadd}
 L_m(0)\boxplus K^{-1}J_m=L_m(K^{-1}Y_x).
\end{equation}
Indeed a jet in $L_m(0)(a)\cap J_m(Kb)$ has its first
$j_0=\min(m,\max(0,\lceil a\rceil))$ entries zero.
Division by the vanishing form $j_0$ times places the remaining
entries in the shorter jet of the same step, by saturation.

For $j_0\le j<m$, Lemma~\ref{derivative} bounds entry $j$ by
\[
 Y_x(Kb-K(j-j_0))\subset Y_x(K(a+b-j)).
\]
Thus the left side is stepwise contained in the right side.
Their means agree by \eqref{jetnorm}. Equality follows by
faithfulness of rank and left continuity.
More generally the identical inclusion and mean calculation give
\begin{equation}\label{sharpjetadd}
 L_m(0)\boxplus \nu^{-1}J_m=L_m(\nu^{-1}Y_x)
 \qquad(K\ge2,\quad \nu>0,\quad \nu\ge K-2),
\end{equation}
since $Y_x(\nu b-(K-2)(j-j_0))\subseteq Y_x(\nu(a+b-j))$.

\begin{lemma}\label{jetlimit}
For integral $z$ of range $n$ we have
\[
 I_x(z)=\lim_{m\to\infty}\frac{(J_m,L_m(z))_0-(J_m,L_m(0))_0}{m}.
\]
\end{lemma}
\begin{proof}
For a fixed step $\mathcal B(b)$ of rank parameter $\rho$, consider
the difference in intersection ranks of $J_m(b)$ with
$L_m(z)(i)$ and $L_m(0)(i)$ for integers $i$.
For $n\le i\le m-n$, the former intersection first imposes $i-n$
zero entries, then the $2n$ conditions of $W_n(z)$ and then no
further conditions. Dividing out the initial zeros and projecting
the shorter jet to $2n$ coefficients gives rank
\[
 (m-i-n)\rho+\operatorname{rk}(J_x(2n)\cap W_n(z))
 =(m-i)\rho+I_x(\mathcal B(b),z).
\]
Indeed, writing $J_j=J_x(\mathcal B(b),j)$ and $a=i-n$,
truncation $J_m\to J_a$ is onto by the definition as a directed
join. Its kernel contains the shift of $J_{m-a}$ by $a$ places,
by multiplication by the vanishing form. Both have rank
$(m-a)\rho$, hence coincide. The map from $J_{m-a}$ to $J_{2n}$
is likewise onto, with kernel of rank $(m-i-n)\rho$.

The second intersection has rank $(m-i)\rho$. Outside this interior
range there are at most $4n+2$ possibly nonzero differences, each
bounded by $2n$ since the constraints differ on at most $2n$ entries.
The sum divided by $m$ tends to $I_x(\mathcal B(b),z)$.
In the pairing formula the mean correction divided by $m$ is exactly
$\mathbf1_{b<0}\operatorname{mean}(z)$. Integrate in $b$, using
the finite number of steps and cancellation on the tails.
\end{proof}

The proof of Lemma~\ref{jetlimit} used only the truncation
and rank identities for saturated steps. It therefore applies
to every finite filtration by saturated families with the
specified tails, at prescribed points as well as elsewhere.

\begin{proposition}\label{contactproof}
The interpolation family just constructed satisfies \eqref{contact}.
\end{proposition}
\begin{proof}
Put $Y=Y_x$. With $J_m$ as test point,
\eqref{jetadd} and the identity for pairing with a summand give
\[
 (J_m,L_m(Y/K))_0-(J_m,L_m(0))_0=|J_m|^2/K.
\]
One may also use the lower bound from \eqref{super} here.
Translating $Y/K$ by a constant $c$ translates $L_m(Y/K)$ by the
same constant, changing the pairing by $cm\operatorname{mean}(Y)$.

Take $c=\operatorname{mean}(z)-\operatorname{mean}(Y)/K$.
The distance from the translated point to $L_m(z)$ is
$\sqrt m\,\operatorname{dist}(z^\circledast,Y^\circledast/K)$.
The two test flags have equal means, so their constant contributions
to the pairing cancel. The Lipschitz estimate therefore uses the
centered norm $|J_m^\circledast|=\sqrt m\,|Y^\circledast|$.
This uses the orthogonal product of constants with centered flags.
Divide by $m$ and apply Lemma~\ref{jetlimit}:
\[
 I_x(z)-\operatorname{mean}(Y)\operatorname{mean}(z)
 \ge \frac{|Y^\circledast|^2}K
       -|Y^\circledast|\operatorname{dist}(z^\circledast,Y^\circledast/K).
\]
This is \eqref{contact}.
\end{proof}

\paperpart{Local comparisons and simultaneous approximation}\label{part:local}

\section{Simultaneous approximation of the two arrays}\label{arrays}
\sectionopening{In this section, we return to the height bounds in \eqref{debit}~(\S\ref{heights}). They must hold with the
same $r_\alpha$ in both constructions. The point of sampling twice is
that each sampling variable can be used for a different rounding.}

For a grid weight function $t_i$ represent a column of height $b$ by the
indicators $1_{d'<b}$, $0\le d'<2m$. Thus our two arrays are
\begin{align*}
 A_i(d',u)&=1_{d'=0}1_{E_\alpha<u\le R_\alpha},\\
 B_i(d',u)&=1_{\beta<u\le E_\alpha}1_{d'<t_i(u)-t_i(vu)},\\
 B_i^0(d',u)&=1_{u\le j_0} B_i(d',u).
\end{align*}
Here $d'$ is a layer index, unrelated to $[L:\Q]$.
For any array $D$ use the norm
\[
 \|D\|_{\log}^2=\sum_{i,d'}\int_0^\infty D_i(d',u)^2\,\frac{\dd u}u .
\]
The following construction has squared error $o(k/m^4)$, the error
allowed before passing to the global distance. Choose $m^6\le P<2m^6$
a power of two and $\eta\le m^{-40}$. Define
\[
 \psi_\alpha(x)=\min(1,(Px-\alpha)_+),\qquad 0\le\alpha<P.
\]
For $x\in[0,1]$ put $j=\lfloor Px\rfloor$ and $r=Px-j$.
Then
\[
 \psi_\alpha(x)=\mathbf1_{\alpha<j}+r\mathbf1_{\alpha=j},\qquad
 \sum_{\alpha=0}^{P-1}\psi_\alpha(x)=Px,\qquad
 \sum_{\alpha=0}^{P-1}(\psi_\alpha(x)-\mathbf1_{Px>\alpha})^2\le1 .
\]

\subsection{Two adjacent intervals}
\sectionopening{In this subsection, we round the endpoints of two adjacent intervals on a logarithmic grid and bound the error used in Proposition~\ref{arraysclose}.}

Use $\delta=m^{-40}$, $u_*=j_0/2$ and
$t(u)=\lfloor\delta^{-1}\log(u/u_*)\rfloor$.
Let $\pi$ be any probability on integers $|l|\le\lceil1/(20\delta)\rceil$.
For the height estimates we shall take the masses proportional to
$e(\exp(l\delta))$, with $e$ defined in Section~\ref{primitivecost}.
Put $s=t(M)$, $t'=t(a)$ and
\[
 U(u)=\sum_l\pi_l1_{s+l\le t(u)<t'+l},\qquad
 V(u)=\sum_l\pi_l1_{l\le t(u)<s+l}.
\]
Let $l_\alpha$ be the smallest integer with
$\sum_{l\le l_\alpha}\pi_l>\alpha/P$. Round
$u_*\exp((s+l_\alpha)\delta)$ and
$u_*\exp((t'+l_{P-1-\alpha})\delta)$ upwards to grid points
$E_\alpha,R_\alpha$ respectively. For large $m$ these lie in
$[0.8M,1.3M]$ and $[0.8a,1.3a]$. Set $r_\alpha=R_\alpha/a$.

\begin{lemma}\label{roundends}
For these endpoints, with $I=\int_0^\infty U(u)\dd u$,
\begin{align*}
 \sum_\alpha\int_0^\infty
   (\psi_\alpha(U(u))-1_{E_\alpha<u\le R_\alpha})^2\frac{\dd u}u
 &\ll 1+P\eta,\\
 \sum_\alpha\int_{j_0}^\infty
  (\psi_{P-1-\alpha}(V(u))-1_{u\le E_\alpha})^2\frac{\dd u}u
 &\ll 1+P\eta,\\
 PI&\le\sum_\alpha R_\alpha+O(a).
\end{align*}
\end{lemma}
\begin{proof}
Write $F(b)=\sum_{l\le b}\pi_l$. Around the first transition,
$U=F(t(u)-s)$ and $V=1-U$. Around the second,
$U=1-F(t(u)-t')$.

The two transition regions are disjoint and each
has bounded logarithmic length. Off them, for $u\ge j_0$, the values
are zero or one. Also $U=0$ below $j_0$.
Before grid rounding the indicator for index $\alpha$ at the rising
edge is $1_{\alpha<PF(t(u)-s)}$, and at the falling edge it is
$1_{P-1-\alpha\ge PF(t(u)-t')}$. The reversal of the index at
the upper endpoint makes both lists decreasing in $\alpha$.
The difference from $\psi_\alpha(U)$ has at most one nonzero
coordinate at either edge.

For $V$ use
$\psi_{P-1-\alpha}(1-x)=1-\psi_\alpha(x)$.
The endpoints themselves have measure zero. Rounding moves each
endpoint by at most $\eta$ on the logarithmic scale. This proves
both error bounds. Integrating the first comparison before rounding
against $\dd u$ contributes $O(a)$ in absolute error summed over the
indices, since each transition is supported below $2a$.
Dropping the subtracted lower endpoints and rounding the upper ones
up gives the last assertion.
\end{proof}

\subsection{Approximating the inner layers by intervals}
\sectionopening{In this subsection, we express the inner layers of the iteration in Lemma~\ref{iteration} as intervals and apply Lemma~\ref{roundends} to both arrays.}

We use the grid of Section~\ref{scales}. In particular,
for $A=b+b'+3$ and $k_0=\lceil m^{b+2}\rceil$,
\[
 v\ge(1-6/m)m^{2A-1}>8k_0m^2
\]
for sufficiently large $m$. This is the separation needed
even on the part of the support below $j_0/3$.

Take $k_0=\lceil m^{b+2}\rceil$ and $y_0=1/(2k_0)$. For
$2\le l\le B_0$ define
\[
 c_l=\frac{l+5}{l+1},\qquad
 \lambda_l=\frac{c_l M_0 r_\alpha w}{2l},\qquad
 g_l(u)=2\min(1,k_0u/\lambda_l)-1-2u/\lambda_l .
\]
In the iteration of Lemma~\ref{iteration} use boundary increment
$(g_l(u))_+$ and subtraction $e_l/c_l=1/(2(l+5))$.
Denote its output after $N_l$ steps by $Z_{d'}(l,u)$ and put
\[
 D_{\alpha,d'}(u)=H^{-1}\sum_{l=2}^{B_0}
 \log(1+1/l)\,8e_l c_l Z_{d'}(l,u).
\]

The positive
part of the increment can be omitted when $g_l(u)<0$, since in
that case the iteration stays zero. We have
\begin{align}
 0\le D_{\alpha,d'}(u)&\le C_{d'}(u/(r_\alpha w))/H,\notag\\
 D_{\alpha,d'}(u)&= C_{d'}(u/(r_\alpha w))/H
                  \quad (u\ge j_0/3).\label{exactinner}
\end{align}
Indeed $c_l(g_l(u))_+\le(c_l-4lu/(M_0r_\alpha w))_+$, with
equality for $u\ge\lambda_l/k_0$. Also
$\max_l\lambda_l\ll mw$, and the iteration is homogeneous in its
two parameters. In particular $D\le1$ since $c_l^2\le49/9<6$ and
$\sum_l\log(1+1/l)<\log M_0$.
It vanishes for $u\le\beta$ by
$\min_l\lambda_l\gg w$, $k_0\beta/w\ll m^2/v$.

For $i=(\alpha,j)$ set
\begin{align*}
 \widetilde A_i(d',u)&=1_{d'=0}\psi_\alpha(U(u)),\\
 \widetilde B_i(d',u)&=\min\{1,\ B_i^0(d',u)
  +1_{d'=0}\psi_{P-1-\alpha}(V(u))
  +\psi_j(D_{\alpha,d'}(u))\}.
\end{align*}

\begin{proposition}\label{arraysclose}
For $b\ge2$ and the choices above,
\[
 \|\widetilde A-A\|_{\log}^2+
 \|\widetilde B-B\|_{\log}^2
 \ll Pm\ell+k m\eta=o(k/m^4).
\]
\end{proposition}
\begin{proof}
The $A$ term is $O(P(1+P\eta))$ by Lemma~\ref{roundends}.
On $(0,j_0]$ the term $B_i^0$ is exact. For $u\le j_0/3$ the
summand involving $V$ is zero by its support. For $j_0/3<u\le j_0$
one has $vu>R_\alpha$, whence $B_i^0=1_{d'<n_i}$ and the zeroth
layer is filled.

If $\psi_j(D_{\alpha,d'}(u))>0$ there, then
$C_{d'}(y_0)>\tau_j$ by \eqref{exactinner} and monotonicity.
Thus $d'<n_i$. For $u\le j_0/3$ the same argument needs the
additional check $t_i(vu)=0$ wherever $D_{\alpha,d'}(u)>0$.
In fact a positive term requires $g_l(u)>0$ for some $l$.
Since $2l<M_0/2$ and $c_l>1$, this gives
\[
 \frac{u}{r_\alpha w}>
 \frac{\lambda_l}{2k_0r_\alpha w}
 =\frac{c_l M_0}{4lk_0}>\frac1{k_0}>y_0,\qquad
 \frac{vu}{R_\alpha}>\frac{v}{k_0m^2}>1.
\]
Thus $C_{d'}(y_0)>\tau_j$ also in this case. In every case the
truncation preserves the exact value below $j_0$.

Above $j_0$, first replace the $V$ term by
$1_{d'=0}1_{u\le E_\alpha}$, with squared error $O(P(1+P\eta))$ since
truncation is $1$-Lipschitz. The last term vanishes for $u>E_\alpha$
by $E_\alpha/(r_\alpha w)\ge m/3$. For $j_0<u\le E_\alpha$ the
zeroth layer is now exact and $t_i(vu)=0$. At each $d'\ge1$ the
target on $(u_l,u_{l+1}]$ is
\[
 1_{C_{d'}(u_l/(r_\alpha w))>\tau_{j+1}}.
\]
For fixed $\alpha,d',u$ the sum over $j$ of absolute errors is
bounded by
\[
 1+P(D_{\alpha,d'}(u_l)-D_{\alpha,d'}(u)).
\]
Put $x=D_{\alpha,d'}(u_l)$. The initial comparison is
between $\psi_j(x)$ and $\mathbf1_{Px>j+1}$. When
$Px$ is a positive integer the error is one at $j=Px-1$
and zero elsewhere. Otherwise only the fractional entry
can contribute. Since $D_{\alpha,d'}$ decreases above
$j_0$, the sum of the changes of the ramps is
$P(D_{\alpha,d'}(u_l)-D_{\alpha,d'}(u))$.
Integration contributes at most $2\ell+P\eta$ by telescoping the
decreasing function on this interval. The absolute errors dominate
their squares. Summing over $\alpha,d'$ gives the claim.
\end{proof}

\subsection{Approximation at the auxiliary primes}
\sectionopening{In this subsection, we use the three height estimates of Input~\ref{threecost} to bound the errors of approximation averaged over the auxiliary primes.}

Here $p'$ denotes a member of $\mathcal S$. Use the probability
$\log p'/\Lambda$. Write $r_{p'}$ for the reduction at its chosen
prime ideal. For an array $D$ with $n$ layers, decreasing in $d'$,
and independent uniform residues $E_i'$ modulo $(p')^n$, write
$\Gamma_{p'}(D,E')$ for the following local sum.
It takes the differences $D_i(j-1,\cdot)-D_i(j,\cdot)$ on
$(1,p')$, $1\le j\le n$, with $D_i(n,\cdot)=0$, and applies to each
the filtration for the projection of $E_i'$ to $j$ digits. Sum first
over $j$ for each $i$, then over $i$. The metric property we need is
\begin{equation}\label{coneisom}
 \operatorname{dist}(\Gamma_{p'}(D,E'),\Gamma_{p'}(D',E'))^2
 \le\|D-D'\|_{\log}^2 .
\end{equation}
For bounded measurable nonnegative arrays decreasing in
the layer index, put $a_{ij}=D_i(j-1)-D_i(j)$ and
define $a'_{ij}$ similarly. In \eqref{zgram} use one
residue $E'_i$ and its projections at all smaller depths.
Then
\[
 \sum_{j,k=1}^n\min(j,k)a_{ij}a'_{ik}
 =\sum_{r=1}^n
   \left(\sum_{j\ge r}a_{ij}\right)
   \left(\sum_{k\ge r}a'_{ik}\right)
 =\sum_{r=1}^nD_i(r-1)D'_i(r-1).
\]
The digit flags have zero projection. Thus the independent
product over $i$ gives equality in \eqref{coneisom} with
the integrals restricted to $(1,p')$. We may omit all
trailing zero layers by projecting the same residue.

For fixed moduli $Q_i$ take independent uniform vectors $X_i$
modulo $Q_i$ in an integral basis. Take the representatives with
coordinates in $\{0,\ldots,Q_i-1\}$ and apply the chosen field
automorphism. A system $E'$ as above is admissible at
tolerance $\xi$ if each coordinate agrees with the specified
reduction of this representative with probability at least $1-\xi$.
At a split prime the reduction has a unit coefficient in some basis
coordinate.

The uniform distribution on $Q_i$ consecutive integers
reduced modulo $(p')^n$ has total variation distance at most
$(p')^n/Q_i$ from uniform, by counting complete blocks.
Conditioning on the other coordinates and coupling the remaining
one therefore gives admissible $E'$ for $\xi=\tau$ when
$(p')^n\le\tau Q_i$ for every $i$. In this construction the
pairs $(X_i,E'_i)$ may be taken independently. In the estimate
below we require only the product law of $X$, the product law
of $E'$ and the individual bounds on disagreement.

Write $\mathcal C(D;B_*,e_*)$ if for every such system $X$ there
is one rational $y$ of range $S^3$ and height at most $B_*$ and numbers
$f(p')\ge0$ satisfying
\begin{align*}
 \mathbb E_{p'} f(p')&\le e_*,\\
 \operatorname{dist}(r_{p'}y,\Gamma_{p'}(D,E'))&\le f(p')
 \quad\text{for every $E'$ admissible at tolerance $S^{-20}$.}
\end{align*}
Here $S$ is a numerical parameter, distinct from the independent
summand used in $Y_*$. The uniformity in $E'$ is needed in passing
from local to global approximation.

\begin{arithinput}[Bounds for three families]\label{threecost}
For some fixed integer $c\ge 31$, put $S=m^{40c}$,
$b\ge 40c^2+10$, $b'\ge40$ and take the powers in
Section~\ref{scales} sufficiently large. Use the law $\pi$ of
Section~\ref{primitivecost}.
Fix one field automorphism throughout. In the first assertion
take $Q=Q(n)$, $0\le n\le 2m$, for $U$ and $Q=Q_*$ for $V$.
All four assertions use the same height and the same weighted
set of primes. The rational point and its error function may
depend on the input tuple but are chosen before the admissible
residues. In the last assertion the truncation is at modulus
$Q_*$ and depth $2m$.
Assume the following assertions about $\mathcal C$.
\begin{enumerate}
\item For $W=U,V$ put $t_W=a,M$ respectively. The family
$1_{d'=0}\psi_\alpha(W)$, $0\le\alpha<P$, at common modulus $Q$ has
one-layer height bound and error
\[
 P\left(\log Q\int W(u)\dd u+O(t_W\ell^c)\right),
 \qquad m^{-30}.
\]

For $V$ at $Q_*$ allow extension by zero to $2m$ layers.
\item At fixed $\alpha$, the family $\psi_j(D_{\alpha,d'})$ for
$0\le j<P$ at $Q_*$ has height bound $O(Pa\ell^c)$ and error $m^{-30}$.
\item Each $B_i^0$ at $Q_*$ has height bound at most $M$ and error
$m^{-38}$.
\item For the families in the preceding three assertions,
combine disjoint groups on at most $k$ independent
variables by adding the individual height and error bounds,
with additional terms $O_L(S^{31})$ and $O_L(S^{-1})$,
respectively, for the whole grouping. At modulus $Q_*$
and depth $2m$ the same bounds apply to adding the
three grouped arrays on the same tuple and truncating
their sum at one. The grouping for $U$ uses the moduli
$Q(n_i)$ and depth one.
\end{enumerate}
\end{arithinput}
The last operation involves a
nonlinear truncation. The metric inequality alone does not imply it.

\begin{proposition}\label{arraycost}
Under Input~\ref{threecost} both approximating arrays satisfy
$\mathcal C$ with error $O(m^{-24})$ and height bounds
\[
 U_A=\sum_i R_i\log Q(n_i)+O(ka\ell^c),\qquad
 U_B=O(ka\ell^c).
\]
\end{proposition}
\begin{proof}
For $\widetilde A$ fix $j$. All $n_i=T_{\tau_j}(y_0)$ in the
group coincide. Thus by Lemma~\ref{roundends} the first height bound summed
over $j$ is bounded by
\[
 \sum_j\log Q(n_i)\left(\sum_\alpha R_\alpha+O(a)\right)
 +O(ka\ell^c).
\]

The extra term is $O(Pam\ell^2)$ by \eqref{logq}, absorbed since
$P\ge m$. For $\widetilde B$ take the $V$ family with reversed
order for each $j$. Its total height bound is
$O(kM(m\ell^2+\ell^c))$ since $V\le1$ and is supported below $2M$.
For the other two parts we get $O(ka\ell^c)$ and $kM$.
Here $M=a/m$, so the $V$ contribution is $O(ka\ell^c)$.
The additional height bounds are negligible by $\beta\ge S^{31}$, and
\[
 Pm^{-30}+km^{-38}+S^{-1}\ll m^{-24}.
\]
This proves the bounds, hence \eqref{costs} by \eqref{logq}.
\end{proof}

\subsection{Recovering the global distance}
\sectionopening{In this subsection, we combine the local approximation bounds of Proposition~\ref{arraycost} with the loss under reduction to estimate the global distance for each array.}

Suppose that
for the exact array $D=A$ or $B$ we have centered points $J_i(X_i)$
with rational approximations of range and height at most $\mathcal G$ at
distance $e_0$. Write $\mathcal J$ for their prescribed sum.
Assume outside a set of probability $\le e_0$ for each $i$ that
\[
 \operatorname{dist}(r_{p'}J_i(X_i),\Gamma_{p'}(D_i,E_i'))\le e_0
\]
for each admissible residue at tolerance $\tau$.

We use two further hypotheses.
\begin{enumerate}
\item The sum $\mathcal J$ has a rational approximation of range $2F$,
height at most $I_0$ and error $20ke_0$, where
\[
 F=k(\mathcal G+2),\qquad
 I_0=k\mathcal G+C_0 k F\log(2F/e_0).
\]
Writing $X$ for this approximation, assume
\[
 d\left(r_{p'}X,\mathop{\boxplus}_i r_{p'}J_i(X_i)\right)
       \le20ke_0+e_0/4
\]
outside a set of probability at most $e_0/4$.
\item Given two rational approximations of range at most $R-2\xi$
and height bounds $B_1,B_2$, one can move each by at most $2\xi$ to $y_1,y_2$
so that
\begin{align}
 \operatorname{dist}(y_1,y_2)^2&\le
 \operatorname{dist}(r_{p'}y_1,r_{p'}y_2)^2+8R f_0(p'),\notag\\
 \sum_{p'\in\mathcal S}f_0(p')\log p'
 &\le d(B_1+B_2+2C_0 R^2/\xi),\qquad f_0\ge0 .
 \label{redloss}
\end{align}
Here the factor $d$ converts the place weights into $\log p'$.
\end{enumerate}
Use nonexpansive reduction and the sum distance bound by the sum
of distances.

In all applications we increase the exponent $a_0$ in
Proposition~\ref{cluster} so $\Lambda\ge\mathcal G^{1000}$.
We require
\[
 \mathcal G\ge\max\{S^{50},e_0^{-1},T,(4a)^4\},\qquad \tau\le S^{-20}.
\] These strengthenings are consistent since $\beta$
and $\mathcal G$ are chosen before $a_0$. Also
$S^c\le k_0$, $8k_0m^2\le v$, $2mw\le k_0j_0$ and
$k_0(k_0 S)^c\le\beta$ after increasing $s$ in Section~\ref{scales}.
In particular $k\le T$, $e_0\le m^{-30}$ and $ke_0=o(1)$.

\begin{lemma}\label{globaldistance}
With these properties, \eqref{coneisom} and Input~\ref{threecost},
$\mathcal J$ admits an approximation of range $S^3$, height at most $U_A$
or $U_B$ respectively and distance at most $\epsilon\sqrt{k}$.
\end{lemma}
\begin{proof}
Take the point $y$ from Proposition~\ref{arraycost}, with
$B_*=U_A$ or $U_B$, $e_*\ll m^{-24}$. By Markov's inequality
$f(p')\le2e_*+e_0$ off a set of probability $\le1/2$.
We use the lower bound for the original moduli in
Section~\ref{scales}. For $n=1$ in list $A$ and $n=2m$
in list $B$ it gives, at every sampled prime,
\[
 \frac{(p')^n}{Q_i}\le\frac{(2Y)^{2m}}{W_0}
 \le\beta^{-1}\le\tau\le S^{-20}.
\]
Lemma~\ref{jointcoupling} therefore gives one product
tuple of uniform residues for each array on a refinement
retaining its original variables. It is admissible for
both the individual estimates and the estimate defining
$\mathcal C$. The approximating flag and its error
function were fixed before this refinement.

Outside the other exceptional sets above, choose jointly admissible
$E'$ at tolerance $\tau$ and use the triangle inequality to obtain
\[
 \operatorname{dist}(r_{p'}y,r_{p'}X)
 \le 2e_*+e_0+\|\widetilde D-D\|_{\log}
       +ke_0+20ke_0+e_0/4 .
\]

Apply \eqref{redloss} to $y$ and the approximation to $\mathcal J$
with
\[
 R=2F+1,\qquad \xi=e_0/64,\qquad K=e_0^2/(512R).
\]
The probability that $f_0>K$ is at most
\[
 \frac{d(B_*+I_0+2C_0 R^2/\xi)}{K\Lambda}=o(1),
\]
since $B_*\le\mathcal G$, $R\ll\mathcal G^2$ and $I_0\ll\mathcal G^5$.
Thus some $p'$ satisfies all bounds, as $1/2+(k+1/4)e_0+o(1)<1$.
Taking square roots in \eqref{redloss} and removing the two
perturbations on both sides gives
\begin{align*}
 \operatorname{dist}(y,\mathcal J)
 &\le \operatorname{dist}(r_{p'}y,r_{p'}X)
        +20ke_0+8\xi+\sqrt{8RK}\\
 &\le \|\widetilde D-D\|_{\log}+2e_*+64ke_0
 =o(\epsilon\sqrt{k})
\end{align*}
by Proposition~\ref{arraysclose}.
\end{proof}

The prime used to bound the distance can depend on the
two fixed approximants. In particular we retain $y$ with
its original height bound. For the choices of
Proposition~\ref{arraycost} the steps are words by
Lemma~\ref{finitecostflags}. Subtracting the mean preserves
the height, increases the range to at most $2S^3$, and
contracts distance to the centered target. The invariant
projection is corrected separately before the copies
are added.
Lemma~\ref{globaldistance} concerns a single copy of the family. Its use for
$N$ copies and the simultaneous index contribution at the places of
$\mathcal P_1\cup\mathcal P_2$ require additional arguments.

\section{One local estimate for many copies}\label{copies}
\sectionopening{The local lower bound \eqref{singleb} concerns one copy
at one place. Proposition~\ref{manydebit} uses it at every place
with a single approximant to $\mathop{\boxplus}_l J_l$.
For disjoint input blocks and vanishing invariant projections
the global squared distances add by \eqref{exactdisjoint}
and \eqref{conemetric}. Proposition~\ref{positiveflat}
gives the local formula for the observation directions.}

\subsection{The change in the local pairing}
\sectionopening{The error in Lemma~\ref{addb} depends on
$\Delta_\iota(u,x)$ and vanishes when the local and global
pairings agree.}

Write
$\Delta_\iota(u,x)=b_\iota(u,\jmath(x))-(u,x)_0\ge0$ and suppress
the subscript. We use that the geodesic from $x$ to $z$ at time $s$
in the filtration cone is $(1-s)x\boxplus sz$.
\begin{lemma}[Addition in the second argument]\label{addb}
For centered points $y,x,u$ one has
\[
 b(y,\jmath(x\boxplus u))
 \ge b(y,\jmath(x))+(y,u)_0-|y|\sqrt{2\Delta(u,x)}.
\]
\end{lemma}
\begin{proof}
The function $n\mapsto b(y,n)$ is concave on geodesics by
\eqref{buse} and convexity of squared distance.

It is
$|y|$-Lipschitz by the triangle inequality in the same limit.
Let $0<s<1$, $t=1/s$, $w=(1-s)x\boxplus u$, and let $n_s$ divide
the segment from $\jmath(x)$ to $\jmath(tu)$ at parameter $s$.
Writing $d_0,d_1$ for the two distances, CAT$(0)$ comparison gives
\begin{align*}
 d_1(\jmath(w),n_s)^2
 &\le (1-s)s^2 d_0(x,tu)^2+s(1-s)^2 d_0(x,tu)^2\\
 &\qquad -s(1-s)d_1(\jmath(x),\jmath(tu))^2\\
 &=s(1-s)\left(d_0(x,tu)^2-d_1(\jmath(x),\jmath(tu))^2\right)
 \longrightarrow 2\Delta(u,x).
\end{align*}

Here we used nonexpansion of $\jmath$ and then \eqref{buse}.
Since $d_0(w,x\boxplus u)\le s|x|$, the asserted bound follows from
\[
 b(y,n_s)\ge(1-s)b(y,\jmath(x))+s b(y,\jmath(tu))
 \ge(1-s)b(y,\jmath(x))+(y,u)_0
\]
and the Lipschitz estimate.
\end{proof}

For a partition observation $u=[A]$ and a centered point
$x$ on an independent factor we prove the following identity for every
unramified $\iota$ used here. Realize $A$ and the finite
input determining $x$ on disjoint boxes by matching fibres
as in Section~\ref{experimenttransport}. Take $b$ copies $A_j$
on fresh disjoint boxes by permutations fixing that input.
Since $x$ is fixed over the input, equivariance fixes
$\jmath(x)$ under all these permutations.

The proof of
Lemma~\ref{indavg} applies at $\iota$ by
\eqref{localraycontract} and \eqref{stepjoins}, with
$v_0=\jmath(x)$. Hence
\begin{equation}\label{indlocalzero}
  0=(u,x)_0\le b_\iota(u,\jmath(x))
    =\frac1b\sum_{j=1}^b b_\iota([A_j],\jmath(x))
    \le |x|\sqrt{\mathsf H(A)/b}.
\end{equation}
The first equality is \eqref{exactdisjoint} since
$\Pi[A]=0$. Let $b\to\infty$. This works for any
finite law on the box, even with unequal fibre sizes.

The same identity holds for a weighted sum of independent
observations on the first factor.
Indeed the midpoint argument following \eqref{signedmetric}
identifies the sum on disjoint boxes with the generator
of the product filtration. Positive dilations reparameterize
its steps. Induction gives the same identification for
each partial sum. For any two of these generators
\eqref{stepjoins} gives equality of the integral sum
with the lift of the join at each pair of cuts.
Consequently the inclusion in the proof of
\eqref{localraycontract} is equality at every shift,
first on finite coarsenings and then by contraction on
passing to the limit. Thus the two local distances
used in the midpoint argument agree with their original
values.

Consequently the
same midpoint argument uses \eqref{stepjoins} at every
addition, with $|u|^2=\sum_j t_j^2\mathsf H(A_j)$ in
place of $\mathsf H(A)$. The norm of the sum of $b$
copies is $\sqrt b\,|u|$, giving the identical limit.
All the weights here are nonnegative.
Consequently if $(y,u)_0=0$, adding $u$ to $x$ cannot decrease
$b_\iota(y,\jmath(x))$. This implication is asymmetric in $y,u$.

\subsection{The metric on independent observations with unequal fibres}
\sectionopening{In this subsection, we derive the product formula \eqref{positiveproduct} for distances between independent observations whose fibres may have unequal sizes.}

There is an exact formula when both arguments are carried by
the complementary variables. We give the proof since the
residue of a uniform vector in an integer box can have unequal
fibre sizes.

\begin{proposition}\label{positiveflat}
Take observations $A_j$ on pairwise disjoint finite input
boxes, with $\mathsf H(A_j)>0$. Put
\[
 U(a)=\mathop{\boxplus}_j a_j\frac{[A_j]}{\sqrt{\mathsf H(A_j)}}
       \qquad(a_j\ge0).
\]
Let $x,y$ be centered points fixed over a complementary finite
input. Use the disjoint product, equivariance and common
generator rules of \eqref{exactdisjoint}, \eqref{conemetric}
and \eqref{stepjoins}, with fresh copies of the boxes available.
At an unramified place put $f_x(a)=\jmath(x\boxplus U(a))$.

Then, with $D$ the local distance,
\begin{align}
 D(f_x(a),f_y(b))^2
     &=D(f_x(0),f_y(0))^2+|a-b|^2,\label{positiveproduct}\\
 b_\iota(x\boxplus U(a),f_y(b))
     &=b_\iota(x,\jmath y)+a\cdot b .\label{positivepair}
\end{align}
\end{proposition}
\begin{proof}
Allow any finite number of fresh copies of the entire list,
enlarging the coefficient vector by zeros. By disjointness
and $\Pi U(a)=0$ the original distance squared is
$d(x,y)^2+|a-b|^2$. Each $U(a)$ is a single generator,
so \eqref{localraycontract} with \eqref{stepjoins} gives
$D(f_0(a),f_0(b))=|a-b|$. Consequently
\[
 B_c(n)=b_\iota(U(c),n),\qquad c\ge0,
\]
is positively homogeneous and superadditive in $c$ by the
midpoint argument in Lemma~\ref{indavg}. For the latter
argument the midpoint is taken between $f_0(2tc)$ and
$f_0(2tc')$ and equals $f_0(t(c+c'))$.

We first compute $B_c(f_x(a))$. By \eqref{metricbound}
and \eqref{indlocalzero},
\[
 B_c(f_x(a))\ge c\cdot a,\qquad B_c(f_x(0))=0 .
\]
For $c=a$ the Lipschitz bound gives the reverse inequality
since $D(f_x(a),f_x(0))\le |a|$. If all $a_j>0$, choose
$s>0$ with $sc\le a$ coordinatewise. Then
\[
 |a|^2=B_a(f_x(a))
   \ge s B_c(f_x(a))+B_{a-sc}(f_x(a))
   \ge s B_c(f_x(a))+(a-sc)\cdot a .
\]
Thus $B_c(f_x(a))=c\cdot a$, also at the boundary by
continuity in $a$. For arbitrary local points $n,n'$,
the four-point estimate in the proof of \eqref{lipschitz}
at $f_0(tc),f_0(tc'),n,n'$ gives, on division by $2t$
and passage to the limit,
\[
 |(B_c-B_{c'})(n)-(B_c-B_{c'})(n')|
                  \le |c-c'|D(n,n').
\]
Take $c=a,c'=b$ and $n=f_x(a),n'=f_x(b)$. The left side
is $|a-b|^2$. Thus $f_x$ is an isometry on the orthant.

It remains to compare two different base points. Set
\[
 F(a,b)=D(f_x(a),f_y(b))^2-|a-b|^2 .
\]
By the squared distance inequality this is separately
convex, and $F\le d(x,y)^2$. Hence it is nonincreasing
in each coordinate on $[0,\infty)$. For $c=a+b$,
\[
 F(0,0)\ge F(a,b)\ge F(c,c).
\]
The function $u\mapsto F(u,u)$ is convex by convexity
of distance along pairs of geodesics. For $k$ copies
$c^{(l)}$ of $c$ on disjoint coordinate lists, equivariance gives
$F(c^{(l)},c^{(l)})=F(c,c)$ since the permutations fix $x,y$.
Convexity now gives
\[
 F(\bar c,\bar c)\le F(c,c),\qquad
 \bar c=k^{-1}\sum_l c^{(l)},\qquad |\bar c|=|c|/\sqrt k .
\]
The two distances from the points at $\bar c$ to their
respective origins are $|\bar c|$. Letting $k\to\infty$
gives $F(0,0)\le F(c,c)$ and proves \eqref{positiveproduct}.
Use it at $tx,ta$ in \eqref{buse} to obtain \eqref{positivepair}.
\end{proof}

\subsection{Sharing the auxiliary observation}
\sectionopening{In this subsection, we use one auxiliary observation for several copies and sum the individual improvements in \eqref{singleb}.}

Fix one array and write $J$ for the one-copy point $\mathcal J$,
$T_\iota$ for its weighted observation, and $j=A$ or $B$.
Here $T_\iota$ includes the extra digit in \eqref{digits} if needed.
We require the following single-copy statement.
\begin{arithinput}[One copy at a fixed place]\label{singlecopy}
Fix the equivariant array points of Lemma~\ref{onegridchoice}.
Fix one of the two lists and its normalized points.
For each $\iota\in\mathcal P_1\cup\mathcal P_2$ there are
a nonempty finite alphabet $\Theta_\iota$ and an equivariant
rule assigning to each uniform $\Theta_\iota$-valued variable $G$
a point $r_\iota(G)$ of the global cone. These choices precede the joint realization
of the inputs and are independent of the number of copies. The point $r_\iota(G)$
is fixed by the stabilizer of $G$ and satisfies
$\Pi r_\iota(G)=0$ and hence is centered. For every joint product realization of
the input boxes, their extra digits and $G$, put
$r_\iota=r_\iota(G)$. Then
\begin{align}
 b_\iota(J,\jmath(T_\iota\boxplus r_\iota))&\ge
 \gamma_\iota:=\sum_i L_i^j(p,s_{i,\iota})-k\beta/(2T_1),
 \label{singleb}\\
 |r_\iota|,\ |T_\iota\boxplus r_\iota|&\le
 \rho_\iota:=10\min(s_\iota^*,\beta T_1)\sqrt{kz},
 \qquad |J|\le \zeta:=2k\sqrt{T_1} .\notag
\end{align}
\end{arithinput}
Under the hypotheses of Lemma~\ref{onegridchoice}
and Proposition~\ref{sameinterpolation}, use
Proposition~\ref{auxfour} for the four comparisons.
For \eqref{auxpi} use the triangular case of
Proposition~\ref{sameinterpolation} and
Proposition~\ref{twolifts} at each changed coordinate.
Proposition~\ref{auxstep} then gives the estimate above.

Take $N$ copies, indexed by $l$, and for each $\iota$ take the
\emph{same} $r_\iota$ for all $l$, independent of their joint input.
Set
\[
 X_\iota=\left(\mathop{\boxplus}_{l=1}^N T_{\iota,l}\right)
             \boxplus r_\iota,\qquad \nu'_\iota=\jmath(X_\iota).
\]

Here $\mathop{\boxplus}$ denotes the specified iterated sum. We use
the independent-factor identities, including reordering for disjoint
supports. Then
\[
 \operatorname{dist}(\nu'_\iota,\nu_\iota)\le\rho_\iota,\qquad
 |X_\iota|\le3N\rho_\iota .
\]
Indeed $|T_{\iota,l}|\le2\rho_\iota$ by comparing
$T_{\iota,l}\boxplus r_\iota$ with $T_{\iota,l}\boxplus0$.
Suppose $y_l$ approximates $J_l$ within $e$ and
$(y_l,T_{\iota,l'})_0=0$ whenever $l\ne l'$.

Then
\begin{equation}\label{jointgain}
 b_\iota(y_l,\nu'_\iota)\ge\gamma_\iota-e\rho_\iota .
\end{equation}
First use \eqref{lipschitz} at the single-copy observation with
$r_\iota$. Next add the other $T_{\iota,l'}$ one at a time by
Lemma~\ref{addb}, using the independence identity at each step.
At every addition the current second argument is fixed
over the input of the copies already included together
with $G$, independently of the next copy. Thus the
weighted version of \eqref{indlocalzero} gives
$\Delta_\iota(T_{\iota,l'},x)=0$ for the current sum $x$.

This proves \eqref{jointgain} and explains why returning from $\nu'$
to $\nu$ after addition only contributes the norm of one auxiliary point.

In the disjoint realization below one has more precisely
\[
 b_\iota(y_l,\nu'_\iota)
   = b_\iota(y_l,\jmath(T_{\iota,l}\boxplus r_\iota)).
\]
Indeed use \eqref{positivepair} with $a=0$ and all
observations in the other copies as the $A_j$, absorbing
$\sqrt{\mathsf H(A_j)}$ into $b_j$. Discard deterministic
observations. The two base flags are supported off these
copies, even though $y_l$ need not have zero invariant
projection. This proves \eqref{jointgain} directly by
\eqref{lipschitz}.

\subsection{Disjoint supports and the modified height}
\sectionopening{In this subsection, we use disjoint coordinate sets to combine the improvement in \eqref{jointgain} with the global approximation bound of Lemma~\ref{globaldistance}.}

Use the following independence properties of the filtration model.
For centered points with zero projection $\Pi$ on pairwise disjoint
coordinate sets, squared distances between sums add over the sets.
For centered approximants $y_l$ on these sets with $|\Pi y_l|\le\delta$
and targets $\Pi J_l=0$, we use the corresponding bound
\begin{equation}\label{producterror}
 \operatorname{dist}\left(\mathop{\boxplus}_l y_l,
                  \mathop{\boxplus}_l J_l\right)
 \le \left(\sum_l\operatorname{dist}(y_l,J_l)^2\right)^{1/2}+N\delta ,
\end{equation}
and orthogonality of $y_l$ to observations on other sets with zero
projection.
The zero projection condition is stronger than having mean zero.

\begin{proposition}[A common approximation for all places]\label{manydebit}
Assume the preceding independence and projection properties, the
mesh rule \eqref{boxheight} and Input~\ref{singlecopy}.
For each target assume a centered finite word approximation
of range at most $2S^3$, height at most $U_j$ and error
at most $\epsilon\sqrt{k}$. This includes the approximations
of Lemmas~\ref{globaldistance} and~\ref{finitecostflags}
after subtraction of their means. Use the projection
correction of Section~\ref{fixedproj}.
We use invariance of the ordinary height under permutations
of the input coordinates.
Suppose the targets and observation
points have zero projection. Then there is an approximation $y_j$
satisfying \eqref{debit} with
\[
 \operatorname{dist}\left(y_j,\mathop{\boxplus}_l J_l\right)
 \le 4C_0(\epsilon+T_1^{-1})\sqrt{kN}.
\]
\end{proposition}
\begin{proof}
Put
\[
R=2S^3,\qquad \delta=(NT_1^5)^{-1},\qquad e=(C_0+1)\epsilon\sqrt k+\delta.
\]

If starting with the range $S^3$ of Lemma~\ref{globaldistance},
subtract the mean first. This preserves the ordinary height
and support, at most doubles the range, and contracts distance
to the centered target. In either case let $x$ be the centered
input of range at most $R$. Then
\[
       |\Pi x|=|\Pi x-\Pi J_l|\le d(x,J_l)\le\epsilon\sqrt k .
\]
Use the centered correction $\phi$ of Section~\ref{fixedproj},
so that $\Pi(x\boxplus\phi)=0$ and
$R(\phi)+H(\phi)\ll_L|\Pi x|$.

By nonexpansion the original projection norm is at most
$\epsilon\sqrt{k}$. Apply the first rounding and centering in Section~\ref{fixedproj}
at parameter $\delta/3$, with no local terms. Stop before the
additional rounding to an uncentered mesh. We obtain rational points $y_l$ of range
$R_0=C_0R+2$, projection norm $\le\delta$, distance $\le e$ to
$J_l$, and
\[
 H(y_l)\le U_j+C_0R\log(6R/\delta).
\]
Indeed this first operation rounds $x$ and $\phi$ separately
on the mesh $\delta/24$ with shifts chosen not to increase
their ordinary heights, then adds and centers the result. The total rounding displacement is
at most $\delta/12$, and centering is nonexpanding towards a
centered target.

Since the unrounded corrected point has projection
zero, its rounded and centered version has projection norm at most
$\delta/12$. The range and height estimates above follow after
increasing the field constant $C_0$. Realize on pairwise disjoint finite blocks $I_l$ the joint
inputs of the copies, including all extra digits used by any
of the places. For each $l$ choose a coordinate permutation
fixing $I_l$ and carrying the remainder of the support of
$y_l$ to fresh coordinates outside $\bigcup_i I_i$ and
all earlier fresh blocks. Apply it only to $y_l$.
It fixes $J_l$, preserves ordinary height and commutes
with $\Pi$. Thus the preceding estimates hold for the
new flags and \eqref{producterror} applies. For $l'\ne l$
we now have
\[
 (y_l,T_{\iota,l'})_0=(\Pi y_l,\Pi T_{\iota,l'})_0=0
\]
by \eqref{exactdisjoint}, simultaneously at every place.

Now realize the independent variable for each $r_\iota$
on fresh coordinates outside this finite union, keeping
one realization for all copies at that place. This is
permitted by Input~\ref{singlecopy}. Thus the two base
points in \eqref{positivepair} are fixed over the
complement of the other copies and \eqref{jointgain}
applies simultaneously at every place.

Choose for each summand one offset as in
Lemma~\ref{heightmeshrule} at mesh $\delta$.
Sum the uncentered rounded flags in the prescribed order
and center only at the end.
The resulting $y_j$ has range at most $2F_1$ for
$F_1=N(R_0+2)$, and
\begin{align*}
 \operatorname{dist}(y_j,\mathop{\boxplus}_l J_l)
 &\le\sqrt N e+5N\delta,\qquad
 |y_j|\le\sqrt N(\zeta+e)+5N\delta .
\end{align*}
Indeed rounding contributes $2N\delta$, centering contributes at most
$2N\delta$, and the rest is \eqref{producterror}. The target norm
bound follows by addition of squares. This proves the distance claim.

Apply \eqref{boxheight} successively with $\nu'$ on the common
mesh. Put $D_1=3NC_0 F_1\log(6F_1/\delta)$.
This bounds the projection and addition errors together.
The offset chosen for each summand is independent
of the place. The ordinary height does not increase.
For the local pairing compare the centered rounded
summand with the centered original one. Their distance
is at most $2\delta$, since centering is a contraction.
The absolute change in the pairing is thus at most
$2\delta |X_\iota|$. Keep the mesh until the final
addition and use invariance under translation by constants.
Hence by \eqref{jointgain}
\begin{align*}
 H(y_j)&\le NU_j+D_1,\\
 H_{\nu'}(y_j)&\le NU_j+D_1
 -\sum_\iota\omega_\iota
 \big(N(\gamma_\iota-e\rho_\iota)-6N^2\delta\rho_\iota\big).
\end{align*}

The Lipschitz estimate in the second argument now gives
\begin{align*}
 H_\nu(y_j)\le NU_j+D_1
 -\sum_\iota\omega_\iota\left\{
 N\gamma_\iota-
 \left[Ne+\sqrt N(\zeta+e)+11N^2\delta\right]\rho_\iota\right\}.
\end{align*}
The two error estimates needed after division by $N$ are
\begin{align*}
 C_0\epsilon\sqrt{k}\,\rho_\iota
 &\le10C_0 k\epsilon s_\iota^*\sqrt z,\\
 \left(\delta+\frac{\zeta}{\sqrt N}+N\delta\right)\rho_\iota
 &\ll k\beta/T_1 .
\end{align*}

For the second, use $N\ge T_1^9$, $k,z\le T_1$ and
$\rho_\iota\le10\beta T_1\sqrt{kz}$.
For $b'\ge120c$ we have $R=2m^{120c}\le2m^{b'}\le T$.
Since $C_0\le\ell$, $N\le2T^{20c_1}$ and
$\delta^{-1}=NT_1^5$, it follows that
\[
 F_1\ll N\ell T,\qquad
 D_1\ll N^2\ell^2 T\log T
       \ll_{L,B} T^{40c_1+1}(\log T)^3=o(\beta).
\]
Indeed $s>2c_*^2$, $c_*\ge c_0$ and
$c_0>51(20c_1+2)$ in Section~\ref{powercheck}.
Substitution proves \eqref{debit}.
\end{proof}

\section{The calculation at one place}\label{singleplace}
\sectionopening{In this section, we describe the observations and the change of variables used in
Input~\ref{singlecopy}. Throughout fix $\iota$ above $p$.
Write $T'=T_1$ locally, and use $\sigma=1$ for $A$, $\sigma=c$ for
$B$. In applying this section the auxiliary precision in
Section~\ref{scales} is chosen at least as large as $T_1$.
An integral vector is read in the basis obtained from the original
basis by $\sigma$. We denote its value by $[x]_\sigma$, using
canonical representatives in a box. This use of brackets includes
a subscript to distinguish it from the point $[X]$.}

\subsection{Recovery of the digit partition}
\sectionopening{The quotient in \eqref{coarse} determines the high
digits. The residue determines the low digits and the prescribed
class of the middle digit.}

Let $\mathfrak p=\ker\iota$ and set
\[
 \mathfrak n=\begin{cases}
 m_1\mathfrak p&(\mathcal P_1),\\
 m_1 N_0\mathcal O_L&(\mathcal P_2).
 \end{cases}
\]
Choose $0\ne\pi\in\mathfrak p$ by \eqref{smallideal}, now with $N\mathfrak p=p^{f_\iota}$.
Then $(\pi)=\mathfrak p\mathfrak b$ with $N\mathfrak b=O_L(1)$.
Choose the field constant $m_1$ divisible by all possible $N\mathfrak b$.
In both cases $\mathfrak n\subset(\pi)$, since $p\mid N_0$ in
the second case. All conjugates of $\pi$ have size
$\asymp_L p^{f_\iota/d}$, by taking the product and using the upper
bound for the other conjugates. Both multiplication by $\pi$ and
its inverse have operator norm $\ll_L p$ in the fixed coordinates.

Use $\Omega_i=m_1 M_i$. Let $\mathsf X_i$ be the shorter input
modulo $Q_i=Q(n_i)$ in case $A$, and the full input modulo $Q_i=Q_*$
in case $B$. Let $R_i'$ denote $x_3$ in case $A$ and a constant in
case $B$. Define the observation
\begin{equation}\label{coarse}
 C_i(\mathsf X_i,R_i')=\left([\mathsf X_i]_\sigma\bmod\mathfrak n,\
             \lfloor\mathsf X_i/\Omega_i\rfloor,\ R_i'\right)
\end{equation}
with division componentwise.

\additionalresult
\begin{lemma}\label{coarsedigitpartition}
For both $A$ and $B$, the observation \eqref{coarse} induces
the prescribed partition of Section~\ref{heights}.
\end{lemma}
\begin{proof}
The quotient and $R_i'$ recover $x_2+v_1x_3$. Reduction of
the first entry modulo $m_1$ recovers $x_0$. Subtract the
known terms of \eqref{digits} and cancel $m_1$ in the
ideal congruence. The remaining datum is
\[
 \begin{cases}
  \iota([x_1]_\sigma),&\iota\in\mathcal P_1,\\
  [x_1]_\sigma\bmod N_0,&\iota\in\mathcal P_2 .
 \end{cases}
\]
In the first case $\iota([x_1]_c)=\iota([x_1]_1)^p$ and
Frobenius is bijective. In the second case $\sigma$ acts
invertibly on the integral coordinates modulo $N_0$.
Each operation can therefore be reversed on the indicated classes.
\end{proof}\endgroup

Put $l_{\mathfrak n}=(N\mathfrak n)^{1/d}$.
For any fixed exponent $a'$ required below, we can arrange
\[
 (T')^{a'}l_{\mathfrak n}\le\Omega_i,\qquad
 (T')^{a'}\Omega_i\le Q_i
\]
by taking $c_0$ sufficiently large. The prime ranges differ.
On $\mathcal P_1$ we have $p\le Z<N_0$, whereas on
$\mathcal P_2$ we have $Z\le Z_*<p\le4Z_*$ and $p\mid N_0$. Thus
\[
 \frac{\Omega_i}{l_{\mathfrak n}}=
 2^{e(n_i)}
 \begin{cases}
    N_0/p^{f_\iota/d},&\iota\in\mathcal P_1,\\
    1,&\iota\in\mathcal P_2
 \end{cases}
 \ \ge T^{c_0},\qquad
 \frac{Q_i}{\Omega_i}\ge v_1\ge T^{c_0}.
\]
Use $c_0\ge20a'$ since $T'=T^{20}$. For the multiplication
matrices in both cases we use $p\le4Z_*\le T$.

\subsection{Two triangular arrays}
\sectionopening{In this subsection, we express the main term in \eqref{singleb}~(\S\ref{copies}) as a difference of two triangular sums before estimating either sum.}

For either array write $b_{il}$ for its column height on
$(u_l,u_{l+1}]$. Put $H_i^{\rm end}=R_i$ for $A$ and
$H_i^{\rm end}=E_i$ for $B$, and write $s_i=s_{i,\iota}$.
For $b_{il}s_i>0$ and $u_l\ge3H_i^{\rm end}/p$ put
\[
 \lambda_{il}=\min(u_l,s_i/b_{il}),\qquad
 D_i^a(d',u)=(b_{il}-d'-a)_+\,\lambda_{il}/s_i,\qquad a=0,1.
\]
Set both $\lambda_{il}$ and $D_i^a$ equal to zero on all
other cells, including all cells when $s_i=0$.
For the original array $D$
and the two new ones write
\[
 \langle D_i,D_i^0\rangle_{\log}
 =\sum_{d'}\int_0^\infty D_i(d',u)D_i^0(d',u)\frac{\dd u}u,
 \qquad |D_i^1|_1=\sum_{d'}\int_0^\infty D_i^1(d',u)\frac{\dd u}u .
\]

We have
\begin{equation}\label{triangles}
 L_i^j(p,s_i)=s_i\big(\langle D_i,D_i^0\rangle_{\log}
                               -|D_i^1|_1\big).
\end{equation}
On any contributing cell the two layer sums before normalization are
$b_{il}(b_{il}+1)/2$ and $b_{il}(b_{il}-1)/2$.
Their difference multiplied by $\eta\lambda_{il}$ is
$\eta\min(b_{il}u_l,s_i)$. In particular the subtraction in
\eqref{triangles} takes place before estimating the two sums.

\subsection{Passage to a coarser partition of a translated box}
\sectionopening{In this subsection, we construct an independent variable that allows recovery of the translated data from the coarse observation in \eqref{coarse} outside a set of small probability.}

We prove the finite coding step one index at a time. Let $B_r$ be the
integer box $\{0,\ldots,r-1\}^d$ and write $A_\pi$ for multiplication
by $\pi$ in the chosen coordinates. Write $\mathfrak n$ also for its
coordinate lattice, so $\mathfrak n\subset A_\pi\Z^d$. In this
paragraph let $C(x)=(x\bmod\mathfrak n,\lfloor x/\Omega\rfloor)$.
For $Z'$ uniform on $B_Q$ and $Y_0$ independent uniform on $B_D$
put $X=[Z'-A_\pi Y_0]_Q$, with brackets denoting coordinate reduction.
Then $(X,Y_0)$ is also uniform.

\begin{lemma}\label{boxcode}
Suppose $\Omega\mid Q$, and let $L_0=\|A_\pi\|_\infty$,
$L_1=\|A_\pi^{-1}\|_\infty$ for the induced operator norms. Write
$\lambda=(N\mathfrak n)^{1/d}$. Assume $\lambda\ll\Omega$ and
$L_1\Omega\ll D$. There are functions $C'$ of $(Z',Y_0)$ and
$Y'$ of $(X,Y_0)$ such that
\begin{enumerate}
\item $C'$ is independent of $Z'$, and $Y'$ is uniform on $B_D$
and independent of $X$. The pair $(X,Y')$ determines $(Z',Y_0)$.
\item Each of $(Z',C')$ and $(C(X),Y')$ can be recovered from the
other, outside an event of probability
\[
 \ll_L L_0D/Q+(1+L_1\Omega)/D+\lambda/\Omega .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
The lattice $\mathfrak n$ has a fundamental region in a box of
radius $O_L(\lambda)$. Indeed a nonzero element of $\mathfrak n$
of house $O_L(\lambda)$ exists by \eqref{smallideal}. Multiplication by it
sends an integral basis to a basis of a sublattice of $\mathfrak n$
with lengths $O_L(\lambda)$.

The covering radius of $\mathfrak n$
is therefore $O_L(\lambda)$, so use a nearest-point region, assigning
ties on null sets arbitrarily. Tiling and comparing the two boundary
strips shows that each fibre of $C$ has size at most
\[
 (\Omega+O_L(\lambda))^d/(N\mathfrak n).
\]
Use the same upper bound for every fibre. Write $m_*$ for the largest
actual size, and number the elements of each fibre starting at one.

For a coarse value $c'$ with fibre $F$, let
\[
 I_F=B_Q\cap\bigcap_{x\in F}(x+A_\pi B_D).
\]
If $z'\in I_F$, every $x\in F$ arises from exactly one $y_0\in B_D$
by the equality $x=z'-A_\pi y_0$ in $\Z^d$. Number $I_F$ in a
fixed order. For each $x\in F$ define $Y'$ by assigning to such
$y_0$ the number of $z'$ in $I_F$, interpreted in $B_D$.
This injection extends to a permutation of $B_D$ for each fixed $x$.
It has all the properties required in the first assertion for $Y'$.

For fixed $z'$, list the fibres for which $z'\in I_F$. Give the first
$\lfloor D^d/m_*\rfloor$ of them distinct values, or all of them
if fewer. Assign the same value to the $y_0$ belonging to any one
of these fibres. Allow empty classes so that the number of regular classes is always
$\lfloor D^d/m_*\rfloor$. Fill the unused positions in each class up to
$m_*$ from unassigned choices of $y_0$, and give the remaining
$D^d\bmod m_*$ choices a last value. This defines $C'$ with a law
independent of $z'$.

To bound the loss, any nonempty fibre has size at least
$(\Omega-O_L(\lambda))_+^d/(N\mathfrak n)$ by the same tiling
argument, since all coordinate boxes are complete.
The total proportion of positions used for filling and for the last
value, when enough fibres are present, is
$O_L(\lambda/\Omega+m_*/D^d)$. Here
$m_*\ll_L (1+\Omega/\lambda)^d$ and
$\lambda\ge |N_{L/\Q}\pi|^{1/d}\ge 1/L_1$.
Indeed $\mathfrak n\subset(\pi)$ gives the first inequality,
and the second follows from
\[
 |N_{L/\Q}\pi|^{-1}=|\det A_\pi^{-1}|
 \le \prod_{i=1}^d\left(\sum_{j=1}^d|(A_\pi^{-1})_{ij}|\right)
 \le L_1^d .
\] Thus
\[
 m_*/D^d\ll_L(L_1\Omega/D)^d\ll_L L_1\Omega/D.
\]
If fewer fibres are present we keep every occurrence from $I_F$.

An occurrence of $(X,Y_0)$ belongs to $I_F$ whenever no coordinate
wraps in $Z'=X+A_\pi Y_0$ and $Y_0$ is farther than $L_1\Omega$
from the boundary of $B_D$. Indeed, for $x'\in F$,
$A_\pi^{-1}(X-x')\in\Z^d$ and its norm is at most $L_1\Omega$.
The two boundary events have probability
$O_d(L_0D/Q+(1+L_1\Omega)/D)$. On every kept occurrence, $Z'$
and the value specify $F$ and hence the number of $Z'$ in $I_F$.
Conversely $C(X)$ and that number specify $Z'$ and the value.
This proves the second assertion.
\end{proof}

\subsection{Opposite rays and local pairings}
\sectionopening{We use equality in the midpoint inequality
to eliminate the error term of Lemma~\ref{addb}.}

Use the notation $b(y;x)=b_\iota(y,\jmath(x))$ at the fixed place.
Say $u,u^-$ are opposite if $u\boxplus u^-=0$, and assume their
local rays remain opposite, so
$\operatorname{dist}(\jmath(tu),\jmath(tu^-))=2t|u|$ for $t>0$.
\additionalresult
\begin{lemma}\label{oppositeraypair}
Let $u,u^-$ be opposite centered points whose local rays
remain opposite. If $x$ is centered and
$(x,u)_0+(x,u^-)_0=0$, then for every centered flag $y$ and every local point
$n$ of volume zero, writing $b(z;n)=b_\iota(z,n)$,
\begin{align}
 b(x;n)+b(u;n)&\le b(x\boxplus u;n),\label{boppone}\\
 b(y;x)+(y,u)_0&\le b(y;x\boxplus u).\label{bopptwo}
\end{align}
\end{lemma}
\begin{proof}
With $v=\jmath(sx)$, CAT$(0)$ comparison at the midpoint
$o$ gives
\begin{align*}
 2s^2|x|^2+2t^2|u|^2
 &\le \operatorname{dist}(v,\jmath(tu))^2+
      \operatorname{dist}(v,\jmath(tu^-))^2\\
 &\le \operatorname{dist}(sx,tu)^2+\operatorname{dist}(sx,tu^-)^2
 =2s^2|x|^2+2t^2|u|^2 .
\end{align*}
Both distances are preserved for all $s,t>0$. This gives
$\Delta_\iota(u,x)=0$, proving \eqref{bopptwo} by Lemma~\ref{addb}.
Moreover $\jmath(t(x\boxplus u))$ is the midpoint of
$\jmath(2tx),\jmath(2tu)$ by nonexpansion and uniqueness.
Let $n$ be any local point of volume zero. Apply the
midpoint inequality with test point $n$ and use
$|x\boxplus u|^2=2|x|^2+2|u|^2-\operatorname{dist}(x,u)^2$.
As the distance of the two endpoints is
$2t\operatorname{dist}(x,u)$, this gives
\[
 t^2|x\boxplus u|^2-\operatorname{dist}(n,\jmath(t(x\boxplus u)))^2
 \ge \frac12\sum_{z=x,u}
       \big(4t^2|z|^2-\operatorname{dist}(n,\jmath(2tz))^2\big),
\]
with both terms counted. Division by $2t$ and passage to
the limit give \eqref{boppone}.
\end{proof}\endgroup

We shall also use that adding the same partition point $u$ to
$x,x'$ with $\Delta_\iota(u,x)=\Delta_\iota(u,x')=0$ gives
\begin{equation}\label{contractadd}
 \operatorname{dist}(\jmath(x\boxplus u),\jmath(x'\boxplus u))
 \le\operatorname{dist}(\jmath(x),\jmath(x')) .
\end{equation}
In the proof of Lemma~\ref{addb} the two interpolating points
$n_s,n'_s$ are at distance at most
$(1-s)\operatorname{dist}(\jmath(x),\jmath(x'))$ by convexity.
Their limits are the two points on the left.

For a uniform variable $W$ use the following property of the
partition construction. There is an opposite $[W]^-$ whose rays
with $[W]$ remain opposite, with
\[
 (x,[W])_0=(x,[W]^-)_{0}=0,\qquad
 (x\boxplus [W])\boxplus [W]^-=x
\]
for points $x$ on independent factors with zero projection.
We also use cancellation and the condition
$(x,[W])_0+(x,[W]^-)_{0}=0$ on the associated set of compatible
points, including sums of such independent points with points on
the $W$ factor used below.

We assume these properties of the partition
realization also with
$[W],[W]^-$ scaled by the same nonnegative number.
In particular if $x,y$ are both carried by the factor independent
of $W$, we have
\begin{equation}\label{removeind}
 b(y;x\boxplus t[W])=b(y;x),\qquad t\ge0 .
\end{equation}
Apply Lemma~\ref{oppositeraypair}, \eqref{bopptwo}, first to $x,t[W]$ and then to
$x\boxplus t[W],t[W]^-$, using cancellation for the reverse inequality.

Alternatively \eqref{positivepair}, with one coefficient
zero and the other $t\sqrt{\mathsf H(W)}$, proves
\eqref{removeind} for arbitrary centered $x,y$ fixed
over the complementary input. For a deterministic $W$
the identity is immediate.

\subsection{The loss in passing to the coarse variable}
\sectionopening{In this subsection, we estimate the loss in the pairing when the translated data of Lemma~\ref{boxcode} are replaced by the coarse observation \eqref{coarse}.}

Let $s_0=\min(s_\iota^*,\beta T')$, so $s_i\le s_0$. For a list
$Z$ write $m(Z)=\boxplus_i s_i[Z_i]$. Suppose in
Lemma~\ref{boxcode} we have for each $i$ a box size $D_i'$ in
place of $D$ with
\[
 (T')^{50}\Omega_i\le D_i',\qquad (T')^{45}D_i'\le Q_i,\qquad
 (T')^{50}l_{\mathfrak n}\le\Omega_i.
\]
Form the pairs $Z_i',Y_{0,i}$ independently of one another, the
extra variables $R_i'$ and a further uniform variable $G'$.
Let $r$ be carried by $G'$. Put $J=\mathcal J(X)$, $X_i$ as in
Lemma~\ref{boxcode}, and assume
\begin{equation}\label{coarsecorr}
 |J|\le 3T',\qquad (J,[C_i'])_0\ge -200k(T')^{-29}.
\end{equation}
The second bound applies to a variable of entropy
at most $2T'$, since $C_i'$ is determined by $Z_i',Y_{0,i}$.

\begin{lemma}\label{losscoarse}
Under the stated partition properties,
\[
 b(J;m(C(X,R'))\boxplus r)
 \ge b(J;m(Z')\boxplus r)-O(k\beta(T')^{-8}) .
\]
\end{lemma}
\begin{proof}
Indeed $L_0,L_1\ll_L T\le T'$ in Lemma~\ref{boxcode}.
The three contributions to its error probability are bounded by
\[
 \frac{L_0D_i'}{Q_i}\ll_L (T')^{-44},\qquad
 \frac{1+L_1\Omega_i}{D_i'}\ll_L(T')^{-49},\qquad
 \frac{l_{\mathfrak n}}{\Omega_i}\le(T')^{-50}.
\]

If two observations $V,W$ determine each
other except with probability $\theta$ in each direction, and their
alphabet sizes are at most $\exp(2T')$, then
\[
 \operatorname{dist}([V],[W])
 \le \sqrt{\mathsf H(W\mid V)}+\sqrt{\mathsf H(V\mid W)}
 \le 2\sqrt{h_2(\theta)+2T'\theta}
\]
for $0\le\theta\le1/2$. Here $h_2$ is binary entropy. The first
inequality goes through $[(V,W)]$ by the observation identities.
For the second, reveal the error indicator and use the alphabet
size on the error event. Both joint variables in the coding lemma
take at most $Q_i^d(D_i')^d$ values in their support. Consequently
\[
 \operatorname{dist}([(Z_i',C_i')],[(C(X_i),Y_i')])
 \ll (T')^{-10}.
\]

Add $s_i[C_i']$ to the first observation one index at a time.
It is independent of $Z_i'$ and the remaining factors including
$G'$. By Lemma~\ref{addb} and \eqref{coarsecorr} the total loss
is at most $200k^2s_0(T')^{-29}$. The new points in the individual
factors are $s_i[(Z_i',C_i')]$.
The last class defining $C_i'$ can be smaller than the others.
Only independence is used here. Indeed \eqref{indlocalzero}
applies to this finite law, and \eqref{indregroup} separates
the other blocks from the two observations on the $i$th block.
Replacing them by
$s_i[(C(X_i),Y_i')]$ contributes $O(|J|ks_0(T')^{-10})$ by Lipschitz
continuity. For this removal use the coordinates $(X,Y',R',G')$.
Conditional on $X$, the map from $Y_0$ to $Y'$ is a
product of permutations, so these are independent
coordinates.

In particular $Y_i'$ is independent of
$(X,(Y_j')_{j\ne i},R',G')$. Both $J$ and the sum
remaining after deletion are fixed over this complement.
Thus \eqref{removeind} removes $s_i[Y_i']$ without loss.
No independence of $Y_i'$ from the original $Y_{0,i}$
or $Z_i'$ is required.
Finally add $s_i[R_i']$ by Lemma~\ref{addb}, with zero pairing by
independence from $X$. Lemma~\ref{coarsedigitpartition} identifies \eqref{coarse} with the required partition.
Use $k\le T'$ and $s_0\le\beta T'$ to conclude.
\end{proof}

\subsection{A shear of three independent variables}
\sectionopening{In this subsection, we apply a shear to three independent variables to realize the auxiliary observation in \eqref{singleb}~(\S\ref{copies}) and bound the errors from reduction modulo the box lengths.}

The following change of variables explains the purpose of the
auxiliary variable in \eqref{singleb}. To simplify notation, all
arithmetic on vectors below is in the $\sigma$ basis. We suppress
$i$ in the formulas for an individual coordinate block. Choose
$h'=\lceil(T')^{41}\rceil$ and intermediate side lengths $D'=D_i'$
and $M'=M_i'$ so that
\begin{align*}
 (T')^{50}\Omega_i\le D',\qquad
 (T')^{c_2}D'(h')^2\le M',\qquad
 (T')^{41}M'\le Q_i ,
\end{align*}
where $c_2\ge 50$ is a fixed exponent chosen for the translation
estimate. Such sizes with any fixed additional power of $T'$ in the
first inequality are available by increasing $c_0$.

For instance take
$M'=\lfloor Q_i/(T')^{42}\rfloor$ and
$D'=\lfloor Q_i/(T')^{c_2+128}\rfloor$.
The two additional moduli must also exceed
$(2Y)^n(\beta T')^{c_3}$ for a fixed $c_3$. This follows by taking
$c_*$ sufficiently large in $W_0$, since $n=1$ or $2m$.

Independently of the prescribed variables take a tuple
$G'=(U,V,H',L')$ of independent uniform vectors of side lengths
$M',(h')^2,h',D'$ respectively, over all indices. Also take $Y_0$
uniform of side $D'$ independently. Write $X=\mathsf X$ and put
\begin{align*}
 Y&=D' V+Y_0,& W&=[D'H'+L'-Y_0]_{h'D'},\\
 Z&=[X+A_\pi Y-U]_{Q_i},&
 Z'&=[Z+U-A_\pi D' V]_{Q_i}.
\end{align*}
Then $Z'=[X+A_\pi Y_0]_{Q_i}$, precisely the relation in
Lemma~\ref{boxcode}. Conditional on $G',Y_0$ the map $X\mapsto Z$
is a translation, hence $Z$ is uniform and independent of $G',Y_0$.
The map $(V,Y_0)\mapsto Y$ is bijective and, for fixed $Y_0$,
$(H',L')\mapsto W$ is bijective. Consequently $Z,U,Y,W$ are
independent uniforms and give a coordinate system for all the
inputs except $R'$.

In this coordinate system let $\mathfrak s$ translate $Y$ to
$Y^+=[Y+W]_{D'(h')^2}$, fixing $Z,U,W$. Put
\[
 Y^\circ=D'[V+H']_{(h')^2}+L',\qquad
 U^-=[U-A_\pi Y]_{M'} .
\]
The variable $Y^\circ$ depends only on $G'$, and
\begin{equation}\label{yswap}
 \Pr(Y^+\ne Y^\circ)\le d/h'
\end{equation}
per index, since $D'H'+L'-Y_0$ is negative in a coordinate only
when the corresponding digit of $H'$ is zero. In the absence of
wraparound we have
\begin{align}
 X&\equiv Z+U^-\pmod{Q_i},\qquad
 \mathfrak s X\equiv X-A_\pi W\pmod{Q_i}.\label{shearX}
\end{align}
The first exception has probability $\ll_L T'D'(h')^2/M'$ by
conditioning on $Y$. The second has probability $\le d/h'$ by
conditioning on $W$. We shall also use
$X=Z+U^-$ as an equality of integral representatives outside an
additional set of probability $\le dM'/Q_i$. All three bounds are
$O_L((T')^{-41})$.

\subsection{The pairing before passage to the coarser partition}
\sectionopening{In this subsection, we combine the pairing estimates of Input~\ref{auxpoints} with Lemma~\ref{losscoarse} to obtain the comparison in \eqref{singleb}~(\S\ref{copies}).}

Let $E(U)$ and $F(Y)$ be the sums of auxiliary points attached to
$D_i^0,D_i^1$ with weights $s_i$, at moduli $M_i'$ and
$D_i'(h')^2$ respectively. Set
\[
 P_0=(E(U)\boxplus F(Y))\boxplus m(Z),\quad
 P_1=(E(U)\boxplus F(Y^+))\boxplus m(Z),\quad
 r=(E(U)\boxplus F(Y^\circ))\boxplus s_0[G'] .
\]
In particular $r$ is carried by $G'$. With $B_q=\{0,\ldots,q-1\}^d$ take
\[
 \Theta_\iota=\prod_i
 \big(B_{M_i'}\times B_{(h')^2}\times B_{h'}\times B_{D_i'}\big).
\]
For $G'=(U,V,H',L')$ uniform on this alphabet,
$Y_i^\circ=D_i'[V_i+H_i']_{(h')^2}+L_i'$ is uniform,
independently of $U_i$. Thus the formula for $r$
uses only $G'$ and the fixed equivariant array points.
It is fixed by the stabilizer of $G'$ and has zero
projection by \eqref{projcoord}. The variable $Y_0$
belongs to the proof alone. It is independent of the
prescribed product and is not included in $G'$.

We give quantitative
sufficient conditions for \eqref{singleb}, isolating the deep local
translation estimate from the other terms. In the next display
$J=\mathcal J(X)$, $A=[W]$ and $A^-$ is the compatible opposite
chosen independently of $(Z,U,Y)$ in the sense of the preceding
subsection. Thus $A^-$ is opposite to the observation of $W$, with
zero pairing against points on the complementary coordinates.

\begin{arithinput}[Estimates for the auxiliary points]\label{auxpoints}
In addition to \eqref{coarsecorr}, require
\[
 |J|\le2k\sqrt{T'},\qquad
 \max\{|r|,|T_\iota\boxplus r|,|P_1|\}
 \le \rho_\iota=10s_0\sqrt{kz}.
\]
Use the fixed equivariant choices $J_a$ with zero invariant
projection. The map $G'\mapsto r$ is also equivariant with
zero projection. For a specified opposite, transport the
entire product decomposition, including its complement.
We need
\begin{align}
 (J,(E(U^-)\boxplus F(Y))\boxplus m(Z))_0
 &\ge\sum_i s_i\langle D_i,D_i^0\rangle_{\log}
       -O(ks_0(T')^{-9}),\label{auxcorr}\\
 (A^-,F(Y^+))_0
 &\ge-\sum_i s_i |D_i^1|_1-O(ks_0(T')^{-28}),\label{auxopp}\\
 \operatorname{dist}(\mathfrak s J\boxplus A,J\boxplus A)
 &\ll k(T')^{-10},\label{auxtrans}\\
 \operatorname{dist}(F(Y^+),F(Y^\circ))
 &\ll ks_0(T')^{-10},\label{auxswap}\\
 \operatorname{dist}\big(\jmath(E(U)\boxplus F(Y)),
                         \jmath(E(U^-)\boxplus F(Y))\big)
 &\le k\beta/(T')^3.\label{auxpi}
\end{align}
The last estimate is at $\iota$ and uses the vanishing of $\iota(\pi)$.
\end{arithinput}

\begin{proposition}\label{auxstep}
Under the partition and independence properties used above,
Input~\ref{auxpoints} implies Input~\ref{singlecopy}.
\end{proposition}
\begin{proof}
Use \eqref{metricbound} for \eqref{auxcorr} and then
\eqref{contractadd} to append $m(Z)$ in \eqref{auxpi}.
This is permissible because $Z$ is independent of $(U,Y)$ and
$m(Z)$ is a weighted partition point with the independence identity.
Writing $a_0'=\sum_i s_i\langle D_i,D_i^0\rangle_{\log}$ and
$a_1'=\sum_i s_i|D_i^1|_1$ gives
\[
 b(J;P_0)\ge a_0'-O(ks_0(T')^{-9})-|J|k\beta/(T')^3.
\]

Since $W$ is independent of $(Z,U,Y)$,
$b(A;P_0)\ge(A,P_0)_0=0$, and $J$ pairs to zero with $A,A^-$.
Apply \eqref{boppone} and change variables by $\mathfrak s$, which
fixes $A$ and takes $P_0$ to $P_1$. We find
\[
 b(J;P_0)\le b(J\boxplus A;P_0)
 =b(\mathfrak s J\boxplus A;P_1)
 \le b(J\boxplus A;P_1)+O(\rho_\iota k(T')^{-10}).
\]
Now $(J\boxplus A)\boxplus A^-=J$. Applying \eqref{boppone} in
the reverse direction of the opposite pair yields
\[
 b(J;P_1)\ge b(J\boxplus A;P_1)+b(A^-;P_1).
\]
By \eqref{metricbound} and \eqref{super} the last summand is at
least $(A^-,F(Y^+))_0$, since the pairings with $E(U)$ and $m(Z)$
are zero. Thus the loss is at most $a_1'+O(ks_0(T')^{-28})$.

Replacing $F(Y^+)$ by $F(Y^\circ)$ in $P_1$ contributes
$O(|J|ks_0(T')^{-10})$. Call the new point $P_2$. Apply
\eqref{bopptwo} with $x=P_2$, $u=s_0[G']$. Here $P_2$ is
compatible with the opposite pair for $G'$ and $(J,[G'])_0=0$
by independence. Hence
\[
 b(J;P_2)\le b(J;P_2\boxplus s_0[G'])=b(J;m(Z')\boxplus r).
\]
For the equality use the partition identity
$m(Z)\boxplus s_0[G']=m(Z')\boxplus s_0[G']$.
For $D=Z,Z'$ separately, the coordinates of $D$ and $G'$
are independent. By the midpoint argument after
\eqref{signedmetric}, $m(D)\boxplus s_0[G']$ is the
generator of the product partition filtration.
At a cut $a>0$ this filtration records
\[
 (D_i)_{s_i\ge a},\qquad G'\ \text{if }s_0\ge a .
\]
Since $Z'=Z+\kappa'(G')$ in the product group and
$s_i\le s_0$, the records for $Z$ and $Z'$ determine
one another at every such cut. Their generators coincide.
Put $B=E(U)\boxplus F(Y^\circ)$ and $C=s_0[G']$.
By Proposition~\ref{simultaneousopposite} applied in
the coordinates $(G',Z,Y_0,R')$, the sum $P_2$ splits
along the full pair on $G'$. Here $Z$ is uniform
conditionally on $(G',Y_0,R')$. Likewise $Z'$ is
uniform conditionally on this tuple. Hence
\[
 \begin{aligned}
 P_2\boxplus C
 &=B\boxplus(m(Z)\boxplus C)\\
 &=B\boxplus(m(Z')\boxplus C)
 =m(Z')\boxplus(B\boxplus C).
 \end{aligned}
\]
The outer equalities use the metric product
\eqref{conemetric} for $(G',Z)$ and $(G',Z')$
separately. The middle equality is the partition
identity above. No joint independence of $(Z,Z')$
from $G'$ is required.

Finally apply Lemma~\ref{losscoarse}. With $t=T'$ the
loss relative to $a_0'-a_1'$ is at most a constant times
\[
 k\left\{
 s_0(t^{-9}+t^{-28})+|J|\beta t^{-3}
 +\rho_\iota t^{-10}+|J|s_0t^{-10}+\beta t^{-8}
 \right\}\ll k\beta t^{-2},
\]
since $\rho_\iota\le10\beta t^2$, $|J|\le3t$ and
$s_0\le\beta t$.
For large $m$ this is at most $k\beta/(2T')$.
The main term $a_0'-a_1'$ is precisely the sum in
\eqref{singleb} by \eqref{triangles}.
\end{proof}

\section{Comparisons at split auxiliary primes}\label{auxcompare}
\sectionopening{At $p'\in\mathcal S$ the reduction $r_{p'}$
preserves norms. We use it to prove
\eqref{auxcorr}--\eqref{auxswap}~(\S\ref{singleplace}). The estimate \eqref{auxpi}
concerns the local metric image $\jmath$ at the fixed place
above $p$ and requires a separate argument.}

\subsection{Properties used in the comparison}
\sectionopening{In this subsection, we use the reduction loss in \eqref{redloss} to compare pairings of the approximants from Section~\ref{singlearray} at a common split prime.}

Write $t=T_1$, $e=t^{-30}$ and take the reduction tolerance
$\tau'=t^{-80}$, large enough that $(p')^n/Q\le\tau'$ for each
modulus $Q$ used with $n$ layers. Write $J_a(X)$ for the orbit choice of
Lemma~\ref{onegridchoice} on the grid of
Section~\ref{singlearray}, with
$1\ge a(0,u)\ge\cdots\ge a(n,u)=0$
and support in $(1,Y)$. For the two auxiliary arrays,
monotonicity in the layer follows from
$(b_{il}-d'-a)_+$ in their definition, and their
largest entry is at most $b_{il}\lambda_{il}/s_i\le1$
when $s_i>0$. At $s_i=0$ both arrays vanish.
Throughout this section
\[
 n\log(2Y),\quad d\log Q\le t,\qquad
 |a|_1=\sum_{j<n}\int_1^Y a(j,u)\frac{\dd u}u\le n\log Y.
\]
Assume the following properties at this precision.
\begin{enumerate}
\item The point $J_a(X)$ has the approximation properties before
Lemma~\ref{globaldistance} at error $e$ and tolerance $\tau'$.

In particular off a set of probability $\le e$ its reduction is
within $e$ of $\Gamma_{p'}(a,E)$ for any uniform residue $E$
agreeing with $[X]_\sigma$ modulo the chosen $(p')^n$ outside
probability $\tau'$. Reduction preserves norms and sends observations
and their specified opposites to their residue versions.
\item Each individual point to be compared, including
$[Z]$, $[W]^-$ and $J_a(U)\boxplus[Z]$ below, has a rational
approximation at distance $O(e)$ with range and height at most
$\mathcal G^{10}$. Reduction commutes with the indicated sum to
$O(e)$ outside a set of probability $o(1)$.
Use \eqref{redloss} for these approximations.
\item Write $\Gamma_a(E)=\Gamma_{p'}(a,E)$ at a fixed good prime.

For uniform $E,E'$ and a finite observation $V$ assume
\begin{align}
 (\Gamma_a(E),\Gamma_b(E))_0&=\langle a,b\rangle_{\log},
 &(\Gamma_a(E),[V])_0&\ge0,\notag\\
 (\Gamma_a(E),[W]^-)_{0}&\ge-|a|_1,
 &\operatorname{dist}(\Gamma_a(E),\Gamma_a(E'))&\le
       4\sqrt{\mathsf H(E-E')} .\label{resrules}
\end{align}
If $E$ is independent of $V$, then for any function $f$ of $V$
with values modulo $(p')^n$,
\begin{equation}\label{absorb}
 \Gamma_a(E+f(V))\boxplus[V]=\Gamma_a(E)\boxplus[V].
\end{equation}

In particular \eqref{absorb} uses
the comparison of the weight function with the full observation, since
$a(0,u)\le1$.
\end{enumerate}
Here is how the two error scales in these assertions
are used. Take $D=T^{2c_*}$ as in Section~\ref{singlearray},
distinct from the local notation $T'=t$ of
Section~\ref{singleplace}. With the modulus lower bound
of Section~\ref{singlearray} and $n\zeta\le\log 2$,
\[
   \frac{(p')^n}{Q}\le\frac{2Y^n}{16Y^n D^{250000}}
             \le t^{-80}.
\]

Thus the residue paired to each input separately
can have the finer discrepancy $t^{-80}$. Replacing
the residue in \eqref{rawgrid} by this one adds
$O(\sqrt{h_2(2t^{-80})+2t^{-79}})=o(e)$ in distance
by \eqref{resrules}. The same estimate applies to
every admissible replacement. For the observations
of either sign use \eqref{linearentropy} and the
clipping argument before \eqref{nearflag}, with
precision at least $t^{30}$.

The two-term estimate
of Section~\ref{heightaddition} then gives the second
assertion, increasing $\mathcal G$ before choosing
the cluster exponent. The coarser error $O(t^{-40})$
in the translations below enters only in comparing
two residue flags already constructed. We never
ask that an input with that larger discrepancy
approximate its target to within $e$.

For any bounded number of these comparisons one can choose a common
$p'$ so that
\begin{align}
 \operatorname{dist}(x,y)&\le\operatorname{dist}(r_{p'}x,r_{p'}y)+O(e),
 & (x,y)_0&\ge (r_{p'}x,r_{p'}y)_0-O(e(|x|+|y|+e)).
 \label{goodpair}
\end{align}
Indeed use \eqref{redloss} with $\xi=e$, $R=2\mathcal G^{10}$
and threshold $e^2/(8R)$. The exceptional probability is
$O_L(C_0 R^3/(e^3\Lambda))=o(1)$. Transfer from the perturbations
to the given points by nonexpansion.

The second assertion follows
by squaring and using preservation of norms.
In particular
\begin{equation}\label{normJ}
 |J_a(X)|\le \|a\|_{\log}+e\le\sqrt{n\log Y}+e
\end{equation}
by taking a single good prime. If $\mathsf H(V)\le2t$ and
$\mathsf H(W)\le4t^2$ we obtain
\begin{align}
 (J_a(X),[V])_0&\ge-O(e\sqrt t),&
 (J_a(X),[W]^-)_{0}&\ge-|a|_1-O(et).\label{opptransfer}
\end{align}
Here \eqref{resrules} is used for a single uniform residue coupled
to $X$, and \eqref{super} controls changing the first point by $e$.

\subsection{Error of a translation}
\sectionopening{In this subsection, we use \eqref{resrules} to bound the change in an observation by the probability that a translation changes its residue.}

For $\theta\ge0$ put $u_\theta=\min(\theta,1/2)$ and write
$\Psi(\theta)=\sqrt{h_2(u_\theta)+\theta t}$, with $h_2(0)=0$.
For $\theta=O(t^{-40})$ this is $O(t^{-19})$ by
$h_2(\theta)\le\theta\log(\e/\theta)$. If two uniform inputs of
the same modulus differ with probability at most $\theta$, the two
corresponding uniform residues may be taken to differ with probability
at most $\alpha=\theta+2\tau'$. If the actual probability
is $q_0$, recording the exceptional event and then the
difference bounds its entropy by
\[
 h_2(q_0)+q_0 n\log p'
 \le h_2(u_\alpha)+\alpha t=\Psi(\alpha)^2 .
\]
Thus \eqref{resrules} and \eqref{goodpair} imply
\[
 \operatorname{dist}(J_a(X),J_a(X'))\ll e+\Psi(\theta+2\tau').
\]

\additionalresult
\begin{lemma}\label{auxshiftbound}
Let $X,X'$ be uniform inputs of the same modulus. Let $V$
be independent of $X$ with finite range and entropy at most $2t$.
If
\[
 \Pr\{[X']_\sigma\ne[X]_\sigma+f(V)\}\le\theta=O(t^{-40}),
\]
where the comparison is in $\mathcal O_L$, then
\begin{equation}\label{smallshift}
 \operatorname{dist}(J_a(X')\boxplus[V],J_a(X)\boxplus[V])
 \ll e+\Psi(\theta+2\tau').
\end{equation}
\end{lemma}
\begin{proof}
Couple the residue $E$ for $X$ independently of $V$ and write
$E'$ for the residue coupled to $X'$. Translation conditional
on $V$ preserves uniformity. The two coupling errors give
\[
 \Pr\{E'\ne E+\overline{f(V)}\}\le\theta+2\tau'.
\]
Apply \eqref{resrules} to this difference, \eqref{absorb}
to remove the translation in the presence of $[V]$, and
\eqref{goodpair} to the two sums. Equality merely modulo $Q$
would not give the displayed probability bound since $Q$ is
generally prime to $p'$.
\end{proof}\endgroup

\subsection{The positive correlation}
\sectionopening{In this subsection, we combine the recovery estimate \eqref{recovermass}~(\S\ref{shearorder}) with \eqref{goodpair} to obtain a lower bound for the correlation before reduction.}

Suppose $Z,U_0$ are independent uniforms, $X$ is uniform, and
$[X]_\sigma=[Z]_\sigma+[U_0]_\sigma$ except with probability
$\theta=O(t^{-40})$. Assume also $\mathsf H(Z)\le 2t$, as holds for each $Z_i$
since $d\log Q_i\le z\le t$. Consequently
\[
 |J_a(U_0)\boxplus[Z]|
 \le\sqrt{n\log Y}+e+\sqrt{2t}\ll\sqrt t .
\]
At a good prime, choose the uniform residue
$E$ for $U_0$ independently of $Z$, and set
$E_1=E+\overline{[Z]_\sigma}$. Choose a separate admissible residue $E_X$ for $X$.
The union of its failure event, that for $E$, and the
failure of the integral identity has probability at
most $\theta+2\tau'$. Off this union $E_X=E_1$. We
use the approximation for $J_b(X)$ with $E_X$ and
then \eqref{resrules} to pass from $E_X$ to $E_1$.
Independence of $E$ and $Z$ gives \eqref{absorb} for
the other argument. Thus
\begin{align*}
 (J_b(X),J_a(U_0)\boxplus[Z])_0
 &\ge (\Gamma_b(E_1),\Gamma_a(E)\boxplus[Z])_0
          -O\big(\sqrt t(e+\Psi(\theta+2\tau'))\big)\\
 &= (\Gamma_b(E_1),\Gamma_a(E_1)\boxplus[Z])_0
          -O\big(\sqrt t(e+\Psi(\theta+2\tau'))\big)\\
 &\ge\langle b,a\rangle_{\log}-O(t^{-18}).
\end{align*}
For the last inequality use \eqref{super} and the nonnegative
pairing in \eqref{resrules}.

There is also a two-sided estimate for a finite observation
$V$ with $\mathsf H(V)\le2t$. At a common good prime
for $J_a(X),[V]$, let $E$ be an admissible uniform
residue coupled to $X$. Then
\begin{equation}\label{globalmasscontact}
 \begin{aligned}
 (J_a(X),[V])_0&\le |a|_1+e\sqrt{2t},\\
 (J_a(X),[V])_0&\ge |a|_1-
      \|a\|_{\log}\sqrt{\mathsf H(E\mid V)}-O(e\sqrt t).
 \end{aligned}
\end{equation}
For the first line reduction can only increase the
pairing, by contraction and preservation of norms.

In the residue space replace $r_{p'}J_a(X)$ by
$\Gamma_a(E)$ and apply \eqref{scalaranyobs}, with
mass $|a|_1$ by \eqref{zgram}. In the reverse direction
use \eqref{goodpair}, the same replacement, and
\eqref{recovermass}. In particular if $V$ determines
$X$, the prescribed residue of $X$ is a decoder
with error at most $\tau'$, so
\[
 \left|(J_a(X),[V])_0-|a|_1\right|
 \ll e\sqrt t+\sqrt{t(h_2(\tau')+\tau't)} .
\]
This calculation uses the conditional entropy at
the chosen prime. For observations that do not
recover the input we retain the lower bound of
\eqref{opptransfer}.

\begin{proposition}\label{auxfour}
Assume the properties of Section~\ref{auxcompare} and the
independent-factor rules. Then \eqref{coarsecorr}, the norm bounds
in Input~\ref{auxpoints} and \eqref{auxcorr}--\eqref{auxswap} hold
for the choices in Section~\ref{singleplace}.
\end{proposition}
\begin{proof}
In each block $Z,U^-,Y$ are independent, since $U\mapsto U^-$
is a translation conditional on $Y$. Apply the positive correlation estimate for
$(J_b(X),J_a(U_0)\boxplus[Z])_0$ proved above
with $U_0=U^-$, $b=D_i$ and $a=D_i^0$.
Here the required identity in $\mathcal O_L$ follows
from \eqref{shearX} after also excluding the wrap of
$Z+U^-$ modulo $Q_i$, of probability at most $dM_i'/Q_i$.
Within one index write $E_i=J_{D_i^0}(U_i^-)$,
$F_i=J_{D_i^1}(Y_i)$ and $J_i=J_{D_i}(X_i)$.
The three inputs $U_i^-,Y_i,Z_i$ form a product,
so by \eqref{conemetric} the second argument can be
written as $s_i((E_i\boxplus[Z_i])\boxplus F_i)$.
Separately $X_i$ and $Y_i$ are independent, whence
$(J_i,F_i)_0=0$ by \eqref{exactdisjoint}. Thus
\[
 (J_i,s_i((E_i\boxplus[Z_i])\boxplus F_i))_0
       \ge s_i(J_i,E_i\boxplus[Z_i])_0 .
\]
All points of this comparison are fixed over the full
block of index $i$ with zero projection. Applying
\eqref{conemetric} across these blocks and polarizing
adds the inequalities and proves \eqref{auxcorr}.

For \eqref{auxopp} apply \eqref{opptransfer} to the points on
$Y_i^+$ and the opposite of the whole $W$. Its entropy is at most
$\sum_i d\log Q_i\le kt\le t^2$. Superadditivity yields the bound
with error $O(ks_0t^{-29})$. The first part of \eqref{opptransfer}
likewise gives $(J,[C_i'])_0\ge-O(ke\sqrt t)$, which implies
\eqref{coarsecorr} for large $t$.

We have $[\mathfrak s X]_\sigma=[X]_\sigma-\pi [W]_\sigma$
except with probability $O_L(t^{-41})$ in each block. Indeed,
besides the exceptions in \eqref{shearX} we discard wraparound
modulo $Q_i$, of probability $\ll_L t h'D_i'/Q_i$ by independence
of $W_i,X_i$. Apply Lemma~\ref{auxshiftbound} with $V=W_i$. The independence
of the blocks and equivariance under $\mathfrak s$ give
\eqref{auxtrans}, even with a sum of the distance errors.
For \eqref{auxswap} use \eqref{yswap} and the estimate for two
inputs that coincide outside an exceptional event. Both inputs
are uniform, one by translation conditional on $W$, the other
by translation of $V$ conditional on $H'$ and independence of $L'$.

Finally \eqref{normJ} gives $|J|\le k(\sqrt t+e)\le2k\sqrt t$
and $|J|\le3t$ using $k\le T=t^{1/20}$.
Since $n\log Y\le z$, the norms of each of $E(U)$, $F(Y^+)$,
$F(Y^\circ)$ are at most $2s_0\sqrt{kz}$ by addition of squares.
Also $|m(Z)|,|T_\iota|\le s_0\sqrt{kz}$, since the observed
variables have entropy at most $z$ per block, and
$|s_0[G']|\le 2s_0\sqrt{kz}$ by the four side lengths in $G'$.

Indeed in case $A$ the joint input for the coarse observation
has side lengths $Q(n_i),v_i'$ in each coordinate, with
$Q(n_i)v_i'=Q_*$. In case $B$ there is only the side $Q_*$.
Thus in both cases its entropy is at most $d\log Q_*\le z$,
including the extra digit. Each of the four side lengths
defining $G'$ is at most $Q_i$, so $\mathsf H(G')\le4kz$.
The triangle inequality for $\boxplus$ gives the asserted bounds.
More precisely, put $\kappa=s_0\sqrt{kz}$. We obtain
\[
 |P_1|\le5\kappa,\qquad |r|\le6\kappa,\qquad
 |T_\iota\boxplus r|\le7\kappa .
\]
\end{proof}

\subsection{The common interpolation argument}
\sectionopening{In this subsection, we relate \eqref{auxpi} to the argument of
Sections~\ref{rectangle}--\ref{poly}. The indicator weight functions for
the split place can be replaced by fractional weight functions. We specify
precisely where the interpolation hypotheses are needed with this
greater generality.}

For the comparison of one coordinate with a second coordinate take
$T_*=t^3$, $\mathfrak b=\beta T_*$ (a real scalar in this paragraph)
and scaled weight functions
\[
 B_{0,r}(u)=s_i D_i^0(r,u),\qquad
 B_{1,r}(u)=s_i D_i^1(r,u).
\]
Only the component $\sigma$ is active. For the split comparison the
scalar was $\beta$ and $B$ was $\beta$ times the original array.
In either case the weight functions divided by the scalar take values in
$[0,1]$.

The triangular pair satisfies on every cell
\begin{align*}
 B_{0,r+1}&=B_{1,r}\le B_{0,r},&
 B_{0,r}-B_{1,r}&=1_{r<b_{il}}\,\lambda_{il}.
\end{align*}
When the latter is nonzero it lies between $\beta/T_*^2$ and $u$,
since every positive $s_i$ is at least $\beta/t$ by the
cutoff in Section~\ref{cancel} and the choice $a_2=2a$.
Indeed $b_{il}\le2m$, $u_l\ge\beta$ and $2mt\le T_*^2$, so
$\beta/T_*^2\le\min(u_l,s_i/b_{il})\le u$ on these cells.
All differences are supported in
\[
 [l_*,h_*]=[\max(\beta,3H_i^{\rm end}/p),H_i^{\rm end}] .
\]
If the interval is empty the pair vanishes. Otherwise
$h_*/l_*\le p/3\le p(1-1/T_*)$ and $h_*\le\beta T_*^2$.
With $K=\lceil T_*^{60}\rceil$, on every nonzero difference
we have
\[
 2u/K\le2\beta T_*^{-58}<\beta/T_*^2
 \le\lambda_{il}\le u .
\]
Thus \eqref{redistribution} holds also for the fractional
entries. At $s_i=0$ we use the zero pair throughout.

When the pair vanishes the change can simply be omitted.

Take the active input to be $U_i$, its successor $Y_i$, and all
other pairs as the independent remaining coordinates. Replace the
first $i-1$ inputs by their translates $U_j^-$ before this step.
The remaining coordinates still form independent pairs and are
independent of $(U_i,Y_i)$, by translation conditional on the $Y_j$.
Their joint log cardinality is at most $2kt\le T_*$.

The change at step $i$ uses the multipliers $0$ and
$-\sigma^{-1}(\pi)$, since the $\sigma$ basis sends the latter to
$-\pi$. Thus both evaluation parameters have residue zero at
$\iota$. The reduction modulo $M_i'$ in $U_i^-$ causes a discrepancy
of probability $\ll_L tD_i'(h')^2/M_i'$. If the construction needs
a bound $T_*^{-a'}$ here, take $c_2>3a'+2$.
The integer lifts $0,\ldots,p-1$ still give $p$ distinct residue
points, regardless of the residue degree.

In the scalar identity \eqref{rectidentity} use $B$ in place of
the scaled indicators and $[l_*,h_*]$ for the endpoints. The proof
uses only the support and sign of the difference.
Assume the triangular case of \eqref{interpolmatch} and
\eqref{jetdegree}--\eqref{jettop} for a single saturated family at this step.
Take $Y_i$ as the later observation and the inactive pairs in
their current coordinates as the earlier one. For each integer
lift $v$ the map
\[
 (U_i,Y_i)\longmapsto([U_i+vY_i]_{M_i'},Y_i)
\]
permutes the product. Thus the two endpoint observations
are independent and together give the full observation, so
$\bar F_1\boxplus\bar F_{2,v}=\bar F$ at the fixed place.
Here $Q=p$ in \eqref{margin}. The lifts $0,\ldots,p-1$
index the endpoint tests. For the interpolation conditions choose
$K$ distinct elements of
$\{-1,\ldots,-(K+2)\}\setminus\{0,-\pi\}$. The two evaluations use
this same family.
The coefficients on the original orbit points before scaling
by $\mathfrak b=\beta T_*$ are $s_j/\mathfrak b\le1$.
Use \eqref{localdegree} from \eqref{raydegree} and
Proposition~\ref{contactproof} at both parameters.
For $r=\lceil\beta/T_*^{10}\rceil$, the estimates
$R_0\le3\beta T_*^6$, $K\ge T_*^{60}$ and
$O_0(r)\le\beta^2T_*^{40}$ of the interpolation construction
and Proposition~\ref{ordbound} give, by \eqref{twoliftbound},
\[
 d(\jmath(y_0),\jmath(y_{-\pi}))^2
 \le48\beta T_*^6+256\beta^2T_*^{-4}
 \le304\beta^2T_*^{-4}.
\]
Including both errors in \eqref{interpolmatch} gives
$\sqrt{304}\,\beta T_*^{-2}+2\beta T_*^{-9}\le\beta/T_*$
for large $t$. Summing at most $k$ changes proves
\eqref{auxpi} for the fixed orbit points.

\section{Changing the polynomial data}\label{variation}
\sectionopening{For data $z,z'$ put
$\delta=\sum_i\operatorname{dist}(z_i,z_i')$.
Proposition~\ref{intervar} bounds the change of the interpolants
by $\delta$ and the remainder in the first variation by $\delta^2$.
Adding a single condition gives \eqref{extrajet}.}

\subsection{A pairing of families}
\sectionopening{In this subsection, we extend the rank pairing to saturated families and use \eqref{interenergy}~(\S\ref{poly}) to compare an interpolant with a competing family.}

Let $\mathcal A,\mathcal B$ be two decreasing filtrations by
saturated families, with finitely many steps of finite defect and
constant full and zero tails. In this section write
$\|\mathcal A\|$ for the norm of any evaluation, $D_{\mathcal A}$
for its integrated defect and $I_x(\mathcal A;z)$ for its integrated
jet intersection. Use $J_m^x\mathcal A$ for its $m$-jet filtration.
Define
\[
 [\mathcal A,\mathcal B]=
 \lim_{m\to\infty}\frac1m(J_m^x\mathcal A,J_m^x\mathcal B)_0.
\]

This limit exists and is independent of $x$. Indeed for fixed steps
$A,B$, their degreewise intersection $C$ is saturated. We have
\begin{align*}
 \operatorname{rk} C_m
 &\le\operatorname{rk}(J_x(A,m)\cap J_x(B,m))\\
 &\le\operatorname{rk} C_m+D(A)+D(B),
 \qquad m^{-1}\operatorname{rk} C_m\longrightarrow\rho(C).
\end{align*}
The first $m$ coefficients at $x$ identify the degree $m-1$
polynomials with the full coefficient object.

In each jet image the
subobject so obtained has codimension at most the defect. The
limit follows from the increasing first differences, without
assuming $D(C)<\infty$. The rank formula for pairings proves
the assertion, with $\rho(C)$ in place of the intersection rank.
In particular, put
\[
 d_*^2=\|\mathcal A\|^2+\|\mathcal B\|^2-2[\mathcal A,\mathcal B]
 =\lim_m m^{-1}\operatorname{dist}(J_m^x\mathcal A,J_m^x\mathcal B)^2 .
\]

On representatives $d_*$ is a pseudometric. The following
comparison uses the actual defect of each family. No equality
of defects is inferred from $d_*=0$.

Apply Lemma~\ref{flagsegmentcomparison} in the coefficient objects and
the subdivision argument following \eqref{lipschitz}.
In polarization form the resulting quadrilateral inequality gives
\[
 |(a,c)_0-(a,d)_0-(b,c)_0+(b,d)_0|
 \le\operatorname{dist}(a,b)\operatorname{dist}(c,d).
\]
By Lemma~\ref{jetlimit} applied twice, for integral $z,z'$,
\begin{align}
 \big|I_x(\mathcal A;z)-I_x(\mathcal A;z')-
 I_x(\mathcal B;z)+I_x(\mathcal B;z')\big|
 &\le d_*\operatorname{dist}(z,z').\label{fourjet}
\end{align}
In fact the two test objects are $L_m(z),L_m(z')$, whose distance
is $\sqrt m\operatorname{dist}(z,z')$. The lemma applies also at
infinity in its own coordinates. Its proof uses only saturation.

\begin{lemma}[Variational inequality for two families]\label{crossfamily}
If $\mathcal B$ interpolates $(a_i,z_i)$ by the construction of
Section~\ref{poly}, then
\[
 \mathcal L_z(\mathcal A):=\sum_i I_{a_i}(\mathcal A;z_i)-D_{\mathcal A}
 \le [\mathcal A,\mathcal B],\qquad
 \mathcal L_z(\mathcal B)=\|\mathcal B\|^2 .
\]
\end{lemma}
\begin{proof}
Fix a step $A=\mathcal A(b)$. Write $B_j$ for the saturation
generated by $W_j$ and $c_j=\operatorname{rk}(A_j\cap W_j)$.
At a point off all the $a_i$, the evaluation image of this
intersection has rank $c_j-c_{j-1}$ by division. All its polynomial
multiples, taken before evaluation, belong to $A\cap B_j$.

In length $j+h$ their rank is at least $(h+1)(c_j-c_{j-1})$,
by taking successive orders of vanishing at the evaluation point.
Thus $c_j-c_{j-1}\le\rho(A\cap B_j)$. Sum in $j$ and use
\eqref{rr}, noting that $B_j$ is full for $j>2R$:
\[
 \sum_i I_{a_i}(A,z_i)-D(A)
 \le\sum_{j=1}^{2R}\rho(A\cap B_j)-R\rho(A).
\]
In fact, for $m\ge 2R$ we have
\[
 c_m-(m-R)\rho(A)
 \le\sum_{j=1}^{2R}\rho(A\cap B_j)-R\rho(A),
\]
since each of the last $m-2R$ terms is bounded by $\rho(A)$.
The right side is the inner integral defining the family
pairing, before subtraction of the negative-tail term. For a
full step it equals $\sum_{j=1}^{2R}r_j-R=\sum_i\mu_i$,
and for a zero step it vanishes. Thus the same subtraction
makes both sides integrable after taking the limit in $m$.

Integrate in $b$ with the same negative-tail subtraction as in
\eqref{interenergy}. This proves the inequality, and
\eqref{interenergy} gives equality for $\mathcal B$.
\end{proof}

\subsection{Stability and first variation}
\sectionopening{In this subsection, we apply Lemma~\ref{crossfamily} in both directions to bound the effect of changing the prescribed flags or adding a test.}

Let $\mathcal B'$ interpolate the integral tests $z_i'$ at the
same distinct points. Increasing a range bound $R_i$ by $a\in\Z_{\ge0}$
inserts $a$ initial zeros in the Taylor expansion at $a_i$,
then the old conditions and finally $a$ unconstrained terms.
If $\ell_i$ vanishes at $a_i$, the new space in length $j$
is $\ell_i^a W_{j-a}$ for $j>a$ and zero for $j\le a$.
At the other nodes multiplication by $\ell_i^a$ and its inverse
preserve the nested conditions. Since $R$ increases by $a$,
the section spaces at each fixed threshold therefore generate
the same saturated family. The jet integral is independent of
the range bound by Lemma~\ref{jetlimit}. In particular adjoining
a new point with zero test changes neither the interpolant nor
the functional, since we may use range zero there.

\begin{proposition}[First variation of the squared norm]\label{intervar}
With $\delta=\sum_i\operatorname{dist}(z_i,z_i')$ one has
\begin{align*}
 \operatorname{dist}(Y_x,Y_x')&\le d_*(\mathcal B,\mathcal B')\le\delta,\\
 d_*(\mathcal B,\mathcal B')^2&\le \|\mathcal B'\|^2-\|\mathcal B\|^2
       -2(\mathcal L_{z'}-\mathcal L_z)(\mathcal B)
       \le \delta^2 .
\end{align*}
In particular, for one extra condition $(x,z)$ at a point outside the original list,
\begin{equation}\label{extrajet}
 I_x(\mathcal B;z)\ge
 \tfrac12(\|\mathcal B'\|^2-\|\mathcal B\|^2-|z|^2) .
\end{equation}
\end{proposition}
\begin{proof}
The rank of the intersection of the two evaluations is at least
the evaluation rank of the intersection, giving the first inequality.
Use Lemma~\ref{crossfamily} in both orders to obtain
\[
 d_*^2\le
 (\mathcal L_{z'}-\mathcal L_z)(\mathcal B')-
 (\mathcal L_{z'}-\mathcal L_z)(\mathcal B)\le d_*\delta,
\]
where \eqref{fourjet} gives the upper bound.

The expression in the
second line of the proposition is at least $d_*^2$ by
$\mathcal L_{z'}(\mathcal B)\le[\mathcal B,\mathcal B']$.
Adding this expression to the one with primes reversed gives at
most $2d_*\delta$. The reverse expression is itself
at least $d_*^2$. Thus the upper bound for either one is
\[
       2d_*\delta-d_*^2=\delta^2-(\delta-d_*)^2.
\]
In particular the coefficient of $\delta^2$ is sharp.
At a single node start with zero and insert a nonzero
integral test $z$ of range $R$ at a finite point $a$.
For $-R<b\le R$, put $e=R-\lceil b\rceil+1$.
All coefficients of $W_e$ in the coordinate $X-a$ lie in
$z(b)$, and the term $(X-a)^{e-1}v$ is allowed for every
$v\in z(b)$. Saturation thus gives the constant family with
step $z(b)$. The expression is $|z|^2=\delta^2$.
\end{proof}

For an extra condition at infinity one uses homogeneous Taylor
coordinates. The dimension count \eqref{hilbert} remains valid by
simultaneous expansion at distinct points of the projective line.
For instance one may change coordinates to move all the points to
the affine line over a sufficiently large field. A change of local
parameter with invertible linear term and multiplication by a unit
preserve the nested Taylor constraints. In the applications below
we always have spare points to choose the affine chart.

\section{Interpolation at a second prime}\label{secondprime}
\sectionopening{Fix the prime $p$ of Section~\ref{lifts}.
To compare the two lifts at $p$, we interpolate at a split
prime $P\in\mathcal S$. The bounds \eqref{curvenorm} and
\eqref{extraest} concern the original family and the family
with one more condition, respectively.}

We keep the two archimedean bounds separate.
\[
 T=T_*,\qquad K=\lceil T^{60}\rceil,\qquad
 U=\beta T^2,\qquad E=\beta^2 T^{30},\qquad \beta\ge T^{1000}.
\]
These symbols are local to this section. We write the scaled arrays
as $B_\alpha(r,u)$, indexing by the pairs of an input and an
automorphism. Write $0,1$ for the two active pairs. Except in these
two indices, the subscripts stand for arbitrary elements of the
index set $\mathcal I$. Assume
\begin{align}
 &|\mathcal I|\le T,\quad n\log P\le T,\quad
 0\le B_\alpha\le U,\quad
 \operatorname{supp}_{\rm nz} B_\alpha\subset[0,n)\times(1,P),
 \label{ressize}\\
 & B_0(r+1,u)\le B_1(r,u)\le B_0(r,u),\qquad
 d_r(u)=B_0(r,u)-B_1(r,u)\in\{0\}\cup[2u/K,u].
 \label{redistribution}
\end{align}
Here $\operatorname{supp}_{\rm nz}B_\alpha$ denotes the set of
$(r,u)$ at which $B_\alpha(r,u)\ne0$. Each weight function decreases weakly in $r$.
Require $u\le U$ on the differences.
The arrays and their indexing set are fixed throughout
the sample. In particular \eqref{ressize} holds for every
$P\in\mathcal S$, so the upper limit $P$ in $\int_*$
may be replaced by $\min\mathcal S$. Thus all the masses
and $D_1$ are independent of the auxiliary prime.
For every nondistinguished automorphism the arrays on
the active input and its successor agree.
For the split comparison the first inequalities of
\eqref{redistribution} follow from \eqref{interlace}. For the
triangular pair they follow from $B_{0,r+1}=B_{1,r}\le B_{0,r}$
in Section~\ref{auxcompare}. In either case, on $\{d_r>0\}$,
\[
 \frac{2u}{K}\le 2\beta T^{-58}\le\frac{\beta}{T^2}
 \le d_r\le u .
\]
For a one-layer translation with zero successor the first
inequalities are immediate.

In these formulas $D_1$ is as in
Section~\ref{rectangle}. Use the abbreviations
\[
 \int_* f=\sum_{r<n}\int_1^P f(r,u)\frac{\dd u}u,\quad
 M_\alpha=\int_* B_\alpha,\quad
 M_2^{\rm sq}=\sum_{\alpha\in\mathcal I}\int_* B_\alpha^2,\quad
 M_{\rm tot}=\sum_{\alpha\in\mathcal I} M_\alpha .
\]
Thus $D_1=\int_* u d$ with $d(r,u)=d_r(u)$. The superscript on
$M_2^{\rm sq}$ distinguishes the sum of squares from a component
mass. A coordinate mass $M(j)$ sums $M_\alpha$ over automorphisms.

\subsection{The two residue formulas}
\sectionopening{In this subsection, we express the interpolation norm and the response to an extra test in terms of the redistributed weight functions of \eqref{redistribution}.}

Let $\mathbf e=(e_\alpha)$ be independent uniforms in $\Z/P^n\Z$.
For $s\in\mathbb F_P$ write $\mathbf e_s$ for the result of changing
$e_0$ to $e_0+\tilde s e_1$, with $\tilde s$ any lift of $s$.
At infinity interchange $e_0,e_1$. Let $\Gamma(B,\mathbf e_s)$
denote the residue point for the array. For a set $\mathcal N$
of $K$ finite points of $\mathbb F_P$, let $\mathcal Y$ be the
interpolation of $\Gamma(B,\mathbf e_s)$ at $s\in\mathcal N$.
We use the following properties of the residue model. We include
the exact numerical form of the second property to display where
the function $\min(t,u)$ comes in.

Assume $P\ge7$ and $3\le K\le P$. All arrays are measurable
and the observations are taken on finite boxes, allowing common
finite refinements. For a test at $s$ use the lift defining the
actual variable $L$. Independence of the array flag from this
choice does not assert independence of the observation from it.
Proposition~\ref{commonarrays} proves the two properties below
under its hypotheses on the residue model.

\begin{arithinput}[Residue interpolation]\label{resinterp}
In the residue model of \eqref{zgram} take
\[
 \Gamma(B,\mathbf e_s)=
 \mathop{\boxplus}_\alpha Z(B_\alpha;(\mathbf e_s)_\alpha)
\]
with
$n\ge1$ and the independent uniform coordinates fixed above.
For a fixed basis their pairing is the logarithmic inner
product by \eqref{zgram}. In \eqref{redistribution} the
inequality $B_0(i+1,u)\le B_1(i,u)$ permits a shear by
a multiple of $P$ by \eqref{arrayshear}, so the flag is
independent of the chosen lift. Put
\[
 h(r,u)=\mathbf1_{d_r(u)>0}\frac uK,\quad
 B'_0=B_0-h,\qquad B'_1=B_1+h,\qquad B'_\alpha=B_\alpha\ (\alpha\ne0,1).
\]
The first property is the formula
\begin{equation}\label{residuecurve}
 \mathcal Y_s=K\Gamma(B',\mathbf e_s)
\end{equation}
at finite points, with the corresponding swapped formula at
infinity. It suffices at infinity to have the distance estimate
\[
 \operatorname{dist}(\mathcal Y_\infty,K\Gamma(B,\mathbf e_\infty))\le 2UT.
\]

For $s\notin\mathcal N$, including infinity, let $L$ be the first
entry of $\mathbf e_s$. Let $Z$ be an observation equivalent to
$(L,Z')$ with $Z'$ independent of $L$. For $\alpha$ in a set
$A\subset\mathcal I\setminus\{0,1\}$ require $Z$ also to be
equivalent to $(e_\alpha,Z_\alpha')$ with $Z_\alpha'$ independent
of $e_\alpha$. Equivalence means that each determines the other.
Write $\mathcal Y^+$ for the interpolation with the additional
datum $t[Z]$ at $s$, $1\le t\le U$. Put
\[
 G=(K(2\min(d,u)-d)-2u)_+,\qquad C=\tfrac12(K(B_0+B_1)-G).
\]
The second property is
\begin{align}
 \frac{\|\mathcal Y^+\|^2-\|\mathcal Y\|^2}2
 &\ge t\int_*C +\int_*G\min(t,u)
 + Kt\sum_{\alpha\in A}M_\alpha
 -\frac{3t}{K-2}\int_*G .\label{residueextra}
\end{align}
\end{arithinput}

\begin{lemma}[Norm and evaluation bounds]\label{resnumerical}
Under Input~\ref{resinterp},
\begin{align}
 K^2 M_2^{\rm sq}-2KD_1\le \|\mathcal Y\|^2&\le K^2 M_2^{\rm sq},
 \qquad \|\mathcal Y\|\le KUT,\label{curvenorm}\\
 \operatorname{dist}(\mathcal Y_s,K\Gamma(B,\mathbf e_s))&\le2UT ,
 \label{curvedist}\\
 \tfrac12(\|\mathcal Y^+\|^2-\|\mathcal Y\|^2)
 &\ge K L_A(t)-12U^2T,\label{extraest}\\
 L_A(t)&=t\Big(M_1+\sum_{\alpha\in A}M_\alpha\Big)+
                \int_*d\min(t,u).\notag
\end{align}
\end{lemma}
\begin{proof}
Since $0\le2h\le d$, the changed entries lie between $B_1$ and
$B_0$. They remain decreasing in the layer index by interlacing.
Pointwise
\[
 (B'_0)^2+(B'_1)^2=B_0^2+B_1^2-2h d+2h^2,\qquad
 K\int_* h d=D_1 .
\]
Use the isometry at a finite point and
$M_2^{\rm sq}\le U^2 T^2$ to prove \eqref{curvenorm}.

The squared distance in \eqref{curvedist} is
$2K^2\int_*h^2\le 2U^2 T$ wherever \eqref{residuecurve} holds.
For the last assertion,
\[
 G=Kd-2Kh,\qquad C=K B_1+Kh .
\]
In \eqref{residueextra} the term involving $Kh$ has size
$\le U^2T$ since $|t-2\min(t,u)|\le t$. The last loss is at
most $3K U^2T/(K-2)\le9U^2T$. This proves \eqref{extraest}.
\end{proof}

For the finite test take $Z$ to be the observation for $F_{2,v}$,
with $A$ consisting of every component of $\mathcal A_2$ and the
components of the active input other than the distinguished
automorphism. For infinity take the observation for $F_1$, with
$A$ consisting of all components of $\mathcal A_1$ and the
nondistinguished components of the successor.

At the finite point
the nondistinguished entries of the active input are first changed
by the same translation with the corresponding conjugate multiplier.
Such shears preserve the residue point when the two weight functions agree
and the residue construction is invariant under basis change for
equal weight functions.

For a fixed finite test, make these changes of the
nondistinguished entries in the base tuple, keeping
them the same at \emph{all} the interpolation nodes.
They are invertible shears on pairs disjoint from
the distinguished pair. Thus they preserve the product
law and commute with each node shear.

By the stated
invariance every original node flag is unchanged.
In this basis the active entries read at the test
include the sheared nondistinguished ones. Since the two masses
in each of these components agree, in either case
\[
 M_1+\sum_{\alpha\in A}M_\alpha=M(1)+\sum_{j\in\mathcal A_i}M(j),
 \qquad L_A(t)=L(t,\mathcal A_i)
\]
with $i=2$ at a finite point and $i=1$ at infinity.

\subsection{Making the recovered coordinates exact}
\sectionopening{In this subsection, we use a finite coupling to remove
the error in the selected entries of \eqref{residueextra}. All couplings may be realized by refining the
underlying finite space, since all the probabilities used are
rational. We assume the construction respects such refinements.}

\begin{lemma}\label{unifexact}
Let $Z$ be uniform on $N$ values and $(V,W)$ uniform on a product
of two sets, the first of size $M$. Suppose a map $f$ from
the alphabet of $Z$ to that of $V$ satisfies
$\Pr(f(Z)\ne V)\le\delta<1/4$. There are a uniform product
$(\widetilde V,\widetilde W)$ of the original sizes and a uniform
$\widetilde Z$ on $M b$ values for a positive integer $b$, with
\[
 \Pr(\widetilde Z\ne Z)\le2\delta,\qquad
 \Pr((\widetilde V,\widetilde W)\ne(V,W))\le 12\delta ,
\]
where unused values are allowed. Moreover $\widetilde Z$ is
equivalent to $(\widetilde V,H)$ with $H$ uniform on $b$ values
and independent of $\widetilde V$.
\end{lemma}
\begin{proof}
Let
\[
 n_j=\#f^{-1}(j),\qquad N=a M+r,\qquad 0\le r<M.
\]

The total variation distance from uniform is at most $\delta$, so
\[
 \delta N\ge\tfrac12\sum_j|n_j-N/M|\ge r(M-r)/M.
\]
Indeed the minimum occurs when the counts differ by at most one,
by transferring from a larger count to a smaller one. Round
$N/M$ to the nearest integer $b$. Then $|N-bM|\le2\delta N$,
so $b\ge1$. Retain $\min(n_j,b)$ letters from each fibre of
$f$. Complete these to an alphabet of size $bM$ using old letters
first and distribute the remaining letters among the deficient
fibres to obtain a map $\tilde f$ with $b$ letters in each fibre.
In a maximal coupling of $Z$ with the uniform $\widetilde Z$ on
this alphabet,
\[
 \Pr(Z\ne\widetilde Z)
 =1-\frac{\min(N,bM)}{\max(N,bM)}\le 2\delta .
\]

The number lost is at most
$\sum_j(n_j-N/M)_++|N-bM|\le3\delta N$.
Hence $\widetilde V=\tilde f(\widetilde Z)$ differs from $V$
with probability at most $6\delta$. Number the values within each
new fibre to obtain $H$. Finally couple $W$ to a uniform
$\widetilde W$ conditionally on $\widetilde V$. The average total
variation error is the distance of the law of $(\widetilde V,W)$
from that of $(V,W)$, at most $6\delta$.
\end{proof}

Apply the lemma with $V$ the tuple of $L$ and the entries indexed
by $A$, and $W$ the remaining uniform entries in that basis.
Invert the change of basis after coupling. If each entry can be
read with error $T^{-900}$, then $\delta\le T^{-899}$.
For each fixed extra test at $s$ the construction uses a
single changed tuple at all the interpolation nodes.
In particular the first entry in the basis for $s$ and each entry
in $A$ have the independent complements required in
Input~\ref{resinterp}.

Suppose $|\operatorname{im}Z|\le\e^{2T}$.
Using the entropy estimate
$\mathsf H(V_0\mid V_1)\le h(\epsilon)+\epsilon\log|\operatorname{im}V_0|$
for a recovery error $\epsilon$, the distance of $[Z]$ from
$[\widetilde Z]$ is $O(T^{-440})$ by the observation metric.
For the array use \eqref{resrules} componentwise, scaled by $U$.
The difference of two coupled residues vanishes except with
probability $O(T^{-899})$, and each has at most $P^n$ possible
values. Thus at each node the distance of the two array points
is $O(UT^{-440})$ by the sum rule. These estimates use
$h(x)\le x\log(\e/x)$ for $0<x<1$.

Proposition~\ref{intervar} now changes the old and augmented norms
by $O((K+1)UT^{-440})$. Both norms are $O(KUT)$ by
\eqref{curvenorm}, the triangle inequality and
$|t[Z]|\le U\sqrt{2T}$. Consequently \eqref{extraest} holds for
the original data with $13U^2T$ in place of $12U^2T$, for large
$T$.

\subsection{Specialization via fixed coefficient spaces}
\sectionopening{In this subsection, we use the coefficient spaces in \eqref{polypres}~(\S\ref{poly}) to measure the change in an evaluation by the ranks lost under reduction.}

We give a way to reduce the comparison of interpolation norms and
values to a rank loss bound for integral linear constraints. This
also explains why a bound for an augmented interpolation suffices
even if it is obtained at a different auxiliary prime for each test.

Use $R=\sum R_i$ for a list of interpolation data, possibly augmented
by a test. Write $W_e^P$ for the spaces obtained by imposing
\eqref{polypres} over the residue field on the reduced data, and
let $Y^P$ denote their interpolation. At primes where the nodes
stay distinct, put
\[
 \Delta_e(P)=\operatorname{rk}W_e^P-\operatorname{rk} W_e .
\]
We have $\Delta_e\ge0$ by reduction of the conditions, and
$\Delta_0=\Delta_{2R}=0$ by \eqref{hilbert}.
It is important to distinguish $Y^P$ from the reduction of $Y$.

\Needspace{8\baselineskip}

\begin{lemma}\label{spec}
Suppose $x$ stays off the nodes after reduction. Then
\begin{align}
 \|Y^P\|^2-\|Y\|^2&=2\sum_{e=1}^{2R}\Delta_e(P),
 \label{specnorm}\\
 \operatorname{dist}(r_PY_x,Y^P_{\bar x})^2
 &\le 4R\sum_{e=1}^{2R}\Delta_e(P).\label{specdist}
\end{align}
Here the norm of an interpolation is the common norm of its
evaluations.
\end{lemma}
\begin{proof}
For $b=R-e+1$ the change in step rank is
$\Delta_e-\Delta_{e-1}$. Compute the second moment by summing the
step ranks with weights $b^2-(b-1)^2=2b-1$, subtracting the same
negative tail in the two sums. Summation by parts gives
\eqref{specnorm}.

Write $A_b=(r_P Y_x)(b)$ and $B_b=Y^P_{\bar x}(b)$.

Here the image of $W_e$ at $x$ is contained in the
evaluation of the saturated step and has the same rank
$\operatorname{rk}W_e-\operatorname{rk}W_{e-1}$
by the off-node division argument of
Section~\ref{poly}. The same holds over the ambient
residue field. Evaluation at a primitive integral
representative of $x$ takes the integral part of $W_e$
into the integral part of its image. We therefore use
only an inclusion after reduction.
Evaluation of $r_P W_e$ lands in $A_b\cap B_b$ by compatibility
with integral constraints. The kernel lies in the kernel on
$W_e^P$, of rank $\operatorname{rk}W_{e-1}^P$. Hence
\begin{align*}
 \operatorname{rk} A_b-\operatorname{rk}(A_b\cap B_b)&\le\Delta_{e-1},\\
 \operatorname{rk} B_b-\operatorname{rk}(A_b\cap B_b)&\le\Delta_e .
\end{align*}
Expand the squared distance as a double sum in $b,c=1-R,\ldots,R$.
By rank submodularity,
\[
 \operatorname{rk}(A_b\cap A_c)-\operatorname{rk}(A_b\cap B_c)
 \le \operatorname{rk} A_c-\operatorname{rk}(A_c\cap B_c).
\]
Apply the reverse comparison to the other two terms and sum.
This proves \eqref{specdist}.
\end{proof}

\begin{arithinput}[Height control of linear constraints]\label{matrixheight}
Consider a fixed list of finite integral word flags at
distinct integral nodes, and separately each augmentation
by one finite integral word flag at a further integral node
or at infinity. Write $R=\sum_i R_i$ for the sum of the
range bounds in the list under consideration. Suppose the
number of nodes, the ranges and heights of the flags, and
the numbers $\log\max(1,\operatorname{house}(x))$ for finite
nodes and integral evaluation points $x$ are bounded
by a fixed power of $\beta T$ whose exponent is independent
of $a_0$. Evaluations for the height estimate are taken
off the nodes of the original list.
For $1\le e\le2R$ use the integral Taylor
matrix and the product of its prescribed target steps.
Assume that the sum of the rank losses of each such
system, weighted by $\log P$, is at most $(\beta T)^a$ for a
fixed $a$. For each evaluation used below require the centered
flag $(Y_x/K)^\circledast$ to have a centered approximation
within one of height and range at most $(\beta T)^a$.
We use \eqref{directloss} on finite flags, allowing arbitrary
means, and \eqref{redloss} on their centered approximations.
\end{arithinput}
The rank loss here has a concrete description. Let $M$ carry the
coefficients to the list of Taylor coefficients and $C$ be the
product of the prescribed subobjects. The drop in the rank of
$(v,c)\mapsto Mv-c$ on the direct sum of the coefficient space
and $C$ is exactly $\Delta_e$. Indeed projection on $v$ identifies
the kernel with $W_e$ and the same holds in the residue field.

In ordinary finite dimensions a nonzero maximal minor controls
the exceptional primes. For an integral matrix of rank $r$ and
such a minor $D$, a rank drop of $j$ at a split prime gives
$\operatorname{ord}_{\mathfrak P}D\ge j$ by elementary divisors~\cite[Theorem~2.1(4)]{stanley}.
Consequently $\sum j\log P\le\log|\mathrm N_{L/\Q} D|$.
A height bound independent of the realizing dimension is needed for
continuous rank. This is the arithmetic part of the specialization
argument.

With probabilities $\log P/\Lambda$, Markov's inequality and
Lemma~\ref{spec} give, outside probability
$O(R^2(\beta T)^a/\Lambda)$, both
\begin{equation}\label{goodinterp}
 0\le\|Y^P\|^2-\|Y\|^2\le1,\qquad
 \operatorname{dist}(r_PY_x,Y^P_{\bar x})\le1 .
\end{equation}
Here primes with collisions are counted separately. For the
negative integer nodes, $P>K+2$ suffices. At an evaluation point
$x\in\mathcal O_L$ off the nodes, discard the prime divisors of
$\prod_i \mathrm N_{L/\Q}(x-a_i)$.

The discarded mass is at most
$dK\log(1+\max_\sigma|\sigma x|+K+2)$ before division by $\Lambda$.
For a fixed $x$ we can retain this exclusion and apply
Lemma~\ref{spec}. Indeed, writing $B$ as in \eqref{uniformW},
\[
 \sum_{P\ {\rm good}}\frac{\log P}{\Lambda}\,
       4R\sum_{e=1}^{2R}\Delta_e(P)
 \le \frac{8dR^2B}{\Lambda}.
\]
Here the chosen embedding has weight $(\log P)/d$.
Alternatively, to omit the exclusion for $x$, apply
Lemma~\ref{oneevent} with $l=\tau=1$. The resulting exceptional
probability is $O_L((K^2\log(2H)+R^3B)/\Lambda)$, still
$o(1)$ with our choice of $a_0$.
If $x$ is instead adjoined
as a new node, distinctness is again required. Infinity has no
collision with a finite point. We take $\Lambda$ larger than all
fixed powers needed here, by increasing $a_0$ in
Section~\ref{scales}. This uses fixed polynomial bounds for the
heights, independent of $a_0$ in their exponents.

\subsection{One family over the number field}
\sectionopening{In this subsection, we choose a single family over the number field and apply Lemma~\ref{spec} at auxiliary primes chosen separately for each test.}

Write $e_*=\beta T^{-190}$. Choose $K$ negative integer nodes
$a_i$ as in Section~\ref{poly}, avoiding both desired evaluation
parameters. They also avoid all the nonnegative integer test lifts.
We give sufficient approximation hypotheses below, separating the
choice of the $K$ data from the later choice of a prime.

\begin{arithinput}[Approximation for interpolation]\label{appinterp}
Fix a split rectangle, triangular pair or translation with
the sizes specified in the respective construction,
the original observations and the negative nodes. In the
translation case assume only the hypotheses on the variables
and the multiplier in the translation comparison. The inputs $X_j$
below are the integral representatives immediately before
this one change. In Section~\ref{dependenttail} they form
the list in that section beginning with $X_0,\ldots,X_k$.
The later entries in this list may be dependent even though
the original variables defining the observations are independent. The probability on sample primes is
$\Pr_{\mathcal S}(P)=(\log P)/\Lambda$. At each $P$ use
one lift of the chosen split embedding modulo $P^n$.
For the original inputs $X_j$ call a tuple $\mathbf e$
admissible if its joint law is uniform on the product of
the residue rings and
\[
  \Pr_{\rm box}\{e_{j,\sigma}\ne
       \sigma(X_j)\bmod P^n\}\le T^{-910}
       \qquad\text{for each }(j,\sigma).
\]
We allow a finite refinement retaining the original joint law.
Require at least one such tuple for every sample prime.
Use the reduction rules above. Require the lists chosen
below, including each separately added endpoint test, and
their evaluation parameters to satisfy the size hypotheses
of Input~\ref{matrixheight}, with one exponent for all tests.
\begin{enumerate}
\item Choose integral word flags $z_1,\ldots,z_K$ before
specialization, of common range bound $R_0\le3\beta T^6$.
For every $i$ there is a set $\mathcal E_i$ of sample primes
with $\Pr_{\mathcal S}(\mathcal E_i)\le T^{-190}$ such that,
whenever $P\notin\mathcal E_i$, every admissible tuple satisfies
\begin{equation}\label{zires}
 \operatorname{dist}(r_P z_i,\Gamma(B,\mathbf e_{\bar a_i}))
       \le\beta T^{-190}.
\end{equation}
\item For each endpoint test $t[Z]$ in \eqref{jetlow} there is an
integral $z$ of polynomially bounded range with
$\operatorname{dist}(z,t[Z])\le3$ and
$\operatorname{dist}(r_P z,t[Z]_P)\le3$.

The observation is uniform
on at most $\e^{2T}$ values. The selected residues for this test
are recovered with error at most $T^{-900}$ each, in the bases
specified after Lemma~\ref{resnumerical}.
For each endpoint the integral test is fixed before choosing
the sample prime. Recovery refers to the error probability on
the finite experiment at that prime. Use the same original tuple
for every node in this comparison. At a finite endpoint the
changes of the nondistinguished coordinates described after
Lemma~\ref{resnumerical} are made once for that endpoint and
leave all the node flags unchanged.

\item Index the comparisons in \eqref{interpolmatch} by pairs
$(x,Q)$, where $x$ is a lift and $Q$ its prescribed centered
point before $\jmath$ and after scaling. Two such pairs may have
the same $x$. In the discussion of a fixed pair write $Q(x)=Q$.
Assume that for each prescribed pair $(x,Q)$, outside
a set of probability $o(1)$ uniformly in the pair,
there exists an admissible tuple $\mathbf e$ for the
original inputs at $P$ such that
\[
 \operatorname{dist}(r_P Q(x),\Gamma(B,\mathbf e_{\bar x}))
 \le \beta T^{-20}.
\]
The tuple may depend on the pair and on $P$. On the complement
of $\bigcup_i\mathcal E_i$ every such tuple satisfies
\eqref{zires} at all $K$ nodes simultaneously.

Fix $Q$ and its finite approximation before choosing the prime
for this pair. Even when two pairs have the same lift their
exceptional sets may differ. The original $z_1,\ldots,z_K$
are retained throughout.

Assume norm and mean preservation and the opposite rules of
Section~\ref{auxcompare}, including
$(\Gamma(B,\mathbf e_{\bar a_i}),r_P F^-)_0\ge-M_{\rm tot}$.
Use \eqref{directloss} for the finite word flags $z_i$
and finite approximations of polynomial height and range.
Require error at most one for $\beta F^-$ and
$(Y_x/K)^\circledast$, and at most $\beta T^{-20}$ for $Q(x)$.
\end{enumerate}
\end{arithinput}
At the fixed place over $p$ in \eqref{jetround}, reduction of
$z$ must also be nonexpanding and preserve the observation.
In the recovery hypothesis, an error from reduction to a box
is added to the discrepancy of the tuple.

If the vector in $B_N$ is uniform conditional on the
translating vector in $B_{N_1}$, the wrap probability
for an integer coefficient $a$ is at
most $d|a|N_1/N$.  Thus $N/N_1\ge T^{915}$ gives
\[
 d p N_1/N\le dT^{-914}\le T^{-910},\qquad
 d(K+2)N_1/N=O_L(T^{-855})=o(T^{-804}).
\]
The first estimate suffices for the finite lifts and the second
for the negative nodes. For an algebraic integer $b$ in place of $a$ one uses instead
$C_L\operatorname{house}(b)N_1/N$, by the multiplication table
in the chosen basis. At a prescribed target one may use directly
the probability that the asserted equality in $\mathcal O_L$ fails.

\begin{proposition}[Simultaneous estimates for the jets]\label{alljets}
Assume Inputs~\ref{resinterp}, \ref{matrixheight} and
\ref{appinterp} and the stated filtration rules.
The same family defined by $z_1,\ldots,z_K$ satisfies
Input~\ref{interpol} and \eqref{interpolmatch}.
\end{proposition}
\begin{proof}
The union of the exceptional sets in \eqref{zires} has probability
at most $KT^{-190}$. Thus at a good prime we may use the same
tuple in all $K$ comparisons.

After this union over the nodes each further comparison
requires only a bounded number of additional events.
For an endpoint we use the original and one augmented list.
For the opposite observation we use the distance comparison
for one pair $(z_i,g)$. For a prescribed pair $(x,Q)$ we
use the original list at $x$, the approximation of $Q$ and
the distance comparison for $(w',Q')$ below.
The relevant collisions are excluded as in \eqref{goodinterp}.
We take no union over endpoints, indices $i$ or target pairs.
On the distinct-node event
\[
 \mathbb E_{\mathcal S}
 \left[\mathbf1_{\rm distinct}\,4R\sum_{e=1}^{2R}
             \Delta_e(P)\right]\le 8dR^2B/\Lambda.
\]
For an augmented list we use only \eqref{specnorm}, so no
off-node evaluation at the newly adjoined point is needed.
Write $\mathcal A$ for the lists in this comparison and
$c_A$ for the probability of a collision among the nodes
or with an off-node evaluation required for $A$. By the union
bound and Markov's inequality the probability of failure is at most
\[
 KT^{-190}+\sum_{A\in\mathcal A}
 \left(c_A+\frac{8dR_A^2 B_A}{\Lambda}\right)+o(1).
\]
Here $|\mathcal A|=O(1)$ and the last term includes the
exceptions for the bounded number of individual reduction
comparisons. The bounds of Input~\ref{matrixheight} have
exponents independent of $a_0$. Thus the display is $o(1)$
uniformly in the prescribed comparison.

Each intersection has positive probability. After returning to
the number field the estimate concerns the original $z_i$,
independently of which prime was used.

By norm preservation,
\[
 |z_i|\le\sqrt{M_2^{\rm sq}}+e_*,\qquad
 K^2 |z_i|^2\le K^2 M_2^{\rm sq}+K^2(2UT+e_*)e_*
 \le K^2 M_2^{\rm sq}+E .
\]
Write $Y$ for the interpolation over the field and $\mathcal Y$
for the one using the exact residue arrays. The interpolation of
the reductions of the $z_i$ is $Y^P$. Proposition~\ref{intervar}
and \eqref{goodinterp} give
\begin{align*}
 \|\mathcal Y\|^2-\|Y\|^2
 &\le 1+2KUT\cdot Ke_*\le E.
\end{align*}
By \eqref{curvenorm} and \eqref{degreeproof} this proves
$D\le KD_1+E$. Moreover $|H_v|=\|Y\|\le KR_0\le E/3$,
since the saturated reduction preserves the step ranks.
This gives \eqref{jetdegree}.

For each endpoint use a good prime for the original and augmented
lists. Use a superscript $+$ for the augmented objects. The two
residue norm errors are bounded by $Ke_*$ and $Ke_*+3$ respectively.
Consequently
\begin{align*}
 \|Y^+\|^2-\|Y\|^2
 &\ge \|\mathcal Y^+\|^2-\|\mathcal Y\|^2
        -1-O(KUT(Ke_*+3))\\
 &\ge 2K L_A(t)-26U^2T-1-O(KUT(Ke_*+3)).
\end{align*}
For the second line one may apply Lemma~\ref{unifexact}
and \eqref{extraest}. In the first argument only the exact residue interpolants
are compared with those for the modified tuple. The estimate
following Lemma~\ref{unifexact} transfers the inequality back
to the original tuple, with loss $13U^2T$ in the half
difference of squared norms. Thus \eqref{zires} is used
only on the original tuple. In the generated residue space
one can instead use \eqref{recoveryextra} directly as follows.
For each endpoint keep the original tuple and decode the
selected entries jointly. There are at most $T$ entries
and $\log|\operatorname{im}V|\le T^2$, whence
\[
 \mathsf H(V\mid Z)\le h_2(T^{-899})+T^{-897}
                    =O(T^{-897}).
\]
The last term in \eqref{recoveryextra} is
$O(U^2TK T^{-897/2})=o(U^2T)$.
The enlarged exact norm is at most $KUT+U\sqrt{2T}$ by
Proposition~\ref{intervar}. Passing to the two approximating
lists therefore contributes
\[
 O\big(KUT(Ke_*+3)\big)
   =O(\beta^2T^{-67}+\beta T^{63})=o(E)
\]
to their squared norm difference. The augmented specialization
adds at most one, while the original specialization has
the favorable sign.
Also $|z|^2\le(3+U\sqrt{2T})^2=o(E)$ for the extra test.
Apply \eqref{extrajet} over the field. This proves \eqref{jetlow}
with room to spare. The test approximation gives \eqref{jetround}
and one may take the maximum of the finitely many ranges for $n'$.

Since each endpoint observation has at most $\exp(2T)$
values and the two together determine the full observation,
\[
 |F^-|^2=|F|^2\le4T .
\]
Take a finite approximation $g$ to $\beta F^-$ with
$d(g,\beta F^-)\le1$ and polynomial height and range.
For each $i$ choose a sample prime good for \eqref{zires}
and for the squared distance loss of $(z_i,g)$. Indeed,
by \eqref{directloss}, outside probability $o(1)$,
\[
 d(z_i,g)^2-d(r_P z_i,r_Pg)^2\le1 .
\]
The prime can depend on $i$, since the desired inequality
for $(z_i,F^-)_0$ is over the number field.
Norm preservation and polarization therefore give
$(z_i,g)_0\ge(r_Pz_i,r_Pg)_0-1/2$.
Replacing $g$ on both sides by $\beta F^-$ and dividing by
$\beta$ gives
\[
 (z_i,F^-)_0\ge -M_{\rm tot}-2e_*\sqrt T
                  -\frac{2|z_i|+1/2}{\beta}.
\]
Here $|z_i|\le UT+e_*$, and
$K(2e_*\sqrt T+O(T^3))=o(E/U)$.
Apply \eqref{oppositered} at the original place over $p$
and then the opposite inequality following Input~\ref{interpol}.
This gives \eqref{jettop}.

Finally apply the distance comparison at each required $x$.
At a prime good also for \eqref{goodinterp}, we have
\[
 \operatorname{dist}(r_PY_x,K r_P Q(x))
 \le 1+Ke_*+2UT+K\beta T^{-20}
\]
by \eqref{curvedist} and Proposition~\ref{intervar}. Divide by $K$
and center, which can only decrease the distance since $Q(x)$ is
centered. To return to the global metric write
$w=(Y_x/K)^\circledast$ and take finite centered
approximants $w',Q'$ within $1,\beta T^{-20}$ of
$w,Q(x)$ respectively. Centering preserves height and does not increase the
approximation error. We allow twice the previous absolute
range bound.

By \eqref{directloss} the
squared distance loss of this finite pair is at
most one outside probability $o(1)$. Thus
\begin{align*}
 d(w,Q(x))&\le d(r_Pw',r_PQ')+2+\beta T^{-20}\\
 &\le d(r_Pw,r_PQ(x))+3+2\beta T^{-20}.
\end{align*}
Applying $\jmath$ gives the upper bound
\[
 O(1)+e_*+2UT/K+3\beta T^{-20}\le\beta/T^9 .
\]
The good prime may vary with the comparison. The interpolation
data $z_1,\ldots,z_K$ remain fixed.
\end{proof}

\subsection{Conditional entropies averaged over the finite lifts}
\sectionopening{In this subsection, we replace the uniform recovery bound in Proposition~\ref{alljets} by a bound averaged over the finite lifts.}

For later use we give a version of the endpoint argument
which uses only an upper bound for the mean conditional entropy. For each of $\infty$ and the $Q$
finite lifts in \eqref{margin} choose a sample prime good
for the two lists in the proof of Proposition~\ref{alljets}.
The prime may depend on the lift. Write $V_j$ for the
tuple of selected residues there, $Z_j$ for the actual
observation, and put
\[
 c_j=\mathsf H(V_j\mid Z_j),\qquad
 \bar c=Q^{-1}\sum_{v\in V} c_v .
\]
The errors in the construction of the node data and
the approximation of each test by an integral flag
are kept unchanged.

\begin{proposition}\label{averageendpoints}
Use the other hypotheses of Proposition~\ref{alljets},
with \eqref{recoveryextra} in the generated residue model.
Replace uniformity and decoding in part two of
Input~\ref{appinterp} by $|\operatorname{im}Z_j|\le e^{2T}$
and the conditional entropies above. Retain the independent
product identity for the two observations at the fixed
place and \eqref{margin}. With $T=T_*$, $U=\beta T^2$,
$E=\beta^2T^{30}$ and $\lambda=h'/l$, for every common
jet length $r\ge1$ one has
\begin{align}
 (1-\lambda/Q)\sum_{v\in V}O_v(r)
 &\le (5+3\lambda)E
      +h'KUT\big(\sqrt{c_\infty}+\sqrt{\bar c}\big).
                                              \label{meanjetcost}
\end{align}
In particular $c_\infty+\bar c\le T^{-52}/16$
suffices for the conclusion of Proposition~\ref{ordbound}.

If instead $c_j\le T^{-70}/16$ for every $j$, then
\eqref{jetlow} itself holds with the original constants.
\end{proposition}
\begin{proof}
At test weight $t$ the extra loss on the right in
\eqref{recoveryextra} is at most $tKUT\sqrt{c_j}$.
By \eqref{extrajet} the factor two on passing to a
difference of squared norms cancels. In the proof of
Proposition~\ref{alljets} the other losses in the jet
bound are
\[
 O\big(U^2T+1+KUT(Ke_*+3)\big)=o(E).
\]

Here $|[Z_j]|^2\le 2T$ suffices. Thus one may lower
the two right sides of \eqref{jetlow} by
$h'KUT\sqrt{c_\infty}$ and $lKUT\sqrt{c_v}$ respectively.
All other estimates in Input~\ref{interpol} are unchanged.
If $c_j\le T^{-70}/16$, then $tKUT\sqrt{c_j}\le E/2$
since $K\le 2T^{60}$. This proves the last assertion.

For arbitrary $c_j$ increase $r$ to cover the rounded
test ranges. In the proof of Proposition~\ref{ordbound}
the extra finite loss is multiplied by $\lambda$,
so it has exactly the same coefficient $h'KUT$ as
the loss at infinity. Average and use
$Q^{-1}\sum_v\sqrt{c_v}\le\sqrt{\bar c}$. This proves
\eqref{meanjetcost}, also for smaller $r$ by monotonicity.
Under the first size condition the new term after
division by the margin is at most
\[
       2\beta^2 T^{66}\sqrt{2(c_\infty+\bar c)}
          \le 2^{-1/2}\beta^2 T^{40}.
\]
The old term is at most $8\beta^2 T^{32}$.
\end{proof}

\subsection{Constructing the integral data from single arrays}
\sectionopening{In this subsection, we explain the precision and range of \eqref{zires}. This part
uses the one-array construction and the addition estimate. We derive
the bounds under geometric assumptions in
Sections~\ref{heightaddition} and~\ref{singlearray}.
Let $\alpha_0=\beta$ for the split comparison and
$\alpha_0=\beta T$ for the triangular one. Write
$A_\alpha=B_\alpha/\alpha_0$, so $0\le A_\alpha\le1$.}

Take all input box sizes $Q_j\ge P^n T^{920}$, with
$d\log Q_j\le T$. For each $j$ one can couple the input to a
uniform tuple of the conjugate residues at $P^n$. Indeed the
conjugate map from $\mathcal O_L/P^n\mathcal O_L$ to the product
of $d$ copies of $\Z/P^n\Z$ is bijective by complete splitting and
the Chinese remainder theorem. In each box coordinate retain the
largest initial interval of length divisible by $P^n$, and on
the remaining part resample the residue uniformly. This gives
failure probability $\le dP^n/Q_j$. Take independent couplings
on the independent inputs.

At node $a_i$ form the new input
\[
 X'=[X+a_i U_1]_N .
\]
Here $N$ is the modulus of $X$. Conditional on the
underlying observations $T_1^{\rm obs},T_2^{\rm obs}$
of Section~\ref{rectangle}, this translation is a permutation of
$B_N$. Thus $X'$ is uniform and independent of these blocks.
This preserves the joint law of the other box variables, which
may be dependent as in Section~\ref{dependenttail}. If the successor modulus $N_1$
satisfies $N/N_1\ge T^{915}$, the probability of a wrap is bounded by
$d(K+2)N_1/N=O(T^{-854})$. Starting with any admissible tuple,
change all the conjugate residues of the active input by the same
shear with $a_i$. The tuple remains independent uniform and its
error is at most
\[
 2T^{-910}+d(K+2)N_1/N<T^{-804}.
\]
At nondistinguished automorphisms the two weight functions agree, so their
changes leave the array point unchanged by the assumed basis
invariance. This explains why only one pair is sheared in
\eqref{zires}. For a general multiplier $b$ in the two requested
evaluations the conjugate changes use $\sigma(b)$, with the
distinguished $\sigma(b)$ giving the parameter $x$.

Assume the following form of the single-array and addition bounds.
For each input and normalized component one can take the point
$J_{A_\alpha}$ at precision $T^{-200}$ and tolerance $T^{-804}$,
with the polynomial size and height bounds of
Section~\ref{auxcompare}. For the prescribed sums of at most $T$
such points use the sum approximation and reduction estimates
before Lemma~\ref{globaldistance} with $e_0=T^{-200}$.

In the residue model assume the sum on a uniform tuple is
$\Gamma(A,\cdot)$. By taking the union of exceptional sets,
adding errors by the sum distance rule and scaling by $\alpha_0$,
we obtain a centered rational point $y$ for each node with
\[
 \operatorname{dist}(r_P y,\Gamma(B,\mathbf e_{\bar a_i}))
 \le e_1,\qquad e_1=100\alpha_0 T^{-199}
\]
outside probability $\le100T^{-199}$. The approximation is valid
for every admissible tuple since the error allowance was checked
before applying the one-array result.

It remains to make the steps integral with a range independent
of the exponent in the height bounds. For a filtration $x$ let
$\lambda_x$ be the probability distribution with
$\lambda_x([u,\infty))=\operatorname{rk}x(u)$ and let $C_a x$ clip
its weights to $[-a,a]$. Assume the residue moment estimate
\[
 \int |u|^{202}\dd\lambda_{\Gamma}(u)\ll
             (\alpha_0 T)^{202}
\]
for the array points above, which follows by taking $k=101$ in the
bound $(2k-1)!!\,|\Gamma|^{2k}$, since
$|\Gamma|^2=M_2^{\rm sq}\le\alpha_0^2 T^2$.

Take $a=\alpha_0 T^4$. On $|u|>a$ use
$(|u|-a)^2\le |u|^{202}a^{-200}$. It follows that
\[
 \operatorname{dist}(\Gamma,C_a\Gamma)
 \ll(\alpha_0 T)^{101}a^{-100}=\alpha_0 T^{-299}.
\]
Reduction preserves $\lambda_y$. Clipping is nonexpanding, as
seen on a common splitting of two flags. At just one good prime
we therefore obtain
\[
 \operatorname{dist}(y,C_a y)
 \le2e_1+O(\alpha_0 T^{-299}).
\]
Recenter and round the weights to integers.

In a fixed flag
centering is orthogonal projection and rounding moves the point
by at most one. Clipping removes two nonnegative tails
of the step height integral and centering translates that
integral. For rounding take the common offset of
Section~\ref{heightaddition} with mesh one and height at most
the average. Thus $H(z_i)\le H(y)$ and this produces $z_i$ with
\[
 R_0=\lceil2\alpha_0 T^4\rceil+4\le3\beta T^6,\qquad
 \operatorname{dist}(y,z_i)\le 2e_1+O(\alpha_0 T^{-299})+1.
\]
Use nonexpansion at every good prime to conclude \eqref{zires}.
This argument places the moment assumption on a residue point
only. The rational approximation can have larger initial range.

The tests in part 2 of Input~\ref{appinterp} use the observation
approximation. With
$\sigma=\sqrt{2T}$ its required range is at most
$\lceil20t\sigma(1+\log(\sigma t))+3\rceil$, polynomial in $\beta T$.
For part 3 apply the single-array estimate to the actual inputs,
including their actual moduli. Outside wraps they agree with the
prescribed shear over the integers. If the
multiplier is $b$ and the changed representative is $X_b$,
write $\Pr(X_b\ne X+bU_1)\le T^{-910}$.

The comparison
of the $\sigma$ component is with the residue
$e_{0,\sigma}+\sigma(b)e_{1,\sigma}$, where the two
$e$'s are coupled to the original representatives.
The union of the three failure events has probability
at most $3T^{-910}$, even when the output modulus
differs from the input modulus. This argument uses no
reduction map from the input box quotient to $\Z/P^n\Z$.

The transformed residue tuple is uniform by the invertible
shear. Basis invariance on all nondistinguished
pairs and invariance under changing the lift on the distinguished
pair identify the residue sum with $\Gamma(B,\mathbf e_{\bar x})$.
For the original normalized points the sum and reduction errors
after scaling are $O(T\alpha_0 T^{-200})\le\beta T^{-20}$.
In particular the finite sum built on mesh $T^{-200}/8$
before scaling gives the required approximation to
$Q(x)$ itself. Its height and range are multiplied by
$\alpha_0\le\beta T$. No accuracy of order
$\beta^{-1}$ for the individual unscaled points is
used here.

For $\beta F^-$ an error of one suffices
after scaling, by clipping the signed observation
at $40\beta\sqrt T(1+\log(2\beta\sqrt T))$
and rounding on mesh $1/8$ using \eqref{linearentropy}.
This deduction requires the actual points for both comparisons
to be available at the same fine precision, or to obey the same
reduction bound at that precision. An arbitrary new approximation
of one of them at an unrelated modulus would not suffice.

\subsection{The dependent tail in a rectangle}\label{dependenttail}
\sectionopening{In this subsection, we verify the coupling and recovery hypotheses of Input~\ref{appinterp} when the last coordinates of a rectangle depend on the earlier ones.}

We verify the tuple and recovery conditions in
Input~\ref{appinterp} for the changes in
Input~\ref{qrect}. Write $T=T_0'$ and use $U$ in
the sense of Section~\ref{splitcost}, so $s=U^2$.
Take $U\ge T^{1000}$ and the modulus bounds in that
section, with each original box side at least $P^nT^{920}$.
Include the final zero weight function. In the large recursion
use $Z$ at position $D$ and in \eqref{smallrec} use
the fresh $V_j$ there, placing the coefficient $a$ in
the last transition even for $a=0$.

Fix $k<D$. Before changing coordinate $k$ the list is
\[
 X_0,\ldots,X_k,\quad V_{k+1},\ldots,V_D,
\]
with $V_i=\Xi_i$ on the large side and the indicated
small recursion on the other. Take $T_1^{\rm obs}$
to consist of the \emph{original} variables
$X_{k+1},\ldots,X_{D-1},V_D$ and take $T_2^{\rm obs}$
to consist of $X_i$ for $i<k$. Both are uniform product
variables independent of $X_k$ and of one another.
The successor $V_{k+1}$ is a function of the first.

Thus $F_1$ uses the entire original tail, even when the
map from that tail to the recursive variables has
nontrivial fibres. The terminal zero weight function contributes
no mass. The bound for the log size of these observations
follows from $Dd\le T_0$, $d\log M_i\le T_0$ and
$H,B_0\le M_i$, giving at most $(D+1)T_0\le T$
for large $T_0$.

For each original variable take the joint coupling to
the $d$ conjugate residues described after
Proposition~\ref{alljets}. Write $e_{i,\sigma}$ for
the independent entries and work in $\Z/P^n\Z$,
using one fixed lift of the split embedding to that
ring. Put
\[
 b_i=\begin{cases}
 s&\text{in the large recursion},\\
 \pi_i&\text{in the small recursion for }i<D-1,\\
 a\pi_i&\text{in the last small transition}.
 \end{cases}
\]
Define $E_{D,\sigma}=e_{D,\sigma}$ and, in descending
order, set
\[
 E_{i,\sigma}=e_{i,\sigma}+\sigma(b_i)E_{i+1,\sigma}
          \quad(k<i<D),\qquad
 E_{i,\sigma}=e_{i,\sigma}\quad(i\le k),
\]
where scalars on the right are read in the chosen ring.

The inverse subtracts $\sigma(b_i)E_{i+1,\sigma}$
from $E_{i,\sigma}$ for $k<i<D$. Hence the whole
residue array is uniform on the product. For fixed $P$
we use this unconditional law. The exceptional events
below concern agreement with the integral representatives,
and we do not condition the residue law on their absence.
The following bounds control disagreement:
\begin{align*}
 \Pr(\text{some original residue fails})&\le
                           (D+1)d T^{-920},\\
 \Pr(\text{some tail transition wraps})&\ll_L D/U .
\end{align*}
For the large recursion at a transition $i$, condition
on $X_i$.

The quotient part of $s\Xi_{i+1}$ is uniform
on the quotient box. At most a proportion $L_i/M_i$
in each coordinate can overflow, since $s\mid L_i$.
For the small transitions use the bounds following
\eqref{interlace}. A union bound suffices. Off these
events the conjugate residues of every input in the
list are precisely the $E_{i,\sigma}$.

In the node calculation the extra transition is
$X_k\mapsto[X_k+a_i V_{k+1}]_{L_k}$, with $a_i$
now a node. The ratio of $L_k$ to the successor side
is at least $U$, including the last transition by
\eqref{qsizes}. Thus the added error is at most
$d(K+2)/U$. For a finite endpoint lift the bound is
$dq/U$, and for the actual change to $V_k$ it is
$O_L(1/U)$.

In particular each of these comparisons
has total recovery error at most $T^{-910}$ for
sufficiently large $T$. At infinity the full tail
is observed and gives all its residue entries off
the original errors. At a finite lift the observation
of the sheared variable and the earlier variables
gives all the required entries in the sheared basis.
These facts justify the uses of Lemma~\ref{unifexact}.

For the actual pair of evaluations the multipliers
at the distinguished component are $0$ and
$\sigma_k(b_k)$, both zero modulo $\mathfrak q$.
At the auxiliary prime the corresponding changes on
the $E$'s are invertible independently for every
$\sigma$. Formula~\eqref{arrayshear} removes them
when the two arrays agree, and permits changing the
lift of the distinguished multiplier modulo $P$ by
\eqref{interlace}.

In the large recursion the interpolation nodes use
$[X_k+a_i V_{k+1}]_{L_k}$, whereas the target at
$\sigma_k(s)$ uses $[X_k+sV_{k+1}]_{M_k}$.
The comparison is made after reduction at $P$.
Here admissibility at tolerance $T^{-910}$ is measured against
the current list $X_0,\ldots,X_k,V_{k+1},\ldots,V_D$ before
the additional shear. The simultaneous construction above gives
such a tuple since
\[
 (D+1)dT^{-920}+O_L(D/U)\le T^{-910}.
\]
Write $X_b$ for the changed representative. For each such tuple
the disagreement after the shear is at most
\[
 2T^{-910}+\Pr\{X_b\ne X_k+bV_{k+1}\}.
\]
Indeed, agreement of the two current entries and the integral
identity imply agreement of the sheared entry. The wrap term is
$O_L(U^{-1})$ at either target and at most $d(K+2)/U$ at a node.
We use the unconditional product law throughout.
In either case the sum is less than $T^{-804}$.
Hence \eqref{treebudget} applies at local precision $T$
to the prescribed sums, each with its own moduli.
No comparison of the two representatives modulo $L_k$
is required.

This verifies the identification of
the two targets of \eqref{interpolmatch}. In particular
the construction needs only the marginal uniformity
of each input to choose its individual point and
the joint uniformity of the auxiliary residue tuple
to compare their sum. There is no assertion of joint
uniformity of $(\Xi_i)_{i>k}$ on the product of their
individual boxes.

\proofstep{Exact observations on smaller boxes}
For this comparison we can retain one residue tuple
throughout all the endpoint tests. The auxiliary
observations can also be chosen as two complementary
coordinates of a single product.

\begin{lemma}\label{tailboxes}
Fix a recursion above, a sample prime $P$ and put
$M=P^n$, $A_*=\max(q,K+2)$. Write $N_i=L_i$ for
$i<D$ and $N_D=B_0$ or $H$ for the terminal variable.
Use the fresh variable also when the last coefficient is
zero. Put $N_i'=M\lfloor N_i/M\rfloor$.
There are independent uniforms $X_i'$ of sides $N_i'$
and, for each $k<D$ and integer $|a|\le A_*$, two
uniform product coordinates on this new box with the
following properties.
\begin{enumerate}
\item The first coordinate determines the recursive
tail residues.

The second determines the earlier
residues and the residues of the active variable sheared
by $a$. In each case the observation is equivalent
to the indicated tuple and an independent uniform
complement.
\item The two coordinates agree with the actual
observations at infinity and at the finite lift $a$
respectively, for all $k,a$ outside a single event of
probability at most
\begin{equation}\label{boxevent}
       d\sum_{i=0}^D\frac{N_i-N_i'}{N_i}
          +O_L\big(D(1+A_*)/U\big).
\end{equation}
\end{enumerate}
Here $U$ is the box ratio of Section~\ref{splitcost}.
\end{lemma}
\begin{proof}
Denote the original independent variables by $X_i$,
including $X_D=Z$ or $V_j$.

In each coordinate keep
$X_i$ on the smaller interval and resample uniformly
there otherwise, with independent randomness. This
coupling gives the first term in \eqref{boxevent}.
Compute the unreduced integral recursion
\[
  W_D=X_D',\qquad W_i=X_i'+b_iW_{i+1}\quad(0\le i<D).
\]
Use the coordinates
\begin{equation}\label{boxtuple}
 (X_{k+1}',\ldots,X_D'),\qquad
 (X_0',\ldots,X_{k-1}',[X_k'+aW_{k+1}]_{N_k'}).
\end{equation}

This change is bijective by subtraction at $k$.
In each shortened box the map
\[
 X_i'\longmapsto
 \left([X_i']_M,\frac{X_i'-[X_i']_M}{M}\right)
\]
is a bijection onto the product of boxes of sides $M$ and
$N_i'/M$. Thus the residues and quotients are independent
and uniform. For the first coordinate of \eqref{boxtuple}
the recursion on residues is invertible upper triangular
with diagonal one. Thus it is equivalent to the residues
of $W_{k+1},\ldots,W_D$ and the quotients of the $X_i'$ for $i>k$.

In the second coordinate just divide each entry by $M$,
using $M\mid N_k'$ in the sheared component. In both
cases use the split isomorphism to read the conjugates.
Identify the integral vectors with the corresponding
algebraic integers in the fixed basis, and set
\[
 e_{i,\sigma}=\iota_{P,n}(\sigma(X_i')) .
\]
The law on the shorter boxes realizes precisely the
coupling above. Each block supplies one product of $d$
uniform conjugate residues by the split isomorphism.
In the notation for the change at $k$,
\[
 E_{i,\sigma}=\iota_{P,n}(\sigma(W_i))\quad(i>k),
 \qquad
 \iota_{P,n}\!\left(\sigma([X_k'+aW_{k+1}]_{N_k'})\right)
       =e_{k,\sigma}+aE_{k+1,\sigma}.
\]
Thus all the changes use the same original $e_{i,\sigma}$.
For fixed $k$ the same tuple $E$ is used for every
lift $a$. After the shear, all the other
residue entries of the indicated observation, together
with its quotient coordinates, form an independent
complement to any one selected entry. This assertion
holds for each choice separately.

Discard the failures of the original coupling and the
wraps in the actual recursion. Then $W_i=V_i$ for
every $i$ with the terminal convention above. For each
$k$, let $H_k$ be the side of the successor box, so
$H_k/N_k\le1/U$. Also discard the two strips of width
$A_*H_k$ at the ends of each coordinate interval
$[0,N_k')$ for $X_k$.

Under the original law this
contributes at most $2d A_*H_k/N_k$ per box. On the
remaining event all the integer shears in question
are already representatives in the smaller box and
hence in the original one. The preceding recursion
bounds give \eqref{boxevent}.
\end{proof}

In particular $0\le N_i-N_i'<M$ and
$N_i\ge MT^{920}$, including the terminal box. For
the latter, choose $c_F\ge 921$ in Section~\ref{splitcost}.
Since $P\le Y\exp(\zeta)$ and $n\zeta\le\log 2$,
$P^n\le2Y^n\le2Y^{2m}$. Hence $H=SR'\ge R'\ge P^nT^{920}$
for large $T$, and $B_0\ge H$. Since $D\le T$ and
$A_*\ll T^{60}$, the probability in \eqref{boxevent} is
\[
 \ll_L (D+1)T^{-920}+D T^{60-1000}
          \ll_L T^{-919}+T^{-939}\le T^{-910}
\]
for sufficiently large $T$. The strips cover all the
lifts at once.
For the use of \eqref{residueextra} the observation
in \eqref{boxtuple} supplies the independent complement
of every selected entry, even when the actual tail
variables are dependent. Write $Z'$ for this observation
and $Z$ for the actual one. Both alphabets have log
size at most $2T$. The entropy estimate following
Lemma~\ref{unifexact} gives $d([Z],[Z'])\ll T^{-450}$.
Only this one datum changes.

In the notation of
Lemma~\ref{resnumerical}, now writing $U_{\rm arr}=\beta T^2$,
the change in the squared augmented norm is
\[
       O(K U_{\rm arr}^2 T\,T^{-450})=o(U_{\rm arr}^2T)
\]
by Proposition~\ref{intervar}. Thus the loss
$13U_{\rm arr}^2T$ suffices in \eqref{extraest}
on the original tuple. The smaller boxes are used
only for the auxiliary residue comparison. The
fixed-place identity for $\bar F$ uses the original
boxes, and the prime for specialization can still
depend on the extra test.

\subsection{Stability under a change of representatives}
\sectionopening{In the split comparison, the moduli of corresponding
entries may differ. Lemma~\ref{splitlistcomparison} uses the probability
that their representatives differ.}

We record a quantitative consequence for Section~\ref{splitcost}.
Here $T=T_0'$ and we can take $e'=T^{-2}$. In addition to the
single-array assumptions, suppose the residue sums of parts of
an independent uniform tuple agree under the indicated regroupings.
For the two sums being compared, assume that at one common
sample prime \eqref{goodpair} holds with error $O(T^{-100})$,
and that for each sum $\mathcal J$ and each of the admissible
coupled tuples below, its prescribed residue sum $Z$ satisfies
$d(r_P\mathcal J,Z)\ll T^{-100}$. For the sums used here this
follows from \eqref{treebudget} and the ensuing comparison of
two vertices. Write $D_*$ for the precision denoted by $D$
in Lemma~\ref{onegridchoice}, keeping $D$ for the number
of rectangles. Take $t=T$ and put both expressions under
one root. Here $D_*\ge 2T$, each expression has at most
$T$ leaves and $n_i\log(2Y)\le T$ at each leaf.
On the common event both the errors of the reduced sums
and the error in comparing the two distances are
$O(D_*^{-218}+T^{-399})$, uniformly in the tuples.
The norms of the two sums are $O(T^{3/2})$ by
\eqref{normJ}. Squaring the distance comparison and
using preservation of norms gives the pairing estimate
in \eqref{goodpair} with error $O(T^{-100})$ as well.
The residue sums use the original parentheses.
In the following comparison all the terms are unscaled.

Consider two input lists of the same shape and weight
function, possibly with different moduli. Require that
for each list the representatives admit a coupling
to a jointly uniform residue tuple with error at most
$T^{-910}$ per entry at the sample prime. For independent
boxes this follows from the split isomorphism and the
size bounds. Marginal uniformity of the inputs alone
would not suffice, as two identical inputs would have
identical prescribed residues.

\Needspace{7\baselineskip}

\additionalresult
\begin{lemma}\label{splitlistcomparison}
Under the preceding coupling hypotheses, consider at most $T$
entries with $n\log P\le T$ at the sample prime $P$. Suppose
corresponding representatives differ with probability at most $\theta$ per entry
and $\alpha=\theta+2T^{-910}\le1/2$. Then
\begin{equation}\label{liststable}
 \operatorname{dist}(\mathcal J_1,\mathcal J_2)
 \ll T^{-100}+T\sqrt{h_2(\alpha)+\alpha T}.
\end{equation}
Regrouping a single tuple contributes $O(T^{-100})$.
\end{lemma}
\begin{proof}
Keep the given joint law of the lists. On a common finite
refinement draw each residue tuple from its conditional law
given its own list. Both couplings are preserved. For each
corresponding pair of entries $E,E'$ we have
\[
 \Pr\{E\ne E'\}\le\alpha,\qquad
 \mathsf H(E-E')\le h_2(\alpha)+\alpha n\log P
                         \le h_2(\alpha)+\alpha T .
\]
Indeed the difference takes at most $P^n$ values. Apply
\eqref{resrules} to at most $T$ entries and use the sum
estimate and \eqref{goodpair}. For two groupings use identical
residue inputs, so the entropy term vanishes.
\end{proof}\endgroup

The tuple $\boldsymbol\Xi$
itself need not be independent. For it one couples from
$(X_0,\ldots,X_{D-1},Z)$ and performs the triangular transformations
on the residues. The resulting tuple is uniform since the triangular
matrix has diagonal entries one. The total wrap probability is
$O_L(D/U)$ with $U$ as in Section~\ref{splitcost}. For any list
starting with some unchanged $X_j$ and ending in a transformed
tail the same argument applies.

Take $a\ge20000$ in the choice of $U$, so $U\ge T^{1000}$
for $T=T_0'=T_0^{20}$. After fixing $a,c_F,c_1$, increase
$c_*$ in the lower bound for $M_i/(S^2R')$ following
\eqref{qsizes} to obtain $M_i/(S^2R')\ge qT_0^{2000}$.
Since $S\ge U$ and $R'\ge1$, this gives $SU/M_i\le T^{-100}$. The two stability properties of
Proposition~\ref{qtriangular} follow from the identical-tuple
comparison and \eqref{liststable} with $\theta=2Dd/U$.
For $M_i,M_0$ use $\theta\le dT^{-100}$. Then
$\operatorname{dist}(B_i^*,B_0^*)\ll_L T^{-47}$, and the observation
distance is $\ll_L T^{-49}$ since its entropy error uses $\log N_0$.

For each individual array and the observation to be paired
with it, include both leaves, with their prescribed joint law,
in Lemma~\ref{onegridchoice} at tolerance $T^{-804}$.
Use a prime in this event for this pair.
The single-leaf error in \eqref{treebudget} is
$O(D_{\rm grid}^{-230}+T^{-400})$. Since $n\log P\le T_0$,
the argument of \eqref{normJ} gives the upper bound
$\sqrt{T_0}+T^{-100}$. On adding one observation of
norm at most $\sqrt{T_0}$, the two-vertex distance estimate
and polarization give an error $O(T^{-99})$ in
the first comparison of \eqref{opptransfer}.
Here $D_{\rm grid}$ denotes the precision of Lemma~\ref{onegridchoice}.
Indeed take $m_v=m_w=1$ in the two-vertex estimate
following \eqref{treebudget}. The distance error is then
$O(D_{\rm grid}^{-220}+T^{-400})$. Write $u=J_a(X)$ and $z=\Gamma_a(E)$ at this prime.
The one-leaf estimate gives
\[
 \big||u|-|z|\big|\le d(r_Pu,z)
       \ll D_{\rm grid}^{-230}+T^{-400}.
\]
The other leaf is an observation whose norm is preserved
exactly. Thus polarization gives a pairing error
\[
 O\big((1+\sqrt{T_0})(D_{\rm grid}^{-220}+T^{-400})\big)
 = O(T^{-99}).
\]

Hence the sum of the two
norms is $\le5T_0^2$. Take $e'=(T_0')^{-2}$ in both stability
estimates. Since $T=T_0'=T_0^{20}$, we have
\[
\sqrt{T_0}\,T^{-47}=o(e'\sqrt T),\qquad
 T^{-49}=o(T_0^{-10}).
\]
Write $A_i,A_0$ for the two observations in \eqref{qstable}.
By \eqref{super} and $|A_i|\le\sqrt{d\log M_i}\le\sqrt{T_0}$,
\[
 \left|(A_i,B_i^*)_0-(A_0,B_0^*)_0\right|
 \le \sqrt{T_0}\operatorname{dist}(B_i^*,B_0^*)
       +|B_0^*|\operatorname{dist}(A_i,A_0).
\]
This proves \eqref{qstable} with the same $e'$ as in both
regrouping estimates.
The same norm bound gives $|X_*|\le 2Dd\sqrt{T_0}$.
Finally each term of $B'$ pairs against $[A]$ by at least
$-O(T^{-99})$ by \eqref{opptransfer} at the finer precision.
Apply \eqref{super} and $Dd\le T_0$ to get \eqref{qnorm} with
$\kappa_0=T^{-90}$. Thus the split-prime estimates are consequences
of the interpolation and single-array properties specified above.

\section{Translation at a prime of residue degree greater than one}\label{nonsplit}
\sectionopening{At a place of residue degree $f>1$
the translation in Section~\ref{rescost} requires two estimates,
\[
 \operatorname{dist}(\mathfrak r x,\mathfrak r y),\qquad
 \operatorname{dist}(\jmath(x),\jmath(y)).
\]
The first uses a complete set of residue representatives.
For the second we average over the two classes $pi$ and $1+pi$.}
We first prove the part concerning $\mathfrak r$ in
Input~\ref{translate}. It does not require the averaging over
nearby lifts in Section~\ref{lifts}. We use the contact inequality
and the defect estimate at one residue point.

\begin{lemma}\label{directred}
In the notation of Proposition~\ref{ordbound} let $x$ be a finite
integral lift off the interpolation nodes, $\bar x=v\in V$.
Suppose \eqref{contact} holds at $x$, with $R_0\le 3\beta T_*^6$.
Put $h_v=K^{-1}H_v^\circledast$. Then under Input~\ref{interpol}
and the product and reduction rules, for $r\ge2(R_0+1)$,
\[
 \operatorname{dist}(\mathfrak r y_x,h_v)^2
 \le 4 R_0+2 O_v(r)/K .
\]
In particular this distance is $\le 2\beta/T_*^{10}$ for large
$T_*$ and $\beta\ge T_*^{1000}$ under \eqref{margin}.
\end{lemma}
\begin{proof}
Take an integral test $z$ by rounding $Y_x/K$ as in
Proposition~\ref{twolifts}.

In \eqref{finitejet} we may use this
lift of $v$ and this test, independently of the lift and test used
to bound $O_v$. By \eqref{contact},
\[
 K r_0^2-Kr_0\le
 I_x(z)-\operatorname{mean}(Y_x)\operatorname{mean}(z)
 \le K(h_v,\mathfrak r z^\circledast)_0+O_v(r).
\]
Here $H_v$ and $Y_x$ have identical step ranks. Moving the test to
$\mathfrak r y_x$ contributes at most $Kr_0$, since reduction is
nonexpanding. Both centered points have norm $r_0$.
Expand the squared distance and use
$O_v(r)/K\le\beta^2/T_*^{20}$ and $R_0\le3\beta T_*^6$.
\end{proof}

\subsection{A complete set of lifts}
\sectionopening{In this subsection, we use one lift of each residue field element to apply the rectangle comparison of Proposition~\ref{alljets} to a translation.}

For the place $\iota$ of residue degree $f$ put $Q_0=p^f$ and
$T_*=T_3=\mathcal T^{30}$. Choose one representative $b_v$ for
each value of $\iota(c b_v)$ in the residue field, with $b_0=0$.
The lifts can be taken of house $O_L(p)$ and such that $c b_v$
is never a negative integer. Indeed for the elements of the prime
field take the integers $0,\ldots,p-1$. For the others take any
representatives in $B_p$ since $\mathcal O_L/(p)$ surjects onto
the residue field and $c$ is an automorphism. No such representative
can be carried by $c$ to a rational integer.

The calculation of \eqref{rectidentity} through
Proposition~\ref{alljets} works with these lifts. To see the
coordinate convention explicitly, at a finite test use
\[
 F_{2,v}=[([X+b_v U_1]_N,T_2^{\rm obs})],\qquad
 \tilde v=c b_v .
\]
Translation is still a permutation at fixed $U_1$.
The $c$ component of its conjugate residue is the shear with
multiplier $\tilde v$. The other components have equal weight functions
in the two coordinates, so their shears are absorbed by basis
invariance.

At the split auxiliary prime $P$ one can lift the
residue of $\tilde v$ modulo $P^n$ to an integer. The value of
$\Gamma$ for this lift depends only on its class modulo $P$.
The sole modification to the collision bound is the house
$O_L(p)$ in place of $p$. All the bounds apply for $Q_0\le T_*$.

\begin{proposition}\label{kerneltranslate}
Under the arithmetic and geometric hypotheses of
Proposition~\ref{alljets} for the one-layer points of
\eqref{save}, with the precision assumptions below,
Input~\ref{translate} holds.
\end{proposition}
\begin{proof}
Append to the inputs of $u$ a zero weight function for the fresh uniform
$Z$, with modulus $r$ in Input~\ref{translate}. Take this as
successor to $X$. The only difference is in the $c$ component.
With scaled weight functions $\beta$ times the indicators,
the difference is supported on $[l,H_i]$ with
\[
 l=E_i\exp(\eta),\qquad H_i=E_i p^{f-1}\exp(-\eta),
 \qquad H_i/l\le Q_0(1-T_*^{-1}).
\]
If the support is empty the changed part vanishes.
Otherwise $\beta\le l\le H_i\le\beta T_*^2$ and the
weights interlace. Indeed $E_i/\beta\le T$ and $Q_0=p^f\le T$ for the
original $T$ of Section~\ref{scales}. Thus
$H_i/l=p^{f-1}\exp(-2\eta)\le Q_0/2$.
On the nonzero difference we have
\[
       2u/K\le 2\beta T_*^2/K\le\beta\le u .
\]
This also verifies \eqref{redistribution}. The ratio of the two moduli is
$h/r\ge\Gamma/2$ in the notation of Input~\ref{translate}, where
$h$ denotes the old modulus. This exceeds $T_*^{915}$ on increasing
the exponent of $\beta$. In particular the probability of a wrap
for any test translation by $b_v$ is $O_L(p/\Gamma)\le T_*^{-910}$.
Use $\tau\le T_*^{-910}$, $H_0\ge (2Y)^n T_*^{920}$ and the
approximation precision in Section~\ref{secondprime}. We may
increase the lower threshold $H_0$ in Section~\ref{resample} with
the same exponent choices as there.

For $X'$ we use the given coupling
$\Pr(X'\ne X+bZ)\le\tau/4$ and its prescribed law with the
unchanged coordinates. No bound for a wrap by $b$ is required. At a sample prime $P$ take the product coupling
for $(X,Z,\mathbf X_-)$, each entry having error at
most $T_*^{-910}$. In the $\sigma$ component replace
the first residue by $e_{X,\sigma}+\sigma(b)e_{Z,\sigma}$.

Before any deletion this is a permutation of the full
residue product. Its first entry differs from the
prescribed conjugate residue of $X'$ with probability
at most $\tau/4+2T_*^{-910}<T_*^{-804}$.
Delete the zero-weight coordinate for $Z$ when comparing
to the actual new array. The surviving residue tuple
is jointly uniform, and $X'$ is uniform independently
of $\mathbf X_-$ by hypothesis. This requires no
independence between $X'$ and $Z$.
Choose the interpolation nodes to avoid $x=c b$ and $0$.

The global distance estimate before application of $\jmath$ in
Proposition~\ref{alljets} gives, with $U_0,U_1'$ the two unscaled
global array points,
\[
 \operatorname{dist}(\beta U_0,y_0),\
 \operatorname{dist}(\beta U_1',y_x)\le\beta T_*^{-9}.
\]
When $b=0$ the two comparisons use the same evaluation
$y_0$ against the two given input lists. No distinctness of
the parameters is needed. In either case both reduce to zero
at $\iota$. By Propositions~\ref{ordbound} and
\ref{contactproof} we have $O_0(j)\le\beta^2 T_*^{40}$ for
every $j\ge1$. For $j\ge2(R_0+1)$, Lemma~\ref{directred}
with the same $h_0$ gives, for $s=0,x$,
\[
 d(\mathfrak r y_s,h_0)^2
 \le4R_0+2O_0(j)/K\le12\beta T_*^6+2\beta^2T_*^{-20}
 \le4\beta^2T_*^{-20}.
\]
Apply contraction and the triangle inequality through $h_0$
and divide by $\beta$. The result is
\[
 \operatorname{dist}(\mathfrak r U_0,\mathfrak r U_1')
 \le 2T_*^{-9}+4T_*^{-10}\le 8T_3^{-9}.
\]
\end{proof}

\subsection{A dyadic bound for the evaluation loss}
\sectionopening{In this subsection, we turn to \eqref{onestep}~(\S\ref{rescost}), where the interval of the change
need not satisfy \eqref{margin}. A second use of interpolation
compares two residue classes with an error proportional to the degree.}

In a fixed step $\mathcal B$ of the family let $\rho$ be its
rank parameter and $\delta=D(\mathcal B)$. For an ambient
lattice $L$ use the notation
\[
 B_j(L)=\mathcal B_j\cap L^j,\qquad E_u(L)=E_u\cap L,\qquad
 A_{j,u}(L)=\operatorname{ev}_u B_j(L)
\]
at integral points $u$. For an integer $a\ge0$ set
\[
 d_{j,u}(L,a)=a\rho-
 \ell\big(A_{j,u}(L):p^a E_u(L)\big).
\]
Equivalently this is the length of
$E_u(L)/(A_{j,u}(L)+p^a E_u(L))$, since
$A_{j,u}(L)\subset E_u(L)$. It is nonnegative and increasing in
$a$. We use the lattice rules of Section~\ref{lifts} also with $L$
in place of the base lattice, including the length $a$ times rank
between a lattice and its multiple by $p^a$.

In particular $d_{j,u}(L,0)=0$ and we take the quotient
at precision zero to be zero.

At the unramified place in question we use bounded lattices stable under the local integers.
Choose the representative of the comparison lattice $L$,
keeping $L_0$ fixed, so that
$L_0\subseteq L\subseteq p^{-b}L_0$ for some integer $b\ge0$.
This is possible by translating $L$ by an integral power
of $p$ and leaves its centered point unchanged.
For an object $E$ over the ground field in $k$ coordinates
let $P=E(L_0)$ and put
\[
 E(L)=L^k\cap p^{-b}P .
\]
This is independent of $b$ since
$p^{-c}P\cap p^{-b}L_0^k=p^{-b}P$ for $c\ge b$
by \eqref{componentpure}. For $s\ge0$ the same identity
gives
\[
 E(L)\cap p^sL^k=p^s E(L).
\]
Indeed translate the intersection back by $s$ and use
the independence with $c=b+s$. Also $P\subseteq E(L)
\subseteq p^{-b}P$, so $[E(L):P]$ is finite. Computing
$[E(L):p^sP]$ through $P$ and through $p^sE(L)$ gives
\[
 [E(L):p^sE(L)]
 =[P:p^sP]+[E(L):P]-[p^sE(L):p^sP]
 =s\,\operatorname{rk}E .
\]
These arguments apply to products and to the integral
parts of the coefficient spaces as well.

If a matrix $T$ over the ground field is integral at
the place and $TE\subseteq F$, then $T E(L)\subseteq F(L)$.
Indeed $T$ preserves the corresponding powers of $L$
and maps $E(L_0)$ into $F(L_0)$ by the integral image
rule, after clearing a denominator which is a unit here.
It commutes with the common translation by $p^{-b}$.
In particular for a ground field point $u$ integral at
the place, division with remainder by $X-u$ is integral
on coefficient lists. The kernel identity
\[
 B_j(L)\cap\ker\operatorname{ev}_u=(X-u)B_{j-1}(L)
\]
follows by applying the pure restricted inverse image
rule to multiplication by $X-u$ and using saturation.
Indeed a polynomial in the kernel has a unique quotient
whose coefficients lie in $L$, and after multiplication
by $p^b$ this is the ordinary restricted inverse image
in the unit lattice. The same argument applies to $L_0$.

\begin{lemma}\label{dyadic}
Let $h\ge1$ be an integer, $m=2^{h-1}$ and $j\ge m$. For any
integer $v$,
\[
 \frac1m\sum_{i<m}d_{j,v+pi}(L,2^{h+1})\le 2(h+1)\delta.
\]
\end{lemma}
\begin{proof}
At depth $2$ use the constant polynomials in $\mathcal B_1$,
of rank at least $\rho-\delta$, to get $d_{j,u}(L,2)\le2\delta$.
For $1\le k\le h$ put $a=2^k$, $J=a/2$. Divide the $m$ points
into consecutive blocks of length $J$. For each block $\mathcal U$
we claim
\begin{equation}\label{block}
 \sum_{u\in\mathcal U}\big(d_{j,u}(L,2a)-d_{j,u}(L,a)\big)
 \le a\delta .
\end{equation}
Use the evaluation matrix $V$ on $J$ coefficients at these points.

By the denominator estimate of Lemma~\ref{newton}, $p^a V^{-1}$
is integral. Let $B=B_J(L)$ and $C=VB\subset L^J$. Its saturation
$C^{\rm sat}=(V\mathcal B_J)\cap L^J$ satisfies
$p^a C^{\rm sat}\subset C$ by the inverse matrix bound. Hence
\[
 \ell(C\cap p^a L^J:p^{2a}L^J)
 =a\operatorname{rk}\mathcal B_J\ge a(J\rho-\delta).
\]
Indeed $C\cap p^aL^J=p^a C^{\rm sat}$. Projection into the $J$
individual images bounds this length above by
\[
 \sum_{u\in\mathcal U}\ell(A_{j,u}(L)\cap p^a E_u(L):p^{2a} E_u(L)),
\]
since degree $<J$ polynomials are allowed in length $j$.

By length additivity this sum is
$Ja\rho-\sum_{u\in\mathcal U}(d_{j,u}(L,2a)-d_{j,u}(L,a))$.
This proves \eqref{block}. Divide by $J$ to see that each
doubling contributes at most $2\delta$ on average. Sum the $h$ bounds
and the initial estimate.
\end{proof}

\subsection{Comparing the two classes}
\sectionopening{In this subsection, we use the local degree formula \eqref{localdegree}~(\S\ref{lifts}) to compare the average pairings on two classes of lifts.}

Let $L_0$ be the base lattice, let $a\ge1$ be an integer
and suppose $L_0\subseteq L\subseteq p^{-a}L_0$.
For a subobject $E$ write $E(L)=E\cap L$, and put
\[
 d_L(E)=\ell(E(L):E(L_0)),\qquad
 c_j=\ell(B_j(L):B_j(L_0)).
\]
\additionalresult
\begin{lemma}\label{evaluationincrement}
For every integral $u$ and every $j\ge2$ one has
\begin{equation}\label{latticeinc}
 c_j-c_{j-1}-d_{j,u}(L_0,a)
 \le d_L(E_u)\le c_j-c_{j-1}+d_{j,u}(L,a).
\end{equation}
\end{lemma}
\begin{proof}
For an integral $u$ multiplication by $X-u$ identifies
$B_{j-1}(L)$ with the kernel of evaluation on $B_j(L)$.
Division by a monic linear form preserves integrality with
respect to either lattice.

Here we use \eqref{closedexact} for the two nested coefficient
lattices, translated together by \(p^a\) into the unit lattice.
Multiplication by \(X-u\) has the integral left inverse given by
the quotient in monic division. Hence the length of the quotient
of the two kernels is \(c_{j-1}\). The length of the full
quotient is \(c_j\le a\,\operatorname{rk}\mathcal B_j\), so the
subtraction is finite.

Thus
\[
 c_j-c_{j-1}=\ell(A_{j,u}(L):A_{j,u}(L_0)).
\]
Put $H=A_{j,u}(L)+p^a E_u(L)$. Since
$p^aE_u(L)\subseteq E_u(L_0)$, the directed triangle
inequality gives
\[
 \begin{aligned}
 d_L(E_u)&\le [E_u(L):H]+[H:E_u(L_0)]\\
 &\le d_{j,u}(L,a)+[A_{j,u}(L):A_{j,u}(L_0)] .
 \end{aligned}
\]
For the lower bound the part lost in this last quotient has
length
\[
 \ell(A_{j,u}(L)\cap E_u(L_0):A_{j,u}(L_0))
 \le d_{j,u}(L_0,a).
\]
Indeed put
\[
 P=E_u(L_0),\qquad A=A_{j,u}(L_0),\qquad
 B=A_{j,u}(L)\cap P .
\]

Multiplying the coefficients of an integral representative
over $L$ by $p^a$ gives one over $L_0$. Thus
$A\subseteq B\subseteq P$ and $p^aB\subseteq A$.
Lemma~\ref{torsionbound} gives
\[
        [B:A]\le[P:A+p^aP]=d_{j,u}(L_0,a).
\]
The bound uses only the truncated length, even if $[P:A]=\infty$.
\end{proof}\endgroup

We now take $a=2^{h+1}$ and $m=2^{h-1}$ as in
Lemma~\ref{dyadic}, with $j\ge\max(2,m)$.

Use the degree formula for a centered point $n_L$ represented
by $L$ up to a scalar. For a finite evaluation filtration $Y_u$
it reads
\[
 b(Y_u^\circledast,n_L)=\int_\R
  \big(d_L(E_u(t))-d_L(\top)\rho(t)\big)\dd t .
\]
It agrees with \eqref{localdegree} after a scalar change of lattice.
Indeed let $e=d_L(\top)$ and put $L'=p^aL\subseteq L_0$.
Then $[L_0:L']=a-e$ and, for $P=E(L_0)$,
\[
 P\cap L'=p^aE(L),\qquad
 [P:L']=a\operatorname{rk} E-d_L(E).
\]
The first identity follows from the definition of $E(L)$
with $b=a$, and the second by computing $[E(L):p^aE(L)]$
through $P$. Applying \eqref{raydegree} to the centered
representative of $L'$ gives the integrand
\[
 (a-e)\operatorname{rk} E-[P:L']
     =d_L(E)-e\operatorname{rk} E .
\]

Apply Lemma~\ref{evaluationincrement} to two integral points $u_0,u_1$ at each
step, with the same length $j\ge\max(2,m)$. The first differences $c_j-c_{j-1}$
cancel. Average with $u_0=pi$, $u_1=1+pi$, $i<m$, and apply
Lemma~\ref{dyadic} to $L$ and $L_0$.

The centering terms also
cancel. Integrating the resulting bound yields
\begin{equation}\label{dyadicpair}
 \frac1m\sum_{i<m}
 \big(b(Y_{pi}^\circledast,n_L)-b(Y_{1+pi}^\circledast,n_L)\big)
 \le4(h+1)D .
\end{equation}
All terms vanish on constant full and zero steps after centering,
and only finitely many step intervals occur. In particular there
is a pair of these lifts satisfying the same inequality.

\subsection{Application to a moving observation}
\sectionopening{In this subsection, we combine \eqref{dyadicpair} with the interpolation estimate of Proposition~\ref{alljets} for one move in \eqref{onestep}~(\S\ref{rescost}).}

Fix one move of \eqref{onestep}, from position $j$ to position
$j+1$. Denote the two independent inputs by $X,Y$ with moduli
$N_X,N_Y$. Put $T=T_3=\mathcal T^{30}$ in this subsection.
We have $p\mid N_Y$ and $N_X/N_Y\ge\Gamma$.
The input boxes are jointly independent. The assignment
$\pi$ uses one position per copy. In particular the
position of $Y$ is unused before this move and no other
selected position uses either $X$ or $Y$.
Use the shears $G_u$ replacing $X$ by $[X+uY]_{N_X}$.
Write $x_u=G_u\mathcal Y$ and
\[
 z=\mathop{\boxplus}_\alpha s_\alpha
       [\iota(X_{\alpha,\pi(\alpha)})].
\]
Assume the component construction is equivariant,
$|\mathcal Y|\le\mathcal T^3$ and $|z|\le\beta\mathcal T^3$.

The latter follows from $kN\le\mathcal T$,
$s_\alpha\le\beta\mathcal T$ and $f\log p\le\mathcal T$.
As for \eqref{zires}, use the moment bound for $z$ in the form
$\int |v|^4\dd\lambda_z(v)\ll |z|^4$ and assume the lattice
realization of centered bounded integral filtrations. Clipping at
$A=\beta T^2/4$, centering and rounding with subsequent centering
give a point $n_L$ with
\begin{align}
 \operatorname{dist}(n_L,\jmath(z))
 &\ll 1+|z|^2/A\ll1+\beta\mathcal T^{-54},
 & L_0\subset L\subset p^{-2^{h+1}}L_0,\qquad
 h=\lceil\log_2(\beta T^2)\rceil .\label{clipobs}
\end{align}
Indeed the tail second moment is at most the fourth moment divided
by $A^2$. The spread of the rounded weights is at most $2A+2$,
so a scalar change of lattice gives the stated inclusions.
More explicitly, let $z'$ be the integral rounded flag before
the last centering, and write $m_0,m_1$ for its extreme weights
in increasing order. Use the lattice of $z'-m_0$, which lies
between $L_0$ and $p^{-(m_1-m_0)}L_0$. Its centered local point
is $\jmath((z')^\circledast)$, since a common shift of the
weights translates the lattice by a scalar. In particular the
final mean need not be integral.

In particular the distance is $O(\beta\mathcal T^{-54})$ for
$\beta\ge T^{1000}$.

For the interpolation family use the actual weight functions at $X,Y$ and
the other inputs of $\mathcal Y$, scaled by $\beta$. At $X,Y$
only component $c$ changes, and only by one layer on the set
in $[\beta,5E_i/p]$ of Section~\ref{rescost}. Thus
\[
 D_1=\sum_r\int d_r(u)\dd u\le\beta\,5E_i/p .
\]
Use the hypotheses in Section~\ref{secondprime} for these data,
without requiring the margin \eqref{margin}. The proof of the
degree estimate and the global evaluation comparison in
Proposition~\ref{alljets} uses neither the margin nor the endpoint
tests.

It supplies
\begin{equation}\label{movinginterp}
 D\le KD_1+\beta^2T^{30},\qquad
 \operatorname{dist}(Y_u^\circledast/K,\beta x_u)\le\beta T^{-9}
 \quad(0\le u\le 8p\beta T^2,\ u\in\Z).
\end{equation}
The case \(D_1=0\) is included. In particular two equal nonzero
weight functions still require the comparison with the sheared
array. We fix the node flags and the resulting family before
choosing \(i\) in \eqref{dyadicpair}. For each integer \(u\)
the auxiliary split prime used to prove \eqref{movinginterp}
may be chosen separately. Indeed the estimate is in the
field metric, and both of its arguments have already been fixed.
All nodes are negative. The failed equality
$[X+uY]_{N_X}\ne X+uY$ has probability at most
$d u/\Gamma\ll_L p\beta T^2/\Gamma\le T^{-910}$ for large $m$
on increasing the exponent of $\beta$.

The same bound holds
with $-u$. The logarithm of the house plus one is at most $T^2$
for these parameters, since $\log\beta=O_{L,B}(\log m)$.
The other positions, including those belonging to other places,
are retained in $\mathcal Y$. We require the same total size
conditions as in \eqref{ressize} and Input~\ref{appinterp}
for the list. In particular one can use $T_3$ for a list of at
most $O_L(\mathcal T^4)$ inputs of individual log cardinality
$\le\mathcal T$.

Apply \eqref{dyadicpair} with the $h$ of \eqref{clipobs}.
The selected $u_0,u_1$ have residues $0,1$ respectively and
lie in the range of \eqref{movinginterp}. Divide by $K\beta$,
replace the centered evaluations by $x_{u_i}$ after scaling,
and replace $n_L$ by $\jmath(z)$. The error in these replacements
is
\[
 \ll T^{-9}\beta\mathcal T^3+
       \mathcal T^3\beta\mathcal T^{-54}
 =O(\beta\mathcal T^{-51})
\]
by the Lipschitz estimates. Since
$4(h+1)\le6\log(8\beta T^2)$, we conclude
\begin{align}
 b(x_{u_0};z)-b(x_{u_1};z)
 &\le 6\log(8\beta T^2)\,5E_i/p+
 O(\beta\mathcal T^{-51}).\label{moveshift}
\end{align}
The degree error here is
$O(\log(8\beta T^2)\beta T^{-30})$.

Let $z_-$ and $z_Y$ replace $\iota(X)$ in $z$ by
$\iota(X)-\iota(Y)$ and $\iota(Y)$ respectively. By equivariance
and the wrap bound,
\begin{align*}
 b(\mathcal Y;z)&=b(x_{u_0};G_{u_0}z)
                  \le b(x_{u_0};z)+O(\beta\mathcal T^{-51}),\\
 b(x_{u_1};z)&=b(\mathcal Y;G_{u_1}^{-1}z)
                  \le b(\mathcal Y;z_-)+O(\beta\mathcal T^{-51}).
\end{align*}
For the first line the added residue is zero, and in the second
one subtracts $\iota(Y)$ because of the inverse shear.
As in Lemma~\ref{wrapped}, the distance in either replacement of
observations is
$\ll\beta\mathcal T\sqrt{h_2(T^{-910})+T^{-910}\mathcal T}$.
The change of the pairing is at most this times $\mathcal T^3$.

\begin{lemma}\label{diffpart}
Under the independent-factor and opposite rules of
Section~\ref{singleplace}, with compatibility as specified below,
\[
 b(\mathcal Y;z_-)\le b(\mathcal Y;z_Y).
\]
\end{lemma}
\begin{proof}
Write $s$ for the coefficient of the changed observation. The
case $s=0$ is immediate. Put $W=s[X]$ and choose $W^-$ using the
complementary factor consisting of all the inputs except $X$.
Since $p\mid N_Y$, the residue $\iota(Y)$ is uniform.

Hence
$\iota(X)-\iota(Y)$ is independent of $X$. All the other observed
positions are disjoint from these two. Thus
\[
 z_-\boxplus W=z_Y\boxplus W .
\]
Indeed at weight $s$ we are adjoining $X$ to either residue, and
the two resulting observations determine one another.
We detail the use of the signed observation rules.
Write $Y=(\iota(Y),R)$ by numbering its equal fibres.
The change of product coordinates
\[
 (X,\iota(Y),R)\longmapsto
       (X,\iota(X)-\iota(Y),R)
\]
is a permutation fixing $X$. Extend it by the identity on
the remaining factors.

It fixes $W$ and carries $z_Y$ to
$z_-$. In the original product, $z_Y$ pairs to zero
with both $W$ and $W^-$ by independence on disjoint boxes
and \eqref{super} applied to both signs. By the local
opposition of Section~\ref{localrays} the distance argument
following \eqref{bopptwo} gives
\[
      \Delta_\iota(W,z_-)=\Delta_\iota(W,z_Y)=0 ,
\]
where the first equality uses equivariance. This step
does not require the permutation to fix $W^-$.
Return to the original coordinates.

By the split translation
rule \eqref{splittranslations},
$(z_Y\boxplus W)\boxplus W^-=z_Y$ and
$z_Y\boxplus W$ remains compatible with the opposite pair.
For this same $W^-$, \eqref{simopp} gives
$(\mathcal Y,W)_0+(\mathcal Y,W^-)_0=0$.
We apply these properties to the
sum of the part on $X$ and the parts on its complementary factor.
By Lemma~\ref{addb} and \eqref{bopptwo},
\begin{align*}
 b(\mathcal Y;z_-)+(\mathcal Y,W)_0
 &\le b(\mathcal Y;z_Y\boxplus W)\\
 &\le b(\mathcal Y;z_Y)-(\mathcal Y,W^-)_0 .
\end{align*}
Cancel the two equal terms to obtain the claim.
\end{proof}

The left side of the first comparison preceding
Lemma~\ref{diffpart} is $\mathcal F(\pi)$, and
$b(\mathcal Y;z_Y)=\mathcal F(\pi')$. Consequently
\eqref{moveshift} and the lemma prove \eqref{onestep} under the
specified assumptions, since $8T^2\le\mathcal T^{61}$ and
$O(\beta\mathcal T^{-51})\le\beta\mathcal T^{-50}$ eventually.
In particular this step uses no bound on the ratio of the two
endpoints of the changed interval.

\section{The comparison of two changing weight functions}\label{swapsection}
\sectionopening{We compare the two moving families in \eqref{swap}~(\S\ref{shear})
over the residue field. The local loss for an ordinary evaluation
has the sharp coefficient $2(K-2)/K^2$ in \eqref{sharpjetloss}.
We then distinguish the powers $p^f$ and $p^{f-1}$ in \eqref{sep}.}

\subsection{The jet functional at real weights and its sharp constant}
\sectionopening{In this subsection, we extend the jet functional of Section~\ref{variation} to real weights and determine the sharp coefficient in the reduction loss.}

For a finite filtration $\xi$ by saturated polynomial families
of finite defect write $[\xi,\eta]$ for the pairing of
Section~\ref{variation}, $\xi_v$ for evaluation and
$\underline z$ for a constant family. In particular
\begin{equation}\label{evalpair}
 [\xi,\eta]\le(\xi_v,\eta_v)_0,\qquad
 \|\xi\|=|\xi_v|,\qquad (\underline z)_v=z .
\end{equation}

The first two facts follow as in Proposition~\ref{intervar}.
Write $I_v(\xi;z)$ for the long-jet limit of Lemma~\ref{jetlimit}.
This definition also works for real weights. Indeed for a bounded
finite flag $z$ round each weight $w$ to $\lfloor w+r\rfloor$ with
the same $r\in[0,1)$, giving $z_r$. In the pairing integral for
$L_m(z)$, write the integration variable as $i-r$ with $i$ integral.
For an integral coefficient shift $j$ one has
\[
 w+j\ge i-r\quad\Longleftrightarrow\quad
       \lfloor w+r\rfloor+j\ge i .
\]
Thus all the steps, including the reference steps in the
pairing integral, are those for $L_m(z_r)$ at $i$. The
same offset is used on every coefficient. The mean
correction averages correctly since
$\int_0^1\lfloor w+r\rfloor\,\dd r=w$.

Hence
\[
 I_v(\xi;z)=\int_0^1 I_v(\xi;z_r)\dd r .
\]
There are only finitely many rounded flags. The Lipschitz bound
from \eqref{fourjet} also follows directly for real weights from
the long-jet formula. It extends the definition to metric limits
of the tests. In particular
\begin{align}
 I_v(\xi;z)&\le(\xi_v,z)_0,\qquad
 I_v(\xi;z)-D_\xi\le(\xi_w,z)_0,\label{twoev}\\
 |I_v(\xi;z)-I_v(\xi;z')|&\le
                \|\xi\|\operatorname{dist}(z,z').\notag
\end{align}
For the first line average Lemma~\ref{jetintersection}, using the
same rounding identity for the ordinary pairing.

\begin{lemma}\label{exactjetcontact}
Let $\mathcal B$ be the interpolation family of
Proposition~\ref{contactproof}, with evaluation $Y_x$ at an
integral point $x$ off the nodes, including $x=\infty$.
Write
\[
 v=\bar x,\qquad H_v=(\overline{\mathcal B})_v,\qquad z=\mathfrak r(Y_x/K).
\]
If $|w|\le n$ for all weights $w$
of $Y_x/K$, with $n$ integral and $r\ge2n$, then
\begin{equation}\label{jetexactloss}
 \frac{K}{2}\operatorname{dist}(H_v/K,z)^2
 \le \frac{|Y_x|^2}{K}-I_v(\overline{\mathcal B};z)
 \le O_v(r).
\end{equation}
\end{lemma}
\begin{proof}
In \eqref{jetadd} use the actual test $Y_x/K$.

The pairing
difference in Proposition~\ref{contactproof} is exactly
$m|Y_x|^2/K$, so that
$I_x(\mathcal B;Y_x/K)=|Y_x|^2/K$. At infinity first
choose a chart with the nodes and $x$ finite over the
characteristic zero field. Returning to the original chart
preserves each jet constraint, since the Taylor coefficients
change by an invertible triangular matrix preserving the
nested conditions. For reduction use the original integral
chart at $x$, with the reversed coefficients at infinity.

Reduction commutes with rounding all weights by a common shift,
including when several steps coalesce. Apply the last inequality
of Lemma~\ref{jetintersection} to each rounded test of range
$n$, integrate in the family parameter and average in the shift.
The mean corrections agree and the error is $O_v(r)$ throughout.
This gives the upper bound in \eqref{jetexactloss}. For the
other bound use
\[
 I_v(\overline{\mathcal B};z)\le(H_v,z)_0,\qquad |H_v|=K|z|=|Y_x|.
\]
\end{proof}

\additionalresult
\begin{lemma}\label{ordinaryjetloss}
Use the family and evaluation point of Lemma~\ref{exactjetcontact}.
For $K\ge3$ take an integer $n$ bounding the absolute weights
of $Y_x/(K-2)$. For $r\ge2n$,
\begin{equation}\label{sharpjetloss}
 \operatorname{dist}(H_v/K,\mathfrak r(Y_x/K))^2
 \le\frac{2(K-2)}{K^2} O_v(r).
\end{equation}
For $K=2$ one has $H_v=\mathfrak r(Y_x)$.
\end{lemma}
\begin{proof}
In the proof of Lemma~\ref{exactjetcontact} use
\eqref{sharpjetadd} with $\nu=K-2$ and the test
$z_\nu=\mathfrak r(Y_x/\nu)$. For $r$ at least twice
an integral range bound for this test, the same argument gives
\[
 \frac{\operatorname{dist}(H_v,\mathfrak r(Y_x))^2}{2\nu}
 =\frac{|Y_x|^2}{\nu}-(H_v,z_\nu)_0
 \le\frac{|Y_x|^2}{\nu}-I_v(\overline{\mathcal B};z_\nu)
 \le O_v(r).
\]
This proves \eqref{sharpjetloss} by rescaling.
For $K=2$ the argument holds for every $\nu>0$.
Choose $r$ anew for each $\nu$ and use $O_v(r)\le D$.
The squared distance is at most $2\nu D$, hence zero.
\end{proof}\endgroup

\proofstep{Attainment of the bound}
For equality in \eqref{sharpjetloss}, take $\mathbb Q^2$
with rank $\dim/2$, the standard lattice at $p$ and distinct
nonzero integer nodes $a_1,\ldots,a_K$. At $a_i$ give the line
$\langle(p,a_i)\rangle$ weight one and the quotient weight zero.
Write $P_0=\prod_i(X-a_i)$. Then
\[
 (A,B)\in W_e\quad\Longleftrightarrow\quad
 \deg A,\deg B<e,\qquad P_0\mid pB-XA .
\]
For $e<K$ the pairs are polynomial multiples of $(p,X)$,
with $W_1=0$. At length $K$ the additional vector
$(-X^{K-1},(P_0-X^K)/p)$ gives generic rank two.

Thus the two weights are $K-1,1$, and throughout
$1<b\le K-1$ the saturated family is generated by
$(pY,X)$ in homogeneous coordinates. Its integral part
consists of the integral polynomial multiples, as is seen
from the second component. Reduction gives multiples of
$(0,X)$, and saturation gives the constant second line.

At $v=0$ the unrepaired jets lack just the constant term
on that line. Hence $O_0(r)=(K-2)/2$ for all $r\ge1$.
At $x=0$ the original evaluation has first line
$\langle(1,0)\rangle$. Reduction preserves that line, while
$H_0$ has first step $\langle(0,1)\rangle$. In the common
coordinate basis the two weight vectors are interchanged, so
\[
 \operatorname{dist}(H_0/K,\mathfrak r(Y_0/K))^2
 =\frac{(K-2)^2}{K^2}=\frac{2(K-2)}{K^2}O_0(r).
\]

\subsection{Simultaneous ordinary evaluations after specialization}
\sectionopening{In this subsection, we combine \eqref{sharpjetloss} with \eqref{specnorm}~(\S\ref{secondprime}) to control several evaluations by the same loss of rank.}

Suppose the $K\ge2$ prescribed points have distinct
reductions. Write $\mathcal B'$ for the interpolation
of the reduced inputs and $\overline{\mathcal B}$ for
the saturated reduction of the original family. Put
\[
 \Delta=\|\mathcal B'\|^2-\|\mathcal B\|^2,\qquad
 a=d_*(\overline{\mathcal B},\mathcal B').
\]
By \eqref{specnorm}, $\Delta$ is twice the sum of the
rank increases of the coefficient spaces.

\begin{proposition}\label{offspecialize}
For a finite list of points $x$ whose reductions $v$
are distinct and outside the reduced nodes,
write
\[
 H_v=(\overline{\mathcal B})_v,\qquad d_x=\operatorname{dist}(\mathfrak r Y_x,Y'_v).
\]
Then $a^2\le\Delta$ and
\begin{equation}\label{sharedoff}
 \sum_x(d_x-a)_+^2
 \le\sum_x\operatorname{dist}(\mathfrak r Y_x,H_v)^2
 \le (K-2)(\Delta-a^2).
\end{equation}
In particular $d_x^2\le(K-1)\Delta$ at every such
point, with no restriction on the integral range.
\end{proposition}
\begin{proof}
Take $r$ at least twice every input range and large
enough for the tests in \eqref{sharpjetloss} if $K>2$.

Write $u_i$ for the reduced nodes. Integrate
Lemmas~\ref{jetintersection} and~\ref{defectsum}
over the family parameter. We obtain
\begin{align*}
 \sum_i I_{u_i}(\overline{\mathcal B};\bar z_i)
  &\ge\sum_i I_{a_i}(\mathcal B;z_i)-\sum_i O_{u_i}(r),\\
 D_{\overline{\mathcal B}}+\sum_i O_{u_i}(r)+\sum_x O_v(r)
  &\le D_{\mathcal B}.
\end{align*}
Thus by \eqref{interenergy} and Lemma~\ref{crossfamily},
\[
 \|\mathcal B\|^2+\sum_x O_v(r)
 \le\mathcal L_{\bar z}(\overline{\mathcal B})
 \le[\overline{\mathcal B},\mathcal B']
 =\|\mathcal B\|^2+\tfrac12(\Delta-a^2).
\]

Here saturation after reduction preserves each generic
rank. Apply \eqref{sharpjetloss} multiplied by $K^2$
at every $x$, and use
$\operatorname{dist}(H_v,Y'_v)\le a$. For $K=2$
use Lemma~\ref{ordinaryjetloss}.
Finally
\[
 d_x\le a+\sqrt{(K-2)(\Delta-a^2)}
                 \le \sqrt{(K-1)\Delta}.
\]
For a single $x$ only its separation from the
prescribed points is needed. In the two-dimensional example
above choose $p$ with all $a_i$ distinct and nonzero
modulo $p$. Then the new weights are $(0,K)$, whereas
the reduced output at zero has weights $(K-1,1)$.
Hence $d_0^2=(K-1)^2$ and $\Delta=K-1$.
\end{proof}

\subsection{Addition of polynomial families}
\sectionopening{In this subsection, we use the generic ranks of Section~\ref{maxfamily} to compare the jet functionals of two families and their sum.}

We use the generic filtration calculus, meaning the rank of a
saturated family is its rank parameter $\rho$. In ordinary vector
spaces over an algebraically closed field this is the dimension
over the field of rational functions, with the same normalization
as before. Use the maximal representatives of
Section~\ref{maxfamily} for the generic lattice and the two-chain
grid of \eqref{gridflag} for sums of flags. We do not assume
arbitrary pairs of families have the same intersection rank
after evaluation.

\begin{lemma}\label{familyadd}
For distinct points $s$ with prescribed tests $z_s$, the functional
\[
 \mathcal L(\xi)=\sum_s I_s(\xi;z_s)-D_\xi
\]
is positively homogeneous and superadditive in $\xi$.
\end{lemma}
\begin{proof}
For integral finite tests the corresponding step function
$F(A)=\sum_s I_s(A,z_s)-D(A)$ is supermodular:
\[
 F(A)+F(B)\le F(A\wedge B)+F(A\vee B).
\]
Use \eqref{rr}, taking a spare affine chart, as the Taylor
interpolation argument works in any characteristic. At each
coefficient length the assertion before passage to the limit follows
from the dimension formula applied to $A_m\cap W_m,B_m\cap W_m$.
Their intersection is the one for $A\wedge B$, and their sum
is contained in the one for $A\vee B$.

The terms in $\rho$ cancel.
The same argument with no tests first gives
$D(A\wedge B)+D(A\vee B)\le D(A)+D(B)$, ensuring finiteness.
A spare chart can be taken over the infinite residue coefficient
field used here.

For completeness one can pass to weights on a finite common
splitting by the following elementary argument. Let $F(S)$ denote
the value on the join indexed by $S$, so $F(\varnothing)=0$.
For an ordering $\pi$ of the summands give the $j$th summand
increment $c_{\pi(j)}=F(S_j)-F(S_{j-1})$ with $S_j$ the first
$j$ indices. Supermodularity gives
$\sum_{i\in S}c_i\ge F(S)$ for every $S$ by adding its members
in their induced order. Equality holds for all the initial sets
and for the full set.

It follows by summing successive differences
of weights that the integrated functional at weights $(w_i)$
is $\min_\pi\sum_i w_i c_i$, attained in decreasing weight order.
This includes negative weights, since the total increment is fixed.
The minimum of these linear functions is positively homogeneous
and superadditive. For this argument one needs finite defect on
the subobjects used for the increments.

One may restrict to the
finite distributive lattice generated by the two flags and take
only orderings respecting inclusion of the generating steps:
the allowed subsets are the lower sets of the resulting partial
order. Their joins are obtained by sums and intersections of
the original steps, and all decreasing weight orders can break
ties consistently with this partial order. This proves the claim.
Average the rounding identity for the tests, then use continuity
in them.
\end{proof}

\begin{lemma}\label{jetslope}
Put $D_z(\xi)=I_s(\xi;z')-I_s(\xi;z)$. Then
\begin{equation}\label{jetslopeineq}
 [\xi,\eta]-\|\eta\|
 \sqrt{\operatorname{dist}(z,z')^2+\|\xi\|^2-2D_z(\xi)}
 \le D_z(\eta).
\end{equation}
\end{lemma}
\begin{proof}
For ordinary flags $a,b,c,d$, superadditivity gives
\begin{align*}
 (b,c)_0-(b,d)_0&\ge (b,a)_0-|b|\operatorname{dist}(c,d\boxplus a),\\
 \operatorname{dist}(c,d\boxplus a)^2&\le
 \operatorname{dist}(c,d)^2+|a|^2-2((a,c)_0-(a,d)_0).
\end{align*}
Take $a=J_m(\xi)$, $b=J_m(\eta)$ at $s$ and
$c=L_m(z')$, $d=L_m(z)$. At every pair of thresholds
the intersection of the jets contains the jet of the meet,
of rank $m$ times its generic rank. Thus
$m^{-1}(a,b)_0\ge[\xi,\eta]$. Write
$D_m(\xi)=m^{-1}((a,c)_0-(a,d)_0)$ and similarly for $\eta$.
The preceding estimates and \eqref{jetnorm} give
\[
 D_m(\eta)\ge [\xi,\eta]-\|\eta\|
 \sqrt{\operatorname{dist}(z,z')^2+\|\xi\|^2-2D_m(\xi)} .
\]
The radicand is at least $m^{-1}\operatorname{dist}
(c,d\boxplus a)^2$. Let $m$ tend to infinity by
Lemma~\ref{jetlimit} and the rounding identity above.
\end{proof}

\subsection{Lower and upper bounds from residue points}

\sectionopening{In this subsection, we use Lemmas~\ref{familyadd} and~\ref{jetslope} to obtain complementary bounds from tests at finite residue points.}

For a finite set $V$ of $q_0\ge1$ finite residue points use
positive $l,H$, $0<\delta\le1$, $H/l\le q_0/2$.
Let $W,F_v$ be observation points with
$W\boxplus F_v=F$, and let $F^-$ be opposite to $F$.
Write $\Phi_v,u_v$ for two systems of points such that
\[
 |\Phi_v|^2=N,\qquad |u_v|^2=U,\qquad
 (\Phi_v,u_v)_0\ge e \quad(v\in V).
\]
Here $N,U$ denote squared norms only in this comparison.

\begin{lemma}\label{swlower}
Suppose that two families $\xi,\psi$ satisfy, with
$o,o_1\ge0$ and $a,b\in\R$,
\begin{align*}
 \|\xi\|^2&\le N+o_1,& \|\psi\|^2&\le U+o_1,\\
 I_\infty(\xi;HW)-D_\xi&\ge Hb-o,&
 I_\infty(\psi;HW)-D_\psi&\ge-o,\\
 I_v(\xi;lF_v)&\ge la-o,& I_v(\psi;lF_v)&\ge lU-o,\\
 I_v(\xi;\delta l\Phi_v)&\ge\delta l N-o,&
 I_v(\psi;l u_v)&\ge lU-o,\\
 H[\xi,\underline{F^-}]&\ge-H(a+b)-o,&
 H[\psi,\underline{F^-}]&\ge-HU-o .
\end{align*}

Then
\begin{equation}\label{swlowineq}
 e\le[\xi,\psi]+\frac\delta2(N+U)+
        \frac{12o}{\delta^2 l}+\frac{2o_1}{\delta}.
\end{equation}
\end{lemma}
\begin{proof}
Put
\[
 \chi=\xi\boxplus\delta\psi,\qquad g_v(z)=I_v(\xi;z)+\delta I_v(\psi;z)-I_v(\chi;z).
\]
For each $v$ let $g_v$ be the larger of $g_v(lF_v)$ and
$g_v(\delta l\Phi_v)$, and choose $w$ minimizing $g_v$.
Use Lemma~\ref{familyadd} with the maximizing tests and $HW$
at infinity.

By \eqref{twoev},
\[
 q_0 g_w\le\sum_{v\in V}g_v
 \le H(\chi_w,W)_0-Hb+(1+\delta)o .
\]
The finite test at $w$ gives
\[
 l(\chi_w,F_w)_0\ge l(a+\delta U)-(1+\delta)o-g_w.
\]
Using $F=W\boxplus F_w$, the opposite and \eqref{evalpair} gives
\[
 (\chi_w,W)_0+(\chi_w,F_w)_0\le-[\chi,\underline{F^-}]
 \le a+b+\delta U+(1+\delta)o/H .
\]
Consequently
\[
 (q_0-H/l)g_w\le(1+\delta)(2+H/l)o,\qquad
 g_w\le10o .
\]
For the other test, use the Lipschitz estimate in \eqref{twoev}
and $2rs\le r^2+s^2$ to get
\begin{align*}
 I_w(\psi;\delta l\Phi_w)
 &\ge lU-o-\|\psi\|l\operatorname{dist}(u_w,\delta\Phi_w)\\
 &\ge \delta le-\tfrac12\delta^2 l N-o-\tfrac12 l o_1 .
\end{align*}

On the other hand
\[
 I_w(\chi;\delta l\Phi_w)
 \le\tfrac12\delta l(N+\|\chi\|^2),\quad
 \|\chi\|^2=\|\xi\|^2+2\delta[\xi,\psi]+\delta^2\|\psi\|^2 .
\]
Combine these bounds with
$I_w(\xi;\delta l\Phi_w)\ge\delta lN-o$ and
$g_w(\delta l\Phi_w)\le10o$. Cancel $\delta lN$ and divide
by $\delta^2l$ to get \eqref{swlowineq}.
\end{proof}

The reverse inequality uses just one test and a small variation
of it. We combine the interchange of the two weight functions with a slope
estimate. Let $s,w$ be points, and let $Z,Z^-$
be opposite observations. Assume $(tZ\boxplus\epsilon y)
\boxplus tZ^-=\epsilon y$ for the weights below.
Take $0<\theta<1$, $t>0$, $\beta>0$ and
$\epsilon=(1-\theta)\beta$.

\begin{lemma}\label{swupper}
Suppose for families $\zeta,\omega$, points $y,y'$ and numbers
$M,M',r,e_0,e_1\ge0$,
\begin{align*}
 I_s(\zeta;(t/\theta)Z)&\ge(t/\theta)M-r,&
 I_s(\zeta;\beta y)&\ge\beta |y|^2-r,\\
 (y,Z)_0&\le M,&\operatorname{dist}(\zeta_s,y)&\le e_0,
 &\|\zeta\|^2&\le |y|^2+e_1,\\
 I_s(\omega;tZ)-D_\omega&\ge tM'-r,&
 (y',Z^-)_0&\ge -M'-r/t,&
 \operatorname{dist}(\omega_w,y')&\le e_0.
\end{align*}
Then
\begin{align}
 [\zeta,\omega]\le (y',y)_0
 &+\frac{2r+e_0(t|Z|+\epsilon |y|)}{\epsilon}\notag\\
 &+\|\omega\|\sqrt{e_1+2(r+t|Z|e_0)/\epsilon}.
 \label{swupineq}
\end{align}
\end{lemma}
\begin{proof}
For fixed $\zeta$, the map $z\mapsto I_s(\zeta;z)$ is concave
on geodesics. Indeed $z\mapsto L_m(z)$ preserves geodesics by
\eqref{jetnorm}, and pairing with the fixed jet flag is concave
by \eqref{super}. Pass to the limit. Put $z_0=tZ$,
$z_1=tZ\boxplus\epsilon y$. Interpolate between $(t/\theta)Z$
and $\beta y$ with weights $\theta,1-\theta$.

By \eqref{twoev},
\[
 I_s(\zeta;z_1)-I_s(\zeta;z_0)
 \ge\epsilon |y|^2-r-t|Z|e_0 .
\]
The distance from $z_0$ to $z_1$ equals $\epsilon|y|$ by the cone
midpoint rule. Apply Lemma~\ref{jetslope} to
$\epsilon\zeta,\omega$ and these two tests.
The upper bound for the difference on $\omega$ is
\begin{align*}
 I_s(\omega;z_1)-I_s(\omega;z_0)
 &\le(\omega_w,z_1)_0-tM'+r\\
 &\le (y',z_1)_0+e_0(t|Z|+\epsilon |y|)-tM'+r\\
 &\le\epsilon(y',y)_0+e_0(t|Z|+\epsilon |y|)+2r .
\end{align*}
The last line uses cancellation of $tZ$ and \eqref{super}.
Divide by $\epsilon$ to get the result.
\end{proof}

\subsection{The two families for a move}
\sectionopening{In this subsection, we choose the two lists of interpolation data needed to apply Lemmas~\ref{swlower} and~\ref{swupper} to a move in \eqref{sep}~(\S\ref{shear}).}

Fix a move in \eqref{sep} and now write
\[
 R=\mathcal T,\quad T=R^{30},\quad q_0=p^f,\quad Q=p^{f-1},\quad
 \theta=\e^{-\eta},\qquad \delta=R^{-40}.
\]
Write $X,Y$ for the old and new inputs of the moving copy, and
$X_{\rm rest}$ for all other inputs. Use the following two lists of
indicator weight functions on this same space:
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
List & Underlying point & Interval of the difference & Scale\\
\midrule
$\mathcal D$ & $\mathcal Y$ of Section~\ref{rescost}
 & $[l,h]$ at $\sigma$ & $\beta$\\
$\mathcal E$ & Compensating point at $\pi$
 & $[l',h']$ at $c$ & $l$\\
\bottomrule
\end{tabular}
\end{center}
In $\mathcal E$ the weight function at $Y$ is zero. A compensating point
at $\pi'$ is therefore obtained by interchanging the weight functions at
$X,Y$.

The other coordinates can have arbitrary unchanged weight functions
from their respective lists, including zero.
Use the interpolation construction separately on the two lists.
The distinguished coefficient in $\mathcal D$ uses $\sigma$ and
in $\mathcal E$ uses $c$. Since $l\le l'$, the scaled differences
in \eqref{redistribution} are bounded by the integration variable
in both lists. We use
\[
 \beta\le l,h,l',h'\le\beta R^2,\qquad
 h/l,\ h'/l'\le q_0(1-1/T),\qquad Qh\le q_0l/2,
 \quad h'\le Qh .
\]
These follow from the choices in Lemma~\ref{tailmoves} and
\eqref{sep}, using $p^d\le R$ and $\e^{J\eta}\le R$.
For $h'\le Qh$ in the first line use $h'\le\theta Ql$.
The two weight functions are weakly decreasing in layer and interlace.

Choose the same representatives $b_v$ with $\iota(c b_v)=v$ for
$v\in\mathbb F_{q_0}$, as in Section~\ref{nonsplit}. Let
\[
 X_v=[X+b_vY]_{N_X},\qquad
 W=[Y],\quad F_v=[(X_v,X_{\rm rest})],\quad
 F=[(X,Y,X_{\rm rest})].
\]
Here observations and array points in the rest of this section are
taken in the residue cone at $\iota$, unless otherwise specified.
We have $W\boxplus F_v=F$. Write $\Phi_v,u_v$ for the respective
reductions with input $X_v$ in place of $X$, and $u'$ for the
reduction of the compensating point at $\pi'$. Simultaneous
permutation by the same shear preserves all the pairings, so
\[
 |\Phi_v|^2=N,\quad |u_v|^2=U,\quad
 (\Phi_v,u_v)_0=\mathcal R(\pi)=e,\qquad
 (\Phi_0,u')_0=\mathcal R(\pi').
\]

Let $m_X,m_Y,m_{\rm rest}$ be the unscaled masses of the three
groups of inputs for $\mathcal D$, and $m'_X,m'_Y=0,m'_{\rm rest}$
the corresponding masses for $\mathcal E$. Put
$a=m_X+m_{\rm rest}$ and $b=m_Y$. Here $a,b$ are the numbers in
Lemma~\ref{swlower}. We impose the following hypotheses simultaneously.
\begin{enumerate}
\item Use the construction in Proposition~\ref{alljets} with all
the tests of the indicated coordinate groups and their opposites.
Use the same precision at infinity with the two active components
interchanged.

The observations and tuples have the size, independence
and refinement properties used above. Zero components can be
inserted or deleted. Use the finite and long-jet rules of this
section after reduction.
\item Suppose $N,U,|u'|^2\le R^6$, $|[X]|,|[Y]|\le R$ and the
following bounds hold with $\kappa=R^{-145}$:
\begin{align}
 |U-m'_X-m'_{\rm rest}|+\big||u'|^2-U\big|&\le\kappa,\notag\\
 (\Phi_0,[X])_0&\le m_X+\kappa,&
 (u',[Y])_0&\le m'_X+\kappa,\label{swapmass}\\
 (\Phi_0,[Y]^-)_{0}&\ge -m_Y-\kappa,&
 (u',[X]^-)_{0}&\ge -\kappa.\notag
\end{align}
Require the opposite cancellation rule in Lemma~\ref{swupper}
for $[X],\Phi_0$ and for $[Y],u'$.

The first line uses that the
square of each indicator equals the indicator itself. For example
it follows by transferring the norms from the auxiliary prime
using \eqref{zires} for the actual arrays at the fine precision.
The two upper bounds follow from the two corresponding negative
pairing bounds against the opposites by \eqref{super}.
The compatibility with the fixed reduction needed
here is proved in Section~\ref{listopposite}. We deduce
\eqref{swapmass} in Lemma~\ref{movemass} below.
\end{enumerate}

\subsection{Estimates after saturation}
\sectionopening{In this subsection, we combine Proposition~\ref{alljets} with the defect bound of Lemma~\ref{defectsum} to estimate the two families after saturated reduction.}

For either list write $\alpha$ for its scale and $\mathcal B$ for
the filtered polynomial family before reduction. Put
\[
 \Xi=\frac1{K\alpha}\overline{\mathcal B},
\]
where the bar denotes the saturated reduction, with the original
weights retained before division. Write $A_v$ for the actual
unscaled residue array point with input $X_v$ and
$s_v=\iota(\sigma b_v)$ for $\mathcal D$, $s_v=v$ for $\mathcal E$.
Use $m_0,m_1,m_*$ for the three unscaled masses of this list.
Denote its interval by $[l_0,h_0]$. All the following estimates
may use the same error
\[
 \epsilon_*= \beta R^{-180}.
\]

For $1\le t\le l_0$ and $h_0\le t'\le\beta T^2$ we have
\begin{align}
 I_{s_v}(\Xi;t F_v)&\ge t(m_0+m_*)-\epsilon_*,
 &I_0(\Xi;t[X])&\ge t m_0-\epsilon_*,\label{lowmass}\\
 I_\infty(\Xi;t' W)-D_\Xi&\ge t'm_1-\epsilon_*,
 &I_0(\Xi;t'[X])-D_\Xi&\ge t'm_1-\epsilon_*.\label{himass}
\end{align}

We use the full precision in Proposition~\ref{alljets},
in particular $\beta\ge T^{1000}$ and $K=\lceil T^{60}\rceil$.
If the distinguished difference is zero, retain the two lists.
Then $D_1=0$ and the integral involving the difference vanishes.
For each list fix the field nodes and their flags before testing
either endpoint. At a finite lift change the nondistinguished
entries by the corresponding conjugate shears at all nodes,
as after Lemma~\ref{resnumerical}. The paired weights on
these entries agree, so these changes leave the node flags fixed.
For the observation inequalities it suffices to test $l_0$ and
the two ends of $[h_0,\beta T^2]$. Concavity on each ray gives
the other weights, using $I_v(\Xi;0)=0$ on the low interval
and subtracting the same $D_\Xi$ on the high interval.
To verify them, let $d$ be the scaled difference for this list.
The term $\int_*d\min(t,u)$ in $L_A(t)$ equals
$t\alpha(m_0-m_1)$ up to the lower endpoint, and $D_1$ from the
upper endpoint onwards. At a finite point take either all of
$X_{\rm rest}$ or none in the test. At infinity use just $Y$.

The argument for \eqref{jetlow} applies at these weights unchanged.
At a finite point the loss from reduction is at most
$O_{s_v}(r)/(K\alpha)$ for large $r$, by
Lemma~\ref{jetintersection}. For \eqref{himass} subtract $D_\Xi$
and use Lemma~\ref{defectsum}, which absorbs this loss also at
infinity. For \eqref{lowmass} use Proposition~\ref{ordbound}
with all $q_0$ lifts. Rounding contributes at most $3\|\Xi\|$.
The total error is
$\ll (E+\beta^2T^{40})/(K\alpha)+\|\Xi\|\ll\beta T^{-20}+R^3$,
which is $o(\epsilon_*)$. Here the norm bound follows from the
evaluation comparison and preservation of ranks. The same proofs
give \eqref{lowmass} with just $[X_v]$ at $s_v$.

We will also use, for $0<t\le\alpha$,
\begin{align}
 \operatorname{dist}(\Xi_{s_v},A_v)&\le R^{-240},
 &\|\Xi\|^2&\le |A_v|^2+R^{-200},\label{familyclose}\\
 I_{s_v}(\Xi;t A_v)&\ge t|A_v|^2-\epsilon_* .\label{selfjet}
\end{align}
In Lemma~\ref{exactjetcontact} take
\[
 x=\begin{cases}
 \sigma b_v &\text{for }\mathcal D,\\
 c b_v &\text{for }\mathcal E,
 \end{cases}
 \qquad \iota(x)=s_v,
\]
and let $z$ be the corresponding test.
The global comparison at the end of Proposition~\ref{alljets}
and nonexpansion at the fixed place give
\[
 \Delta=\operatorname{dist}(z,\alpha A_v)
 \le \beta T^{-9}+e_* .
\]
Indeed the contribution of the mean is at most $e_*$ by
\eqref{zires} and centering of the array points.

Since
$|z|=\alpha\|\Xi\|$, we have
$\alpha\big|\|\Xi\|-|A_v|\big|\le\Delta$.
By \eqref{jetexactloss} and \eqref{twoev},
\begin{align}
 \operatorname{dist}(\Xi_{s_v},A_v)
 &\le \frac{\Delta}{\alpha}+
             \sqrt{\frac{2O_{s_v}(r)}{K\alpha^2}},\notag\\
 I_{s_v}(\Xi;\alpha A_v)
 &\ge \alpha\|\Xi\|^2-\frac{O_{s_v}(r)}{K\alpha}
                   -\|\Xi\|\Delta\notag\\
 &\ge \alpha |A_v|^2-\frac{O_{s_v}(r)}{K\alpha}
                   -(2\|\Xi\|+|A_v|)\Delta .\label{jetselferror}
\end{align}
Here $r$ may be arbitrarily large. Insert
$O_{s_v}(r)\le\beta^2 T^{40}$, $K\ge T^{60}$ and
$\alpha\ge\beta$.

The distance is $O(T^{-9})$, the squared
norm error is $O(R^3 T^{-9})$ and the last two losses
are $O(\beta T^{-20}+R^3\beta T^{-9})=o(\epsilon_*)$.
Concavity in the test and the value zero at the zero test give the
remaining $t$.

For the full opposite we need the family pairing itself:
\begin{equation}\label{constantopp}
 [\Xi,\underline{F^-}]\ge -m_0-m_1-m_*-R^{-180}.
\end{equation}
Use the proof of \eqref{oppositered} for the opposite, keeping the
rank parameter of the intersection with the constant family before
evaluation. In that proof the polynomial multiples in length $m+j$
are already contained in this intersection. Its rank divided by
$m+j$ tends to the rank parameter used in $[\ ,\ ]$.
Thus the pairing is bounded below by the sum against the $K$
interpolation data divided by $K\alpha$. The estimate for that
sum in Proposition~\ref{alljets} has error
$O((2e_*\sqrt T+T^3)/\alpha)=o(R^{-180})$.

\subsection{The missing point at infinity}
\sectionopening{In this subsection, we use the estimates at finite points in \eqref{himass} to recover the jet bound at infinity for the second family.}

Denote the families $\Xi$ of the two lists by $\xi_0,\psi$
respectively. In this subsection consider $\mathcal E$, so
$\alpha=l$, $m_1=0$, $l_0=l'$, $h_0=h'$. We bound
the order at infinity without assuming the
smallness of every possible reduction defect.

Choose $b_1=1$ when fixing the representatives for both lists,
so that $X_1=[X+Y]_{N_X}$.
For all the moves in Lemma~\ref{tailmoves}, both moduli are
multiples of $p$, and $X,Y$ are independent uniforms.
Consequently $\iota(X_1)=\iota(X)+\iota(Y)$ is independent of
$(X,X_{\rm rest})$. Apply Lemma~\ref{resampling} to $X_1$, with
the external variable equal to $X$. The other inputs of the
compensating point are read from $X_{\rm rest}$. Its weight function on
$Y$ is zero.

In detail, conditioning on $Y,X_{\rm rest}$ gives
the uniform law for $X_1$ by translation. Conditioning instead on
$X,X_{\rm rest}$ gives the uniform law for $\iota(X_1)$ by
surjectivity of reduction on the $Y$ box. Hence the product identity
after Lemma~\ref{resampling} gives
\[
 \Pr(\widetilde X_1=a,X=x,X_{\rm rest}=z)
 =N_X^{-d}\Pr(X=x)\Pr(X_{\rm rest}=z).
\]
In these product coordinates the resampled point uses only the
block $(\widetilde X_1,X_{\rm rest})$. Its pairing with $[X]$
vanishes by disjointness and stays zero by \eqref{simopp}.

This uses no independence from the discarded $Y$.
Since $X_1$ has modulus $N_X$ and this modulus is
divisible by $\Gamma^2$, the same three translations apply.
The lower threshold in that lemma is met even at the last position
by retaining the factor $\Gamma^{2n+5}$ in $M_i$. Thus
\begin{equation}\label{offcor}
 (u_1,[X])_0\le 24T^{-9}|[X]|.
\end{equation}

Let $O_\infty(r)$ refer to the original $\mathcal E$ interpolation
before division by $Kl$. In the derivation of the second inequality
of \eqref{himass} keep $O_\infty(r)$ when using
Lemma~\ref{defectsum} at $0$ and infinity. Indeed for $r$
larger than twice the test range,
$D_{\overline{\mathcal B}}+O_0(r)+O_\infty(r)\le D_{\mathcal B}$.
The error at $0$ uses only $O_0(r)$. Thus
\begin{align*}
 O_\infty(r)/(Kl)-\epsilon_*
 &\le I_0(\psi;h'[X])-D_\psi
 \le h'(\psi_1,[X])_0\\
 &\le h'|[X]|(24T^{-9}+R^{-240}).
\end{align*}
The last two bounds follow from \eqref{twoev},
\eqref{familyclose} and \eqref{offcor}. In fact the right side is
at most $\beta R^3(24R^{-270}+R^{-240})=o(\epsilon_*)$.
This proves
$O_\infty(r)/(Kl)\le 2\epsilon_*$ for every sufficiently large $r$.

We may therefore use the tests at infinity directly, without
subtracting $D_\psi$. More explicitly the lower endpoint test
$W$ and the test furnished by the evaluation at infinity give
\begin{align}
 I_\infty(\psi;l' W)&\ge l'm'_X-4\epsilon_*,
 & I_\infty(\psi;\beta u')&\ge\beta |u'|^2-4\epsilon_* .
 \label{atInfinity}
\end{align}
For the first inequality the low-weight formula is the same as in
\eqref{lowmass} with the first coordinate now observed through $Y$.

For the second, the switched version of \eqref{curvedist} gives
the global comparison with the point at $\pi'$. Use
\eqref{jetselferror} at infinity with $\alpha=l$, $A_v=u'$,
$\Delta\le\beta T^{-9}+e_*$ and $O_\infty(r)/(Kl)\le2\epsilon_*$.
This contributes at most $2\epsilon_*+o(\epsilon_*)$ at $t=l$.
Use concavity since $\beta\le l$. We also obtain
\[
 \operatorname{dist}(\psi_\infty,u')
 \le \frac{\beta T^{-9}+e_*}l+2\sqrt{\epsilon_*/l}
 \le R^{-85}.
\]
In particular $\|\psi\|^2\le |u'|^2+2R^{-145}$ by
\eqref{familyclose} and \eqref{swapmass}.

\subsection{Inserting the Frobenius power}
\sectionopening{In this subsection, we compute the effect of Frobenius pullback on the jets and use \eqref{atInfinity} to prove the comparison \eqref{swap}~(\S\ref{shear}).}

For $Q=p^{f-1}$ let $P_Q$ denote pullback by $x\mapsto x^Q$
over the residue field. We give the coefficient calculation,
using the rank and direct sum rules of Section~\ref{jets}.
For a saturated family $B$ take in length $Qm$ the polynomials
\begin{equation}\label{pull}
 \sum_{j=0}^{Q-1}X^j f_j(X^Q),\qquad f_j\in B_m.
\end{equation}
In length $Qm+r$ with $0\le r<Q$ use $B_{m+1}$ for $j<r$
and $B_m$ for $j\ge r$.

The construction respects both increasing
the length and multiplying by $X$, by saturation of $B$.
It also respects division by $X-a$: if $(X-a)g$ belongs to the
family, multiply by $(X-a)^{Q-1}$ to put $(X^Q-a^Q)g$ in it.
This divides separately in each component by saturation of $B$.

For division by the homogeneous coordinate at infinity one
just drops the last zero coefficient. Each of these identities
uses scalar maps on finite products, so the same proof works
in the rank calculus of Section~\ref{rankgraphs}. For maximal
representatives the pulled family is already maximal by
\eqref{pullmax} below.

The rank in length $Qm$ is $Q\operatorname{rk}B_m$.
At $s$ the evaluation is $E_{s^Q}(B)$, taking $\infty^Q=\infty$.
In the local variable $X-s$ the first $Qm$ coefficients are
the interleaving of $Q$ independent $m$-jets at $s^Q$. Indeed
$(s+Z)^Q=s^Q+Z^Q$, and the powers $(s+Z)^j$ for $j<Q$ give
an invertible triangular change from the basis $Z^j$.
At infinity reverse the coefficient order in length a multiple of
$Q$ and permute the components. Consequently
\begin{align}
 \|P_Q\xi_0\|&=\|\xi_0\|,& D_{P_Q\xi_0}&=Q D_{\xi_0},\notag\\
 I_s(P_Q\xi_0;z)&=Q I_{s^Q}(\xi_0;z/Q),&
 [P_Q\xi_0,\underline z]&=[\xi_0,\underline z].\label{powerjet}
\end{align}
For the jet identity the restriction of $L_{Qm}(z)$ to indices
$j+Qi$ is $j+Q L_m(z/Q)$, where the integer denotes translation
of every weight.

The translation cancels on subtracting the
pairing with $L_{Qm}(0)$. Divide by $Qm$ and use the long-jet
formula. The constant-family identity also follows directly by
intersecting \eqref{pull} with constant coefficient subobjects.

Take
\[
 \xi=\begin{cases}P_Q\xi_0&\sigma=1,\\ \xi_0&\sigma=c.\end{cases}
\]
Indeed if $v=\iota(c b_v)$ then
$v^Q=\iota(b_v)^{p^f}=\iota(b_v)$. Thus $\xi$ and $\psi$
use the same shear at each finite point in both cases.

\begin{proposition}\label{swapdone}
Under the hypotheses for the two lists and their reductions in
this section, the comparison \eqref{swap} holds.
\end{proposition}
\begin{proof}
First use Lemma~\ref{swlower} with
\[
 H=Qh,\quad q_0=p^f,\quad o=\beta R^{-140},\quad
 o_1=R^{-200},\quad\delta=R^{-40}.
\]
We have $H/l\le q_0/2$. For $\xi$ in the first line of \eqref{sep}
the high test has weight $H/Q=h$ before pullback and the low test
has weight $l/Q\le l$.

For the second line the weights $H,l$
themselves are admissible. The self test has weight at most
$\delta l\le\beta$. For $\psi$ the high test has weight $H\ge h'$
and the low and self tests have weight $l\le l'$.
Use \eqref{lowmass}--\eqref{constantopp} and \eqref{powerjet}.
For $\psi$ the replacement of $m'_X+m'_{\rm rest}$ by $U$
contributes at most $H\kappa$.
Indeed $l/Q\ge\beta/R\ge1$, and the effective self-test
weight before pullback is $\delta l/Q$ or $\delta l$,
both at most $\beta$. For the second family
$h'\le H\le\beta R^3\le\beta T^2$ and $l\le l'$.
The two full-opposite bounds use \eqref{constantopp} times $H$,
since \eqref{powerjet} leaves those pairings unchanged. Thus
the errors are bounded by
\[
 Q\epsilon_*+HR^{-180}+H\kappa
 \le\beta(R^{-179}+R^{-177}+R^{-142})<o
\]
for large $R$. Both squared norm comparisons here are at
finite points, so \eqref{familyclose} gives $o_1$ directly.
Thus
\[
 e\le[\xi,\psi]+R^{-34}+12R^{-60}+2R^{-160}.
\]

For the reverse comparison use Lemma~\ref{swupper} with
$w=\infty$ in the first line and $w=0$ in the second,
$\epsilon=(1-\theta)\beta\ge\beta/(2R)$ and the
following choices:
\[
\begin{array}{c|ccccccccc}
 \sigma&s&\zeta&\omega&Z&t&y&y'&M&M'\\ \hline
 1&0&\xi&\psi&[X]&\theta Ql&\Phi_0&u'&m_X+\kappa&0\\
 c&\infty&\psi&\xi&[Y]&\theta l'&u'&\Phi_0&m'_X+\kappa&m_Y
\end{array}
\]
In the first line, $t/\theta$ becomes $l$ before pullback and
$\beta$ becomes $\beta/Q$.

Thus the tests on $\zeta$ use
\eqref{lowmass} and \eqref{selfjet}. On $\omega$ we need
$t\ge h'$, exactly the last inequality of the first line in
\eqref{sep}. Use \eqref{himass} with $m'_Y=0$.
The comparison of $\omega_\infty$ with $u'$ was established
after \eqref{atInfinity}. In the second line use \eqref{atInfinity} for the two
tests on $\zeta$ and $t\ge h$ in \eqref{himass} for $\omega$.
The four remaining observation bounds are \eqref{swapmass}.

In both lines one may use
\[
 r=\beta R^{-140},\qquad e_0=R^{-85},\qquad e_1=2R^{-145}
\]
since $t/\theta\le\beta R^3$ and $R$ is large.
Now $|y|\le R^3$, $\|\omega\|\le2R^3$, $|Z|\le R$.
The error in \eqref{swupineq} is
$O(R^{-80}+R^3\sqrt{R^{-80}})=O(R^{-37})$.
By symmetry of the pairing this proves
\[
 \mathcal R(\pi)\le\mathcal R(\pi')+O(R^{-34})
 \le\mathcal R(\pi')+R^{-30}.
\]
\end{proof}
The estimate at infinity for $\mathcal E$ enters in different
places in the two lines. The distinction is important in using
the same moved compensating point $u'$ in both comparisons.

\section{Completing the observation comparison under the cone rules}\label{obsfinish}
\sectionopening{To apply Proposition~\ref{transfers} we remove
the independent digits, compare the translated sums and check
the masses in \eqref{swapmass}~(\S\ref{swapsection}). The last step identifies a common
point for the two heights of Proposition~\ref{combine}.}

\subsection{Removing the digits}
\sectionopening{In this subsection, we separate the independent digits in the local pairing of Section~\ref{singleplace} and cancel their contributions at each place.}

The independent full observations can be separated in both
arguments of the local pairing. We first give a metric lemma.

\begin{lemma}\label{productline}
Give $P\times\R^r$ the square-sum distance, where $P$ is a metric
space with a distinguished point $o$. Suppose $f$ is nonexpanding
into a CAT$(0)$ space of distance $D$, and its restriction to
each line $\{o\}\times\R e_i$ is isometric. Then
\[
 D(f(x,a),f(y,b))^2=D(f(x,0),f(y,0))^2+|a-b|^2.
\]
\end{lemma}
\begin{proof}
It suffices to remove one coordinate, treating all other
coordinates as part of $P$.

Write $f_x(s)=f(x,s)$ for
$s\in\R$. For fixed $x,s$ the function
\[
 t\longmapsto D(f_x(s),f_o(t))^2-(s-t)^2
\]
is convex by the squared distance inequality on the line
$f_o$. It is bounded above by $d(x,o)^2$, hence constant.
Thus for any $s,u$ we have
\[
 D(f_x(s),f_x(u))\ge
 \lim_{t\to+\infty}|D(f_x(s),f_o(t))-D(f_x(u),f_o(t))|
 =|s-u|.
\]
Nonexpansion gives equality. Every $f_x$ is therefore a line.
Now $D(f_x(s),f_y(t))^2-(s-t)^2$ is separately convex in
$s,t$ and bounded above by $d(x,y)^2$. It is constant in both.
Set $s=t=0$ and iterate on the remaining axes.
\end{proof}

\begin{proposition}[Independent full observations at a place]\label{localdigits}
Take independent finite uniform coordinates $V_j$ with
$h_j=\mathsf H(V_j)>0$ and their specified product opposites.
Let $U(a)$ for $a\in\R^r$ be the sum of the flags
$a_j[V_j]$ for $a_j\ge0$ and $|a_j|[V_j]^-$ otherwise.
Write $\langle a,b\rangle_h=\sum_j h_ja_jb_j$.
Let $x,y$ be centered flags of zero invariant projection fixed
over the complementary block. Under \eqref{exactdisjoint}
and the local opposite property of Section~\ref{singleplace},
\begin{align}
 D\big(\jmath(x\boxplus U(a)),\jmath(y\boxplus U(b))\big)^2
 &=D(\jmath x,\jmath y)^2+\|a-b\|_h^2,\label{digitline}\\
 b_\iota\big(x\boxplus U(a),\jmath(y\boxplus U(b))\big)
 &=b_\iota(x,\jmath y)+\langle a,b\rangle_h .\label{digitbuse}
\end{align}
Trivial coordinates may be omitted.
\end{proposition}
\begin{proof}
Each pair $[V_j],[V_j]^-$ has projection zero and gives
a line of speed $\sqrt{h_j}$ in the original cone. Its
two rays have opposite images by \eqref{stepjoins} and
\eqref{localraycontract}. Indeed opposite points at equal
time have distance twice their distance from the origin, so
the two rays concatenate to a geodesic.

By \eqref{exactdisjoint}
and \eqref{conemetric} the original cone contains the metric
product of the complementary cone with these lines. Apply
Lemma~\ref{productline} to $\jmath$ on this product, using
coordinates $\sqrt{h_j}a_j$. This gives \eqref{digitline}
even if the distance from $x$ to $y$ decreases locally.
Apply it with $tx,ta$ in place of $x,a$ and also with
$y=0,b=0$. In the quotient defining \eqref{buse} the new
term is
\[
 \frac{t^2\|a\|_h^2-\|ta-b\|_h^2}{2t}
   =\langle a,b\rangle_h-\frac{\|b\|_h^2}{2t}.
\]
Let $t\to\infty$.
\end{proof}

Omit any deterministic factors throughout this calculation.
For instance, $v_i'=1$ when $n_i=2m$. Their flags and
entropy contributions are zero.

Apply the proposition to the two coordinates
$x_{3,\alpha}$ and $(x_{2,\alpha},x_{0,\alpha})$ of each
copy $\alpha=(i,\lambda)$ in \eqref{digits}. Their entropies
sum to $h_i$. Write $V$ for the entire extra record. At a
place $\iota$ let $b$ repeat $s_\alpha=s_{i,\iota}$ on
both coordinates and put
\[
 Z_\iota=\mathop{\boxplus}_\alpha s_\alpha
 \begin{cases}
  [\iota(x_{1,\alpha})],&\iota\in\mathcal P_1,\\
  [x_{1,\alpha}\bmod N_0],&\iota\in\mathcal P_2 .
 \end{cases}
\]
By the independent product rule
$\nu_\iota=\jmath(Z_\iota\boxplus U(b))$. Use the two
complementary indicator vectors of the digit groups as $a$
in \eqref{digitbuse}, with $x=0$.

This gives the exact identity
\begin{equation}\label{digitcancel}
 b_\iota(\Phi_1,\nu_\iota)+b_\iota(\Phi_2,\nu_\iota)
       =\sum_{\alpha=(i,\lambda)}s_\alpha h_i.
\end{equation}
Multiplying by $\omega_\iota$ and summing gives
\[
 B_\nu(\Phi_1)+B_\nu(\Phi_2)
  =N\sum_\iota\omega_\iota\sum_i s_{i,\iota}h_i,
\]
since each $i$ occurs in exactly $N$ copies.

In particular \eqref{lowerdigit} is an equality in this model.
For the following application it also suffices that
$\mathcal Y$ be centered and fixed over the complementary
block. Indeed all the digit coefficients are nonnegative.
In \eqref{positivepair} take the two vectors to have
coordinates $\sqrt{h_j}a_j,\sqrt{h_j}b_j$, omitting
the deterministic digits. This gives \eqref{digitbuse}
for the required arguments without imposing
$\Pi\mathcal Y=0$.

Now take $x=\mathcal Y$ and $a=\mathbf1$. The middle and
auxiliary inputs are all in the complementary block, and
$Y_*=\mathcal Y\boxplus[V]$ by the metric product. Hence
\[
 b_\iota(Y_*,\nu_\iota)
  -b_\iota(\Phi_1,\nu_\iota)-b_\iota(\Phi_2,\nu_\iota)
       =b_\iota(\mathcal Y,\jmath Z_\iota).
\]

On $\mathcal P_1$ the right side is $\mathcal F(\boldsymbol 0)$.
This proves \eqref{remove} with equality. On $\mathcal P_2$
put $F_{\rm mid}=[(x_{1,\alpha}\bmod N_0)_\alpha]$.
The original product formula gives likewise
\[
 a_2(Y_*,F_*)_0-\sum_{\alpha=(i,\lambda)}a_2 h_i
       =a_2(\mathcal Y,F_{\rm mid})_0 .
\]
Thus both cancellations precede the sum over the places.

\subsection{An upper estimate at the first residue level}
\sectionopening{In this subsection, we filter the lattice of Section~\ref{lifts} by powers of $p$ to bound the local pairing in terms of the first residue level.}

Let $z$ be integral of range $R$ and write $L=L(z,1)$ in
Section~\ref{lifts}. For a subobject $E$ of rank $\rho$, filter
$E^\circ\cap L$ by the powers $p^i$ of the ambient lattice.
At levels $0\le i<2R$ the image after division by $p^i$ and
reduction is contained in
$\mathfrak r E\cap\mathfrak r z(R-i)$.
Indeed, from a representative in $E^\circ\cap L$ divisible
by $p^i$ subtract the terms of index $>i$. They lie in
$p^{i+1}$ times the ambient lattice. By nesting the remaining
sum lies in $z(R-i)^\circ$, and it is divisible by $p^i$
in the ambient lattice. Purity therefore puts its quotient
in $z(R-i)^\circ$. Hence
\[
 \ell(E^\circ:L)\ge 2R\rho-
    \sum_{i=0}^{2R-1}
    \operatorname{rk}(\mathfrak r E\cap\mathfrak r z(R-i))
 =R\rho-P(\mathfrak r E,\mathfrak r z).
\]
This uses the same length and reduction rules as Lemma~\ref{evloss},
now applied to the intersection instead of the image. Insert this
inequality into \eqref{localdegree} for the constant family with
evaluation $x$. Centering and preservation of ranks yield
\[
 b(x^\circledast;z^\circledast)
 \le ((\mathfrak r x)^\circledast,(\mathfrak r z)^\circledast)_0.
\]
\begin{proposition}\label{redconstant}
For centered square-integrable flags let $Z$ have the
weight law of $z$.

For the distinct atoms of $Z\bmod 1$
write $m_i$ for their masses. Then
\begin{equation}\label{redfirst}
 b(x;z)\le(\mathfrak r x,\mathfrak r z)_0+
              |x|\sqrt{\frac{1-\sum_i m_i^3}{12}} .
\end{equation}
For a test with at most $n$ distinct weights the last
coefficient is at most $\sqrt{(1-n^{-2})/12}$. This
bound and the unrestricted coefficient $1/\sqrt{12}$
are sharp for the local lattice rules.
\end{proposition}
\begin{proof}
For $0\le\theta<1$ use the flag of $\lfloor Z+\theta\rfloor$.

For fixed local point $n$ the pairing in \eqref{buse} is
continuous in the first variable. Indeed, for
$u=\jmath(tx)$ and $v=\jmath(ty)$ the CAT$(0)$
quadrilateral inequality gives
\[
 |D(o,u)^2-D(n,u)^2-D(o,v)^2+D(n,v)^2|
 \le 2D(o,n)D(u,v)\le 2tD(o,n)\operatorname{dist}(x,y).
\]
Indeed put $L=D(o,n)$ and $M=D(u,v)$. Subdivide the segments
$[o,n]$ and $[u,v]$ into $r$ and $s$ equal pieces, respectively.
The mixed differences of squared distance telescope. On each
pair of pieces the quadrilateral inequality in both orders
bounds the absolute difference by $(L/r)^2+(M/s)^2$.
Summing gives $(s/r)L^2+(r/s)M^2$. For $LM>0$ take
$s/r\to M/L$. If $LM=0$ the difference vanishes.

Divide by $2t$ and pass to the limit. Thus one may first
approximate $x$ by finite flags.

The integral comparison just proved extends to these
weights by clipping at integers and passing to the limit.
Reduction commutes with this rounding, since the step
at integer $j$ is the reduction of $z(j-\theta)$.
Write $(X,Z)$ for weights in the joint law of the
two reduced flags, keeping the same name for the second
marginal. The distance from $z$ to the centered rounding
is the standard deviation of $q_\theta(Z)$, where
\[
 q_\theta(t)=\tfrac12-\{t+\theta\},\qquad
                  m(\theta)=\mathbb E q_\theta(Z).
\]
Indeed the rounding is on the same chain and its error
is $q_\theta(Z)+\theta-1/2$.

By contraction of $\jmath$
and the Lipschitz bound in the lattice variable,
\[
 b(x;z)\le\mathbb E(X\lfloor Z+\theta\rfloor)
       +|x|\sqrt{\mathbb E q_\theta(Z)^2-m(\theta)^2}.
\]
Average in $\theta$ and apply Cauchy--Schwarz. The
first term averages to $\mathbb E(XZ)$ since
$\int_0^1\lfloor t+\theta\rfloor\dd\theta=t$.
The square root term after averaging is at most
\[
              \left(\tfrac1{12}-\int_0^1m(\theta)^2
                                             \dd\theta\right)^{1/2}.
\]

For a finitely supported law modulo one, $m$ has slope
$-1$ between its jumps of sizes $m_i$. If the jump
starts at $a_i$, integration of the derivative of $m^3$
on the circle gives
\[
   \int_0^1 m(\theta)^2\dd\theta
    =\sum_i\left(m_i(a_i+m_i/2)^2+m_i^3/12\right).
\]
For an arbitrary law round its fractional parts on
successively finer grids. The mean functions converge
in $L^2$ by bounded convergence on the product with the
uniform offset. For each grid the sum of cubed masses
is at least the sum over the original atoms. This
proves \eqref{redfirst}. For $n$ weights use
$\sum_i m_i^3\ge n^{-2}$.

To see sharpness take $n\ge2$ and a uniformizer
$\pi$ with $\pi^n=p$. Use $n$ coordinates over
$\Q_p(\pi)$ with the standard lattice. Divide vector
dimensions by $n$ and lengths in $\pi$-layers by $n^2$,
so the quotient modulo $p$ has mass one. Only powers of
$\pi$ and common translations are needed. One may
adjoin all further roots of the uniformizer, multiplying
the length denominator by each ramification index.
By Smith reduction~\cite[Theorem~2.1(4)]{stanley}, it suffices
to consider a cyclic summand of length $b$. Under ramification of
index $e$ its length becomes $eb$, so the normalized length is
unchanged. Real shifts follow by metric completion. Reduction here
uses the whole quotient modulo $p$, of dimension $n^2$
over $\mathbb F_p$.

Work throughout with flags of $K$-subspaces of $K^n$,
$K=\Q_p(\pi)$. Restrict scalars to $\Q_p$ only to count
dimensions. A step of $K$-dimension $k$ then has dimension
$nk$, and its pure lattice modulo $p=\pi^n$ has dimension
$nk$ over $\mathbb F_p$. In the lattice calculation the
shift $(n-i)/n$ acts by multiplication by $\pi^{i-n}$
inside $K$ on the $i$th summand.

Give the two bases $e_i$ and $v_i$, $1\le i\le n$,
the same descending weights $t_i=(n-i)/n$, then center.
Use the first basis for $z$, the second for $x$, with
\[
         v_i=\sum_{j=i}^n a_{ji}\pi^{j-i}e_j .
\]
Choose the lower triangular matrix $(a_{ji})$ with
all structurally nonzero minors units. Indeed take
independent integer entries avoiding the zeros of the
finite product of the nonzero minor polynomials, then
a prime avoiding its value. Each initial segment of
either basis spans its pure lattice over the integers
of this local field. Before centering, the columns
$\pi^{i-n}v_i$ and $\pi^{i-n}e_i$ generate the same
lattice by the invertible triangular change. Consequently
$\jmath(x)=\jmath(z)$ and
\[
 b(x;z)=|x|^2=\frac{1-n^{-2}}{12}.
\]

We compute the reduced intersection of the first $k$
columns of the second basis with the first $l$ of the
first. Project onto output coordinates $l+1,\ldots,n$ and put
$d=\min(k,n-l)$. For $1\le r\le d$ the smallest
$\pi$-order of an $r$-rowed minor is
\[
                   s_r=r(l-k+r)_+ .
\]
For $r\le k-l$ use a principal minor in the overlap.
Otherwise subtract the sum of the largest $r$ available
column indices from that of the smallest $r$ output indices.

The resulting minor attains this lower bound since
its diagonal is allowed and its coefficient determinant
is a unit. Thus the elementary orders $s_r-s_{r-1}$
are all below $n$, since $l-k+2d-1\le n-1$.
The unnormalized length of the projected image modulo
$p$ is $nd-s_d=k(n-l)$, including $d=0$. The intersection
therefore has rank
\[
             \frac{kn-k(n-l)}{n^2}=\frac{k}{n}\frac{l}{n}.
\]
The reduced weights are independent, so their centered
pairing vanishes.

This proves sharpness at every $n$,
and then in the limit. The example concerns the local
comparison for arbitrary flags. For two designated
observations the extra identity \eqref{stepjoins} can
force equality of the pairings.
\end{proof}

Use the independent-observation identity for the reduction of the
test at $\pi_*$ to obtain \eqref{reducecone} with the
smaller error $\mathcal T^3/\sqrt{12}$ when
$|\mathcal Y|\le\mathcal T^3$.

\subsection{Stability of both translated sums}
\sectionopening{In this subsection, we use \eqref{absorb} and \eqref{goodpair}~(\S\ref{auxcompare}) to control the displacement of both sums under translation.}

Write $T=T_3$ locally. Take $\omega$ as in \eqref{ratios} if
$c\ne1$ and take $\omega=p$ if $c=1$, with the same bound on
$d\omega/H_\alpha$. In the latter case $H_\alpha=M_i$ and $W_0$
in Section~\ref{scales} suffices. Use $\tau\le T^{-910}$.
Let $\mathcal U$ denote the compensating point before reduction,
zero for $c=1$, and let $F_0$ denote the global observation of the
whole tuple of $W_\alpha$. For $J=\mathcal Y,\mathcal U$
we claim, under the single-array and addition rules at the
precision of Section~\ref{secondprime}, that
\begin{equation}\label{neartranslate}
 \operatorname{dist}(J\boxplus F_0,gJ\boxplus F_0)\le T^{-30}.
\end{equation}

Here are details of the joint reduction. For each input vector
take the full uniform tuple of conjugate residues at a good
auxiliary prime $P$, independently of the $W_\alpha$. For a moved
vector replace every entry by its translate by the corresponding
conjugate of $W_\alpha$. The complete residue tuple remains
independent uniform, conditionally on $(W_\alpha)_\alpha$.

Every translated entry agrees with the desired residue within
the sum of the coupling and wrap errors, hence within $T^{-804}$.
Use the approximation of each normalized part and the sum bound.
Both reductions of $J$ and $gJ$ are then given to $O(T^{-198})$
by their respective array sums, since there are at most $T$
entries. For $c=1$ the two disjoint portions of the weight function are
one part, with values still at most one.

For independent uniform entries $(e_j)$ and a finite observation
$V$ independent of them, let $e_j'=e_j+f_j(V)$ for functions
$f_j$. Using the residue product rule, \eqref{absorb} extends to
\[
 \Gamma(A,\mathbf e')\boxplus[V]=
                  \Gamma(A,\mathbf e)\boxplus[V]\quad(0\le A\le1).
\]
Indeed change one entry at a time. The remaining entries are jointly
independent of the pair consisting of the entry being changed and
$V$, because, conditionally on $V$, all translations are by
constants. Thus we can group this one part with $[V]$, apply
\eqref{absorb}, and restore the grouping. With $V=(W_\alpha)_\alpha$
the two reduced sums with $[V]$ appended agree to the indicated
precision. Transfer back by \eqref{goodpair} at precision
$T^{-100}$ to get \eqref{neartranslate}.

For the choices of Section~\ref{powercheck}, the transfer can be read
directly from \eqref{localtreeerror}. Use the two sums including
the very same $[V]$ as the last leaf in each, and take $t=T_3$.
The two lists together have at most $2\mathcal T^4+2$ leaves
by Section~\ref{listmass}. There is no error term for the observation.
The other leaves have coefficients one and disagreement
probabilities at most $t^{-804}$.
For $W>0$ in \eqref{localtreeerror} we have
\[
 W\le2t^{4/30},\qquad
 \bar\delta\le D^{-240000}+t^{-804}\le2t^{-804}.
\]
For large $t$, monotonicity of $x\log(\mathrm e/x)$ gives
\[
 h_2(\bar\delta)+t\bar\delta
 \le 2t^{-804}(1+804\log t+t)\le4t^{-803}.
\]
Hence $4W\sqrt{h_2(\bar\delta)+t\bar\delta}
\le16t^{4/30-803/2}\le16t^{-801/2}$.
When $W=0$ the contribution is zero.
Thus the distance error is at most
\[
 3D^{-218}+16t^{-801/2}=o(t^{-100}),\qquad D\ge t,
\]
where $D$ is the precision of Section~\ref{powercheck}.
The residue distance is zero by Lemma~\ref{sharedtranslation} below.
One such comparison for each $J$ suffices, since the resulting
two bounds concern the original points and the same permutation $g$.

At the original place take the opposite of $F_0$ relative
to the original inputs. By \eqref{simopp} both signs
pair to zero with $J$ before and after reduction.
The same holds for $gJ$ using the transported opposite,
since $gF_0=F_0$. The two distances to $F_0$ are therefore
preserved. Nonexpansion sends the corresponding midpoints to
midpoints. This gives the two estimates for $\xi$ in
Lemma~\ref{move} with $\xi=T^{-30}$.

For the remaining identities use the \emph{original}
product coordinates. Split each $W_\alpha$ into its
residue and its independent fibre number. Write $B_j$
for the resulting $2kN$ observation directions after
reduction and $B_j^-$ for the reductions of their
opposites in these coordinates. For $x=y,u,Z$ one has
\[
             (x,B_j)_0=(x,B_j^-)_0=0
\]
by the same disjoint calculation in Section~\ref{listopposite}.

The common zero set of these pairings is a cone closed
under $\boxplus$, since the two pairings for each $j$
are superadditive and their sum is nonpositive.
In the orthogonal product of the independent signed
rays every $b=\boxplus_j t_j B_j$, $t_j\ge0$, has
opposite $\boxplus_j t_j B_j^-$. This follows also by
\eqref{splittranslations} for the distinct coordinate pairs.
Thus every such $b$ pairs to zero with the whole common
zero set, again by the two signs.

Apply \eqref{conemetric}
to these cones. Then $y,u,Z$ are on the first factor,
$F,C,D$ on the second.
Consequently $P=(y\boxplus u,F)$ in product coordinates. The
three parenthesizations give the same pair, and
\[
 (P,D\boxplus Z)_0=(y\boxplus u,Z)_0+(F,D)_0
                   =(P,Z)_0+(P,D)_0.
\]
Also $(F,y)_0=(F,u)_0=(F,y\boxplus u)_0=0$,
$(u,y\boxplus F)_0=(u,y)_0$ and $(y,C)_0=(u,C)_0=0$.
The remaining equalities follow from \eqref{complement}.

The norm bounds $|y|,|u|\le\mathcal T^3$ and
$|F|\le\mathcal T^2$ suffice to give $|P|\le3\mathcal T^3$,
so $2\xi(|P|+|u|)\le T_3^{-10}$. To bound the other error
put $x=\tau/4$. Since $h(x)\le x\log(\mathrm e/x)$
and this majorant is increasing on $(0,1)$, Lemma~\ref{wrapped}
gives
\[
 \delta |P|\le 6\mathcal T^4
 \sqrt{T_3^{-910}(1+910\log T_3+T_3)}
 \le T_3^{-10}.
\]
This covers $c=1$ even if $p\nmid M_i$.
Also
$|a'|^2\le kN f\log p\le\mathcal T^2$.

For the lower bound \eqref{fullmass} it suffices that reduction
is nonexpanding and norm preserving. Indeed this implies that
pairings can only increase under reduction. Hence the assumed
individual normalization and the independent-factor rule give
\eqref{fullmass} without a separate pairing equality.
These calculations verify the three parts of
Proposition~\ref{transfers} under the stated hypotheses.
The first uses the digit cancellation just established and \eqref{redfirst}, the
second the one-step comparison deduced from \eqref{moveshift} and Lemma~\ref{diffpart}. For the third,
use Proposition~\ref{kerneltranslate} in the fibre
calculation of Section~\ref{resample}, with the
normalization of Section~\ref{listmass}.
Propositions~\ref{swapdone} and~\ref{correlation}
give the error $e$ of Lemma~\ref{move}.
The two displacement bounds use \eqref{neartranslate}
and Lemma~\ref{wrapped}, respectively.
If $c=1$, then $\iota(x)^p=\iota(x)$ for all $x$,
so $f=1$ and \eqref{save} gives $m_i'=0$.
Take $u=0$ and $e=0$ in Lemma~\ref{move} and omit
both sequences of moves.

\subsection{Mass and norm estimates for the lists}\label{listmass}
\sectionopening{In this subsection, we derive the mass bounds in \eqref{swapmass}~(\S\ref{swapsection}) from the pairing of a single weight function with its full observation.}

The pairing with the full observation of an input
can be reduced to a one-variable property of $\Gamma$. In addition
to \eqref{resrules} use
\begin{equation}\label{resfull}
 (\Gamma_a(E),[E])_0=|a|_1
\end{equation}
for a uniform residue modulo $P^n$. In a layer realization where
observing the full residue gives the constant unit weight function on
$[1,P)$ in all $n$ layers, this is exactly the inner product rule.
Assume the independent product and opposite identities at both
the auxiliary prime and the original place, as above.

Take $T=\mathcal T^{30}$, and a vector $X$ at modulus $M$ satisfying
$M\ge P^nT^{920}$ and $d\log M\le T$. Retain the box with side
$M'=P^n\lfloor M/P^n\rfloor$, resampling uniformly in this box
outside it. Call the result $X'$. Then $\Pr(X\ne X')\le dT^{-920}$
and $\operatorname{dist}([X],[X'])\ll_L T^{-450}$ by entropy.
The observation of $X'$ is equivalent to its full conjugate
residue tuple and an independent uniform quotient, since
$P^n\mid M'$. Use this tuple to approximate the parts on $X$.

Equation~\eqref{resfull} shows at a good auxiliary prime that
the pairing of the residue array with $[X']$ is the sum of the
component masses at $X$, with zero contribution from all the
independent entries. This is true also if one keeps only part of
the list by setting the other weight functions to zero.

For a sum $J$ of normalized parts let $m_X(J)$ be this sum of
masses. Use the precision of \eqref{neartranslate} and the
original independent product decomposition for the inputs. Then
\[
 |(J,[X])_0-m_X(J)|\ll T^{-98},
\]
Indeed by \eqref{simopp} the pairing at the auxiliary
prime with the original $[X]$ is exact. Replace the
reduced $J$ by its array with error $O(T^{-198})$
and $[X]$ by $[X']$ with error $O_L(T^{-450})$.
Both norms are $O(T)$. Apply \eqref{simopp} again at
the fixed place to get the same bound there and the
negative of the pairing for $[X]^-$.
The identity is applied to $[X]$ on the original
box throughout. No compatibility of $J$ with an
opposite chosen for the resampled variable is needed.
This gives the individual normalization in \eqref{fullmass}.

We check the sizes used here. There are at most $dZ$ places over
primes in $\mathcal P_1$, at most $\mathcal T$ copies and $2n+1$
additional positions per copy and place. Thus the number of input
and automorphism pairs is at most $\mathcal T^4$ for large $m$.
Each component has squared norm at most $n\log P\le\mathcal T$
in the residue model. By the joint uniform coupling, the squared
norm of the entire array at the auxiliary prime is at most
$\mathcal T^5$.

The same upper bound with an $o(1)$ error holds
for the global squared norm, by preservation of norm and the
fine approximation. This applies to $\mathcal Y$, the auxiliary
sum $S$ alone, the middle sum alone, and the compensating sum.
It proves the norm bounds used above. In addition the total log
cardinality of the inputs of any of these lists is at most
$\mathcal T^5$, since $d\log Q_*\le\mathcal T$.
This justifies the uses of $T=\mathcal T^{30}$ for those lists.

\Needspace{7\baselineskip}

\begin{lemma}\label{movemass}
Assume the rank and field data of
Propositions~\ref{commonranks} and~\ref{commonfield},
the residue product and single-array rules and the
size bounds above. For the equivariant points of
Section~\ref{singlearray}, the two lists in Section~\ref{swapsection}
satisfy \eqref{swapmass} and its opposite cancellation
conditions for all sufficiently large $R=\mathcal T$.
\end{lemma}
\begin{proof}
Apply the preceding calculation to the three global
lists giving $\Phi_0,u_0,u'$ at the fixed place.
Distinct input boxes are independent. For each input use
one conjugate residue tuple at the split sample prime, retaining
also the entries with zero weight. Distinct conjugate coordinates
of this tuple are independent by the Chinese remainder theorem.
Repeated uses of one coordinate use the same residue.
Each summand is fixed
over its own box by Section~\ref{singlearray}, also after
Galois conjugation.

For either $A=X,Y$ the positive
pairings are therefore given, up to $O_L(T^{-98})$,
by the corresponding column in
\[
 \begin{array}{c|cc|c}
       &X&Y&\text{total mass}\\ \hline
 \Phi_0&m_X&m_Y&m_X+m_Y+m_{\rm rest}\\
 u_0&m'_X&0&m'_X+m'_{\rm rest}\\
 u'&0&m'_X&m'_X+m'_{\rm rest}
 \end{array}
\]
and the negative pairings are exactly their negatives.
For the last line use the point at the new modulus
with the same indicator weight function. It need not be a
permutation of the old input.

The last column gives the squared norms up to
$O_L(T^{-197})$. Indeed by \eqref{zgram} each indicator
contributes its own mass, the independent entries are
orthogonal and the error in norm is $O(T^{-198})$.
Use preservation of norms at both primes. In particular
the first line of \eqref{swapmass} has error
$O_L(T^{-197})$ since $U=|u_0|^2$. The two error
bounds are $o(R^{-145})$ by $T=R^{30}$.
The table is used one line at a time, so it requires
no comparison between the reductions of $u_0,u'$ at
an auxiliary prime.

For $(A,y)=([X],\Phi_0)$ or $([Y],u')$, use the opposite
$A^-$ in the original product coordinates, reduced at the
fixed place. By \eqref{simopp},
$(y,A)_0+(y,A^-)_0=0$. Put $z=tA\boxplus\epsilon y$.
By \eqref{super},
\[
 (z,A)_0\ge t|A|^2+\epsilon(y,A)_0,\qquad
 (z,A^-)_0\ge-t|A|^2+\epsilon(y,A^-)_0.
\]
The left sides sum to at most zero since $A\boxplus A^-=0$,
so equality holds in both estimates. For
$w=z\boxplus tA^-$ the norm identity now gives
\[
 |w|^2=|z|^2+t^2|A|^2+2t(z,A^-)_0
       =\epsilon^2|y|^2,\qquad
 (y,w)_0\ge (y,z)_0+t(y,A^-)_0\ge\epsilon|y|^2.
\]
Consequently $\operatorname{dist}(w,\epsilon y)^2=0$,
as required in Lemma~\ref{swupper}.
\end{proof}

\subsection{The common point for the two heights}
\sectionopening{In this subsection, we use the digit decomposition \eqref{digits}~(\S\ref{heights}) to compare the points entering the two heights of Proposition~\ref{combine}.}

We verify the distance $E_0$ used after Proposition~\ref{combine}
under the same fine approximation assumptions. Work in a single
copy of \eqref{digits}. Write
\[
 X_0=x_0+m_1(x_1+M_i x_2),\qquad
 X=X_0+Q(n_i)x_3,\qquad
 V_1=x_3,\quad V_2=(x_2,x_0).
\]
Write $J_A(X_0)$ for the $A$ part on the short vector and
$J_B(X),J_B(X_0)$ for the $B$ parts at the two moduli.
The latter two use the same weight function.

Let $J_M(x_1)$ be the
middle sum over automorphisms on $x_1$ used in
Section~\ref{rescost}. In this subsection assume the following
residue identities in addition to the previous ones.
\begin{enumerate}
\item A unit multiple in $\Z/P^n\Z$ does not change an individual
array point. A one-layer weight function on the residue modulo $P$ may
equivalently be used with zero higher layers on a lift modulo $P^n$.
\item On a fixed uniform residue the sum of the points for the
two disjoint portions of a weight function is its combined point.

This
also follows from the inner product rule for the three weight functions:
if $c=a+b$, then $(\Gamma_c,\Gamma_a\boxplus\Gamma_b)_0\ge
\|c\|_{\log}^2$ by \eqref{super}, and both norms equal
$\|c\|_{\log}$.
\end{enumerate}
The first property follows from the initial segment construction
preceding Section~\ref{singlevarproof}. In the difference
formula for $Z(a;L)$ a weight function extended by zero from
length one has only the $Z_1$ term, on the first
residue.

For the use of the second property when
$c\ne1$, the two different conjugates are independent
in the uniform tuple by the Chinese remainder theorem.
They may be translated by functions of the \emph{same}
observation without using two copies of its flag.
\additionalresult
\begin{lemma}\label{sharedtranslation}
Let $(E_i)_i$ be uniform on the product of the residue
coordinates and independent of $V$. If the arrays
$0\le a_i\le1$ decrease in the digit index and $h_i(V)$
are arbitrary translations, then
\begin{equation}\label{jointabsorb}
 \left(\mathop{\boxplus}_i\Gamma_{a_i}(E_i+h_i(V))\right)
      \boxplus[V]
   =\left(\mathop{\boxplus}_i\Gamma_{a_i}(E_i)\right)
      \boxplus[V].
\end{equation}
\end{lemma}
\begin{proof}
Change the indices successively. At step $i$ the other
coordinates, in their current translated or untranslated
forms, are independent of $(E_i,V)$ since their conditional
law is the same product of uniform laws. Their sum is
fixed over their joint observation and has zero invariant
projection by \eqref{indregroup}. This permits grouping
$[V]$ with the $i$th term, using \eqref{absorb} once,
and reversing the grouping. This proves \eqref{jointabsorb}
for the whole tuple.
\end{proof}\endgroup

At precision $T^{-100}$ in the distance transfer,
$T=T_3$, we obtain
\begin{align}
 \operatorname{dist}\big(J_B(X)\boxplus[V_1],
                         J_B(X_0)\boxplus[V_1]\big)
 &\ll T^{-99},\label{digitsfirst}\\
 \operatorname{dist}\big((J_A(X_0)\boxplus J_B(X_0))\boxplus[V_2],
                    J_M(x_1)\boxplus[V_2]\big)
 &\ll T^{-99}.\label{digitssecond}
\end{align}
For \eqref{digitsfirst} couple a uniform residue to $X_0$,
independently of $V_1$, and translate it by the reduction of
$c(Q(n_i)x_3)$.

The observation $[V_1]$ absorbs this translation
by \eqref{absorb}. For \eqref{digitssecond} couple a uniform
conjugate tuple to $x_1$ independently of $V_2$.
The corresponding tuple for $X_0$ is obtained by multiplying by
$m_1$ and adding the conjugates of $x_0+m_1 M_i x_2$.
Since $P>m_1$, the multiplication is by a unit. If $c=1$ the
two weight functions are disjoint in $u$, so the second residue identity
combines them on the same entry.

If $c\ne1$ use the two independent
entries of the tuple. Thus in either case we have the same
combined weight function. Apply \eqref{absorb} with $[V_2]$ to remove
the translations. The coupling errors are within tolerance since
the two displayed digit equalities are exact on representatives.
Use the reduction estimates for sums and \eqref{goodpair} in both
comparisons.

As $V_1$ is independent of $(X_0,V_2)$, after
\eqref{digitsfirst} it can be kept on a separate factor. Apply
\eqref{digitssecond} on the other factor and use the equivalence
of $(V_1,V_2)$ with the extra digit record. We obtain, writing
$V=(V_1,V_2)$,
\[
 \operatorname{dist}\big(
 (J_A(X_0)\boxplus(J_B(X)\boxplus[V_1]))\boxplus[V_2],
 J_M(x_1)\boxplus[V]\big)\ll T^{-99}.
\]
To see the precise grouping on $kN$ copies, let
$\mathcal C_i$ consist of zero-projection flags fixed
over the full input of copy $i$.

It is closed under
$\boxplus$ by \eqref{projcoord}. Two such cones on
different copies are orthogonal by \eqref{exactdisjoint},
using remote approximation for flags fixed over a
copy. The sum of any sublist lies in the corresponding
cone for the joint inputs. Applying \eqref{conemetric}
successively gives an isometric embedding of the
metric product by summation. It preserves midpoints
and dilations and hence carries the entire parenthesized
expression on the copies to the same expression on the
four sums.

The increase in the distance bound is at most $\sqrt{kN}$.
Taking $\widehat y$ to be the middle sum with the extra
digit record gives error at most $T_2^{-5}\sqrt{kN}$.
Since $S$ is carried on the independent added positions,
\[
 \widehat y\boxplus S=\mathcal Y\boxplus[V_{\rm all}]=Y_* .
\]
Only the specified independent products have been regrouped.

\section{The height of a single weight function and of its layers}\label{primitivecost}
\sectionopening{The coefficient of $\log N_0$ in \eqref{logq}~(\S\ref{scales})
depends on a sharp estimate for one function $e$ supported
near $1$. We approximate $U,V$ by positive sums of dilates
of $e$ and then separate their layers.}

\subsection{The precise averaging law}
\sectionopening{In this subsection, we approximate the weight function by a finite average of dilates and estimate both errors in \eqref{convnorm}.}

In this section and in Section~\ref{sharpcost}, $N$ counts
iterations of the function $e_0$. The independent repetitions
in Proposition~\ref{manydebit} are taken only after constructing
the two approximations on $k=P^2$ variables.

Set $\xi=1/20$, $L_1=200\ell$, $N=\lceil4L_1\rceil$, $K=20N$.
Define
\begin{align*}
 e_0(x)&=\xi^{-1}\big(\min(1+\xi/2-x,2x-2+\xi/2)\big)_+,\\
 e_{i+1}(x)&=\max\{e_i(x)-x/K,e_i(x)/2\}\quad(x>0),\\
 e(x)&=e_N(x),\qquad
 C_\delta=\sum_{l\in\Z} e(\e^{l\delta}),\qquad
 \pi_l=e(\e^{l\delta})/C_\delta .
\end{align*}
Here $e_0(x)$ is a function, unrelated to the precision $e_0$.
The support lies in $[1-\xi/4,1+\xi/2]\subset[\e^{-\xi},\e^\xi]$.
The functions are bounded by $1/2$ and their Lipschitz constants
are at most $2/\xi+i/K$. Moreover $e(x)\ge e_0(x)-x/20$.
Thus $e$ is bounded below by an absolute positive constant on a
fixed neighborhood of one and $C_\delta\asymp\delta^{-1}$.

For $W=U,V$ write $[j_1,j_2)=[s,t'),[0,s)$ respectively,
$x_j=u_*\exp(j\delta)$ and
\[
 W_c(u)=C_\delta^{-1}\sum_{j_1\le j<j_2} e(u/x_j).
\]
\additionalresult
\begin{lemma}\label{dilateerrors}
For each of $W=U,V$ we have $C_\delta^{-1}\sum_{j_1\le j<j_2}x_j\ll t_W$ and
\begin{equation}\label{convnorm}
 \|W-W_c\|_{L^2(\dd u/u)}\ll\delta\sqrt\ell,\qquad
 \left|\int W\dd u-C_\delta^{-1}\sum_{j_1\le j<j_2}x_j\int e\dd x\right|
 \ll t_W\delta .
\end{equation}
\end{lemma}
\begin{proof}
The sum of the $x_j$ is geometric and $C_\delta\asymp\delta^{-1}$.
For $u'=u_*\exp(\delta t(u))$ one has
$W(u)=W_c(u')$ and $u'/u=\exp(O(\delta))$.
At most $O(\delta^{-1})$ terms meet either support at $u$.
For each such $j$ we have $|u-u'|/x_j\ll\delta$.
The Lipschitz bound for $e$ gives
\[
 \|W-W_c\|_\infty
 \ll C_\delta^{-1}\delta^{-1}\delta\ll\delta .
\]
The union of the supports has length $O(t_W)$ and logarithmic
length $O(\ell)$. Integrate the pointwise bound in the two
measures, using $\int e(u/x_j)\dd u=x_j\int e(x)\dd x$.
\end{proof}\endgroup

\subsection{From one variable to independent layers}
\sectionopening{In this subsection, we apply the operations of Input~\ref{costoperations} to distribute a single weight function among independent layers.}

In the following statements $Q$ denotes the output modulus,
$P=2^{h_1}$ the number of copies and $Q^+=Q\lceil S^{20}\rceil^{2h_1}$.
Thus $\log Q^+=\log Q+O(\ell^2)$. Write $F$ for a single array,
with all its layers retained. The notation $\mathcal C_Q$ specifies
the modulus in $\mathcal C$. We list the operational assumptions
used here in a form restricted to the sizes needed below.
\begin{arithinput}[Operations on height bounds]\label{costoperations}
Allow the following rules for the present arrays and their intermediate
sums, with the bounds below one on the accumulated errors.
Use the size hypotheses of Section~\ref{proveoperations},
with one automorphism throughout. In particular the arrays are
nonnegative, measurable and decreasing in the digit index,
and their entries, including those of intermediate sums, are
at most $S$. In the simultaneous change from
$Q_0\lceil S^{20}\rceil^2$ to $Q_0$ take $4r\le S$ for
$r$ initial variables. For truncation at the original modulus
$D$ take $2r\le S$ and $D\ge8p^nS^{40}$ at every auxiliary
prime. In our application there are at most $P/2$
initial variables before each split, and at most $k$ before
truncation. The bounds follow from $2P\le S$ and $2k\le S$.
\begin{enumerate}
\item Addition on a common variable and grouping on independent
variables increase the sums of the two bounds by $O(S^{30})$ in height and $O(1/S)$ in error
per operation. Scaling by $t\ge0$ multiplies both bounds by $t$,
up to the same error terms. Allow extension by zero using the same
modulus when the longer reduction is admissible.
\item If $0\le F_i\le 2z$, simultaneously replace the weight functions on
independent variables by
\[
              F_i\wedge z,\qquad (F_i-z)_+
\]
on twice as many independent variables. Reduce the modulus from
$Q_0\lceil S^{20}\rceil^2$ to $Q_0$. Allow additive errors
$O(S^{30})$, $O(1/S)$ for this simultaneous operation.
At fixed modulus $D$, for $2r\le S$ and
$D\ge 8(p')^n S^{40}$ at every sampled prime, one may
also replace an array $0\le a\le S$ by $a\wedge1$
with the same additional bounds. This operation uses
the split at threshold one with the excess discarded,
without the restriction $a\le2$.
\end{enumerate}
\end{arithinput}
The independence of the new variables is part of the input. Merely
writing $F_i=(F_i\wedge z)+(F_i-z)_+$ on the old variable does
not establish the assertion.

\begin{lemma}\label{splitcostlemma}
Under Input~\ref{costoperations}, if $0\le F\le\Theta$,
$1\le\Theta\le P$, and $\mathcal C_{Q^+}(F;B_*,e_*)$ holds,
the family $\psi_\alpha(F/\Theta)$ at modulus $Q$ has height bound and error
at most
\[
 \frac P\Theta(B_*+O((h_1+1)S^{30})),\qquad
 \frac P\Theta(e_*+O((h_1+1)/S)).
\]
\end{lemma}
\begin{proof}
After $r$ splittings, $0\le r\le h_1$, the weight functions are
\[
  \min\{\Theta/2^r,(F-j\Theta/2^r)_+\},\qquad 0\le j<2^r .
\]
Indeed halving the cap gives indices $2j,2j+1$ in that order.
Each step uses two factors $\lceil S^{20}\rceil$ in the modulus
and contributes one pair of error terms. Scale by $P/\Theta$ at the end.
\end{proof}
For the applications to $\psi_\alpha$ one can also take
$Q^+=Q\lceil S^{20}\rceil$ independently of the number of
layers. Theorem~\ref{topstrips} below extracts the layers
in decreasing order of their lower thresholds.

It works
for unequal widths and any $P\le S/2$.
\subsection{Three one-variable estimates}
\sectionopening{In this subsection, we combine the averaging estimate \eqref{convnorm} with Lemma~\ref{splitcostlemma} to reduce the array estimate to three one-variable bounds.}

Let $J_j(I)$ denote the array $1_{d'<j}1_I(u)$. In the next input
$c_{\rm el}$ is an absolute exponent for the fixed field. Increase $c$ in
Input~\ref{threecost} so that $c\ge c_{\rm el}+100$. Take $\beta,Y,\Lambda$
and $\mathcal G$ sufficiently large in the order of Section~\ref{scales}.
In particular one may require
\[
 \beta\ge (vS k_0)^{2c},\qquad
 (2aS)^c\le\min(Y,\Lambda,\mathcal G),\qquad
 Q_*\ge (2Y)^{2m}(2aS)^c .
\]
The last requirement follows by increasing $c_*$ before choosing
$T',\beta$ and $N_0$, since $a/\beta\le T$. None of these enlargements
depends on $\ell$ except through eventual domination of its fixed powers.

\begin{arithinput}[Elementary weight functions]\label{elementarycost}
Use the same fixed automorphism for all three statements.
In each assertion about $\mathcal C$, for every input tuple choose one
rational flag and one function on the fixed set of primes,
valid for all admissible residues. The choices may depend on
the parameters of the assertion. In (1) use the ranges of
$j$ for $W=U,V$ with moduli $Q(n)$, $0\le n\le 2m$,
and $Q_*$ respectively. In (2) fix $0\le\alpha<P$ and
$2\le l\le B_0$.

\begin{enumerate}
\item At $Q^+$ the one-layer function $e(u/x)$ for $x=x_j$ has height bound
and error
\[
 x\log Q^+\int e(t)\dd t+O(x\ell^{c_{\rm el}}),\qquad O(\ell^{c_{\rm el}}/S).
\]
\item At $Q_*^+=Q_*\lceil S^{20}\rceil^{2h_1}$ the $2m$-layer
array $Z_{d'}(l,u)$ has height bound and error
\[
 O(N_l\lambda_l m\ell^{c_{\rm el}+2}),\qquad O(N_l/S).
\]
\item For $\beta\le x<y\le j_0$ and $1\le j\le 2m$, at $Q_*$
the array $J_j((x,y])$ has height bound and error
\[
 O(y m^{40c_{\rm el}}),\qquad O(m^{-40}).
\]
\end{enumerate}
\end{arithinput}
For $r\le2m$ consecutive disjoint intervals $(x_i,y_i]$
with nondecreasing depths $j_i\le2m$, apply the last bound
separately and use addition on the same variable. The sum has
height and error bounded respectively by
\[
 O_L\left(m^{40c_{\rm el}}\sum_{i=1}^r y_i+rS^{30}\right),
 \qquad O_L\left(rm^{-40}+r/S\right).
\]
Every partial sum has entries at most one by disjointness.

For this application
take the auxiliary parameter $m^{40}$, distinct from $T=m^D$.
Then $2m\log(2Y)\le m^{40}$ eventually,
$(S y/x)^{c_{\rm el}}\le x$ and $(m^{40})^{c_{\rm el}}\le S$.
For the second estimate the depth condition is $2(l+5)+5\le2m$,
and the parameter $k_0$ satisfies $k_0\ge S^{c_{\rm el}}$,
$(k_0 S)^{c_{\rm el}}\le\lambda_l/k_0$ for sufficiently large $m$.

\begin{proposition}\label{elementarytothree}
Inputs~\ref{costoperations} and \ref{elementarycost}, together with
\eqref{coneisom}, imply Input~\ref{threecost} in the stated ranges.
\end{proposition}
\begin{proof}
We check the ranges for the operations. By Section~\ref{scales}
and \eqref{logq}, for $Q=Q(n)$ and $p'\in\mathcal S$,
\[
 Q\ge N_0\ge (2Y(\beta T')^{c_*})^{2m+2}
       \ge 8(p')^{2m} S^{40},\qquad
 \log Q^+\le m\ell^2+O(\ell^2).
\]
Here we used $S\le T'$ and $c_*\ge 2$ for sufficiently large
$m$. In particular $d\log Q^+,2m\log(2Y)\le S$,
$\delta\log Q^+=o(1)$ and $2k=2P^2\le S$.
The modulus $\lfloor Q_*/S^{20}\rfloor$ is at least
$4(p')^{2m}S^{20}$ for every such prime, so it may be used
when retaining the part below the final threshold.
All successive moduli in Lemma~\ref{splitcostlemma}
lie between $Q$ and $Q^+$.

For each $j$ first scale the bound for $e(\cdot/x_j)$
by $C_\delta^{-1}$, then add on the same input.
Every partial weight is bounded by $W_c$.
There are $O(m^{40}\ell)$ terms. Even including the additional terms before
division at every operation and dispensing with its subsequent
discount gives an extra height bound $O(m^{40}\ell S^{30})=O(t_W)$.
Using Lemma~\ref{dilateerrors} and $\delta\log Q^+\ll1$ yields
\[
 B_*\le \log Q\int W\dd u+O(t_W\ell^{c_{\rm el}+2}),\quad
 e_*\ll m^{40}\ell^{c_{\rm el}+1}/S+\delta\sqrt\ell
\]
for $W$ itself. The last error follows by \eqref{coneisom} uniformly
for every admissible observation, using the same approximant.
Indeed with $I_W=\int W\dd u$, the contribution involving the
logarithm is
\[
 \log Q^+\,C_\delta^{-1}\sum_j x_j\int e(t)\dd t
  =\log Q\,I_W+O\big(t_W(\ell^2+\delta\log Q^+)\big),
\]
since $I_W\ll t_W$. The continuous sum has bounded entries
because only $O(\delta^{-1})$ dilates meet at any argument.
For each admissible residue use \eqref{coneisom} to replace
this sum by $W$ before splitting. The new majorant is the old
one plus $\|W-W_c\|_{L^2(\dd u/u)}$. It is $W$ itself that
takes values in $[0,1]$.

Use Lemma~\ref{splitcostlemma} with $\Theta=1$.
Since $P\le2m^6$ and $h_1=O(\ell)$, the error $e_{\rm out}$ satisfies
\[
 e_{\rm out}\ll P\left(\frac{m^{40}\ell^{c_{\rm el}+1}+h_1+1}{S}
                   +m^{-40}\sqrt\ell\right)=o(m^{-30}).
\]

For the second estimate take $\Theta=H$. With the scalar
$e_l=1/(2l+2)$ of Lemma~\ref{iteration}, the coefficients are
\[
 b_l=8e_l c_l\log(1+1/l)
     =\frac{4(l+5)}{(l+1)^2}\log(1+1/l).
\] We have
\[
 b_l\ll l^{-2},\qquad N_l\ll l^2\ell,\qquad
 \lambda_l\ll mw/l .
\]
Consequently
\begin{align*}
 \sum_l b_l N_l\lambda_l m\ell^{c_{\rm el}+2}
 &\ll m^2w\ell^{c_{\rm el}+3}\sum_{l\le m}1/l\ll a\ell^{c_{\rm el}+4},\\
 S^{-1}\sum_l b_l N_l&\ll m\ell/S .
\end{align*}
The additional bounds for height and error are $O(mS^{30})$ and $O(m/S)$.
The array obtained is $H D_{\alpha,d'}$ and lies in $[0,H]$.
Since $1\le H=6\log M_0\le P$, the resulting estimates at
$Q_*$ are
\[
 \begin{aligned}
 B_{\rm out}
 &\ll \frac P H\big(a\ell^{c_{\rm el}+4}
               +(m+h_1+1)S^{30}\big)\ll Pa\ell^c,\\
 e_{\rm out}
 &\ll \frac P {HS}(m\ell+m+h_1+1)=o(m^{-30}).
 \end{aligned}
\]
The output consists of the $P$ independent variables indexed by
$j$ at fixed $\alpha$. All partial sums before division by $H$
are nonnegative and bounded by $H$.

Finally $n_i-t_i(vu)$ is increasing on $(\beta,j_0]$, with
values between $0$ and $2m$. There are numbers
$\beta\le p_0\le\cdots\le p_{2m}=j_0$ such that
\[
 B_i^0=\sum_{j=1}^{2m}J_j((p_{j-1},p_j]).
\]
Use for $p_j$ the right endpoint of the initial interval where the
value is at most $j$, with empty initial interval assigned endpoint
$\beta$. Empty increments contribute zero. The total is
$O(mj_0 m^{40c_{\rm el}}+mS^{30})\le M$ and
$O(m^{-39}+m/S)\le m^{-38}$, by $M=j_0m^{b+1}$ and the choice of $b$.
The function $u\mapsto n_i-t_i(vu)$ is constant on intervals
open on the left and closed on the right. Hence
$(p_{j-1},p_j]$ is exactly its set of value $j$ in
$(\beta,j_0]$ for $1\le j\le2m$, including the case of an
empty interval. A possible interval of value zero contributes
the zero array.

Apply the simultaneous grouping rule separately to each of
the three families on the index set $(\alpha,j)$. For $V$
group at fixed $j$ with the reversed index $P-1-\alpha$,
for $D$ at fixed $\alpha$, and for $B_i^0$ use singleton
groups. For the first family an admissible residue modulo
$(p')^{2m}$ projects to an admissible residue modulo $p'$,
and the higher differences are zero.
Use one common mesh for all groups of each family as in
Section~\ref{proveoperations}, and clip after the last
addition. This gives $O_L(S^5\log S)$ in additional height
and $O_L(1/S)$ in mean error for the whole grouping.

The three resulting approximants refer to the same tuple
of $k$ boxes. Add them on the common variables before
truncating. The entries of the sum are at most three.
For each input tuple choose the three rational flags
and their majorants before specifying any admissible
residues. Each group uses the corresponding subtuple
of the given product law. Any admissible tuple restricts
to admissible tuples for all three groups, projecting
to one digit for the reversed $V$ terms. Consequently
their three majorants can be added pointwise on the
original prime sample. The final cap uses
\[
 D=Q_*,\qquad D'=\lfloor D/S^{20}\rfloor,\qquad
 4(p')^{2m}S^{20}\le D'\le D/S^{20}.
\]
Here $2k\le S$. Apply \eqref{splitidentity} with
threshold one to the entire sum, then discard the
excess on the independent group at $D'$. This is the
general truncation in Section~\ref{proveoperations}.
The comparison \eqref{couplingcharge} makes the added
error independent of the admissible tuple.
The accumulated error before the last operation is
\[
 O(Pm^{-30}+km^{-38}+S^{-1})=O(m^{-24})<1.
\]
For $U$ only the grouping at fixed $j$ is needed.
The heights encountered in forming the groups and their
sums are $O(ka(m\ell^2+\ell^c)+S^{31})=o(\mathcal G)$
by Section~\ref{scales} and the choices above.
\end{proof}
\section{The coefficient of the auxiliary modulus}\label{sharpcost}
\sectionopening{For the first estimate of Input~\ref{elementarycost}
we change the modulus from $rb_2$ to $D$, with
$r=\lfloor\sqrt D\rfloor$. Lemma~\ref{rootcoupling} supplies
the uniform variables and Lemma~\ref{weightincrementsecond}
computes the change in the coefficient of the logarithm.}

\subsection{The square-root coupling and the exact increment}
\sectionopening{In this subsection, we couple residues at two scales and compute the exact change in the integral of the weight function used in Section~\ref{primitivecost}.}

Write $D$ for a target modulus, $r=\lfloor\sqrt D\rfloor$,
$r'=\lfloor D/r\rfloor$. Let $b_2\ge2$ be an integer with
$b_2^4\le D$, and put $D_0=rb_2$. For an integer $m'$ let
$[z]_{m'}$ denote the least nonnegative representative of $z$.

\begin{lemma}\label{rootcoupling}
Given a uniform $Z$ modulo $D$, on an extension of its probability
space there exist independent uniforms $X,Y'$ modulo $D_0,r'$
respectively. For each $p'\in\mathcal S$, $p'\le b_2$, one can
choose independent uniforms $E,F$ modulo $p'$ with $F$ independent
of $(Z,E)$, such that, except on a set of probability
$O((p'+K)/b_2)$,
\[
 E\equiv [Z]_D,\qquad F\equiv[Y']_{r'},\qquad
 E-(r+j)F\equiv [X-j[Y']_{r'}]_{D_0}
 \pmod {p'}\quad(0\le j<K).
\]

The assertion holds simultaneously in $d$ coordinates with the
exceptional probability multiplied by $d$. One can then apply an
integral basis, an automorphism and a surjective residue map to the
congruences.
\end{lemma}
\begin{proof}
If $[Z]_D<rr'$, write
\[
 [Z]_D=A+rB,\qquad 0\le A<r,\qquad 0\le B<r'.
\]
Otherwise resample the pair uniformly on that box. This gives the
uniform product law and contributes at most $r/D$. Draw an independent
uniform $C$ modulo $b_2$ and set
\[
 X=A+r[C]_{b_2},\qquad Y'=B-[C]_{b_2}\pmod{r'}.
\]

This change of variables is a bijection of boxes. Complete
$[Z]_D,[C]_{b_2}$ to uniform residues $E,C'$ modulo $p'$ by keeping
all complete blocks and resampling the tails independently.
Put $F=B-C'\pmod {p'}$. Conditional on $(Z,E,B)$ this is uniform,
so it is independent of $(Z,E)$. Only $p'/D+p'/b_2$ is lost here.

If $B\ge[C]_{b_2}$ there is no wrap in $Y'$. The complementary
probability is at most $b_2/r'$. If $X\ge K r'$ there is no wrap
in $X-j[Y']_{r'}$ for any $0\le j<K$. The probability lost is at
most $K r'/D_0$. Since $r\ge b_2^2$ and $r\le r'\le r+2$,
these losses are $O((1+K)/b_2)$. More explicitly
the total exceptional probability for the whole list is at most
\[
 \frac rD+\frac{p'}D+\frac{p'}{b_2}
   +\frac{b_2}{r'}+\frac{Kr'}{rb_2}
 \le \frac{2+2p'+2K}{b_2}.
\]
The single test $X\ge K r'$ treats all $K$ changes.
Off the exceptional set use
\[
 A+rC-j(B-C)=A+rB-(r+j)(B-C)
\]
with integer representatives. The choices of $X,Y'$ precede all
choices of residue variables. Take independent copies in each
coordinate. A surjective linear map sends a uniform vector to a
uniform element of its target and preserves the required independence.
\end{proof}

\proofstep{The exact increment}
Fix a scale $x=x_j$ from Section~\ref{primitivecost}. Use measurable functions
$0\le f(u)\le\min(x,u)$ on $u>0$ supported on $[1,2x]$, and write
\[
 g(u)=\max(f(u)-u/K,f(u)/2),\qquad h(u)=f(u)-g(u).
\]
Here $K=20\lceil4L_1\rceil$. In the residue calculation the input
at node $-j$ uses the uniform $E-(r+j)F$. The first variable at
$r$ is $E$. For any finite $s$ set
\[
 V_s=\Gamma_{p'}(g,E+(s-r)F)\boxplus\Gamma_{p'}(h,F),\qquad
 Z_j=\Gamma_{p'}(f,E-(r+j)F).
\]
Write $J(f)=\int_0^\infty f(u)\dd u$.

\additionalresult
\begin{lemma}\label{weightincrementsecond}
For $2x<p'$ the change of weights $f\mapsto(g,h)$ satisfies
\begin{align}
 \sum_{0\le j<K}(Z_j,K V_{-j})_0-|K V_r|^2
 &=K^2\int_1^{p'}(fg-g^2-h^2)\frac{\dd u}u\notag\\
 &=K\big(2J(g)-J(f)\big).\label{increment}
\end{align}
\end{lemma}
\begin{proof}
At $-j$ the coordinates $E-(r+j)F,F$ are independent.
The first equality follows from the isometry on this pair
and on $E,F$ at $r$. Since $f=g+h$,
\[
 fg-g^2-h^2=h(2g-f),\qquad
 2g-f>0\ \Longrightarrow\ g=f-u/K,\quad h=u/K .
\]
Thus the integrand with respect to $\dd u$ is $(2g-f)/K$,
including where $2g=f$. The support lies in $[1,2x]\subset[1,p']$.
\end{proof}\endgroup
\subsection{Height of evaluation}
\sectionopening{In this subsection, we use the coupling of Lemma~\ref{rootcoupling} and the identity \eqref{increment} to estimate the height change in one interpolation step.}

We record precisely the additional interpolation assertions needed
for this argument. At a node $a=-j$ we write
$Y_a^{\rm mod}$ for evaluation after saturating the
family.

For a step $A$ its fibre is
\[
                 A_a=\bigvee_{d\ge1}\operatorname{ev}_a(A_d).
\]
Thus even when the polynomials generating $A$ all vanish
at $a$, division in $A$ can give a nonzero fibre.
Lemma~\ref{nodeformula} computes this join by a single
kernel and image. There is no additional twist at $a$.

\begin{arithinput}[Height and transfer for one layer]\label{shortheight}
Use the scales of Sections~\ref{scales} and \ref{primitivecost}
and the functions of Lemma~\ref{weightincrementsecond}.
Take $b_2=\lceil 8S^{21}\max_{p'\in\mathcal S}p'\rceil$
once for the whole iteration. Thus $\log b_2=O(\ell)$.
For the coupling of Lemma~\ref{rootcoupling} assume
\[
 b_2^4\le D,\quad D_0=b_2\lfloor\sqrt D\rfloor,\quad
 \log D\le S^{1/4},\quad 3\le K\le L_1^2 .
\]
Here $S^{60}\le x=x_j\le a$, $x^2\le\mathcal G$,
$x^2<p'$ for every $p'\in\mathcal S$, and
$\Lambda\ge\mathcal G^{1000}$.
Let $B\le xS$ and $\epsilon\le S^{-1/2}$.
In this input and its iteration require the approximants in
$\mathcal C$ to have finitely many steps in the word system of
Lemma~\ref{finitecostflags}. Use this convention also for
lowering a modulus, with the old height bound at most $\mathcal G$.
\begin{enumerate}
\item From $\mathcal C_{D_0}(f/x;B,\epsilon)$ use the $K$ changes
$X\mapsto X-jY'$ on the product space. Allow integral rounding
of $x$ times a common approximant and these changes, giving
$z_j$ at nodes $-j$ of range $R\ll xL_1^2$ with
$\sum H(z_j)\le KxB$.

For some nonnegative $a_{p'}$ of average
$\le\epsilon+O(1/S)$ we require
$\operatorname{dist}(r_{p'}z_j,Z_j)\le xa_{p'}+2$.
\item For the interpolation $Y$ of these $z_j$, assume
\begin{align}
 H(Y_r)&\le \sum_j H(z_j)+\log r\cdot\mathcal D
       +O_L(K^3 R^2\log(4dK^2R)),\label{evheight}\\
 \mathcal D&=\sum_j(z_j,Y_{-j}^{\rm mod})_0-|Y_r|^2 .\notag
\end{align}
One may center $Y_r$ without increasing height.
\item Outside probability $O(S^{-9})$ assume that $r_{p'}Y_r$ and
$r_{p'}Y_{-j}^{\rm mod}$ have distance at most $K(xa_{p'}+4)$
from $K V_r$ and $K V_{-j}$, respectively. Use reduction preserving
norms and increasing pairings.

For a single layer the transfer is $h=\min(u/K,f/2)$.
In particular $h=f/2$ for $0<f<2u/K$.
\item Allow passage from the centered $Y_r/(Kx)$ approximating
$V_r/x$ on this good set to an approximant for $g/x$ on $Z$,
with additional height $O(S^{30})$ and additional average error
$O(1/S)$. This includes discarding the independent $F$ component,
the bad set and the change from the coupled reduction to every
admissible reduction. Allow the same errors for decreasing a modulus $Q$ to $Q'$
provided that
\[
  Q'S^{20}\le Q,\qquad d\log Q\le S,\qquad
  4p'S^{20}\le Q'\quad(p'\in\mathcal S).
\]
\end{enumerate}
\end{arithinput}
In part four the stated error is relative to the bound on the
good set integrated over it.

The transfer depends on $F$ being
independent of $(Z,E)$, which is why Lemma~\ref{rootcoupling}
included this extra assertion. In part one the same error
$a_{p'}$ can be used at each node because each variable change is
a permutation preserving the product law, and the original estimate
is uniform over admissible couplings. The congruences in that lemma
suffice since $b_2\ge8\max_{p'}p' S^{21}$.

Use mutually independent correction seeds for the incomplete
blocks of $Z$ and $C$ at all sample primes, independent also
of the initial variables. Conditional on $Z$, $B$ and all
the seeds correcting $Z$, the corrected residue $C'$ at
each fixed prime remains uniform. Thus $F$ is uniform over
the common partition retaining $Z$ and all its correction
seeds, on which every $E$ is fixed. This is the partition
used to discard the $F$ component in part four.

In particular, writing $\mathcal A$ for this retained
partition and taking independent copies of the remaining
coordinates over $\mathcal A$, for each fixed $p'$ we have
\[
 \Pr(F_{p',1}=f_1,\ldots,F_{p',M}=f_M\mid\mathcal A)
                    =(p')^{-M}.
\]
This identity concerns the scalar residues at one prime.
The same $C$ is used at the different primes.

Use a finite product of seed spaces over the retained data.
Include in the copied block all additional finite coordinates
of the chosen approximant. Swapping two whole blocks then fixes
the retained data and transports the flag and all its comparison
variables together. The common majorant at a prime is therefore
unchanged by the number of copies.

\begin{lemma}\label{rootstep}
Under Input~\ref{shortheight}, the new height bound and error at $D$ for
$g/x$ can be taken to be
\[
 B+\frac{\log r}{x}\big(2J(g)-J(f)\big)+O_L(x L_1^{12}),
 \qquad \epsilon+O(1/S).
\]
\end{lemma}
\begin{proof}
Take one good prime with $a_{p'}\le4 S^{-1/2}$ by Markov's
inequality. Indeed the mass with $a_{p'}>4S^{-1/2}$
is at most $1/4+O(S^{-1/2})$. Write $A'=xa_{p'}+4$.
The fixed-coordinate norm formula gives
\[
 |V_s|^2=\int_1^{p'}(g^2+h^2)\frac{\dd u}u
 \le |Z_j|^2\le\int_1^x u\,\dd u+x^2\int_x^{2x}\frac{\dd u}u
 \le (\tfrac12+\log 2)x^2 .
\]
At this one prime let $z'_j,Y'_a$ denote the reductions
of $z_j$ and the indicated evaluations, saturated at the
nodes. Reduction preserves norms and increases pairings.
By parts one and three of Input~\ref{shortheight},
\begin{align*}
 (z_j,Y_{-j}^{\rm mod})_0
 &\le (z'_j,Y'_{-j})_0\\
 &\le (Z_j,KV_{-j})_0+
          A'K(|V_{-j}|+A')+KA'|Z_j|,\\
 \big||Y_r|^2-K^2|V_r|^2\big|
 &\le K^2 A'(2|V_r|+A').
\end{align*}
Summing the $K$ pairing estimates and using the
norm estimate once gives
\[
 \mathcal D\le K(2J(g)-J(f))+O(K^2 A'(x+A'))
\]
by Lemma~\ref{weightincrementsecond}. On dividing \eqref{evheight} by $Kx$,
the contribution of the error in $\mathcal D$ is
\[
 \ll K\log r\cdot A'(1+A'/x)\ll xL_1^2 .
\]

With $C=(1/2+\log 2)^{1/2}$, the total error in the upper bound
for $\mathcal D$ is at most $2K^2A'(2Cx+A')$. At the selected
prime $A'\le5xS^{-1/2}$ for large $S$. After division by $Kx$
the corresponding height error is bounded by
\[
 10KxS^{-1/2}\log r\,(2C+5S^{-1/2})\ll xL_1^2 .
\]
Only this estimate uses the selected prime. We integrate the
distance bound over the original set of good primes.
The remaining error is $O_L(K^2 R^2\log(4dK^2R)/x)
=O_L(x L_1^9)$, since $\log x\ll L_1$.
At every good prime the distance after division and centering
is at most $a_{p'}+4/x$ by contraction of centering.

Apply part four and use $x\ge S^{60}$.
\end{proof}
\subsection{Iterating without multiplying the error}
\sectionopening{In this subsection, we iterate Lemma~\ref{rootstep} from the initial estimate \eqref{tentbase} while keeping the accumulated error additive.}

Assume the following starting estimate, with a fixed $c_{\rm t}$,
\begin{equation}\label{tentbase}
 \mathcal C_{b_2^6}\left(e_0(\cdot/x)\,;\,
             O(xL_1^{c_{\rm t}}),O(L_1^{c_{\rm t}}/S)\right).
\end{equation}
The starting modulus has logarithm $O(\ell)$.

\begin{proposition}\label{sharpchain}
Input~\ref{shortheight} and \eqref{tentbase} imply the first part
of Input~\ref{elementarycost} for sufficiently large $c_{\rm el}$.
\end{proposition}
\begin{proof}
For the change $f\mapsto g$ of Lemma~\ref{rootstep}, subtract
the logarithmic main term from the height bound $B$ and put
\[
   \mathcal E(f,D_0)=B-x^{-1}J(f)\log D_0 .
\]
Since $D_0=rb_2$ and $r^2\le D$,
\begin{align*}
 \mathcal E(g,D)
 &\le \mathcal E(f,D_0)
   +x^{-1}J(f)\log b_2+x^{-1}J(g)\log(r^2/D)+O_L(x L_1^{12})\\
 &\le \mathcal E(f,D_0)+O_L(xL_1^{12}).
\end{align*}
Thus $j$ applications add at most $O_L(jxL_1^{12})$ to the
upper bound for $\mathcal E$ and $O(j/S)$ to the error bound.

Starting at $D^{(0)}=Q^+$, form
$D^{(i+1)}=b_2\lfloor\sqrt{D^{(i)}}\rfloor$ while $D^{(i)}\ge b_2^4$.
Stop at $i=i_0$. Then
\[
 \log D^{(i)}\le2\log b_2+2^{-i}\log Q^+,\qquad
 b_2\le D^{(i_0)}< b_2^4,\qquad i_0\le N.
\]
Indeed $\log Q^+\ll m\ell^2$ and $2^N\gg m^2$.
Each actual step of this decreasing chain has
$D^{(i+1)}\ge b_2^3$, and $Q^+\ge b_2$ for the moduli
in Section~\ref{primitivecost}. In particular all the
moduli, including the stopping modulus, exceed
$4p'S^{20}$ at every auxiliary prime.
To perform precisely $N$ steps, first do $N-i_0$ steps with output
$b_2^6$, each using input $b_2^4$ obtained by lowering the modulus
from $b_2^6$.

Then lower from $b_2^6$ to $D^{(i_0)}$ and follow
the chain backwards. Each such lowering contributes at most $O(xL_1)$
in excess, since the intervening logarithms are $O(\ell)$.
There are at most $N+1$ lowerings, each by a
factor at least $b_2^2\ge S^{20}$. At every stage
$J(f)/x\le 2x$. Up to any initial segment of the
construction the excess is therefore bounded above by
\[
 O_L\big(x L_1^{c_{\rm t}}+N x L_1^{12}+(N+1)x L_1\big).
\]
The total height bounds throughout are $O(x(m\ell^2+L_1^{c_{\rm t}+14}))$
and the errors are $O(L_1^{c_{\rm t}+2}/S)$, within the hypotheses of
Lemma~\ref{rootstep} for all sufficiently large $m$.
Starting from $f(u)=x e_0(u/x)$, each step replaces $x e_i(u/x)$
by $x e_{i+1}(u/x)$. Finally
\[
 x^{-1}J(xe_N(\cdot/x))=x\int e(t)\dd t ,
\]
so the last excess bound proves the assertion.
\end{proof}
\section{Rational maps over a prime field and the starting weight function}\label{gap}
\sectionopening{In this section, we express the difference of the two residue
weights in terms of the orders of contact of rational maps.
The degree formula \eqref{scored}~(\S\ref{ranktwo}) identifies $\sigma_a(F)$ below
with twice the degree of a saturated line. For the nodes
$0,2,3$, Proposition~\ref{exactthree} and evaluation at $6$
give the initial weight in Lemma~\ref{initialtent}.}

\subsection{Extremal contact}
\sectionopening{In this subsection, we maximize $\sigma_a(F)$ over rational maps $F$ to obtain the two weights in \eqref{rootscores}.}

Let $p$ be a prime and $\mathcal N\subset\mathbb P^1(\mathbb F_p)$
a set of $k\ge3$ points. For $F:\mathbb P^1\to\mathbb P^1$
over $\mathbb F_p$ of degree $D$ put $r_v(F)=\operatorname{ord}_v(F-v)$
in target coordinates centered at $v$. More precisely use the
order of the pullback of a linear form vanishing at $v$, allowing
$+\infty$ for the constant map to $v$. It is zero if $F(v)\ne v$.

For nonnegative integer weights $a_v$ define
\[
 \sigma_a(F)=\sum_{v\in\mathcal N}(2\min(a_v,r_v(F))-a_v)-2D,
 \qquad s(a)=\max_F\sigma_a(F).
\]
There is a maximum, since $\sigma_a\le\sum a_v-2D$ and there are
finitely many maps of each degree. For even $\sum a_v$, $s(a)\ge0$.
Indeed put $d_0=\sum a_v/2$. Pairs of binary forms of degree $d_0$
have $2d_0+2$ coefficients. Requiring the linear combination
vanishing in the target direction at $v$ to have order at least
$a_v$ gives at most $\sum a_v$ linear equations. Divide a nonzero
solution by its common factor of degree $b$. The decrease of the
sum of capped orders is at most $b$, and the degree drops by $b$.
For the resulting map $F$ this gives
\[
 \sigma_a(F)\ge 2\Big(\sum_v a_v-b\Big)-\sum_v a_v
                  -2(d_0-b)=0.
\]

\begin{lemma}\label{scoreuniq}
Two distinct maps $F,G$ satisfy $\sigma_a(F)+\sigma_a(G)\le0$.
\end{lemma}
\begin{proof}
Take coprime homogeneous pairs for the two maps. Their determinant
is nonzero of degree $\deg F+\deg G$. At $v$ its order is at least
\[
 \min(a_v,r_v(F))+\min(a_v,r_v(G))-a_v .
\]
Indeed it is at least $\min(r_v(F),r_v(G))$ by changing basis in
the target. Sum the orders and rearrange.
\end{proof}

For a real weight vector $\omega\ge0$ put
\[
 a_{v,e}=2\lfloor p^e\omega_v/2\rfloor,\qquad
 \Delta_{\mathcal N}(\omega)=\lim_{e\to\infty}p^{-e}s(a_e).
\]
For $F$ defined over $\mathbb F_p$ the orders of contact
at the rational nodes satisfy $r_v(F^p)=p\,r_v(F)$. Hence
\[
 \sigma_{pa}(F^p)=p\sigma_a(F),\qquad
 |\sigma_a(F)-\sigma_b(F)|\le\|a-b\|_1 .
\]
Indeed $u\mapsto 2\min(u,r)-u$ is $1$-Lipschitz.
Choose $F_e$ attaining $s(a_e)$ and set $u_e=p^{-e}s(a_e)$.
Since $0\le a_{v,e+1}-pa_{v,e}\le2(p-1)$,
\[
 0\le u_e\le\|\omega\|_1,\qquad
 u_{e+1}\ge p^{-e-1}\sigma_{a_{e+1}}(F_e^p)
           \ge u_e-2kp^{-e}.
\]
Thus $u_e-\sum_{j\ge e}2kp^{-j}$ increases to a finite limit.
Taking maxima in the Lipschitz bound and passing to the limit gives
\[
 |\Delta_{\mathcal N}(\omega)-\Delta_{\mathcal N}(\omega')|
 \le\|\omega-\omega'\|_1 .
\]
If $\Delta>0$, then $\sigma_{a_{e+1}}(F_e^p)>0$ for all large $e$.
By Lemma~\ref{scoreuniq} this image
is the new maximizer. Its values at rational points are unchanged.
Denote this eventual function on rational points by $\phi_\omega$.
When $\Delta=0$ the function will only occur multiplied by zero,
and we can take it to be the identity.

If the limiting directions at $s$ differ and both gaps are
positive, the two maximizing maps are distinct for all large $e$.
Applying Lemma~\ref{scoreuniq} at $a_e$ and changing the weights
of the second map to $a'_e$ gives
\[
 s(a_e)+s(a'_e)\le\|a_e-a'_e\|_1,\qquad
 \Delta(\omega)+\Delta(\omega')\le\|\omega-\omega'\|_1 .
\]
Thus the direction is locally constant on the positive set.
The convention on its complement makes it measurable.

For constant weight $\omega$ and $F(t)=t^{p^e}$ this gives
\[
 \lim_{e\to\infty}p^{-e}\sigma_{a_e}(F)=k\min(\omega,2-\omega)-2 .
\]
If this number is positive, it equals $\Delta$ and $\phi_\omega$
is the identity. The equality for $\Delta$ extends to the endpoints
by continuity. For instance, for $2/k\le\omega\le1$ the two numbers
\begin{equation}\label{rootscores}
 \frac{k\omega+\Delta}2=k\omega-1,\qquad
 \frac{k\omega-\Delta}2=1
\end{equation}
are the two weights arising in the residue comparison.
\subsection{Small weights and the exact gap at three nodes}
\sectionopening{In this subsection, we use the ramification bound \eqref{ramgap} to control small weights and compute the exact gap for three nodes.}

For a nonconstant map write $F=H^{p^j}$ with $H$ separable,
$\deg H=d_1$, and put $P_0=p^j$. At a fixed point the order
$r_v(F)$ is $P_0$ times the local degree of $H$.

Over the algebraic closure, Riemann--Hurwitz for the separable
map $H:\mathbf P^1\to\mathbf P^1$ gives~\cite[Tag~0C1B]{stacks}
\[
 \sum_x(e_x(H)-1)\le\deg R_H=2d_1-2,
\]
where $e_x(H)$ is the local degree and $R_H$ is the ramification
divisor. Indeed, in local parameters $t$ at $x$ and $u$ at $H(x)$,
$\operatorname{ord}_t(d(u\circ H)/dt)\ge e_x(H)-1$,
also in the case of wild ramification.
For a common integral weight $a$ we obtain
\begin{equation}\label{ramgap}
 \sigma_a(F)\le\min\{ka-2P_0d_1,\;2P_0(d_1+k-2)-ka\}
 \le P_0(k-2).
\end{equation}
For constant $F$ we have $\sigma_{a_e}(F)\le0$. If $0\le\omega\le2/k$,
then $ka_e\le2p^e$, so $\sigma_{a_e}(F)>0$ requires $j<e$. Hence
\begin{equation}\label{tinygap}
 0\le\Delta_{\mathcal N}(\omega)\le(k-2)/p .
\end{equation}

For three nodes one can determine the gap for every common
weight. We include the direction at the evaluation point used
for the initial weight function.

\begin{proposition}\label{exactthree}
For any three distinct rational nodes,
\begin{equation}\label{oddgap}
 \Delta_{\mathcal N}(\omega)
 =\sup_{\substack{i\in\Z\\ a\ge1\ {\rm odd}}}
          \big(p^i-3|\omega-a p^i|\big)_+
                    \qquad(\omega\ge0).
\end{equation}
For $\mathcal N=\{0,2,3\}$ and $p\ge7$, if the gap is
positive take a maximizing pair with $i$ largest. Then
\[
 \phi_\omega(6)=
 \begin{cases}
  6 & a\equiv1\pmod4,\\
  2 & a\equiv3\pmod4 .
 \end{cases}
\]
\end{proposition}
\begin{proof}
Write $\sigma_w$ for $\sigma_{(w,w,w)}$ with $w\ge0$ real.

For a nonconstant separable map $H$ of degree $d_1$,
order the three contacts $r_1\le r_2\le r_3$, including
zeros at nonfixed nodes. The function
\[
 \sigma_w(H)=2\sum_j\min(w,r_j)-3w-2d_1
\]
has successive slopes $3,1,-1,-3$, omitting intervals of
length zero. Thus its maximum occurs at $a=r_2$. If positive anywhere, the maximum is a
positive integer. By \eqref{ramgap},
\[
       1\le \min(3a-2d_1,2d_1+2-3a)\le1 .
\]
Both terms equal one. Hence $2d_1=3a-1$, $a$ is odd,
and all contacts are at least $a$. Their sum is at most
$2d_1+1=3a$ by the differential bound. Thus all equal $a$
and every other point is unramified. Consequently
\[
 \sigma_w(H)=1-3|w-a|,\qquad
 \sigma_w(H^{p^j})=p^j\sigma_{w/p^j}(H).
\]
This proves the upper bound in \eqref{oddgap}
by taking $w=2\lfloor p^e\omega/2\rfloor$, $i=j-e$,
and dividing by $p^e$. All the functions in the supremum
are $3$-Lipschitz.

Conversely, for every positive odd $a$ take two forms of
degree $(3a-1)/2$. There are $3a+1$ coefficients and at most
$3a$ linear conditions for the three contacts of order $a$.
Choose a nonzero solution over $\mathbb F_p$ and cancel the
common divisor. As in the proof of nonnegativity above, the
resulting map $F_a$ satisfies $\sigma_a(F_a)\ge1$. For fixed
$i$ and $e+i\ge0$,
\[
 \sigma_{a p^{e+i}}(F_a^{p^{e+i}})
       =p^{e+i}\sigma_a(F_a)\ge p^{e+i}.
\]
The Lipschitz estimate now gives the reverse bound.

If the gap is positive, only finitely many pairs attain
at least half its value, since $p^i$ is bounded below and
$(a-1/3)p^i<\omega$. For a maximizing pair, the powers of
$F_a$ just constructed have positive score for large $e$.
By Lemma~\ref{scoreuniq} they are the maximizing maps.
If $F_a=H^{p^j}$ with $j>0$ and $H$ separable, the preceding
calculation gives the same limiting gap at index $i+j$,
contrary to maximality of $i$. Thus $F_a$ is separable, and
its three contacts all equal $a$ by the formula for $\sigma_w(F_a)$.

For the stated nodes the involution
$\iota(t)=(4t-12)/(t-4)$ interchanges $0,3$ and fixes
precisely $2,6$. Conjugation preserves the score, so
$F_a$ commutes with $\iota$. In the geometric fibre of
$2$ every nonfixed orbit contributes even degree.
The point $2$ contributes $a$, and $6$ is unramified. Hence
\[
  \frac{3a-1}2\equiv a+\mathbf1_{F_a(6)=2}\pmod 2 .
\]
This proves the formula since powers of Frobenius fix
the rational values.
\end{proof}

For $a\ge3$, the positive part in \eqref{oddgap} is
at most $\omega/a$. Separating $a=1$ gives
\begin{equation}\label{threegap}
 \Delta_{\mathcal N}(\omega)
 \le\max\left\{\frac{\omega}3,\;
       \sup_{i\in\Z}\min(3\omega-2p^i,4p^i-3\omega)\right\}.
\end{equation}
For $p\ge7$, $\mathcal N=\{0,2,3\}$ we will use
\begin{equation}\label{twooutputs}
             \Delta>0\quad\Longrightarrow\quad
             \phi_\omega(6)\in\{2,6\}.
\end{equation}
This accounts for both output directions.

\subsection{Interpretation in the residue filtration}
\sectionopening{In this subsection, we explain how the extremal weights in \eqref{rootscores} determine the residue weight functions needed in Section~\ref{sharpcost}.}

We separate the geometric assertion linking the preceding extremum
to the metric space from the estimates of that extremum.
\begin{arithinput}[Residue interpolation in two directions]\label{twores}
Let $p\ge7$ be prime and let
$\mathcal N\subset\mathbb P^1(\mathbb F_p)$ have
$k\ge3$ elements.
Let $\gamma:[1,p)\to[0,\infty)$ be bounded
and measurable, and let $s\in\mathbb P^1(\mathbb F_p)$.
At every point we take the fibre of the generic filtration
after saturation in the original trivial bundle.
For independent uniforms $E,F$ modulo $p$, write $L_s=E+sF$,
$L_\infty=F$. Interpolate $\Gamma_p(\gamma,L_v)$ over the $k$
nodes $v\in\mathcal N$. For $u\in(1,p)$ set $\omega=\gamma(u)/u$,
\[
 A(u)=\frac{u}2(k\omega-\Delta_{\mathcal N}(\omega)),\qquad
 B_t(u)=u\Delta_{\mathcal N}(\omega)\mathbf1_{\phi_\omega(s)=t}.
\]
Write $d(u)=\phi_{\gamma(u)/u}(s)$, using $d(u)=s$
when the gap is zero. Let $(U_{ij})_{i\ne j}$ be any
measurable partition indexed by ordered pairs of distinct
rational directions, with $i=d(u)$ on
$U_{ij}$ wherever the gap is positive. The evaluation is
\[
 \mathop{\boxplus}_{i\ne j}
 \left(\Gamma_p((A+B_i)1_{U_{ij}},L_i)\boxplus
       \Gamma_p(A1_{U_{ij}},L_j)\right).
\]
At a prescribed node we use the same saturation in the original
trivial bundle. In a local chart at the node,
for an integral step its fibre is
$T_h(\bigcap_{\ell<h}\ker T_\ell)$ in the notation of
Lemma~\ref{nodeformula}, with the simultaneous Frobenius limit
of Proposition~\ref{realinterplimit} for real data.
With the same ordered bases on each piece, the squared
distance is the sum of the squared $L^2(\dd u/u)$
distances of the two coefficient functions.
\end{arithinput}
Under the hypotheses of Input~\ref{reprinput}, apply
\eqref{onecellout} first to simple ratios $\gamma/u$,
keeping the other cells as invariant backgrounds.
On a common refinement for two such ratios choose the two
extra directions as coordinates wherever they differ.
If they agree, complete the common direction to a basis.
By Lemma~\ref{celldistance} the squared distance is
\[
 \frac12\int_1^p\bigl(k^2(\gamma-\gamma')^2+
                   u^2 \Xi_s^2\bigr)\frac{\dd u}u,
 \qquad \Xi_s\le k|\gamma-\gamma'|/u.
\]
Here $\Xi_s$ is the absolute difference of the gaps for equal
directions and their sum otherwise. In particular, two distinct
directions with positive gaps cannot occur arbitrarily close to
a fixed ratio having positive gap. In each output the directional
summand vanishes wherever its own gap is zero.
Bounded simple approximation and
Proposition~\ref{intervar} give the stated evaluation.

For $0\le\gamma\le u$ the output at $s$ has distance at most
\[
 \frac{k}{p}\sqrt{\int_1^p u^2\,\frac{\dd u}u}
\]
from the pair of weights
$\max(k\gamma-u,k\gamma/2)$ and $\min(u,k\gamma/2)$
in directions $L_s,F$ at finite $s$. Indeed for
$\omega\ge2/k$ use \eqref{rootscores}. Otherwise the
comparison weights are both $k\gamma/2$, independently of
the basis of this plane. In a basis beginning with the
extra direction the two differences are
$\pm u\Delta_{\mathcal N}(\omega)/2$. By \eqref{tinygap}
their squared sum is at most $u^2(k-2)^2/(2p^2)$.
At $\gamma=0$ the gap vanishes since the score is
nonpositive for every map and zero for constant maps.

For $\gamma=f$ in Section~\ref{sharpcost}
the integral may be stopped at $2x$, so the distance is
$\le2Kx/p<1$. Replace $E$ by $E-rF$ to obtain precisely
the ideal weights $K V_s$ used there up to this error.
The remaining specialization and rounding assertions in
Input~\ref{shortheight} are separate.
\subsection{Extracting the initial function}
\sectionopening{In this subsection, we use the two possible directions in \eqref{twooutputs} to isolate the initial weight function in \eqref{tentbase}~(\S\ref{sharpcost}).}

\additionalresult
\begin{lemma}\label{initialtent}
Assume Input~\ref{twores}. Take $p\ge7$, $\mathcal N=\{0,2,3\}$,
$s=6$, and $\gamma=xU$ with
\[
  2\le x<p/2,\qquad 0\le U\le1,\qquad U|_{[x/2,2x]}=1 .
\]

By \eqref{twooutputs} we can use $L_6,L_2$ throughout. Write
$G_6=A+B_6$, $G_2=A+B_2$.
Then for $1<u<p$, $\xi=1/20$ and $\theta=x(2-\xi/2)$,
\begin{equation}\label{tentextract}
                (G_6(u)-\theta)_+=x\xi e_0(u/x).
\end{equation}
\end{lemma}
\begin{proof}
On $(x(1-\xi/4),x(1+\xi/2))$ we have $\omega=x/u$
and $2<3\omega<4$. The positive-score Frobenius map gives
$\phi_\omega(6)=6$ and
\[
 G_6(u)=\frac u2(3\omega+\min(3\omega-2,4-3\omega))
       =\min(3x-u,2u).
\]
Subtract $\theta$ to get \eqref{tentextract}. Everywhere else
\eqref{threegap} bounds $G_6$ by the maximum of $5x/3$ and
\[
             \sup_{i\in\Z}\min(3x-up^i,2up^i).
\]
For $i\le-1$, $up^i\le1$ and for $i\ge1$, $up^i\ge p$.
Both cases give at most $\theta$. The same holds for $i=0$
outside the indicated interval.
\end{proof}\endgroup

We specify the height transfers required to implement
this calculation. For the starting function we shall use
Proposition~\ref{iterationcost} directly, with parameters
different from those of part two of Input~\ref{elementarycost}.
The verification of its hypotheses for this choice is given
in Sections~\ref{sharpfinish} and~\ref{powercheck}. Take $13$ layers, one step, $e=1/8$,
$\lambda=8x$, $k'=\lceil S^{60}\rceil\ge16$,
$x\ge S^{121}$ as in Section~\ref{sharpfinish},
at a modulus $Q_2$ with
$\log Q_2=O(\ell)$, $Q_2\ge b_2^6\lceil S^{20}\rceil S^{20}$,
large enough for all $13$ layers. Use the estimate
$O(x\ell^{c_3})$ and $O(1/S)$ for a fixed exponent $c_3$.
The output has only its first layer nonzero, equal to
\[
 g_0(u)=\tfrac12\left(\tfrac12
       \big(2\min(1,k'u/(8x))-1-u/(4x)\big)_+-\tfrac18\right)_+ .
\]
Indeed the initial array is zero, so in
Section~\ref{liftcalc} only $A_0$ can be positive and
the first average is $A_0/2$. Here
$t=8x/k'\ge4 S^{61}$ and $13\ge2\cdot4+3$.
For $x/2\le u\le2x$ the inner positive part is at least $1/2$,
so $g_0\ge1/16$. Hence $U=\min(16g_0,1)$ has the required
properties.

\begin{arithinput}[Transfer for the three nodes]\label{threeway}
Starting with the preceding estimate at $Q_2$, retain the
first digit, multiply by $16$, truncate at one and lower
the modulus to $Q_1=b_2^6\lceil S^{20}\rceil$.
For $v=0,2,3$ use the corresponding changes of variable
$[X+vY']_{Q_1}$ on a common product. Interpolate integral
roundings of $x$ times the resulting approximant to $U$,
evaluate at $6$, center and divide by $x$. Retain the
component $G_6/x$ on $[X+6Y']_{Q_1}$. We require at this
normalized output, including the initial estimate,
height $O_L(x\ell^{c_4})$ and average error
$O_L(\ell^{c_4}/S)$ for some fixed $c_4$.
The excess above $2-\xi/2$ is to be retained on an input
of modulus $b_2^6$ by the unequal-modulus construction
of Section~\ref{proveoperations}, with additional height
$O_L(S^{30})$ and average error $O_L(1/S)$.
In each case the approximant and its error majorant
are chosen before varying the admissible residues.
\end{arithinput}
Here $X$ is uniform modulo $Q_1$ and $Y'$ is an independent shorter
uniform, of modulus $\lceil4\max_{p'}p'S^{20}\rceil$. In the
residue calculation $(E,F)\mapsto(E+6F,E+2F)$ has determinant
$-4$, invertible at every auxiliary prime. In integral coordinates
the change $X\mapsto X+6Y'$ modulo $Q_1$ preserves uniformity
conditional on $Y'$. Its probability of wrapping in some coordinate
is at most $6d\lceil4\max_{p'}p'S^{20}\rceil/Q_1$.
The metric and height transfers are the additional hypotheses here.
By Lemma~\ref{initialtent}, keeping the excess of $G_6/x$ over
$2-\xi/2$ yields $\xi e_0(u/x)$. Scaling by $1/\xi=20$ proves
\eqref{tentbase} under Input~\ref{threeway} and the one-step
estimate just specified.
\section{A height inequality for evaluation}\label{evaluation}
\sectionopening{The estimate of $\|T_r\|$ alone gives a term
$(e-1)\rho_e\log r$ at degree $e-1$. Lemma~\ref{gainindexlemma}
subtracts the contribution of the integral image.
In Proposition~\ref{saturatedevaluationheight} the remaining
coefficient is bounded by the defect of the saturated family.}

\subsection{Normalization and the lattice rules}
\sectionopening{In this subsection, we normalize the global height and the local lengths of Section~\ref{lifts} so that multiplication by $r$ contributes $\log r$ per unit of rank.}

For a subobject $V$ put $h(V)=-\deg_L(V)$. For a finite-dimensional
model take the Arakelov height of a subspace with standard Euclidean
norms at infinity, divided by the dimension of one coefficient space.
Equivalently take the logarithmic covolume of the saturated lattice,
subtract the rank times the logarithmic covolume of $\mathcal O_L$
in the same convention, then divide by the field degree and the
coefficient dimension. For an integral filtration $z$ with all weights in $[-R,R]$, $R\in\Z_{\ge0}$
we have
\[
 H(z)=\sum_{\nu=1-R}^{R}h(z(\nu)).
\]
For any finite step filtration we use
\(H(z)=\int_{\R} h(z(t))\,\dd t\).
The sum above is this integral for integral steps.
Centering translates the integrand, which vanishes on both
exterior intervals, and so preserves \(H\).

For an integral scalar matrix $T$ on a subobject $V$ write
$\ell_{\mathfrak p}(T,V)$ for the normalized local length of
$(TV)^\circ/T(V^\circ)$, where the circle denotes the integral
lattice in the indicated space at $\mathfrak p$. Put
\[
 \mathcal L(T,V)=\sum_{\mathfrak p}
        \frac{\log N\mathfrak p}{[L:\Q]}\ell_{\mathfrak p}(T,V).
\]
Use the length rules of Section~\ref{lifts} with uniformizers
at all primes. In particular the length lost on multiplication
by an integer $n>0$ on a saturated quotient of rank $c$ is
$c\,\operatorname{ord}_{\mathfrak p}n$. Its weighted sum is
$c\log n$, including ramification.

We use the following degree rule for $U=V\cap\ker T$ and
$M\ge1$ bounding the archimedean operator norms:
\begin{equation}\label{degmap}
 h(U)+h(TV)+\mathcal L(T,V)
 \le h(V)+\operatorname{rk}(TV)\log M .
\end{equation}
We also use additivity on orthogonal products, nonnegativity and
the lower bound
\begin{equation}\label{lowexp}
 h(TV)\ge h(V)+\operatorname{rk}(V)\log m_0
\end{equation}
if $T$ is injective with integral left inverse and expands lengths
by at least $m_0>0$ at each archimedean place.

For ordinary vector spaces project $V^\circ$ orthogonally off
$U$ at infinity, factoring the covolume of $V^\circ$ by that of
$U^\circ$. Applying $T$ on the quotient multiplies the volume
by the product of the nonzero singular values of its restriction.
Saturating the image then divides the covolume by the index.

This proves \eqref{degmap}. In the injective case with integral
left inverse the index is one, giving \eqref{lowexp}.
Nonnegativity follows by choosing a coordinate projection of full rank on the subspace, which has norm at most one and integral image of full rank.

For continuous ranks we use these rules with
error $O_L(n\log(2dn))$ for matrices on at most $n$ coefficient
copies. Equation~\eqref{commoncut} and
Lemma~\ref{archexpansion} supply these versions. Such errors
will be absorbed below.

In the word model all input steps in these height estimates
are words. For an integral matrix on $a$ source and $c$ target
copies use $n=a+c$ in \eqref{commoncut}. The lower expansion
in Lemma~\ref{archexpansion} is on the full coefficient space.
In our applications a left inverse integral at each finite
place makes the local image index of this multiplication zero.
No such assumption is made for the evaluation map.

\subsection{Change of index on relaxing a condition}
\sectionopening{In this subsection, we relax the Taylor conditions in \eqref{polypres}~(\S\ref{poly}) one factor at a time and estimate the resulting index in the evaluation lattice.}

Use $K$ nodes $-j$, $0\le j<K$, with common range $R$ and set
$R'=KR$. Use $W_e$ from \eqref{polypres} with $R'$ in place of
the sum of the ranges. Write $d_e=\operatorname{rk}W_e$,
$\rho_e=d_e-d_{e-1}$, and let $\mathcal A$ be the saturated family
generated by $W_e$, for a fixed $1\le e\le2R'$.

\begin{lemma}\label{gainindexlemma}
Let $K,R\ge1$ be integers and let the $K$ integral filtrations
at $-j$, $0\le j<K$, have range in $[-R,R]$ and steps in
the domain of the local length rules above. Fix $1\le e\le 2KR$
and let $\mathcal A$ be the saturated family generated by $W_e$.
For every integer $r\ge1$, evaluation $T_r$ satisfies
\begin{equation}\label{indexgain}
 \mathcal L(T_r,W_e)\ge
          (\operatorname{rk}\mathcal A_e-d_e)\log r .
\end{equation}
\end{lemma}
\begin{proof}
The coefficient on the right is nonnegative because
$W_e\subset\mathcal A_e$.

For every divisor $P$ of $P_*=\prod_{j=0}^{K-1}(X+j)^{2R}$,
chosen monic, let
\[
 V_s(P)=\{f\in\mathcal A_s: P f\in W_{s+\deg P}\}.
\]
We check that these spaces are admissible for the
arithmetic comparison. Write $M_m$ for the image of
all degree $m-e$ homogeneous multiples of $W_e$
with independent coefficients in $W_e$. Then
\begin{equation}\label{finitepieces}
 \mathcal A_s=P_*^{-1}M_{s+2R'},\qquad
 V_s(P)=P_*^{-1}M_{s+2R'}\cap P^{-1}W_{s+\deg P}
                  \qquad(s\ge1).
\end{equation}

Here the inverse images are for multiplication on
coefficient lists. Indeed $s+2R'\ge e$, so
Section~\ref{maxfamily} gives
\[
 \mathcal A_{s+2R'}\cap W_{s+2R'}=M_{s+2R'}.
\]
Multiplication by $P_*$ preserves the family and
imposes every required Taylor zero, giving one
inclusion. The other follows by saturation, dividing
successively by the linear factors of $P_*$. The
length-zero spaces are zero. In particular all the
intermediate objects use only finite sums, images,
inverse images and intersections on the original
steps. This avoids assigning a height to an arbitrary
rank limit or assuming continuity of height under
saturation.

At $s=e$, the spaces increase from $W_e$ to $\mathcal A_e$
as the factors are inserted one by one. The image of $W_e$
at $r$ has rank $\rho_e$. By Section~\ref{maxfamily} the rank
parameter of $\mathcal A$ is $\rho_e$, so
Lemma~\ref{saturation} bounds the rank of the image of
$\mathcal A_e$ at $r$ by $\rho_e$. The two nested images are
therefore equal, as are all the intermediate images.

In fact the defect is attained at length $e$. Write
$b_m=\operatorname{rk}\mathcal A_m$. By division at $r$,
\[
 b_e-b_{e-1}=\operatorname{rk}T_r\mathcal A_e=\rho_e .
\]
The increments are nondecreasing with supremum $\rho_e$.
Consequently
\[
 b_m=b_e+(m-e)\rho_e\quad(m\ge e),\qquad
 D(\mathcal A)=e\rho_e-b_e .
\]
Thus the index required in \eqref{indexgain} has
coefficient $b_e-d_e=e\rho_e-d_e-D(\mathcal A)$.

If
$P'=(X+j)P$, put $V=V_e(P)$ and $V'=V_e(P')$. Then
\[
 V'\cap\ker T_r=(X-r)V_{e-1}(P'),\quad
 V_{e-1}(P')\subset V',\quad
 (X+j)V_{e-1}(P')\subset V .
\]
These statements follow by division at the nonnode $r$, inclusion
in the next degree, and the defining condition for $P'$.

Let $D_r$ take the quotient in division by $X-r$,
and $J$ append a zero leading coefficient. Both maps
are integral. On the kernel of evaluation the identity
map equals $((X+j)-(r+j)J)D_r$, with $X+j$ denoting
the multiplication matrix. By the pure image inclusion
the quotient of a vector in the integral kernel belongs
to $V_{e-1}(P')^\circ$. Its two images under $X+j$
and $J$ lie in $V^\circ$ and $(V')^\circ$ respectively.

This uses the kernel in the pure lattice, obtained by
intersecting the rational kernel with the ambient
lattice. Thus locally at every $\mathfrak p$,
\[
 (V')^\circ\cap\ker T_r
 \subset V^\circ+(r+j)(V')^\circ
\]
by $X-r=(X+j)-(r+j)$. Apply the length identity
\eqref{closedexact} of Lemma~\ref{closedlength} to $T_r$ on
$(V')^\circ$ with denominator
$V^\circ+((V')^\circ\cap\ker T_r)$. Its kernel term vanishes
and the image of the denominator is $T_r(V^\circ)$. Thus
\begin{align*}
 \ell\big(T_r((V')^\circ)/T_r(V^\circ)\big)
 &=\ell\left((V')^\circ/
   \big(V^\circ+((V')^\circ\cap\ker T_r)\big)\right)\\
 &\ge\operatorname{ord}_{\mathfrak p}(r+j)
           (\operatorname{rk}V'-\operatorname{rk}V).
\end{align*}
Indeed the larger denominator $V^\circ+(r+j)(V')^\circ$
leaves length
$\operatorname{ord}_{\mathfrak p}(r+j)
(\operatorname{rk}V'-\operatorname{rk}V)$ by the
scalar length rule on the two pure objects. Their
intersection satisfies
$V^\circ\cap(r+j)(V')^\circ=(r+j)V^\circ$
by purity. After summation over $\mathfrak p$ the
factor is $\log(r+j)\ge\log r$.
All these images are contained in the same pure lattice
$(T_rW_e)^\circ$. Additivity along their increasing chain gives
\begin{align*}
 \mathcal L(T_r,W_e)
 &=\mathcal L(T_r,\mathcal A_e)
   +\sum_{P\to P'}\sum_{\mathfrak p}
    \frac{\log N\mathfrak p}{[L:\Q]}\,
    \ell\big(T_r((V')^\circ)/T_r(V^\circ)\big)\\
 &\ge \mathcal L(T_r,\mathcal A_e)
    +(\operatorname{rk}\mathcal A_e-d_e)\log r .
\end{align*}
Dropping the nonnegative first term proves \eqref{indexgain}.
\end{proof}

\subsection{Summing the degree differences}
\sectionopening{In this subsection, we combine Lemma~\ref{gainindexlemma} with \eqref{degmap} and sum over the polynomial degrees to prove \eqref{evheight}~(\S\ref{sharpcost}).}

\additionalresult
\begin{proposition}\label{saturatedevaluationheight}
Assume the height and lattice rules above. Let the $z_j$ be
integral filtrations of common positive integral range bound $R$
at the $K$ nodes $-j$, $0\le j<K$. For integral $r\ge1$
their interpolant satisfies \eqref{evheight}.
\end{proposition}
\begin{proof}
The kernel of $T_r$ on $W_e$ is $(X-r)W_{e-1}$. Multiplication
by $X-r$ has an integral left inverse on coefficient vectors
by monic division. It expands norms by at least $r-1$ for $r\ge2$
by the reverse triangle inequality. For $r=1$ its left inverse
on vectors of length $e$ has norm at most $e$, by the formula in
partial sums. We may use $m_0=r/(2e)$ in either case.
Also $\|T_r\|\le\sqrt e\,r^{e-1}$.

By \eqref{degmap}, \eqref{lowexp} and Lemma~\ref{gainindexlemma},
\begin{align*}
 h(T_rW_e)&\le h(W_e)-h(W_{e-1})
   +\big((e-1)\rho_e-d_{e-1}
     -(\operatorname{rk}\mathcal A_e-d_e)\big)\log r
      +O_L(e\log(2de))\\
 &\le h(W_e)-h(W_{e-1})
      +D(\mathcal A)\log r+O_L(e\log(2de)).
\end{align*}
Indeed the coefficient on the first line is
$e\rho_e-\operatorname{rk}\mathcal A_e=D(\mathcal A)$
by the constant increments in the proof of Lemma~\ref{gainindexlemma}.

For $R'-e<b\le R'-e+1$ the step $Y_r(b)$ is $T_rW_e$
and the corresponding defect is $D(\mathcal A^{(e)})$,
where $\mathcal A^{(e)}$ is generated by $W_e$.
Outside these $2R'$ unit intervals both the step height
and the defect vanish. Thus $\sum_e D(\mathcal A^{(e)})=D$.

Summing for $1\le e\le2R'$ gives
\begin{equation}\label{sumheight}
 H(Y_r)\le h(W_{2R'})+D\log r+O_L((R')^2\log(4dR')),
\end{equation}
where $D$ is the integrated defect of this interpolation.
In particular the coefficient of $\log r$ is controlled by the
saturated family, even when $W_e$ itself has extra common factors.

To bound the remaining height let $M$ be the Taylor matrix
from $2R'$ coefficients to the $K$ lists of $2R$ local coefficients.
Write $C=\prod_{j,\nu}z_j(\nu)$ with $1-R\le\nu\le R$.
Then $W_{2R'}=M^{-1}C$. On the product of the whole coefficient
space with $C$ use the integral map
\[
                    (f,c)\longmapsto Mf-c .
\]
Its kernel projects to $W_{2R'}$ by a coordinate projection of norm
one. The matrix entries of $M$ are binomial coefficients times
powers of the nodes.

Thus $\log(1+\|M\|)\ll R'\log(2KR')$.
Applying \eqref{degmap} first to the displayed map and then to the
projection gives
\[
 h(W_{2R'})\le h(C)+O_L((R')^2\log(4dKR'))
       =\sum_j H(z_j)+O_L((R')^2\log(4dKR')).
\]
Finally \eqref{interenergy} and Lemma~\ref{jetintersection} show
\[
 D=\sum_j I_{-j}(z_j)-|Y_r|^2
   \le\sum_j(z_j,Y_{-j}^{\rm mod})_0-|Y_r|^2 ,
\]
where the evaluation at a node is the evaluation of the saturated
family.

Since $R'=KR$, these bounds imply \eqref{evheight}.
\end{proof}\endgroup
The same argument for three nodes $0,2,3$ at $r=6$ gives
$\log|6-j|$ in the local index calculation. In this bounded case
one may simply omit the index correction and bound
$\sum_{e\le2R'}(e-1)\rho_e\log 6$ by $O((R')^2)$.

\subsection{Rank losses and the same degree rule}
\sectionopening{In this subsection, we apply \eqref{degmap} to the Taylor constraints to bound the total rank loss required in Input~\ref{matrixheight}.}

For each list, including an augmented list, let
\(R'=\sum_i R_i\ge1\) be its total range and take
\(1\le e\le 2R'\), as in Input~\ref{matrixheight}.
Use the rectangular Taylor matrix \(M_e\) on \(e\)
coefficients and the product \(C\) of the prescribed
steps, allowing distinct ranges and integral nodes.
For larger \(e\) and pairwise distinct reductions the
rank loss vanishes by simultaneous Taylor interpolation
over both fields and equality of the target step ranks.
Indeed, in degree $e-1$ the kernel of the unrestricted
Taylor map consists of the multiples of
$\prod_i l_i^{2R_i}$, where $l_i$ vanishes at the
$i$th point. Its dimension is $(e-2R')_+$ by
coprimality, also after reduction at the places in
question. This uses Taylor coefficients and includes
the reversed coefficients at infinity. Thus the map
is onto for $e\ge2R'$, and adjoining the prescribed
steps as extra source factors leaves its image full.
If $R'=0$ the target is zero.

If
\[
  \mathcal T_e(f,c)=M_e f-c,\qquad V=\{\text{all }f\}\times C,
\]
the rank lost by this map is $\Delta_e(P)$. At the chosen
$\mathfrak P\mid P$ its local length is at least $\Delta_e(P)$.
At a chosen split place let $P_{\mathfrak P}$ denote the pure lift
on this component and put
\[
 A=\mathcal T_e P_{\mathfrak P}(V),\qquad B=P_{\mathfrak P}(\mathcal T_e V).
\]
The kernel over the field is the graph over $W_e$,
and that of the reduced constraints is the graph over
$W_e^P$. The reduction of the first kernel need only
be contained in the second. The source ranks agree,
and the image of $P_{\mathfrak P}(V)/\pi P_{\mathfrak P}(V)$ in $B/\pi B$ is
$(A+\pi B)/\pi B$. Thus Proposition~\ref{ramifiedlayer} gives
\[
 \Delta_e(P)=r_*(B/(A+\pi B))\le r_*(B/A).
\]
We sum over primes with distinct reduced nodes.
The same calculation applies to the extra condition
at infinity by reversing the coefficient order.

Thus for $R'$ the sum of
the ranges, the degree rule yields
\[
 \sum_{P\in\mathcal S}\Delta_e(P)\log P
 \le d\left\{\sum_j H(z_j)+
      O_L\big(R'\log(2dR')+R'\log(1+\|M_e\|_{\max})\big)\right\}.
\]
Here the norm is the maximum of the archimedean operator norms.
For entries with all conjugates of the nodes bounded by $A_0$
we have $\log(1+\|M_e\|_{\max})\ll R'\log(2R'(1+A_0))$.

The same argument applies with an extra integral test at an
integral point or at infinity, using reversed coefficients there.
For evaluation away from the nodes, applying \eqref{degmap} to
$T_r$ directly on $W_e$ gives a polynomial height bound by the
same kernel and projection argument for $h(W_e)$. These conclusions
give the bounds in Input~\ref{matrixheight} for the integral data
of polynomial size, under the lattice rules above. They do not
supply the approximating data themselves.

\subsection{Uniformity in the evaluation point}
\sectionopening{In this subsection, we bound the coefficient heights and the losses in Lemma~\ref{spec} uniformly over evaluation points away from the reduced nodes.}

We give the estimates for finite integral nodes.
Let $R\ge1$ be the total range, $H\ge1$
a bound on the houses of the nodes, and put
\[
 B=\sum_i H(z_i)+C_L R^2\log(2H(R+1)).
\]
By the rectangular constraint argument, for every $1\le e\le2R$,
\begin{equation}\label{uniformW}
 h(W_e)+\sum_{\iota}\omega_\iota\Delta_e(\iota)\le B
\end{equation}
over embeddings with distinct reduced nodes.
Indeed, for $V=\top^{\oplus e}\times C$ we have
\[
 h_L(V)=\sum_i\sum_{j=0}^{2R_i-1}h_L(z_i(R_i-j))
       =\sum_i H(z_i).
\]
In $\mathcal T_e$ the coefficient of $X^m$ in the
$j$th Taylor condition is $\binom mj a_i^{m-j}$ for
$j\le m$ and zero otherwise. At infinity use the ordered coordinates $(Y,X)$. For $0\le j<e$
the entry is $\mathbf1_{m=e-1-j}$, multiplied by $(-1)^{e-1-j}$
if the second coordinate is $-X$. For $j\ge e$ the entire
Taylor functional is zero. The sign is a unit and preserves
the prescribed subobject. Thus the entries have house at most
$(2H)^{2R}$, the image rank is at most $2R$, and the
sum of the source and target dimensions is $e+4R\le6R$.
For $G_e=V\cap\ker\mathcal T_e$, \eqref{commoncut} gives
\[
 h_L(G_e)+\mathcal L_L(\mathcal T_e,V)
 \le \sum_i H(z_i)+4R^2\log(2H)+O_L(R\log(2dR)).
\]
Projection of $G_e$ onto $W_e$ adds at most
$O_L(R\log(2dR))$ by the same inequality.
By Proposition~\ref{ramifiedlayer} and rank-nullity,
\[
 0\le\Delta_e(\iota)\le\ell_{\mathfrak p}(\mathcal T_e,V)
 \qquad(\iota\text{ above }\mathfrak p).
\]
Summing over the embeddings above each place gives the
weight $(\log N\mathfrak p)/d$. This proves \eqref{uniformW}.
Thus $E_\iota=\sum_e\Delta_e(\iota)$ satisfies
$\sum_\iota\omega_\iota E_\iota\le2RB$, and the two estimates
of Lemma~\ref{spec} use this one error simultaneously at
every point remaining off the nodes.

For $s\in\mathcal O_L$ off the nodes, or a primitive pair
$(a,b)\in\Z^2$ off the nodes, let $M$ be respectively the
maximum of one and the house of $s$, or $\max(|a|,|b|)$.
Then
\begin{equation}\label{ordinaryevalcost}
 H(Y_x)\le \sum_i H(z_i)+O_L(R^2\log(2HM(R+1))).
\end{equation}
In fact the evaluation coefficient vector in length $e$ has entries of
house at most $M^{e-1}$. Its kernel on $W_e$ is $A W_{e-1}$
where $A$ multiplies by $bX-aY$, taking $(a,b)=(s,1)$
in the first case.

We show that for $l=e-1>0$ and any word
$V$ in $l$ coefficients,
\begin{equation}\label{leftinverseheight}
 h(A V)\ge h(V)-O_L(e\log(2de)).
\end{equation}
At each finite place at least one coefficient is a unit,
so division from that end preserves integrality and
$(AV)^\circ=A V^\circ$. At an infinite place $\sigma$
choose the end with larger absolute coefficient. If
$|\sigma a|\ge|\sigma b|$ a left inverse is
\[
 (D_\sigma y)_j=-\sum_{i=0}^j
 \frac{(\sigma b)^{j-i}}{(\sigma a)^{j-i+1}}y_i,
 \qquad 0\le j<l.
\]
Otherwise solve from the other end. Every entry has
absolute value at most one. These inverses can be
chosen compatibly with complex conjugation.

To obtain one matrix over $L$, fix any left inverse $D_0$
over $L$. All solutions of $DA=I$ are
$D_0+Z(I-AD_0)$ with $Z$ arbitrary. Approximate the tuple
$(D_\sigma)_\sigma$ by the embeddings of $Z$ entrywise
in the archimedean product, using rational coefficients
in an integral basis. By continuity we can arrange that
$D=D_0+Z(I-AD_0)$ has entries of house at most two.
For an integer $t>0$ clearing denominators, $C=tD$ satisfies
\[
 CA=tI,\qquad
 \mathcal L_L(C,AV)=\operatorname{rk}(V)\log t .
\]

Apply \eqref{commoncut} to $C$ on $AV$ with entry bound $2t$.
The terms in $\log t$ cancel exactly, proving
\eqref{leftinverseheight} independently of the precision
used in the approximation. The zero domain is immediate.
Now apply \eqref{commoncut} to evaluation, dropping the
nonnegative length. Its image has rank at most one, so
\[
 h(\operatorname{ev}_x W_e)
 \le h(W_e)-h(W_{e-1})+(e-1)\log M+O_L(e\log(2de)).
\]
Sum in $e$ and apply \eqref{uniformW} at $2R$.
This proves \eqref{ordinaryevalcost} also at infinity.

\section{The residue formulas from a single varying digit}\label{varydigit}
\sectionopening{The upper estimate \eqref{upperdigits}
uses the scalar gap of Section~\ref{gap} on each digit.
For the reverse inequality we construct a family attaining
that estimate and test it against one extra observation.
This reduces Input~\ref{resinterp} to rules for a single
varying digit and independent extensions.}

Throughout we use the data of \eqref{ressize} and
\eqref{redistribution}, with $p=P\ge7$ and $3\le K\le p+1$.
The inactive term $y$ is the sum over the remaining coordinates
of the same jointly uniform tuple. For the additional test
we require $s\notin\mathcal N$, so $K\le p$.
We use $p$ for the auxiliary prime, $K$ for the number of nodes,
$\epsilon=1/K$, and $a_i,c_i$ for the two active weight functions in
layer $i$, starting at $i=0$. Write
\[
 d_i=a_i-c_i,\qquad a_i\ge c_i\ge a_{i+1},\qquad
 d_i\in\{0\}\cup[2\epsilon u,u],\qquad
 h_i=u\mathbf1_{d_i>0}.
\]
Thus $h_i$ here denotes the unscaled transfer on the support of
the difference.

Let $L_v=E+\tilde v F$, $L'_v=F$ for independent
uniforms $E,F$ modulo $p^n$. At infinity use $F,E$.
Write $Z_v(a,c)$ for the point on this pair of coordinates.
Use $y$ for all the other terms, common to the nodes and independent
of the active pair. Set
\[
 A_i=Ka_i-h_i,\qquad C_i=Kc_i+h_i,\qquad G_i=A_i-C_i.
\]
Both $A,C$ decrease and interlace since
$A_i\ge C_i\ge Ka_{i+1}\ge A_{i+1}$.
Our data are $z_v=Z_v(a,c)\boxplus y$ for $v\in\mathcal N$.
Write $\mathcal Y$ for the family interpolating them. Put
$\langle f,g\rangle=\int_1^p fg\dd u/u$ in a single layer,
adding over layers when the arguments are arrays.

\subsection{The upper estimate by removing carries}
\sectionopening{In this subsection, we remove the carries between digits and apply Input~\ref{twores} to bound the squared norm of the interpolant.}

\additionalresult
\begin{lemma}\label{gradednormupper}
Assume Input~\ref{twores} for the $K\ge3$ distinct nodes
of \(\mathcal N\). Assume the ordinary grading comparison
of Section~\ref{evalgrade}. More precisely, suppose the
squared interpolation norm is bounded above by that for
the digit pairs \((E_i+vF_i,F_i)\) at finite \(v\), and
\((F_i,E_i)\) at infinity, with weights \(a_i,c_i\) and
with the same independent term \(y\).
The digit pairs here record ordinary addition after
removing the common initial blocks.
Assume that interpolation on these independent pairs
splits orthogonally and that adding \(c_i\) in both
directions at every node adds \(Kc_i\) to both output
weights. Then
\begin{equation}\label{upperdigits}
 \|\mathcal Y\|^2\le
 \frac12\sum_i\int_1^p
     \left(K^2(a_i+c_i)^2+G_i^2\right)\frac{\dd u}u+K^2|y|^2
 =\langle A,A\rangle+\langle C,C\rangle+K^2|y|^2 .
\end{equation}
\end{lemma}
\begin{proof}
For finite $v$ the $i$th digit of $L_v$ has the form
\[
 E_i+vF_i+\chi_i(E_0,F_0,\dots,E_{i-1},F_{i-1})\pmod p.
\]
Use the same grading $B_n(E)\boxplus B_n(F)$ at
every node. Each change of basis preserves the pair
of initial blocks up to a bijection. If $M$ bounds
all entries of the arrays, take $b_i=t(n-1-i)$,
$t\ge M$, in \eqref{weightedcarry}. Thus after the
common translation the digit expressions agree with
the expressions without the carries. The independent
term $y$ is unchanged by the product calculation
following \eqref{weightedcarry}. At each coefficient
count the weak image of the constrained space lies
in the constrained space of the graded inputs.
This gives the upper comparison of second moments
in Section~\ref{planelimits} without invoking
\eqref{gradecontact}. The digit pairs $(E_i,F_i)$ are independent
by the bijection between residues and their base-$p$ digits.
At infinity we interchange the two coordinates.

Apply Input~\ref{twores} with $\gamma=d_i$ and add $Kc_i$
to both weights. Their sum is $Kd_i+2Kc_i=K(a_i+c_i)$.
When $d_i>0$ we have $2/K\le d_i/u\le1$, so
\eqref{rootscores} gives their difference
$u\Delta_{\mathcal N}(d_i/u)=Kd_i-2u=G_i$.
When $d_i=0$ the zero weights give score $-2\deg F$ for
each map $F$, with maximum zero on the constant maps.
Thus $\Delta_{\mathcal N}(0)=0$ and the difference is again $G_i$.
The sum of their squares is therefore
\[
 \tfrac12\big(K^2(a_i+c_i)^2+G_i^2\big)=A_i^2+C_i^2 .
\]
Integrate, sum over the digits and add the independent
contribution $K^2|y|^2$. This gives \eqref{upperdigits}
with coefficient one, as required for the reverse comparison.
\end{proof}\endgroup

\subsection{Admissible families for the reverse estimate}
\sectionopening{In this subsection, we construct test families supported on a single varying digit and apply Lemma~\ref{crossfamily} to obtain a lower bound.}

For a measurable $U\subset(1,p)$ put $w_U=u1_U$,
$\ell_U=\int_U\dd u$ and $\kappa_U=\int_U u\dd u$.
For $0\le m<n$ let $b_v$ be the point whose first $m$ layers are
$(w_U,w_U)$, layer $m$ is $(w_U,0)$, and subsequent layers are
zero, on coordinates $L_v,L'_v$. Set
\[
 \mathcal J_{m,U}=K^{-1}\operatorname{Interp}_{v\in\mathcal N}(b_v).
\]
Here and subsequently this notation denotes a family. Use
$\underline x$ for the constant family with value $x$.
For later reference we list the properties of these objects
needed below. We write $J=\mathcal J_{m,U}$ within a single
calculation.

\begin{arithinput}[One varying digit]\label{unitdigit}
Let $p\ge7$ be prime, $n\ge1$, and let
$\mathcal N\subseteq\mathbb P^1(\mathbb F_p)$ consist of
$3\le K\le p+1$ distinct points. In the following evaluation
statements $s$ ranges over $\mathbb P^1(\mathbb F_p)$,
including the prescribed points. Let $E,F$ be jointly uniform
on $(\Z/p^n\Z)^2$. Use bounded nonnegative measurable arrays
on $(1,p)$, decreasing in the digit index and extended by zero
at $n$. We use Lemma~\ref{crossfamily} for real tests as in
Proposition~\ref{realinterplimit}.
\begin{enumerate}
\item For a fixed pair of lifted coordinates, weight functions add in their
common flat, with the inner product $\langle\, ,\,\rangle$
summed over the two directions. A common pair of identical arrays
is invariant under the indicated changes of coordinates.
With interlacing, $Z_v$ is independent of the choice of lift.

For two distinct directions $v,w$ require the pairing
of ordered pairs of arrays $a\ge c$, $b\ge e$ to be
$\langle a,e\rangle+\langle c,b\rangle$.
Independent variables give orthogonal terms.
\item The evaluation $J_s$ at any $s$ has the same layers as $b_s$
except for $( (1-\epsilon)w_U,\epsilon w_U)$ at $m$.
For sums of nonnegative multiples of these families over different
layers and disjoint cells, with a common equal array on both
directions and an independent constant term, evaluation gives
the sum of the corresponding weight functions. Use this rule for the
combinations below.
\item The functional $\mathcal L_z$ is positively homogeneous and
superadditive on the indicated sums of families.

For constant
families,
\[
 \mathcal L_z(\underline x)=\sum_v(x,z_v)_0.
\]
At a fixed family $J$, $I_v(J;\cdot)$ is concave on radial
segments from zero and satisfies
\begin{equation}\label{shiftjetinput}
 I_v(J;b\boxplus r)\ge I_v(J;b)+[J,\underline r].
\end{equation}
Use these inequalities for the decompositions below.
\end{enumerate}
\end{arithinput}
The evaluation in part two is the special case of a single
unbalanced digit of size $u$. Reducing the calculation to the
top digit after fixing the two initial segments leaves the gap $K-2$
at weight one. Justifying that reduction inside the filtered space
is part of this input. A norm upper bound alone would not give
the evaluation formula.
\begin{lemma}\label{lowerunit}
Suppose $d_m=\theta u$ on $U$ with $2\epsilon\le\theta\le1$.
Under Input~\ref{unitdigit},
\[
 \mathcal L_z(J)\ge
 \sum_{i<m}\langle A_i+C_i,w_U\rangle+
           \langle (1-\epsilon)A_m+\epsilon C_m,w_U\rangle .
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{crossfamily} applied with a constant family,
\begin{equation}\label{constantjet}
 [J,\underline r]\ge K^{-1}\sum_{w\in\mathcal N}(r,b_w)_0.
\end{equation}
Also
\[
 \|J\|^2=(2m+1-2\epsilon+2\epsilon^2)\kappa_U,\qquad
 I_v(J;b_v)\le(J_v,b_v)_0=(2m+1-\epsilon)\kappa_U .
\]

The interpolation equality for $KJ$ gives
$\sum_v I_v(J;b_v)-D_J=K\|J\|^2$. By radial concavity,
\begin{align*}
 \sum_v I_v(J;\theta b_v)-D_J
 &\ge K\|J\|^2-(1-\theta)K(2m+1-\epsilon)\kappa_U\\
 &=\big(K\theta(2m+1-\epsilon)-(1-2\epsilon)\big)\kappa_U .
\end{align*}
At node $v$ remove $\theta b_v$ from $Z_v(a,c)$, leaving
$R_v=Z_v(a',c')$. Both residual weight functions are decreasing and
nonnegative, since the changed last layer on the first coordinate
equals $c_m$, and $c_{m-1}-\theta u\ge c_m$ on $U$ when $m>0$.

For each $w$,
\[
 (R_v,b_w)_0=
 \sum_{i<m}\langle a_i+c_i-2\theta w_U,w_U\rangle+
          \langle c_m,w_U\rangle .
\]
For $w=v$ the last contribution is $\langle a'_m,w_U\rangle$,
and for $w\ne v$ the mixed pairing gives
$\langle c'_m,w_U\rangle$. They coincide since $a'_m=c'_m$
on $U$. All earlier layers contribute their sum in both cases.
The independent $y$ has zero pairing with every $b_w$.
Apply \eqref{shiftjet} to $R_v$ and $y$ and use
\eqref{constantjet}. Adding the preceding lower bounds gives
\[
 K\sum_{i<m}\langle a_i+c_i,w_U\rangle+K\langle c_m,w_U\rangle
    +(K\theta(1-\epsilon)-(1-2\epsilon))\kappa_U .
\]
Since $A_m=Kc_m+(K\theta-1)u$ and $C_m=Kc_m+u$ on $U$,
this is the asserted bound.
\end{proof}

\subsection{Decomposition of the predicted weights}
\sectionopening{In this subsection, we decompose the predicted weights into a common array and single-digit contributions to match the upper bound \eqref{upperdigits}.}

First suppose that each $d_i/u$ is constant on every member
of a finite measurable partition. Put
\begin{equation}\label{commonarray}
 \gamma_i=\frac{G_i}{1-2\epsilon},\qquad
 \varphi_i=C_i-\epsilon\gamma_i-\sum_{j>i}\gamma_j .
\end{equation}
On every cell $U$ write $\gamma_i=\gamma_{i,U}u$. We have
$0\le\epsilon\gamma_i\le h_i$ since $d_i\le u$. Also
\begin{align*}
 \varphi_i-\varphi_{i+1}
 &\ge Kd_{i+1}+h_i-h_{i+1}-\epsilon\gamma_i
               -(1-\epsilon)\gamma_{i+1}\\
 &=(h_i-\epsilon\gamma_i)+(h_{i+1}-\epsilon\gamma_{i+1})\ge0 ,
\end{align*}
using zero extension at the end.

Thus $\varphi$ is an admissible
common array. Form the family
\[
 \mathcal J=
 \underline{Z_0(\varphi,\varphi)}\boxplus\underline{K y}
 \boxplus\mathop{\boxplus}_{m,U}\gamma_{m,U}\mathcal J_{m,U}.
\]
Use the summation order in Input~\ref{unitdigit}. Each evaluation
has first and second weights
\begin{align*}
 \varphi_i+\sum_{j>i}\gamma_j+(1-\epsilon)\gamma_i&=A_i,\\
 \varphi_i+\sum_{j>i}\gamma_j+\epsilon\gamma_i&=C_i .
\end{align*}
A block with $\gamma_{m,U}>0$ satisfies the hypothesis of
Lemma~\ref{lowerunit}.

The common array contributes
$K\langle a+c,\varphi\rangle=\langle A+C,\varphi\rangle$,
and the independent term contributes $K^2|y|^2$. Hence
\[
 \mathcal L_z(\mathcal J)
 \ge\langle A,A\rangle+\langle C,C\rangle+K^2|y|^2
 =\|\mathcal J\|^2 .
\]
By Lemmas~\ref{crossfamily} and~\ref{gradednormupper},
\[
 d_*(\mathcal J,\mathcal Y)^2
 \le\|\mathcal Y\|^2-\|\mathcal J\|^2\le0.
\]
All evaluations agree. This proves \eqref{residuecurve} for
the finite partition, subject to the stated geometric hypotheses.

For the general case, partition the bounded range of the vectors
$(a_i/u,c_i/u)_i$ into boxes of diameter at most $\delta$,
separating the strata $d_i=0$ and $d_i>0$ for every $i$.
Choose one attained vector per nonempty box. On its inverse image
use these representative ratios multiplied by $u$.
This preserves all order and gap conditions. Since $1<u<p$ and
$n,p$ are fixed in the limit, the arrays and their predicted
outputs converge in logarithmic $L^2$. Apply the continuity in
Proposition~\ref{intervar} to obtain \eqref{residuecurve}.
\subsection{A test in only the first direction}
\sectionopening{In this subsection, we supply the calculation for the extra point. In this
subsection $s\notin\mathcal N$ and $U\subset[l,h]$ with
$0<l\le h$. Write $L=L_s$, $L'=L'_s$ and $J_s=x_1\boxplus x_2$
for the two components of the evaluation in
Input~\ref{unitdigit}. For $0\le b\le h$, let $z(b)$ be the point
on $L$ having weight $b1_U$ on all $n$ layers.
We use the following additional residue rules.}

\begin{arithinput}[Independent extensions and jets]\label{indjets}
Let $(E,F,W_1,\ldots,W_M)$ be jointly uniform on
$(\Z/p^n\Z)^{M+2}$ and put $W=(W_1,\ldots,W_M)$.
For $C=\underline{h[W]}$ and
$\widehat J=J\boxplus C$, assume the following properties.
\begin{enumerate}
\item Interpolating $b_v\boxplus h[W]$ and dividing by $K$
gives $\widehat J$, fixed by the shears $L'\mapsto L'+W_j$
with $L,W$ fixed. The jet on $z(b)$ is unchanged by adjoining
$C$, or at least $I_s(\widehat J;z(b))\le I_s(J;z(b))$.
\item Use \eqref{fourjet} for real tests, concavity of the jet
on flats of independent coordinates and equivariance for the
shears. At a constant family $\underline c$ the jet on $z$ is
$(c,z)_0$. Pairing a digit weight function against an observation is
nonnegative and at most its integrated weight, with equality in
the upper bound when its variable is a factor with independent
complement. Use the same upper bound on independent sums.
Use also \eqref{indregroup} for the ray of $z(b)$
and the flags fixed over a finite observation
independent of $L$. Here $z(b)$ is fixed over $L$
and has zero invariant projection.

\item With $\theta=b/h$, $0\le\theta\le1$, use the contact and
monotonicity inequalities
\[
 \theta[J,\widehat J]\le I_s(\widehat J;\theta J_s)
      \le I_s(\widehat J;z(b)\boxplus\theta x_2).
\]

The first is the test at scale $K/\theta$
for $\theta>0$. The second replaces the first weight function by a larger
one on $L$. In fact all its old weights are at most $\theta h=b$.
\end{enumerate}
\end{arithinput}
Here the bound on independent sums is needed only for tests formed
by averaging the same weight function on different independent directions.
The shears preserve the input at every node after adjoining
$h[W]$.

In the coordinates $L,L'$ a node direction is
$\alpha L+\beta L'$ with $\beta$ a unit since $s\ne v$ in the
residue field. The shear adds a function of $W$ to this direction.
The invariance uses that all the weights of $b_v$ are bounded by $h$.
It concerns the filtration, beyond the elementary bijectivity of
these changes of variables.

\begin{lemma}\label{blocktest}
Under the preceding rules,
\[
 I_s(J;z(b))\ge b\ell_U
 \big(m+1-3\epsilon-(2m+1)(1-l/h)\big).
\]
\end{lemma}
\begin{proof}
Denote by $y_j$ the point with the same weight function as $\theta x_2$
on the variable $L'+W_j$. These variables are independent uniforms
and independent of $L$, by conditioning on $L,L'$.
In their common flat let $\bar y=M^{-1}\sum y_j$. Then
$|\bar y|=|\theta x_2|/\sqrt M$. Invariance, concavity, and
\eqref{fourjet} in that order give
\begin{align*}
 I_s(\widehat J;z(b)\boxplus\theta x_2)
 &=M^{-1}\sum_j I_s(\widehat J;z(b)\boxplus y_j)\\
 &\le I_s(\widehat J;z(b)\boxplus\bar y)\\
 &\le I_s(\widehat J;z(b))+
     I_s(C;z(b)\boxplus\bar y)-I_s(C;z(b))\\
 &\hspace{16mm}+d_*(\widehat J,C)|\theta x_2|/\sqrt M .
\end{align*}

Put $T_j=L'+W_j$. The inverse $W_j=T_j-L'$ gives
uniformity of $(L,L',T_1,\ldots,T_M)$. In particular $L$
is independent of $(W,T_1,\ldots,T_M)$. Since \(z(b)\) has zero invariant projection and is
independent of the joint observation \((W,T)\), the
independent product rule \eqref{indregroup} gives
\[
 ([W],z(b)\boxplus\bar y)_0-([W],z(b))_0
       =([W],\bar y)_0 .
\]
Apply the upper observation bound to the single flag
on the tuple \(T\) with the averaged weights. Thus the constant
family contributes
\[
 h([W],\bar y)_0\le h\theta(m+\epsilon)\ell_U
\]
by the independent sum bound on the $T_j$. In the block $(L',W)$ the same coordinate $L'$ is
a uniform independent complement to either $W$ or
$T$, since $W_j=T_j-L'$. On the full block the
complement is $(L,L')$. The bound is applied to
the single tuple $T$, whose components are independent by
the invertible change $(L',W)\mapsto(L',T)$.
No independence of $W$ and $T$ is used.
By the midpoint contraction $d_*(\widehat J,C)\le\|J\|$.
Also $[J,\widehat J]\ge\|J\|^2$ by \eqref{super} on families and
\eqref{constantjet}, since $W$ is independent of the active pair.
Put $D=2m+1-2\epsilon+2\epsilon^2$. Since
$\|J\|^2=D\kappa_U$ and $|x_2|^2=(m+\epsilon^2)\kappa_U$,
the contact inequality gives
\[
 I_s(J;z(b))\ge\theta D\kappa_U-b(m+\epsilon)\ell_U
       -\theta\kappa_U\sqrt{D(m+\epsilon^2)/M}.
\]
Letting $M\to\infty$ now gives
\begin{align*}
 I_s(J;z(b))
 &\ge (b/h)\|J\|^2-b(m+\epsilon)\ell_U\\
 &\ge b\ell_U\left((l/h)(2m+1-2\epsilon+2\epsilon^2)
                            -m-\epsilon\right),
\end{align*}
using $\kappa_U\ge l\ell_U$.

The excess of this coefficient over the claimed one is
$2\epsilon(1-l/h)+2\epsilon^2l/h\ge0$.
\end{proof}
\subsection{Summing the test and taking the limit}
\sectionopening{In this subsection, we sum the tests over the digit blocks and use Proposition~\ref{intervar} to pass to the residue formula \eqref{residueextra}~(\S\ref{secondprime}).}

Write $Z=(L,Z')$ with $Z'$ independent of $L$. Assume the
identification of $[L]$ with the constant unit weight function in every
layer and $[Z]=[L]\boxplus[Z']$, as well as the nonnegative
observation pairings of Input~\ref{indjets}.
Put $b=\min(t,h)$. In the $L$ coordinate split $t[L]$ into
$z(b)$ and the residual weight function $t-b1_U$ in each layer.
Against $b_v$, $v\ne s$, this residual point has pairing
$m(t-b)\ell_U$, by the mixed pairing, since the first $m$ layers
of the other direction of $b_v$ are full on $U$.
Writing \(r\) for this residual point, we have
\[
 t[Z]=(z(b)\boxplus r)\boxplus t[Z'],\qquad
 [J,\underline r]\ge m(t-b)\ell_U,\qquad
 [J,\underline{t[Z']}]\ge0 .
\]
The first equality adds the weights on \(L\) before
using independence of \(L,Z'\). The two inequalities
follow from \eqref{constantjet}, the mixed pairing and
nonnegativity against observations. We apply
\eqref{shiftjet} in this order. Lemma~\ref{blocktest} gives
\begin{equation}\label{fullblocktest}
 I_s(J;t[Z])\ge
 mt\ell_U+b\ell_U\big(1-3\epsilon-(2m+1)(1-l/h)\big).
\end{equation}

For $d_i/u$ simple, refine the partition used in
\eqref{commonarray} so that $h/l\le1+\delta$ on each cell.
Use superadditivity on the family for the augmented list with
the extra test, subtracting $\mathcal L_z$ only after applying
the lower bounds to all summands.
Indeed, write the sum as successive additions of
$c_jJ_j$ with $c_j\ge0$ and let $q_j$ denote the respective
lower bounds for $\mathcal L_z(J_j)$. Then
\[
 \mathcal L_{z^+}(\mathcal J)
 \ge\sum_j c_j\big(q_j+I_s(J_j;t[Z])\big),\qquad
 \sum_j c_jq_j=\|\mathcal Y\|^2.
\]
For each refinement $\mathcal J=\mathcal Y$ by the preceding
distance comparison. The defect is counted once in each
$\mathcal L_z(J_j)$.

For the common array the extra
contribution is at least $t\int_*\varphi$, by the independent
complement of $L$ and nonnegativity on its other coordinate.

For $Ky$ it is at least $Kt\sum_{\alpha\in A}M_\alpha$, by
the same argument for each observed factor and \eqref{super}.
Here $A$ in the sum is the index set of Input~\ref{resinterp}.
The contribution of \eqref{fullblocktest} with coefficients
$\gamma_{m,U}$ is at least
\[
 t\sum_m m\int_1^p\gamma_m\frac{\dd u}u
  +(1-3\epsilon)\int_*\gamma\min(t,u)
  -(2n+1)t\delta\int_*\gamma .
\]
Indeed $1-3\epsilon\ge0$ and $b\ge\min(t,u)$ on each cell.

Let $\delta\downarrow0$. By \eqref{commonarray},
\[
 \int_*\varphi+\sum_m m\int_1^p\gamma_m\frac{\dd u}u
       =\int_* C-\epsilon\int_*\gamma,\qquad
 G=(1-2\epsilon)\gamma.
\]
Thus the last two weight function contributions together are at least
\[
 t\int_* C+\int_* G\min(t,u)-2t\epsilon\int_*\gamma
 \ \ge\ t\int_* C+\int_* G\min(t,u)-\frac{3t}{K-2}\int_*G .
\]
For the last estimate we used $\epsilon\gamma=G/(K-2)$.
In fact the difference from
$t\int_* C+\int_*G\min(t,u)$ before the last relaxation is
\[
 -\epsilon\int_*\gamma\big(t+\min(t,u)\big)
       \ge-\frac{2t}{K-2}\int_*G .
\]
Thus the bound holds even with $2$ in place of $3$.

For the augmented family $\mathcal Y^+$, Lemma~\ref{crossfamily}
gives
\[
 2\mathcal L_{z^+}(\mathcal J)
 \le2[\mathcal J,\mathcal Y^+]
 \le\|\mathcal J\|^2+\|\mathcal Y^+\|^2 .
\]
The contribution before the extra test was at least
$\|\mathcal J\|^2=\|\mathcal Y\|^2$. Subtract it on both sides
in the form $2\|\mathcal Y\|^2$. This gives
\eqref{residueextra}. For general arrays use the attained ratios in the finite
partition following \eqref{commonarray}, retaining every
zero stratum of the differences. Only the two active arrays need be varied. For ratio
errors at most $\delta$ their combined distance at a
node is at most $\delta(2n\int_1^p u\,\dd u)^{1/2}$
by \eqref{zgram}. One may use $U+p$ as a common
bound for the approximants when $\delta\le1$. The inputs to the two
interpolations converge in the product metric, since
the added datum $t[Z]$ is unchanged. Proposition~\ref{intervar}
gives convergence of the two norms, while bounded convergence
applies to the integrals. This proves the asserted extra
observation inequality.
\paperpart{Height bounds for weight functions and interpolation}\label{part:costs}

\section{Construction of the arithmetic space}\label{ambient}
\sectionopening{The four-variable bound \eqref{crossingineq}
gives the strict inequality \eqref{strictfour} by tensor separation.
Proposition~\ref{gapcentre} locates a point of a segment where the
gap is still visible. We distinguish the two tensor orders of
Sections~\ref{cross1}--\ref{balance}.}

\subsection{Four variables}
\sectionopening{In this subsection, we formulate the lower bound in Input~\ref{crossing} for approximating two opposite equalities by contractions around a cycle.}

For integers $n\ge1$ write $D_n=\{0,\ldots,2^n-1\}$ and
\[
 X_n(x)=\mathbf1_{x_0=x_2}\mathbf1_{x_1=x_3},
 \qquad x\in D_n^4 .
\]
An admissible summand has an integer $0\le l\le n$, an integer
$h\ge0$ and four arrays with values in $\{-1,0,1\}$. Its value is
\begin{equation}\label{cycletensor}
 2^{-h}\sum_{i,j\in D_l}\ \sum_{k,b\in D_{n-l}}
 A_0(x_0,i,k)A_1(x_1,i,b)A_2(x_2,j,b)A_3(x_3,j,k).
\end{equation}
The choices may vary with the summand. For $n-l=0$ or $l=0$
use $D_0=\{0\}$. Let $\|t\|_{\R/\Z}=\min_{a\in\Z}|t-a|$.

We identify $D_m$ with $\mathbb F_2^m$ by the $m$ binary
digits, including leading zeros.  For $m=0$ this is the
unique identification of singletons.  In translations
of words the addition is coordinatewise in $\mathbb F_2$.

\begin{arithinput}[A tensor lower bound]\label{crossing}
There exist $\delta>0$ and an integer $C\ge0$ such that for
arbitrarily large $n$, for any $J\le 2^{\delta n}$ and any
$J$ summands $T_\nu$ of the form \eqref{cycletensor},
\begin{equation}\label{crossingineq}
 \max_{x\in D_n^4}
 \left\|2^{-Cn}X_n(x)-\sum_{\nu=1}^{J}T_\nu(x)\right\|_{\R/\Z}
 > 2^{-2Cn}.
\end{equation}
\end{arithinput}
Theorem~\ref{allcross} below gives this bound with $C=1106$ and
$\delta=2/5$. Replacing the distance to $\Z$ by absolute value
would weaken the required assertion. The four arrays can depend on
all $n$ bits of their own external variable. The definition imposes
no factorization across bits.

\subsection{An order on tensors}
\sectionopening{In this subsection, we define the tensor order used in Input~\ref{tensordual} and derive the triangle inequality for the distance assigned to a pair of positions.}

For a finite set $V$, a tensor $T$ here is a rational array on
$\prod_{v\in V}Y_v$ for finite $Y_v$. Write $S\preceq T$ if
\[
 S(x)=\sum_y T(y)\prod_{v\in V}A_v(x_v,y_v)
\]
for rational matrices $A_v$. Use $S\otimes T$ with pairs of
indices at each vertex and $S\oplus T$ with a common sector choice
at every vertex, zero on mixed sectors. For $U\subset V$ put
$D_U(q)=\mathbf1_{\text{all indices on }U\text{ agree}}$
with alphabet size $q$ on $U$ and singleton indices elsewhere.

For nonzero integral tensors write $S\preceq_{\rm a}T$ if, for
each $\eta>0$, $C'\ge1$ and all sufficiently large $m$ depending
on these parameters, for every $\theta\in\R$ there are at most
$\exp(\eta m)$ signed contractions of $T^{\otimes m}$, respectively
divided by $2^{h_\nu}$ with $h_\nu\ge0$ integral, whose sum
approximates $\theta S^{\otimes m}$ modulo $\Z$ to within
$\exp(-C'm)$ entrywise. A signed contraction uses matrices
$A_v$ with entries $0,1,-1$. We impose no growth condition
on the threshold for $m$ as a function of $\eta$ and $C'$.

We recall the functions used to test this order. Given a space
of positions $P$ and a map $y:V\to P$, let $F(T;y)$ be real.
We call such a function admissible if it has the following properties.
\begin{enumerate}
\item It is zero on the zero tensor and when the positions coincide.
For nonzero tensors it is monotone for $\preceq$, additive under
$\otimes$, and monotone under $\preceq_{\rm a}$ on integral tensors.
\item Grouping legs along $V\to V'$ gives the same value with the
induced positions whenever the positions come from $V'$.
\item For $S,T,S+T$ nonzero,
\[
 F(S+T;y)\le\max(F(S;y),F(T;y))+F(D_V(2);y).
\]
\end{enumerate}
With two legs at positions $u,v$ set
$d(u,v)=F(D_{\{1,2\}}(2);u,v)/\log 2$.

\additionalresult
\begin{lemma}\label{pairdiagonalmetric}
The function $d$ is a pseudometric. For every positive integer $q$,
\[
                 F(D_{\{1,2\}}(q);u,v)=d(u,v)\log q.
\]
\end{lemma}
\begin{proof}
Every nonzero tensor restricts to the unit tensor with
singleton indices by selecting a nonzero entry and rescaling.
The unit tensor has value zero by tensoring it with itself.
Thus $F\ge0$. Grouping equal positions
gives $d(u,u)=0$, and interchanging the legs gives symmetry.
For $m\ge1$ put $k=\lfloor m\log_2 q\rfloor$.
Restriction by coordinate projection and multiplicativity of
the diagonal sizes give
\[
 k\,d(u,v)\log2
 \le m F(D_{\{1,2\}}(q);u,v)
 \le(k+1)d(u,v)\log2 .
\]
Divide by $m$ and let $m\to\infty$.
For the triangle inequality take the product of the two
diagonals of size two on $(u,v)$ and $(v,w)$, with singleton
indices at the unused positions. At $v$ apply the linear form
$(\mathbf1_{i=j})_{i,j}$ to the paired index. The result is
the diagonal on $(u,w)$ with a singleton at $v$.
The grouping rule for the inclusion of a pair into the three
positions adds a singleton at the missing position without
changing the value. Hence $d(u,w)\le d(u,v)+d(v,w)$.
\end{proof}\endgroup
\subsection{A four-point obstruction}
\sectionopening{In this subsection, we use Input~\ref{tensordual} to turn the contraction bound \eqref{crossingineq} into a strict four-point inequality.}

For $V=\{0,1,2,3\}$ abbreviate
$D_{\{a,b\}}(q)\otimes D_{\{c,d\}}(q)$ by $T_{ab,cd}(q)$
for disjoint pairs, suppressing singleton indices. We use the
following part of the order duality theorem.
\begin{arithinput}[Tensor separation]\label{tensordual}
Let $V$ be any nonempty finite set of positions. If $S,T$ are
nonzero integral tensors on $V$ and
\[
 F(S;\mathrm{id}_V)\le F(T;\mathrm{id}_V)
 \qquad\text{for every admissible valuation on }V,
\]
then $S\preceq_{\rm a}T$.
\end{arithinput}

\begin{lemma}[Expansion into four-cycle summands]\label{cycleopening}
For integers $L,m\ge1$ and $0\le r<L$, put $q=2^L$ and
\[
 S=T_{02,13}(q),\qquad
 T=T_{01,23}(q)\oplus T_{03,12}(q).
\]
Let $n=Lm+r$ and $\theta\in\R$. If $J$ signed
dyadic contractions of $T^{\otimes m}$ approximate
$\theta S^{\otimes m}$ modulo $\Z$ with entrywise error at most
$\epsilon$, then at most $J2^{m+2r}$ terms of \eqref{cycletensor}
approximate $\theta X_n$ with the same error.
\end{lemma}
\begin{proof}
The tensor power $S^{\otimes m}$ has array
$X_{Lm}$ under the word identification. For a set
$W\subseteq\{1,\ldots,m\}$ use the sector $01,23$ on $W$
and $03,12$ on $W^c$. Write $[i,k]_W$ for the word with
these sector positions and with letters $i\in D_L^W$ on $W$
and $k\in D_L^{W^c}$ on $W^c$. For any function $G$ of
the four words,
\begin{equation}\label{sectoropen}
 \sum_y T^{\otimes m}(y)G(y)
 =\sum_W\ \sum_{i,j\in D_L^W}\ \sum_{k,b\in D_L^{W^c}}
    G([i,k]_W,[i,b]_W,[j,b]_W,[j,k]_W).
\end{equation}
Indeed a nonzero entry forces the same $W$ at all four
vertices. Read $i,j$ from vertices $0,2$ on $W$ and
$k,b$ from $0,1$ on $W^c$.

The equalities in the two
sectors force the remaining letters. Conversely each such
tuple has entry one. Taking $G(y)=\prod_v A_v(x_v,y_v)$
gives one signed contraction of the form \eqref{cycletensor}
before division for each $W$, with $l=L|W|$ and the other
length $L(m-|W|)$. The matrices can depend on all $m$
letters simultaneously.

Write each external letter as $(x_v,z_v)\in D_{Lm}\times D_r$.
For $a,c\in D_r$ multiply the four factors by the respective
indicators of $z_0=a,z_1=c,z_2=a,z_3=c$. Replace each of
the $k,b$ alphabets by $D_{Lm-l}\times D_r$ and require
its new coordinate to be zero at both incident vertices.
Thus each old internal assignment has exactly one extension.
If $Q$ is the entire approximation at size $Lm$, the new
sum is
\[
 \sum_{a,c\in D_r}1_{\{z_0=a,z_1=c,z_2=a,z_3=c\}}Q(x)
      =X_r(z)Q(x).
\]

Multiplying the integer correction by $X_r(z)$ preserves
the error bound modulo $\Z$. These formulas include the
empty sector sets and $r=0$.
\end{proof}

\begin{proposition}\label{fourpoints}
Inputs~\ref{crossing} and \ref{tensordual} imply that there is
an admissible $F$ on four positions such that
\begin{equation}\label{strictfour}
 d(0,2)+d(1,3)>
 \max\{d(0,1)+d(2,3),d(0,3)+d(1,2)\}.
\end{equation}
\end{proposition}
\begin{proof}
Let $\delta,C$ be as in Input~\ref{crossing}. Suppose no
such valuation exists. For every integer $L\ge1$ use $S,T$ as in
Lemma~\ref{cycleopening}.
By Lemma~\ref{pairdiagonalmetric} $F(S)$ is the left side of \eqref{strictfour}
times $\log q$. Each tensor on the right is a restriction of $T$,
so $F(S)\le F(T)$. Thus $S\preceq_{\rm a}T$.

Choose $L$ so large that $(\log2)/L<\delta(\log2)/3$, and take
$\eta=\delta(\log2)/3$, $C'=2L(2C+1)$.
Write $n=Lm+r$ with $0\le r<L$. Use the order comparison
at power $m$ with $\theta=2^{-Cn}$. By Lemma~\ref{cycleopening},
for all sufficiently large $n$ the count is at most
\[
 \exp(\eta m)2^m 2^{2r}\le 2^{\delta n}.
\]
Since $n\le2Lm$, the error is $\le\exp(-C'm)\le 2^{-2Cn}$.
This contradicts \eqref{crossingineq} for arbitrarily large $n$.
\end{proof}
The freedom to take the block length $L$ large makes the factor
$2^m$ of opening the direct sum negligible in the exponent.

\subsection{The role of a strict inequality}
\sectionopening{In this subsection, we locate a point on a segment where the strict gap in \eqref{strictfour} forces a positive separation.}

Suppose now that the space of positions extends isometrically to a
space with segments $x(t)$ joining each $a,b$, parameterized by
arc length $0\le t\le D=d(a,b)$, on which all distance functions
$f_q(t)=d(q,x(t))$ are convex. We use the extension with its
admissible valuation.

\begin{proposition}\label{gapcentre}
Put $a=0,b=2,p=1,q=3$ and suppose the gap
\[
 g=D+d(p,q)-\max\{d(p,a)+d(q,b),d(p,b)+d(q,a)\}
\]
in \eqref{strictfour} is positive. Put $\delta=g/2$.
At the single parameter
\[
 t=\tfrac12(D+d(p,a)-d(p,b))
\]
one has $0<t<D$ and for at least one $z\in\{p,q\}$
\[
 l:=f_z(t)\ge
       \max\{d(z,a)-t,d(z,b)-(D-t)\}+\delta .
\]
In particular $l\ge\delta$ and every supporting slope
$\sigma$ of $f_z$ there satisfies
\[
       -1+\delta/t\le\sigma\le1-\delta/(D-t).
\]
\end{proposition}
\begin{proof}
The maximum in the definition of $g$ is at least
$d(p,q)$ by averaging and the two paths through $a,b$.

Thus $0<g\le D$. By the triangle inequality $t\in[0,D]$.
Write $M_z$ for the maximum of the two affine bounds
at $t$. It is nonnegative since $d(z,a)+d(z,b)\ge D$.
The bounds for $p$ coincide, so
\[
  (f_p(t)-M_p)+(f_q(t)-M_q)
   \ge d(p,q)-(M_p+M_q)=g .
\]
Both differences vanish at either endpoint, giving
interiority. Take the larger difference. Comparing
the supporting line at $t$ with the values at both
endpoints proves the last assertion.
\end{proof}

The inequalities $f_z>0$ and strict improvement on both
affine bounds persist on an open interval around $t$.
By convexity, $f_z$ is differentiable almost everywhere
in this interval~\cite[Theorem~25.5]{rock}. At such a point $s$ write $f_z'(s)=-\cos\theta$ with $0<\theta<\pi$.
The planar data are then
\[
 (-s,0),\quad (D-s,0),\quad
       f_z(s)(\cos\theta,\sin\theta).
\]
For the construction in Sections~\ref{segments}--\ref{flatplane}
we keep $t$ itself. The contact inequality there gives
a quantitative positive altitude without differentiability.
\section{Matrix degrees, observations and the source of entropy}\label{degrees}
\sectionopening{In this section, we describe the arithmetic rules on the rational side of the
construction. One can read this section independently of the
tensor comparison by taking the existence of the following
realizations as an input.
Lemma~\ref{graphcutlemma} relates \eqref{injheight} and \eqref{cutheight} to a general matrix.}

\subsection{Filtrations by partitions}
\sectionopening{In this subsection, we express the covariance of comparable observations in terms of their entropy functions and specify the ranks required in Proposition~\ref{commonranks}.}

On a finite uniform space $\Omega$ a partition $\mathcal P$ has
entropy
\[
 H(\mathcal P)=\frac1{|\Omega|}\sum_{\omega\in\Omega}
          -\log\frac{|\mathcal P(\omega)|}{|\Omega|},
\]
where $\mathcal P(\omega)$ denotes the part containing $\omega$.
A partition filtration is an increasing family of equivalence relations $x(t)$, with finitely many values,
left continuous, equal to equality far to the left and the trivial
partition far to the right.

For relations depending on finitely
many coordinates use the corresponding finite box, completing by
equality on unused coordinates on the negative side. Projection
to the chosen box is understood in computing entropy. Put
\[
 \lambda_x(h)=\sup\{t:h\le H(x(t))\},\qquad 0<h\le\log|\Omega|.
\]
For a single observation $X$ the partition filtration is equality for $t\le0$,
the partition into fibres for $0<t\le1$, and trivial for $t>1$.
Thus $\lambda_x=1_{(0,H(X)]}$ almost everywhere.

Two chains $x,x'$
whose partitions are all mutually comparable are realized by
filtrations $\mathcal F x,\mathcal F x'$ with step intersection
ranks
\begin{equation}\label{normalrank}
 \operatorname{rk}((\mathcal F x)(s)\cap(\mathcal F x')(t))
      =\Pr\{G\ge s,\ G'\ge t\},
 \qquad
 \operatorname{Cov}(G_i,G_j)=\int\lambda_{x_i}\lambda_{x_j}\dd h .
\end{equation}
Here $G,G'$ are centered jointly Gaussian, including the degenerate
case, with $(x_1,x_2)=(x,x')$ and $(G_1,G_2)=(G,G')$.

To see positivity of the prescribed covariance, use the Gram
matrix on the right. More explicitly split the entropy interval at
all the entropy values, use independent standard normals $Z_j$,
and for successive intervals $I_j$ form
$G=\sum_j\lambda_x|_{I_j}\sqrt{|I_j|}Z_j$ and the analogous $G'$.
This verifies compatibility for a common chain. Realization by
subobjects simultaneously for all chains is an additional assertion.
It does not follow just by assigning a probability distribution to
each pair.

For such a realization the rank integral for the pairing equals
$\mathbb E GG'$ by integrating the centered indicators of the
two scalar variables. Absolute integrability follows from
$\mathbb E |GG'|<\infty$. Thus for $Y$ a function of $X$,
\[
 |[X]|^2=H(X),\qquad ([X],[Y])_0=H(Y),\qquad
 \operatorname{dist}([X],[Y])^2=H(X)-H(Y).
\]
These identities explain the entropy terms appearing in the
digit comparison. For independent observations on disjoint
coordinates, the product rule for the realization gives
$[(X,Y)]=[X]\boxplus[Y]$. The entropy identity and polarization
then imply orthogonality.

\subsection{The global and prime functionals}
\sectionopening{In this subsection, we evaluate the degree of a matrix of size $1\times 2$ using \eqref{normalrank} and state the entropy bound on the total loss at finite primes.}

Fix an integer matrix $V=(v_{ji})$ with $r$ output coordinates, containing each
standard basis column. With a partition filtration $x_i$ and a shift
$\beta_i$ at each column form
\[
 J(V,x,\beta)=\int_{\R}\left\{
  \operatorname{rk}\left(\sum_i v_i(\mathcal F x_i)(t-\beta_i)\right)
             -r\mathbf1_{t<0}\right\}\dd t .
\]
Choose \(i(j)\) with \(v_{i(j)}\) the \(j\)th standard
basis vector. Put \(R(t)=\operatorname{rk}
(\sum_i v_i(\mathcal F x_i)(t-\beta_i))\), and let
\(G_i\) have the centered Gaussian marginal of \(x_i\).
Then
\[
 R(t)\le\sum_i\Pr(G_i+\beta_i\ge t),\qquad
 r-R(t)\le\sum_j\Pr(G_{i(j)}+\beta_{i(j)}<t).
\]
The first bound is integrable on the positive half-line,
the second on the negative half-line, by finiteness of
the Gaussian first moments.

Here $v_i$ is column $i$ acting as a map from one coefficient
copy to $r$ copies. All shifts increased by $c$ increase $J$ by
$rc$.

For the identity matrix $J=\sum_i\beta_i$, by centering.
For a coefficient vector $(1,1)$ with comparable chains $x,x'$ and shifts
$0,\vartheta$, the dimension formula and \eqref{normalrank} give
\begin{equation}\label{gaussmax}
 J=\mathbb E\max(G,G'+\vartheta)
 =\vartheta+\mathbb E\big(\|\lambda_x-\lambda_{x'}\|_2 Z-\vartheta\big)_+ ,
\end{equation}
where $Z$ is standard normal. Indeed the rank of the sum at
level $t$ is the probability that at least one of $G,G'+\vartheta$
is $\ge t$. Integrating the centered rank therefore gives
the expectation of the maximum.

The following is an important arithmetic condition on $J$ and
its local counterparts $J_p$.
We keep the notation $J_p$ to distinguish them from the rank
losses and rational-map gaps. The functional $J_p$ is unchanged
if a column is multiplied by $p$ and its shift increased by one,
whenever the new matrix is admissible. We require $J_p\le J$.
For every finite prime set $\mathcal S_0$ and $\varepsilon>0$
we require the existence of nonnegative numbers
$w_{ji}$, zero off the support of $V$, such that
\begin{gather}
 \sum_i w_{ji}=1,\quad s_i=\sum_jw_{ji},\quad
 J(V,x,\beta')\ge J(V,x,\beta)+\sum_i s_i(\beta'_i-\beta_i),
 \notag\\
 \sum_{p\in\mathcal S_0}(\log p)(J-J_p)
 \le \sum_{j,i:w_{ji}>0}w_{ji}\log\frac{|v_{ji}|}{w_{ji}}
       +\varepsilon .\label{entropyheight}
\end{gather}
These properties are hypotheses here.

The same $w$ must satisfy both inequalities in \eqref{entropyheight}.
Jensen's inequality~\cite[\S3.1.8]{boyd} gives
\[
 \sum_{i:w_{ji}>0} w_{ji}\log\frac{|v_{ji}|}{w_{ji}}
 \le \log\sum_{i:w_{ji}>0}|v_{ji}|
 \le \log\sum_i|v_{ji}|.
\]
Letting $\varepsilon\downarrow0$ and taking the supremum over finite
$\mathcal S_0$ gives, since $J_p\le J$,
\[
 \sum_p(\log p)(J-J_p)\le\sum_j\log\sum_i|v_{ji}|.
\]
The bound is uniform in $w$.

\subsection{The graph of an integral matrix}
\sectionopening{In this subsection, we factor an integral map through its graph and use \eqref{injheight} and \eqref{cutheight} to obtain the height bound for its kernel and image.}

Assume the existence of a degree on the
admissible rational subobjects, with $h=-\deg$ nonnegative,
additive on products and invariant under coordinate permutations
and the given symmetries. We need the following rules:
\begin{align}
 h(BV)+\mathcal L(B,V)&\le h(V)+\operatorname{rk}V
       \log\max_{ij}|B_{ij}|+\sum_i\log(1+\#\{j:B_{ij}\ne0\}),
                    \label{injheight}\\
 h(PW)+h(W\cap\ker P)+\mathcal L(P,W)&\le h(W)+n\log 2 ,
                    \label{cutheight}
\end{align}
where $B$ is an injective integral matrix on the full ambient
space with nonzero domain and $P$ is projection from $n$ coordinates
to a subset.

We identify $\ker P$ with its free coordinates.
We also require $h(U)\le b(\operatorname{rk}U)$ for the distinguished
steps $U$, where $b(a)=-a\log a-(1-a)\log(1-a)$ with $0\log0=0$.
The existence of such a degree, including convergence of the
length sums, is an arithmetic input. In particular \eqref{entropyheight}
alone does not assign a degree to arbitrary intersections.

\begin{lemma}\label{graphcutlemma}
Assume \eqref{injheight} and \eqref{cutheight} with the local
length rules of Section~\ref{lifts}. Let $T$ be an integral matrix
with $a$ columns and $c$ output coordinates, $n=a+c$, and set
$M=\max(\{1\}\cup\{|T_{ij}|\}_{i,j})$. For an admissible $V$ in
$a$ coordinates put $U=V\cap\ker T$. Then
\begin{equation}\label{matrixcut}
 h(U)+h(TV)+\mathcal L(T,V)\le h(V)
     +\operatorname{rk}(TV)\log M+n\log(2+2n).
\end{equation}
\end{lemma}
\begin{proof}
If $T=0$, then $U=V$, $h(TV)=0$ by the step bound and
additivity, and the local lengths vanish.
Otherwise apply \eqref{injheight} to
$Bx=(Tx,Mx)$ and \eqref{cutheight} to $W=BV$ with $P$ projection
to the first $c$ coordinates.

For $U=V\cap\ker T$ the vertical
space of $W$ identifies with $U$. Locally there is an exact sequence
\[
 0\to U^\circ/MU^\circ\to W^\circ/BV^\circ
       \xrightarrow{P}P(W^\circ)/T(V^\circ)\to0 .
\]
Indeed if the first coordinate is $Tx$ for an integral $x\in V$,
subtract $Bx$ and use the vertical space. For closed integral
objects apply Lemma~\ref{closedlength} below to the projection
on $W^\circ$ with denominator $BV^\circ$. Its vertical
kernel is $U^\circ$ and the vertical kernel on the denominator
is $MU^\circ$. Since $PW=TV$, the intermediate lattice
$P(W^\circ)$ lies between $T(V^\circ)$ and $(TV)^\circ$.
Adding the length of $(TV)^\circ/P(W^\circ)$ to the length
identity for the projection and using the scalar index formula
for $M$ gives
\[
 \mathcal L(B,V)+\mathcal L(P,W)
 =\mathcal L(T,V)+\operatorname{rk}U\log M .
\]

Adding \eqref{injheight} and \eqref{cutheight} gives
\[
 h(U)+h(TV)+\mathcal L(T,V)-h(V)
 \le (\operatorname{rk}V-\operatorname{rk}U)\log M
       +n\log(1+n)+n\log 2 .
\]
Now $\operatorname{rk}V-\operatorname{rk}U=\operatorname{rk}(TV)$,
which proves \eqref{matrixcut}.
\end{proof}

This is the needed version of
\eqref{degmap}. Over $L$ use an integral basis, take $d$ rational
coordinates per coefficient and divide ranks, heights and total
logarithmic indices by $d$. Multiplication by $\alpha\in\mathcal O_L$
has entries bounded by $C_L\max_\sigma|\sigma\alpha|$ by equivalence
of norms in the fixed basis. Local lengths over $\Z_p$ sum the
lengths over the primes above $p$ with their residue degrees, by
the lengths of the simple quotients. With these restriction of
scalars rules the error is $O_L(n\log(2dn))$.

For the height \eqref{hregular}, apply this normalized
inequality to each conjugate and average over
$\Gal(L/\Q)$. The ranks are unchanged and conjugation
permutes the prime ideals in the total index. Thus the
coefficient of $\log M$ is still $\operatorname{rk}_L(TV)$.

There is also a direct substitute for \eqref{lowexp} in
Section~\ref{evaluation}. Let $A$ be multiplication by $X-r$
from $s$ coefficients to $s+1$, with positive integers $r,s$. Put
\[
 (Cy)_j=-\sum_{i=0}^j r^{s-1-j+i}y_i\quad(0\le j<s).
\]
Then $CA=r^s I$ and $\max|C_{ji}|=r^{s-1}$. Monic division gives
$(AV)^\circ=AV^\circ$, hence
$\mathcal L(C,AV)=s\operatorname{rk}V\log r$. Applying
Lemma~\ref{graphcutlemma} to $C$ on $AV$ and cancelling the common term gives
\[
 h(AV)\ge h(V)+\operatorname{rk}V\log r-O_L(s\log(2ds)).
\]
This gives the lower bound used in \eqref{sumheight}, even at $r=1$.
The case $s=0$ needs no estimate.

\subsection{The step height bound}
\sectionopening{Lemma~\ref{gaussianstepmesh} bounds both the integrated height and its discretization on a translated mesh.}

\additionalresult
\begin{lemma}[Height of a Gaussian observation]\label{gaussianstepmesh}
Let $Z$ be standard normal and $\sigma^2=\int\lambda_x^2\dd h$.
Under \eqref{normalrank} and the step bound on $h$ we have
\begin{equation}\label{linearentropy}
 \int_{\R} h((\mathcal F x)(t))\dd t
 \le C_{\rm G}\,\sigma,\qquad
 C_{\rm G}=\int_{\R} b(\Pr\{Z\ge u\})\dd u<\infty .
\end{equation}
For $\delta>0$ and $a\in\R$,
\[
 \delta\sum_{j\in\Z} h((\mathcal F x)(j\delta+a))
 \le C_{\rm G}\sigma+2\delta\log 2 .
\]
Use the upper integral in \eqref{linearentropy} if necessary.
\end{lemma}
\begin{proof}
For $\sigma>0$ the majorant $f(t)=b(\Pr\{Z\ge t/\sigma\})$
is even and decreasing on $[0,\infty)$. The bounds
$b(v)\ll\sqrt v$ and $\Pr\{Z\ge u\}\le\exp(-u^2/2)$ for
$u\ge0$ give
\[
 f(t)\ll\exp(-t^2/(4\sigma^2)),\qquad
 \int_{\R} f(t)\dd t=\sigma C_{\rm G}.
\]
On each half-line omit the mesh point nearest zero,
of contribution at most $\delta\log 2$. Every remaining term
is bounded by the integral over the adjacent interval
of length $\delta$ towards zero.
For $\sigma=0$ every step has rank zero or one.
Replacing exterior steps by zero or the whole space preserves
both bounds.
\end{proof}\endgroup
Thus a single observation contributes $O(\sqrt{H(X)})$ in this normalization.
For a family of independent coordinates the square root is taken
after summing their entropies whenever the product realization is
a distinguished chain.

\section{Interpolation about a common filtration}\label{blocks}
\sectionopening{The Taylor matrix estimate used in Section~\ref{evaluation}
involves the square of the entire range. We need a finer bound
when all inputs lie between two small translates of a single
filtration. We use
\eqref{matrixcut} and \eqref{cutheight}. This is the height
estimate behind the construction of $Z_{d'}(l,u)$.}

\subsection{Relative heights under an injective map}
\sectionopening{Lemma~\ref{relativeinjective} replaces the ambient rank in the logarithmic term by the rank of the quotient.}

\additionalresult
\begin{lemma}\label{relativeinjective}
Under the height and length rules of Section~\ref{degrees},
let $D$ be an integral matrix, injective on its full domain,
with entries of house $\le M$, $M$ a positive integer. If
$V'\subset V$, then
\begin{align}
 h(DV)-h(DV')&\le h(V)-h(V')
    +(\operatorname{rk}V-\operatorname{rk}V')\log M
    +O_L(n\log(2dn)),\label{relativeh}
\end{align}
where $n$ is the sum of the two ambient dimensions counted
in coefficient copies.

If both ambient dimensions vanish, the error is understood
to be zero and the assertion is immediate.
\end{lemma}
\begin{proof}
Apply \eqref{matrixcut} over $L$ to
\[
 B:V\oplus DV'\to DV,\qquad (x,y)\mapsto Dx-My .
\]

Let $K=\ker B$ and let $P$ project $K$ onto $V'$. At each finite
place
\[
 P(K^\circ)=\{x\in(V')^\circ:Dx\in M(DV')^\circ\}.
\]
Work at a finite place and abbreviate
\(A=V^\circ,\ A'=(V')^\circ,\ C=(DV)^\circ,\ C'=(DV')^\circ\).
We have
\[
 DA\cap C'=DA',\qquad
 (DA+MC')\cap C'=DA'+MC'.
\]
Indeed clear denominators of a left inverse over $L$ in
the fixed integral basis, obtaining $ED=NI$ with
$N\in\Z_{>0}$ and $E$ integral. Then $EC'\subset A'$.
For $a\in A$ with $Da\in C'$ we obtain
$Na\in NA\cap A'=NA'$ by purity. Cancellation on the
torsion-free integral lattice gives $a\in A'$.
The converse is immediate. This cancellation is made
before truncating.
The second identity follows by modularity.
Consequently
\[
 [C:DA+MC']\ \ge\ [C':DA'+MC'].
\]
On \(A'\) the inverse image of \(MC'\) is precisely
\(P(K^\circ)\). Thus the image formula for closed lengths
gives
\[
 [A':P(K^\circ)]=[DA'+MC':MC'].
\]

In fact, inserting $DA+C'$ between $DA+MC'$ and $C$ gives
\[
 [C:DA+MC']+[A':P(K^\circ)]
     =[C:DA+C']+[C':MC'] .
\]
Here the first term on the right is nonnegative, and the
second is the scalar index on the smaller image.
Adding yields the lower bound \([C':MC']\), whose
weighted sum is \(\operatorname{rk}(V')\log M\). Therefore
\[
 \mathcal L(P,K)+\mathcal L(B,V\oplus DV')
       \ge \operatorname{rk}V'\log M .
\]

Adding \eqref{cutheight} on $K$ cancels $h(K)$ and leaves
\[
 h(DV)+h(V')\le h(V)+h(DV')
    +\big(\operatorname{rk}(DV)-\operatorname{rk}V'\big)\log M
    +O_L(n\log(2dn)).
\]
Injectivity gives \eqref{relativeh}.
\end{proof}\endgroup
If $D$ is square and $V'$ is the product of the same
subobject in all coordinates, then $DV'=V'$ and the
two heights of $V'$ cancel.

\subsection{A bounded number of jet orders at a time}
\sectionopening{In this subsection, we group consecutive jet orders and use \eqref{relativeh} to bound the height increment in terms of the layers that change.}

Let $k$ distinct projective points, all different from $o=(0:1)$,
have local coordinates $(l_v,m_v)$ given by unimodular matrices
over $\mathcal O_L$ with entries of house $\le H_0$, $H_0\ge1$.
Thus $l_v$ vanishes at point $v$. At these points take integral
filtrations $z_v$ with admissible steps. Fix positive integers
$s_v$, $s=\sum s_v$.
Assume that for a decreasing chain $U_j$, $j\in\Z$,
\begin{equation}\label{sandwichsteps}
 U_{j+1}\subset z_v(js_v)\subset U_{j-1},\qquad
 \operatorname{range}(z_v)\le m s_v .
\end{equation}
Here $k\ge1$ and $m\in\Z_{\ge0}$. The range bound means
that all weights of $z_v$ lie in $[-ms_v,ms_v]$.
Denote the interpolation at $o$ by $F$.
\begin{proposition}\label{blockheight}
Under the preceding degree and rank rules,
\[
 H(F)\le\sum_v H(z_v)+
 O_L\big(s^2\log(2H_0)+(m+2)s\log(24s)\big).
\]
\end{proposition}

\begin{proof}
We may take the
entire comparison chain to consist of admissible steps.
Indeed, put
\[
 W_j=\bigcap_v z_v((j-1)s_v).
\]
This is a decreasing chain of finite intersections, and
\[
 W_{j+1}\subset z_v(js_v)\subset U_{j-1}
             \subset W_{j-1}.
\]
Thus we may replace $U$ by $W$ in \eqref{sandwichsteps}
without changing $s_v$ or $m$. In particular this reduction
requires no height for an arbitrary step of a completed
filtration.

Write $V_n(e)$ for the degree $e-1$ forms whose coefficient
of $l_v^i m_v^{e-1-i}$ belongs to $z_v(ns_v-i)$ for each $v,i$.
Put
\[
 A_n=V_n(3s+1),\quad B_n=V_n(2s+1),\quad
 Z_n=\prod_v\prod_{0\le i<s_v} z_v((n+1)s_v-i),
 \qquad w_j=\operatorname{rk}U_j.
\]
First we prove
\begin{align}
 h(A_{n+1})&\le h(B_n)+h(Z_n)+O_L\big(
  s^2\log(2H_0)(w_{n-3}-w_{n+2})+s\log(24s)\big).
 \label{bandupper}
\end{align}
Put $D_0=\prod_v l_v^{s_v}$. Use the matrix
\[
 (f,(c_{vi}))\longmapsto D_0 f+
    \sum_{v,i} c_{vi}\, l_v^i m_v^{3s_v-i}
                        \prod_{w\ne v} l_w^{3s_w}.
\]

On the ambient coefficient spaces it is square and invertible over
$L$. Indeed the first $s_v$ jet coefficients at each $v$ recover
$c_{vi}$ by an invertible triangular matrix, after which one divides
by $D_0$. All entries have house $\le (2H_0)^{3s}$.
The image of $B_n\times Z_n$ equals $A_{n+1}$. At the point $v$
the $c_{vi}$ term begins at $i$, and its coefficients belong to
the required steps from then on. At a different point $w$ it vanishes to order at least
$3s_w$. The subsequent coefficients are allowed because
\[
 c_{vi}\in z_v(ns_v)\subset U_{n-1}\subset z_w((n-2)s_w).
\]
Conversely the triangular recovery preserves the nested constraints.
Subtract the recovered terms and use triangular division by $D_0$.

The source of this matrix contains $U_{n+2}^{3s+1}$ and lies in
$U_{n-3}^{3s+1}$. For the last inclusion on $B_n$, take the first
$2s_v$ jets at all points and one more at any one point. These
$2s+1$ coordinates give an isomorphism by the scalar polynomial
remainder theorem. Each belongs to $z_v((n-2)s_v)\subset U_{n-3}$.
The assertions on $Z_n$ follow immediately from
\eqref{sandwichsteps}. For the smaller product in
\eqref{relativeh} take
\[
 V'=\left(\bigcap_v z_v((n+1)s_v)\right)^{3s+1}.
\]
This contains $U_{n+2}^{3s+1}$ and is contained in
$B_n\times Z_n$ by nesting. Thus $V'$ is a word even
when the auxiliary chain $U_j$ is given only in the
completion. Its height cancels. Round the house bound up.
This proves
\eqref{bandupper}.

Next project $A_n$ successively to the first $s$ coefficients
at $o$, using the kernel of the previous projections each time.
After $i$ of them the remaining space is $V_n(3s+1-i)$, by
division by $X^i$. For $-m\le n\le m+3$, $0\le i<s$, we claim
\[
 \operatorname{ev}_o V_n(3s+1-i)=F((n-3)s+i).
\]
For $e\ge 2s+1$ the same matrix argument as above gives
$V_{n+1}(e+s)$ from $V_n(e)\times Z_n$, inserting an extra
factor $m_v^{e-1-2s}$ in every $c_{vi}$ column.

The evaluation
images are equal. Indeed $D_0(o)\ne0$. To see that the
additional columns give no new values, fix $v$ and put
\[
 Q_v=l_v^{e-1-2(s-s_v)}\prod_{w\ne v}l_w^{2s_w}.
\]
Then $Q_v(o)\ne0$ and
$Q_v z_v(ns_v)\subset V_n(e)$. At $v$ this follows by
nesting. At $w\ne v$ the first $2s_w$ coefficients vanish
and the remaining coefficients are allowed since
\[
 z_v(ns_v)\subset U_{n-1}\subset z_w((n-2)s_w).
\]
Consequently the entire contribution from $c_{vi}$
is already attained at $o$ in length $e$.
Iterate to $m+3$.

In the final space the input ranges are padded
to $(m+3)s_v$, and the coefficient count is
$(m+3)s-((n-3)s+i)+1$, as required by \eqref{polypres}.
Put $b=(n-3)s+i$. With ranges $(m+3)s_v$ the first
$3s_v$ coefficients at $v$ must vanish, since their required
levels exceed $ms_v$. Hence every admissible form is divisible
by $D_0^3$. If $b>ms$, its degree $(m+3)s-b$ is less than
$3s$ and the only form is zero. Otherwise triangular division
identifies the quotient with the space for ranges $ms_v$
in degree $ms-b$. Since $D_0(o)\ne0$, the images at $o$
coincide. Off the nodes this image is the evaluation of
the saturated family of \eqref{polypres}, as proved in
Section~\ref{poly}.

To bound the error of cutting the coefficients, first split off
the first $s$ coordinates and then bisect this first block
recursively. The projection of a block after earlier coefficients
have vanished is independent of the order of these bisections,
provided the left part is taken before the right part.

Indeed,
in the projected block the kernel on its left part consists of
the images of elements with exactly these additional vanishing
conditions. At each depth the total ambient size is at most
$3s+1$. First use \eqref{cutheight} on each vertex
after restriction of scalars and division by the field
degree.

If $a_v$ counts the coordinates before
the cut at the vertex $v$, the accumulated error is at most
\[
    (\log 2)\sum_v a_v
       \le (3s+1)(1+\lceil\log_2 s\rceil)\log 2 .
\]
For the height chosen in Proposition~\ref{onedegree}
the projection error is zero by \eqref{freeprojection}
and \eqref{fieldprojection} below. Splitting off one
coefficient at a time and retaining the indices gives
\[
 \sum_{i=0}^{s-1}h(F((n-3)s+i))+h(B_n)
       +\sum_v\mathcal L_L(P_v,W_v)\le h(A_n),
\]
where $P_v$ acts on the successive kernels $W_v$.

The weaker estimate from \eqref{cutheight} alone suffices,
\begin{equation}\label{bandlower}
 \sum_{i=0}^{s-1} h(F((n-3)s+i))+h(B_n)
       \le h(A_n)+O_L(s\log(24s)).
\end{equation}
Sum \eqref{bandlower} from $-m$ to $m+3$ and
\eqref{bandupper} from $-m$ to $m+2$.
Indeed the $s$ consecutive indices $(n-3)s+i$, $0\le i<s$,
as $n$ runs from $-m$ through $m+3$, form exactly
\[
 [-(m+3)s,(m+1)s-1]\cap\Z.
\]
They contain $(-ms,ms]\cap\Z$, and all extra steps have
height zero. For a fixed $v$ the indices in $Z_n$ are the
integers in $(ns_v,(n+1)s_v]$ in reverse order. Their
union for $-m\le n\le m+2$ gives the entire input height.
Also $A_{-m}$ is full and $h(B_{m+3})\ge0$. Finally
\[
 \sum_{n=-m}^{m+2}(w_{n-3}-w_{n+2})
 =\sum_{r=-3}^{1}(w_{-m+r}-w_{m+3+r})\le5,
\]
since $0\le w_j\le1$. This proves the assertion.
\end{proof}

If $z_v$ all lie between the translates by $\pm\rho$ of one
filtration $u$ of range $R$, with $\rho$ a positive integer, take
$U_j=u(j\rho)$, $s_v=\rho$, $m=2+\lceil R/\rho\rceil$.
The weights of each $z_v$ lie in $[-R-\rho,R+\rho]$,
an interval contained in $[-m\rho,m\rho]$, and
$(m+2)\rho\le R+5\rho$.
We obtain
\begin{equation}\label{blockcor}
 H(F)\le\sum_v H(z_v)+
 O_L\big((k\rho)^2\log(2H_0)+k(R+4\rho)\log(24k\rho)\big).
\end{equation}
The square in the first error term now involves only the width of
the two translates. This distinction permits a common input of large
range to be used many times in the iteration.

\section{Averaging over projective directions}\label{randomgap}
\sectionopening{For part two of Input~\ref{elementarycost}, fix a large
auxiliary prime $p$ and $k\ge3$ interpolation points.
We use independent random finite nodes
$v_1,\ldots,v_k$ in $\mathbb F_p$, each atom of each law having
probability at most $\rho$. Let $\mathcal D$ denote distinctness
and $\mathcal N$ the set of nodes. We first estimate the
error in approximating the gap for these nodes.}

\begin{lemma}\label{gapaverage}
For $1<u<p$, $0\le b\le t$, $\lambda=kt<2p$, put
\[
  g=u\Delta_{\mathcal N}(b/u),\qquad
  g_0=\big(k(2\min(b,u)-b)-2u\big)_+ .
\]
On $\mathcal D$, $g\ge g_0$. Moreover,
\[
 \mathbb E\,1_{\mathcal D}(g^2-g_0^2)
       \le t^2+k^2+k\rho(1+\lambda/2)\lambda^2 .
\]
More precisely put $h=u(k-2)/p$ and
$\eta=2\rho(1+kb/(2u))$. For $1\le r<k$,
\begin{equation}\label{gapdeletion}
 \Pr\{\mathcal D,\ g>g_0,\ g>\max(h,rb)\}
       \le\min(1,\eta^r).
\end{equation}

In particular, if $\eta<1$ then
\begin{equation}\label{gapmoments}
 \mathbb E\,1_{\mathcal D}(g^2-g_0^2)
 \le h^2+b^2\frac{1+\eta}{(1-\eta)^2}.
\end{equation}
The expectation is understood as zero on collisions.
\end{lemma}
\begin{proof}
Write $\omega=b/u$ and use the Frobenius score and nonnegativity
from Section~\ref{gap}. If $g_0>0$ the score is positive and
uniqueness gives equality. It suffices to consider $g_0=0$.

Since $g\le kb\le\lambda$ we may take $b>0$. Fix $r$ as
in \eqref{gapdeletion}. On the event there, at every sufficiently
large $e$ the maximizing map $F$ for
$a_e=2\lfloor p^e\omega/2\rfloor$ has score
\[
 \sigma_{a_e}(F)>\max\{p^{e-1}(k-2),r a_e\}.
\]
Write $F=H^{p^j}$ as in \eqref{ramgap}. Its first bound on the
degree and its last bound on the score give
\[
 j\ge e,\qquad 2p^j\deg H<ka_e\le p^e k\omega<2p^{e+1}.
\]

Thus $j=e$ and $\deg H<k\omega/2$. For large $e$ the map
$H$ cannot be the identity, since its normalized score would
be at most $2k/p^e$ by $g_0=0$. The determinant with the
identity bounds the number of fixed rational points of $H$,
and hence of $F$, by $1+k\omega/2$.

Let $M$ count the sampled nodes fixed by $F$. A nonfixed
node contributes $-a_e$, so
\[
 r a_e<\sigma_{a_e}(F)\le(2M-k)a_e-2\deg F,\qquad
 \frac{\binom Mr}{\binom kr}
    =\prod_{i=0}^{r-1}\frac{M-i}{k-i}>2^{-r}.
\]
Deleting any $r$ entries reduces the score by at most $r a_e$.
Thus the remaining nodes determine $F$ by Lemma~\ref{scoreuniq},
whose determinant proof also applies with fewer than three nodes.
For a fixed set of $r$ indices, condition on its complement.

If there is no positive map of the required form on the
complement, the event under consideration at level $e$ is empty.
Otherwise the conditional probability that all deleted entries
are fixed by this map is at most $(\eta/2)^r$ by independence.

Here we impose no distinctness constraint on the deleted entries
in taking the upper bound. Average over the $\binom kr$ choices.
The lower bound on the fraction of choices consisting of fixed
entries gives probability at most $\eta^r$ at level $e$.
Taking the lower limit proves \eqref{gapdeletion}.

For the first estimate use $r=1$, $h\le k$, $b\le t$,
$\eta\le k\rho(1+\lambda/2)$ and $g\le\lambda$.
For the second, on $\mathcal D$ with $g>g_0$ use
\[
 g^2\le h^2+b^2\left(1+\sum_{r=1}^{k-1}(2r+1)
                   1_{\{g>\max(h,rb)\}}\right).
\]
Taking expectations and using \eqref{gapdeletion} gives
\eqref{gapmoments}, since
\[
 1+\sum_{r\ge1}(2r+1)\eta^r
 =\frac1{1-\eta}+\frac{2\eta}{(1-\eta)^2}
 =\frac{1+\eta}{(1-\eta)^2}.
\]
\end{proof}

\proofstep{An exceptional configuration}
Suppose $k\mid p-1$, $b=t=3u$ and $3ku<2p$.
Take for $\mathcal N$ the $k$th roots of unity in $\mathbb F_p$.
Then
\begin{equation}\label{rootgap}
 g_0=0,\qquad g=(k-2)u,\qquad
 H(X)=X\frac{(k-1)X^k+k+1}{(k+1)X^k+k-1}.
\end{equation}
Indeed $H$ has degree $k+1$ since the determinant of the two
linear forms in $X^k$ is $-4k$ and the denominator is nonzero
at zero. At $v^k=1$ one has $H(vX)=vH(X)$, and
\[
 X((k-1)X^k+k+1)-((k+1)X^k+k-1)
     \equiv \frac{k(k^2-1)}6(X-1)^3\pmod{(X-1)^4}.
\]

The denominator at $1$ is $2k$. Thus all $k$ contacts have
order three. The score of $H^{p^e}$ at the rounded weight
$3p^e-1$ is $(k-2)p^e-k$, positive for large $e$. Uniqueness
gives \eqref{rootgap}. For example, at $p=37$, $k=18$,
$u=6/5$ one can delete any five of the eighteen nodes and
still recover the maximizing map for large $e$. For uniform
independent nodes on $\mathbb F_p$, taking also the multiplicative
cosets of this configuration gives
\[
 \Pr\{\mathcal D,\ g=(k-2)u\}
 \ \ge\ \frac{p-1}{k}\,\frac{k!}{p^k}.
\]
Indeed use $cH(X/c)$ for the coset with representative $c$.

For identical interlacing data $Z_v(a,c)$ as in
Section~\ref{varydigit}, suppose $0\le a_i-c_i\le t$ and $\lambda=kt<2p$.
On $\mathcal D$ take $b=a_i(u)-c_i(u)$.
Apply \eqref{externalupper} for $p\ge7$ on the same residue
space with $y_v=0$ and the same $a,c$ at every node.
On a cell on which the ratios are constant the sum of the
two weights in the graded comparison on digit $i$ is $k(a_i+c_i)$, and
their difference is $u\Delta_{\mathcal N}(b/u)$.
Here $b/u$ may exceed one. We keep the full score, before
any substitution of \eqref{rootscores}. Approximation by
simple ratios therefore bounds the squared interpolation norm by
\[
 \frac12\sum_i\int_1^p \big(k^2(a_i+c_i)^2+g_0^2\big)
                \frac{\dd u}u+\mathcal E,\qquad
 \mathcal E=\frac12\sum_i\int_1^p(g^2-g_0^2)\frac{\dd u}u .
\]
The weight functions are fixed before choosing the nodes. The nonnegative
error satisfies, for $n$ layers,
\begin{equation}\label{gaperr}
 \mathbb E\,1_{\mathcal D}\mathcal E
 \le\frac12 n\log p\big(t^2+k^2+k\rho(1+\lambda/2)\lambda^2\big).
\end{equation}
When $2\rho(1+\lambda/2)\le1/2$, \eqref{gapmoments} gives
the alternative bound $\tfrac12 n\log p\,(k^2+6t^2)$,
independent of the atom size within this range.

\subsection{Removing one observation before averaging}
\sectionopening{Lemma~\ref{conditionalinterpolant} passes from the fixed family in \eqref{fixedaverage} to an interpolant depending on the observations.}

\additionalresult
\begin{lemma}\label{conditionalinterpolant}
Let $\theta_1,\ldots,\theta_k$ be independent copies, each giving a node $v_j$
and a datum $z_j$ of norm at most $L_0$. Fix a set of allowed nodes
$\mathcal V$ and let $\mathcal A$ denote distinctness with all nodes
in $\mathcal V$. Write $W$ for the interpolating family on this event.
For a family $U$ write $I_v(U;z)$ for its jet functional and $D_U$
for its integrated defect. Assume $\Psi_v$ is $L_1$-Lipschitz in
$d_*$ and that for every fixed $U$ of norm $\le kL_0$ and
$\mathcal V'\subset\mathcal V$,
\begin{equation}\label{fixedaverage}
 \mathbb E_\theta 1_{v\in\mathcal V'}
       \big(I_v(U;z)-\Psi_v(U)\big)\le \epsilon_0.
\end{equation}

Then
\begin{align}
 \mathbb E\,1_{\mathcal A}\|W\|^2
 &\le\mathbb E\,1_{\mathcal A}
    \Big(\sum_j\Psi_{v_j}(W)-D_W\Big)
      +k\big(\epsilon_0+L_0(L_0+L_1)\big).\label{movingaverage}
\end{align}
\end{lemma}
\begin{proof}
Condition on all observations except $j$. If the other
nodes are distinct and admissible, set
\[
 \mathcal V'=\mathcal V\setminus\{v_i:i\ne j\}
\]
and let $U$ interpolate $(v_i,z_i)_{i\ne j}$.
Conditionally, $U$ is fixed and $\mathcal A=\{v_j\in\mathcal V'\}$.
By Proposition~\ref{intervar}, or by inserting zero at the
missing node, $d_*(W,U)\le L_0$ and $\|U\|\le(k-1)L_0$.
By \eqref{fourjet} with one test zero,
$I_{v_j}(\cdot;z_j)-\Psi_{v_j}$ changes by at most
$L_0(L_0+L_1)$. Thus, writing $\mathbb E_j$ for this conditional
expectation, \eqref{fixedaverage} gives
\[
 \mathbb E_j\,1_{\mathcal A}
  \big(I_{v_j}(W;z_j)-\Psi_{v_j}(W)\big)
 \le\epsilon_0+L_0(L_0+L_1).
\]
If two of the other nodes coincide or any lies outside
$\mathcal V$, the left side vanishes.
Sum over $j$ and use $\mathcal L_z(W)=\|W\|^2$.
\end{proof}\endgroup

\subsection{The scalar calculation for a pair of lifts}\label{liftcalc}
\sectionopening{In this subsection, we compute the two contributions of the scalar variable $u$ to the weights in \eqref{fixedaverage}.}

Here are the weights that enter \eqref{fixedaverage}. We give
the calculation since the two occurrences of $u$ in
$2\min(1,u/t)-1-2u/\lambda$ have distinct origins.
Fix $1<u<p$, $t>0$ and $\lambda=kt$. Write
$e=1/(2B)$ with $B\ge2$, and put
\[
 \alpha=\min(1,u/t),\quad r=u/\lambda,\quad
 \gamma=2\alpha-1-2r,\quad \theta=1/2+e,\quad
 \Gamma=\gamma_+ .
\]
Let $z_i$ be a decreasing nonnegative sequence, zero for
$i\ge B$, $0\le z_i-z_{i+1}\le\Gamma$. Work with $n\ge2B+3$
layers. Put
\[
 A_0=(z_0+\Gamma/2-e)_+,\qquad
 A_{i+1}=C_i=((z_i+z_{i+1})/2-e)_+ .
\]

Thus $A_i\ge C_i$, $0\le A_i-C_i\le\Gamma$.
The goal is to produce $(A,C)$, whose average is the next iterate
in Lemma~\ref{iteration}. For $\gamma<0$ the sequence is zero
and $A_0$ is unchanged if $\Gamma$ is replaced by $\gamma$.
One identity used for the lower estimate is
\begin{align}
 \sum_{i<n}\big((2z_i+1)C_i+(z_i+\alpha-r)(A_i-C_i)
            -\theta(A_i+C_i)\big)
     =\sum_{i<n}(A_i^2+C_i^2).\label{pairnorm}
\end{align}
The coefficient of $A_0$ is $z_0+\gamma/2-e$. The combined
coefficient of $C_i=A_{i+1}$ is $z_i+z_{i+1}-2e$.
Use $x x_+=x_+^2$ and $C_{n-1}=0$.

For the upper estimate we introduce a second pair $(P,Q)$.
Set
\begin{align*}
 T_0&=\min\{(1-\Gamma)/2,z_0+1-\theta\},\\
 T_{i+1}&=\big(T_i+\min(0,z_i+z_{i+1}-2e)\big)_+,\\
 R_i&=\begin{cases}
      T_i&\alpha-r<T_i,\\
      \min(T_i,r)&\alpha-r\ge T_i,
     \end{cases}\\
 Q_i&=R_i+\sum_{i<j<n}(T_j+R_j),\qquad P_i=Q_i+T_i-R_i .
\end{align*}
These $T_i$ decrease, lie in $[0,(1-\Gamma)/2]$ and vanish
for $i\ge n-1$. Indeed from $i=\lceil B\rceil$ the
decrement is $2e=1/B$ until zero. At most
$\lceil B/2\rceil$ such steps suffice since $T_i\le1/2$,
and $\lceil B\rceil+\lceil B/2\rceil\le n-1$.
In particular $P_{n-1}=Q_{n-1}=0$.

The additional cap $z_{i+1}+1-\theta$
is automatic. Indeed if $T_i$ exceeds this cap then
\[
 z_{i+1}<e-\Gamma/2,\qquad z_i\le z_{i+1}+\Gamma<e+\Gamma/2,
 \qquad T_i+z_i<\tfrac12+e=\theta.
\]
Thus $z_i+z_{i+1}<2e$ and
\[
 T_{i+1}=(T_i+z_i+z_{i+1}-2e)_+
 \le \theta+z_{i+1}-2e=z_{i+1}+1-\theta .
\]
If $T_i$ is already below the cap, use $T_{i+1}\le T_i$.
The arrays $P_i,Q_i$ vanish beyond the last layer and satisfy
\[
 0\le P_{i+1}\le Q_i\le P_i\le n,\qquad
 Q_i-Q_{i+1}=R_i+T_{i+1},\quad P_i-Q_{i+1}=T_i+T_{i+1}.
\]
Also $P_i-Q_i\le 1-\alpha$, since a positive difference requires
$R_i=r$ and $T_i\le1-\alpha+r$.

Add the reversed pair $(Q,P)$ to $(z+1,z)$, and average
neighboring entries as follows:
\[
 a'_i=z_i+1+Q_i,\quad c'_i=z_i+P_i,\qquad
 \widehat a_0=a'_0,\qquad
 \widehat c_i=\widehat a_{i+1}=(c'_i+a'_{i+1})/2 .
\]
For this formula include the formal entry $a'_n=1$.
We have $a'_{i+1}\ge c'_i$ by $T_i+T_{i+1}\le1-\Gamma$.
Both original weight functions decrease and $a'_i\ge c'_i$. Thus the averaged
weight functions interlace and are at least $1/2$. Define
\[
 X_i=(\widehat a_i-\theta)_+,\qquad
 Y_i=(\widehat c_i-\theta)_+.
\]

Then
\begin{equation}\label{XY}
 X_i=P_i+A_i+R_i,\qquad Y_i=Q_i+C_i-R_i.
\end{equation}
For $i=0$, $z_0+1-\theta=T_0+A_0$. For every $i$,
\[
 \widehat c_i-\theta
 =Q_{i+1}+(T_i+T_{i+1}+z_i+z_{i+1}-2e)/2 .
\]
Put $s_i=z_i+z_{i+1}-2e$. For $s_i\ge0$ the last
term is $T_{i+1}+C_i$. For $s_i<0<T_i+s_i$ it
is $T_{i+1}$. If $s_i<0$ and $T_i+s_i\le0$,
then $T_{i+1}=Q_{i+1}=0$ and the positive part vanishes.
Thus $Y_i=Q_{i+1}+T_{i+1}+C_i=Q_i+C_i-R_i$. This proves \eqref{XY}, using $Y_i=X_{i+1}$.

In particular $d_i=X_i-Y_i=T_i+R_i+A_i-C_i\in[0,1]$. The
deterministic part of the rational-map gap is
\begin{equation}\label{scalartransfer}
 \big(2\min(d_i,\alpha)-d_i-2r\big)_+
       =P_i-Q_i+A_i-C_i .
\end{equation}
If $T_i>\alpha-r$, then $\Gamma=0$, $d_i=2T_i$ and both sides
are zero. Otherwise $d_i\le\alpha$ when $\Gamma=0$ since
$R_i\le r$. For $\Gamma>0$ use
$d_i\le1-\alpha+r+r+\Gamma=\alpha$.
When $T_i\ge r$ the formula follows from $R_i=r$. When $T_i<r$
we need $A_i=0$. Indeed if $A_i>0$ then $A_0>0$, $\gamma>0$,
$T_0=1-\alpha+r\ge r$ and all decrements up to $i$ are zero.
This proves \eqref{scalartransfer} in every case.

\subsection{Test families made from spare nodes}
\sectionopening{In this subsection, we use the independent extensions of Section~\ref{jetrules} to construct tests at unused projective nodes.}

All inner products of arrays are summed
over the $n$ layers, as in Section~\ref{varydigit}.
Fix $K\ge3$ spare directions $\mathcal N'$ disjoint
from the allowed set $\mathcal V$, before drawing the
samples, and write $\epsilon=1/K$. A draw outside
$\mathcal V$ is excluded by the event $\mathcal A$. For interlacing $B_i\ge D_i\ge B_{i+1}$
put $G_i=B_i-D_i$ and $m(B,D)=\int_*(B+D)$.
The desired family $J(B,D)$ has evaluation within
$\sqrt2\,\epsilon\|G\|_2+\delta$ of $Z_s(B,D)$ at every rational
direction $s$, for arbitrarily small $\delta>0$.

Use Input~\ref{unitdigit} at the spare nodes and
Input~\ref{indjets}. We give the two constant tests explicitly.

\begin{lemma}\label{spareprefix}
Under the array and observation rules of
Sections~\ref{singlevarproof}--\ref{sampleproj}, each
$\mathcal J_{i,U}$ satisfies the following estimates.
\begin{enumerate}
\item A constant positive observation pairs nonnegatively
with the family. The specified opposite of a full subbox
pairs at least $-(2i+1)\ell_U$ with it. For a common
array in both directions the corresponding bounds are
zero and minus its total mass.
\item For any two nonnegative decreasing weight functions $a,c$,
the pairing with $\underline{Z_v(a,c)}$ is at least
\[
 \sum_{j<i}\langle a_j+c_j,w_U\rangle+
                   \langle\min(a_i,c_i),w_U\rangle .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
By \eqref{constantjet} it suffices to test against each
$b_w$ separately. Its two components are supported on
independent uniform coordinates with masses $(i+1)\ell_U$
and $i\ell_U$ by \eqref{zgram}.

Apply \eqref{shearpositive}
and the subbox estimate following it to each component,
then \eqref{super}. The proof for a common array is the
same. This uses the specified complement when the subbox
is transported. The positive estimate applies also to an
independent extra observation.

For the second assertion a direct subtraction of the
coordinatewise minimum need not give decreasing arrays.
For instance $(3,2,0)$ and $(3,1,0)$ would give
$(0,1,0)$ on the first coordinate. Instead round down to
multiples of $1/M$. At height $l/M$, $l\ge1$, partition
the scalar interval by the two initial segment lengths
\[
     j=\#\{d:a_d\ge l/M\},\qquad
     k=\#\{d:c_d\ge l/M\}.
\]
On one piece $V$ the two arrays are now indicators of
initial segments of lengths $j,k$ times $1_V$. Put the longer
initial segment first, exchanging the coordinates if necessary.

If its direction differs from $w$, \eqref{arraycross}
gives pairing with $b_w$ equal to
\[
 \big(\min(j,i)+\min(k,i)+1_{\{\min(j,k)>i\}}\big)
                      \ell_{U\cap V}.
\]
Indeed the longer initial segment meets $i$ digits and the shorter
meets $i+1$. For coincident directions the longer initial segment
meets $i+1$ digits, giving at least this value.
Here $b_w$ is interlacing, so its lift can be chosen to
agree with that of the longer initial segment by \eqref{arrayshear}.

The initial segment pairs sum in the original two-coordinate flat
to the rounded pair after division by $M$. Superadditivity
in \eqref{super} therefore gives a lower bound by the sum
of these expressions divided by $M$. The last indicator
counts exactly the levels present in both weight functions at digit
$i$. Let $M\to\infty$ by the pairing distance bound and
logarithmic $L^2$ convergence, truncating first if necessary.
\end{proof}

For sums of families we use \eqref{super} on the family
cone in either argument.

For any finite list of tests $Z_v(a,c)$ off $\mathcal N'$ with
$a_i\ge c_i$, choose $0\le h_i\le\min(u,a_i-c_i)$, allowing
$h_i=0$ where $G_i=0$. Suppose for each test either
$h_i\le a_{n-1}$ for all $i$, or $a,c$ interlace.
Then with arbitrarily small additive error per test we have
\begin{align}
 \mathcal L_{\rm tests}(J(B,D))\ \ge\
 &\sum_v\left(\langle a+c,D\rangle+
          \langle c+(1-4n\epsilon)h,G\rangle\right)
           -\langle u,G\rangle .\label{sparetest}
\end{align}
The letter $u$ in the last pairing denotes the function $u$ on
every layer. We can use the same family for all subsets of the
finite list. It pairs with a constant positive observation at
least $-\delta$, and with any of the given constant opposite
observations at least $-m(B,D)-\delta$.

To see this first work on a finite partition into cells $U$,
with $\sup U/\inf U\le 1+\delta'$ and $G_i/u$ constant there.
Put $\varphi_i=D_i-\sum_{j>i}G_j$. Then
$\varphi_i-\varphi_{i+1}=D_i-B_{i+1}\ge0$, and $\varphi_{n-1}\ge0$.
Take the sum of the constant pair $(\varphi,\varphi)$ and
$\mathcal J_{i,U}$ with coefficients $(G_i/u)|_U$.
Its evaluations have weights $B_i-\epsilon G_i,D_i+\epsilon G_i$.
The total mass of the combination is $m(B,D)$, proving the
observation bounds. Moreover
\[
 D_{\mathcal J_{i,U}}
 \le (1-2\epsilon)\kappa_U\le\kappa_U
\]
by the upper bound on the jets of $b_v$ and the interpolation
equality in Lemma~\ref{lowerunit}. The coefficient sum of the
upper bounds is $\langle u,G\rangle$.

We detail the jet increment for one block. Refine the partition to
approximate $h_i$ from below on $U$ by a constant $b\le\inf U$.
In the first case remove $b1_U$ from all first-direction layers.
Lemma~\ref{blocktest} gives the jet on the removed part. In the
residual pair the first weight at $i$ still dominates $c_i$.
Thus \eqref{shiftjet} and the second constant test restore the
initial segment contribution except for $ib\ell_U$.

In the interlacing
case remove $(b/\sup U)b_v$ instead. This is admissible since
$c_{i-1}\ge a_i$ when $i>0$, and the first weight left at $i$
is at least $c_i$. At this off-node direction use radial contact
\[
 I_v(\mathcal J_{i,U};\tau b_v)
 \ge \tau I_v(\mathcal J_{i,U};b_v)
 \ge \tau(2i+1-(2+\sqrt{4i+2})\epsilon)\kappa_U,\qquad 0\le\tau\le1 .
\]
For the last inequality use the first contact inequality of
Input~\ref{indjets} with no extension and replace the last pair
$((1-\epsilon)w_U,\epsilon w_U)$ by $(w_U,0)$, losing at most
$\sqrt{2}\epsilon\sqrt{\kappa_U}\|\mathcal J_{i,U}\|$
by \eqref{fourjet}.

Here $2+\sqrt{4i+2}\le4n$ for $i<n$.
The residual restores the initial segment except for the removed
$2i\tau\kappa_U$. Thus in either case the increment over the constant
test with $c_i$ at layer $i$ is at least
$(1-4n\epsilon-O(n\delta'))b\ell_U$.
Sum using superadditivity of $\mathcal L$ and add the constant pair.

For general weight functions approximate the ratios of all data to $u$
on a common partition by attained values as in
Section~\ref{varydigit}, retaining the inequalities, and refine
the cells in $u$. This makes the error arbitrarily small by
\eqref{fourjet}, since the family norms stay bounded. This proves
\eqref{sparetest} with the indicated tolerances.

\subsection{Exact values for the family at the spare nodes}
\sectionopening{In this subsection, we apply Theorem~\ref{orderedjet} to evaluate the tests in \eqref{sparetest} without separating the two cases.}

We give a second calculation using
Theorem~\ref{orderedjet}. It removes the two alternatives
on $h_i$ before \eqref{sparetest}. For this calculation
allow $3\le K\le p+1$ and the test point to be among
these $K$ directions. Assume $B,D$ bounded and measurable, and put
\[
       B^\circ=B-\epsilon G,\qquad D^\circ=D+\epsilon G .
\]

\begin{proposition}\label{spareexact}
The family can be taken with
\begin{align}
 J(B,D)_v&=Z_v(B^\circ,D^\circ),&
 D_{J(B,D)}&=(1-2\epsilon)\langle u,G\rangle .
                                                       \label{sparedefect}
\end{align}
For any two bounded decreasing nonnegative test arrays
$a,c$ in a fixed lifted coordinate system at $v$,
\begin{align}
 I_v(J(B,D);Z_v(a,c))
 &=\langle a,D^\circ\rangle+\langle c,B^\circ\rangle
        +(1-2\epsilon)\langle\min(a-c,u),G\rangle .
                                                       \label{sparejet}
\end{align}
These identities hold simultaneously at all rational
directions.

The two observation bounds hold with zero
tolerance.
\end{proposition}
\begin{proof}
First use a finite partition on which $G_i/u$ is
constant on each cell. Put
$\varphi_i=D_i-\sum_{j>i}G_j$, a decreasing
nonnegative array by interlacing. Use
\[
 J=\underline{Z_0(\varphi,\varphi)}
       \boxplus\mathop{\boxplus}_{i,U}(G_i/u)|_U\,\mathcal J_{i,U}.
\]
By \eqref{singlevar} and the argument of
\eqref{familycrosslower} its evaluations are as
stated. The observation bounds follow as above.
The defect is at most the right side of
\eqref{sparedefect} by Lemma~\ref{familyadd} with
no tests and by \eqref{blockdefect}.

Choose $\delta>0$ so small that $\delta G_i\le Ku$
at every digit, up to null sets. Set
\[
 H_i=2(n-i)u,\quad h_i=u1_{G_i>0},\quad
 a_i^*=\frac{H_i+\delta B_i^\circ+h_i}K,\qquad
 c_i^*=\frac{H_i+\delta D_i^\circ-h_i}K .
\]
Then $a_i^*\ge c_i^*\ge a_{i+1}^*$, since
$D_i^\circ\ge B_{i+1}^\circ$ and $H_i-H_{i+1}=2u$,
using zero extension. Where the difference is
positive it lies between $2u/K$ and $u$. In
\eqref{commonarray} the two resulting arrays are
$\gamma=\delta G$ and $H+\delta\varphi$ for the
common part. Hence the interpolant of these new
data is exactly
\[
             \mathcal B^*=\underline{Z_0(H,H)}\boxplus\delta J .
\]
The regrouping follows from preservation of the
pairings by evaluation on these sums. Only the
family $J$ is dilated here. No scaling rule for
interpolation of its inputs is used.

On one refinement write $F=\boxplus_i c_i F_i$ and
$F'=\boxplus_j d_j F'_j$ with nonnegative coefficients,
including equal arrays as constant families. The calculation
after \eqref{familycrosslower} preserves each mixed pairing,
and \eqref{evalpair} preserves the norm of every repeated
summand. Fix a rational direction $s$. Evaluation commutes with these
sums by induction on the number of terms. Indeed, for two
proper subsums the induction hypothesis identifies their
evaluations with the corresponding sums in the flat.
Superadditivity and \eqref{evalpair} then bound their pairing
below and above by the same sum of mixed pairings. Thus their
distance is preserved. Evaluation is nonexpanding, so it
carries the segment between them to the unique segment
between their evaluations with the same parameter. Homogeneity
now gives the assertion for their sum. Since all evaluated summands lie in one flat,
\[
 [F,F']\ge\sum_{i,j}c_id_j[F_i,F'_j]
 =\sum_{i,j}c_id_j((F_i)_s,(F'_j)_s)_0
 =(F_s,F'_s)_0\ge[F,F'] .
\]
Thus evaluation preserves distances between these sums.
In particular two parenthesizations with identical
evaluated sums agree.

By \eqref{arraydefect},
\[
 D_{\mathcal B^*}=\delta(1-2\epsilon)\langle u,G\rangle.
\]
It is at most $\delta D_J$ by subadditivity. Thus
the defect bound for $J$ is an equality. For a
single test $Z_v(a,c)$, superadditivity of the
objective now gives
\[
 \delta I_v(J;Z_v(a,c))\le
     I_v(\mathcal B^*;Z_v(a,c))-\langle H,a+c\rangle .
\]
Apply \eqref{unorderedformula} on the right. For these auxiliary inputs the two output arrays and their
difference are $H+\delta B^\circ$, $H+\delta D^\circ$ and
$\delta(1-2\epsilon)G$. After subtracting the constant pairing
and dividing by $\delta$ the upper bound becomes
\[
 \langle B^\circ,a\rangle+\langle D^\circ,c\rangle
 -(1-2\epsilon)\langle G,(a-c-u)_+\rangle.
\]
Use $B^\circ-D^\circ=(1-2\epsilon)G$ and
$x-(x-u)_+=\min(x,u)$, also for $x<0$.
For the
matching lower bound sum \eqref{orderedlower} and
the reversed case in Theorem~\ref{unorderedjet} on
the original components, using defect equality.
The constant summand contributes
$\langle\varphi,a+c\rangle$. This gives
\eqref{sparejet}, first with the test ratios simple
on the partition.

To justify refinements, for a disjoint subdivision
$U=\bigcup U_j$ the family $\mathcal J_{i,U}$ equals
the sum of the $\mathcal J_{i,U_j}$. Indeed apply
\eqref{commonarray} to the defining inputs $b_v$
on the finer partition. There the only nonzero
difference is $w_U$ at digit $i$, so the coefficient
array at that digit is $K w_U$ and the common
part vanishes.

Divide the equality of families by
$K$. Thus all finite lists can be placed on one
partition. The inner product of any two resulting
families equals that of their evaluations, by the
same preservation argument and ordinary addition
of the coefficients on each common component.

For general data approximate $B_i/u,D_i/u$ by
simple functions taking attained vectors. The
preceding isometry makes the families Cauchy.
Pass to the evaluations, the observation bounds
and \eqref{sparejet} by continuity, using
\eqref{fourjet} also for approximation of the tests.
Lower semicontinuity gives the upper bound on the
limiting defect. To force equality use $a_i=p$,
$c_i=0$ for $0\le i<n$ in \eqref{sparejet}. Apply
the second bound in \eqref{twoev} at any different
direction. Its ordinary pairing is $\langle a,D^\circ\rangle$,
so the defect is at least $(1-2\epsilon)\langle u,G\rangle$.
\end{proof}

In particular, if $0\le h\le\min(a-c,u)$, then
\[
 \epsilon(a-c)+(1-2\epsilon)\min(a-c,u)
                             \ge(1-\epsilon)h .
\]
Summing \eqref{sparejet} and subtracting
\eqref{sparedefect} proves \eqref{sparetest} with
$1-\epsilon$ in place of $1-4n\epsilon$ and with
defect term $(1-2\epsilon)\langle u,G\rangle$.
No error per test is needed in this version.

\subsection{Compensating a change of the data}
\sectionopening{In this subsection, we combine the scalar products of Section~\ref{liftcalc} with the tests at unused nodes to bound the change in the interpolation functional.}

Use the arrays of Section~\ref{liftcalc} as functions of $u$. Put
\[
 J=J(P,Q),\quad J'=J(A,C),\quad
 E_0=\|A\|_2^2+\|C\|_2^2,\qquad E_1=\|P\|_2^2+\|Q\|_2^2 .
\]
Here $E_0,E_1$ are local energies. Throughout this calculation take
$n\log p,n,\sup z_i\le S$, $t\ge1$, $K\ge S^{100}$, and choose
the approximation errors in the tests $\le S^{-100}$.
Then all unscaled pairs have norm $O(S^2)$ by integration on
$(1,p)$, and the errors in evaluation of $J,J'$ are $O(S^{-98})$.

For $\mathcal N$ any $k$ distinct allowed nodes, at node $v$ use
the coordinate system $E+\tilde v F,F$ of Section~\ref{varydigit}. When a
pair does not interlace we keep the lift $\tilde v$ as part of
the data. The three consequences of \eqref{sparetest} are
\begin{align}
 \mathcal L_{tZ_v(z+1,z),\ v\in\mathcal N}(J')
    &\ge\lambda(E_0+\theta m(A,C)-O(S^{-90})),\label{test1}\\
 \mathcal L_{tZ_v(X,Y),\ v\in\mathcal N}(J)
    &\ge\lambda(E_1+\langle A,P\rangle+
         \langle C,Q\rangle-O(S^{-90})),\label{test2}\\
 I_v(J;tZ_v(a',c'))-D_J
    &\ge t\big(\langle a',Q\rangle+
              \langle c',P\rangle-O(S^{-90})\big).\label{test3}
\end{align}
Here $z+1$ and $a'$ are truncated after $n$ layers.

For \eqref{test1} use $h_i=t\alpha$ and \eqref{pairnorm}.
For \eqref{test2} use $h_i=t d_i$ where $P_i>Q_i$, zero elsewhere.
Indeed $P_i>Q_i$ implies $R_i=r$, $d_i\le\alpha$ and
$(X_i-P_i-A_i)P_i+(Y_i-Q_i-C_i)Q_i=r(P_i-Q_i)$.
The $r$ cancels the defect term after multiplication by $\lambda$.
For \eqref{test3} use $h_i=t\alpha$ since $a'_i-c'_i\ge\alpha$
and $a'_{n-1}=1$. Here $t\alpha=u$ wherever $P_i>Q_i$,
again cancelling the defect. All the losses from $4n/K$ after
division by $\lambda$ or $t$ are $O(S^{-90})$, since $h_i\le t$.

Here are the exact terms for the choice in
Proposition~\ref{spareexact}. Put $H=P-Q$, $D=A-C$,
and use $\lambda=kt$. Write $\mathcal L_1,\mathcal L_2$
for the two objectives on the left of
\eqref{test1} and \eqref{test2} respectively, including
the indicated family in each. Then
\begin{align}
 \lambda^{-1}\mathcal L_1
     &=E_0+\theta m(A,C)-\epsilon\langle\Gamma,D\rangle ,
                                                     \label{exacttestone}\\
 \lambda^{-1}\mathcal L_2
     &=E_1+\langle A,P\rangle+\langle C,Q\rangle
                         -\epsilon\langle H+D,H\rangle ,\label{exacttesttwo}\\
 t^{-1}\big(I_v(J;tZ_v(a',c'))-D_J\big)
     &=\langle a',Q\rangle+\langle c',P\rangle
                       +\epsilon\langle 1-H,H\rangle .\label{exacttestthree}
\end{align}
Indeed on $D_i>0$ the correction to the coefficient
$z_i+\alpha-r$ in \eqref{pairnorm} is
$\epsilon(1-2\alpha+2r)=-\epsilon\Gamma$.

On $H_i>0$, $\min(td_i,u)=td_i$ and
$d_i-2r=H_i+D_i$. Thus the coefficient of $H_i$
in the second test changes from $X_i-r$ to
$X_i-r-\epsilon(d_i-2r)$. In the third test
$t(a'_i-c'_i)=t(1-H_i)\ge t\alpha=u$ on this
support. The last term of \eqref{sparejet} then
cancels the entire defect. All three calculations
use the same $K$ spare directions.

We explain the compensation by the second family $J$.
Let $R$ be a positive independent extension,
$O$ an opposite observation, and set
\[
 b=t((Z_v(z+1,z)\boxplus R)\boxplus\theta O),\qquad
 b'=t((Z_v(a',c')\boxplus R)\boxplus\theta O).
\]
Use the following compatibility at a different direction $w$:
\begin{equation}\label{oppcompat}
 (b,J_w)_0\le t\big(\langle z+1,Q\rangle+\langle z,P\rangle
                    -\theta m(P,Q)+O(S^{-70})\big).
\end{equation}

For exact data this uses the mixed pairing, independence of $R$
and opposite pairing equal to minus the total mass against the
pair at $w$. It requires compatibility with addition of the opposite
observation. We retain it as a hypothesis for the chosen coupling.
The one-node interpolation of $b$ evaluates to $b$ off $v$, so
Lemma~\ref{crossfamily} and the evaluation inequality for the
pairing give $I_v(J;b)-D_J\le (b,J_w)_0$.

For $b'$ use \eqref{test3}, \eqref{shiftjet} and the lower bounds
for observations. The term $-\theta m(P,Q)$ cancels, giving
\[
 I_v(J;b')-I_v(J;b)\ge t(E_1-O(S^{-70})).
\]
Indeed $(a',c')-(z+1,z)=(Q,P)$. Also
$\operatorname{dist}(b',b)\le t\sqrt{E_1}$ by contraction.

The following simple observation propagates the last estimate to
every family $U$. If $f$ is homogeneous and $L$-Lipschitz, then
for any $s>0$,
\[
 f(J)-s f(U)\le Ld_*(J,sU)
       \le\tfrac12(L^2+\|J\|^2-2s[J,U]+s^2\|U\|^2).
\]
It follows by minimizing after division by $s$ that
\[
 f(U)\ge [J,U]-\|U\|\sqrt{L^2+\|J\|^2-2f(J)} .
\]
Apply this with $f(U)=(I_v(U;b')-I_v(U;b))/t$ and
$L=\sqrt{E_1}$, using \eqref{fourjet} and
$\|J\|^2=E_1+O(S^{-96})$. We obtain
\begin{equation}\label{compensate}
 I_v(U;b)\le I_v(U;b')-t[J,U]+O(t S^{-35}\|U\|).
\end{equation}
Thus the reversal of the correction pair in the data produces
the pairing with the original order in the family.

For a quantitative separation of the two errors let $\eta\ge0$
measure the excess in the opposite calculation, in the sense
\begin{equation}\label{oppositeerror}
 t^{-1}(b,J_w)_0\le \langle z+1,Q^\circ\rangle+
         \langle z,P^\circ\rangle-\theta m(P,Q)+\eta ,
 \qquad P^\circ=P-\epsilon H,\quad Q^\circ=Q+\epsilon H .
\end{equation}
Here the limit family of Proposition~\ref{spareexact}
is used. By \eqref{exacttestthree}, \eqref{shiftjet}
and the observation bounds,
\[
 \begin{aligned}
 f(J)&\ge E_1+\epsilon\langle 1-H,H\rangle
                      -\epsilon\langle1,H\rangle-\eta
        = E_1-\epsilon\|H\|_2^2-\eta ,\\
 \|J\|^2&=E_1-2\epsilon(1-\epsilon)\|H\|_2^2 .
 \end{aligned}
\]
Consequently the preceding Lipschitz argument yields
\begin{equation}\label{sharpcompensate}
 I_v(U;b)\le I_v(U;b')-t[J,U]
              +t\|U\|\sqrt{2\epsilon^2\|H\|_2^2+2\eta}.
\end{equation}

For an exact product extension with a compatible full
opposite the excess is zero. For the sampled inputs
the estimate in Section~\ref{sampleproj} applies to
\eqref{oppositeerror} with the paired weights
$P^\circ,Q^\circ$ retained.

\subsection{Two lifts of a single node}
\sectionopening{In this subsection, we specify how to couple the two lifts of a node so that the comparison \eqref{compensate} applies to the sampled data.}

We now state the coupling hypotheses for this application of
\eqref{compensate}. The notation is local to a prime $p$.
An integer-valued observation $L$ gives the same partition as any
injective relabeling of its range. Let $I$ denote the full
observation on the underlying finite box, and $O$ an opposite
of $[I]$ chosen by randomizing over a finite group fixing $I$.
The actual sampled datum at $v$ is
\begin{equation}\label{sampledatum}
  b_{\rm act}=t\big((Z_v(z,z)\boxplus [L])\boxplus\theta O\big).
\end{equation}
The pair $Z_v(z,z)$ is independent of the lift and equals
$Z_0(z,z)$. Take $|[I]|,|[L]|,|O|\le S$.

\begin{arithinput}[Coupling and projection in the residue space]\label{coupleinput}
For fixed $p$ assume the following properties. Allow errors
$\le S^{-75}$ in the unscaled metric statements.
\begin{enumerate}
\item Up to total variation $O_L(S^{-30})$ the law of the
node and the entire observation map on the finite
experiment is a mixture of equally weighted pairs with
the same node. Observation maps are identified under
injective changes of their values. It suffices to couple
the parameters selecting these maps, since taking images
cannot increase total variation. Use the same $E,F$ for every pair
at this prime.
For some integral lift $\tilde v$ use independent
uniform $U,V\bmod p^{n+1}$ and two further finite
uniform coordinates $R_0,R_1$, all four jointly
independent for the given pair, with
\[
 U\bmod p^n=E+\tilde vF,\qquad V\bmod p^n=F.
\]
With $U_j=U+jpV$, $j=0,1$, the partitions $[L_j]$ approximate
$[(U_j,R_j)]$ and $[I]$ approximates $[(U,F,R_0,R_1)]$.

The opposite can be randomized independently of the pair.
For each member impose \eqref{oppcompat} with the product
opposite $O_{\mathcal B}$ defined below and the independent
extension consisting of the top digit of $U_j$ and $R_j$.
Write $\mathcal B=(U,F,R_0,R_1)$. For each pair require
a coupling of the random opposite $O$ with a uniformly
randomized product opposite $O_{\mathcal B}$ on one
finite enlargement, satisfying
\[
 d(O,O_{\mathcal B})\le S^{-75}
\]
for every outcome. The marginal law of $O$ is common
to all pairs. The law of $O_{\mathcal B}$ is that of the
full group preserving $\mathcal B$, and the two sheets
use the same $O_{\mathcal B}$. The enlargement contains
$\lceil S^{200}\rceil$ independent copies of $\mathcal B$,
jointly independent of $\mathcal B$, for each comparison.

\item Assume the midpoint rule for the $n+1$ digits of $U_j,V$.
For the pair of identical weight functions on the two coordinate systems
$(U,V),(U+pV,V)$ with weights $a',c'$, extended by $a'_n=1$,
$c'_n=0$, the midpoint averages $a'_{i+1},c'_i$ whenever
$a'_{i+1}\ge c'_i$ for all $0\le i<n$. Independent disjoint
terms contribute at half weight.
\item For the midpoint calculation use the product observation
$\mathcal B$. Write $G_{\mathcal B}$ for the group of all
permutations preserving its fibres individually on the chosen
finite enlargement. Write $O_{\mathcal B}=gO_{\mathcal B,0}$
for a fixed product opposite $O_{\mathcal B,0}$ and a uniform
$g\in G_{\mathcal B}$. On the cone of flags in
$\mathcal C_p$ fixed by the stabilizer of $\mathcal B$
on all finite refinements, assume concavity in $z$ of the averaged
jet of $t(z\boxplus\theta O_{\mathcal B})$ and cancellation
of a common half of $[\mathcal B]$ against the same half of
$O_{\mathcal B}$.
For $x=Z_v(\widehat a-1/2,\widehat c-1/2)$ let $C_e(x)$ have
entries $(\alpha-e)_+$ in the same lifted basis, where $\alpha$
runs through the two arrays of $x$. Require, uniformly in $W$,
\[
 \mathbb E_g I_v(W;t(x\boxplus e\,gO_{\mathcal B,0}))
 \le I_v(W;t C_e(x))+O_L(t S^{-75}\|W\|).
\]
Only the opposite is moved. The flag $x$ is fixed over
$\mathcal B$ and need not be fixed over $I$. By \eqref{fourjet}
and the coupling in part one, replacing $O_{\mathcal B}$ by
$O$ in this average adds at most $te\|W\|S^{-75}$.
The exact truncation formula refers to the projection
for the full stabilizer on all refinements, as in
\eqref{samplecut} and \eqref{cutextension}.
For a finite group we use the error in \eqref{sharpgroupcut}.
\end{enumerate}
\end{arithinput}
The original datum uses $O$. The two translated
positive parts in the midpoint calculation use the
same $O_{\mathcal B}$. The estimate for the finite
group concerns the projection of
$x\boxplus e O_{\mathcal B}$, and does not require
$x$ to be fixed over $I$.

It is important here to choose the lift on each sheet
before applying the jet bound. Put
\[
 v_j=\tilde v+jp,\qquad D_j=(E+v_j F,F),\qquad
 T_j=(\lfloor U_j/p^n\rfloor,R_j)\qquad (j=0,1),
\]
using the representative of $U_j$ in $[0,p^{n+1})$.
Then $U_j\bmod p^n=E+v_j F$. The pair $(U_j,V)$
is uniform by the triangular change of variables.
Thus $T_j$ is independent of $D_j$ and, writing
$Z_{v,j}$ for the two weight functions in the coordinate system $D_j$, we have
\[
 Z_v(z,z)\boxplus[(U_j,R_j)]
       = Z_{v,j}(z+1,z)\boxplus[T_j] .
\]
Indeed use invariance of the equal pair, split the
observation into its first $n$ digits and $T_j$,
and add the unit weight function on the first coordinate.

In \eqref{compensate} use $R=[T_j]$ and the coupled
opposite $O_{\mathcal B}$ in both $b$ and $b'$.
By nonexpansion the distance of \eqref{sampledatum}
from $b$ is at most
\[
 t\big(d([L_j],[(U_j,R_j)])+
                   \theta d(O,O_{\mathcal B})\big).
\]
Use the same lift on this sheet for $b$ and $b'$.
Both \eqref{sparejet} and the comparison with $J_w$
for $w\ne v$ hold in either coordinate system. For the latter,
$J_w$ interlaces, so its complementary coordinate can
be chosen to be the first coefficient vector of $D_j$.

In general $Z_{v,0}(z+1,z)$ and $Z_{v,1}(z+1,z)$
are different. Already at $z=0$ the squared distance
is $2(n-1)\log p$ by \eqref{compshear} with
$r=p$ on $\Z/p^n\Z$ and weights $1,0$.
Apply \eqref{compensate} separately to the two data.
In $b'$ the positive part before multiplication by
$t$ has the extended weight functions $a',c'$ on $(U_j,V)$
and the term $[R_j]$. Indeed $a'_{n-1}=a'_n=1$
and $c'_{n-1}=c'_n=0$, so adjoining the top digit
extends the first weight function by the full last layer.
After averaging, $\widehat a_{i+1}=\widehat c_i$
for $i<n-1$.

Thus \eqref{arrayshear} permits a common
lift in the following midpoint of the positive parts,
given by part two,
\[
 Z_v(\widehat a-1/2,\widehat c-1/2)
       \boxplus\tfrac12[(U,F,R_0,R_1)] .
\]
Indeed the extra layer of the first weight function is
$(c'_{n-1}+1)/2=1/2$ and the second has no extra digit.
At the level of partitions the shift by one layer here is
explained by
\[
 (U\bmod p^{i+2},U+pV\bmod p^{i+2})
 \ \longleftrightarrow\
 (U\bmod p^{i+2}, V\bmod p^{i+1}).
\]
The identity requires the midpoint rule to turn it into the
weights just displayed.

Write $\mathcal B=(U,F,R_0,R_1)$, and denote the two
positive parts before taking the midpoint by $x_0,x_1$.
Both are fixed over $\mathcal B$, and their midpoint is
$x\boxplus[\mathcal B]/2$, where
$x=Z_v(\widehat a-1/2,\widehat c-1/2)$.
Use the coupled opposite of Input~\ref{coupleinput}
and put $l=\lceil S^{200}\rceil$. In the finite experiment
of Section~\ref{pairedobservations} the required coupling
is obtained on the common alphabet of Section~\ref{sampleproj}.
Indeed the matched observations there agree by a partial
bijection and $|\mathcal I|\ge|\operatorname{range}\mathcal B|$.
Apply Lemma~\ref{matchedcomplements} separately for each
pair, keeping the same product opposite on its two sheets. In this experiment, for each outcome the error in the opposite is bounded by
\[
 \big(4b(2\nu)+4\nu\log(|\mathcal I|
              |\operatorname{range}\mathcal B|)\big)^{1/2}
       \ll_L S^{-99},
 \qquad \nu\ll_L S^{-200}.
\]
The two positive terms are fixed over $\mathcal B$.
We now take their translated midpoint over this observation.
Translation by $\theta O_{\mathcal B}$ is an isometry on the
splitting cone by \eqref{boxparallel}. After cancellation of
the half full observation the midpoint is $x\boxplus eO_{\mathcal B}$.
The average over the product complements therefore differs
on the upper side from the jet at $tC_e(x)$ by at most
\[
 t\|W\|e
 \sqrt{\log|\operatorname{range}\mathcal B|/(l+1)}
 \ll_L t\|W\|S^{-99}
\]
by \eqref{sharpgroupcut}. Indeed put $y=x\boxplus eO_{\mathcal B}$
and let $\Phi$ be the average of $z\mapsto I_v(W;tgz)$
over the full fibre group. The closed convex set
$\{\Phi\ge\Phi(y)\}$ is invariant. Projection of the
nearest fixed point $Q$ of $y$ onto this set is fixed
and no farther from $y$ than $Q$, hence equals $Q$.
Thus $\Phi(y)\le I_v(W;tQ)$, and \eqref{fourjet}
bounds the remaining difference by $t\|W\|d(Q,C_e(x))$. Both estimates are uniform
in $W$. If only Input~\ref{coupleinput} is assumed, use its metric
comparisons on each sheet and its midpoint and averaged jet
inequalities for the pair. By \eqref{fourjet} these replacements
contribute $O_L(t\|W\|S^{-75})$. Applying \eqref{compensate}
with \eqref{oppcompat} contributes $O(t\|W\|S^{-35})$.
The combined error within each pair is therefore
$O_L(t\|W\|S^{-35})$. This argument uses no matching of atoms
inferred from distances of flags.
In either case $C_e(x)=Z_v(X,Y)$ by \eqref{XY}.
Here $\theta=1/2+e$. The compensation term has been subtracted once
on averaging the two bounds. We conclude that \eqref{fixedaverage}
holds with
\[
 \Psi_v(W)=I_v(W;tZ_v(X,Y))-t[J,W],\quad
 L_0,L_1\ll t S^2,\quad
 \epsilon_0\ll t\lambda S^{4-30}.
\]
Indeed for a fixed family $W$ the errors within each pair are
$O(t\|W\|S^{-35})$. The indicator of any subset of allowed nodes
is the same for both members. The total variation error contributes
$O(t S^2\|W\| S^{-30})$ by the norm bounds and \eqref{fourjet}.
Use $\|W\|\le k L_0$. For the Lipschitz bound use \eqref{fourjet}
and the family pairing inequality.

\subsection{The local error of one step}
\sectionopening{In this subsection, we combine the conditional average \eqref{movingaverage} with the scalar estimate \eqref{scalartransfer} to bound the error in one iteration.}

We combine the preceding estimates. Suppose the
law of the actual data has node atoms $\le\rho$, with
\[
 k,t\ge S^{60},\qquad
 2\rho(1+\lambda/2)\le\tfrac12,\qquad
 \lambda=kt<2p .
\]
On the event $\mathcal A$ that the $k$ samples are distinct and
allowed, let $W$ interpolate \eqref{sampledatum} and $U$ interpolate
$tZ_v(X,Y)$ at the same nodes. Then
\begin{equation}\label{twolifterror}
 \mathbb E\,1_{\mathcal A}
 \operatorname{dist}(\lambda^{-1} W_o,Z_o(A,C))^2\ll S^{-26},
 \qquad o=0 ,
\end{equation}
provided zero is excluded from the allowed nodes. We include it
among the spare nodes.

In fact the variational inequality and \eqref{test2} give
\begin{align*}
 \sum_j\Psi_{v_j}(W)-D_W
 &\le [U,W]-\lambda[J,W]\\
 &\le\tfrac12\|W\|^2+\tfrac12 d_*(U,\lambda J)^2,\\
 d_*(U,\lambda J)^2
 &\le\|U\|^2-\lambda^2(E_1+
             2\langle A,P\rangle+2\langle C,Q\rangle-O(S^{-90})).
\end{align*}
The second inequality follows from the Lipschitz bound on
$[\cdot,W]$. More precisely, for the squared distance
use \eqref{exacttesttwo} and the exact norm of $J$ to get
\begin{align*}
 d_*(U,\lambda J)^2
 &\le \|U\|^2-\lambda^2\big(E_1+2\langle A,P\rangle
                               +2\langle C,Q\rangle\big)\\
 &\quad+2\epsilon\lambda^2
                    \big(\langle A-C,H\rangle+\epsilon\|H\|_2^2\big).
\end{align*}

Apply \eqref{gapmoments} with inputs $tX,tY$,
so $b=td_i\le t$ on each layer.
By \eqref{scalartransfer} the predicted gap on layer $i$ is
$\lambda(P_i-Q_i+A_i-C_i)$. The total of the two predicted
weights is $\lambda(P_i+Q_i+A_i+C_i)$ by \eqref{XY}. Thus
\[
 \|U\|^2\le\lambda^2\big(\|P+A\|_2^2+\|Q+C\|_2^2\big)
      +\mathcal E,\qquad
 \mathbb E\,1_{\mathcal A}\mathcal E
 \ll S(k^2+t^2)\ll\lambda^2 S^{-119}.
\]
The cross terms cancel. Substituting in \eqref{movingaverage},
using $k\epsilon_0\ll\lambda^2 S^{-26}$ and
$kL_0(L_0+L_1)\ll\lambda^2 S^4/k$, yields
\[
 \mathbb E\,1_{\mathcal A}
        (\|W\|^2-\lambda^2 E_0)\ll\lambda^2 S^{-26}.
\]

For the reverse comparison we can dispense with individual
extensions on the exceptional part of the law. Couple a single draw to the paired law
of Input~\ref{coupleinput} by retaining the smaller of the
two masses at each outcome and matching the remainders
arbitrarily. This coupling has disagreement probability equal to
the total variation distance~\cite[Proposition~4.7]{levin}.
Keep the same randomization of the opposite.
Repeat independently and let $N_{\rm bad}$ count the
unmatched draws. Then
\[
 \mathbb E N_{\rm bad}\ll k S^{-30},\qquad
 \mathbb E\,1_{\mathcal A}N_{\rm bad}\le\mathbb E N_{\rm bad}.
\]

On $\mathcal A$ use \eqref{test1} with the lift from the
pair on matched draws, and any lift of the actual node on
unmatched draws. On a matched draw first use \eqref{fourjet} to replace
the observation and the opposite by their coupled product
versions. The error is $O_L(tS^{-75}\|J'\|)$.
For each resulting complement the change of coordinates
fixes $\mathcal B$, hence fixes the original tests on $E,F$.
Thus Lemma~\ref{spareprefix} applies with that complement.
On the matched part \eqref{shiftjet} and
Lemma~\ref{spareprefix} bound the contributions to the jet
at $J'$ from below by $-O(t S^{-90})$ for the positive
extension and by $-t\theta(m(A,C)+O(S^{-90}))$ for the
opposite. The metric approximation contributes $O(tS^{-73})$
by \eqref{fourjet}.

For an unmatched draw the actual
datum and the corresponding test in \eqref{test1} both
have norm $O(tS^2)$. By \eqref{fourjet} their jets differ
by at most $O(tS^4)$ since $\|J'\|\ll S^2$. Thus, using
$m(A,C)\ge0$,
\begin{align*}
 [J',W]&\ge\mathcal L_{\rm act}(J')
      \ge\lambda(E_0-O(S^{-65}))-O(t S^4 N_{\rm bad}),\\
 d_*(W,\lambda J')^2
 &\le\|W\|^2-\lambda^2 E_0
       +O(\lambda^2 S^{-65}+\lambda t S^4 N_{\rm bad}).
\end{align*}

The second line uses $\|J'\|^2=E_0+O(S^{-96})$.
After division by $\lambda^2$ the last error in expectation
is $O(S^4\mathbb E N_{\rm bad}/k)=O(S^{-26})$.
Evaluation contracts distances and $J'_o$ approximates
$Z_o(A,C)$ within $O(S^{-98})$. Use
$(a+b)^2\le2a^2+2b^2$ to obtain \eqref{twolifterror}.
In particular the argument never requires a high probability
that the entire list is matched.

In the sampling construction the side length of the box
is $\lfloor Y^{1/d}S^{-200}\rfloor$.
If $\rho$ is at most the reciprocal of this length, the extra
restriction on $\rho$ is satisfied once
$Y^{1/d}\ge 4 S^{240}k(1+\lambda)$. For $k=k_0$ and
$\lambda=\lambda_l$ this follows by increasing $a_0$ in
Section~\ref{scales}, since $k_0,\lambda_l,S$ are bounded by
fixed powers of $T$ chosen before $a_0$. One can also require
$k^2\rho\ll S^{-40}$. With the law supported on allowed
nodes, collisions contribute at most $\binom k2\rho$ by independence.

\section{The paired observations over the number field}\label{pairedobservations}
\sectionopening{In this section, we give the arithmetic construction for part one of
Input~\ref{coupleinput}. This uses the prime cluster from
Proposition~\ref{cluster}. The counting argument below
uses only injectivity and a large common part of two boxes.}

Use an integral basis after the fixed automorphism, and write
$\mathcal B_D$ for the box of elements with coordinates
$0,\ldots,D-1$. Choose $\zeta\le S^{-400}$,
$Y^{1/d}\ge S^{400}$ and
\[
 N'=\max\{q_0,(2Y)^{n+6}\}\lceil S^{20}\rceil,\qquad D=YN',
 \qquad d\log D\le S/4 .
\]
Here $q_0$ is the desired output modulus, with
$\log q_0,n\log(2Y)\le\sqrt S$. The last inequality on $D$
holds eventually. Take a uniform pair $I=(W,W')$ in
\[
 \mathcal I=\{(W,W')\in\mathcal B_D^2: W'-W\in\mathfrak a\}.
\]

The box is a complete set of representatives modulo $D\mathcal O_L$,
and the quotient by $\mathfrak a$ has order $Y$ dividing $D$.
Each class has the same number of representatives. Thus
$|\mathcal I|=D^{2d}/Y$ and $W$ is uniform. Equivalently choose
one class uniformly, then two independent representatives of it.
Swapping them sends $(W,W'-W)$ to $(W+(W'-W),-(W'-W))$.
This is the symmetry used to average the two output weight functions.

By the divisibility in Proposition~\ref{cluster},
\[
          Z=\frac{m_0(W'-W)}{H_0}\in\mathcal O_L .
\]
Let $H'=\lfloor Y^{1/d} S^{-200}\rfloor$ and choose $h$ with
basis coordinates independently uniform in $1,\ldots,H'$.
Also choose a fair bit $j$. The two possibilities for the node
$a$ and observation $L$ are
\[
 (a,L)=(m_0 h,W+hZ),\qquad
 (a,L)=(H_0+m_0 h,W'+hZ).
\]
Thus $L=W+(a/H_0)(W'-W)$. The nodes have house at most $Y^2$
and are nonzero and distinct as functions of the parameters.
Indeed the two sets are separated at each embedding by the lower
bound on $|\sigma H_0|$ and the upper bound $O_L(H')$ for the
perturbation.

\subsection{The pair attached to a prime}
\sectionopening{In this subsection, we pair the observations at each prime so that their nodes agree modulo $p$ and their lifts have the separation required in Section~\ref{liftcalc}.}

Fix $p\in\mathcal S$ and use the embedding at $\mathfrak P$
to take residues, indicated by a bar when the precision is clear.
Write $B_p$ for a lift of $(H_0+m_0u_p)/p$ in $\Z_p^\times$.
The local node will be $v=\bar a/\bar B_p\bmod p$.
This is a change of projective coordinate preserving $o$.
Within each value of the bit the map from $h$ to $v$ is injective.

Indeed a nonzero difference with zero reduction would have absolute
norm at least $p$ and at most $O_L((H')^d)<p$. Consequently
$\rho\le (H')^{-d}$. There are at least $p-2(H')^d$ unused
finite nodes, enough for $\lceil S^{100}\rceil$ spare nodes.
Choose the spare directions before drawing the list. Include
zero and take the others outside the support of the node law.
Exclude these directions from the allowed set. The probability
of drawing an excluded direction among the $k$ samples is at
most $k\rho$.

At this prime couple $(0,h)$ with $(1,h+u_p)$.
The law differs from the original by $O_L(S^{-200})$ in total
variation. Indeed each coordinate of $u_p$ is $O_L(\zeta Y^{1/d})$,
and translation of a box by this vector loses a proportion
$O_L(\zeta Y^{1/d}/H')$ by a union bound on the faces.
For this pair let $L_0,L_1$ be the observations. Then
\[
 L_1-L_0=\frac{H_0+m_0u_p}{H_0}(W'-W),\qquad
 \overline{L_1}-\overline{L_0}=p\bar B_p\bar H_0^{-1}
                         (\overline{W'}-\overline W)\pmod {p^{n+1}} .
\]
In particular the nodes agree modulo $p$ and their lifts differ by
$p$ after division by $B_p$. This is where exact order one at
$\mathfrak P$ is needed.

\subsection{Coupling with a product of uniform coordinates}
\sectionopening{In this subsection, we compare the residue distribution with a product of uniform measures to check the coupling conditions of Input~\ref{coupleinput}.}

Put $r_0=\lfloor D^d/p^{n+1}\rfloor$. At the chosen place, each
residue modulo $p^{n+1}$ has
\[
 \frac{D^d}{p^{n+1}}\big(1+O(p^{n+1}/D)\big)
\]
representatives in $\mathcal B_D$. Fix all basis coordinates
except one whose image is a unit and count complete periods.
For a residue class containing $N_b$ representatives retain
exactly $\min(N_b,r_0)$ of them and give these distinct indices
between $1$ and $r_0$. Since
$N_b=D^d/p^{n+1}+O(D^{d-1})$, the discarded proportion
is $O(p^{n+1}/D)$.

The integral pair $(L_0,L_1)$ determines $(W,W')$ uniquely
by the formula for their difference. Also $L_0,L_1$ differ from
$W,W'$ respectively by vectors with coordinates
$O_L(DS^{-200})$, since $\max_\sigma|\sigma Z|\ll_L D/Y^{1/d}$.
With probability $1-O_L(S^{-200})$ both lie in $\mathcal B_D$.
The probability of landing on discarded representatives within
the two boxes is $O(p^{n+1}/D)$. For each discarded element the
other member has the same residue modulo $p$, giving at most
$2D^d/p$ choices. Divide by $D^{2d}/Y$ and use $Y\le p$.
Here and below $p^{n+1}/D\le (2Y)^{-5}$.

On the retained part we thus have an injection into the box
\begin{equation}\label{injectionbox}
 (U,V_0,R_0,R_1)\in
 \Z/p^{n+1}\Z\times\Z/p^n\Z\times\{1,\ldots,r_0\}^2,
\end{equation}
where $U=\overline{L_0}$, $V_0=\bar B_p\bar H_0^{-1}
(\overline{W'}-\overline W)\bmod p^n$, and $R_j$ is the index
of $L_j$. Indeed the two residues are $U,U+pV_0$.
The target has cardinality
\[
 p^{2n+1}r_0^2\le D^{2d}/p\le|\mathcal I|.
\]

We can therefore couple the uniform measures with agreement on
the injection except for probability $O_L(S^{-200})$. Assign
mass $1/|\mathcal I|$ to every matched pair and distribute the
remaining mass according to the unmatched marginals.
In the product box the normalized input residues are
\[
 (E^*,F^*)=(U-\tilde v V_0\bmod p^n,V_0),\qquad
 \tilde v=m_0\bar h/\bar B_p\bmod p^{n+1}.
\]
They are independent uniforms and agree on the matched part with
$(\overline W,\bar B_p\bar H_0^{-1}(\overline{W'}-\overline W))
\bmod p^n$.

Fix on a finite uniform enlargement of $\mathcal I$ a
jointly uniform pair $(E,F)$ differing from the prescribed
residues with probability $O_L(S^{-200})$. We may use the
preceding rational coupling for any one $h$. Keep this
pair for every $h$.
When the representatives are to be interchanged, take
independent uniform residues $X_p,X'_p$ conditional on their
common class, using the same complete periods on both boxes
and independent uniform corrections on the remainders. Then
$E=X_p$, $F=\bar B_p\bar H_0^{-1}(X'_p-X_p)$ have the
required product law by an invertible triangular change.
For each $h$ draw its product record from the preceding
coupling conditionally on $I$, independently of the extra
coordinates given $I$. Its pair $(E^*,F^*)$ differs from
$(E,F)$ with probability $O_L(S^{-200})$, by the two agreement
bounds. On this disagreement set redistribute the entire product
tuple conditionally to enforce equality. To justify this step,
keep the subprobability measure on the agreement set.

Subtract its marginals from the laws of $(I,E,F)$
and $(U,V_0,R_0,R_1)$ to obtain measures $\mu,\nu$.
Under $(E,F)$ and $(E^*,F^*)$ these measures have the same
image $\lambda$, since both original images were uniform.
For each pair $z$ let $\mu_z,\nu_z$ be their restrictions
to the respective fibres. Add to the retained measure
\[
 \sum_{z:\lambda(z)>0}\frac{\mu_z\otimes\nu_z}{\lambda(z)} .
\]
This restores both marginals and enforces equality of the
two pairs. The added mass $\sum_z\lambda(z)$ is exactly
the original disagreement probability. All conditionings here are on finite sets. Take
independent extra randomness over $h$ conditionally on $(I,E,F)$
and add a last independent digit to $V_0$ to obtain $V$.
For each $j=0,1$ the map
\[
 (U,V)\longmapsto (U+jpV,V)
\]
is bijective modulo $p^{n+1}$. Thus the top digit of
$U+jpV$ and $R_j$ are jointly independent of $(E,F)$,
since $(E,F)$ is determined by the first $n$ digits of
the transformed pair. This statement concerns each
sheet separately and uses the same $E,F$ on both.
Only paired samples require this construction, by the
estimate for $N_{\rm bad}$ in Section~\ref{randomgap}.

Use the part of the original partial matching on which
$(E^*,F^*)=(E,F)$ before redistribution. Its mass is
$1-O_L(S^{-200})$, since the mass removed from the original
matching is at most the probability of disagreement of
these pairs. This part is retained by the redistribution.
On this set $I$ and $(U,F,R_0,R_1)$ determine one another,
as do $L_j$ and $(U+jpV,R_j)$ for each $j$. For two finite observations
$A,B$ which determine one another off a set of probability $\nu$,
\[
 H(A\mid B)\le b(\nu)+\nu\log|\operatorname{range}A|.
\]
This follows by adjoining the exceptional indicator. The analogous
bound holds with $A,B$ exchanged. By Section~\ref{degrees} and
the triangle inequality through $[(A,B)]$ the squared observation
distance is at most twice the sum of these conditional entropies.
All logarithmic cardinalities are $O_L(S)$, hence the observation
errors are $O_L(S^{-99})$ for sufficiently large $S$.

The same
argument bounds changes from the fixed pair of residues by an
error of probability $O_L(S^{-200})$. This proves the finite
probability and observation assertions of part one of
Input~\ref{coupleinput}. We still require the opposite and fixed
part properties of that input. The existence of a joint law for
the uniform coordinates alone does not establish these properties.

\subsection{Finite error bounds for the product experiment}
\sectionopening{In this subsection, we retain the finite errors in the comparison with the product measure to quantify the local estimate \eqref{twolifterror}~(\S\ref{randomgap}).}

Write $\mathcal B$ for the full uniform observation
in \eqref{injectionbox}. Use Lemma~\ref{matchedcomplements}
and Theorem~\ref{allcomplements} below with $l$ extra
copies for each pair. No limit of groups will be needed.
Let $\tau$ be the total variation distance between the two
laws of the sheet and translation parameters before and after
the shift. Put
\[
 \begin{aligned}
 \delta&=\max_{h,j}
   \left\{d([L_j],[(U+jpV,R_j)])
       +\theta\sqrt{4b(2\nu)+4\nu\log(|\mathcal I|
                          |\operatorname{range}\mathcal B|)}\right\},\\
 \kappa&=e\sqrt{\log|\operatorname{range}\mathcal B|}.
 \end{aligned}
\]
Here $\nu\le1/4$ bounds the failure probability of each
partial bijection, and $b$ denotes binary entropy. Use the
norm bound $L_0$ for the data on both parameter sets.

In the definition of $\delta$, $L_j$ denotes the observation
on sheet $j$. Below, $L_1$ bounds the Lipschitz constants of
$\Psi_v$, and $D=A-C$ denotes the difference of the arrays
in place of the earlier box side length. Set
\[
 \begin{gathered}
 M_0=L_0/t,\qquad M=(L_0+L_1)/t,\qquad
 M_-=M_0+\|Z_0(z+1,z)\|,\\
 R_*=\delta+\sqrt2\,\epsilon\|H\|_2+\kappa/\sqrt{l+1}+2\tau M ,
 \qquad H=P-Q .
 \end{gathered}
\]

\begin{proposition}\label{finitepaired}
Under the hypotheses of \eqref{twolifterror}, the interpolant
$W$ for this sampling law satisfies
\begin{align}
 \mathbb E\,1_{\mathcal A} d_*(W/\lambda,J')^2
 &\le 2\epsilon\langle D,\Gamma-D+H\rangle
       +2\epsilon^2(\|D\|_2^2+\|H\|_2^2)
          +\frac{\mathbb E\,1_{\mathcal A}\mathcal E}{\lambda^2}
          \notag\\
 &\quad+2M_0(R_*+M/k)+2\|J'\|(\delta+\tau M_-).
                                                    \label{pairedrate}
\end{align}
The error $\mathcal E$ is the excess for $tX,tY$ in
\eqref{gaperr}.

In particular, with $K\ge S^{100}$ spare nodes, the bounds
on $L_0,L_1$ used in \eqref{twolifterror} and $l=\lceil S^{200}\rceil$,
the left side of \eqref{twolifterror} is $O_L(S^{-56})$.
\end{proposition}
\begin{proof}
For this bound it suffices that the right sides of
\eqref{exacttestone}--\eqref{exacttestthree} be lower
bounds. Indeed the ordered tests of
Theorem~\ref{orderedcertificate} apply since
$z+1\ge z$, $X\ge Y$ and $a'-c'=1-H\ge0$.
Use $J'$ for the first list and $J$ for the other
two. Their squared norms are
\[
 \|J'\|^2=E_0-2\epsilon(1-\epsilon)\|D\|_2^2,
 \qquad
 \|J\|^2=E_1-2\epsilon(1-\epsilon)\|H\|_2^2
\]
by the distance identity in that proof. The only upper
jet bound for the compensation is the second inequality
in \eqref{twoev} for the uncorrected datum.

First use the shifted parameter law. For each pair couple
the two random complements as in Lemma~\ref{matchedcomplements}.
Replacing the two observations and the opposite by their
product versions changes each datum by at most $t\delta$.
This estimate holds for every outcome of the two coupled
permutations.

For each $j$ separately the map
\[
 (U,F,R_0,R_1)\longmapsto(E,F,T_j,R_{1-j})
\]
is a bijection of product alphabets. Indeed, writing
$T_j=(d_j,R_j)$, recover $U$ modulo $p^{n+1}$ as
\[
 U=\big((E+v_j F)\bmod p^n\big)+p^n d_j-jp F .
\]
The last digit of $V$ is unnecessary. In particular
$T_j$ is independent of $(E,F)$, and
$x_j=Z_{v,j}(z+1,z)\boxplus[T_j]$ and $J_w$
are fixed over $\mathcal B$. For $w\ne v$,
\eqref{boxparallel}, \eqref{arraycross} and
Proposition~\ref{spareexact} give, for every fibre permutation $g$,
\[
 \begin{aligned}
 (x_j\boxplus\theta\,gO_{\mathcal B,0},J_w)_0
  &=(x_j,J_w)_0-\theta([\mathcal B],J_w)_0\\
  &=\langle z+1,Q^\circ\rangle+\langle z,P^\circ\rangle
         -\theta m(P,Q).
 \end{aligned}
\]
Here the unused coordinate $R_{1-j}$ contributes zero
to the pairing with $J_w$, and $P^\circ+Q^\circ=P+Q$.
Thus $\eta=0$ in \eqref{oppositeerror} on the product
experiment. Apply \eqref{sharpcompensate} with the same lift
in $b$ and $b'$ on each sheet.

For a fixed test family $V_*$ average on the two sheets
using the same product opposite. The positive weight functions
are fixed over $\mathcal B$, so translation preserves
the midpoint. Apply \eqref{offsetmidpoint}, cancel
half the full observation of $\mathcal B$, then average
over its full group of fibre permutations. The remaining
positive part is on $E,F$ with entries
$\widehat a-1/2,\widehat c-1/2$.

Write $y=x\boxplus eO_{\mathcal B,0}$ for the
remaining datum before multiplication by $t$,
$G_{\mathcal B}$ for the fibre group and
$Q=\Pi_{G_{\mathcal B}} y$. For this fixed $V_*$ put
\[
 \Phi(z)=\frac1{|G_{\mathcal B}|}
           \sum_{g\in G_{\mathcal B}}I_v(V_*;t g z).
\]
By \eqref{fourjet} and the concavity proved after
\eqref{shiftjet}, $C=\{z:\Phi(z)\ge\Phi(y)\}$ is
closed, convex and invariant. The projection of $Q$
onto $C$ is fixed and is at distance at most $d(y,Q)$
from $y$, since $y\in C$. Uniqueness of the nearest
fixed point gives $Q\in C$. Hence
\[
 \Phi(y)\le I_v(V_*;tQ)
 \le I_v(V_*;t\xi)+t\|V_*\|d(Q,\xi),
\]
where $\xi$ denotes the truncated datum of
Theorem~\ref{allcomplements}. This argument requires no
invariance of the test.

By concavity and
\eqref{sharpgroupcut} the last average contributes at most
$t\|V_*\|\kappa/\sqrt{l+1}$ above the jet on $t Z_v(X,Y)$.
Both sheets have the same indicator for every allowed
subset. On restoring the original parameter law the
change in the expectation of the jet minus $\Psi_v$
is at most $2\tau t M\|V_*\|$, since both functionals
vanish at zero. This proves \eqref{fixedaverage} with
$\epsilon_0=t k L_0 R_*$.

Apply \eqref{movingaverage} and the squared distance
estimate following \eqref{twolifterror}. The resulting
upper estimate is
\begin{align*}
 \mathbb E\,1_{\mathcal A}(\|W/\lambda\|^2-E_0)
 &\le 2\epsilon\Pr(\mathcal A)\big(\langle D,H\rangle+
                              \epsilon\|H\|_2^2\big)\\
 &\quad+\lambda^{-2}\mathbb E\,1_{\mathcal A}\mathcal E
                       +2M_0(R_*+M/k).
\end{align*}
For the lower estimate couple the original parameters to
the shifted ones with failure probability $\tau$ per draw,
using the original group marginal also on failures.

Let $F_j$ be the indicator of failure of the $j$th
coupling. With the prescribed lift on success and any
lift of the actual node on failure, put
$z_j^0=tZ_{v_j}(z+1,z)$. Then
\[
 I_{v_j}(J';b_{{\rm act},j})
 \ge I_{v_j}(J';z_j^0)-t\theta m(A,C)
          -t\|J'\|(\delta+F_jM_-).
\]
On success the positive extension contributes a nonnegative
pairing and the opposite contributes at least $-t\theta m(A,C)$
by \eqref{shiftjet} and Lemma~\ref{spareprefix}. On failure
the norm comparison alone gives the bound with loss
$t\|J'\|M_-$, and we may further subtract $t\theta m(A,C)$.
Sum over the nodes, subtract $D_{J'}$ once, and use
$\mathbb E\,1_{\mathcal A}\sum_j F_j\le k\tau$.
Thus \eqref{exacttestone} gives
\[
 \mathbb E\,1_{\mathcal A}
  \big(E_0-[J',W/\lambda]\big)
 \le\epsilon\Pr(\mathcal A)\langle\Gamma,D\rangle+\|J'\|(\delta+\tau M_-).
\]

Combine these estimates with
$\|J'\|^2=E_0-2\epsilon(1-\epsilon)\|D\|_2^2$.
The deterministic terms in the squared distance sum to
\[
 2\epsilon\Pr(\mathcal A)
 \left(\langle D,\Gamma-D\rangle+\langle D,H\rangle+
            \epsilon(\|D\|_2^2+\|H\|_2^2)\right).
\]
Since $0\le D\le\Gamma$ and $H=P-Q\ge0$ by
Section~\ref{liftcalc}, we may now bound $\Pr(\mathcal A)$
by one.

In the present boxes $\nu,\tau\ll_L S^{-200}$,
$\delta\ll_L S^{-99}$, $\kappa\le\sqrt S$,
$\|D\|_2,\|H\|_2\le\sqrt S$ and $M,M_-\ll S^2$.
Thus $R_*\ll_L S^{-99}$. Since $\epsilon=1/K\le S^{-100}$,
the two terms involving $\epsilon$ in \eqref{pairedrate}
are $O(S^{-99})$ by Cauchy--Schwarz and $\|\Gamma\|_2\le\sqrt S$.
By \eqref{gapmoments} the normalized gap error is
\[
 O\big(n\log p\,(k^{-2}+t^{-2})\big)=O(S^{-119}).
\]
The term $2M_0 M/k$ is $O(S^{-56})$.
Finally evaluation contracts distances and the exact
distance of $J'_o$ from $Z_o(A,C)$ is
$\sqrt2\,\epsilon\|D\|_2$ by Proposition~\ref{spareexact}.
\end{proof}

\section{Heights of sums and reduction of distances}\label{heightaddition}
\sectionopening{In this section, we give the estimates used in
Lemma~\ref{globaldistance} and in the construction of the global
datum at the sampled nodes.}

We give a direct argument using binary subdivision of integral
weights. We use the degree rules of Section~\ref{degrees}, the
metric cone structure on flags, and the common splitting rule
for two flags. On a common splitting the operation $\boxplus$
adds weights.

Equivalently, for integral flags $x,y$ its step
at $b$ is the sum of $x(i)\cap y(j)$ over $i+j=b$. This rule
and the closure of the word class under these operations
follow from \eqref{gridflag}. In particular the four
roundings in the recursion below are increasing functions
of the two original weight variables. No subspace
complements are needed in that recursion.

\subsection{Two subobjects and two flags}
\sectionopening{In this subsection, we use the dimension formula \eqref{gridflag} to pass from the change of an intersection under reduction to the loss for two flags.}

For two subobjects $U,V$ in a single coefficient object, put
\[
 \delta_P(U,V)=\operatorname{rk}(r_P U\cap r_P V)
                    -\operatorname{rk}(U\cap V).
\]
This is the rank drop for $(x,y)\mapsto x-y$ on $U\times V$.
In the field model take $h=h_L$ from \eqref{hregular}.
Apply the field form \eqref{commoncut} of \eqref{matrixcut}
to $T=(1,-1)$ on $U\times V$. Its image is $U+V$ and its
kernel projects isomorphically onto $U\cap V$. Hence
\eqref{fieldprojection} and \eqref{embedloss} give
\[
 h_L(U\cap V)\le h_L((U\times V)\cap\ker T),\qquad
 \frac1d\sum_{P\in\mathcal S}(\log P)\delta_P(U,V)
 \le\mathcal L_L(T,U\times V).
\]
Indeed the reduced image of the product under $T$ is
$r_P U+r_P V$, and one takes the chosen embedding at each
split prime. By additivity on products,
\begin{align}
 h(U+V)+h(U\cap V)
 +\frac1d\sum_{P\in\mathcal S}(\log P)\delta_P(U,V)
 \le h(U)+h(V)+C_L .\label{hsubmod}
\end{align}
In particular the additive error is independent of the two
subobjects. The estimates below apply to finite flags of
words over $L$, including those obtained by interpolation
at nodes in $L$.

Here and below we take one residue embedding at each
split prime $P\in\mathcal S$ and use the same word
height for all the pairs. In the probability estimates
$P$ has mass $(\log P)/\Lambda$. A finite flag in a
height estimate has steps in the generated word system.

For a finite real filtration take
$H(x)=\int h(x(t))\dd t$, using the zero heights of the two
extreme steps. Suppose the weights $a_i$ of $x$ and $b_j$ of $y$
lie in $I=[u,u+A]$ and $J=[v,v+B]$, respectively. Let
$M_{ij}=p_{ij}-p_{ij}^{(P)}$ be the difference of the two
arrays in \eqref{gridflag} before and after reduction. Preservation
of the ranks of the individual steps gives
$\sum_jM_{ij}=\sum_iM_{ij}=0$ for the respective horizontal lines and columns.

Thus
\begin{align}
 D_P(x,y)&=\operatorname{dist}(x,y)^2-
          \operatorname{dist}(r_P x,r_P y)^2\notag\\
   &=\sum_{i,j}M_{ij}(a_i-b_j)^2
     =-2\sum_{i,j}M_{ij}(a_i-u)(b_j-v)\notag\\
   &=2\int_{I\times J}\delta_P(x(s),y(t))\dd s\dd t\ \ge0.
   \label{jointwidthloss}
\end{align}
Indeed the integrand is $-\sum_{a_i\ge s,\,b_j\ge t}M_{ij}$.
The loss is therefore invariant under separate translations
of the weights. Put $U=x(s)$, $V=y(t)$. Integrating
\eqref{hsubmod} over the same rectangle gives
\begin{equation}\label{widthloss}
\begin{split}
 &\sum_{P\in\mathcal S}(\log P)D_P(x,y)
   +2d\int_{I\times J}\big(h(U+V)+h(U\cap V)\big)\dd s\dd t\\
 &\hspace{35mm}\le 2d\big(BH(x)+AH(y)+AB C_L\big).
\end{split}
\end{equation}
If one interval has length zero, the corresponding flag has
height zero and both sides vanish. Taking $A,B\le 2R$ and
using the nonnegativity of \eqref{hregular}, we obtain
\begin{align}
 \sum_{P\in\mathcal S}(\log P)D_P(x,y)
   &\le 4dR\big(H(x)+H(y)+2C_L R\big).\label{directloss}
\end{align}
For \eqref{redloss} take the given finite rational approximations
themselves and put $f_0(P)=D_P/(8R)$.

For $0<\xi\le R$ and
$C_0\ge C_L$ the resulting bound is at most
\[
 \tfrac d2(B_1+B_2)+d C_L R
 \le d(B_1+B_2+2C_0R^2/\xi).
\]
If the original points were specified up to errors $e_1,e_2$,
the resulting distances from them are at most $e_1,e_2$.

Let $m(x,y)$ denote the midpoint. The CAT$(0)$ inequality
applied to $r_Pm(x,y)$ and the two reduced endpoints gives
\[
 \operatorname{dist}(r_Pm(x,y),m(r_Px,r_Py))^2
 \le\frac{D_P(x,y)}4 .
\]
Here we used nonexpansion for the two distances to the midpoint.
By homogeneity,
\begin{equation}\label{sumred}
 \operatorname{dist}\big(r_P(x\boxplus y),r_Px\boxplus r_Py\big)^2
           \le D_P(x,y).
\end{equation}
No identity commuting reduction with arbitrary sums is needed.

\subsection{A binary recursion}
\sectionopening{In this subsection, we apply \eqref{hsubmod} recursively at half the original weight range to bound the height of a sum of integral flags.}

For two integral flags with weights in $[0,N]$ let
$M(N)$ be a uniform allowance for
$H(x\boxplus y)-H(x)-H(y)$. The case $N=1$ uses
\eqref{hsubmod} since the two positive steps are the sum and
intersection of the two weight-one subobjects. For $N>1$ split
each weight $a$ into $\lfloor a/2\rfloor$ and
$\lceil a/2\rceil$. Denote the resulting flags by $x_-,x_+$
and similarly for $y$. Taking alternate steps gives
\[
 H(x_-)+H(x_+)=H(x),\qquad H(y_-)+H(y_+)=H(y).
\]
Put $U=x_-\boxplus y_-$, $V=x_+\boxplus y_+$.

In the common
splitting their weights $u,v$ satisfy $u\le v\le u+2$,
and $U\boxplus V=x\boxplus y$. Consequently
\[
 (x\boxplus y)(2i)=U(i)+V(i+1),\qquad
 (x\boxplus y)(2i+1)=U(i)\cap V(i+1).
\]
For example $u+v\ge2i$ iff $u\ge i$ or $v\ge i+1$ under
these restrictions. Sum \eqref{hsubmod} over $0\le i\le N$.
The extra extreme steps have height zero, so we may take
\[
 M(N)=M(\lfloor N/2\rfloor)+M(\lceil N/2\rceil)+C_L(N+1)
      \ll_L N\log(2N).
\]
Each depth contributes $O_L(N)$ and there are at most
$1+\lceil\log_2N\rceil$ depths. Translate the weights and scale
to any mesh $\delta$ with $0<\delta\le R$.

We obtain
\begin{equation}\label{meshadd}
 H(x\boxplus y)\le H(x)+H(y)+O_L(R\log(2R/\delta))
\end{equation}
when the weights of each flag of range $\le R$ are contained in
a translate of $\delta\Z$. The translates need not agree.

\subsection{A simultaneous height and reduction bound}
\sectionopening{In this subsection, we retain the local losses in the recursion for \eqref{meshadd} to estimate height and reduction distance simultaneously.}

For two subobjects and two finite flags respectively write
\[
 \partial(U,V)=r(U)+r(V)-2r(U\cap V),\qquad
 \mathfrak d(X,Y)=\int_{\R}\partial(X(t),Y(t))\dd t .
\]
Here $r$ denotes rank. By \eqref{gridflag} this is the mean
absolute weight difference on the common grid. In particular
for weights in an interval of length $D$,
\begin{equation}\label{meanrankdist}
 \operatorname{dist}(X,Y)^2\le D\,\mathfrak d(X,Y).
\end{equation}
The triangle inequality for $\partial$ follows by bounding
$r(U\cap W)$ below by $r(U\cap V)+r(V\cap W)-r(V)$.

\begin{proposition}\label{treeheight}
Take a prescribed binary sum $X$ of finite rational flags
$x_1,\ldots,x_k$ as in \eqref{meshadd}, with a common mesh
$\delta$. At each internal vertex $v$ with immediate successors $Y,Z$
write $R_v\ge\delta$ for a common bound on the ranges of
$Y$ and $Z$, counted once at $v$. Let $X_P$
be the same sum formed from $r_Px_j$ in the residue space.
Then
\begin{equation}\label{treeheightloss}
 H(X)+\frac1{2d}\sum_{P\in\mathcal S}(\log P)
                    \mathfrak d(r_PX,X_P)
 \le\sum_j H(x_j)+C'_L\sum_v R_v\log(2R_v/\delta).
\end{equation}

The second term may instead use the sum over all internal
vertices of
$\mathfrak d(r_P(Y\boxplus Z),r_PY\boxplus r_PZ)$.
\end{proposition}
\begin{proof}
First consider the elementary operation
$s(U,V)=(U+V,U\cap V)$. It is increasing in both variables
and preserves total rank. Thus it contracts the sum of the two
$\partial$ distances. Indeed apply $s$ to the componentwise
intersection of the two input pairs. The result lies below
the componentwise intersection of the two output pairs and
has the same total rank as the input intersection.

For a rational pair the inclusions
\[
 r_PU+r_PV\subset r_P(U+V),\qquad
 r_P(U\cap V)\subset r_PU\cap r_PV
\]
have the same rank difference $\delta_P(U,V)$ by modularity.
Hence the sum of the two distances between $r_Ps(U,V)$ and
$s(r_PU,r_PV)$ is exactly $2\delta_P(U,V)$. For example the
lines through $(1,0)$ and $(1,p)$ in $\Q^2$ have zero
intersection and become the same line modulo $p$. The
reduced sum loses one dimension when formed after reduction,
and the intersection increases by one. Both differences must be
counted.

Pair a rational step $U$ with one step $A_P$ at each $P$ and put
\[
 E(U,A)=h(U)+\frac1{2d}\sum_{P\in\mathcal S}
                    (\log P)\partial(r_PU,A_P).
\]
For two such pairs, contraction and the triangle inequality give
\begin{align*}
 &\partial(r_P(U+V),A_P+B_P)
       +\partial(r_P(U\cap V),A_P\cap B_P)\\
 &\qquad\le \partial(r_PU,A_P)+\partial(r_PV,B_P)
                       +2\delta_P(U,V).
\end{align*}
By \eqref{hsubmod} the last term is absorbed in the height
inequality. With the operations on $A,B$ taken componentwise,
\begin{equation}\label{pairedstepcost}
 E(U+V,A+B)+E(U\cap V,A\cap B)
                 \le E(U,A)+E(V,B)+C_L .
\end{equation}
Thus $n$ successive replacements of two entries by their sum
and intersection increase the sum of $E$ over a list by at most
$nC_L$. Permutations and the insertion or deletion of matching
extreme steps leave this sum unchanged.

At $v$ subtract from each summand its own least weight,
making the identical translation in its reductions. The
two summands may require different translations. Divide
by $\delta$ to put both integer weight lists in $[0,N]$,
$N=\lceil 2R_v/\delta\rceil$. Start with the
steps at $1,\ldots,N$ of each summand paired with their reductions.
Splitting a weight $a$ gives the two tests
\[
 \lfloor a/2\rfloor\ge i\ \Longleftrightarrow\ a\ge 2i,\qquad
 \lceil a/2\rceil\ge i\ \Longleftrightarrow\ a\ge 2i-1 .
\]
Hence the two recursive calls partition each input list. In
the notation of the binary recursion their output lengths are
$2\lfloor N/2\rfloor$ and $2\lceil N/2\rceil$. Pad the first
list to the indices $0,\ldots,N$ and the second to $1,\ldots,N+1$
with extreme steps. The $N+1$ replacements on $U(i),V(i+1)$
use each entry once and produce the steps at $0,\ldots,2N+1$.
Discard the two extremes. The same description holds at every
prime, starting with one replacement when $N=1$.

The operation count satisfies the recursion for $M(N)$ with
$C_L$ replaced by $1$. Multiply the list inequality by $\delta$
and undo the translations, adding the two shifts on the output.
The input height bound becomes $H(Y)+H(Z)$, and the output height bound is
\[
 H(Y\boxplus Z)+\frac1{2d}\sum_{P\in\mathcal S}(\log P)
       \mathfrak d\big(r_P(Y\boxplus Z),r_PY\boxplus r_PZ\big).
\]
The excess is $O_L(\delta N\log(2N))$, as in \eqref{meshadd}.
Summing over vertices cancels the internal heights and gives
the version with the sum of local errors.

Finally $\boxplus$ contracts the sum of the two input
$\mathfrak d$ distances. With $X\wedge Y$ the pointwise
intersection and $\mu$ the mean weight, one has
\[
 \mathfrak d(X,Y)=\mu(X)+\mu(Y)-2\mu(X\wedge Y),
 \qquad \mu(X\boxplus Y)=\mu(X)+\mu(Y).
\]
The first identity follows by integration from a common
lower endpoint. The second follows from \eqref{gridflag}.
The sum is increasing in each flag by its step formula,
so the same intersection argument as for $s$ applies.
Propagating the local errors to the root gives
\eqref{treeheightloss}.
\end{proof}

\proofstep{Cancellation in the plane}
Let $x_a$ have weights $1,0$ with first line
$L_a=\Q(1,a)$, and write $\mathbf c$ for the constant flag
of weight $c$. Over $\Q$ and modulo $p$ respectively the
successive sums, associated from the left, are
\[
\begin{array}{c|cc}
 \text{slopes used}&\text{over }\Q&\text{formed after reduction}\\ \hline
 0,p &\mathbf 1&2\bar x_0\\
 0,p,1 &\mathbf 1\boxplus x_1&\mathbf 1\boxplus\bar x_0\\
 0,p,1,1+p &\mathbf 2&\mathbf 2 .
\end{array}
\]
Indeed two distinct lines form a basis, so that the sum of
their flags is $\mathbf 1$. In the first and last operations
on the rational summands, reduction identifies the two
distinguished lines. Each contributes $2r(L_0)$ to the
sum of local errors, while the final discrepancy vanishes.

\subsection{Quantization and finite sums}
\sectionopening{Lemma~\ref{translatedheightmesh} gives the rounding used before iterating \eqref{meshadd} in Input~\ref{shortheight}.}

\additionalresult
\begin{lemma}\label{translatedheightmesh}
Let $x$ be a finite flag of total rank one whose steps admit the prescribed
heights and reductions. For $\delta>0$ let $x_b$ replace
each weight $a$ by $\delta\lfloor(a+b)/\delta\rfloor$,
$0\le b<\delta$. One can choose the same $b$ for $x$ and all
its permutations preserving step heights such that
\[
 H(x_b)\le H(x),\qquad \operatorname{dist}(x_b,x)\le\delta .
\]
At every prime the reduced step at $i\delta$ is
$r_P(x(i\delta-b))$.
\end{lemma}
\begin{proof}
The equality of steps follows from
$\lfloor(a+b)/\delta\rfloor\ge i\iff a\ge i\delta-b$.
Moreover
\[
 \frac1\delta\int_0^\delta H(x_b)\dd b
 =\sum_{i\in\Z}\int_{(i-1)\delta}^{i\delta}h(x(t))\dd t=H(x),
\]
since only finitely many intervals meet the nonextreme steps.
Choose $b$ with $H(x_b)\le H(x)$. The same choice
works for the stated permutations. The pointwise weight
error is at most $\delta$, which gives the distance bound
and both step inclusions between translates by $\pm\delta$.
\end{proof}\endgroup
Centering preserves height and adds at most $\delta$ of
translation if the input was centered.
This also proves the rounding assertion for one flag in part one
of Input~\ref{shortheight} whenever the stated range before rounding
is available.

Consider a prescribed parenthesized sum of $k\ge1$ centered
terms, with finite rational approximations of range and
height at most $\mathcal G$ and error $0<e_0\le1$.
The absolute mean of each approximation is at most $e_0$.
Subtract this mean, round at mesh $\delta=e_0/8$ by
Lemma~\ref{translatedheightmesh}, recenter and form the
same sum. Each leaf now has range at most
$\mathcal G+e_0+2\delta\le\mathcal G+2$. Then every partial
sum has range at most $F=k(\mathcal G+2)$ and height at most
\[
 I_0=k\mathcal G+C_0 k F\log(2F/e_0)
\]
by \eqref{meshadd}, increasing the field constant. Indeed weights
in a sum are sums of two weights, so the mesh condition persists
at every stage. Each partial sum differs from the corresponding
unrounded original by at most $k(e_0+2\delta)$ by contraction.

For the rounded sum $X$ and the local sum $X_P$ both
sets of weights are in $[-F,F]$. Apply \eqref{meanrankdist}
and \eqref{treeheightloss} with $R_v=F$. After increasing
$C_0$ in $I_0$ we obtain
\[
 \Pr_P\{\operatorname{dist}(r_PX,X_P)>e_0/4\}
 \le\frac{64dF(I_0-H(X))}{e_0^2\Lambda}
 \le\frac{e_0}4
\]
for $\Lambda\ge\mathcal G^{1000}$ in our range of parameters.
Indeed $k,e_0^{-1}\le\mathcal G$ by the size assumptions
preceding Lemma~\ref{globaldistance}, so
$F=O(\mathcal G^2)$ and $I_0=O_L(\mathcal G^3\log\mathcal G)$.

On the complement use nonexpansion at the leaves and root. This
proves the first estimate before Lemma~\ref{globaldistance}.
The proof applies as well with unequal initial height bounds, replacing
$k\mathcal G$ in $I_0$ by the sum of the height bounds.

\subsection{Adjoining a Gaussian observation and an opposite}
\sectionopening{In this subsection, we use \eqref{sumred} to bound the error introduced by adjoining a Gaussian observation to a fixed flag.}

An observation or its compatible opposite of norm at most
$\sigma\ge1$ has centered Gaussian rank law in the construction,
with the sign reversed for the opposite. Assume that reduction
preserves the observation and the indicated opposite. For
$G\ge2$ the clipping level
\[
 R_0=20\sigma(1+\log(\sigma G^2))
\]
gives error at most $G^{-3}$, by integrating the normal tail.
Indeed $\Pr(|Z|>s)\le 2\exp(-s^2/2)$ and
$\mathbb E(|Z|-r)_+^2\le4\exp(-r^2/2)$ for $r>0$ by tail
integration. Apply Lemma~\ref{gaussianstepmesh} to
both signs at mesh $G^{-3}$. The sampled height
is $O_L(\sigma+1)$. Use the signed generators with their specified product
coordinates, including any permutation of the whole
experiment.
The same argument applies to the scaled opposite with
$0\le\theta\le1$. The symmetric clipping preserves the
zero mean of either Gaussian law, including the point
mass at zero.

Take a centered rational $y$ of range $S^3$ and height bound $B\le G$,
and attach one positive and one opposite observation, of norms
$\le\sigma$, as in \eqref{sampledatum}. Round $y$ on the same mesh
and use \eqref{meshadd} twice. Assuming $S\le G$, $\sigma\le S$,
we get a centered $y'$ with
\begin{align}
 H(y')&\le B+O_L\big((S^3+R_0+1)\log G\big),\notag\\
 y(a+2R_0+4)&\subset y'(a)\subset y(a-2R_0-4).\label{nearflag}
\end{align}
Put $\eta=G^{-3}$. Rounding and centering $y$ displaces
its thresholds by at most $2\eta$. In a two-flag grid,
adding a flag of weights in $[-M,M]$ displaces the two
threshold bounds by at most $M$. With a new grid for
each addition, the total displacement is therefore at most
$2\eta+2(R_0+2\eta)\le 2R_0+4$.

The two new flags have weights of absolute value at most
$R_0+2G^{-3}$ after centering. By \eqref{sumred} and
\eqref{directloss}, for $\Lambda\ge G^{1000}$ the reduced $y'$
agrees within $O(G^{-2})$ with the corresponding additions to
$r_P y$ except on probability $O(G^{-10})$. These assertions
hold also for any fixed list of $\le G$ choices simultaneously,
with exceptional probability $O(G^{-9})$.

To see this, write $Y,A,B$ for the three rounded and centered
flags, in order. For fixed observations put
\[
 E_P=\sqrt{D_P(Y,A)}+\sqrt{D_P(Y\boxplus A,B)} .
\]
By \eqref{sumred} and nonexpansion at the second addition the error in reducing both additions
is at most $E_P$. The ranges are $O_L(G^3)$ and the
heights are $O_L(G^3\log G)$ by \eqref{meshadd}, whence
\[
 \mathbb E_P E_P^2\ll_L G^6\log G/\Lambda,\qquad
 \Pr_P(E_P>G^{-2})\ll_L G^{10}\log G/\Lambda .
\]
This estimate holds after fixing the observations and
the approximant. The mesh and tail errors are
$O_L(G^{-3})$ at every prime.

\section{Height bounds under operations on weight functions}\label{proveoperations}
\sectionopening{In this section, we reduce Input~\ref{costoperations} to two geometric rules
in addition to the preceding height, reduction and weight function rules.
Here all array entries are $\le S$, the number of variables is
$\le S$, $n\log p\le S$, $d\log Q\le S$ and each modulus is at
least $4p^n S^{20}$ at all auxiliary primes. The operation counts
will always leave room for twice the number of variables.
Take $\mathcal G\ge S^{50}$ bounding the individual input heights,
and allow $\Lambda\ge\mathcal G^{1000}$. These are sufficient
conditions for the uses below.}

\subsection{Restoring the range and the quantifiers}
\sectionopening{In this subsection, we specify a common finite probability space on which to apply the residue estimates \eqref{resrules}~(\S\ref{auxcompare}) after changing the modulus.}

The following observation specifies the finite probability space
when one changes a modulus or forgets some of the digits. All
probability tables here are rational. A refinement means adjoining
finitely many independent uniform coordinates, allowing a common
multiple of all denominators.

\begin{lemma}\label{jointcoupling}
Let $X_1,\ldots,X_r$ be independent uniform basis boxes of
side lengths $Q_i$. At a split prime $p$ let $g_i(X_i)$ be the
prescribed reduction modulo $p^{n_i}$. There is a refinement with
independent uniform residues $E_i$ such that
\[
      \Pr\{E_i\ne g_i(X_i)\}\le p^{n_i}/Q_i .
\]
This refinement can retain any finite list of observations already
given on the original space, with its entire joint law.

Suppose
another tuple $F_i$ of uniform residues has respective errors
$\nu_i$ against the same $g_i(X_i)$. For weight functions of size at most
$S$ the distance between the two corresponding sums with identical
parentheses is at most
\begin{equation}\label{couplingcharge}
    4S\sum_{i=1}^r
    \sqrt{h_2(\epsilon_i)+\epsilon_i n_i\log p},
    \qquad \epsilon_i=\nu_i+p^{n_i}/Q_i\le\tfrac12 .
\end{equation}
Here $h_2$ denotes binary entropy.

The same conclusion holds with
$p^{n_i}/Q_i$ replaced by any valid error bound for $E_i$.
\end{lemma}
\begin{proof}
Write $Q_i=a_i p^{n_i}+b_i$ with $0\le b_i<p^{n_i}$. In a
coordinate with unit coefficient keep the reduction on the first
$a_i p^{n_i}$ representatives. On the remaining $b_i$ representatives
use an independent uniform residue. Conditionally on every other
coordinate of this box the mass of each value is
\[
              \frac{a_i}{Q_i}+\frac{b_i}{Q_i p^{n_i}}
                =\frac1{p^{n_i}} .
\]
Use separate extra coordinates for the different boxes.

If the
second tuple has been specified by a joint table over the $X_i$,
take the product of the conditional tables over the entire input
tuple. This retains both joint laws. In particular no independence
of $E_i$ from $F_i$ is required. We have $\Pr(E_i\ne F_i)\le\epsilon_i$. Conditioning
on the indicator of a nonzero difference bounds its entropy by
the expression under the square root. Apply \eqref{resrules}
after division by $S$, then use nonexpansion at every vertex.
\end{proof}

For $r\le S$, $n_i\log p\le S$ and
$\epsilon_i\le C_L S^{-20}$, the right side of
\eqref{couplingcharge} is $O_L(S^2 S^{-19/2})=O_L(S^{-15/2})$.
In particular, the refinement can be chosen after the rational
approximant. It leaves the approximant fixed under the embedding
of the original observations.

Choose the comparison tuple with product law by
Lemma~\ref{jointcoupling}. If the given estimate was for
a different tuple, first use \eqref{couplingcharge} to pass
to this choice, with an additive error $O_L(S^{-15/2})$.
All uses of \eqref{arraygaussian} in this comparison are
on the tuple with product law. The same distance estimate
then permits any admissible tuple.

First assume a centered finite flag $y$ approximates the desired
array at one choice of uniform residues per prime, coupled with
error $O_L(S^{-20})$ per variable. Suppose the bound on its
distance holds except on probability $S^{-9}$ and is $f(p)$
thereafter on the good primes. The following observations allow us
to use the definition of $\mathcal C$:
\begin{enumerate}
\item Any other admissible tuple has componentwise disagreement
probability $\nu\ll_L S^{-20}$ with this one.

Fix a finite product of coordinates supporting the input,
the approximating word and the chosen corrected tuple at this
prime, including all coordinates specifying its opposites.
For any other admissible tuple pass to the union of the two
finite sets of coordinates, leaving both tuples unchanged.
If a joint realization is needed from conditional tables,
condition on the full common alphabet, including the auxiliary
coordinates of the word. Taking the product of the conditional
tables then preserves both joint laws with this alphabet.
The estimate below needs no independence of the two tuples.
If $g_i(X_i)$ is the prescribed reduction, then
\[
 \Pr(E_i\ne F_i)\le
 \Pr(E_i\ne g_i(X_i))+\Pr(F_i\ne g_i(X_i)).
\]
Thus the bound is uniform even when the pairs $(X_i,F_i)$
are dependent. For the difference of two such components the entropy is at most
$h_2(\nu)+\nu n\log p$ for a common upper bound $\nu\le1/2$,
by adjoining the indicator. Scale \eqref{resrules} by $S$ and
add the distances over at most $S$ components. The error is
$O_L(S^{-7})$.
\item Clip $y$ at $S^3/2$ and recenter. Height does not increase
since it integrates nonnegative step heights. Clip the reduced
flag in the same way. For the product tuple let $T$ have the weight distribution of the
centered target $x$. By \eqref{arraygaussian},
$\sigma^2=\mathbb E T^2\le S^4$. With $A=S^3/2$ we have
\[
 \bigl\|(|T|-A)_+\bigr\|_2
 \le A^{-100}(\mathbb E|T|^{202})^{1/2}
 =A^{-100}\sqrt{201!!}\,\sigma^{101}\ll S^{-98}.
\]

By contraction of clipping and centering this adds at most that
amount to $f(p)$, and the new range is at most $S^3$. On the exceptional set the clipped and centered output
has norm at most $S^3/2$, since subtraction of the mean
minimizes the squared norm and one can first subtract
the midpoint of the range. Thus even after returning
from the product tuple to any admissible tuple the
distance is at most $S^3/2+S^2+O_L(S^{-15/2})\le S^3+S^2$.
\end{enumerate}
This procedure contributes $O_L(S^{-6})$ in average error. The coefficient
of the old average error is one. It is important to clip the output
and compare directly after reduction. Estimating its movement first
by a triangle inequality through the target could multiply the old
error at each iteration.

More precisely, let $\mathcal E$ be the exceptional set
and let $f(p)$ bound the distance for the chosen tuple off
$\mathcal E$. For the clipped and centered flag we can use
\[
 f_{\rm out}(p)=
 \begin{cases}
 f(p)+C_L S^{-7},&p\notin\mathcal E,\\
 S^3+S^2,&p\in\mathcal E.
 \end{cases}
\]
This bound applies to every admissible tuple and
$\mathbb E_p f_{\rm out}\le\mathbb E_p f+O_L(S^{-6})$.
The moment estimate used here follows from
\eqref{arraygaussian}. The residue estimates in this section
are the identities proved in Section~\ref{sampleproj}, with
no hypothesis on the global approximations $J_a(X)$.

\subsection{Addition and removal of independent components}
\sectionopening{In this subsection, we combine \eqref{meshadd} and \eqref{sumred}~(\S\ref{heightaddition}) to control the error introduced by adding two approximants and discarding unused components.}

First subtract the mean of each approximant if necessary.
The reduced target is centered, so this preserves the height
and does not increase the error at any prime. The range is
still $O(S^3)$.

At each rounding choose the translation in
Lemma~\ref{translatedheightmesh} before evaluating any reduction,
then center. The height does not increase and the distance at
every prime changes by at most twice the mesh. 
By \eqref{gridflag} sums on translates of one mesh remain on
a translate of that mesh.

Quantize the two approximants to mesh $S^{-12}$, add by
\eqref{meshadd}, and apply \eqref{sumred}. The additional term for one
addition is $O_L(S^3\log S)$ in height, with distance error
$O(S^{-12})$ away from an exceptional set of probability $O(S^{-12})$
by \eqref{directloss}. On common variables require flat addition
of arrays and on independent groups use the product rule.
For at most $S$ independent groups in one operation use the same
mesh throughout and add successively. Every intermediate range
is $O(S^4)$ and the additional height is $O_L(S^5\log S)$ in total.

The exceptional probability is $O(S^{-11})$. Apply the preceding
range argument once. Scaling is immediate by homogeneity, followed
by the same range argument. This proves the addition, grouping and
scaling bounds whenever the resulting arrays remain in the stated
range. Extension by zero amounts to reducing a uniform longer
residue to fewer digits, which preserves its agreement probability.

If a height bound has been obtained for independent groups and one wishes
to retain only the first, choose $M$ a power of two in
$[S^{10},2S^{10}]$. Make $M$ independent copies of the other
group with the first held fixed. Use symmetry of the uniform
probability space, with invariance of rationality, reduction and
height, to transport the approximant to every copy.

Average by
binary midpoints. Quantizing at mesh $S^{-14}$ at each stage
before forming a midpoint adds height $O_L(S^3\log S)$
per level by \eqref{meshadd} and homogeneity, since midpoint
ranges never exceed $S^3+O(S^{-14}\log S)$.
There are $M-1$ midpoint comparisons. For each,
\eqref{directloss} with $\Lambda\ge\mathcal G^{1000}$ gives error
$\le S^{-14}$ except on probability $\le S^{-24}$ for large $S$.
Hence the probability of any failure is at most
\[
 (M-1)S^{-24}\le 2S^{-14}.
\]
At a fixed prime use one corrected tuple on the retained
group and independent corrected tuples on the other $M$
groups. The original bound applies on each pair of groups
with the same majorant, by transport. In the common array
flat the resulting target mean is
\[
 Z_{\rm ret}\boxplus
             \mathop{\boxplus}_{i=1}^M M^{-1}Z_{{\rm rem},i},
 \qquad
 \left\|\mathop{\boxplus}_{i=1}^M M^{-1}
       Z_{{\rm rem},i}\right\|^2=M^{-1}\|Z_{{\rm rem},1}\|^2 .
\]
Only the retained group must subsequently be compared
with an arbitrary admissible tuple. Thus the change of
residues introduces no factor $M$.
By convexity of distance only the average of the original errors
enters the bound. The range argument bounds the additional height and error by
$O_L(S^{30}),O_L(1/S)$, respectively.

The same argument applies to the pair $(W,W'-W)$ of
Section~\ref{pairedobservations} with independent copies of $W'$
conditional on $W$. Indeed, conditionally on $W$, representatives
of its class in $\mathcal B_D$ have a uniform choice of the
coordinates modulo $Y$ in that class and independent higher
coordinates modulo $N'$. Since $p\nmid Y$, one higher coordinate
gives a coupling to a uniform residue of $W'-W$ modulo $p^n$
with failure probability $\le p^n/N'$.

We can make the second
residues uniform conditionally on $W$ and on the auxiliary randomness
used to couple $W$ to its own residue. Thus they are independent
of the first residue and of one another. The retained observation
$W$ is uniform in the full box. Transport by a permutation of
finite uniform refinements gives the assertion for any uniform input
of that modulus. Such transport uses the symmetry assumption above.

\subsection{The splitting identity}
\sectionopening{In this subsection, we use the residue identities \eqref{resrules}~(\S\ref{auxcompare}) to split a weight function between two independent scalar inputs.}

Let $p\ge7$, $n\ge1$, and let $E,F$ be independent
uniform residues modulo $p^n$. The array $a$ consists of
bounded measurable functions
$S\ge a_0\ge\cdots\ge a_{n-1}\ge0$ on $(1,p)$,
extended by zero for indices $i\ge n$. Write
\[
 \begin{gathered}
 Z_a(E)=\Gamma_p(a,E),\qquad
 m(a)=\sum_{i<n}\int_1^p a_i(u)\,\frac{\dd u}u,\\
 b_i=\min(a_i,\theta),\quad c_i=(a_i-\theta)_+,
 \qquad 0\le\theta\le S.
 \end{gathered}
\]
The fixed part over $E$ consists of flags invariant under
every finite permutation preserving $E$. We use $h_2$
for binary entropy and $0\le\nu\le1/4$ for the
individual probabilities of disagreement. The two full
input boxes are disjoint coordinate blocks, or their
images under the same change of coordinates. Their
opposites are transported with this product decomposition.
We assume the following geometric properties.
\begin{arithinput}[Projection and opposite cancellation]\leavevmode\label{splittinggeometry}Use the following rules for the two independent groups.
\begin{enumerate}
\item The projection of $Z_a(E+F)\boxplus\theta[F]$ to the
part fixed by $E$ is $Z_b(E)$. Pairing with $[E]$ does not
decrease under this projection.
\item On independent full input boxes with observations $U,V$,
suppose $x,y$ belong to their respective fixed parts. From
$(x\boxplus S[U])\boxplus(y\boxplus\theta[V])$ one recovers
$x\boxplus y$ by successively adding $S[U]^-$ and $\theta[V]^-$,
with compatible choices of the opposites. Use nonexpanding
projections, with the projection distance of a weight function on an
approximate residue to its input's fixed part at most
$4S\sqrt{h_2(2\nu)+2\nu n\log p}$ per coordinate for disagreement
$\le\nu$. Use the corresponding rules for independent products.
\end{enumerate}
\end{arithinput}
The last distance estimate follows
from \eqref{resrules} and homogeneity if projection lies in the
closed convex hull of the orbit under permutations fixing the
input. Each translate differs in the residue with probability at
most $2\nu$, by comparing both with the same function of the input.

Under these assumptions,
\begin{align}
 &(Z_a(E+F)\boxplus\theta[F])\boxplus S[E]\notag\\
 &\qquad=(Z_b(E)\boxplus S[E])\boxplus
                         (Z_c(F)\boxplus\theta[F]).\label{splitidentity}
\end{align}
Indeed put $x=Z_b(E+F)\boxplus\theta[F]$, $y=Z_c(E+F)$,
$z=S[E]$. Use \eqref{absorb} at scale $\theta$ to write
$x=Z_b(E)\boxplus\theta[F]$ (the case $\theta=0$ is immediate),
and at scale $S$ to write $y\boxplus z=Z_c(F)\boxplus S[E]$.

By the independent product rules the left side of
\eqref{splitidentity} is $(x\boxplus y)\boxplus z$, the right
side $w=x\boxplus(y\boxplus z)$. We check the reassociation.
Independence and the flat pairings give
\[
 (x,y)_0=\langle b,c\rangle=\theta m(c),\quad
 (y,z)_0=0,\quad (x,z)_0=S m(b),\quad
 (x,y\boxplus z)_0=\theta m(c)+S m(b).
\]
Write $X=x\boxplus y$ and let $\Pi_E$ be the indicated projection.
By \eqref{super} and Input~\ref{splittinggeometry},
\[
 S m(b)=(x,z)_0+(y,z)_0
 \le (X,z)_0\le(\Pi_E X,z)_0=S m(b).
\]
The norm identity now gives
$|(x\boxplus y)\boxplus z|^2=|w|^2$.

By \eqref{super} twice, the pairing of the left side with $w$
is at least the sum of the pairings of $x,y,z$ with $w$.
The first pairing is $|x|^2+(x,y\boxplus z)_0$, and the other
two together contribute at least
$(y,x)_0+(z,x)_0+|y\boxplus z|^2$. Thus the total is at least
$|w|^2$, proving equality. Apply the independent product rule
to use \eqref{splitidentity} on any of the lists in question.

\subsection{Changing the modulus}
\sectionopening{In this subsection, we apply the splitting identity \eqref{splitidentity} to transfer the approximation to a smaller modulus.}

For a prescribed independent tuple of output boxes, number
its equal fibres to make it a coordinate block, adjoining
independent uniform coordinates as necessary. Use the resulting
product decomposition for all signed observations. The inverse
permutation transports the entire construction by
Section~\ref{experimenttransport}. When some of the boxes will
be discarded, start with the prescribed retained tuple and
adjoin the others independently.

Let $D$ be the old modulus, $D'$ a smaller one with
$D'S^{20}\le D$. Work first on independent full boxes $U,V$ at
these two moduli, coordinatewise in a list of size $\le S/2$.
Feed $[U+V]_D$ to the old approximation. This is uniform, by
conditional translation. Couple $U,V$ separately to independent
uniform residues $E,F$. The tuple $E+F$ agrees with the reduction
of $[U+V]_D$ except for the two coupling failures and an
$O_L(D'/D)$ probability of a wrap per variable, by counting
the last $D'$ representatives in each basis coordinate.

For the old input $[U+V]_D$ take a second coupling by
Lemma~\ref{jointcoupling}. Its error is at most $p^n/D\le
S^{-20}/4$, so the old majorant applies to it. Its disagreement
with $E+F$ contributes $O_L(S^{-15/2})$ by \eqref{couplingcharge},
even though the wrap probability alone may exceed the permitted
tolerance. This uses the original majorant only once.

We may retain independent complements $R,R'$ with
\[
 \operatorname{dist}([U],[(E,R)])+
 \operatorname{dist}([V],[(F,R')])\ll_L S^{-7}.
\]
For each input of modulus $D$ use one basis coordinate with unit
coefficient and its first $\lfloor D/p^n\rfloor p^n$ values.
On this part the residue, the quotient in that coordinate and
the remaining coordinates give a bijection with a product box.
On the remaining part fill out the product law independently.
Combine the coordinates. The failure probability is
$O(S^{-19})$, and logarithmic cardinalities are $O(S^2)$.
Apply the conditional entropy estimate of
Section~\ref{pairedobservations}. The same proof works at $D'$.

Starting from the old approximant, add in order
\[
           \theta[V],\quad S[U],\quad S[U]^-,\quad\theta[V]^- .
\]
Choose the two signed pairs in the original product coordinates
before choosing the prime. The unscaled standard deviations
are at most $S$, since the logarithm of each block cardinality
is at most $S^2$. Clip each unscaled sign at
$20S(1+\log S)$, multiply by its indicated coefficient and
round on the mesh $S^{-16}$. By the Gaussian tail bound
before \eqref{nearflag} and Lemma~\ref{gaussianstepmesh},
the error after scaling and recentering is $O(S^{-16})$
and the height of each new term is $O_L(S^2+1)$.
The same errors apply after reduction by
Section~\ref{experimenttransport} and \eqref{sampletransport}.
Round the old flag on this mesh by
Lemma~\ref{translatedheightmesh}. Every partial range
is $O(S^3)$, so \eqref{meshadd} adds
$O_L(S^3\log S)$ to the height in the four additions.
For each of the four pairs of summands $u,v$ we have
\[
 \Pr_p\{D_p(u,v)>S^{-20}\}
 \ll_L S^{23}(\mathcal G+S^3\log S)/\Lambda
 \ll_L S^{-10}
\]
by \eqref{directloss}. Therefore \eqref{sumred}
and contraction give total error $O_L(S^{-10})$
off a set of probability $O_L(S^{-10})$.

At a fixed sample prime put $U'=(E,R)$ and $V'=(F,R')$
for the two product observations constructed above. On each
block separately the product alphabet has size at most that
of the original alphabet, since
$p^n\lfloor D/p^n\rfloor\le D$ and likewise for $D'$.
The partial bijection for the entire block fails on mass
$O(S^{-19})$. Apply Lemma~\ref{matchedcomplements} with
the original complement prescribed, inside the corresponding
block enlarged by its own coupling coordinates. Retain all
outside coordinates in the complement. The two enlarged
blocks are independent. Since the logarithms of the alphabet
sizes are $O(S^2)$, the entropy estimate for the positive
sign and \eqref{complementdistance} for the negative sign give
\[
 \sum_{(A,A')\in\{(U,U'),(V,V')\}}
  \big(d([A],[A'])+d([A]^-,[A']^-)\big)
 \ll_L\sqrt{b(C_LS^{-19})+C_LS^{-17}}
 \ll_L S^{-17/2}.
\]
Here the negative sign on each new observation denotes
the opposite with the matched complement. Multiplication
by $S$ or $\theta$ therefore contributes $O_L(S^{-15/2})$
in distance. Only this comparison uses the new complements.

For the passage from one pair to a list, first perform
the calculation on a single pair. Write
$X=Z_a(E+F)\boxplus\theta[F]$, $z=S[E]$.
The two summands of $X$ are on independent coordinates.
By \eqref{splitidentity} for this pair, $X\boxplus z$
is also a sum of arrays on independent coordinates.
Hence $X,z,X\boxplus z$ have zero invariant projection.
The argument following \eqref{indregroup} gives the same
property for $uX\boxplus vz$, $u,v\ge0$. Consequently
\eqref{conemetric} applies to these cones on the different
pairs. The extra $R,R'$ terms are independent factors.
After the two positive additions the two resulting
arrays are fixed over their respective product observations,
so both translations can be inverted on the common
split part by \eqref{boxparallel}.

Use \eqref{splitidentity} on each coordinate, carrying
along the independent factors $R,R'$. After the two
positive additions the exact residue expression is
\[
 (Z_b(E)\boxplus S[U'])\boxplus
 (Z_c(F)\boxplus\theta[V']).
\]
Indeed the identity also follows from
Theorem~\ref{exactsplit} with unit shear, constant
second array $\theta$ and constant added array $S$,
since $(a-\theta)_+\le S$. In the product of the two
independent blocks, \eqref{boxparallel} cancels the
two full observations in order. The first weight
function is fixed over $U'$ and the second over $V'$.
Using the prescribed opposite on each of these product blocks, the result is $Z_b(E)\boxplus Z_c(F)$. Contraction
at each of the four additions retains the old majorant
with coefficient one. Use \eqref{couplingcharge} once
more for any admissible output tuple, then clip and
recenter as above. On the excluded primes the range
bound $O_L(S^3)$ gives mean error $O_L(S^{-7})$.
Thus the same calculation gives the height estimate for
$b$ at $D$ and $c$ at $D'$ simultaneously.

The full calculation used only $0\le a_i,\theta\le S$.
In particular it applies to a sum bounded by three with
$\theta=1$. For the split in Input~\ref{costoperations}
take $\theta=\min(z,S)$, which leaves both $a_i\wedge z$
and $(a_i-z)_+$ unchanged. If the old and new moduli
depend on $i$, the same proof uses the individual inequalities
$D_i'S^{20}\le D_i$ and $4p^n S^{20}\le D_i'$.
The only joint size bounds used in comparing the signs are
$\sum_i d\log D_i,\sum_i d\log D_i'\le S^2$.

In particular we have the following consequences.
\begin{enumerate}
\item At $\theta=0$ we lower the modulus to $D'$.
The other group has zero weight function and may be discarded.
\item Discarding the second group gives $a\wedge\theta$ at the
old modulus provided a smaller admissible modulus is available.

Here one may take $D'=\lfloor D/S^{20}\rfloor$ when
$D\ge 8p^n S^{40}$ for every auxiliary prime.
\item Starting at $D=Q_0\lceil S^{20}\rceil^2$, split with
$D'=Q_0\lceil S^{20}\rceil$, then lower both groups at once
to $Q_0$. In this last step use the componentwise bounds on
the different old moduli. This gives the simultaneous operation
of Input~\ref{costoperations}.
For $r$ initial variables this second application has $2r$
inputs, hence $4r\le S$ suffices. For the first $r$ indices
the ratio of old to new moduli is $\lceil S^{20}\rceil^2$,
and for the others it is $\lceil S^{20}\rceil$. Use threshold
zero throughout this second application. The old $2r$ entries
then vanish, and the $2r$ entries on the new independent
variables have the required values. For the separate cap at
one we apply the first splitting identity directly with
$\theta=1$ to the sum of the three arrays, which is bounded
by $3\le S$.
\end{enumerate}
The additional height bounds and errors in each case are
$O_L(S^{30}),O_L(1/S)$. This proves the claimed operational
bounds under the geometric rules listed here.

\subsection{All layers with one enlargement of the modulus}
\sectionopening{In this subsection, we use the simultaneous height estimate \eqref{treeheightloss}~(\S\ref{heightaddition}) to treat all layers with a single enlargement of the modulus.}

We give a direct alternative to the binary induction.
The starting array is a single weight function on one variable
with any allowed number of digits. Each output has
the same number of digits.

\begin{theorem}\label{topstrips}
Use the realization, height and residue rules of this
section. Let $1\le P\le S/2$ be an integer and
\[
 0=s_0\le s_1\le\cdots\le s_P\le S,\qquad
 4p^n S^{20}\le Q_j\le D S^{-20},\qquad
 d\log D\le S
\]
for $0\le j<P$ and every auxiliary prime. Suppose
$0\le a\le s_P$ and $\mathcal C_D(a;B_*,e_*)$ holds
with $B_*\le\mathcal G$. On independent inputs of
moduli $Q_0,\ldots,Q_{P-1}$ the simultaneous weight functions
\begin{equation}\label{stripout}
     a_j=\min\{s_{j+1}-s_j,(a-s_j)_+\}
\end{equation}
have height bound and error at most
\begin{equation}\label{stripcost}
   B_*+O_L(P S^3\log S),\qquad e_*+O_L(P S^{-17/2}).
\end{equation}
\end{theorem}
\begin{proof}
Let $V_j$ be the prescribed inputs.

Take a fresh
uniform $U$ at modulus $D$ and use basis representatives.
Define
\[
 U_0=U,\qquad U_{j+1}=[U_j+V_j]_D\qquad(0\le j<P).
\]
For each $j$, the tuple $(U_j,V_0,\ldots,V_{P-1})$
has product law by translation in the first component.
Apply the old approximation once, to $U_P$. For
$j=P-1,\ldots,0$, add successively
\begin{equation}\label{striporder}
       s_j[V_j],\qquad S[U_j],\qquad S[U_j]^-,
                         \qquad s_j[V_j]^- .
\end{equation}
At each stage take the specified opposites in the
product decomposition with first variable $U_j$, using
Section~\ref{experimenttransport}. The decomposition is chosen
before the primes.

First do the residue calculation prior to rounding.
At a fixed prime couple $U_j$ to $(E_j,R_j)$ and
$V_j$ to $(F_j,R'_j)$ as in the preceding subsection,
using fresh randomness for each coupling. The residues
have $n$ digits. Include $j=P$ in the choice of $E_j$. Use private independent
uniform coordinates for all the couplings, and keep each $F_i$
fixed throughout the calculation at this prime. For fixed $j$
the map
\[
 (U,(V_i)_i)\longmapsto
 \left([U+\sum_{i<j}V_i]_D,(V_i)_i\right)
\]
is a bijection. In this coordinate system the coupling for
$U_j$ uses just the first factor and its private coordinate.
The couplings for the $V_i$ use disjoint factors. We require
no joint independence of $E_0,\ldots,E_P$.
For each $j$ the tuple consisting of
$(E_j,R_j)$ and all $(F_i,R'_i)$ is independent.
The partial bijections fail with probability at most
$S^{-20}/4$ each. Including the wrap of $U_j+V_j$,
\[
  \Pr(E_{j+1}\ne E_j+F_j)\ll_L S^{-20}.
\]
Consequently a weight function bounded by $S$ on $E_{j+1}$
can be moved to $E_j+F_j$ with an error in distance of
$O_L(S^{-17/2})$ by \eqref{couplingcharge}.

We can replace both signs in \eqref{striporder}.
For the positive observations use the entropy
bound through the joint observation. For the
negative ones use the prescribed-complement part of
Lemma~\ref{matchedcomplements} separately on the
two blocks. For example the $U_j$ block consists
of $U_j$ and the auxiliary randomness used to
make $(E_j,R_j)$.

All other coordinates in the
current coordinate system lie outside it. Give this same
outside block to the new complement. This leaves
the other product splittings intact. Since the two
logarithmic cardinalities on each side of the
matching are bounded by $S$, each unscaled
replacement contributes $O_L(S^{-19/2})$ in distance.
Only the comparison at this prime uses the new
complements.

Before stage $j$ the target is
\[
     Z_{a\wedge s_{j+1}}(E_{j+1})
           \boxplus\mathop{\boxplus}_{i>j} Z_{a_i}(F_i).
\]
Use the preceding replacements. On the first term
the positive additions in \eqref{striporder} give,
by \eqref{splitidentity},
\[
 \big(Z_{a\wedge s_j}(E_j)\boxplus S[(E_j,R_j)]\big)
 \boxplus
 \big(Z_{a_j}(F_j)\boxplus s_j[(F_j,R'_j)]\big).
\]
Indeed the extra observations on $R_j,R'_j$ are
independent of the two residues.

Let $W_j$ be the sum of the terms already extracted.
It has zero invariant projection since each summand does,
and successive applications of \eqref{indregroup} preserve
this property on the independent coordinates. The ray
of $W_j$ is orthogonal to the cone of flags fixed over
the current product of $(E_j,R_j)$ and $(F_j,R'_j)$,
by \eqref{zerolocal}. Thus \eqref{conemetric} carries
$W_j$ unchanged through both positive additions.
For either of the two full pairs the other block and
$W_j$ split along it, by the disjoint product rule.
On its splitting cone translation by the specified
opposite is inverse to translation by the full observation
with the same coefficient. Applying these inverses in
the indicated order leaves
\[
 W_j\boxplus\big(Z_{a\wedge s_j}(E_j)
                     \boxplus Z_{a_j}(F_j)\big).
\]
All three terms now belong to one independent array flat.

This proves the induction by contraction.
At $s_0=0$ the term on $E_0$ vanishes, so no
discarding operation is necessary.

Finally realize the prescribed sum in rational
flags. Quantize the initial approximant at mesh
$S^{-16}$ and recenter. Use the same mesh for
the observations in \eqref{striporder}, after
clipping the unscaled flags at $20\sqrt S(1+\log S)$
and applying their indicated coefficients.
The clipping error after scaling is $O(S^{-16})$
by the Gaussian tail, and heights per term are
$O_L(S^{3/2}+1)$ by \eqref{linearentropy}.

Choose
the rounding offsets separately as in
Section~\ref{heightaddition}. Every partial range is
$O(S^3+P S^{3/2}(1+\log S))=O(S^3)$.

After centering, translate each leaf by a constant of magnitude
at most $S^{-16}$ to put its weights in $S^{-16}\Z$.
At each vertex subtract the sum of the translations of
its leaves from both the reduced sum and the sum of the
reductions. The two flags undergo the same translation,
which preserves height and integrated rank distance.
By \eqref{treeheightloss} the additional height
is $O_L(P S^3\log S)$. By \eqref{meanrankdist}
the mean square difference between reducing the
sum and summing the reductions is at most
\[
     O_L\big(S^3(B_*+P S^3\log S)/\Lambda\big).
\]
Its square root is $O_L(S^{-16})$ in our range.
All rounding and reduction errors here admit
majorants independent of the admissible residues.
Clip at $S^3/2$ and recenter, still testing on the
jointly independent $F_j$ constructed above. Their target
is Gaussian by \eqref{arraygaussian}, with standard deviation
at most $S^2$. Thus clipping adds $O(S^{-98})$.
Only now compare to an arbitrary admissible output tuple.
By \eqref{couplingcharge} this changes the distance by
at most $O_L(P S^{-17/2})$. This proves \eqref{stripcost}.
Write $f_{\rm old}(p)$ for the majorant for $U_P$,
$X$ for the rounded sum before its final clipping and
$X_p$ for the same parenthesized sum of the reductions
of its rounded leaves.

A majorant valid simultaneously for every admissible output
tuple at $p$ is
\[
 f_{\rm old}(p)+d(r_pX,X_p)
     +C_L\big(P S^{-17/2}+P S^{-16}+S^{-98}\big).
\]
The middle distance depends only on the fixed rational
tree and the prime. Its mean is at most its root mean square,
which is $O_L(S^{-16})$ by the preceding bound.

\end{proof}

For example take $Q_j=Q$, $D=Q\lceil S^{20}\rceil$
and $s_j=j\Theta/P$, $1\le\Theta\le P$. Scaling by
$P/\Theta$ gives exactly the weight functions
$\psi_j(a/\Theta)$. The same final clipping gives
height and error bounded by
\[
 \frac P\Theta\big(B_*+O_L(P S^3\log S)\big),\qquad
 \frac P\Theta\big(e_*+O_L(P S^{-17/2})\big).
\]
Thus for the layer extraction in
Proposition~\ref{elementarytothree} one may replace
$2h_1\log\lceil S^{20}\rceil$ in the starting
logarithmic modulus by $\log\lceil S^{20}\rceil$.
For $h_1\ge1$ one may also take the original modulus
$D=Q\lceil S^{20}\rceil^{2h_1}$, under the same size bounds.
For $h_1=0$ we have $P=\Theta=1$ and the required operation
at the original modulus is the identity.

\section{The height of the iterative weight functions}\label{iteratecost}
\sectionopening{Proposition~\ref{iterationcost} controls the height and the error after $N$ applications of Lemma~\ref{iteration}, uniformly in the allowed number of layers.}

\begin{proposition}\label{iterationcost}
Let $B\ge2$, $n\ge2B+3$, $n,N\le\sqrt S$, and suppose
the positive integer $q_0$ satisfies
\[
  4p^n S^{20}\le q_0\quad(p\in\mathcal S),\qquad
  \log q_0,\ n\log(2Y)\le\sqrt S.
\]
Use $k,t\ge S^{60}$ with $k$ integral, $\lambda=kt$,
$\lambda^3\le\mathcal G$, and $\log\mathcal G,\log Y,\log S\le L_0$
with $L_0\ll\log S$ and $L_0\ge2$. Assume
$\Lambda\ge\mathcal G^{1000}$, $\mathcal G\ge S^{50}$,
$\zeta\le S^{-400}$ and
$Y^{1/d}\ge S^{400}(1+\lambda)^2$. Use the preceding geometric,
degree, reduction and observation rules.

In particular require
Input~\ref{coupleinput} with the random opposite taken from one
finite group for all the auxiliary primes, with the compatibility
\eqref{oppcompat}. For the iteration of Lemma~\ref{iteration}
with increment
\[
           (2\min(1,u/t)-1-2u/\lambda)_+
           \quad\text{and subtraction}\quad e=1/(2B)
\]
start from zero. For each prescribed uniform input choose
the flag and its error function before the admissible
residues. For sufficiently large $S$ the $N$th iterate
satisfies $\mathcal C_{q_0}$ at depth $n$ with height
and error at most
\[
       O_L\big(N\lambda(1+\log q_0)L_0^5\big),\qquad O_L(N/S).
\]
\end{proposition}
\begin{proof}
The case $N=0$ uses the zero point.

In the construction of
Section~\ref{pairedobservations}, $\log D\ll\log q_0+\log S$,
since $q_0\ge 4p^n S^{20}$ and $Y<p\le2Y$.
Use the common inputs $(W,W'-W)$ of that section throughout.
Fix the pair $(X_p,X'_p)$ of coupled residues at every prime
before the first update. For each representative $R+YJ$,
retain its actual residue on the complete periods of a
unit coordinate of $J$ and use a fresh uniform residue on
the remaining values. Use the same rule with independent
extra coordinates for the two representatives. Conditionally
on their common class the two results are independent
uniforms. Their joint disagreement probability is at most
$2p^n/N'\ll_L S^{-200}$. The redistribution in
Section~\ref{pairedobservations} preserves this pair.
Write $E_1=X_p$, $E_2=X'_p-X_p$ and
$b_p=\bar B_p/\bar H_0$. The local inputs are
$(E_1,b_p E_2)$. Multiplication by a unit preserves all
digit partitions.

At an intermediate step let $y$ be a centered approximant
of range at most $S^3$ and height at most $B_*$, and put
\[
 f(p)=d\big(r_py,Z(z,z;E_1,b_p E_2)\big),\qquad
 \epsilon_*=\sum_{p\in\mathcal S}\frac{\log p}{\Lambda}f(p).
\]
Start with $y=0$, $z=0$. It suffices to work at these fixed
residues. The comparison with arbitrary admissible residues
will be made by \eqref{couplingcharge} after the construction.

The entries are bounded by $N$ by induction, since each step
increases the maximum by at most one. They decrease in the index
and their successive differences lie in $[0,\Gamma]$ by the
formula for $A,C$ in Section~\ref{liftcalc} and contraction of
the positive part.
For the support assertion put $b=\lfloor B\rfloor$ and
$u_i=2e(b-i)_+^2$ for $i\ge-1$. The boundary increment of
this sequence is $u_{-1}-u_0=2e(2b+1)\ge1$, whereas
$\Gamma\le1$. For $0\le i<b$ both inner expressions
before taking positive parts are nonnegative and
$u_{i-1}-2u_i+u_{i+1}=4e$. For $i\ge b$ both positive
parts vanish. Thus $u$ is a supersolution. Monotonicity
and the zero initial condition give $0\le z_i\le u_i$ at
every iteration, in particular $z_i=0$ for $i\ge B$.
The intermediate averaging also gives measurable weight functions.

Take $E=E_1$ and $F=b_p E_2$.
The local bounds in Section~\ref{randomgap} hold with
\[
 \sup_i z_i\le N\le\sqrt S,\qquad n\log p\le\sqrt S.
\]
The four arrays $A,C,P,Q$ have
entries bounded by $N+n+1$ by Section~\ref{liftcalc},
so each norm is at most $(N+n+1)\sqrt{n\log p}$.
For one random list of $k$ global samples let $a_j,L_j,O_j$ be
the nodes, observations and opposites. Set $K=\lceil S^{100}\rceil$. In each residue field
choose the $K$ spare directions to include zero and take
the other $K-1$ outside the support of the node law.
Indeed that support has size at most $2(H')^d\le
2YS^{-200d}$, whereas $p>Y\ge S^{400d}$. These choices
precede the random list. Only zero can be drawn among
the spare directions.

The sampling assumptions of \eqref{twolifterror} now hold with
$\rho\le(H')^{-d}$. In fact
$H'\ge \tfrac12 S^{200}(1+\lambda)^2$. Therefore
\[
 \lambda<2p,\qquad 2\rho(1+\lambda/2)\le\tfrac12,\qquad
 \Pr(\mathcal A^c)\le\left(\binom{k}{2}+k\right)\rho
                   \ll S^{-200},
\]
since $\rho\le1/H'$ and $k\le\lambda$. Also
$n\log p\le\sqrt S$, so the normalized contribution of
\eqref{gapmoments} is at most
$\tfrac12n\log p\,(t^{-2}+6k^{-2})\ll S^{-119}$.
Use the finite group in Proposition~\ref{finitepaired} with
$\lceil S^{200}\rceil$ extra copies per pair at each prime.
The change of variable by $\bar B_p$
identifies the reduced nodes with the normalized directions and fixes
zero. Average over both the prime and the list.

For the random list $\xi$ put $D_p(\xi)=0$ off $\mathcal A_p$,
and on $\mathcal A_p$ put
\[
 D_p(\xi)=\operatorname{dist}
   (\lambda^{-1}W_o^{\rm loc}(p),Z_o(A,C))^2 .
\]
With $\omega_p=(\log p)/\Lambda$, \eqref{pairedrate} gives
\[
 \mathbb E_\xi\sum_p\omega_p
       (1_{\mathcal A_p^c}(\xi)+D_p(\xi))
 \ll_L S^{-56}.
\]
Here $W^{\rm loc}$ interpolates the actual local data.
Indeed $M_0,M\ll_L S^2$, $R_*\ll_L S^{-99}$ and
$k\ge S^{60}$, so
\[
 2M_0(R_*+M/k)\ll_L S^{-97}+S^{-56}.
\]
The remaining terms are $O_L(S^{-97})$ by
\eqref{gapmoments} and the bounds following
\eqref{pairedrate}. The exponent $56$ is used before
taking the threshold $S^{-18}$.
Fix a list with at most this bound.
It has distinct nodes over $L$, since otherwise every prime
would be exceptional. By Markov's inequality the local error
is at most $S^{-18}$ outside probability $O_L(S^{-20})$,
since $S^{36}S^{-56}=S^{-20}$.

Here $L_0$ in the
statement of Proposition~\ref{iterationcost} bounds
logarithms. The two local Lipschitz and norm bounds
in \eqref{pairedrate} are $O(t S^2)$, independently
of that notation.
The choice of the list may depend on the iteration number.
It must be common to the primes.

For each sample use \eqref{nearflag} on $y$ with the two
observations $[L_j]$ and $\theta O_j$, $G=\mathcal G$ and
$\sigma=\sqrt{2d\log D+2}$.
Indeed $L_j$ is a function of $I$, and every chosen opposite
has norm $\|[I]\|=\sqrt{\log|\mathcal I|}$.
Thus $R_0\ll_L\sigma L_0$. Apply
Lemma~\ref{translatedheightmesh} at mesh one after
multiplication by $t$. Keep the resulting integral flags
$z_j$ without recentering them. Their means have absolute
value at most one. With
$\rho_0=\lceil t(2R_0+4)+1\rceil$ we have
\[
 (ty)(a+\rho_0)\subset z_j(a)\subset(ty)(a-\rho_0).
\]
In particular \eqref{sandwichsteps} holds with
$U_i=(ty)(i\rho_0)$, $s_j=\rho_0$ and
$m=2+\lceil tS^3/\rho_0\rceil$.
In particular
\[
 \sum_j H(z_j)\le\lambda(B_*+O_L(S^4)),\qquad
 \sum_j\operatorname{range}(z_j)\ll_L \lambda S^3 .
\]
Each $z_j$ reduces within $t f(p)+O(t\mathcal G^{-2}+1)$
of the actual datum off the exceptional set of \eqref{nearflag},
where $f$ is the old distance majorant. This follows by
contraction in $y$ and rounding.

Let $F_o$ denote the evaluation at zero of the global interpolant.
Use \eqref{blockcor} with common range $tS^3$ and translate
width $\lceil\rho_0\rceil$. After dividing by $\lambda$ and
centering we obtain height at most
\begin{align*}
 B_*+O_L\big(S^4+\lambda\sigma^2 L_0^2\log(2Y)
                    +(S^3+\sigma L_0)\log(2\lambda\sigma L_0)\big)
 \le B_*+O_L(\lambda(1+\log q_0)L_0^5).
\end{align*}
Indeed $\sigma^2\ll_L 1+\log q_0$, since
$\log S\le(\log q_0)/20$. With $H_0=Y^2$ in
\eqref{blockcor} we have
\[
 \frac{(k\lceil\rho_0\rceil)^2}{\lambda}\log(2Y^2)
 \ll_L\lambda(1+\log q_0)L_0^3,\qquad
 \log(24 k\lceil\rho_0\rceil)\ll_L L_0,
\]
using $\lambda^3\le\mathcal G$ and $\sigma\ll_L S$.
Here $\lambda\ge S^{120}$ absorbs the polynomial error.
Indeed, for the evaluated flag of any integral list,
\[
 \operatorname{mean}(F_o)=
 \sum_{e=1}^{2R}r_e-R=r(W_{2R})-R
 =\sum_j\operatorname{mean}(z_j)
\]
by \eqref{hilbert} and the ranks of the saturated steps.
Consequently $|\operatorname{mean}(F_o/\lambda)|\le k/\lambda=1/t$.

We justify comparing with this same $F_o$ at the good primes.
If $B_*\le\mathcal G$, the sum $R$ of the integral ranges and
the sum of the heights are at most $\mathcal G^3$ for large $S$.
The Taylor matrix estimate of Section~\ref{evaluation} gives
\[
 \sum_{p\in\mathcal S\ {\rm good}}\log p\,
          \sum_{j=1}^{2R}\Delta_j(p)\ll_L\mathcal G^{12}.
\]
Indeed the logarithmic matrix norm is $O_L(R\log(2RY))$.
By \eqref{specdist} the distance from $r_p F_o$ to interpolation
of the reductions is at most one off an additional set of
probability $O_L(\mathcal G^{15}/\Lambda)$.

Alternatively one can estimate the reduction using the very
projections used to bound $H(F_o)$. Write $F_o^p$ for
interpolation of the reductions at zero. In
Theorem~\ref{bandreduction} use the local coordinates
$X-a_j Z,Z$ at the nodes, of house at most $Y^2$.
Take $\rho=\max(1,\lceil\rho_0\rceil)$, $s=k\rho$,
$m=2+\lceil tS^3/\rho\rceil$, so $ms\ll_L\lambda S^3$.
The same height calculation before centering gives
\[
 \sum_{p\in\mathcal S\ {\rm good}}\log p\,
      \mathfrak d(r_pF_o,F_o^p)
 \ll_L\lambda\big(B_*+\lambda(1+\log q_0)L_0^5\big).
\]

The good primes here have distinct reductions of
the nodes and zero. Both flags have weights in
$[-ms,ms]$. Thus for $B_*\le\mathcal G$,
\eqref{meanrankdist} gives
\[
 \mathbb E_p\,1_{\rm good}
       \operatorname{dist}(r_p F_o,F_o^p)^2/\lambda^2
             \ll_L S^3\mathcal G/\Lambda .
\]
In particular the unscaled distance exceeds one on a
set of good primes of probability at most
$O_L(\lambda^2 S^3\mathcal G/\Lambda)$.
This bound also suffices and uses no sum of Taylor
rank losses over the degrees.

Apply Proposition~\ref{intervar} to compare with $W^{\rm loc}$.
After division by $\lambda$ the distance errors from all the
input data sum to at most $f(p)+O_L(\mathcal G^{-2}+1/t)$.
Let $\mathcal E$ be the union of the primes with a
collision or excluded direction, those with normalized
local target error greater than $S^{-18}$ on $\mathcal A$,
the exceptional set following \eqref{nearflag} for the list,
and the good primes with $d(r_pF_o,F_o^p)>1$. The choice
of the list, the band estimate and Markov's inequality give
\[
 \Pr_p(\mathcal E)
 \ll_L S^{-56}+S^{-20}+\mathcal G^{-9}
             +\lambda^2 S^3\mathcal G/\Lambda
 \ll_L S^{-20}.
\]
Off $\mathcal E$ the normalized error is at most
$f(p)+O_L(S^{-18}+\lambda^{-1})$.
Apply clipping at $S^3/2$ and recentering to the rational
flag obtained from $F_o/\lambda$, leaving the target arrays
$A,C$ unchanged. For $P$ denoting these two operations
and $Z=Z_o(A,C)$, we have
\[
 d(r_pP(F_o/\lambda),Z)
 \le d(r_p(F_o/\lambda),Z)+d(PZ,Z).
\]
The second term is $O_L(S^{-98})$ by the moment bound of
Section~\ref{proveoperations}. The resulting rational flag
has range at most $S^3$ and its height has not increased.
On $\mathcal E$ use this range and the target norm bound
$(N+n+1)\sqrt{n\log p}$ per component. The contribution
to the average is $O_L(S^3\Pr_p(\mathcal E))=O_L(S^{-17})$.
The uniform comparison of Section~\ref{proveoperations}
therefore gives average error at most $\epsilon_*+O_L(1/S)$.

Finally apply the permutation $W\leftrightarrow W'$ and take the
midpoint with the original output. On the uniform residues this
changes $(E_1,E_2)$ to $(E_1+E_2,-E_2)$ in the unscaled coordinate system.
Since $A\ge C$, we require invariance of the smaller weight function
under adding the larger weight function's variable to its variable, and
invariance under sign. In
$Z(A,C;E_1+E_2,-E_2)$ one may replace the second argument
by $E_1$; the first direction is still $E_1+E_2$.

To exchange
the two directions one needs the following midpoint rule:
\begin{equation}\label{pairmid}
 \operatorname{mid}\big(Z(A,C;E_1,E_2),
         Z(A,C;E_1+E_2,-E_2)\big)
       =Z((A+C)/2,(A+C)/2;E_1,E_2).
\end{equation}
To check it, write the second coordinate of the first point as
$E_1+E_2$ by the same basis invariance. Both points now lie on
the pair $E_1,E_1+E_2$ with reversed weights. Average in that
flat and return to the original basis by equality of the weights.

Interchange $W,W'$ and their respective extra coordinates
in the construction of $X_p,X'_p$. Extend this permutation
by the identity on further independent coordinates.
It carries $(E_1,E_2)$ exactly to $(E_1+E_2,-E_2)$.
Hence the permuted endpoint has the same distance to
the second target in \eqref{pairmid} at each prime.
Here it is the entire approximant that is permuted.
The individual sampled observations need not be invariant.
Round the approximant once at mesh
$S^{-12}$, recenter and use its permuted copy for the
second endpoint. By \eqref{meshadd}, division of the
sum by two counts the original height once and adds
$O_L(S^3\log S)$.

For height at most $\mathcal G$
the mean square reduction error for the midpoint is
$O_L(S^3(\mathcal G+S^3)/\Lambda)$ by
\eqref{directloss} and \eqref{sumred}. The endpoint
errors enter with coefficients $1/2,1/2$ by convexity
of distance. Restoring the range as in
Section~\ref{proveoperations}, the additional average
error is $O_L(1/S)$. The pair now consists of two copies of the next
iterate.

The height estimate remains within the induction hypothesis,
since
\[
 \frac{N\lambda(1+\log q_0)L_0^5}{\mathcal G}
 \ll \frac{S(\log S)^5}{\lambda^2}=o(1),
 \qquad N/S\le S^{-1/2}.
\]
Thus the error $O_L(N/S)$ is also below one for large $S$.
For $N\ge1$ retain $W$ and the coordinates used to form
$X_p$ for all $p$. Replicate the remaining variables
conditionally as in Section~\ref{proveoperations}.
At each prime the new copies of $X'_p$ are independent
uniforms given everything retained. Subtracting $X_p$
and multiplying by $b_p$ preserve their conditional
product law. Thus the unwanted term has norm at most
$S^2/\sqrt M$ in the average of $M\ge S^{10}$ copies.
More precisely take $M$ a power of two in $[S^{10},2S^{10}]$.
Realize the remaining conditional experiment by one uniform
block over the retained alphabet, including the coordinates
of all the signed observations. Copy this block independently
and transport the whole word by permutations of the blocks.
Only the residue targets have to lie on a common flat.
Indeed, conditionally on the retained alphabet, the law of
$(b_p(X'_{p,i}-X_p))_{i=1}^M$ is uniform on
$(\mathbb Z/p^n\mathbb Z)^M$ and is constant in that alphabet.
Thus the discarded target terms are pairwise orthogonal.
The rational copies admit every permutation by transport
of the full blocks. Convexity averages their errors with
total coefficient one. By
Proposition~\ref{sharedmidpoints} with $W=2S^3$,
the additional height is $O_L(S^3)$ and the mean error from
reduction is
\[
 O_L\left(\sqrt{S^3(\mathcal G+S^3)/\Lambda}\right).
\]
Here the distance of any two copies is at most $W$, so
$\Psi_W$ is at most $W$. This argument concerns a fixed
prime at a time on the same rational product experiment.

Any prescribed uniform $W$ at modulus $D$ admits the preceding
extension. Given $W$, choose $W'$ uniformly among the $D^d/Y$
representatives of its class and add the independent correction
seeds. For any admissible residue of $W$ its probability of
disagreement with $X_p$ is at most $S^{-20}+p^n/N'\le2S^{-20}$.
By \eqref{couplingcharge} the resulting distance is
$O_L(S^{-17/2})$, uniformly for the word just constructed.
This proves the required $\mathcal C_D$ assertion.
Use Theorem~\ref{topstrips} with $P=1$, $s_1=S$ and
$Q_0=q_0$, since $4p^n S^{20}\le q_0\le DS^{-20}$.
These last operations add $O_L(S^{30})$ to the height
and $O_L(1/S)$ to the average error. Both additions
are absorbed since $\lambda\ge S^{120}$.
\end{proof}

For part two of Input~\ref{elementarycost}, take
\[
 B=l+5,\quad n=2m,\quad k=k_0,\quad
 t=\lambda_l/k_0,\quad N=N_l,\quad q_0=Q_*^+ .
\]
The size conditions follow from the choices in
Sections~\ref{scales} and~\ref{primitivecost}, increasing $c,b$
and the exponents of $\mathcal G,Y$ when necessary.
In particular $k_0\ge S^{60}$ if $b\ge40c^2+10$ and $c\ge100$,
and $\log q_0\ll m\ell^2$. Take $L_0=O(\ell)$.
This proves that part with $c_{\rm el}\ge5$ under the stated inputs.

\section{Constructing a rectangle from three iterates}\label{rectprofiles}
\sectionopening{In this section, we derive the third estimate of Input~\ref{elementarycost}
from Proposition~\ref{iterationcost}. We give a random
walk calculation for the height of the cutoff at layer $j$.
The number of iterations used in this section is unrelated to
the output depth $n$ of the final rectangle.}

\subsection{Cutoffs in the layer index and the real variable}
\sectionopening{In this subsection, we use a hitting probability to estimate successive differences of the iterates in Proposition~\ref{iterationcost}.}

For $j\ge1$ let $N=(4j+2)^3$ and let $h_i$ denote the
$N$th iterate with unit boundary increment and zero subtraction.
Then
\[
 0\le h_i\le N/4,\qquad h_{j-1}-h_j\ge 1/2 .
\]
Use the half-line recurrence, starting at zero. Write $h_i^s$
for its value at step $s$ and set $d_0^s=1$,
$d_i^s=h_{i-1}^s-h_i^s$ for $i\ge1$. The boundary update is
$h_0^{s+1}=(3h_0^s+h_1^s+1)/4$, so $0\le h_i^s\le s/4$.
Subtraction of successive updates gives
\[
 d_i^0=0\quad(i\ge1),\qquad
 4d_i^{s+1}=d_{i-1}^s+2d_i^s+d_{i+1}^s\qquad(i\ge1).
\]
Put $d_i=d_i^N$. The auxiliary sequence has no terminal boundary.
For the actual iterates below $n'>N$, and all entries with $i\ge s$
are zero at step $s$ by induction.

Hence $d_j$ is the probability of reaching zero within
$N$ steps from $j$ for this lazy walk. By reflecting the segment
before the first hit of zero, the probability of ending at $b>0$
without hitting zero is $p_N(b-j)-p_N(b+j)$, where
\[
 p_N(a)=4^{-N}\binom{2N}{N+a}.
\]
The increment is the sum of two fair bits minus one.
The reflected paths start at $-j$ and end at $b$. Thus
\[
 1-d_j=\sum_{b>0}\big(p_N(b-j)-p_N(b+j)\big)
 =\sum_{a=1-j}^{j}p_N(a)
 \le 2j p_N(0)\le\frac{2j}{\sqrt{N+1}}<\frac12 .
\]
The bound on the central mass follows by induction from
$p_{N+1}(0)/p_N(0)=(2N+1)/(2N+2)$.

Let $F_i(t,\lambda;u)$ be the $N$th iterate of
Proposition~\ref{iterationcost} with subtraction $e$ and boundary
$\gamma=(2\min(1,u/t)-1-2u/\lambda)_+$. Homogeneity at $e=0$
and contraction of the recurrence in the supremum norm give
\begin{equation}\label{walkcompare}
       \gamma h_i-Ne\le F_i(t,\lambda;u)\le\gamma h_i .
\end{equation}
Indeed the boundary convention for a fixed increment preserves
supremum differences, and the two positive parts contribute at most
$e$ per update after averaging.

Fix $0<x<y$, $0<\delta\le1/10$, $0\le Ne\le\delta/50$.
Take a common integer $k\ge 8Ny/x+2$ and use
\[
 \lambda_H=8Ny,\quad\lambda_U=2y,\quad
 \lambda_L=2x(k-1),\qquad t_i=\lambda_i/k\quad(i=H,U,L).
\]
For the corresponding arrays $F^H,F^U,F^L$ put
\begin{align*}
 B_i^H&=\min(1,4(F_i^H-h_j)_+),\\
 B_i^U&=\min(1,20F_i^U/\delta),\qquad
 B_i^L=\min(1,20F_i^L/\delta),\\
 B_i^*&=(B_i^H+B_i^U+B_i^L-2)_+ .
\end{align*}
\begin{lemma}\label{rectanglecutoff}
With $N,k,e,\delta$ as above, the three cutoffs satisfy
\begin{align}
 0\le B^*&\le J_j((x,y]),\quad
 \|B^*-J_j((x,y])\|_{\log}^2
 \le j\log\frac{1+\delta}{1-\delta}\le3j\delta .\label{rectapprox}
\end{align}
\end{lemma}
\begin{proof}
By \eqref{walkcompare}, $B_i^H=0$ for $i\ge j$.

For $x\le u\le y$, $\gamma_H\ge 1-1/(4N)$. Hence for $i<j$,
\[
 F_i^H-h_j\ge 1/2-1/16-Ne>1/4 .
\]
The upper cutoff has $\gamma_U=0$ for $u\ge y$ and
$\gamma_U=1-u/y$ on $[x,y]$. The lower one has
$\gamma_L=(u/x-1)_+$ for $u\le t_L$, and
$\gamma_L=(1-2u/\lambda_L)_+$ for $u\ge t_L$.
Since $\lambda_L\ge8y$, the second branch is at least
$3/4$ for $u\le y$. On $[x(1+\delta),y(1-\delta)]$ both
$\gamma_U$ and $\gamma_L$ are therefore at least $\delta$.
For $i<j$, \eqref{walkcompare} gives
\[
 \min(F_i^U,F_i^L)\ge\delta h_i-Ne
 \ge\delta/2-\delta/50>\delta/20 .
\]
Thus all three capped arrays equal one there. Outside $(x,y]$ we have $F_i^UF_i^L=0$.

The uncovered part of $(x,y]$ has logarithmic measure at most
$\log(1+\delta)-\log(1-\delta)$ even if the inner interval
is empty. Since the squared error is at most one on each of
the first $j$ layers and zero elsewhere, this proves
\eqref{rectapprox}.
\end{proof}

\subsection{Height and error of the rectangular cutoff}
\sectionopening{In this subsection, we quantify the cutoff estimate of Lemma~\ref{rectanglecutoff} at precision $T$ to obtain the rectangular case of Input~\ref{elementarycost}.}

Here $T$ denotes a precision parameter, $T\to\infty$, with
\[
  1\le j\le n,\quad n\log(2Y),\log q\le T,\quad
  \log Y,\log y=O(\log T),\qquad x\ge T^{4000}.
\]
The modulus $q$ is assumed $\ge 8(2Y)^n T^{500}$.
Take $S_1=T^{24}$ as the working parameter of
Proposition~\ref{iterationcost} and choose
\begin{align*}
 \delta&=(12T^3)^{-1},\qquad B=\lceil300NT^3\rceil,\qquad
 e=1/(2B),\quad n'=\max(n,2B+5),\\
 k&=\lceil 8NyS_1^{60}/x\rceil+2,\qquad
 Q_0=\max(q,8(2Y)^{n'})\lceil S_1\rceil^{40},\quad
 Q_1=Q_0\lceil S_1\rceil^{40}.
\end{align*}

Then $Ne\le\delta/50$, $N=O(T^3)$, $n'=O(T^6)$,
$\log Q_1,n'\log(2Y)\le T^{12}$. Moreover
\[
 S_1^{60}\le t_H,t_U,t_L,\qquad
 \max_i\lambda_i\ll Ny S_1^{60}.
\]
For example $t_U\gg x/(N S_1^{60})$ and $t_L\ge x$.
Assume $Y$ is large enough, with $\zeta$ small enough, for
Proposition~\ref{iterationcost} with this $k$ and each $t_i$.
One sufficient choice is
\[
 G_1=(yT^{2000})^4,\quad
 \Lambda\ge G_1^{1000},\qquad
 Y^{1/d}\ge S_1^{400}(1+\max\lambda_i)^2,\quad
 \zeta\le S_1^{-400}.
\]
These are fixed power conditions on $y,T$.

Put $L_0=\max(2,\log G_1,\log Y,\log S_1)$. Then
$L_0^5\le T$ eventually, after the fixed exponents have been chosen.
Indeed $8A\le k\le11A$ for $A=NyS_1^{60}/x$, whence
\[
 t_U\ge\frac{2x}{11NS_1^{60}}\ge S_1^{60},\qquad
 \max_i\lambda_i\le22NyS_1^{60}\le G_1^{1/3}.
\]

For each of the three $n'$-layer arrays at $Q_1$ we have
\[
\text{height}\ll_L N^2 y S_1^{60} T^{12}L_0^5,\qquad
 \text{error}\ll_L N/S_1.
\]
Put $D_2=Q_1$, $D_1=Q_0\lceil S_1\rceil^{20}$ and $D_0=Q_0$.
We use the construction of Section~\ref{proveoperations}
for \emph{arbitrary} $0\le a,\theta\le S_1$. Its output
on the old and new variables has arrays $a\wedge\theta$
and $(a-\theta)_+$, respectively, by \eqref{splitidentity}.
For $D_2\to D_1$ retain the new variable, with thresholds
$h_j,0,0$ in the three cases. At $D_1$ scale the outputs by
$4,20/\delta,20/\delta$ and retain their capped terms at
threshold one, using $D_0$ for the discarded variable.
Add the three capped terms on a common input at $D_1$.
A last change $D_1\to D_0$ at threshold two retains the excess.
Indeed $D_{i-1}S_1^{20}\le D_i$ for $i=1,2$ and
$D_0\ge8p^{n'}S_1^{40}$. Throughout,
$h_j\le N/4$ and the scaled entries are
$O(N/\delta)=O(T^6)\le S_1$.
Prescribe the retained input at $D_1$ and adjoin independent
boxes for the discarded variables, as in Section~\ref{proveoperations}.
For each cap use the approximation for the excess on the uniform
input required by the split. After scaling, clip and recenter before
the next operation. The scaled arrays are bounded by $S_1$.
Take the product of the auxiliary conditional distributions over
the entire common finite alphabet. Each construction retains its
joint law with that alphabet. On the retained input use the same
admissible residue for all three capped arrays and add their
majorants. This is flat addition on one variable. The largest partial height is
\[
 O_L\left((4+40/\delta)
\big(N^2y S_1^{60}T^{12}L_0^5+S_1^{30}\big)\right)
 =o(G_1),
\]
and the corresponding error is
$O_L((4+40/\delta)(N+1)/S_1)=o(1)$.
The logarithms of the auxiliary moduli multiplied by $d$
are at most $S_1$ for large $T$.

Since $N\ll T^3$, $S_1=T^{24}$ and $L_0^5\le T$ eventually,
the height and error before replacing the function by the
indicator are respectively
\[
 O_L\big(yT^{1461}L_0^5+T^{723}\big)
    \ll_L yT^{1462}+T^{723},
 \qquad O_L(T^{-18}).
\]
Replace it by $J_j((x,y])$ using Lemma~\ref{rectanglecutoff} and
\eqref{coneisom}.

This adds $\sqrt{3j\delta}\le1/(2T)$
to the error. The new array uses only $j\le n$ layers.
At $Q_0$ first take a corrected uniform residue of depth $n'$
with disagreement probability at most $p^{n'}/Q_0\le S_1^{-40}/8$.
Its projection to $n$ digits is uniform and represents the same
indicator array, since the last $n'-n$ differences in $\Gamma_p$
vanish. Any admissible residue of depth $n$ differs from this
projection with probability at most $2S_1^{-20}$.
Thus \eqref{couplingcharge} contributes $O_L(S_1^{-15/2})$
uniformly in that residue. We now split at threshold zero
from $Q_0$ to $q$ and retain the new variable.

At the last change the depth has already been reduced to $n$.
Only $q\ge4p^nS_1^{20}$ for each sample prime and
$qS_1^{20}\le Q_0$ are needed. In particular the same argument
applies if $q\ge8p^nT^{500}$ for every such prime, even
when $q<8(2Y)^nT^{500}$. The preceding height bound plus
$O_L(S_1^{30})$ is at most $yT^{2000}$, and the total error is
\[
 \frac1{2T}+O_L(T^{-18}+S_1^{-15/2}+S_1^{-1})\le T^{-1}.
\]
Thus
\begin{equation}\label{roughrect}
 \mathcal C_q\big(J_j((x,y]);\, yT^{2000},\, T^{-1}\big)
 \quad\text{holds with range at most }T^{72}
 \text{ and tolerance }T^{-480}
\end{equation}
for all sufficiently large $T$. If the tolerance is decreased
and the range increased, the same approximation still applies.

For part three of Input~\ref{elementarycost}, use $T=m^{40}$,
$q=Q_*$, $y\le j_0$ and $x\ge\beta$, increasing $c_{\rm el}$ to
at least $2000$. All the power conditions are arranged by increasing
the exponents in Section~\ref{scales} in their stated order.
Here $S=m^{40c}\ge T^{24}$, so the resulting range and
tolerance suffice. This proves the third estimate under the
same assumptions as the second and the operations on height bounds.

\section{From intervals to a point for each input}\label{singlearray}
\sectionopening{The result on rectangles also provides the polynomial height
bounds for the individual terms in the interpolation data.
We give the passage from a bound on average to the equivariant
choice used in Sections~\ref{auxcompare} and~\ref{secondprime}.}

\subsection{An approximation on a fixed grid}
\sectionopening{In this subsection, we combine the rectangle estimate \eqref{roughrect}~(\S\ref{rectprofiles}) with the height bound \eqref{meshadd} on a fixed grid.}

Write $D$ for a precision parameter here, not a modulus.
Suppose $a(i,u)\in[0,1]$ decreases in $i$ with $a(n,u)=0$,
is constant on at most $D$ disjoint grid intervals $(x_l,y_l]$
and vanishes elsewhere. Assume
\begin{gather*}
 n\log(2Y),\ d\log q\le D,\qquad
 D^{2000000}\le\min_l x_l,\quad \max_l y_l\le M<Y,\\
 q\ge16Y^n D^{250000},\qquad\log Y=O(\log D).
\end{gather*}
Take the size and concentration assumptions of \eqref{roughrect}
with $T=D^{500}$, uniformly up to $M$.

We can replace
$(2Y)^n$ in the lower bound on the final modulus there by
$2Y^n$. Indeed $p^n\le Y^n\exp(n\zeta)\le 2Y^n$ for every
$p\in\mathcal S$, and the higher-depth moduli $Q_0,Q_1$
can still be chosen with $(2Y)^{n'}$. Their logarithmic bounds
are unchanged. In what follows we can increase the bound
$\mathcal G$ on height bounds and then the lower bound on $\Lambda$
by fixed powers, with $\log\mathcal G=O(\log D)$.

Put $a_{il}=a(i,y_l)$. Telescoping gives
\begin{equation}\label{gridexp}
 a=\sum_{l}\sum_{j=1}^n
       (a_{j-1,l}-a_{j,l})J_j((x_l,y_l]).
\end{equation}
Every coefficient belongs to $[0,1]$. For a uniform box variable
$X$ at modulus $q$, apply \eqref{roughrect} to all terms on
this same variable, with the chosen automorphism.
Take a common finite refinement over $X$ for these flags.
First scale the terms by their coefficients and center them.
For each resulting flag use Lemma~\ref{translatedheightmesh}
at spacing $\delta=D^{-600}$ to choose an offset without
increasing its height. Recenter and form the prescribed sum.
The offsets may differ, since the sum of two translates of
$\delta\Z$ is a translate of $\delta\Z$. At each prime use
one and the same admissible residue of $X$ for every term. By
\eqref{meshadd} the height and range of the centered result $y$
are bounded by
\[
   H(y)\le M D^{1000010},\qquad R\le D^{36004}.
\]
Indeed the total of the input heights is at most
$MD^{1000002}$, the sum of ranges is at most
$D^2(D^{36000}+2)$ if the terms are already centered,
and at most $D^2(2D^{36000}+2)$ after centering arbitrary
terms. In either case the additional height is
$O_L(D^2R\log D)$.

One can center each input first, since
the target has mean zero and reduction preserves means.
This does not increase the height, at most doubles the initial range
and decreases the squared error by the square of the
removed mean. The same bounds on height and range hold
for every partial sum.

Explicitly set $H_*=MD^{1000010}$, $R_*=D^{36004}$.
At each internal vertex of the sum let $D_p$ be the
squared distance loss of its two summands. By
\eqref{directloss}, for the sampling law $\log p/\Lambda$,
\[
 \Pr\{\exists\text{ vertex with }D_p>D^{-1004}\}
 \le \frac{4d D^{1006}R_*(2H_*+2C_L R_*)}{\Lambda}
 \ll_L\frac{M D^{1037020}}{\Lambda}.
\]
Thus $\Lambda\ge M D^{1037621}$ suffices to make this
probability at most $D^{-600}$ for large $D$, as guaranteed
by Section~\ref{powercheck}.

By \eqref{sumred} the sum of
the errors on the complement is at most
$D^2D^{-502}=D^{-500}$. The rounding and centering
errors at the leaves sum to at most $2D^2D^{-600}$.
Use flat addition in the residue model for \eqref{gridexp}.
By Markov's inequality the sum of the original error majorants,
of mean $\le D^{-498}$, is $\le D^{-240}$ off probability
$D^{-258}$. Consequently, outside probability $2D^{-258}$,
\begin{equation}\label{rawgrid}
 \operatorname{dist}(r_p y,\Gamma_p(a,E))\le 2D^{-240}
\end{equation}
for all admissible $E$ at tolerance $D^{-240000}$.
Such residues exist by $p^n/q\le D^{-250000}/8$.

\subsection{Projection onto the stabilizer and removal of the invariant part}
\sectionopening{In this subsection, we project the approximants in \eqref{rawgrid} to obtain a point invariant under the stabilizer of the input.}

Use a complete centered CAT$(0)$ cone with the coordinate
symmetries of Section~\ref{geometry}. Assume that the change of
coordinates transports rational flags and reductions, that
the centered targets $\Gamma_p(a,E)$ have zero projection
onto the residue invariant cone containing the reductions
of the global invariant points, and that every globally
invariant vector $v$ in the
original cone has an invariant opposite $v^-$ satisfying
\begin{equation}\label{invline}
      (w,v)_0+(w,v^-)_0=0\qquad\text{for every }w.
\end{equation}
Here invariant means fixed by all the coordinate permutations.
This last condition is used only for the invariant directions.
For such $v$ the pairing with $v$ is additive for $\boxplus$,
by applying \eqref{super} to $v$ and $v^-$. Write $\Pi$ for
projection onto the invariant cone.

\begin{lemma}\label{stabilizerpoint}
Under the preceding hypotheses, for each uniform box variable
$X$ and the approximant $y$ of \eqref{rawgrid} there is a point
$J_a(X)$ fixed by the stabilizer of $X$ such that
\[
 \Pi J_a(X)=0,\qquad
 \operatorname{dist}(J_a(X),y)\le14D^{-240}.
\]
If the approximation is constructed first at one representative
of each orbit, the points $J_a(X)$ can be chosen equivariantly.
The approximants themselves need not be fixed by the stabilizer.
\end{lemma}
\begin{proof}
First project $y$ to the points fixed by permutations preserving
$X$, obtaining $z$.

To estimate the displacement let $gX=X$.
At a prime satisfying \eqref{rawgrid}, $gE$ is also admissible
for $X$, so the two reduced targets have distance
$O(D^{-1000})$ by \eqref{resrules} and the disagreement estimate.
The two approximants $y,gy$ have the same range and height.
By \eqref{directloss},
\[
 \Pr_p\{D_p(y,gy)>D^{-480}\}
 \le \frac{4dD^{480}R_*(2H_*+2C_LR_*)}{\Lambda}=o(1).
\]
For each fixed $g$ we may therefore choose a prime satisfying
both \eqref{rawgrid} and $D_p(y,gy)\le D^{-480}$.

The event in \eqref{rawgrid} is uniform in admissible
residues, so it applies to $E$ and $gE$ at this prime.
No union bound over the stabilizer is needed. For this $g$
the triangle inequality at the chosen prime gives
\[
 \operatorname{dist}(r_p y,r_p gy)\le4D^{-240}+O(D^{-1000}).
\]
Adding back the loss in squared distance gives
\[
 \operatorname{dist}(y,gy)^2
 \le (4D^{-240}+O(D^{-1000}))^2+D^{-480}.
\]
Hence
\[
 \sup_{gX=X}\operatorname{dist}(y,gy)\le 6D^{-240},\qquad
                 \operatorname{dist}(y,z)\le 6D^{-240}.
\]
For the second assertion take the point nearest zero in the
closed convex hull of the orbit. It is fixed by uniqueness and
lies in the same closed ball about $y$.

Now let $v=\Pi z$. For projection onto any closed convex cone
$C$ the projected norm equals
\[
  |\Pi_C z|=\sup_{w\in C,\ |w|\le1}(z,w)_0 .
\]
Indeed minimize the distance over each nonnegative ray.
At one prime in \eqref{rawgrid}, reduction carries an invariant
$w$ to an invariant vector of the same norm and increases the
pairing. In particular $(\Gamma_p(a,E),r_p w)_0\le0$.
For $|w|\le1$ the quadrilateral inequality in the proof of
\eqref{lipschitz}, with the fourth point the origin, gives
\[
 (z,w)_0\le(r_p z,r_p w)_0
 \le \operatorname{dist}(r_p z,\Gamma_p(a,E)).
\]
This uses the ambient residue pairing even when the target
is constructed in the generated space, by the fixed cone
comparison of Section~\ref{commonheight}. Taking the supremum gives
\[
 |v|\le\operatorname{dist}(r_p z,\Gamma_p(a,E))\le8D^{-240}.
\]
Set $J_a(X)=z\boxplus v^-$.

For invariant $w$ and $t>0$ the point $v\boxplus tw$ is
invariant. Minimality of $v$ and superadditivity give
\[
 0\le d(z,v\boxplus tw)^2-d(z,v)^2
 \le t^2|w|^2+2t\big((v,w)_0-(z,w)_0\big).
\]
Divide by $2t$ and let $t\downarrow0$.
The two inequalities obtained from superadditivity against
$w,w^-$ must be equalities by \eqref{invline}. Therefore
\[
 (J_a(X),w)_0=(z,w)_0-(v,w)_0\le0.
\]
Hence $\Pi J_a(X)=0$. By contraction of addition,
\[
 \operatorname{dist}(J_a(X),z)\le |v^-|=|v|\le8D^{-240}.
\]
Adding the first displacement proves the distance bound.
This point is still fixed by the stabilizer of $X$. For a
representative $X_0$ and $X=gX_0$ set $J_a(X)=gJ_a(X_0)$.
If $g'X_0=X$ then $(g')^{-1}g$ fixes $J_a(X_0)$, so this choice
is independent of $g$. The bound holds against every transported
approximant $gy_0$ by isometry. This uses the usual simultaneous
realization on uniform finite refinements, where two uniform
variables with the same indices are carried to one another by a
permutation matching the fibers.
\end{proof}

For each modulus and automorphism take $J_0(X)=0$ and,
for a nonzero array, make the choice after removing trailing
zero layers and combining adjacent intervals on which all
entries agree. Use this same choice under subdivision or
extension by zero. Indeed if $a$ ends at depth $j\le n$,
then for a uniform $E$ modulo $p^n$,
\[
 \Gamma_p(a,E)=\Gamma_p(a,E\bmod p^j)
\]
by the vanishing of all higher differences. The projection
is uniform and can only decrease the probability of
disagreement. Subdivision preserves the residue sum by
\eqref{zgram} and its additivity statement.

\subsection{Using the same points at different precisions}
\sectionopening{In this subsection, we show that the point of Lemma~\ref{stabilizerpoint} satisfies the required bounds at every coarser precision.}

For $T\le D$ with $n\log(2Y)\le T$, the point $J_a(X)$ of
Lemma~\ref{stabilizerpoint} satisfies
\[
 \operatorname{dist}(r_p J_a(X),\Gamma_p(a,E'))\le T^{-200}
\]
outside probability $\le T^{-200}$ for every $E'$ admissible
at tolerance $T^{-804}$. Indeed compare $E'$ with an $E$ as in
\eqref{rawgrid}. Their disagreement probability is at most
$2T^{-804}$ and the entropy of their difference is
$O(T^{-803})$. Use \eqref{resrules} and nonexpansion of reduction.
At tolerance $t^{-80}$ with $n\log(2Y)\le t\le D$ the same
proof gives error $\le t^{-30}$. The approximating flag $y$
is unchanged throughout.

In the notation of Section~\ref{scales} take $D=T'$,
increasing $c_*$ so that $D$ dominates $T_1^3$ and $T_2^{30}$,
$\zeta=D^{-c_*}\le D^{-4800000}$ and
$\tau\le D^{-804}$. Increase $s$ to ensure $\beta\ge D^{2000000}$.
All the grids in question have at most $D$ cells and
$M\le\beta D^2$. Use the lower bounds for the moduli in
Sections~\ref{shear}, \ref{splitcost} and \ref{singleplace}
with $c_F,c_3$ sufficiently large.

For the smallest moduli this
uses $Y^n$ in the displayed lower bound of this section.
Taking $\mathcal G$ and then $a_0$ sufficiently large ensures
the polynomial bounds above and the hypotheses of
\eqref{roughrect}. The exponents for these polynomial bounds
do not depend on $a_0$. The factor $\log Y$ is $O(\log D)$
once $a_0$ is fixed.
For Lemma~\ref{globaldistance} the original moduli satisfy
$q\ge W_0\ge(2Y(\beta D)^{c_*})^{2m+2}$. Since $n\le2m$,
\[
 p^n/q\le (2Y)^{2m}/W_0\le\beta^{-1}\le\tau.
\]
Thus a coupling at tolerance $\tau$ exists here. The
weaker lower bound $16Y^nD^{250000}$ used in
\eqref{rawgrid} already suffices for the two coarser
tolerances above. At the original moduli take $T=D$ in the preceding
one-array estimate. Since $\tau\le D^{-804}$, this supplies
the individual comparisons before Lemma~\ref{globaldistance}
with $e_0=D^{-1}$. The sum comparison and \eqref{redloss}
are supplied by Section~\ref{heightaddition}.
The individual comparisons also hold with the finer
local errors of Sections~\ref{auxcompare} and~\ref{secondprime}.

In particular the one-array and sum assertions used to construct
\eqref{zires} now follow from the preceding geometric inputs.
If an actual normalized term is a multiple $cJ_a(X)$, $0\le c\le1$,
use this multiple throughout, by homogeneity of the residue
construction. This avoids any requirement of equality with a
separate choice for $ca$. Neither projection argument proves
the opposite compatibility with the full box used in the
fixed-place comparison of Section~\ref{obsfinish}.

\section{Specializing at a prescribed node}\label{atnode}
\sectionopening{The height argument of Section~\ref{sharpcost} requires a
pairing with evaluation at a node. At such a point ordinary
evaluation on $W_e$ can lose rank even in characteristic zero.
Lemma~\ref{nodeformula} computes the specialized image by
two linear systems under the saturation, exactness and degree
rules of Sections~\ref{poly} and~\ref{evaluation}.}

\begin{lemma}\label{nodeformula}
Fix $a=a_i$, $h=2R_i$ and $1\le e\le 2R$. On $W_e^{h+1}$ put
\[
 T_j(f_0,\ldots,f_h)=[t^j]\sum_{l=0}^h t^l f_l(a+t),\qquad
 U=\ker(T_0,\ldots,T_{h-1}).
\]
Then the evaluation $Y_a^{\rm mod}(R-e+1)$ of the saturated
family is $T_h U$. The same assertion holds in the residue
field if the nodes remain distinct.
\end{lemma}
\begin{proof}
For $f\in U$ put $G(X)=\sum_{l=0}^h(X-a)^l f_l(X)$.
By definition of $U$,
\[
 G(a+t)\equiv t^h T_h f\pmod{t^{h+1}} .
\]
Saturation permits division by $(X-a)^h$, so
$T_hU\subseteq Y_a^{\rm mod}(R-e+1)$.

Conversely, let $F$ be any polynomial of arbitrary degree
in the step $R-e+1$ of the saturated family. Multiply it by
\[
  (X-a)^h\prod_{j\ne i}\left(\frac{X-a_j}{a-a_j}\right)^{2R_j}.
\]
The result lies in $\mathcal B(R-e+1)_m\cap W_m$ for sufficiently
large $m$, using homogenization when necessary. By the equality
of ranks in the proof of \eqref{interenergy} this intersection
consists exactly of the polynomial multiples and sums from $W_e$.
Expand the multipliers around $a$ through order $h$. The first
$h$ coefficients vanish and the coefficient of order $h$ is
$F(a)$. This gives the reverse inclusion after taking the join.
\end{proof}

\begin{proposition}\label{nodespec}
Let $G\ge2$. Take finite integral word flags at distinct finite nodes
$a_i\in\mathcal O_L$. Assume that the number of nodes, total range,
height and logarithmic node size are polynomially bounded in $G$.
Call $p$ good if the nodes remain distinct after reduction.
At each prescribed node $a$,
\[
 \sum_{p\in\mathcal S\ {\rm good}}(\log p)
  \operatorname{dist}(r_p Y_a^{\rm mod},
                         (Y^p_{\bar a})^{\rm mod})^2\le G^{O_L(1)} .
\]
The exponent also depends on the assumed polynomial bounds.
\end{proposition}
\begin{proof}
Apply \eqref{commoncut} to $(T_0,\ldots,T_{h-1})$ on
$W_e^{h+1}$, omitting this constraint if $h=0$.
The domain has height $(h+1)h_L(W_e)$ by additivity.
By \eqref{uniformW} and the binomial formula, the height
of the kernel $U$ is polynomially bounded. Apply
\eqref{commoncut} to $T_h$ on $U$ and use \eqref{embedloss}.
For its rank drop $\delta_e(p)$ at the chosen split embedding
this bounds $\sum_{p\in\mathcal S}(\log p)\delta_e(p)$
by a polynomial, since the prime weight is $d$ times
the embedding weight.

By reduction of the defining constraints, $r_p U$ lies in the
corresponding kernel over the residue field. Its image under
$T_h$ is therefore contained in both steps being compared.
This image has rank $r_e-\delta_e(p)$ by Lemma~\ref{nodeformula}.
The other step has rank $r_e+\Delta_e(p)-\Delta_{e-1}(p)$,
since the saturated evaluation rank is the first difference
of the coefficient ranks even at a prescribed node.
Indeed the rank of the family is computed at a spare point
and saturation preserves this evaluation rank at every point.
Thus the two codimensions
of the common part are at most $\delta_e(p)$ and
$\delta_e(p)+\Delta_e(p)$.

The same double sum as in
\eqref{specdist} bounds the squared distance by
\[
       2R\sum_{e=1}^{2R}(2\delta_e(p)+\Delta_e(p)).
\]
Sum with weights $\log p$ and use Section~\ref{evaluation}.
\end{proof}
The reverse inclusion in Lemma~\ref{nodeformula}
can be read entirely as a relation on coefficient spaces.
Write $A=\mathcal B(R-e+1)$ and let $D_i$ be the degree
$2R$ multiplier in that proof. Fix a length $n$ and take
$m\ge n+2R+e$. Introduce the relation
\[
 \mathcal R=\left\{(F,(g_j))\in A_n\times W_e^{m-e+1}:
              D_i F=\sum_{j=0}^{m-e}X^j g_j\right\}.
\]

The projection onto $A_n$ is onto by the intersection
identity of Section~\ref{maxfamily}. Map the second coordinates to
\[
 f_l=\sum_{j=l}^{m-e}\binom jl a^{j-l}g_j,\qquad 0\le l\le h .
\]
Modulo $(X-a)^{h+1}$ the right side of the defining equation
is $\sum_l(X-a)^lf_l$. Hence the map lands in $U$ and the two
maps from $\mathcal R$ to the coefficient object given by
$T_h f$ and $F(a)$ agree. This proves the desired inclusion
for each $n$ without choosing a section of any projection.
In the forward direction the sum has length at most $e+h$
and the exact quotient has length at most $e$, so the
membership follows by the saturation rule in fixed lengths.

We record the sizes in Proposition~\ref{nodespec}. With
$B$ from \eqref{uniformW} and $C_L$ enlarged, one has
\begin{equation}\label{nodeledger}
 H(Y_a^{\rm mod})+
 \sum_\iota\omega_\iota\sum_{e=1}^{2R}
          (\delta_e(\iota)+\Delta_e(\iota))\ll_L R^2 B
\end{equation}
on the good embeddings. Indeed $h(W_e^{h+1})\le(h+1)B$.
The matrix with coefficient vectors $T_0,\ldots,T_{h-1}$ has ambient
size $O(R^2)$ but image rank at most $h\le2R$. Each
entry has house at most $(2H)^{2R}$ since a column
corresponds to a single monomial in one input.

Thus
\eqref{commoncut} gives
\[
 h(U)\le(h+1)B+O_L(R^2\log(2H(R+1))).
\]
Apply the same estimate to $T_h$ on $U$, now with
image rank at most one, retaining both the image height
and all the rank drops. This contributes $O_L(RB)$ per $e$.
Sum and use \eqref{uniformW} for the remaining terms.
In particular, on the same embeddings,
\[
 \sum_\iota\omega_\iota
 \operatorname{dist}(R_\iota Y_a^{\rm mod},
                    (Y^\iota_{\bar a})^{\rm mod})^2
 \le 4R\sum_\iota\omega_\iota\sum_{e=1}^{2R}
             (\delta_e(\iota)+\Delta_e(\iota))
 \ll_L R^3 B .
\]
The bound uses the actual finite nodes of the construction
and is independent of the choice of good embeddings.

This proof does not assert that saturation commutes with reduction.
The additional loss arises from one coefficient image after
imposing the preceding zero coefficients.

\subsection{A common part of the three jet spaces}
\sectionopening{In this subsection, we use the specialization estimate of Proposition~\ref{nodespec} to bound the codimension of a common subspace of the three jet spaces.}

Fix a good unramified embedding and a finite integral
point $x$ with residue $v$. Delete nodes of range zero.
For $1\le e\le2R$ write $A=\mathcal B(R-e+1)$,
$A'$ for the corresponding step constructed from the
reduced data, and $\bar A$ for the saturation of the
reduction of $A$. Set
\[
 \epsilon_e=
 \begin{cases}
 \Delta_{e-1}& v\text{ off the nodes},\\
 \delta_{e,i}&v=\bar a_i ,
 \end{cases}
 \qquad
 r'_e=r_e+\Delta_e-\Delta_{e-1}.
\]
For every integer $l\ge1$ the following three subobjects
of the $l$-jet space have a common subobject of rank
at least $l(r_e-\epsilon_e)$:
\begin{equation}\label{threejets}
  r_P J_x(A,l),\qquad J_v^0(A,l),\qquad J_v(A',l).
\end{equation}
Here the middle term is the image before saturation
in \eqref{defect}, contained in $J_v(\bar A,l)$.

The quantity $\delta_{e,i}$ is the loss $\delta_e$ of
Proposition~\ref{nodespec} at $a_i$. Off the nodes
use the reduction of $W_e$ as
a space of polynomial coefficients. At a node use
the reduction of $U$ of Lemma~\ref{nodeformula} and
apply the quotient map
\[
 (f_j)_{0\le j\le h}\longmapsto
       (X-a_i)^{-h}\sum_{j=0}^h(X-a_i)^j f_j .
\]
On the kernel this is integral. In the basis of powers
of $X-a_i$ simply discard the first $h$ zero coordinates
and shift the rest.

Write $A_n$ and $A'_n$ for the length $n$ coefficient
spaces of the two families at this fixed step.
By \eqref{fieldred} the reduced quotient matrix sends
$R_\iota U$ into $R_\iota(A_e)$. The reduced vanishing
conditions and saturation over the residue field put the
same image in $A'_e$. This construction uses $a_i$ for the
division even if $x\ne a_i$ and $v=\bar a_i$.
The same two inclusions hold off the nodes.
Call the resulting polynomial subobject $D$. Evaluation
at $v$ on $D$ has rank at least $r_e-\epsilon_e$ by
Lemma~\ref{spec} or the definition of $\delta_e$.

Take the $l$-jets of the sums
$\sum_{j=0}^{l-1}(X-v)^jg_j$ with $g_j\in D$.
Each summand lies in all three spaces in \eqref{threejets},
using the integral lift $(X-x)^j$ and the Taylor map
at $x$ for the first. In particular, the integral
Taylor map on $A_{e+l-1}$ uses $x$, while its reduction
depends only on $v$. The $j$th summand has its earlier
coefficients zero and its $j$th coefficient fills
$\operatorname{ev}_v D$. Adjoining them in descending
order gives the claimed lower bound. Only coefficient
length $e+l-1$ is used, consistent with
\eqref{finitejetlength}.

Consequently $o_v(A,l)\le l\epsilon_e$. Also the
distance in rank between any two of the three full
jet spaces, with $J_v(\bar A,l)$ in the middle, is
at most $l(2\epsilon_e+\Delta_e)$, since their ranks
are $lr_e,lr_e,lr'_e$. For any two of the corresponding
jet filtrations $Z,Z'$ the double sum in \eqref{specdist}
therefore gives
\begin{equation}\label{jetuniformloss}
 l^{-1}\operatorname{dist}(Z,Z')^2
         \le 2R\sum_{e=1}^{2R}(2\epsilon_e+\Delta_e).
\end{equation}

In particular the same error works for all jet lengths.
Off the nodes there is a sharper estimate. The two
codimensions in the first and third spaces are at most
$l\Delta_{e-1}$ and $l\Delta_e$, respectively, so for
that pair the right side can be replaced by
$4R\sum_e\Delta_e$, also for the second and third.
These estimates compare jets at one point. For a sum
over many points at a single prime one still has the
shared defect bound of Lemma~\ref{defectsum}.

More explicitly, at each good embedding put
\[
  E_\iota^*=2R\sum_{e=1}^{2R}
    \left(3\Delta_e(\iota)+2\sum_i\delta_{e,i}(\iota)\right).
\]
Then with $B$ as in \eqref{uniformW},
\begin{equation}\label{alljetcost}
 \sup_{x\in\mathcal O_L,\ l\ge1}
 \max_{Z,Z'}\frac{\operatorname{dist}(Z,Z')^2}{l}
 \le E_\iota^*,\qquad
 \sum_{\iota\ {\rm good}}\omega_\iota E_\iota^*
                          \ll_L R^3 B .
\end{equation}

The first assertion follows by summing the step
estimate, using $\Delta_0=\Delta_{2R}=0$.
For the second keep $k_i=2R_i$ in the height bound for the
kernel in \eqref{nodeledger}. The input height is
at most $(k_i+1)B$. The two maps there have total
ambient size $O(R(k_i+1))$, image ranks at most
$k_i,1$, and log houses $O(R\log(2H))$. By
\eqref{commoncut} their total contribution, including
input height, is $O_L((k_i+1)B)$.

Hence for each $e$
\[
 \sum_i\sum_{\iota\ {\rm good}}
       \omega_\iota\delta_{e,i}(\iota)
 \ll_L B\sum_i(k_i+1)\ll_L RB .
\]
Now use \eqref{uniformW} and sum in $e$. Thus even
if $x$ and $l$ are chosen after the embedding, the
same summable bound applies. It requires distinct
reductions of the prescribed nodes among themselves.

The same bound applies at projective points. At the
chosen place write the point as $[a:b]$ with $a,b$
integral and at least one a unit there. Such coordinates
exist by taking a uniformizer of the local discrete
valuation ring to clear the common valuation and then
clearing denominators away from the place. Choose
$(c,d)$ equal to one of the two coordinate vectors
so that $ad-bc$ is a unit. Take jets in the chart
\[
                 (X,Z)=(a+cT,b+dT).
\]

This is a regular parameter on both sides of reduction.
For each $j$ multiply the length $e$ homogeneous
polynomials in $D$ by the reduction of
\[
             (bX-aZ)^j L(X,Z)^{l-1-j},
       \qquad L\in\{X,Z\},\quad L(a,b)\text{ a unit}.
\]
Their leading coefficients in order $j$ are the
evaluations at $(\bar a,\bar b)$ multiplied by the
nonzero reduction of $(bc-ad)^j L(a,b)^{l-1-j}$.
The same descending rank argument proves
\eqref{threejets}--\eqref{alljetcost}. At residue
infinity use the leading coefficient on $W_e$,
whose kernel on the reduced constraint space is
$W_{e-1}^P$. A different integral chart invertible at
the place changes jets by the same invertible triangular
map after reduction, since the change of parameter has
unit linear coefficient and the trivialization changes
by a unit series. These maps preserve the jet ranks
and the distances between the three filtrations.

\Needspace{6\baselineskip}
\begin{lemma}\label{oneevent}
Use the sampling law $\log P/\Lambda$ of
Proposition~\ref{cluster}, with one chosen embedding per
prime. Fix finite integral word flags of total range
$R\ge1$ over $L$ at distinct finite integral nodes
of house at most $H$, where $H\ge1$ as in \eqref{uniformW}.
For $\tau>0$, outside a set of probability
\begin{equation}\label{eventcost}
 \ll_L\frac{K^2\log(2H)+R^3B/\tau}{\Lambda},
\end{equation}
the nodes have distinct reductions and
\[
 0\le\|Y^P\|^2-\|Y\|^2\le\tau,\qquad
 \operatorname{dist}(Z,Z')\le\sqrt{l\tau}
\]
for all projective evaluation points over $L$, all jet
lengths $l\ge1$ and all three comparisons of
\eqref{alljetcost}.

Here $K$ counts the prescribed nodes
and $B$ is the bound in \eqref{uniformW}.
\end{lemma}
\begin{proof}
For each pair of nodes the exceptional primes divide
the nonzero integer $|N_{L/\Q}(a_i-a_j)|\le(2H)^d$.
At the remaining primes use \eqref{specnorm}, which
involves only ranks of coefficient spaces and hence
needs no choice of evaluation point. In the notation
of \eqref{alljetcost},
\[
 2\sum_e\Delta_e(P)\le E_\iota^*,\qquad
 \sum_{P\ {\rm remaining}}\frac{\log P}{\Lambda}
        E_\iota^*\ll_L\frac{dR^3 B}{\Lambda}.
\]
Use Markov's inequality once on this quantity. The
factor $d$ converts the embedding weight to the prime
weight. The bound on the jets is deterministic on the
event $E_\iota^*\le\tau$.
\end{proof}

Thus for \eqref{goodinterp} one may take $l=\tau=1$
after choosing the data. In this application the contribution
of $R^3 B$ is polynomial in $\beta T$. For a finite
collection of augmented lists one adds \eqref{eventcost}
over the lists only if the same prime is needed for
all of them. This estimate concerns specialization.
The residue interpolation formulas and the comparison
with $Q(x)$ have their own hypotheses on the prime.

\proofstep{Comparison with a test before taking the evaluation image}
There is another way to return to the field in
\eqref{interpolmatch}. It uses the heights of the inputs
and of the comparison flag only. We give the estimate
also for a test involving several Taylor coefficients.

\begin{proposition}\label{mixedrows}
Keep the data of Lemma~\ref{oneevent}. Take a point
$x$ off the nodes over $L$, integral or represented by
a primitive rational integer pair as in
\eqref{ordinaryevalcost}. Its reduction may be a node.
For integral $x$ use the affine chart. For a primitive
pair $(a,b)$ let $M\ge\max(1,|a|,|b|)$ and choose once
$c,d\in\Z$ with
\[
                   ad-bc=1,\qquad |c|,|d|\le M .
\]
If $|b|\ge2$, take a representative of the inverse of
$a$ modulo $|b|$ with $|d|\le |b|/2$ and put
$c=(ad-1)/b$. Then $|c|\le |a|/2+1/|b|\le M$.
For $|b|=1$ take $(c,d)=(-b,0)$, and for $b=0$ take
$(c,d)=(0,a)$. Use this fixed chart over the field
and at every reduction. In the affine case take
$M\ge1$ bounding the house of $x$.
The formal parameter is regular at every reduction. Indeed,
if $b$ is a unit the derivative of $(a+cT)/(b+dT)$ at zero
is $-1/b^2$, and if $a$ is a unit the derivative of the
reciprocal is $1/a^2$. In the latter case we use the reciprocal
as the local coordinate. We compute both jet flags in the
coefficient basis of this fixed parametrization. A change of
trivialization of a homogeneous polynomial multiplies its
local expansion by a unit series. This preserves the full
jet space, which is stable under multiplication by $T$.
We keep the coefficient basis of the test fixed throughout.

For $l\ge1$ fix before choosing the place a flag $q$, a finite word in
the $l$ coefficient copies of this chart with weights in
$[-S,S]$. For jets use rank divided by $l$, distance
$d_l$ in this normalization and
\[
       H_l(q)=l^{-1}\int_{-S}^S h_L(q(t))\,\dd t .
\]

Write $J,J'$ for the full $l$-jet flags of $Y,Y^P$
at $x,\bar x$ respectively, and $q'=r_Pq$. For
each embedding with distinct reduced nodes there is
a nonnegative $F_\iota$ such that
\begin{align}
 d_l(J,q)^2-d_l(J',q')^2
   +(2S+1)(\|Y^P\|^2-\|Y\|^2)&\le 2F_\iota ,
                                                   \label{mixedrowdist}\\
 \sum_\iota\omega_\iota F_\iota
      &\ll_L R\big(S B_x+H_l(q)\big),\notag\\
 B_x&=\sum_i H(z_i)+R^2\log(2HM(R+1)).\notag
\end{align}
Here $M$ is the bound for the coordinates of $x$.

The implied constant is independent of $l$. The
majorant may depend on $x,l,q$.
\end{proposition}
\begin{proof}
For each $1\le e\le2R$ take $l$ copies of the
constraints on $W_e$. Use the following additional
condition with $V=q(t)$:
\begin{equation}\label{mixedrowmap}
        \sum_{j=0}^{l-1}T^j f_j(x+T)\bmod T^l\in V,
        \qquad f_j\in W_e .
\end{equation}
In a projective chart evaluate the degree $e-1$
homogenizations on $(a+cT,b+dT)$ instead.
Denote by $k$ the dimension of this constrained
space divided by $l$, and by $k'$ the same
quantity computed from the reduced equations with
$V'=q'(t)$. Set $\chi_e(t)=k'-k$.

Use $r$ for ordinary rank and $r_l=r/l$ on jets.
Write $w_e=r(W_e)$, $w'_e=r(W_e^P)$ and let
$A,A'$ be the steps of $J,J'$ at $R-e+1$.
Over the field the image before imposing $V$ is
all of $A$. It lies there by saturation, and at
successive orders the terms $T^jf_j$ give
total rank $l(w_e-w_{e-1})$ by evaluation
off the nodes. This is the whole rank by
\eqref{jetnorm}. Over the residue field denote the
corresponding image by $I\subseteq A'$.

Then
\[
 \begin{aligned}
 k&=w_{e-1}+r_l(A\cap V),\\
 k'&=w'_{e-1}+r_l(A')-r_l(I)+r_l(I\cap V').
 \end{aligned}
\]
Indeed $r_l(A')=w'_e-w'_{e-1}$ even at a node.

Here one computes the family rank at a spare point
and uses the full jet rank of the saturated family at
$\bar x$, independently of the image $I$.
Consequently, with $\sigma_e(t)=r_l(A'+V')-r_l(I+V')$,
\begin{equation}\label{mixedrowbalance}
 r_l(A'\cap V')-r_l(A\cap V)
       +\Delta_{e-1}+\sigma_e(t)=\chi_e(t).
\end{equation}
The nonnegative term $\sigma_e(t)$ accounts for
the possible failure of the coefficient image to
fill the saturated jet after reduction.

Sum in $e$ and integrate over $-S\le t\le S$.
The integral of the first difference, summed in
$e$, is the change of pairing. Indeed the two
test flags have the same ranks, and the change in
the sum of ranks of the jet steps is
$\sum_e(\Delta_e-\Delta_{e-1})=0$, so both lower
endpoint corrections cancel. By \eqref{specnorm}
and \eqref{jetnorm},
\[
 \begin{aligned}
 F_\iota&=\sum_e\int_{-S}^S\chi_e(t)\,\dd t,\\
 2F_\iota
   &=d_l(J,q)^2-d_l(J',q')^2\\
   &\quad +(2S+1)(\|Y^P\|^2-\|Y\|^2)
                +2\sum_e\int_{-S}^S\sigma_e(t)\,\dd t .
 \end{aligned}
\]
In fact $\sum_e\Delta_{e-1}=\sum_e\Delta_e$, which
explains the coefficient $2S+1$.

For the height bound introduce one variable in each
prescribed target of \eqref{polypres} and one
variable in $V$, subtracting these variables from
the outputs of the respective matrices. Projection
onto the coefficients identifies the kernel with
the constrained space on both sides.

The domain
rank is preserved, so $l\chi_e(t)$ is the rank drop
of this single integral map. In particular
$\chi_e(t)\ge0$. The domain height is
$l\sum_i H(z_i)+h_L(V)$. There are at most
$l(2R+1)$ output coordinates. A linear form of \eqref{mixedrowmap}
uses at most $e$ consecutive input polynomials,
each with $e$ coefficients, and one test variable.
Every entry of the entire map has house at most
$(2HM)^{2R}$.

In the projective chart the sum of the absolute values
of the coefficients of
$(a+cT)^i(b+dT)^{e-1-i}$ at each embedding is at most
$(2M)^{e-1}$. Thus the same entry bound applies.
Both the integral matrix and the test $V=q(t)$ are fixed
throughout the sum over embeddings.

By \eqref{sparsefield} and
\eqref{embedloss},
\[
       \sum_\iota\omega_\iota\chi_e(t)
           \ll_L B_x+l^{-1}h_L(V).
\]
Here the term for the sizes of the supports divided by $l$ is
$O_L(R\log(2R))$. Integrate and sum to conclude.
\end{proof}

In particular, in the last comparison of
Proposition~\ref{alljets}, take $l=1$ and $q=KQ'$
with $Q'$ a finite word approximation to $Q(x)$ within
$\beta T^{-20}$, fixed before the sample prime is chosen.
Use the approximation of Input~\ref{appinterp} with polynomial
height and range. If its absolute range is bounded by $S_0$,
then $S=K S_0$ suffices and $H_1(q)=K H_1(Q')$.
Together with the bounds on the nodes and the coordinates of
$x$, this gives a polynomial bound in $\beta T$ in
\eqref{mixedrowdist}, with exponents independent of $a_0$.
Thus we may require $2F_\iota\le1$ at the sample
prime at an additional exceptional probability
$O_L(R(S B_x+H_1(q))/\Lambda)$. At a prime good
also for the input approximations, use
\eqref{curvedist} and Proposition~\ref{intervar}:
\[
 \begin{aligned}
 d(Y_x/K,Q(x))
   &\le K^{-1}\big(1+d(Y^P_{\bar x},K r_PQ')\big)
                                    +\beta T^{-20}\\
   &\le K^{-1}+e_*+2UT/K+3\beta T^{-20}.
 \end{aligned}
\]
Centering can only improve the comparison.

This
argument needs no approximation to $Y_x$ in height.
The mixed linear form is used at a fixed field point and
allows a collision of its reduction with a prescribed
node. It does not allow a collision between two
prescribed nodes.

\section{Transfers for the sharp height bound}\label{sharpfinish}
\sectionopening{In this section, we give the remaining estimates in Inputs~\ref{shortheight}
and~\ref{threeway} under the residue rule of Input~\ref{twores},
the preceding geometric and degree assumptions, and the moment
bounds at all integer orders furnished by \eqref{arraygaussian}~(\S\ref{singlevarproof}). Here $p$ is again
an auxiliary prime. We allow the intermediate weight functions in the
height calculation to depend on $p$, with the same admissibility
condition at each $p$ and a single rational approximant. This is
necessary for the three-node calculation.}

\subsection{Clipping before interpolation}
\sectionopening{In this subsection, we use the Gaussian law \eqref{arraygaussian}~(\S\ref{singlevarproof}) to estimate the error of clipping the residue weights before interpolation.}

Let $Z$ be a centered target of \eqref{arraygaussian},
or a centered scalar target as in
Proposition~\ref{frameconditioning}. Put $\sigma=\|Z\|$. Its rank law gives
\[
     \int|u|^{2l}\dd\lambda_Z(u)\le (2l-1)!!\,\sigma^{2l}
                     \qquad(l=1,2,\ldots).
\]
For $r>0$ the pointwise bound
$(|u|-r)_+^2\le r^{2-2l}|u|^{2l}$ gives
\[
 \operatorname{dist}(Z,C_r Z)^2
 \le r^{2-2l}(2l-1)!!\,\sigma^{2l}
 \le r^2\left(\frac{\sqrt{2l}\,\sigma}{r}\right)^{2l}.
\]
For the normalized data of the square-root step,
$\sigma^2=\int (f/x)^2\dd u/u\le1/2+\log 2$.

For the three-node
step the bound is $\sigma^2\le\log p\le L_1$. Put $r=L_1^2$,
$l=\lceil L_1\rceil$. In both cases the error is at most $S^{-4}$
for all sufficiently large $m$, since $\log S=O(L_1)$.
Therefore, for a finite rational word flag $y$ of height $\le B$,
clip and center, then multiply by $x$ and round at mesh one
as in Section~\ref{heightaddition}. The result $z$ satisfies
\begin{align}
 H(z)&\le xB,\qquad R(z)\le 2xL_1^2+2,\notag\\
 \operatorname{dist}(r_p z,xZ)&\le
   x\big(\operatorname{dist}(r_p y,Z)+S^{-4}\big)+1 .
 \label{clipsharp}
\end{align}
Indeed reduction preserves the rank law and commutes with the
changes of weights. Clipping and centering are contractions and
$Z$ is centered. Thus the coefficient of the original distance is
one. Transport the same rounded flag by all the permutations
of the input variable.

For clarity, put $P_rY=C_rY-\operatorname{mean}(C_rY)$.
For a centered target $Z$ and any approximant $Y$,
\[
 d(P_rY,Z)\le d(Y,Z)+d(C_rZ,Z).
\]
Indeed centering contracts distance, as does clipping
both arguments. Only $Z$ is required to have a Gaussian
law. The grid offset for rounding $xP_ry$ is chosen
from the height of this one global flag, before applying
any permutation or reduction.

\proofstep{Averaging with a common input}
There is a version of the transfer with one estimate
for all the midpoint errors. It allows the number of
copies to grow without a corresponding increase in the
height allowance.

\begin{proposition}\label{sharedmidpoints}
Assume the word height bound of Theorem~\ref{closeprice}
with no modifying terms and the chosen embeddings at $\mathcal S$.
Let $y_1,\ldots,y_M$ be finite word flags, $M=2^l\ge2$,
with weights in a common interval of length $W>0$.
Suppose every permutation of the list is induced by an
isometry preserving height and midpoints. Write
$D=\operatorname{dist}(y_1,y_2)$ and $y$ for their
balanced iterated midpoint, pairing in list order.

Write $y_p$ for the result of the same operations on the
reduced leaves. Then
\[
 H(y)+\frac1{2dW}\sum_{p\in\mathcal S}(\log p)
     \operatorname{dist}(r_py,y_p)^2
             \le H(y_1)+O(\Psi_W(D)).
\]
In particular suppose that at each good prime the reduced
leaves have distance at most $f_p$ from
$A_p\boxplus B_{p,i}$, where these targets are sums on a
common flat with $B_{p,i}$ pairwise orthogonal of norm
$\le u_p$.

Then, with $\mathbb E$ for the original
weights $(\log p)/\Lambda$,
\[
 \mathbb E\big[1_{\rm good}
          \operatorname{dist}(r_py,A_p)\big]
 \le \mathbb E\big[1_{\rm good}(f_p+u_p/\sqrt M)\big]
    +O\left(\sqrt{dW(H(y_1)+\Psi_W(D))/\Lambda}\right).
\]
\end{proposition}
\begin{proof}
For two disjoint blocks of $2^j$ leaves each the distance
$D_j$ between their iterated midpoints depends only on $j$.
For four such blocks $a,b,c,d'$ use the midpoint inequality
\eqref{flagcn} on both pairs, writing $m$ for midpoint.

This gives
\[
 \begin{aligned}
 \operatorname{dist}(m(a,b),m(c,d'))^2
 &\le \tfrac14\sum_{i\in\{a,b\},\,k\in\{c,d'\}}
                        \operatorname{dist}(i,k)^2\\
 &\quad-\tfrac14\big(\operatorname{dist}(a,b)^2+
                           \operatorname{dist}(c,d')^2\big)
 =D_j^2/2 .
 \end{aligned}
\]
Here the sum counts the four pairs with multiplicities.
Thus $D_j\le 2^{-j/2}D$. The weights stay in the
given interval, and $\mathfrak d\le\operatorname{dist}$
by the common grid and Cauchy--Schwarz.

At a vertex divide \eqref{widthprice}, with the allowance
\eqref{closecost}, by two. The heights of the two summands now have
coefficients $1/2$, and the local $\mathfrak d$ error at
the midpoint still has weight $(\log p)/(2d)$ by homogeneity.
The $\mathfrak d$ error already present at the summands
propagates with coefficients $1/2$ by the contraction in
Proposition~\ref{treeheight}. Thus the height bound for a whole
level after averaging is $O(\Psi_W(D_j))$. For $0<D\le W$
we have
\[
 \sum_{j<l}\Psi_W(D_j)
 \le\sum_{j\ge0}2^{-j/2}D
          \left(\log(\e W/D)+\tfrac j2\log2\right)
 \ll\Psi_W(D).
\]
The zero case is immediate. Use \eqref{meanrankdist} at
the root. Finally metric convexity averages the leaf
errors, and the flat average of the $B_{p,i}$ has norm
at most $u_p/\sqrt M$. Apply Cauchy--Schwarz to the
remaining error with the original prime weights.
\end{proof}

For both applications below the copies admit this
permutation action. Keep the input $Z$ and a separate
seed for its corrected reductions fixed. On a common
finite refinement put all remaining coordinates of
the first experiment in one block, and adjoin $M-1$
fresh copies of this block.

Indeed a finite rational
conditional table over the retained variables can be
drawn using a single uniform block by taking a common
denominator in each fibre and then a common multiple.
For a pre-existing uniform experiment, number the atoms
in each fibre after refinement, retaining all its
observations.

In particular one transports a word
using the permutation of the full refined box, including
its action on any signed generators. Substituting a
new complement for just one signed observation would
not justify equality of height bounds.

Use one such refinement for all sample primes.
Let $\mathcal B$ be generated by the retained input and
its correction coordinates at all these primes.
We require the discarded residue $D_p$ to be uniform
conditional on $\mathcal B$. This follows in the first
application from the independent uniform correction $C'_p$
in $B-C'_p$, even after conditioning also on $B$.
In the second it follows from the independent correction
$F_p$ in $E_{6,p}-4F_p$ and the invertibility of $4$.
For $q_p$ the cardinality of the residue space, copying
the remaining coordinates independently therefore gives
\[
 \Pr(D_{p,i}=t_i\ (1\le i\le M)\mid\mathcal B)=q_p^{-M}.
\]
Since the retained residue is $\mathcal B$-measurable,
this proves the joint product law at each $p$. The
residue terms lie on the common flat of the independent
product rule. For the rational flags we use only the
permutations of the full blocks.

The good primes may be chosen for the first copy,
since permutations transport every comparison to
the others. Take $M$ a power of two in $[S^{10},2S^{10}]$.
For the two normalized evaluations, before any subsequent
change of modulus, we have $W\ll L_1^2$, $u_p\le3\sqrt{\log p}+2$,
and $H(y_1)\le\mathcal G$ after the prescribed enlargement.
Thus the contributions from the discarded terms
and from interchanging reduction with averaging are
$O_L(S^{-4})$ in mean. The additional height is
$O_L(L_1^2)$, independently of $M$. This gives a
second proof of the averaging estimates below for
the word height, with no rounding at the midpoints.

\subsection{The step to a larger modulus}
\sectionopening{In this subsection, we combine Lemma~\ref{rootcoupling} with \eqref{clipsharp} to transfer the one-layer estimate to a larger modulus.}

Apply Lemma~\ref{rootcoupling} on a common finite refinement.
Write $\pi_j$ for a permutation carrying $X$ to
$[X-j[Y']_{r'}]_{D_0}$. Indeed $X,Y'$ are independent uniforms,
so the translation conditional on $Y'$ lifts by numbering the
atoms in each fibre. Put $E_j=E-(r+j)F$ at the prime $p$.
The uniform residue $\pi_j^{-1}E_j$ is admissible for $X$,
since the disagreement probability is
$O_L((p+K)/b_2)\le S^{-20}$.

Indeed, put $b=b_2$. Since $K<p$ and $b\ge8pS^{21}$,
the bound in Lemma~\ref{rootcoupling} is at most
\[
 d(2+2p+2K)/b\le 3d/(4S^{21})\le S^{-20}.
\]
The permutation acts on the entire refined experiment.
After pullback the residue may depend on the extra
coordinates of the word. The definition of $\mathcal C$
allows this dependence.
Choose $y$ and its majorants $e_p$ once for $X$.
Apply \eqref{clipsharp} and Lemma~\ref{translatedheightmesh}
once to obtain $z$, and set $z_j=\pi_j z$. Then
\begin{align*}
 \sum_j H(z_j)&=K H(z)\le KxB,\\
 \operatorname{dist}(r_pz_j,Z_j)
 &=\operatorname{dist}\bigl(r_pz,
       x\Gamma_p(f/x,\pi_j^{-1}E_j)\bigr)\\
 &\le x(e_p+S^{-4})+1.
\end{align*}
Thus $a_p=e_p+S^{-4}$ works at every node. For part two
take $R=\lceil2xL_1^2+2\rceil$ in
Proposition~\ref{saturatedevaluationheight}. In the word model
Proposition~\ref{commonpolynomial} gives the same estimate for
the height \eqref{hregular}. Translating all weights by their
negative mean preserves height.

For part three apply Lemma~\ref{spec} at $r$ and
Proposition~\ref{nodespec} at the nodes. The nodes
remain distinct since $p>K$.
Here the primes in the lower bound \eqref{indexgain}
have already been counted in the global height.
Only for the specialization comparison do we exclude
the divisors of $\prod_{j=0}^{K-1}(r+j)$.
Put
\[
 B_0=KR,\qquad B_1=KxB+C_L B_0^2\log(2K(B_0+1)).
\]
Let $d_a(p)$ be the specialization distance at $a=r$
or at one of the $K$ nodes, using the saturated
evaluations there. By \eqref{uniformW},
\eqref{specdist} and \eqref{nodeledger},
\[
 \Pr_p\{\text{excluded or }\max_a d_a(p)>1\}
 \ll_L \frac{K\log(r+K)+(1+K)B_0^3B_1}{\Lambda}.
\]
Indeed the ordinary evaluation contributes at most
$8dB_0^2 B_1$ to the sum with weights $\log p$,
and each node contributes $O_L(B_0^3B_1)$.
In particular a polynomial lower bound for $\Lambda$
in $xS$ suffices, since the exponents bounding the data
are independent of $Y$. On the scales of Section~\ref{powercheck} we have
$B_0\ll\mathcal G^4$, $B_1\ll_L\mathcal G^9$,
$K,S,\log(r+K)\le\mathcal G$ and
$\Lambda\ge\mathcal G^{1000}$. The displayed
probability is therefore $O_L(S^{-10})$.

Now apply
Proposition~\ref{intervar} over the residue field. Its evaluation
bound applies also at the nodes since intersection of saturated
families evaluates into the intersection at every point. Use the unnormalized inputs
$Z_j=\Gamma_p(f,E-(r+j)F)$, obtained by multiplying the
one-layer flags of weight function $f/x$ by $x$ before
interpolation. The change from the reduced data to these
$Z_j$ contributes at most $K(xa_p+2)$ in distance for each
evaluation. Input~\ref{twores}
and \eqref{tinygap} incur another error $\le2Kx/p\le1$.
The resulting bound $K(xa_p+2)+2\le K(xa_p+4)$ is part three.

For part four retain $Z$ and the independent seeds used to
correct $Z$ at all the sample primes. Write $\mathcal B$ for
the resulting finite partition. At a fixed prime $p$, the
correction $C'_p$ of $C$ is uniform independently of
$\mathcal B$ and $B$ in the proof of Lemma~\ref{rootcoupling}.
Consequently $F_p=B-C'_p$ is uniform conditionally on
$\mathcal B$, while $E_p$ is fixed on each of its atoms.
Use the full refined permutations above to copy the remaining
variables independently over $\mathcal B$. Thus, for each $p$,
the $M$ discarded residues are independent uniforms independent
of $E_p$. No independence across distinct primes is required.

The height estimate used here precedes the averaging.
Indeed the calculation of Lemma~\ref{rootstep} through the
division of \eqref{evheight} uses only parts one to three.
As $0\le2J(g)-J(f)\le J(f)\le2x^2$, it gives
\[
 H\big(Y_r/(Kx)\big)
 \le xS+2x\log r+O_L(xL_1^{12})
 \le 2xS\le\mathcal G
\]
for large $m$. Centering does not change this bound.

The
normalized rational evaluation has range $O(L_1^2)$ after
centering. Take $M$ a power of two in $[S^{10},2S^{10}]$.
The block permutations described above transport the first
comparison to every copy, with the same exceptional primes.
At each level round to mesh $S^{-14}$ before taking midpoints.
By \eqref{meshadd} the additional height at the root is
$O_L(S^3\log S\log M)$, since the heights of the two inputs
enter with coefficients $1/2$. By \eqref{directloss} and
\eqref{sumred} the error in interchanging reduction and a
midpoint is at most $S^{-14}$ except on a set of prime mass
at most $S^{-24}$ for each vertex, as in
Section~\ref{proveoperations}. Discard their union, of mass
at most $(M-1)S^{-24}\le2S^{-14}$.

At each vertex choose the shifts of its two inputs by
Lemma~\ref{translatedheightmesh}, before reduction. They
need not coincide in \eqref{meshadd}. Thus every intermediate
height is at most $2xS+O_L(S^3\log S\log M)=O_L(\mathcal G)$.
For the rounded inputs $u,v$ the probability that
$D_p(u,v)>4S^{-28}$ is
\[
 \ll_L S^{31}(\mathcal G+S^3)/\Lambda\le S^{-24}.
\]
The two rounding errors contribute at most $O(S^{-14})$
at this level by convexity.

Let $w$ be the resulting rational flag. The retained summand
is constant across the copies. The other summands are centered
and orthogonal on their common flat. By convexity of distance
at each midpoint,
\[
 \operatorname{dist}(r_pw,\Gamma_p(g/x,E))
 \le a_p+4/x+
 \left(\frac1M\int_1^p(h(u)/x)^2\frac{\dd u}u\right)^{1/2}
 +O_L(S^{-14}\log M).
\]
The integral is at most $1/2+\log2$. The coupled $E$ disagrees
with the prescribed reduction of $Z$ with probability
$O_L(p/D)$. By \eqref{couplingcharge}, passing to any admissible
residue adds $O_L(S^{-7})$. Clip and recenter as in
Section~\ref{proveoperations}. The exceptional primes contribute
$O_L(S^{-9})(S^3+S^2)=O_L(S^{-6})$ to the average.

The total increase
in height is $O_L(S^{30})$. The assertion for lowering the
modulus is already proved there. This gives the transfer of
Input~\ref{shortheight} on the moduli of
Proposition~\ref{sharpchain}. In particular the coefficient one
is retained in both the height term $B$ and the error $\epsilon$.

\subsection{The three-node construction}
\sectionopening{In this subsection, we specialize Proposition~\ref{iterationcost} to one iteration and thirteen layers to obtain the estimate in Input~\ref{threeway}.}

Use Proposition~\ref{iterationcost} with $B=4$, $N=1$,
$n=13$, $k'=\lceil S^{60}\rceil$, $t=8x/k'$.
Increase $\beta$ initially so that $x\ge S^{121}$.
One can take
\[
     Q_2=b_2^6\lceil S^{20}\rceil^3\lceil(2Y)^{13}\rceil .
\]
All the size conditions hold with $L_0=O(\ell)$ after the
prescribed enlargements of $\mathcal G,Y,\Lambda$.
The first iterate is $g_0$ of Section~\ref{gap}, so it has
height bound $O_L(x\ell^6)$ and error $O_L(1/S)$.
First reduce the depth at $Q_2$.

For each $p\in\mathcal S$
use Lemma~\ref{jointcoupling} with thirteen digits,
and project the uniform residue $E_{13}$ to $E_1\bmod p$.
All weights beyond the first are zero, so this leaves
the target unchanged. With $X$ denoting this input
and $g(X)$ its prescribed residue, we have
\[
 \Pr(E_1\ne g(X)\bmod p)\le p^{13}/Q_2\le S^{-20}/4 .
\]
For another admissible residue use the union of the finite
alphabets of the two experiments. If conditional tables are
needed, couple over their whole common alphabet, including
the input and every shared auxiliary coordinate of the
rational word. This preserves each joint law with the word.
The disagreement bound uses only the two comparisons with
the prescribed reduction of $X$.

By \eqref{couplingcharge} the
extra distance is at most
$4S\sqrt{h_2(2S^{-20})+2S^{-20}\log p}=O_L(S^{-17/2})$.
Here $h_2$ is binary entropy and $\log p\le S$.
The same rational approximant therefore works at depth one.

Now scale by $16$, truncate at one at $Q_2$, and lower
to $Q_1=b_2^6\lceil S^{20}\rceil$ at depth one.
Indeed with $p_*=\max\mathcal S$ we have
\[
 Q_2\ge8p_* S^{40},\qquad
 4p_* S^{20}\le b_2^6\le Q_1\le Q_2 S^{-20}.
\]
These are the size conditions of Section~\ref{proveoperations}
for the truncation, the lowering and the later extraction
at $b_2^6$. No thirteen-digit estimate at $Q_1$ is used.
The fixed number of operations adds $O_L(S^{30})$ in
height bound and $O_L(1/S)$ in error, giving the required estimate
for $U$ since $x\ge S^{121}$.

Put $p_*=\max\mathcal S$ and $D'=\lceil4p_*S^{20}\rceil$.
Fix any uniform $Z$ at modulus $Q_1$ and adjoin an
independent uniform $Y'$ at modulus $D'$. Now set
$X=[Z-6Y']_{Q_1}$. Conditional translation gives
$Z=[X+6Y']_{Q_1}$ and the product law for $(X,Y')$.
At each prime couple $Z,Y'$ to $E_6,F$ on separate
blocks, using a private correction coordinate for each
block and prime.
For $v=0,2,3$ the input may be written
\[
             [Z+(v-6)Y']_{Q_1}.
\]
Write $W_v=[Z+(v-6)Y']_{Q_1}$. Conditional on $Y'$,
$W_v$ is uniform. The residue $E_v=E_6+(v-6)F$ is
uniform conditional on $F$. With $g$ denoting the
prescribed reduction,
\[
 \Pr(E_v\ne g(W_v))\le
 \frac p{Q_1}+\frac p{D'}+\frac{6dD'}{Q_1}
 \le (1/4+o_L(1))S^{-20}\le S^{-20}.
\]
Indeed, in the absence of either coupling error, only a
wrap in one of the $d$ coordinates can cause disagreement.
Here $p_*=\max\mathcal S$, $D'\le5p_* S^{20}$ and
$Q_1\ge(8p_* S^{21})^6 S^{20}$. The same error majorant
$a_p$ for $U$ therefore applies to all three inputs.

Take $B\ll_L x\ell^6$ as above.
Indeed let $\pi_v$ carry $Z$ to $W_v$ by translation
conditional on $Y'$, acting on the full product.
Then $\pi_v^{-1}E_v$ is admissible for $Z$.
Choose the approximant $y$ for $Z$ and round $xP_{L_1^2}y$
once to obtain $z$ as in \eqref{clipsharp}. Thus
\[
 \sum_v H(\pi_vz)\le3xB,\qquad
 d\bigl(r_p(\pi_vz),x\Gamma_p(U,E_v)\bigr)
    \le x(a_p+S^{-4})+1 ,
\]
by the transport of reductions following \eqref{experimentinvariance}
and the invariance of the height in Proposition~\ref{commonfield}.
All three comparisons use the same $a_p$.
Keep the integral inputs without subtracting their rounding
means. By \eqref{hilbert}, the mean after evaluation is
the sum of these means. We center only after evaluation.
Since the residue target is centered, this operation
does not increase the comparison distance.
Let $R_0=\lceil 2xL_1^2+2\rceil$, $R=3R_0$ and
\[
 B'=3xB+C_L R^2\log(12(R+1)).
\]
For the evaluation $Y_6$ at $6$ use \eqref{ordinaryevalcost}
with $H=3$ and $M=6$. Enlarging $C_L$ gives
\[
 H(Y_6)/x\le B'/x
 \ll_L x\ell^6+x L_1^4\log(2xL_1).
\]
All three nodes remain distinct and avoid $6$ at each
$p\in\mathcal S$. Put
$D_p=\operatorname{dist}(r_pY_6,Y^p_6)$.
By \eqref{uniformW} and \eqref{specdist},
\[
 \frac1\Lambda\sum_{p\in\mathcal S}(\log p)D_p^2
 \le \frac{4dR}{\Lambda}
       \sum_{e=1}^{2R}\sum_{p\in\mathcal S}
                      \frac{\log p}d\Delta_e(p)
 \le\frac{8dR^2 B'}{\Lambda}.
\]
Thus $D_p\le1$ outside a set of probability $O_L(S^{-10})$
under the prescribed size conditions.
Put $E=E_6-6F$. Then $(E,F)$ is uniform on $\mathbb F_p^2$
and $E_v=E+vF$. In Input~\ref{twores} use $\gamma=xU$
and take the ordered pair $(2,6)$ where the gap is
positive and the extra direction is $2$, and $(6,2)$
elsewhere. By \eqref{twooutputs} these two sets suffice.
Since the determinant of $(E,F)\mapsto(E+6F,E+2F)$
is $-4$, the resulting terms combine on the independent
scalar coordinates $E_6,E_6-4F$. Their weights before
division are $G_6,G_2$ and $G_6+G_2=3xU$.
Center and divide by
$x$ after evaluation. By Proposition~\ref{intervar},
\eqref{clipsharp} and Input~\ref{twores} with $\gamma=xU$,
the distance to the two weights $(G_6/x,G_2/x)$ on
$(E_6,E_6-4F)$ is at most
\[
 \frac{D_p+3}x+3(a_p+S^{-4}).
\]
Both weights are nonnegative and their sum is $3U$.
The centered weights of the approximant are bounded in
absolute value by $2R/x\ll L_1^2$. Thus on the excluded set
the mean contribution is $O_L((L_1^2+\sqrt S)S^{-10})$.

In making the copies, include in the private block every
coordinate of the refined experiment other than $Z$ and the
seeds correcting $Z$, including any auxiliary coordinates of
the approximating word. If necessary number the fibres over
the retained coordinates as in the proof following
Proposition~\ref{sharedmidpoints}. The block permutations
then transport the entire word and its prescribed opposites.

Choose the corrections of $Z$ and $Y'$ at all sample primes
using independent auxiliary coordinates, separate for the two
blocks. Retain the partition $\mathcal B$ generated by $Z$ and
all its correction coordinates, and copy the whole $Y'$ block
with all its correction coordinates independently $M$ times,
where $M$ is a power of two in $[S^{10},2S^{10}]$.
At each fixed $p$, $E_{6,p}$ is determined by $\mathcal B$
and the $F_{p,i}$ are independent uniforms given $\mathcal B$.
Since $p>3$, for every $t_1,\ldots,t_M\in\mathbb F_p$ we have
\[
 \Pr\big(E_{6,p}-4F_{p,i}=t_i\ (1\le i\le M)\mid\mathcal B\big)
   =p^{-M}.
\]
The conditional law is constant. Thus the differences are independent
of the retained block. Use the same permutations of the full blocks
for the rational words at every prime as in
Proposition~\ref{sharedmidpoints}. The discarded contribution
has norm at most $3\sqrt{(\log p)/M}$.

The same midpoint
argument discards the second weight function with errors
$O_L(S^{30})$ and $O_L(1/S)$, using
$\|G_2/x\|_{\log}\le3\sqrt{\log p}$ for its norm.

Indeed take $W=4R/x$ in Proposition~\ref{sharedmidpoints}.
For the averaged flag $w$ put
\[
 b_p=d(r_pw,\Gamma_p(G_6/x,E_{6,p})).
\]
Since $\Psi_W(D)\le W$ for $0\le D\le W$,
\[
 \begin{aligned}
 H(w)&\le B'/x+O_L(W),\\
 \mathbb E_p b_p
 &\le 3\mathbb E_p a_p+3S^{-4}+4/x+
 3\sqrt{S/M}\\
 &\quad+O_L\left((L_1^2+\sqrt S)S^{-10}
       +\sqrt{dW(B'/x+W)/\Lambda}\right)
 \ll_L S^{-1}.
 \end{aligned}
\]
The exceptional primes here are those of the first
copy, since block permutations transport the comparison.
For the uniformity in couplings, choose the retained
$E_6$ so that it disagrees with the reduction of $Z$ with
probability at most $p/Q_1$ as in Lemma~\ref{jointcoupling}.

For another admissible residue keep the full common
alphabet as in the comparison at depth one above,
including $Z$ and all shared coordinates of the averaged
word. On the resulting joint realization the two
retained residues disagree with probability at most
$p/Q_1+S^{-20}$. Since $G_6/x\le3$,
\eqref{couplingcharge} bounds the additional distance by
$O_L(\sqrt{h_2(2S^{-20})+2S^{-20}\log p})=O_L(1/S)$.
The same approximant therefore works on $Z$ for all
admissible couplings. Apply the unequal-modulus construction of
Section~\ref{proveoperations} with
$D=Q_1$, $D'=b_2^6$, $a=G_6/x$ and $\theta=2-\xi/2$.
Here $4p S^{20}\le D'\le D S^{-20}$.
It gives the pair $a\wedge\theta$ on the old group
and $(a-\theta)_+$ on the new group.

For this split start with the prescribed new box and
adjoin the old box independently. Feed their sum modulo
$Q_1$ to the old approximation. Its corrected residue,
chosen as in Lemma~\ref{jointcoupling}, is admissible.
The sum of the individual corrected residues need only
agree with it outside probability $O_L(S^{-20})$,
including the wrap. Use \eqref{couplingcharge} for this
replacement. The four signed additions use the fixed
boxes and the constant threshold $\theta$, even when
$G_6/x$ varies with $p$.
Keep the new group and the seeds for its corrected residues.
Copy the old group with its private seeds, and apply
Proposition~\ref{sharedmidpoints} to these copies. The
discarded residues are independent uniforms conditional on the
retained group, and the old term has norm
$\le 3\sqrt{\log p}$. With $M$ as above and the clipped
range $O_L(S^3)$, the additional height is $O_L(S^3)$
and the additional mean error is $O_L(1/S)$, by the lower
bound on $\Lambda$. For a different admissible retained residue use
\eqref{couplingcharge} on the union of the two experiments,
preserving both joint laws with the full rational word.
All operations on the rational words use the fixed threshold
$\theta$ and are independent of $p$. No further decrease of
modulus is needed. By \eqref{tentextract} the retained
weight is $\xi e_0(u/x)$.
Multiply by $20$, clip the resulting rational flag at
$S^3/2$ in absolute value and recenter. The height is
at most twenty times the preceding height. By the
range estimate in Section~\ref{proveoperations} the
distance is at most twenty times the preceding distance
plus $O_L(S^{-98})$, since only the scalar target
$e_0(\cdot/x)$ needs a tail estimate. This gives
\eqref{tentbase} with a fixed exponent $c_{\rm t}$ and proves
Input~\ref{threeway} under the stated rules.

It follows from Proposition~\ref{sharpchain} and
Sections~\ref{iteratecost}--\ref{rectprofiles} that all three
parts of Input~\ref{elementarycost} reduce to the geometric,
degree, sampling and residue rules used above. The use of a
rectangle with a polynomial height bound in Section~\ref{singlearray}
is separate. Applying its height bound directly to the main weight functions
would lose the coefficient of $\log Q$.

\section{Real interpolation in characteristic \texorpdfstring{$p$}{p}}\label{realinterp}
\sectionopening{In the residue calculations we used interpolation for arbitrary
real weights. Here we give the passage from integral data to
those weights. This is important even for bounded residue
weight functions. Multiplication of the data by an arbitrary real scalar
need not multiply the evaluation by the same scalar. The relevant
rescalings are powers of $p$.
Lemma~\ref{translatejet} treats translation of the jet test.}

\subsection{Compatibility at integral levels}
\sectionopening{In this subsection, we compare integral interpolation at successive powers of $p$ using the pullback formula \eqref{pull}~(\S\ref{swapsection}).}

Work over an infinite perfect coefficient field of characteristic
$p$. Denote by $\mathcal B(z)$ the integral construction on the
nodes $v$, and by $P_q$ the pullback of \eqref{pull} for $q=p^j$.
Use nodes $v^{1/q}$ for the data $qz$ and the same coefficient
flags with all weights multiplied by $q$. Then
\begin{equation}\label{integralpull}
                  \mathcal B(qz)=qP_q\mathcal B(z).
\end{equation}
In particular at $s^{1/q}$ the evaluated flag is $qY_s$.
For nodes and evaluation points over $\mathbb F_p$ the roots
do not change the points.

To prove \eqref{integralpull}, split length $q(m-1)+r$,
$1\le r\le q$, into $r$ strings of length $m$ and $q-r$ of
length $m-1$ according to the exponent modulo $q$. By
\eqref{polypres} the constrained space is
\[
      W_m^{\,r}\times W_{m-1}^{\,q-r}.
\]
At a node use $(v^{1/q}+T)^q=v+T^q$. In each consecutive
block of $q$ coefficients the required step is the same,
since $\lceil R_i-l/q\rceil=R_i-\lfloor l/q\rfloor$.

The triangular change among the $q$ strings in that block
is invertible, so the conditions are exactly the original ones
on each string. We may use an affine chart avoiding all nodes
and its pullback. The successive rank increment is $r_m$.
Indeed at length $q(m-1)+r$ write the polynomial as
$\sum_{a=0}^{q-1}X^a f_a(X^q)$. At the node with
$q$th power $v$, the coefficients of orders $qj+b$,
$0\le b<q$, are
\[
 \sum_{a=b}^{q-1}\binom ab(v^{1/q})^{a-b}
                    [T^j] f_a(v+T).
\]
The change has diagonal one. The rank difference on
increasing the length from $q(m-1)+r-1$ is $r_m$,
including $r=1$. For an original threshold $b$ put
$e=\max(0,R-\lceil b\rceil+1)$ and
$e'=\max(0,qR-\lceil qb\rceil+1)$.
If $e=0$ then $e'=0$. Otherwise
\[
 e'=q(e-1)+r,\qquad
 r=q\lceil b\rceil-\lceil qb\rceil+1\in\{1,\ldots,q\}.
\]
In homogeneous coordinates $X,Z$, the string indexed
by $a<r$ is multiplied after pullback by $X^a Z^{r-1-a}$.
For $r\le a<q$ its multiplier is $X^a Z^{q+r-1-a}$,
and this shorter string is absent when $e=1$.
Thus every generator belongs to the pulled step, since
both $W_e$ and $W_{e-1}$ belong to the original saturated
step in their respective lengths.
By saturation the whole rescaled step is contained
in this pullback. Both have generic rank $r_e$ by
the increment calculation and \eqref{pull}.
Apply \eqref{finitepreimage} to the rescaled data. Thus
the contained step is maximal among saturated families
of this generic rank. Hence equality holds in every
length and after evaluation. This argument also
explains why the non-node formula of Lemma~\ref{spec} and the
node formula of Proposition~\ref{nodespec} apply to the residue
interpolant with integral input.

\subsection{Interpolation in the completed metric}
\sectionopening{Proposition~\ref{realinterplimit} uses \eqref{integralpull} to put the rescaled interpolants in one metric completion.}

At level $j$ use the generic metric $d_*$ and the usual
evaluation at $s^{1/q}$, but use the normalized quantities
\[
   D^{(j)}_\xi=q^{-1}D_\xi,\qquad
   I^{(j)}_v(\xi;z)=q^{-1}I_{v^{1/q}}(\xi;qz).
\]
The map to the next level is $P_p$. By \eqref{pullmax} and
\eqref{powerjet} it preserves these quantities and the
evaluation on maximal representatives. It is an isometry
for $d_*$ since in length $pm$ the intersection in \eqref{pull}
is the product of $p$ copies of the original intersection.

By \eqref{genmod} and Section~\ref{flagcompletion} the generic
metric and its completion have the cone rules used in
Section~\ref{swapsection}. We can now place the successive
levels in one metric completion. By \eqref{fourjet}, with zero as
one of the tests, $I_v$ extends continuously in the family, and
it is Lipschitz in the test on norm-bounded sets of families.
The same holds for evaluations by \eqref{evalpair}.

\Needspace{8\baselineskip}
\additionalresult
\begin{proposition}[Interpolation of real weights]\label{realinterplimit}
For fixed distinct nodes $v_i$ and a finite list of tests $z_i$
in the completed flag space, take integral approximants
$p^{-j}z_{i,j}\to z_i$. At level $j$ use the nodes
$v_i^{1/p^j}$ as in \eqref{integralpull}. The families
\[
           B_j=p^{-j}\mathcal B((z_{i,j})_i)
\]
converge to a family $B$ independent of the approximants.
Its evaluation at each point is the limit of the corresponding
evaluations. For every family $\xi$ in the completion and
the extended defect defined below one has
\[
 \sum_i I_{v_i}(\xi;z_i)-D_\xi\le [\xi,B],
 \qquad \sum_i I_{v_i}(B;z_i)-D_B=\|B\|^2 .
\]
\end{proposition}
\begin{proof}
Bounded finite flags are dense, so rounding supplies the
approximants. For $h\ge j$, pull the first family to level $h$
by \eqref{integralpull}. Proposition~\ref{intervar} gives
\[
 d_*(B_j,B_h)\le
 \sum_i\operatorname{dist}(p^{-j}z_{i,j},p^{-h}z_{i,h}).
\]
The sequence is Cauchy. Comparing two choices proves independence
of the limit. Continuity of evaluation gives the second assertion.
For integral $z_i$ choose $z_{i,j}=p^j z_i$ to recover the
original values. Define the extended defect by
\[
 D_\xi=\inf_{\xi_j\to\xi}\liminf_j D^{(j)}_{\xi_j},
\]
using finite flags of finite defect and allowing $+\infty$.
Theorem~\ref{intrinsicdefect} computes this infimum by an
increasing sequence of tests at any one point. In particular
it agrees with the normalized defect on maximal representatives.
It is nonnegative and positively homogeneous for positive
scalars.

For every fixed list $z$ and any level family $\xi$
we have
\[
 \sum_i I_{v_i}(\xi;z_i)-D_\xi^{\rm level}\le [\xi,B]
\]
with $D_\xi^{\rm level}$ the defect on that level. Indeed pull
to level $h$, use Lemma~\ref{crossfamily} there with data
$z_{i,h}$, divide by $p^h$ and let $h\to\infty$. Passing to
sequences proves the inequality also for the extended defect.
For any approximating sequence of finite level families
with finite lower limit of the defects, pass to a subsequence
attaining this lower limit. The jet terms and pairings
converge. Taking the infimum of the lower limits of the
defects therefore gives the asserted upper bound. If all
lower limits are infinite the inequality is immediate.

For $\xi=B$ equality follows because
\[
 D^{(j)}_{B_j}
   =\sum_i I^{(j)}_{v_i}(B_j;p^{-j}z_{i,j})-\|B_j\|^2
       \longrightarrow \sum_i I_{v_i}(B;z_i)-\|B\|^2 .
\]

Thus the interpolation attains the bound.
\end{proof}\endgroup
The inequalities of Proposition~\ref{intervar} hold for these
limits as well. At a common level $j$ put $q=p^j$, compare the
two integral interpolants, and divide the distance estimate by
$q$ and the squared-norm estimate by $q^2$. In the latter the
defects cancel before passage to the limit. The remaining
difference of functionals is
\[
 \sum_i\bigl(I^{(j)}_{v_i}(B_j;q^{-1}z'_{i,j})
             -I^{(j)}_{v_i}(B_j;q^{-1}z_{i,j})\bigr)
\]
by homogeneity in the family variable. This converges by
\eqref{fourjet}, since the norms are bounded. Hence the same
constant one applies also to the remainder for real data.

For $\xi,\eta$ of finite extended defect, choose for
each $n$ finite maximal representatives within $1/n$
of the respective limits and with normalized defects
at most $D_\xi+1/n,D_\eta+1/n$. Such choices follow
from the infimum of lower limits and passage to
subsequences. Pull both to a common level $h_n\ge n$
with $h_n$ strictly increasing. Their defects are
unchanged by \eqref{pullmax} and \eqref{powerjet}.
The normalized defects converge to $D_\xi,D_\eta$,
since copying a level forward until the next chosen
level gives sequences in the defining infimum.
Apply Lemma~\ref{familyadd} there to the integral tests
$z_{i,h_n}$ and divide by $p^{h_n}$. The sums converge
by contraction, and the jet terms converge by
\eqref{fourjet}. The extended defect of the sum is at
most the lower limit of the normalized defects of
these sums, again by copying forward. This gives the
superadditive inequality.
This proves the real variational rules used in
Section~\ref{varydigit} under the stated generic rank hypotheses.

\subsection{Translation of a test}
\sectionopening{In this subsection, we combine the jet formula of
Lemma~\ref{jetlimit} with the pairing limit of
Section~\ref{variation} to compute the effect of translating a test.}

\begin{lemma}\label{translatejet}
Use the product rule on coefficient spaces, the jet
formula of Lemma~\ref{jetlimit}, the pairing limit of
Section~\ref{variation} and the normalized passage to real
tests above. For every family $\xi$
in that completion,
\begin{equation}\label{shiftjet}
          I_v(\xi;b\boxplus r)\ge I_v(\xi;b)+[\xi,\underline r].
\end{equation}
The function $b\mapsto I_v(\xi;b)$ is concave on segments.
\end{lemma}
\begin{proof}
In the notation of Lemma~\ref{jetlimit}, let $r^{[m]}$ be
the direct sum of the same test $r$ in each coefficient.

The product splitting gives
\[
 L_m(b\boxplus r)=L_m(b)\boxplus r^{[m]},\qquad
 r^{[m]}=J_m^v\underline r .
\]
Use \eqref{super}, subtract the pairing with $L_m(0)$ and
divide by $m$. The limit is \eqref{shiftjet} by the
real-weight formula of Section~\ref{swapsection}. At level $j$
use $qb,qr$ and divide by $q$. A constant family is unchanged
under pullback, so the same bound follows in the completion.

Also $L_m$ takes a geodesic to a geodesic by the product rule,
since it translates the weights in coefficient $i$ by $i$.
Pairing with a fixed jet flag is concave by \eqref{super}.
Taking the limit, and then the normalized limit over levels,
proves concavity on segments in the test.

For constant $\xi$
the jet is just the ordinary pairing by the same product rule.
\end{proof}
These arguments supply the corresponding assertions in
Inputs~\ref{unitdigit} and~\ref{indjets}. The assertions about
specific shears and contact in those inputs require the
corresponding identities for the weight functions.

\section{The two weights associated with a rational map}\label{ranktwo}
\sectionopening{In this section, we address the interpolation part of Input~\ref{twores}.
First we prove the underlying finite-dimensional identity.
It explains the score, the factor two in the degree term and
the direction of evaluation at a node. We express the polynomial
calculation in terms of vector bundles on the projective line.}

\subsection{Modification of the rank-two bundle}
\sectionopening{In this subsection, we express the score of Section~\ref{gap} in terms of the two degrees of a modified rank-two bundle.}

Work over an algebraically closed field $k$ of characteristic
$p$. For $v\in\mathbb P^1(\mathbb F_p)$ let $l_v$ be the line
through $(1,v)$, using $(0,1)$ at infinity. Let $a_v$ be
nonnegative even integers at the nodes. Define a bundle
$\mathcal E$ by changing the standard lattice at $v$ to
\[
 t^{-a_v/2}l_v[[t]]+t^{a_v/2}k^2[[t]],
\]
where $t$ is a local parameter. Its determinant is trivial with
the standard trivialization. A rational map $F$ of degree $D$
defines a generic line whose saturation in the trivial bundle
is $\mathcal O(-D)$, by taking coprime forms of degree $D$.

Choose a primitive local generator $b$ of the line of $F$
in the standard lattice. Write $b_\parallel,b_\perp$ for
its coordinates in a basis adapted to $l_v$. For $h\in\Z$,
$t^{-h}b$ belongs to the modified lattice precisely when
\[
 h\le\min\big\{\operatorname{ord}_v b_\parallel+a_v/2,\,
                \operatorname{ord}_v b_\perp-a_v/2\big\}.
\]
The transverse order is $r_v(F)$. If it is positive,
$b_\parallel$ is a unit. If it is zero, the transverse term
attains the minimum. Thus the largest $h$ is
$\min(a_v,r_v(F))-a_v/2$.
Hence the saturation of this line in $\mathcal E$ has degree
\begin{equation}\label{scored}
             -D+\sum_v h=\sigma_a(F)/2 .
\end{equation}

Take a maximizing map from Section~\ref{gap}. It is still
maximizing over $k$. A map with strictly larger score would
be distinct and its score plus the original one would be
positive, contradicting the determinant proof of
Lemma~\ref{scoreuniq} over $k$. Put $d_0=s(a)/2\ge0$.
The quotient by the saturated line is a line bundle of degree
$-d_0$. The extension splits since
$H^1(\mathbb P^1,\mathcal O(2d_0))=0$.
In the usual two affine charts this vanishing follows by splitting
a Laurent polynomial into its nonnegative and negative powers.
Consequently
\[
           \mathcal E\simeq
           \mathcal O(d_0)\oplus\mathcal O(-d_0).
\]
Choose determinant one for this splitting by rescaling one
summand. The first line at the generic point is the maximizing
map. If $d_0=0$ the choice of this line will have no effect.

\subsection{Passing to other representations}
\sectionopening{In this subsection, we use the polynomial description \eqref{polypres}~(\S\ref{poly}) to compute the induced weights in a rational representation of $\operatorname{SL}_2$.}

Let $\rho$ be a finite-dimensional rational representation of
$\operatorname{SL}_2$ on $V$. Decompose $V=\bigoplus_m V_m$
under $\operatorname{diag}(t,t^{-1})$ with characters $t^m$.
Write $D_0$ for the flag with weights $m/2$ on $V_m$ and
$D_v=\rho(g_v)D_0$ for $g_v l_0=l_v$. This does not depend
on the choice of $g_v$. The upper triangular unipotent group
preserves each sum of the spaces of weights $\ge m$. Indeed
conjugating its parameter by the torus multiplies the parameter
by $t^2$, so the term of degree $j$ in that parameter raises
the weight by $2j$.

\begin{proposition}\label{ranktwocalc}
Let $y_v$ be integral flags on $V$ all of whose steps are
$\operatorname{SL}_2$-invariant. Write $\mathcal Y_s(z)$ for
evaluation of the interpolation with data $z$. Then
\[
   \mathcal Y_s((a_vD_v\boxplus y_v)_v)
      =s(a)D_{F(s)}\boxplus\mathcal Y_s(y)
              \qquad(s\in\mathbb P^1(k)).
\]
\end{proposition}
\begin{proof}
For integral data $z$ with ranges $R_i$, form the bundle
$\mathcal V(z)$ by the lattice
$\sum_j t^{-j}z_i(j)[[t]]$ at node $i$.

In an affine chart
containing the nodes let $P(X)=\prod_i(X-a_i)^{R_i}$, where
$a_i$ here denotes the location of the node. Sections of
$\mathcal V(z)(-b)$ for integral $b$ are exactly $f/P$ with
$f\in W_{\max(0,R-b+1)}$. Indeed integrality at a node is
\eqref{polypres} and the condition at infinity is the degree
bound. The generic span of these sections gives the weight $b$
step. To evaluate it at $s$, saturate this generic subspace in
the original trivial bundle before taking the fiber. This last
specification matters at the nodes.

Use the determinant-one splitting of $\mathcal E$ as a rational
change of basis $g(X)$, with first column spanning $F(X)$.
In the representation, the lattice of $a_vD_v$ is the image
of the standard lattice by
$\rho(g_v\operatorname{diag}(t^{-a_v/2},t^{a_v/2}))$.
Because $y_v$ is invariant, the lattice of the sum is obtained
by applying this same matrix to the lattice of $y_v$.

Indeed $y_v$ splits into its intersections with the weight
spaces, and one may first work in the $g_v$ basis.
Regular changes of determinant-one basis preserve the lattice
of $y_v$, by invariance of its steps.

To verify this over the local ring, fix an invariant subspace
$U$ among the steps and project the restriction of the
representation on $U$ to $V/U$. Each matrix coefficient is a
regular function on $\operatorname{SL}_2$ vanishing on the
$k$-points, hence is zero since $k$ is algebraically closed
and the group is reduced. It remains zero after substitution
of a matrix over the local ring. Apply this also to the inverse.

Thus in the $g(X)$ basis
the new bundle is
\[
      \bigoplus_m \mathcal V(y|_{V_m})\otimes
                                  \mathcal O(m d_0).
\]
Here the weight subspaces are in the splitting basis and
$y|_{V_m}$ denotes the induced flags. The formula follows locally
by comparing the two lattice bases of $\mathcal E$, whose ratio
is regular and invertible at that point.

In this basis the generic flag is therefore the sum of the
generic flag for $y$ and the constant weights $m d_0$.
The generic flag for $y$ is itself invariant, by the section
description. At any $s$ choose a regular determinant-one basis
whose first column is primitive on the rational line $F$.
It differs from $g(X)$ by an upper triangular rational matrix.

Such a matrix preserves the generic sum since it preserves both
flags, hence also their sum. In the regular basis saturation and
evaluation commute with the change of basis. In the weight
decomposition they commute with the constant shifts because
each summand is independent. The first line evaluates to
$l_{F(s)}$, and the $y$ flag evaluates to $\mathcal Y_s(y)$.
Finally $m d_0=s(a)m/2$, proving the formula.
\end{proof}

\subsection{The limit on one measurable set}
\sectionopening{In this subsection, we pass from Proposition~\ref{ranktwocalc} to the interpolation of real weights supported on a single measurable set.}

Take $q=p^j$ and $a_v=2\lfloor q\omega_v/2\rfloor$.
For real flags $y_v$ with invariant steps, approximate $qy_v$
by integral flags with invariant steps and errors $o(q)$.
After division by $q$, Proposition~\ref{ranktwocalc} and
Section~\ref{realinterp} give for $s\in\mathbb P^1(\mathbb F_p)$
\begin{equation}\label{reprlimit}
 \mathcal Y_s((\omega_vD_v\boxplus y_v)_v)
 =\Delta_{\mathcal N}(\omega)D_{\phi_\omega(s)}
                                      \boxplus\mathcal Y_s(y).
\end{equation}

For positive limiting score the eventual direction is fixed by
uniqueness, as in Section~\ref{gap}. For zero limiting score
boundedness of $|D_v|$ suffices. The identity holds also for
$D_v$ replaced throughout by $p^{-h}D_v$ for a common integer
$h\ge0$. Indeed multiplying every datum by $p^h$ multiplies
evaluation at these rational points by $p^h$, by
\eqref{integralpull} and the metric limit. Apply the identity to
the background $p^h y$ and divide back.

Here is a sufficient approximation hypothesis for applying
this calculation in continuous rank. It makes explicit which
part of the argument on representations remains to be justified.
For $U\subset[1,p)$ measurable put $w=u1_U$,
$X_v=\Gamma_p(w,L_v)$, and let $V=X_0\boxplus X_\infty$ be
the common pair. Assume this pair is independent of the choice
of independent directions and admits the opposite needed to
write
\[
       X_v=D_v^U\boxplus\tfrac12V,\qquad
       D_v^U=X_v\boxplus\tfrac12V^- .
\]

The equal pair gives a translation direction in these calculations.
Assume that one may take its contribution at the nodes outside
interpolation by adding its total at evaluation. Require this for
the other weight functions on disjoint sets as background $y_v$.
We use the following input for $D_v^U$.
\begin{arithinput}[Approximation by representations]\label{reprinput}
For the indicated background on disjoint sets, the centered
directions $D_v^U$ admit approximation by the scaled weight
filtrations $p^{-h}D_v$ of the preceding representation calculation,
with invariant background flags.

Use rank-preserving extensions or limits with the same
metric, addition and interpolation rules.
When passing to quotients by subobjects of rank tending to zero,
use the images of the steps, regularized from the left, in
the original rank units. We require convergence of distances,
sums and evaluations for each fixed finite list. For our purposes
it suffices to have bounded actions satisfying the lattice
calculation of Proposition~\ref{ranktwocalc}.
\end{arithinput}
In particular an approximation only of the pairwise distances
of the directions does not suffice.

For a bounded action the torus decomposition has only finitely
many weights. The proof above in the ordinary finite-dimensional
case identifies the identity needed on such actions. We do not
identify a continuous rank object with a single vector space of
finite dimension.

Fix the cell and its entire finite pencil, all the background
steps being approximated, and the evaluation point. We use
one approximation in Input~\ref{reprinput} for this list,
including the output direction $\phi_\omega(s)$ whenever
the gap is positive. An input perturbation of distances
$\epsilon_v$ changes the evaluated flag by at most
$\sum_v\epsilon_v$ by Proposition~\ref{intervar}.
The output sum changes by at most the sum of the errors
of its terms, with the direction error multiplied by
$\Delta$. Thus the same identity passes to the limit,
also when $\Delta=0$. For a
common weight $\omega$ at $k$ nodes, restore the term
$k\omega V/2$ to obtain
\begin{equation}\label{onecellout}
  \mathcal Y_s((\omega X_v\boxplus y_v)_v)=
  \left(\frac{k\omega-\Delta}{2}V\boxplus
                   \Delta X_{\phi_\omega(s)}\right)
                      \boxplus\mathcal Y_s(y).
\end{equation}
Indeed for each $v$ take a basis containing $v$.
In this basis $V$ is the sum of the two coordinate flags,
and $D_v^U$ is half their difference using the specified
opposites. Hence $D_v^U$ splits along $V,V^-$. The disjoint
backgrounds split along this same pair by the four zero
pairings checked below.

The evaluated background also splits along $V,V^-$.
Indeed each common cut projection preserves every
input step and acts diagonally on all coefficient
equations, hence preserves the saturated evaluation,
including the image in Lemma~\ref{nodeformula}.
This persists in the real limit. The same argument
applies to the pair $D_d^U,D_e^U$ for any distinct
$d,e$, since the background steps are stable for
these projections too. In the basis $d,e$ this pair
and $V,V^-$ split one another. Taking $d=\phi_\omega(s)$,
$x=\Delta D_d^U$ and $y=\mathcal Y_s(y_\bullet)$,
we obtain by \eqref{splittranslations}
\[
 (x\boxplus y)\boxplus cV
       =(x\boxplus cV)\boxplus y\qquad(c\ge0).
\]

Lemma~\ref{gradedshift} therefore
takes the translation $\omega V/2$ at each of the $k$ nodes
to $k\omega V/2$ at evaluation. In a basis containing
$\phi_\omega(s)$ combine it with the centered output by
\eqref{splittranslations}. Both coefficients are nonnegative
since $0\le\Delta\le k\omega$. The scalar $u$ in $w$ multiplies
both weights. It is the ratio $\gamma(u)/u$ which enters the score.

\subsection{From disjoint sets to arbitrary weight functions}
\sectionopening{In this subsection, we combine the evaluations in \eqref{onecellout} on disjoint sets and use the resulting distance formula to pass to general weight functions.}

We give the distance calculation for a finite spectral measure
$m$ on $[1,p)$, before its identification in \eqref{logmeasure}.
Assume the compatible coordinate system rules of Section~\ref{orderspectrum}
with weight function pairing given by $L^2(m)$, and the one-cell
identity \eqref{onecellout} with backgrounds on disjoint
sets. For a bounded nonnegative weight function $\gamma$ write
$P_s(\gamma)$ for the evaluation from its $k$ prescribed
directions in Input~\ref{twores}. Set
\[
 \omega=\gamma(u)/u,\qquad
 \Delta=\Delta_{\mathcal N}(\omega),\qquad d=\phi_\omega(s)
\]
and use primes for the analogous quantities of $\gamma'$.
Define $\Xi_s=|\Delta-\Delta'|$ if $d=d'$ and
$\Xi_s=\Delta+\Delta'$ otherwise. Its value is independent
of the convention for a zero gap.

\begin{lemma}\label{celldistance}
At every rational point $s$, including the nodes,
\begin{equation}\label{cellmetric}
 \operatorname{dist}(P_s(\gamma),P_s(\gamma'))^2
 =\frac12\int_{[1,p)}\!
   \left(k^2(\gamma-\gamma')^2+u^2 \Xi_s^2\right)\dd m
 \le k^2\|\gamma-\gamma'\|_{L^2(m)}^2 .
\end{equation}
\end{lemma}
\begin{proof}
First suppose the ratios are simple and take a common
partition. On a cell $U$ put $\kappa_U=\int_U u^2\dd m$.
Choose a basis of the plane with first direction $d$ and
second direction $d'$ when they differ. Otherwise choose
any independent direction for the second. In this coordinate system
the two flags for $u1_U$ and their respective opposites give
two orthogonal signed coordinate directions, each of squared
norm $\kappa_U$. The common pair $V$ is their positive sum.

Different cells may require different bases. To check
orthogonality between cells, take two vectors or two covectors
in a common coordinate system if independent, and in the same coordinate
otherwise. For a vector and a covector make them dual in one
coordinate if their contraction is nonzero, and use distinct
coordinates otherwise.

Nonzero rescaling does not affect the
flags. In each case the pairing vanishes, by the distinct
coordinate rule or the disjoint supports in the weight function
pairing with the appropriate sign. Thus the chosen pairs
split one another, and \eqref{splittranslations} applies
to their finite sums.

Apply \eqref{onecellout} successively with the remaining
cells as background. On $U$ the two coefficients are
\[
    \tfrac12(k\omega+\Delta,\ k\omega-\Delta).
\]
For the second output use the primed coefficients in the
same order if $d=d'$ and in reverse order otherwise.
The squared distance in these coordinates is therefore
$\kappa_U(k^2(\omega-\omega')^2+\Xi_s^2)/2$.
Summing proves the identity on the partition.

If the directions differ and both gaps are positive, the
maximizing maps at sufficiently high levels are distinct.
Apply Lemma~\ref{scoreuniq} at the first weight and bound
the change of score for the second map by
$\sum_v|a_v-a'_v|$. Division by $p^j$ and passage to the
limit give $\Delta+\Delta'\le k|\omega-\omega'|$.
In all other cases the Lipschitz estimate for the gap gives
the same bound on $\Xi_s$. This proves the inequality.

In particular a positive-gap direction is locally constant
where its gap is positive. At a zero of the gap its entire
directional contribution tends to zero. Thus the integrand
is measurable and converges under bounded pointwise simple
approximation of the two ratios. Use dominated convergence
on the right and Proposition~\ref{intervar} on the left.
For a prescribed partition in Input~\ref{twores}, approximate
the ratio by bounded simple functions and refine each
partition by the prescribed cells. At a point of positive
gap, the leading direction of the approximants eventually
agrees with the prescribed first direction. On such pieces
choose its prescribed complement, permissible since the
equal pair is basis independent. On the remaining pieces
replace the directional summand of the approximation by
one in the prescribed direction. The square of the error
of this change is at most
\[
 2\int_{\{d_j\ne d\}} u^2\Delta_j^2\,\dd m ,
\]
where on the zero set we take $d$ to be the prescribed
first direction. Write $\omega_j=\gamma_j/u$.
On the mismatch set we have
$\Delta_j\le k|\omega_j-\omega|$ by the two-direction bound
if $\Delta>0$, and by the Lipschitz bound if $\Delta=0$.
Thus this squared error is at most
$2k^2\|\gamma_j-\gamma\|_{L^2(m)}^2$. After replacement the sum
of the squared coefficient errors is
\[
 \frac12\int\left(k^2|\gamma_j-\gamma|^2+
                    u^2|\Delta_j-\Delta|^2\right)\dd m
 \le k^2\|\gamma_j-\gamma\|_{L^2(m)}^2 .
\]
The fixed-coordinate isometry therefore gives precisely
the displayed sum of Input~\ref{twores}.
\end{proof}

For example, take $p\ge7$, nodes $0,2,3$ and evaluation
at $6$. On one cell use the ratios $1$ and $3$.
Both gaps equal one by \eqref{oddgap}. The first map is the
identity. For the second use
\[
   T(t)=\frac{t}{6-2t},\qquad R(x)=\frac{x^3(2-x)}{2x-1},
   \qquad F=T^{-1}\circ R\circ T .
\]
Indeed $T$ sends $(0,2,3,6)$ to $(0,1,\infty,-1)$ and
$R(x)-1=-(x-1)^3(x+1)/(2x-1)$. Thus the three contacts
are $3,3,3$, the degree is four and $F(6)=2$.
In the ordered directions $L_6,L_2$ the coefficient pairs
are $(2,1)$ and $(4,5)$. Their squared distance is
$20\kappa_U$, of which $2\kappa_U$ comes from the change
of direction in \eqref{cellmetric}.

\section{From three flags to divided differences}\label{tripleflags}
\sectionopening{In this section, we give a calculation underlying the approximation assumption
of Section~\ref{ranktwo}. The important point in the converse
direction is how the flags at the three nodes $0,1,\infty$
constrain the change of basis.
Throughout this section ranks
are normalized, and the ground field has characteristic $p$.}

Suppose $L_s$, $s\in\mathbb P^1(\mathbb F_p)$, are pairwise
opposite flags for distinct $s$, with atomless rank laws. Assume
\begin{equation}\label{fixedtriple}
  \mathcal Y_s(L_0,L_1,L_\infty)=L_s
                    \quad(s\in\mathbb P^1(\mathbb F_p)),
\end{equation}
with interpolation at $0,1,\infty$ as in
Section~\ref{realinterp}. In the application these are the centered
directions $D_s^U$ or approximations to them. We take
\eqref{fixedtriple} as a hypothesis, independently of
\eqref{reprlimit}, to avoid a circular argument.
Suppose the pair $L_0,L_\infty$ has a common spectral
decomposition with weights $x,-x$. Use its projections on
intervals and the rank given by the spectral law. Only finite
partitions and limits in rank of unions are needed below.

For $j\ge0$ write $\delta=p^{-j}$, and denote the projection to
$i\delta\le x<(i+1)\delta$ by $\pi_i$. Define
\[
   C_n=\sum_{i\in\mathbb Z}\binom{-i-1}{n}\pi_i .
\]
Binomial coefficients of negative integers use the integral
power series expansion before reduction to the ground field.
The sum acts by finitely many scalars on the corresponding
spectral pieces.
For $p^J>n$ the scalar $\binom{-i-1}{n}$ depends only
on $i\bmod p^J$, since $(1+T)^{p^J}=1+T^{p^J}$
in characteristic $p$. This argument uses formal power
series and works also for negative exponents.
Thus the operator is a sum over $p^J$ spectral unions,
whose projections are limits in rank.

We use the coefficient and rank rules of Section~\ref{poly}
also for finite direct decompositions obtained from the spectral
projections.

\subsection{Total rank loss in the triangular system}
\sectionopening{In this subsection, we use \eqref{fixedtriple} to bound the total loss of rank when the three flags are rounded to an integral grading.}

Let $\lambda=p^e$, $e\ge j$, and round the two opposite weights
to $r=\lfloor\lambda x\rfloor$ and $-r$, clipping symmetrically
at a sufficiently large integer $R$. Denote the resulting
flags by $A,-A$, where the minus sign uses this splitting.
Let $B$ denote $\lfloor\lambda L_1\rfloor$ clipped to the same
range. The three rounded flags are each within two of their
respective scaled limits for all sufficiently large $R$,
by square integrability. By \eqref{fixedtriple},
\eqref{integralpull} and Proposition~\ref{intervar}, evaluation
$Y$ of the interpolant at $1$ has
\begin{equation}\label{gaptriple}
          \tfrac12\big(|B|^2-|Y|^2\big)=O(1+\lambda).
\end{equation}
Indeed $\operatorname{dist}(Y,\lambda L_1)\le6$ and
$\operatorname{dist}(B,\lambda L_1)\le2$, whence
\[
 \big||B|^2-|Y|^2\big|
 \le 8\big(2\lambda |L_1|+8\big).
\]

For integral $b$, let $d_b$ denote the rank of the sections
of the three lattices with twist $-b$ as in the proof of
Proposition~\ref{ranktwocalc}. Set $T=X-1$, and in the chosen
splitting put $G(T)=(1+T)^{-r}$. After imposing regularity off the three nodes, the
conditions at zero and infinity give the following
expressions. At $1$ first impose only the scalar bound
on the pole order, namely $R$. Thus $u_h=0$ for $h>R-b$
in
\[
               T^{-b}G(T)\sum_{h\ge0}u_h T^{-h}
\]
with finitely many nonzero $u_h$. To see this, on the weight $r$
remove $X^{-r}$, which removes both modifications. The remaining
rational function may have a pole only at $1$ and must have
order at infinity at least $b$. This gives the displayed powers
of $T^{-1}$, also for negative $b$.

More explicitly, the common denominator for the finite
nodes $0,1$ is $X^R(X-1)^R$. With twist $-b$ the
numerator has degree at most $3R-b$ and the condition at
infinity is imposed on its reversed coefficients.
On the projection of weight $r$, the order at zero must
be at least $-r$ for the rational section, and at infinity
at least $b+r$. Multiplication by $X^r$ therefore gives
a polynomial in $T,T^{-1}$ whose exponents lie between
$-R$ and $-b$. Conversely for $0\le h\le R-b$ the
numerator of the section associated to $u_h$ in this
projection is
\[
                  X^{R-r}(X-1)^{R-b-h}u_h .
\]
It has degree at most $3R-b$ and satisfies both of these
endpoint conditions. If $b>R$ the list is empty.
These changes and their inverses are finite coefficient
maps on the individual projections. Only the conditions
at $1$ remain, and they can be imposed after adding the
projected numerators. No simultaneous splitting with $B$
is required.

Write $v_i=[T^i]G(T)\sum_h u_hT^{-h}$. The constraint at $1$
is $v_i\in B(b-i)$. Since $G(0)=1$, the nonpositive coefficients
determine all $u_h$ by triangular inversion. Hence
\[
    d_b\le d_b^0:=\sum_{h\ge0}\operatorname{rk} B(b+h).
\]
The deficit is exactly the rank of the positive coefficient
constraints on the choices $v_{-h}\in B(b+h)$, taking the
corresponding quotients by $B(b-i)$. These are finite systems.
Write $a_b=d_b^0-d_b$. The definition of $d_b^0$ and
\eqref{polypres} give, respectively,
\[
 d_b^0-d_{b+1}^0=\operatorname{rk} B(b),\qquad
 d_b-d_{b+1}=\operatorname{rk} Y(b),
\]
since $Y$ has the same ranks at all points. Subtract to get
$a_b-a_{b+1}=\operatorname{rk} B(b)-\operatorname{rk} Y(b)$.
For $b\le-3R$, \eqref{hilbert} and cancellation of the
means of $A,-A$ give
\[
 d_b=3R-b+1-3R+\operatorname{mean}(B)=d_b^0 .
\]
For $b>R$ both sides vanish. In particular $a_b$ has
finite support. For every $w\in\Z$ one has
\[
 \sum_{b\in\Z}(2b-1)
       (\mathbf1_{b\le w}-\mathbf1_{b\le0})=w^2 .
\]
Summation by parts now gives
$\sum_b(2b-1)(a_b-a_{b+1})=2\sum_b a_b$, whence
\begin{equation}\label{triangularloss}
  0\le\sum_b(d_b^0-d_b)=\tfrac12(|B|^2-|Y|^2)
                  \ll 1+\lambda .
\end{equation}

\subsection{A repeated block of coefficients}
\sectionopening{In this subsection, we use the rank estimate \eqref{triangularloss} to recover the divided differences from a repeated block of coefficients.}

\begin{lemma}\label{binomialsteps}
For the opposite flags satisfying \eqref{fixedtriple} with
atomless rank laws, the operators $C_n$ defined above satisfy
\begin{equation}\label{divdiff}
              C_n L_1(\beta)\subset L_1(\beta-n\delta)
               \qquad(\beta\in\mathbb R,\ n\ge0).
\end{equation}
\end{lemma}
\begin{proof}
Fix a positive integer $N$ for the spectral cutoff
$|x|<N\delta$. We will let $N$ tend to infinity last.

Fix $n\ge1$ and an integer $a\ge1$. Let $e\ge j+a$ and put
\[
 Q=p^{e-j}=\lambda\delta,\qquad W=Q/p^a,\qquad
 \theta=W/\lambda=\delta/p^a,\qquad b_0=\lfloor\lambda\beta\rfloor .
\]
Restrict the nonpositive coefficients to
$v_{-h}\in L_1(\beta)$ for $0\le h<W$, setting the other
ones to zero. Use the following interval of values of $b$:
\[
                      b_0-2W<b\le b_0-W .
\]

Now $b+h\le b_0$, so these choices belong to $B(b+h)$.
Keep only the positive coefficients at $i=nQ-h'$, $0\le h'<W$.
They are required to lie in
\[
             B(b-nQ+h')\subset L_1(\beta-n\delta-2\theta).
\]
Choose $R$ after $e$, larger than
$NQ+|b_0|+2W+nQ+2$ and large enough for \eqref{gaptriple}.
For each of the chosen $b$,
\[
 b+h\le b_0-1,\qquad
 b-nQ+h'\ge b_0-2W+1-nQ>\lambda(\beta-2\theta-n\delta).
\]
The first inequality allows the indicated domain restriction
and the second allows enlargement of every target step.
The entry of the resulting linear map before the quotient,
on the subspace where $r$ is fixed, is
\begin{equation}\label{coefblock}
     \sum_{l=0}^h\binom{-r}{nQ-h'+l}\binom{r}{h-l}.
\end{equation}
Indeed triangular inversion takes $u_l$ from the nonpositive
part of $(1+T)^r\sum v_{-h}T^{-h}$.

Declare $|x|\ge N\delta$ and the union of the strips
$[i\delta,i\delta+\theta)$ exceptional. On the complement
put $i=\lfloor x/\delta\rfloor$ and write $r=iQ+r_0$ with
$W\le r_0<Q$, increasing $R$ above $NQ$. In characteristic $p$,
\[
 (1+T)^{-r}=(1+T^Q)^{-i-1}(1+T)^{Q-r_0}.
\]
When $l<h'$ the first binomial in \eqref{coefblock} vanishes,
since the exponent modulo $Q$ is $>Q-W$.
When $l\ge h'$ it equals
$\binom{-i-1}{n}\binom{Q-r_0}{l-h'}$.
Consequently the sum is
\[
   \binom{-i-1}{n}[T^{h-h'}](1+T)^{Q-r_0+r}
       =\binom{-i-1}{n}\mathbf1_{h=h'},
\]
using zero for a negative coefficient. This is a diagonal block
of $W$ copies of $C_n$ away from the exceptional spectral set.

Let $\epsilon_{N,a}$ be the rank of that exceptional set.
For subobjects $U,V$ write
\[
 \operatorname{rel}(U,V)=\operatorname{rk} U-\operatorname{rk}(U\cap V).
\]
Replacing the block by the exact diagonal changes the rank by
at most $W\epsilon_{N,a}$, since the difference maps into $W$
copies of the exceptional subobject. Restriction of the domain
and enlargement of the target steps only lower the rank of the
constraints.

Thus for each of the $W$ chosen values of $b$,
\[
 d_b^0-d_b\ge W\left(
 \operatorname{rel}\big(C_n L_1(\beta),L_1(\beta-n\delta-2\theta)\big)
                         -\epsilon_{N,a}\right).
\]
Sum over the $W$ values of $b$. By \eqref{triangularloss},
\[
 \operatorname{rel}\big(C_n L_1(\beta),L_1(\beta-n\delta-2\theta)\big)
 \le \epsilon_{N,a}+O\left(\frac{1+\lambda}{W^2}\right).
\]
First let $e\to\infty$ at fixed $N,a$, so the last term
vanishes. Then let $a\to\infty$. On the bounded spectral interval there
are only finitely many strips, and their ranks tend to zero
by atomlessness. Left continuity gives the desired target step.
Finally let $N\to\infty$. Faithfulness of rank proves
\eqref{divdiff}, the case $n=0$ being immediate.
\end{proof}

\section{Constructing the action from the three flags}\label{slbuild}
\sectionopening{In this section, we prove the algebraic part of the representation
approximation. We use exact projections and a complete rank
metric on endomorphisms with
$d(A,B)=\operatorname{rk}\operatorname{im}(A-B)$.
For complementary subobjects we require the projections along
either summand to exist as maps. For a countable decomposition
we require convergence of the sums of its projections in rank.
These hypotheses concern the ambient rank construction. For
bounded gradings the argument uses just finite block matrices.
We work over an algebraically closed field $k$ of characteristic
$p$, using the initial units of rank also on subobjects and
quotients. In particular $k$ is infinite.
The starting data are the flags of Section~\ref{tripleflags}.}

\subsection{Triangular changes of basis and the group relations}
\sectionopening{In this subsection, we use Lemma~\ref{binomialsteps} to derive the group relations for the triangular changes of basis.}

Use the projections $\pi_i$ of Section~\ref{tripleflags}.
Write $E_i=\operatorname{im}\pi_i$,
$E_{\ge i}=\bigvee_{l\ge i}E_l$, $E_{<i}=\bigvee_{l<i}E_l$
and $P_i=L_1(i\delta)$. By opposite flags and atomlessness
\begin{equation}\label{twocomplements}
   P_i\oplus E_{<i}=\top,\qquad P_i\oplus E_{\ge-i}=\top .
\end{equation}
The first equality uses $L_\infty(-i\delta)$ and the second
$L_0(-i\delta)$ as complements. From Lemma~\ref{binomialsteps} we have
\[
 \left(\sum_i\binom{-i}{n}\pi_i\right)P_j\subset P_{j-n},
 \qquad
 \left(\sum_i\binom{i+1}{n}\pi_i\right)P_j\subset P_{j-n}.
\]
For the first multiply $(1+T)^{-i-1}$ by $1+T$.
For the second substitute $-T/(1+T)$ for $T$ in the same series.
In either case coefficient $n$ uses only coefficients $\le n$.

There is a unique block triangular $U$ with identity diagonal,
blocks $U_{ri}=0$ for $r>i$, and $U E_{\ge i}=P_i$.
Indeed on $E_i$ project onto $P_i$ along $E_{<i}$.
The image of the columns with index $\ge i$ is contained in
$P_i$. Any finite interval of columns is injective by the
triangular diagonal, so the rank of this image is at least
$\operatorname{rk}E_{\ge i}=\operatorname{rk}P_i$.

For a finite interval of grades $I$ let $e_I$ be the
sum of its projections. The operator
$U_I=e_I U e_I+1-e_I$ has an inverse by finite triangular
inversion. The columns defining $U$ converge in rank as
$I$ increases to $\Z$, since the omitted columns have
total rank at most $r(1-e_I)$, where $r$ on maps denotes
image rank. In particular $r(U-U_I)\le2r(1-e_I)$.
Now
\[
 r(U_I^{-1}-U_J^{-1})
 =r\big(U_I^{-1}(U_J-U_I)U_J^{-1}\big)=r(U_J-U_I).
\]
Thus the inverses converge as well, and continuity of
multiplication gives a two-sided inverse of $U$. Its
$(r,i)$ block for $r\le i$ is computed on the finite
interval $[r,i]$. Put
\[
                   U(a)_{ri}=a^{i-r}U_{ri}\qquad(r\le i).
\]
Then $U(1)=U$, $U(0)=1$.

\begin{lemma}\label{unipotent}
                 $U(a)U(b)=U(a+b)$ for all $a,b\in k$.
\end{lemma}
\begin{proof}
Write $D(t)$ for the diagonal with entries $t^{-i}$.
Consider the $(r,i)$ block, $r\le i$, of
$U^{-1}D(t)U D(t)^{-1}$. This is
\[
          \sum_{l=r}^i (U^{-1})_{rl}U_{li}t^{i-l}.
\]
The coefficient of $(t-1)^n$ in $U^{-1}D(t)U$ vanishes on
that block for $n<i-r$, by the first binomial inclusion and
$U^{-1}P_{i-n}=E_{\ge i-n}$. Multiplying its column by $t^i$
preserves this vanishing. The displayed polynomial has degree
at most $i-r$ and leading coefficient $U_{ri}$, so it is
$(t-1)^{i-r}U_{ri}$. It follows that
\[
                     U(t)=U(1)U(t-1).
\]
This is an identity of polynomials on each block. With $a,b$
indeterminates, conjugate by $D(a)$ and put $t=1+b/a$.
Since $D(a)U(t)D(a)^{-1}=U(at)$, we obtain
$U(a+b)=U(a)U(b)$ over $k[a,a^{-1},b]$. Each block on either
side is a polynomial in $a,b$, so the identity holds over
$k[a,b]$ and specializes also at $a=0$.
\end{proof}

Reverse the grading by $i\mapsto-i-1$. The second complement
and second binomial inclusion give a triangular $V(b)$ in the
opposite direction, with $V(1)E_{<-i}=P_i$,
$V(b)_{ri}=b^{r-i}V(1)_{ri}$ for $r\ge i$, and the same
addition law. A subobject stable under the $\pi_i$ and the
projections of \eqref{twocomplements} is stable under every
$U(a),V(b)$ by the column construction. This is the stability
condition on the background in the following argument.

To remove the two tails, put $O_N=\bigvee_i \pi_i P_N$. Both outer sums
$E_{\ge N}$ and $E_{<-N}$ are contained in $O_N$, since
$P_N=U(1)E_{\ge N}=V(1)E_{<-N}$ and the diagonals are
identities. The first description gives
\[
              O_N=\bigvee_{i\in\mathbb Z,\ l\ge N} U_{il}E_l .
\]
Every $U_{ri}U_{il}$ for $r\le i\le l$ equals
$\binom{l-r}{i-r}U_{rl}$ by comparing coefficients in
the polynomial identity in the proof of Lemma~\ref{unipotent}.

Hence $O_N$
is stable under $U(a)$, and by the other description it is
stable under $V(b)$. It is graded. Moreover
\[
       \operatorname{rk}O_N\le(2N+2)\operatorname{rk}P_N
                  \longrightarrow 0 .
\]
Indeed the two tails have the same rank as $P_N$ and each of
the $2N$ middle images has at most that rank. The limit follows
from the second moment bound for $L_1$ at $N\delta$ for
fixed $\delta$. On the quotient by $O_N$ both triangular actions
have only grades $-N,\ldots,N-1$. We continue in that quotient.

\Needspace{4\baselineskip}\proofstep{The group relations}
Let $Z_s$ be the flag $U(s)E_{\ge i}$ indexed by $i$, and put
$Z_\infty(i)=E_{<-i}$. Then
\[
 Z_s=V(1/s)Z_\infty\quad(s\ne0,\infty),\qquad
 U(a)Z_s=Z_{s+a},\qquad V(b)Z_s=Z_{s/(1+bs)} .
\]
For the first identity conjugate $U(1)Z_0=V(1)Z_\infty$ by
$D(s)$. The other two follow by additivity, with $U$ preserving
$Z_\infty$ and $V$ preserving $Z_0$. These formulas include
the projective conventions when a denominator vanishes.

Set
\[
 H(t)|_{E_i}=t^{-2i-1},\quad
 W(t)=U(t)V(-1/t)U(t),\qquad W=W(1).
\]
Since $W$ interchanges the flags at zero and infinity, it takes
grade $i$ to grade $-i-1$, by intersection of steps. Thus
\[
 W(t)=D(t)W D(t)^{-1}=H(t)W,\qquad
 W^2=H(-1),\qquad WH(t)W^{-1}=H(t^{-1}).
\]
For the middle equality use $W(-1)=W^{-1}$.
Also $WU(a)W^{-1}=V(-a)$. Indeed both maps are triangular with
identity diagonal in the increasing direction and carry
$Z_\infty$ to the same flag, since $W$ acts by $s\mapsto-1/s$.
Their ratio preserves both opposite flags and is therefore
diagonal, proving equality.

These identities give a representation of $\operatorname{SL}_2$
with
\[
 \begin{pmatrix}1&0\\a&1\end{pmatrix}\mapsto U(a),\qquad
 \begin{pmatrix}1&b\\0&1\end{pmatrix}\mapsto V(b),\qquad
 \begin{pmatrix}t^{-1}&0\\0&t\end{pmatrix}\mapsto H(t).
\]
For detail, move all diagonal factors to the right, using
$H(t)U(a)H(t)^{-1}=U(t^2a)$, and eliminate $V$ by conjugation.
For $a\ne0$ use
\[
   W U(a)W^{-1}=U(-1/a)H(1/a)W U(-1/a)
\]
from $W(1/a)$.

Thus any word reduces to $U(b)H(t)$ or
$U(b)W U(c)H(t)$. The same identities hold in the two by two
matrices, where these forms are unique by their entries. This
proves the group law, including characteristic two. The matrices
on the bounded grading depend polynomially on the unipotent
parameters and by Laurent monomials on the torus.

The normal
form on the open cell is regular there, and translates of this
cell cover the group. This gives the rational action required in
Section~\ref{ranktwo}. For the torus $\operatorname{diag}(t,t^{-1})$
the weight is $2i+1$ on $E_i$.

\subsection{Finite calculations on the quotient and specialization}
\sectionopening{The bounded quotient already suffices to reduce
the evaluated identity to Proposition~\ref{ranktwocalc}
on ordinary representations. The reduction works in
every characteristic considered here. We give it first
to separate the use of finite-dimensional algebra
from estimates in the rank metric.}

\begin{proposition}\label{finiteorbit}
On a quotient with grades $-N,\ldots,N-1$ as above,
let the backgrounds have integral weights and invariant
steps. For any nonnegative even $a_v$, the formula of
Proposition~\ref{ranktwocalc} holds at every point,
including the nodes. In the exact realization of
Proposition~\ref{exactvectors}, a list of $q$ coefficient
vectors is contained in a rational subrepresentation
of dimension at most
\begin{equation}\label{orbitdimension}
                 q(2N)^2(2N+1).
\end{equation}
No bound on the vector space dimension of the
realization is required.
\end{proposition}
\begin{proof}
Write $M$ for the realized vector space of the quotient.
Use only the graphs of the constant group elements
and the finite weight projections.

The identities of
these maps hold on $M$ by exact realization. The
operators $U(b)$ lie in the span of their $2N$
polynomial coefficients and the $H(t)$ in the span
of $2N$ diagonal projections. Thus the normal forms
$U(b)H(t)$ and $U(b)WU(c)H(t)$ lie together in the
span of at most $(2N)^2+(2N)^3$ fixed maps. The
linear span of the group orbits of the given vectors
therefore satisfies \eqref{orbitdimension}. It is
stable by the group law.

On this finite-dimensional
space the action is rational by the open cell formula
and its translates. Explicitly, one can apply the
coordinate functionals of a basis, extended linearly
to $M$, to the regular expressions for images of
the basis vectors on each cell.

Use all such finite invariant spaces $V$, directed
by taking sums. They contain every finite list of
solution vectors. The weight projections for every conjugate
torus preserve $V$ since they are linear combinations
of constant torus actions. Indeed the finitely many
distinct Laurent monomials are independent as functions
on $k^\times$ over this infinite field. The same
projections preserve each invariant background step.
Thus on the weight $m$ piece in the basis at $v$ the
input at threshold $b$ is just
\[
            M_{v,m}\cap y_v(b-a_v m/2).
\]
Summing over $m$ commutes with restriction to $V$
in this formula, since $V$ is stable under the projections.
The restricted inputs are exactly the ones in the
finite-dimensional proposition.

For integral inputs $z$ as here and any fixed step,
write $P_{s,M}(z)(b)$ for the realized output. Then
\begin{equation}\label{witnessunion}
       P_{s,M}(z)(b)=\bigcup_V P_{s,V}(z|_V)(b).
\end{equation}
Use the same bounds on the weights for every $V$.
Off the nodes the formula for the step is an image
of a finite constraint space. At a node use
Lemma~\ref{nodeformula}. It asks for $h+1$ polynomials
of length $e$, subject to the interpolation tests and
zero output in the first $h$ coordinates.

All their coefficients
lie together in a single $V$, of dimension at most
$(h+1)e(2N)^2(2N+1)$ by \eqref{orbitdimension}.
The equations there are unchanged. Conversely any
such tuple in $V$ is a solution in $M$. The two
constant tails of the filtration cause no difficulty.
This proves \eqref{witnessunion} for the combined
inputs and for the backgrounds alone.

Apply Proposition~\ref{ranktwocalc} on every $V$.
The background output is invariant, since any
constant group element and its inverse preserve
the equations for the auxiliary variables. Its sum with the direction
of weight $s(a)m/2$ on the $m$th piece at $F(s)$
is computed by the same finite weight decomposition.
A directed union commutes with intersections with
fixed weight spaces and with finite sums.

Hence
\eqref{witnessunion} on both sides gives the desired
identity in $M$. Both sides represent allowed subobjects,
so the identity is reflected in the rank model.
The spaces $V$ need not themselves be allowed
subobjects. This proof uses finite equations in
the realization and makes no passage from normalized
rank to dimension on $V$.
\end{proof}

\proofstep{A lost line in the third symmetric power}
In characteristic three take the basis
$X^3,X^2Y,XY^2,Y^3$ of $\operatorname{Sym}^3(k^2)$.
The plane $B=\langle X^3,Y^3\rangle$ is invariant
since $(aX+bY)^3=a^3X^3+b^3Y^3$. Use nodes
$0,1,\infty$, with
\[
       (a_0,a_1,a_\infty)=(4,2,0),\qquad
       (y_0,y_1,y_\infty)=(1_B,0,2\,1_B).
\]
Here $1_B$ has weight one on $B$ and zero on the
quotient. The constant map to $0$ scores $4-2=2$,
so is the unique maximizer by Lemma~\ref{scoreuniq}.
The interpolation of the background is constant
on $3\,1_B$. Thus in the displayed basis the output
weights at every point, including $1$, are
\[
              (3,1,-1,-3)+(3,0,0,3)=(6,1,-1,0).
\]

One can see the top line directly. Use $x$ for
the affine variable on the source and the bounds
$7,3,2$. At threshold six the length is seven.
At zero the four required orders are $0,5,9,12$.
The last two entries therefore vanish. At infinity
the second entry must vanish to order two as a
homogeneous form of degree six, so its affine degree
is at most four and it vanishes as well. At one
write $X^3=(X+Y)^3-Y^3$. The last weight there
requires order six. Consequently
\[
            W_7=k(x-1)^6X^3,\qquad
            \operatorname{ev}_1 W_7=0,\qquad
            P_1((a_vD_v\boxplus y_v)_v)(6)=kX^3 .
\]
The sixth Taylor coefficient after the first six
vanish gives precisely the saturated line.

\Needspace{4\baselineskip}\proofstep{The bounded calculation with rank coefficients}
We specify how to read the bundle argument for a bounded
grading in the rank setting. The splitting of the rank two
bundle is an ordinary calculation over $k$. For the larger
coefficient object assume the following algebraic operations.
The blocks of its endomorphisms carry subobjects to subobjects
and one can impose their linear equations on finite products.

Allow finite matrices over the endomorphism algebra, scalar
rational functions after clearing denominators, and the generic
sum, saturation and evaluation rules of Section~\ref{poly}.
Require exact finite direct decompositions also in the stable
quotients used above. Under these rules the proof of
Proposition~\ref{ranktwocalc} can be performed as follows.

The representation matrices $\rho(g)$ on the open cell are
finite sums of fixed endomorphisms times scalar regular functions.
The same is true on translates of this cell. In particular
$\rho(g(X))$ and its inverse are finite rational expressions.
At any place where $g$ and its inverse are regular, take a
translated cell containing the value of $g$.

Its two expansions
are power series acting on each finite list of coefficients
by triangular matrices with inverse. If a subobject is stable
under the action of all constant elements, it is stable under
the coefficients of these expansions.

Indeed clear the scalar
denominators on the cell. The coefficients of the resulting
polynomial matrix are linear combinations of its values by
polynomial interpolation over the infinite field. A nonempty
open set suffices for this interpolation since a polynomial
vanishing throughout that set is zero.

Now the sections at a fixed twist are a finite coefficient
problem. At the finitely many exceptional places impose the
lattice constraints by the corresponding Laurent coefficients.
At all other places a section is regular.

Multiplication by
$\rho(g(X))$ is a map between such problems with bounded pole
orders, enlarged by the fixed denominators and degrees of the
matrix. The values of the scalar basis in the splitting of
$\mathcal E$ give, locally, regular matrices on the left and
right of the diagonal powers used in
Proposition~\ref{ranktwocalc}.

The regular factors preserve
the invariant background lattices by the preceding paragraph.
The diagonal shifts give precisely $m d_0$ on each grade of
weight $m$. Multiplication by the inverse gives the reverse
map, so the section spaces correspond in both directions.
Their generic spans are carried into one another by the rational
matrix. The background span is stable under all constant
actions, hence under rational changes of basis by the same
coefficient argument.

Here are details at a specialization $s$, where the
scalar splitting matrix need not be regular. Change the
affine chart to make $s$ finite. Represent each of the
two spaces of sections at a fixed twist by a system of
polynomial numerators, clearing one common scalar
denominator, and generate graded systems by homogeneous
multiplication. Denote the systems in the original and
split bases by $M$ and $N$, respectively.

On $N$ use
the sum of the shifted weight systems in the preceding
calculation. Let $g_s$ be a regular determinant-one
basis near $s$ adapted to the maximizing line. Write
\[
       \rho(g_s)=A(X)/a(X),\qquad
       \rho(g_s)^{-1}=B(X)/b(X),\qquad a(s)b(s)\ne0 ,
\]
with polynomial matrices of endomorphisms. There are
nonzero scalar forms $P,Q$, allowed to vanish at $s$,
such that after homogenizing to the indicated degrees
\begin{equation}\label{clearframe}
                  PA N\subset M,\qquad QB M\subset N .
\end{equation}
Indeed the two maps on sections in the splitting basis
are inverse after clearing the fixed denominators.
Replacing the splitting basis by $g_s$ introduces an
upper triangular rational change on the split side.
Each polynomial coefficient after clearing denominators
preserves the background constraints and carries weight
$m$ only to weights $m'\ge m$.

The corresponding
numerator spaces are nested after allowing the degree
increase $(m'-m)d_0\ge0$. Thus multiplication by each
monomial takes the source into the graded system of
the target, with powers of the homogenizing variable
inserted for the degree difference. The inverse change
is also upper triangular. Taking common multiples for
the finitely many weights proves \eqref{clearframe}.
The inclusions are inclusions of images of finite
equation systems, so they persist under multiplication
by arbitrary scalar forms.

For any nonzero form $H$, $A(H^{-1}N)$ lands in
$(PH)^{-1}M$ with the appropriate degree shift.
Take the directed join as in Section~\ref{maxfamily}.
The field here is algebraically closed, so every
scalar denominator factors into the permitted forms.
It follows that $A N^s\subset M^s$ and $B M^s\subset N^s$,
where the superscript denotes saturation. Evaluation
now gives opposite inclusions after applying the two
inverse matrices $A(s)/a(s)$ and $B(s)/b(s)$.

In
particular no division by $P(s)$ or $Q(s)$ occurs.
This proves the specialization assertion even at a
node or a pole of the original splitting basis.
These are finite operations with rank coefficients. No splitting
theorem for arbitrary bundles in the rank category is used.

\Needspace{4\baselineskip}\proofstep{A finite calculation at a pole of the splitting basis}
We give another verification of the specialization, including
all higher jets. Use the polynomial conditions of \eqref{polypres}
over the infinite coefficient field. Let $A$ be the saturated
family generated by $W_e$. Write $u_i,l_i$ for the greatest
and least weights of $z_i$ and set
\[
 G=\prod_i(X-a_i Z)^{R_i-u_i},\qquad
 W'=G^{-1}W_e,\qquad w_i=u_i-l_i .
\]
Removing the forced factors gives length $e-\deg G$.
If this length is nonpositive the constrained space and the corresponding output step vanish.
At node $i$ the remaining Taylor conditions are precisely
$[t^j]f\in z_i(u_i-j)$ for $0\le j<w_i$. Indeed the factors
from the other nodes are units and triangular multiplication
by a unit or its inverse preserves these nested conditions.
Saturation is unchanged by the division.

\begin{lemma}\label{nodewidth}
Fix an integer $h\ge1$. Choose a chart containing the nodes and $s$, and let
$t=X-s$ in affine coordinates. Put $w=w_i$ at $s=a_i$
and $w=0$ off the nodes. For $b\ge1$ let
\[
 \mathcal T_b=\operatorname{im}\left(
 (W')^b\longrightarrow M[t]/t^b,\quad
 (f_j)\longmapsto\sum_{j=0}^{b-1}t^j f_j(s+t)\right)
\]
in the coefficient object $M$. The full length-$h$ jets
of $A$ at $s$ are
\begin{equation}\label{nodewidthformula}
 J_s(h;A)=t^{-w}\left(\mathcal T_{w+h}
                    \cap t^w M[t]/t^{w+h}\right).
\end{equation}

Here $t^{-w}$ deletes $w$ initial zero coefficients.
The length $w+h$ is sharp given only the truncated
local images of $W'$ and the width.
\end{lemma}
\begin{proof}
For the inclusion into $J_s(h;A)$ impose the zero
coefficients on the actual sum of polynomials. Divide
by $t^w$ using saturation. Conversely multiply any
polynomial in $A$ by $G\prod_i(X-a_i Z)^{w_i}$. The
product satisfies all the original constraints.
Homogenize to a sufficiently large length.

The intersection
identity preceding \eqref{finitepreimage} puts the product
in the span of polynomial multiples of $W_e$. Cancel $G$.
At $s$ the remaining multiplier is $t^w$ times a unit.
The image $\mathcal T_{w+h}$ is stable under the inverse
unit by truncated scalar multiplication. This gives the
other inclusion in \eqref{nodewidthformula}, taking the
join over the source lengths.

For sharpness take length $e=w+h$ on three coordinates
and at zero require the first $w$ coefficients to lie
on the first axis. At $2h-1$ distinct nonzero points
$a$ require the value to lie in
\[
              k\oplus k(1,\alpha a^{h-1})
              \qquad(\alpha\in k^\times).
\]
These conditions use weights $(w,0,0)$ at zero and weights
one on the plane and zero on its quotient elsewhere.
There are no forced scalar factors.

The last two entries
are $X^w(P,Q)$ with $\deg P,\deg Q<h$. The polynomial
$Q-\alpha X^{h-1}P$ vanishes at $2h-1$ points and
has degree at most $2h-2$, so $P$ is constant and
$Q=\alpha X^{h-1}P$. Hence
\[
 W'=k[X]_{<e}\oplus kX^w(1,\alpha X^{h-1}).
\]
The image modulo $X^{w+h-1}$ is independent of $\alpha$.
After saturation the last two coordinates of the jets
are generated modulo $X^h$ by $(1,\alpha X^{h-1})$,
which distinguishes every two parameters. This includes
$h=1$, with the zero-length observation empty when $w=0$.
\end{proof}

A jet of length zero imposes no condition and may be omitted.
For $h\ge1$ apply the lemma to the two bases of \eqref{clearframe}.
In the split basis use it separately at each shifted
weight. Denote the saturated families by $M^s,N^s$ as
there, and put $R(t)=\rho(g_s(s+t))$. We obtain
\begin{equation}\label{splitframejets}
             J_s(h;M^s)=R(t)J_s(h;N^s)\pmod {t^h}.
\end{equation}
Indeed on a source summand of local width $w$ use the
lift $\sum_{j<w+h}t^jf_j$ of \eqref{nodewidthformula}.
After multiplying back the forced factors, \eqref{clearframe}
puts its image under the numerator matrix in the original
system up to a scalar multiplier.

If the combined multiplier
has order $c$ at $s$, this polynomial image is divisible
by $t^{c+w}$. Divide in the saturated target, then remove
the remaining unit and the regular denominator on length-$h$
jets. This gives inclusion from right to left. Apply the
same argument to the inverse matrix for the reverse
inclusion. The leading block at $h=1$ is $\rho(g_s(s))$,
even if $c>0$. Thus the singular scalar factors in
\eqref{clearframe} do not change the specialized flag.

One may also verify \eqref{splitframejets} on the finite
invariant spaces of Proposition~\ref{finiteorbit}. Fix the
degree bounds in both bases, using the original bounds on
the weights also on every subspace. In
\eqref{nodewidthformula} one may use these bounds in place
of the actual extrema. Indeed the proof needs only the forced
zeros and the fact that multiplication by the remaining width
imposes every residual condition. Each side of
\eqref{splitframejets} is therefore the image of a finite
system of coefficient equations. Every solution in the
realization belongs to such a finite invariant space, including
all its auxiliary coefficients. Weight projections preserve
that space and the coefficient equations there are the
restrictions of the original equations.

On a finite invariant space the generic subspaces agree after
the rational change of basis of
Proposition~\ref{ranktwocalc}. For a generic subspace $C$,
saturation near $s$ consists of the regular vectors in $C$.
Indeed a common scalar denominator puts any such vector in
the span of the polynomial generators, and saturation removes
that denominator. The regular matrix $R$ and its regular inverse
thus identify the two local saturations. Reducing modulo $t^h$
gives the asserted equality on the finite invariant space.
Taking directed unions in the realization and reflecting
equality proves it in the original system.

\par{Here are details of the continuity needed in
Input~\ref{reprinput}. For a quotient map $\pi:M\to M/O$ put
$\epsilon=\operatorname{rk}O$ and use the original rank units
on the quotient. We assume the image rules for quotients,
including that the kernel on $a$ coordinates has rank
$a\epsilon$. For a decreasing flag take the images of the
steps with left-continuous regularization. Denote the resulting
flag by $\pi_*x$.}

For a fixed finite diagram of joins, intersections, direct sums,
images and inverse images of scalar matrices, performing the
operations after quotienting differs from quotienting the result
by $O_{\rm diagram}(\epsilon)$ in rank distance
\[
       \partial(U,V)=\operatorname{rk}(U+V)-\operatorname{rk}(U\cap V).
\]
Indeed sums and images commute exactly on the original inputs.
For intersection the extra rank is at most $a\epsilon$, by
lifting the coincident images and taking the difference modulo
the two kernels inside the subobjects.

Equivalently this follows
by subtracting the ranks of the sums from the individual ranks.
Inverse image is projection of an intersection with a graph.
A change of an input by $\partial$ changes an image, join or
intersection by at most $\partial$ by the rank formula. Induction
gives the claim.

For a fixed map $A:M^a\to M^b$ with $A O^a\subset O^b$,
write $\bar A$ for the induced map and $\pi$ for the
projections. For $X\subset M^a$ the excess rank is
\[
 \operatorname{rk}(\pi X\cap\ker\bar A)
 -\operatorname{rk}\pi(X\cap\ker A)
 =\operatorname{rk}(AX\cap O^b)
 -\operatorname{rk}A(X\cap O^a)\le b\epsilon.
\]
Indeed apply $A$ to $X\cap A^{-1}O^b$ modulo
$(X\cap\ker A)+(X\cap O^a)$. For a system of coefficient
equations the bound depends on the total number of
output coordinates.

In particular for fixed integral data it applies
to \eqref{polypres}, ordinary evaluation and
Lemma~\ref{nodeformula}. It applies to fixed finite sums of
finite flags using their step formula. On bounded finite weight
sets a step error tending to zero in rank gives distance tending
to zero by the double sum of Lemma~\ref{spec}.

For arbitrary fixed flags $\pi_*$ is nonexpanding. On a common
splitting, the image of the sum of all the constituent spaces
need not be a direct sum. Instead use the identity for two
bounded flags of range $R$
\[
 \operatorname{dist}(x,y)^2
 =2\int_{-R}^R\int_s^R
 \big(\operatorname{rel}(x(t),y(s))+
              \operatorname{rel}(y(t),x(s))\big)\dd t\dd s .
\]
It follows on each part of a splitting by integrating the
triangle between the two weights. For steps $A,B$ we have
\[
 \operatorname{rel}(A,B)-\operatorname{rel}(\pi A,\pi B)
 =r((A+B)\cap O)-r(B\cap O)\in[0,\epsilon].
\]
For restriction the difference
$\operatorname{rel}(A,B)-\operatorname{rel}(A\cap O,B\cap O)$
equals $r(\pi A)-r(\pi(A\cap B))\in[0,1-\epsilon]$.
Thus both operations are nonexpanding. For flags bounded by $R$
the losses in squared distance are at most $8R^2\epsilon$ on
the quotient and $8R^2(1-\epsilon)$ on the restriction.
By clipping, for fixed square-integrable flags the quotient distance
converges to the original distance as $\epsilon\to0$, and the
restricted distance does so as $\epsilon\to1$.

\begin{proposition}\label{quotientwidth}
Let $Y_s,Y'_s,Y''_s$ denote evaluation of the interpolant
on $M$, on the quotient inputs on $M/O$ and on the
restricted inputs on $O$, respectively. Keep total mass
one before passage to the sections, and use the original
rank units there. Fix one node $j$ with arbitrary
square-integrable input $z_j$. For $i\ne j$ let the weights
of $z_i$ lie in $[l_i,u_i]$ and put
\[
 L=\sum_{i\ne j}l_i,\qquad U=\sum_{i\ne j}u_i,\qquad
 W=U-L,\qquad \eta=\min(\epsilon,1-\epsilon).
\]

For every $s$, including every node, we have
\begin{equation}\label{quotientjeterror}
 \begin{gathered}
 Y''_s\subseteq Y_s|_O,\qquad \pi_*Y_s\subseteq Y'_s,\\
 d(Y''_s,Y_s|_O)^2,\ d(\pi_*Y_s,Y'_s)^2
     \ \le W e_O\le W^2\eta ,\\
 e_O=\deg(Y_s|_O)-\sum_i\deg(z_i|_O)
     =\deg Y'_s-\deg(\pi_*Y_s).
 \end{gathered}
\end{equation}
The coefficient one in both bounds is sharp.
\end{proposition}
\begin{proof}
Use \eqref{restrictinterp}, whose proof uses only the
coefficient equations, saturation and metric approximation.
It gives the inclusions at all thresholds. The degree
equalities follow by adding the laws on restriction and
quotient and using the determinant formula on each space.

We record the stepwise inequalities
\begin{equation}\label{interpolstrip}
             z_j+L\subseteq Y_s\subseteq z_j+U
\end{equation}
and their counterparts on both sections. Here a constant
translates all the weights. Indeed interpolation preserves
the order in each input by inclusion of $W_e$ at common
bounds, followed by saturation and evaluation. Translating
integral inputs by integers $c_i$ adds $\sum_i c_i$ to
every output weight. With new bounds $R_i+|c_i|$ the new
constraint space in length $e$ is
\[
  \prod_i (X-a_i)^{|c_i|-c_i}\, W_{e-d},\qquad
        d=\sum_i(|c_i|-c_i),
\]
with nonpositive lengths giving zero.

This follows by
factoring out the forced zeros and dividing by the units
from the other nodes. The displayed product disappears
on saturation, including at its roots. With one input
and the others zero the evaluated flag is the input
itself by \eqref{polypres} in powers of the vanishing
form. These statements pass to common Frobenius meshes,
then to real flags by approximating in order and using
continuity levels as in \eqref{restrictinterp}. Replacing
the other inputs by their lower and upper constants proves
\eqref{interpolstrip}.

The two flags in each distance are consequently between
translates of the same flag by $L$ and $U$. Their ordered
weights $a,b$ in the joint law satisfy $0\le b-a\le W$.
Indeed the upper flag at $t$ lies in the lower at $t-W$,
which excludes $b-a>W$ by testing rational $t$. Integrating
$(b-a)^2\le W(b-a)$ proves the first bound. The common
first moment difference $e_O$ is bounded both by $W\epsilon$
and by $W(1-\epsilon)$.

For equality take two complementary
lines in dimension two, each with weight $w>0$ on the line
and zero on the quotient. The output is the constant $w$
by the two-line splitting. For a third line $O$ the two
restricted inputs are zero and both quotient inputs have
weight $w$. Thus $W=w$, $e_O=w/2$ and each squared
distance equals $w^2/2$.
\end{proof}

For arbitrary square-integrable data, clip just the
inputs $i\ne j$ at $\pm B_i$. The triangle inequality,
Proposition~\ref{intervar} and contraction on the two
sections give, for either distance in \eqref{quotientjeterror},
\begin{equation}\label{quotienttail}
 d\le 2\sum_{i\ne j}\big(\sqrt\eta\, B_i+
                \|(|z_i|-B_i)_+\|_2\big),
\end{equation}
where the norm on the right uses the weight law.
In particular $d\to0$ as $\epsilon\to0$, uniformly in
the node of evaluation and in $z_j$. Under \eqref{uitail}
for the other inputs the conclusion holds also along the
ultrafilter.

For $r>2$ choosing
$B_i=\eta^{-1/r}\|z_i\|_r$ gives
$d\le4\eta^{1/2-1/r}\sum_{i\ne j}\|z_i\|_r$ when these
moments are finite, with the zero cases immediate.
For any fixed finite list of sums, passage through the
quotient follows by the finite diagram argument above
and approximation using contraction of addition.

\subsection{Approximation by bounded actions}
\sectionopening{In this subsection, we approximate the flags in \eqref{fixedtriple}~(\S\ref{tripleflags}) by bounded gradings and compare the resulting actions with Input~\ref{reprinput}.}

For fixed $\delta=p^{-j}$ return to the original grading.
Define $D_s^{(j)}$ at weights $i+1/2$ by the steps
$U(s)E_{\ge i}$ for finite $s$ and $E_{<-i}$ for $s=\infty$.
These are flags of finite second moment since the maps $U(s)$
are invertible and the weights for the two initial flags are
rounded to interval midpoints after multiplication by $\delta$.
Their images modulo $O_N$ are precisely the flags $Z_s$
with the same weights, by invariance of $O_N$ and the grading.
For $s=0,\infty,1$, the flag
$\delta D_s^{(j)}$ rounds $L_s$ to interval midpoints, by
\eqref{twocomplements} and the construction of $U(1)$.
Thus its distance to $L_s$ is at most $\delta/2$.
For the three unit weights the limiting gap is one and the
eventual function on rational points is the identity. Indeed,
for $q=p^e$ and $a_v=2\lfloor q/2\rfloor$, the score of
$t\mapsto t^q$ is $6\lfloor q/2\rfloor-2q$, positive for
large $e$ and asymptotic to $q$. Apply Lemma~\ref{scoreuniq}.

Here the Frobenius maps used before the
limit act identically on rational points. On each fixed quotient apply Proposition~\ref{finiteorbit}
first with even weights $2\lfloor p^e/2\rfloor$ at the three
nodes, divide the evaluation by $p^e$ and let $e\to\infty$.
This gives \eqref{reprlimit} there for unit weights, also
for odd $p$.

The map $t\mapsto t^{p^e}$ has normalized
score tending to one and fixes the rational points.
Use \eqref{integralpull} for the common factor $\delta$
and pass back from the quotients as just proved. The quotient directions
are exactly the images of $D_s^{(j)}$ since the grading and
the group elements preserve $O_N$. It follows that
\[
 \mathcal Y_s\big(\delta D_0^{(j)},\delta D_1^{(j)},
                         \delta D_\infty^{(j)}\big)
                 =\delta D_s^{(j)}.
\]
Comparison with \eqref{fixedtriple} now gives
\[
    \max_s\operatorname{dist}(\delta D_s^{(j)},L_s)
                                  \le 3\delta/2 .
\]

For a background preserved by the projections of
\eqref{twocomplements} and the grading, its image remains
invariant in each quotient by the column argument. Consequently
\eqref{reprlimit} with this background holds for
$\delta D_s^{(j)}$, by passage in $N$ for each fixed $j$.
Let $j$ tend to infinity. This supplies
Input~\ref{reprinput} in the atomless case under the spectral,
algebraic and triple assumptions of this section.

\Needspace{4\baselineskip}\proofstep{A single sequence of bounded actions for the scalar cells}
For the actual scalar observations one can avoid the
binary extension. The following argument gives the size
of the quotient at each mesh. It only needs the scalar
case of \eqref{scalarjoint}. To obtain that case first
use Section~\ref{resrep}, then Section~\ref{rankmom}, then the
characteristic function argument of Section~\ref{arraynormal}
on separate scalar coordinates. The last argument
starts with the scalar sum itself. It uses no removal
of carries and no representation of the centered
directions.

\begin{proposition}\label{cellaction}
Use the scalar systems of Section~\ref{resrep} with
\eqref{logmeasure} and \eqref{scalarjoint}. Let
$L_s=D_s^U$ for $w=u1_U$ in Section~\ref{ranktwo}.
Their weight laws are
\begin{equation}\label{cellvariance}
 \mathcal N(0,\sigma^2),\qquad
 \sigma^2=\tfrac12\int_U u\,du .
\end{equation}
Suppose \eqref{fixedtriple} holds and the steps of
the background $y_v$ are stable under the projections
of each pair of opposite directions.

In the rank model
of Sections~\ref{rankgraphs}--\ref{maxfamily}, the conclusion
\eqref{reprlimit} holds for $L_s$. If $\sigma>0$, one
can use the same quotients for every choice of weights
and backgrounds. At mesh $\delta=p^{-j}$ take
\[
 N=\left\lceil 4\sigma\delta^{-1}
                \sqrt{1+\log(1/\delta)}\right\rceil,\qquad
 \epsilon_j=r(O_N)\le(2N+2)e^{-8}\delta^8.
\]
\end{proposition}
\begin{proof}
Use any two distinct directions $s,t$ as the basis.

In this basis let $G_s,G_t$ be the weights of the
two vector flags for $w$. The corresponding covector
flags have weights $-G_s,-G_t$ in the common splitting
by opposition. The annihilator of $s$ gives the second
of these dual coordinates. Thus the weight of $L_s$
is $(G_s-G_t)/2$. By \eqref{scalarjoint} the two weights
are independent normals of variance $\int_U u\,du$.
This proves \eqref{cellvariance}, with the zero case
giving the assertion directly. Otherwise the laws are
atomless and the proof of \eqref{divdiff} applies.
At the stated $N$ one has
\[
 r(P_N)=\Pr\{G\ge N\delta\}
      \le \exp\big(-N^2\delta^2/(2\sigma^2)\big),
       \qquad G\sim\mathcal N(0,\sigma^2).
\]
Use the two tails and the $2N$ middle projections in
the bound for $O_N$ above.

Here are the details of the simultaneous limit. Write
$\pi$ for passage to the quotient on flags, keeping
the original rank units. Let $\widehat L_s$ be the
bounded direction there, with weights $\delta(i+1/2)$
in its adapted basis. Put
$m_4=\|L_s\|_4=3^{1/4}\sigma$, using the weight law.
For $s=0,1,\infty$ we have
$d(\pi L_s,\widehat L_s)\le\delta/2$ by rounding
and contraction. For all $s$, including the other
directions, we have
\begin{equation}\label{threequotient}
 d(\pi L_s,\widehat L_s)\le
       3\delta/2+8m_4\epsilon_j^{1/4}.
\end{equation}
Indeed apply \eqref{quotienttail} at exponent four
to the original triple, leaving one input free.
Replace the three quotient inputs by the rounded
ones with total error $\le3\delta/2$. Their evaluation
is $\widehat L_s$ by the bounded representation
calculation and \eqref{rootscores}. This uses the
powers $p^{-j}$ at rational points and only the
action on the finite range of grades.

Set $z_v=\omega_v L_v\boxplus y_v$, $W=\sum_v\omega_v$,
$\Delta=\Delta_{\mathcal N}(\omega)$, $d_s=\phi_\omega(s)$.
For $\Delta=0$ the index $d_s$ is immaterial. Write
$P_s$ for evaluation of interpolation, also in the
quotient. On the latter the bounded identity is
\[
 P_s((\omega_v\widehat L_v\boxplus\pi y_v)_v)
       =\Delta\widehat L_{d_s}\boxplus P_s(\pi y).
\]
Indeed the projections giving the columns of $U,V$
preserve the background steps. The actions preserve
$O_N$ in both directions, so the images of those
steps are invariant.

First let the $y_v$ have finite fourth moments. Comparing
the two sides in the quotient gives
\begin{align*}
 &d\big(\pi P_s(z),\,\pi(\Delta L_{d_s}\boxplus P_s(y))\big)\\
 &\quad\le \tfrac32\delta(W+\Delta)
 +4\epsilon_j^{1/4}\left(
     \sum_v(\|z_v\|_4+\|y_v\|_4)+3m_4(W+\Delta)\right).
\end{align*}
To see the terms, commute $\pi$ past each interpolation
by \eqref{quotienttail}, which introduces the two sums of fourth
norms with coefficient $4\epsilon_j^{1/4}$. For each
$\boxplus$ use the same bound on the two-node
interpolant of Section~\ref{orderspectrum}. Leave the
background term unchanged, so the additional term is
$4\epsilon_j^{1/4}m_4(W+\Delta)$. The remaining
changes are bounded by \eqref{threequotient} and
Proposition~\ref{intervar}. In particular no fourth
moment of the \emph{output} background is needed.

The arguments of $\pi$ are fixed. Their distance
converges to the original distance as $\epsilon_j\to0$,
whereas the upper bound tends to zero. For general
square-integrable backgrounds first clip their weights,
which preserves the step stability, then remove the
clipping by Proposition~\ref{intervar}.
\end{proof}

The argument with binary factors remains useful for
a resolved system without the scalar law, as in the
auxiliary grading of Section~\ref{digitlift}.

\subsection{Atoms and ties in the enlarged space}
\sectionopening{In this subsection, we examine how adjoining binary factors affects the ties in the coefficient calculation of Lemma~\ref{binomialsteps}.}

We describe a sufficient extension property for removing the
assumption of atomlessness.
Use repeated doubling $M\mapsto M\otimes k^2$ with the
normalized ranks (one half on either summand). Here is
the construction in the calculus of Section~\ref{rankgraphs}.
At stage $m$ take as objects in power $a$ the original
objects in power $2^m a$, with dimension $2^{-m}r$.
Use scalar matrices $1_{2^m}\otimes T$ in the block order.

The transition $U\mapsto U\oplus U$ commutes with every
linear operation and preserves distances. For instance
the solution vectors for a projected system of equations are
independent in the two copies, so the image is precisely
the double of the image. Identify the stages along these
maps and complete in each power.

The uniform distance
estimates for the operations give the same identities
on the completion. A matrix acting on one binary factor
uses a scalar block matrix at all subsequent stages and
therefore has a graph in this model.

For an old flag repeat its steps. The embedding preserves
all intersections of two steps and therefore the flag
distance. For integral inputs the inverse images in
\eqref{polypres} and the images in Lemma~\ref{nodeformula}
are the repeated objects, hence also give the evaluated
flags in the completion. The bound of
Proposition~\ref{intervar} passes the identity to real
inputs. In particular the embedding reflects equality
of two original evaluated flags, even when the proof
of equality uses flags from infinitely many stages.

On every new
factor take the standard representation with flags $D_s$
of weights $1/2,-1/2$ and high line $l_s$. Every old flag,
repeated identically in both summands, has invariant steps.
Its interpolation is preserved by the embedding, by direct
sums for integral data and Section~\ref{realinterp} for limits.
For $h\ge1$ add successively to each $L_s$ the direction
$p^{-h-i}D_s$ on factor $i$, $i=1,2,\ldots$.
Equation~\eqref{reprlimit} for this single standard action
preserves \eqref{fixedtriple} at each stage. The calculation
uses only a two by two matrix on copies of the original object.

Each pair of distinct directions is still opposite by using
their opposite splittings on each factor. The added norms are
summable, so the flags converge, within $p^{-h}$ of the starting
ones. Continuity gives the same interpolation and opposite
identities in the limit. The new rank law is convolution with
the distribution of
\[
               \frac12\sum_{i\ge1}\epsilon_i p^{-h-i},
 \qquad \Pr(\epsilon_i=1)=\Pr(\epsilon_i=-1)=1/2
\]
with independent signs. This follows at every finite stage
by the equal ranks of the two summands and passes to the limit
by the square norm bound. The law is atomless. After $b$ digits
the intervals of possible continuations are disjoint except
possibly at endpoints, so the mass of a point is at most
$2^{1-b}$. Convolution with any probability measure preserves
this property.

For the background we require preservation by projections
for each pair of opposite directions. More precisely assume
that its steps are stable under the projections of their
spectral splittings.

This passes to the new pairs since the
joint projections on the old splitting and the new binary
grades preserve the repeated background. At the limit take
the projections of the sum of the spectral variables, using
rank limits of the finite cutoffs. Their boundaries have zero
mass by the preceding argument.

This supplies stability under
the projections in \eqref{twocomplements} and the $\pi_i$.
Indeed a cutoff at $t$ after $b$ binary additions and
any subsequent cutoff differ only in the strip
\[
 |w_b-t|\le\frac{p^{-h-b}}{2(p-1)},
\]
where $w_b$ is the partial weight. In their common
decomposition the difference of the projections has
rank bounded by the mass of this strip. Under the
product coupling this is at most the mass within
$p^{-h-b}/(p-1)$ of $t$ for the limiting weight,
which tends to zero.

The projections are therefore
Cauchy by \eqref{graphdistance}. Their images and
kernels converge to the two complementary cuts.
Stability of the background is closed under this
convergence. Thus one may apply the atomless argument
and then let $h\to\infty$ in the same completion.

For fixed coefficients $\omega_v$ the input distances
sum to at most $p^{-h}\sum_v|\omega_v|$ and the change
on the right of \eqref{reprlimit} is at most
$p^{-h}|\Delta_{\mathcal N}(\omega)|$. The identity
descends by isometry. This reduction uses the triple
identity for the original directions and the stated
compatibility of the background.

\Needspace{4\baselineskip}\proofstep{An exact treatment of ties on two copies}
One can instead use the first doubling alone. The
point is to divide the mass at each threshold
between the two adjoining grades in a way compatible
with all three directions. No restriction on the
mass or location of the atoms is necessary.

\begin{lemma}\label{atombudget}
For a square-integrable triple satisfying
\eqref{fixedtriple}, allow atoms in the rank law $\mu$
of the weight $x$ of $L_0$ in its opposite splitting
with $L_\infty$. At mesh $\delta=p^{-j}$ use the
half-open grades of Section~\ref{tripleflags}, including the
left endpoint. Then
\begin{equation}\label{atombound}
 \operatorname{rel}\big(C_n L_1(\beta),L_1(\beta-n\delta)\big)
                       \le\mu(\delta\Z).
\end{equation}
\end{lemma}
\begin{proof}
The coefficient calculation through \eqref{coefblock}
uses the spectral projections with this endpoint
convention and no continuity of the law. They exist
also at an atom by taking rank limits from the
appropriate sides.

In the last inequality of
Section~\ref{tripleflags}, first let $e\to\infty$ for
fixed $N,a$. The resulting error is at most the
mass of
\[
 \{|x|\ge N\delta\}\ \cup\
 \bigcup_{-N\le i<N}[i\delta,i\delta+\delta/p^a).
\]
Let $a\to\infty$. The target steps decrease to
$L_1(\beta-n\delta)$ by left continuity. The
exceptional sets decrease to the two tails and
the grid in between. Let $N\to\infty$.
\end{proof}

\begin{corollary}\label{translatedbinomial}
For every $c\in\R$ the spectral multiplier
\[
       C_{n,c}(x)=\binom{-1-\lfloor(x-c)/\delta\rfloor}{n}
\]
satisfies $C_{n,c}L_1(\beta)\le L_1(\beta-n\delta)$,
including at atoms. For $N=p^a$, $a\ge0$, and any
Borel set $B$ of period $N\delta$, its spectral
projection satisfies
\begin{equation}\label{periodiccut}
                1_B L_1(\beta)\le L_1(\beta-N\delta).
\end{equation}
\end{corollary}
\begin{proof}
The argument of Lemma~\ref{atombudget} uses opposition
only for the first and last flags and uses the triple
identity only at the middle node. Translate the first
weight to $x-c$ and its opposite to $-x+c$.

The
evaluation at the middle node is unchanged by
\eqref{shiftthrough} for constant translations. Thus
the bound is $\mu(c+\delta\Z)$, zero off a countable
set of $c$. Approach an arbitrary $c$ from below by
such shifts. The indices stabilize pointwise with
the displayed floor convention. The rank of the
difference of the multipliers tends to zero by
bounded convergence applied to the indicator of
disagreement. This proves the first assertion.

For $0<b\le\delta$ the following is an identity in
the coefficient field:
\begin{equation}\label{periodicmask}
       C_{N,c+b}-C_{N,c}=1_{[c,c+b)+N\delta\Z}.
\end{equation}
Indeed the floor $i=\lfloor(x-c)/\delta\rfloor$
decreases by one precisely on $[c,c+b)+\delta\Z$.
There the difference is $\binom{-i-1}{N-1}$, which
is one for $N\mid i$ and zero otherwise. To see
this reduce $(1+T)^{-i-1}$ modulo $T^N$ using
$(1+T)^N=1+T^N$. Subdivide intervals on the circle
of length $N\delta$ into pieces of length at most
$\delta$ and add their disjoint projections. Approximate
Borel sets in the image measure of $\mu$ on the circle.
This proves \eqref{periodiccut} by rank convergence.
\end{proof}

\begin{proposition}\label{twocopyties}
Suppose distinct $L_s$ are opposite, the flags
are square-integrable and \eqref{fixedtriple} holds.
Assume the background steps are stable under the
spectral projections for each of these opposite
pairs. The conclusion \eqref{reprlimit} holds on
this system. At every mesh the triangular construction
and its bounded quotients can be made in the doubled
rank space with no further enlargement.
\end{proposition}
\begin{proof}
In two copies use the lines $\ell_s$ of the standard
representation and half the original rank units.

For an original subobject $A$ write $A\otimes\ell_s$
for its scalar column image and $A\otimes k^2$ for
the two copies. Put $L_s(>b)=\bigvee_{c>b}L_s(c)$.
At each $i\in\Z$ set
\begin{equation}\label{tiedcut}
 Q_s(i)=(L_s(>i\delta)\otimes k^2)
                   +(L_s(i\delta)\otimes\ell_s).
\end{equation}
This is a decreasing chain. In the opposite splitting
of $L_s,L_t$, the two subobjects $Q_s(i)$ and
$Q_t(-i)$ are complementary. Above and below the
cut one of them is full on the corresponding block.

On the boundary the two lines are complementary.
This calculation also shows that the projections
of this pair preserve every doubled background step.
Indeed off the boundary use the original spectral
projections, and on the boundary use the scalar
projection onto one line along the other.

Use $E_{\ge i}=Q_0(i)$ and $E_{<i}=Q_\infty(-i)$.
The successive blocks $E_i=E_{\ge i}\cap E_{<i+1}$
give the following grades on the splitting for $x$:
\[
\begin{array}{c|cc}
 &\ell_0&\ell_\infty\\ \hline
 i\delta<x<(i+1)\delta&i&i\\
 x=i\delta&i&i-1
\end{array}
\]
In particular the reverse index for $L_\infty$ is
$-i-1$ on grade $i$. Write $\pi_i$ for the projections
in this grading and $P_i=Q_1(i)$. The complements
\eqref{twocomplements} have just been proved. We need
the exact inclusions
\begin{equation}\label{tiedbinomial}
 \left(\sum_i\binom{-i-1}{n}\pi_i\right)P_b
                        \ \le\ P_{b-n}\qquad(b\in\Z).
\end{equation}

To verify them, keep the doubled space fixed. Let
$D_s$ have weights $1/2,-1/2$ with high line $\ell_s$
on the copy factor. For $h>j$ use
\[
        L_s^h=(L_s\otimes k^2)\boxplus p^{-h}D_s,
                 \qquad \epsilon_h=p^{-h}/2 .
\]
Here the action on the copy factor is already given.
To justify the calculation with an arbitrary repeated
background, first use integral backgrounds and even
integral coefficients of the standard weight flags.
In the exact realization of Proposition~\ref{exactvectors},
any $q$ coefficient pairs lie in $V\otimes k^2$, where
$V$ is the span of their $2q$ entries. The copy action
preserves this space, and restriction of a doubled step
$A\otimes k^2$ gives $(A\cap V)\otimes k^2$.
Apply Proposition~\ref{ranktwocalc} there. Taking all the
auxiliary coefficients in Lemma~\ref{nodeformula} together,
the directed union argument of \eqref{witnessunion}
gives the identity on the doubled object, including at
the nodes. Passing to the Frobenius meshes gives
\eqref{reprlimit} for this particular action. The three
unit coefficients have gap one and direction $s$ by
\eqref{rootscores}. Scaling the copy term by $p^{-h}$
is allowed at rational points by \eqref{integralpull},
and the repeated background evaluates to the repeated
$L_s$. Thus the perturbed flags satisfy \eqref{fixedtriple}.
Their pairs are opposite by using $\ell_s,\ell_t$
on the copy factor.

For $s=0$ the new weight is
$x+\epsilon_h$ on $\ell_0$ and $x-\epsilon_h$ on
$\ell_\infty$. Corollary~\ref{translatedbinomial} applies with $c=0$.
Even the error in \eqref{atombound} is at most
\[
       \tfrac12\mu(\delta\Z-\epsilon_h)
          +\tfrac12\mu(\delta\Z+\epsilon_h)
                      \longrightarrow0.
\]
Indeed the translates are pairwise disjoint for $h>j$.

At every fixed cut $L_s^h(i\delta)$ converges in
rank to $Q_s(i)$. On $\ell_s$ take the limit from
below and on any complementary line take the limit
from above. For $s=0$ the entire grading, with the
coefficient $\binom{-i-1}{n}$ on grade $i$, converges
in the endomorphism rank metric to the operator in
\eqref{tiedbinomial}. On $\delta\Z$ the two indices
are already those in the table. Elsewhere they can
differ from the limiting indices only on
\[
     0<\operatorname{dist}(x,\delta\Z)\le\epsilon_h ,
\]
whose mass tends to zero. This bounds the rank of
the difference independently of the binomial
coefficients. Apply \eqref{atombound} at $\beta=b\delta$
and pass to the limit by the graph and image estimates.
This proves \eqref{tiedbinomial}. In particular at a
tie one must retain the line $\ell_1$ in $P_b$ even
though the diagonal calculation used the other two
lines.

Now the two polynomial substitutions following
\eqref{twocomplements} give both binomial inclusions
for $P_b$. The construction of $U,V$ and $O_N$ in
Section~\ref{slbuild} uses exactly these inclusions, the
two complements and the tail bound. Here
\[
     r(O_N)\le(2N+2)r(P_N)
           \le (2N+2)r(L_1(N\delta))\longrightarrow0
\]
at fixed mesh by the second moment. The background
steps are stable under the column projections by
\eqref{tiedcut}.

For the three initial directions
the weights $\delta(i+1/2)$ on the new grades give
error at most $\delta/2$, including both choices at
each tie. Therefore Proposition~\ref{finiteorbit},
\eqref{quotienttail} and the three-node comparison
give error at most $3\delta/2$ for the other directions,
first passing to the limit in $N$ at fixed mesh.
Apply the bounded formula with the prescribed weights
and backgrounds, let $N\to\infty$ and then $j\to\infty$
as before. The two original sides agree in the doubled
space, hence agree before doubling by isometry.
\end{proof}

For example if all $L_s$ vanish, the only nonzero
grades are $0,-1$ on $\ell_0,\ell_\infty$, and
$P_0$ is the diagonal line $\ell_1$. The triangular
maps on these two grades are the ordinary unipotents.
Assigning the entire tie to the upper grade would
give $P_0=E_{\ge0}=\top$, violating the second
complement in \eqref{twocomplements}.

\proofstep{One sequence of quotients with only second moments}
In Proposition~\ref{twocopyties} the grade bound can
be fixed before prescribing any background. In the
two copies, with the rank units used in \eqref{tiedcut},
take $D=p^j$, $\delta=1/D$ and $N=D^2$. With $G_1$
distributed as the weights of $L_1$, we have
\begin{equation}\label{tiedmesh}
 \epsilon_j=r(O_N)
     \le (2D^2+2)\Pr(G_1\ge D)
     \le4\mathbb E(G_1^2\,1_{G_1\ge D})\longrightarrow0 .
\end{equation}
This includes the atom at $N\delta$ in full. The
perturbations used to prove \eqref{tiedbinomial}
have already been removed at each fixed mesh.

Write $\pi_j$ for passage to this quotient, always
doubling the original inputs first. For a fixed flag
$x$ set
\[
 E_j(x)=2\inf_{B>0}\left(\sqrt{\epsilon_j}\,B+
                     \|(|x|-B)_+\|_2\right).
\]
By first fixing $B$ and then letting it increase,
$E_j(x)\to0$. This quantity is positively homogeneous
and $E_j(x\boxplus y)\le E_j(x)+E_j(y)$, by adding
the two clipping levels in the two-flag law. Put
$E_j=\max_s E_j(L_s)$ over the rational directions.
At the three initial points the bounded directions
$\widehat L_s$ in the quotient are within $\delta/2$
of $\pi_j L_s$, including both lines at each tie.
Apply \eqref{quotienttail} to the initial triple,
leaving one entry free. The other two entries contribute
at most $2E_j$. Replacing all three projected inputs by
their rounded flags changes the evaluation by at most
$3\delta/2$ by Proposition~\ref{intervar}. On the finite
range of grades the representation calculation and
\eqref{rootscores} give $\widehat L_s$ for the evaluation
of that rounded triple, since $\delta=p^{-j}$ and $s$ is
rational over the prime field. Thus
\[
    \max_s d(\pi_j L_s,\widehat L_s)
              \le 3\delta/2+2E_j .
\]

In the notation of \eqref{reprlimit} write
$z_v=\omega_v L_v\boxplus y_v$, $W=\sum_v\omega_v$,
$\Delta=\Delta_{\mathcal N}(\omega)$ and $d_s=\phi_\omega(s)$.
Then at every rational $s$,
\begin{equation}\label{tieerror}
 \begin{split}
 &d\left(\pi_j\mathcal Y_s(z),\,
     \pi_j\big(\Delta L_{d_s}\boxplus\mathcal Y_s(y)\big)\right)\\
 &\quad\le 2\sum_v E_j(y_v)+W E_j
           +(W+\Delta)(3\delta/2+3E_j).
 \end{split}
\end{equation}
Indeed commute the two interpolations past the
quotient with error at most
$\sum_v(E_j(z_v)+E_j(y_v))$. Commute the additions
by the two-node formula, leaving the background
entry free each time, with error at most $(W+\Delta)E_j$.

In particular there is no tail term for $\mathcal Y_s(y)$.
Replacing the directions contributes at most
$(W+\Delta)(3\delta/2+2E_j)$. The resulting bounded
expressions agree by Proposition~\ref{finiteorbit}
and the limiting calculation in \eqref{reprlimit}.
This proves \eqref{tieerror}. For fixed data the two
arguments before projection are fixed flags, so their
original distance is zero by \eqref{tiedmesh} and
convergence of distances. The same sequence works
on any finite list of backgrounds and at the original
nodes, using only second moments.

\proofstep{Contact orders and the defect on one cell}
We give a calculation at an arbitrary test point, including
one of the original nodes. In the setting of
Proposition~\ref{twocopyties} put
\[
 \sigma^2=|L_v|^2,\quad B=\mathcal B((y_v)_v),\quad
 Y=\mathcal B((\omega_vL_v\boxplus y_v)_v).
\]
Write $\Delta=\Delta_{\mathcal N}(\omega)$. If $\Delta>0$
take a maximizing map $F$ at any sufficiently large level
$q=p^e$ in Section~\ref{gap}.

For $s,d\in\mathbb P^1(\mathbb F_p)$ put
\[
 \nu=\frac{\deg F}{q},\qquad
 r_{sd}=\frac{\operatorname{ord}_s F^*(d)}q,\qquad
 C_{sd}(b)=2\min(b,r_{sd})-b\quad(b\ge0).
\]
Here the order is infinite for the constant map to $d$.
The next map is the Frobenius power of $F$, so these
numbers are independent of the sufficiently large level.
For $\Delta=0$ take $\nu=C_{sd}(b)=0$. Then
\begin{align}
 I_s(Y;bL_d\boxplus z)
   &=I_s(B;z)+\sigma^2\Delta C_{sd}(b),\label{celljetorder}\\
 \|Y\|^2&=\|B\|^2+\sigma^2\Delta^2,\qquad
 D_Y=D_B+2\sigma^2\Delta\nu .\label{cellmapdegree}
\end{align}
The steps of $z$, like those of each $y_v$, must be
stable under the projections of every opposite pair.
No relation between $s$ and $d$ is required.

First work with a bounded action, $L_v=D_v$ as in
Proposition~\ref{ranktwocalc}, even integral weights $a_v,b$
and integral invariant backgrounds. In this calculation take
$\Delta=s(a)$, $\nu=\deg F$ and use unscaled orders
of an actual maximizing map even when $s(a)=0$.
The convention setting the degree and contact terms to
zero at zero limiting gap is made only after multiplying
by the gap.
In the basis of $d$, let $g$ be a regular determinant-one
matrix at the test point whose first column $(f_1,f_2)$
is primitive on $F$. For a local parameter $T$ let
\[
 A=\operatorname{diag}(T^{b/2},T^{-b/2}),\qquad
 c=\min\big(b/2+\operatorname{ord} f_1,
               -b/2+\operatorname{ord} f_2\big)
    =\min(b,\operatorname{ord} f_2)-b/2 .
\]
Indeed if $f_2$ is not a unit, $f_1$ is a unit. The
first column of $T^{-c}Ag$ has a unit entry. Complete
it to a regular matrix $K$ of determinant one. Thus
\begin{equation}\label{jettriangular}
 K^{-1}Ag=\begin{pmatrix}T^c&*\\0&T^{-c}\end{pmatrix},
 \qquad 2c=C_{sd}(b).
\end{equation}

We explain the rank calculation at a step $\lambda$.
Write $M_m$ for the torus spaces and $B_m$ for the
restrictions of the background family to them. By
\eqref{splitframejets}, after removing $\rho(g)$ the
length-$2n$ jet at this step is
\[
     \bigoplus_m J_s(2n;B_m(\lambda-m\Delta/2)).
\]
Choose $n$ larger than the range of $z$ plus
$b\max_m|m|/2$. This also bounds the absolute weights
of $z\boxplus bD_d$ and of $z|_{M_m}+cm$ since $|c|\le b/2$. For a coefficient list $w$ on
the split side the test on the original side is
\[
 \rho(Ag)w\in T^n\mathcal L(z),\qquad
          \mathcal L(z)=\sum_j T^{-j}z(j)[[T]] .
\]
This is the condition $W_n$ of \eqref{finitejetpairing},
since $A$ multiplies the weight $m$ space by $T^{bm/2}$.
It is independent of the lift of $w$ beyond order $2n$.
The factor $K$ preserves $\mathcal L(z)$ in both
directions. In using \eqref{jettriangular} one must
also account for the possible pole of the upper entry.

Write $K^{-1}Ag=\operatorname{diag}(T^c,T^{-c})U$
with $U$ upper unipotent. Filter the intersection
by requiring the components of weights below $m$
to vanish modulo $T^{2n}$. Its image on weight $m$
is exactly
\begin{equation}\label{jetdiagonal}
 J_s(2n;B_m(\lambda-m\Delta/2))
                 \cap W_n(z|_{M_m}+cm).
\end{equation}
For inclusion set the lower components equal to zero
in the lift. The weight $m$ coefficient vector of the test after
removing $K$ is just multiplication by $T^{cm}$.

Conversely lift a jet in \eqref{jetdiagonal} on this
one summand to a longer jet $w_m$ of the same step.
The list
\[
 w=\rho(U^{-1})w_m
      =\rho(g^{-1}A^{-1}K)T^{cm}w_m
\]
is integral, since $T^{cm}w_m\in T^n\mathcal L(z)$
and $\rho(A^{-1})T^n\mathcal L(z)$ is integral.
It satisfies the test and has leading torus component
$w_m$. It belongs to the required split step.
Indeed the coefficients of $\rho(U^{-1})$ carry
$M_m$ into the sum of $M_l$ with $l\ge m$ and preserve
each unshifted background jet. For $l\ge m$ use
$\lambda-l\Delta/2\le\lambda-m\Delta/2$.

Choose an integer $h\ge0$ so that $C=T^h\rho(U^{-1})$ is regular.

Indeed on a fixed bounded grading the unipotent action has
the form \(\rho(u(v))=\sum_{i=0}^M v^i A_i\) with fixed \(M\).
Interpolation at \(M+1\) distinct scalars expresses each \(A_i\)
as a linear combination of constant action maps. If
\(U^{-1}=u(v(T))\), we can take
\(h=M\max(0,-\operatorname{ord}_T v)\), with \(h=0\)
when \(v=0\). This choice works for every lifted vector.
Lift the given jet of weight $m$ to length $2n+h$ in its
background step. The test on $T^{cm}w_m$ is independent
of this lift since $2n+cm\ge n+\|z\|_\infty$.
The identity
\[
 T^{-h}Cw_m=\rho(g^{-1}A^{-1}K)T^{cm}w_m
\]
shows that $Cw_m$ vanishes modulo $T^h$.
For each $l\ge m$ its component in weight $l$ belongs
to the length-$(2n+h)$ jet of
$B_l(\lambda-l\Delta/2)$. Indeed the coefficient maps
are sums of weight projections and constant action maps
and their compositions, by polynomial interpolation after
clearing the pole. They preserve the unshifted background
steps, and $\lambda-l\Delta/2\le\lambda-m\Delta/2$.
Scalar powers of $T$ preserve each jet space. The kernel
of truncation to length $h$ in such a jet space equals
the $T^h$-shift of its length-$2n$ jet space by the
kernel calculation in Lemma~\ref{jetlimit}. Deleting the
zeros therefore gives the required split jet, with
component $w_m$ in weight $m$ and zero components below it.
All these assertions concern images of finite systems.

Sum the ranks in \eqref{jetdiagonal} and use the
subtractions in \eqref{finitejetpairing}. On the
$m$ summand the family and test weights have been
translated by $\alpha=m\Delta/2$ and $\beta=mc$.
The change in the functional on this summand is
\[
 \alpha\deg(z|_{M_m})+\beta\deg((B_m)_s)
                   +\alpha\beta\,\operatorname{rk} M_m .
\]
The term subtracting half the jet rank in
\eqref{finitejetpairing} splits by the original torus
decomposition. The test rank also has the required sum,
since the tests before and after triangular reduction have
respective degrees
\[
 \deg z+\tfrac b2\sum_m m\operatorname{rk} M_m,
 \qquad
 \deg z+c\sum_m m\operatorname{rk} M_m,
\]
and the two sums over $m$ vanish by Weyl symmetry.
To compute the change on a single summand, use
Lemma~\ref{jetlimit} with jet length $a$. The shift
$\alpha$ adds a constant to $J_a$ and the shift $\beta$
adds a constant to $L_a(z)$. The difference of the degrees
of $L_a(z)$ and $L_a(0)$ is $a\deg(z|_{M_m})$,
and the degree of $J_a$ is $a\deg((B_m)_s)$.
Expanding the two constant translations, dividing by $a$
and passing to the limit gives the displayed change.

The Weyl element exchanges $m,-m$ and preserves
the two backgrounds. Thus the linear terms cancel.
Since $\sum_m(m/2)^2\operatorname{rk} M_m=\sigma^2$,
this gives \eqref{celljetorder}. The same symmetry
in the evaluation formula gives the norm in
\eqref{cellmapdegree}. Finally
\[
 \sum_v C_{vv}(a_v)=\Delta+2\deg F,\qquad
 D_Y=\sum_v I_v(Y;a_vD_v\boxplus y_v)-\|Y\|^2 .
\]
This gives the defect, including $\Delta=0$, in
which case the choice of the line is immaterial.

For real data in the bounded action use the even
approximations at level $q$ for both the input
weights and $b$. Round the invariant backgrounds at
that level. Divide the identities by $q^2$ and pass
to the limit by \eqref{fourjet}, Proposition~\ref{intervar}
and \eqref{costcontinuous}. When the limiting gap
vanishes use $|C_{sd}(b)|\le b$ and
$2\deg F\le\sum_v a_v$ before normalization.

At level \(q=p^e\) write \(a_{v,e}=2\lfloor q\omega_v/2\rfloor\)
and \(b_e=2\lfloor qb/2\rfloor\). Write \(y_{v,e},z_e\)
for integral roundings of \(qy_v,qz\), and set
\[
 Y_e=\mathcal B((a_{v,e}D_v\boxplus y_{v,e})_v).
\]
The level family is \(q^{-1}Y_e\). Its normalized defect and
its normalized jet against the rounded test are respectively
\[
 q^{-2}D_{Y_e},\qquad q^{-2}I_s(Y_e;b_eD_d\boxplus z_e).
\]
One factor comes from homogeneity in the family and one from
the level normalization. The inverse Frobenius fixes all the
nodes and the test point.
The calculation holds also for $L_v=p^{-j}D_v$:
multiply all inputs and the test by $p^j$, including
the backgrounds, apply the calculation with $D_v$,
and divide back by $p^{2j}$ by \eqref{integralpull}.
This leaves the normalized orders and degree unchanged.

Finally apply the calculation on the quotients in
\eqref{tiedmesh}. For fixed integral data the functional
on an interpolant converges through these quotients:
use \eqref{nodewidthformula} and \eqref{finitejetpairing}
in the finite diagram estimate after \eqref{splitframejets}.
Alternatively \eqref{sectionjetpair} below gives the
comparison directly, uniformly in the number of jet
coefficients. Its proof uses only restriction, saturation
and the determinant formula.

In this alternative argument one also removes the restricted
term. For bounded inputs of ranges $R_v$ and a test of range
$R'$, its absolute value is at most
$\epsilon_j R'\sum_v R_v$ by \eqref{fourjet} with the zero
family and zero test, and Proposition~\ref{intervar} on the
restricted space. Thus it tends to zero at each fixed level.

This also applies at each fixed Frobenius level.
Approximate the original data and test at one such
level before taking the quotient. The errors are
uniform in the quotient by contraction, \eqref{fourjet}
and Proposition~\ref{intervar}. The same bounds allow
replacement of the projected directions by the
bounded ones, since their distances tend to zero
by the estimate preceding \eqref{tieerror}.

The
projected backgrounds have invariant steps. Their
norms and the norms of the directions converge
in the original rank units. This proves both
identities before doubling, since taking two
copies with half rank preserves every finite
intersection and pairing.

\subsection{Recovering the triple from one norm equality}
\sectionopening{Proposition~\ref{alltosubset} deduces \eqref{fixedtriple}~(\S\ref{tripleflags}) from a single norm equality over the full projective line.}

\Needspace{8\baselineskip}

\additionalresult
\begin{proposition}\label{alltosubset}
For $I\subseteq\mathbb P^1(\mathbb F_p)$ write $B_I$ for the
family interpolating the directions $L_v$ at $v\in I$.
Suppose $L_v$ and $L_w$ are opposite whenever $v\ne w$
and $|L_v|=\sigma$ for every $v$. Assume
\begin{equation}\label{allnorm}
      \|B_{\mathbb P^1(\mathbb F_p)}\|=(p-1)\sigma.
\end{equation}
Then, simultaneously for $|I|\ge2$,
\begin{equation}\label{subsetvalue}
          (B_I)_s=(|I|-2)L_s
                      \qquad(s\in\mathbb P^1(\mathbb F_p)).
\end{equation}
In particular \eqref{fixedtriple} holds.
\end{proposition}
\begin{proof}
Two opposite flags at two points have zero interpolation.
For integral opposite flags use the common opposite splitting,
move the two points to zero and infinity and multiply each grade
of weight $r$ by $X^{-r}$. This makes every summand trivial,
hence of weight zero. For general opposite flags round on their
common spectral splitting with opposite weights and take the
limit. Proposition~\ref{intervar} now gives
$\|B_I\|\le(|I|-2)\sigma$ by adding one direction at a time.

Let $B$ be the family for all points. For any two-element
set $J$, we have
$\mathcal L_J(B)\le[B,B_J]=0$. For the others
$I_v(B;L_v)\le(B_v,L_v)_0\le\|B\|\sigma$.
Thus
\[
 \|B\|^2=\mathcal L_J(B)+\sum_{v\notin J}I_v(B;L_v)
                          \le(p-1)\|B\|\sigma .
\]
By \eqref{allnorm} equality holds. Since $J$ can avoid each
given $v$, this forces $B_v=(p-1)L_v$ everywhere, by the
distance formula. For $I$ of size at least two, subtracting
the omitted terms gives
\[
 (|I|-2)\sigma\|B\|=\mathcal L_I(B)
 \le[B,B_I]\le\|B\|\|B_I\|\le (|I|-2)\sigma\|B\|.
\]

For $\sigma>0$ equality in the generic distance formula gives
\[
 d_*\left(B_I,\frac{|I|-2}{p-1}B\right)=0 .
\]
Evaluation contracts distance, so \eqref{subsetvalue} follows
from $B_s=(p-1)L_s$. For $\sigma=0$ all data vanish.
\end{proof}\endgroup
The hypothesis \eqref{allnorm} for the original directions
requires a separate argument.

\section{The logarithmic measure}\label{spectral}
\sectionopening{In this section, we derive the logarithmic measure in the
interpolation formulas from the residue construction. We separate
this calculation from the existence of the directional flags
and compute the moments used in clipping.
Lemma~\ref{rotationmeasure} identifies the measure in \eqref{logmeasure}.}

\subsection{Normalization and irrational rotation of the spectral variable}
\sectionopening{In this subsection, we use replication and irrational rotation to identify the spectral measure in the distance formula of Section~\ref{ranktwo}.}

A sufficient form of the spectral construction is as follows.
For $1<l<p$ take a finite measure $\nu$ on $[l,pl]$ and a map
$J$ from nonnegative bounded measurable functions on that
interval to systems of directions. Assume addition and scaling
on the compatible systems, pairing given by integration of
products against $\nu$ on one direction, and $J(1/x)$ equal
to the original unit system of observations.

Assume that
$J(1_A)$ gives \eqref{allnorm} for its centered directions,
and that this property is preserved by restriction to disjoint
spectral parts and recombination of such parts. For recombination
it suffices that interpolation on the two orthogonal factors
has squared norm the sum of the two squared norms.
These hypotheses include
the directional compatibility with opposites used in
Section~\ref{ranktwo}.

Define
\[
   b(x)=\begin{cases}x& x<p,\\x/p& x\ge p,\end{cases}
   \qquad m=b_*(x^{-2}\nu),\qquad
   X_\gamma=J\left(x\mapsto\frac{\gamma(b(x))}{x}\right).
\]
Then $b$ takes values in $[1,p)$, and
\[
 (X_\gamma,X_{\gamma'})_0=\int_{[1,p)}\gamma\gamma'\dd m,
 \qquad X_1=[E],\qquad m([1,p))=\log p,
\]
where the notation denotes evaluation on one uniform scalar
$E$ modulo $p$. This is change of measure and the entropy
identity for $[E]$. For $\gamma(u)=u1_U(u)$ the function in
$J$ is the indicator of $b^{-1}U$ below $p$ and $1/p$ times
the indicator on the remaining part. Hence \eqref{allnorm}
holds for its centered system by \eqref{integralpull} and
the disjoint sum assumption. This explains the use of the
weight function $u1_U$ in Section~\ref{ranktwo}.

For $c>0$ put
\[
      R_c(u)=cu\,p^{-\lfloor\log_p(cu)\rfloor}.
\]
Use the following replication property. For one direction
with weight function $\gamma$,
the norm is unchanged if it is replaced by $q^{-1/2}$ times
the sum of $q$ orthogonal copies with weight function
$\gamma\circ R_{\sqrt q}$ on independent input variables.
Choose $q=2$ if $p$ is odd and $q=3$ if $p=2$.
This gives
\[
          \int\gamma^2\dd m=\int(\gamma\circ R_{\sqrt q})^2\dd m .
\]

\begin{lemma}\label{rotationmeasure}
Let $m$ have mass $\log p$ on $[1,p)$ and satisfy the preceding
identity for indicators, where $q$ is a prime distinct from $p$.
Then
\begin{equation}\label{logmeasure}
                            \dd m(u)=\frac{\dd u}{u}
                                      \qquad(1\le u<p).
\end{equation}
\end{lemma}
\begin{proof}
Take indicators and push forward by $\log$ modulo $\log p$.
The resulting measure is invariant by translation through
$\frac12\log q$.

Since $q\ne p$ this rotation has infinite order
by unique factorization. Every nonconstant Fourier coefficient
vanishes, since translation multiplies it by a number different
from one. By Stone--Weierstrass~\cite[Theorem~4.51]{folland},
trigonometric polynomials are uniformly dense in the continuous
functions on the circle. The Fourier coefficients and the mass
$\log p$ therefore determine the measure. It is Lebesgue measure
on the circle. Pulling back by $\log$ proves \eqref{logmeasure}.
\end{proof}
In particular there is no factor $1/\log p$ in the integrals.

\subsection{Even moments from many small summands}
\sectionopening{Lemma~\ref{replicatedmoments} derives the even moments used after \eqref{zires}~(\S\ref{secondprime}) from two conditional identities.}

Assume the following properties of the rank laws.
\begin{enumerate}
\item Passing from an array to the sum on its separate digits
preserves the rank law. For independent scalar inputs, write
$X_\alpha$ for the real variables representing the weights in
the common splitting. The rank law of the sum is the law of
$S=\sum_\alpha X_\alpha$. Assume finite absolute moments of
every order for a single bounded weight function.
\item Replication as above preserves this law for the sum,
simultaneously on all inputs.

For $q=p^{4N}$ the map
$R_{\sqrt q}$ is the identity, so $S$ also has the law of
$S_q=\sum_{\alpha,l}Z_{\alpha,l}$, $1\le l\le q$, with each
$Z_{\alpha,l}$ distributed as $q^{-1/2}X_\alpha$.
\item For such a sum, write $Z_i$ for a summand and
$S_i=S_q-Z_i$. Use for $n\ge0$ the two identities
\begin{align}
 \mathbb E Z_i S_i^n&=0,\qquad
 \mathbb E Z_i^2 S_i^n=\mathbb E Z_i^2\,\mathbb E S_i^n .
 \label{twomom}
\end{align}
In the proof below only even $n$ are needed for the second.
\end{enumerate}
\additionalresult
\begin{lemma}\label{replicatedmoments}
Under the preceding assumptions, for each integer $m\ge1$,
\[
 \mathbb E S^{2m}=(2m-1)!!\,(\mathbb E S^2)^m .
\]
\end{lemma}
\begin{proof}
We use \eqref{twomom} without assuming independence of
the real weights in the splitting.
Fix $m\ge1$. The $L^{2m+2}$ norms of $S_i$ are
uniformly bounded by those of $S_q$ and $Z_i$, by the triangle
inequality. Expand
\[
 \mathbb E S^{2m+2}
   =\sum_i\mathbb E\big(Z_i(S_i+Z_i)^{2m+1}\big).
\]
The first term for each $i$ vanishes and the second is
$(2m+1)\mathbb E Z_i^2\,\mathbb E S_i^{2m}$.
By H\"older's inequality a term involving $Z_i^j$ for $j\ge3$
is $O_m(q^{-j/2})$, with constants depending on the original
finite list. Their sum is $O_m(q^{-1/2})$. Also
$\mathbb E S_i^{2m}=\mathbb E S^{2m}+O_m(q^{-1/2})$ by
the same expansion or the norm triangle inequality.

Since $\sum_i\mathbb E Z_i^2=\mathbb E S^2$ by the first
identity of \eqref{twomom}, we obtain upon letting $N\to\infty$
\[
 \mathbb E S^{2m+2}=(2m+1)\mathbb E S^2\,\mathbb E S^{2m}.
\]
The result follows by induction from $m=1$.
\end{proof}\endgroup
The estimate after \eqref{zires} uses only the upper bound.

\section{The invariant directions and independence}\label{fixedproj}
\sectionopening{In this section, we return to the two rational approximation arguments of
Sections~\ref{geometry} and~\ref{copies}. The projection $\Pi$
used there is for the coordinate permutations. In addition the
Galois group $G$ acts on the objects over $L$. The following
identity relates the two actions. We give its consequences
in detail, since replacing $\Pi x=0$ by zero mean would lose
control of the sum of many copies.}

\subsection{Averaging over the field embeddings}
\sectionopening{In this subsection, we average over the field embeddings as in Section~\ref{galoisarray} to compute the projection onto the invariant directions.}

Here a rational subobject means a word defined over
the fixed field $L$. Assume density of these finite-coordinate
words in the rank metric and of their finite flags in
the flag metric. Assume also that the
Galois action commutes with coordinate permutations and
preserves ranks and the lattice operations. We use
the disjoint-coordinate formula obtained in Section~\ref{galoisarray}
by applying \eqref{indarray} after restriction of scalars in
Lemma~\ref{galoisarrayrank}.
If $U,V$ are rational subobjects on
disjoint finite coordinates, then
\begin{equation}\label{galsum}
           \sum_{\sigma\in G}\operatorname{rk}(U\cap\sigma V)
                 =d\operatorname{rk}U\operatorname{rk}V .
\end{equation}

The same formula for finite flags is
\[
          \sum_{\sigma\in G}(x,\sigma y)_0
             =d\operatorname{mean}(x)\operatorname{mean}(y).
\]
Indeed choose lower bounds $a,b$ for the two weight ranges.
For $x-a$ and $y-b$ integrate \eqref{galsum} over their two
nonnegative threshold variables, using the rank formula for the
pairing. Restoring the constants adds
$d(a\operatorname{mean}(y)+b\operatorname{mean}(x)-ab)$
to both sides.
Suppose $y$ is invariant under coordinate permutations.
Then the formula holds with arbitrary $x$. Approximate the
two flags by finite rational ones and move the support of the
second off that of the first.

The approximation distance to
$y$ does not change. Pass to the limit in the pairings.
In particular \eqref{galsum}
holds if $V$ is invariant and $U$ arbitrary, using the flags
of weights one on these subobjects and zero elsewhere.

\begin{lemma}\label{invdecomp}
Assume \eqref{galsum} whenever the second subobject is
invariant under the coordinate permutations. Let $|G|=d$
and suppose both actions are by rank-preserving lattice
automorphisms and commute with each other. Assume the
modular rank is faithful, the total rank is one, and the
lattice is complete in the rank metric. There is a decomposition into invariant subobjects
$A_i$, $1\le i\le k\le d$, with $r_i=\operatorname{rk}A_i\ge1/d$
such that every invariant subobject is a sum of some $A_i$
and every $U$ satisfies
\[
             U=\bigoplus_i(U\cap A_i).
\]
\end{lemma}
\begin{proof}
For an invariant $A$ the function
$U\mapsto\operatorname{rk}(U\cap A)$ is supermodular by the
dimension formula. Its sum over the conjugates of $A$ is
modular by \eqref{galsum}, so each summand is modular.
In particular, writing $r=\operatorname{rk}$,
\[
 r((U+V)\cap A)=r((U\cap A)+(V\cap A)).
\]
The inclusion of the right-hand object into the left-hand
one is therefore equality. We construct the required
complements inside the invariant lattice itself.

Taking $U=V=A$ in \eqref{galsum} gives $d r(A)^2\ge r(A)$.
Start with $C_0=\top$. Among nonzero invariant subobjects
of $C_n$ choose $C_{n+1}$ of rank within $2^{-n}$ of
the infimum. Since $\delta(C_n,C_m)=r(C_n)-r(C_m)$
for $m\ge n$, the sequence converges to an invariant
$C$ of rank at least $1/d$. Any nonzero invariant
$D\le C$ satisfies $r(C_{n+1})\le r(D)+2^{-n}$
for all $n$, hence $D=C$.

Let $A_1,\ldots,A_k$ be the distinct Galois conjugates
of $C$. They are minimal invariant objects because the
two actions commute. Their pairwise meets vanish, so
by the distributivity just proved each meets the sum
of the others in zero. Their sum $B$ is invariant
under both actions, whence \eqref{galsum} gives
$d r(B)=d r(B)^2$. Thus $B=\top$ and $k\le d$.
Now \eqref{galsum} with $V=C$ and the common orbit
multiplicity $d/k$ gives
\[
    \sum_i r(U\cap A_i)=k r(U)r(C)=r(U).
\]
This proves the decomposition for arbitrary $U$.
For invariant $U$ each summand is zero or $A_i$ by
minimality.
\end{proof}

Let $e_A$ denote the flag of weight one on $A$, zero on its
complement. If $X$ is an invariant square-integrable flag,
then for each permutation $g$, \eqref{flaglayerdistance} gives
\[
 \int_{\R}\delta(gX(t),X(t))\dd t=0 .
\]
Left continuity gives $gX(t)=X(t)$ for every $t$.
By Lemma~\ref{invdecomp} each step is therefore a sum of
atoms $A_i$. For each $i$ there is a finite $a_i$ with
$A_i\le X(t)$ precisely for $t\le a_i$, by nesting and the
two endpoint conditions.

For arbitrary flags $X,Y$ write $X_i(t)=X(t)\cap A_i$
and use rank $r/r_i$ on $A_i$. The dimension formula gives
\[
 r(X(s)\cap Y(t))=\sum_i r(X_i(s)\cap Y_i(t)),\qquad
 \operatorname{dist}(X,Y)^2=\sum_i r_i \operatorname{dist}_i(X_i,Y_i)^2 ,
\]
since the first identity decomposes the joint weight law.
Thus the cone splits over these components,
and an invariant vector with weights $a_i$ translates the flag
on component $i$ by $a_i$. Thus its negative is the opposite of
\eqref{invline} and
\begin{equation}\label{projcoord}
    (\Pi x)_i=\frac{(x,e_{A_i})_0}{r_i},\qquad
    |\Pi x|^2=\sum_i r_i(\Pi x)_i^2,\qquad
    \Pi(x\boxplus y)=\Pi x+\Pi y.
\end{equation}
Indeed the projection weights minimize the sum of the squared
errors of the weight functions from constants on their respective
components. They are precisely the component means. Addition
of means follows by splitting two flags in each component.

\subsection{Pairings on disjoint sets}
\sectionopening{Lemma~\ref{invariantpairing} identifies the pairing on disjoint supports with the pairing of the two invariant projections.}

\additionalresult
\begin{lemma}\label{invariantpairing}
Assume \eqref{galsum} and the finite support approximation
above. Use the union of the permutation groups of uniform
finite refinements. Assume that for disjoint finite blocks
$I,J$ and any finite set of coordinates, a permutation fixing
$I$ pointwise can move $J$ to a copy disjoint from $I$
and the prescribed set. If $x,y$ have disjoint finite supports, or are
fixed by the respective pointwise stabilizers of two disjoint
finite blocks, then
\begin{equation}\label{exactdisjoint}
                      (x,y)_0=(\Pi x,\Pi y)_0 .
\end{equation}
\end{lemma}
\begin{proof}
First take finite supports. For each group $G_n$ in an
increasing exhaustion by finite groups, move a copy $y'$ of
$y$ off both the support of $x$ and the coordinates of $G_n$
by a permutation fixing the support of $x$.

It is fixed by that group and $(x,y')_0=(x,y)_0$.
For a finite group one may project $x$ to its fixed cone,
increasing the pairing with $y'$ by concavity and invariance.
Indeed projection onto that cone lies in the closed convex hull
of the orbit. To see this, project the fixed projection itself
onto that hull. The new projection is fixed and the projection
inequality forces equality with the original one since $x$
lies in the hull.

The projections of $x$ onto these decreasing
closed convex cones converge to $\Pi x$. Their distances from
$x$ increase to a bounded limit and the projection inequality
makes them Cauchy. Write $x_n$ for these projections and
$y'_n$ for the corresponding copies. Then
\[
 (x,y)_0\le(x_n,y'_n)_0
 \le(\Pi x,y)_0+|y|\operatorname{dist}(x_n,\Pi x),
\]
since $\Pi x$ is fixed by the permutation taking $y$ to $y'_n$.
Pass to the limit and use \eqref{projcoord} to obtain
$(x,y)_0\le(\Pi x,y)_0=(\Pi x,\Pi y)_0$.

Apply this inequality to all Galois translates of $y$.
The sums on the two sides are equal by \eqref{galsum} and
preservation of the mean by $\Pi$. Thus equality holds term by
term. The same argument works using a directed family of finite
groups if the indexing set is larger. It requires the density on
each finite support used to pass from rational flags to limits.

For flags fixed by the respective pointwise stabilizers
of disjoint blocks $I,J$, approximate both within $\epsilon$
by word flags. Move the finitely many coordinates of the first
approximation outside $I$ to a fresh block avoiding
$I,J$ and the second approximation. Do the same for
the second outside $J$, avoiding the new first support.
Each permutation fixes its own limiting flag, so both
errors remain at most $\epsilon$. Apply \eqref{exactdisjoint}
on the disjoint supports and pass to the limit by
contraction of projection.
\end{proof}\endgroup
Height bounds for the approximants require separate estimates.

For zero-projection points $x_i$ on disjoint sets the sum has
squared norm $\sum_i|x_i|^2$ by \eqref{exactdisjoint}.
Every grouping gives the same point, since pairing two groupings
and applying \eqref{super} repeatedly gives at least
$\sum_{i,j}(x_i,x_j)_0=\sum_i|x_i|^2$. To obtain
\eqref{producterror} remove $\Pi y_i$ by the invariant translations
of \eqref{projcoord}. The distance to $J_i$ cannot increase
because its component means vanish.

For two sums of
zero-projection terms, \eqref{super} and \eqref{exactdisjoint}
give
\[
 \operatorname{dist}\left(\mathop{\boxplus}_i y_i^0,
                 \mathop{\boxplus}_i J_i\right)^2
 \le\sum_i \operatorname{dist}(y_i^0,J_i)^2,\qquad
                 y_i^0=y_i\boxplus(-\Pi y_i).
\]
Restoring the invariant terms contributes at most $\sum_i|\Pi y_i|$.
In particular the upper estimate needed for many copies uses
only superadditivity and the disjoint pairing identity.

\proofstep{Two flags on the same support}
The regrouping in Lemma~\ref{twice} has a slightly
different form. Only $S_1$ is separated from the
others. If $S_1$ is a word flag off $I$ and $y,f$
are word flags on $I$, then
\begin{equation}\label{mixedsupport}
        (S_1\boxplus y)\boxplus f
                    =S_1\boxplus(y\boxplus f).
\end{equation}
Indeed put $u=S_1\boxplus(-\Pi S_1)$ using the
opposite of the invariant translation.

For every
word flag $w$ on $I$,
\[
 (u,w)_0=(S_1,w)_0-(\Pi S_1,w)_0
        =(\Pi S_1,\Pi w)_0-(\Pi S_1,w)_0=0.
\]
The first equality holds on each component of
Lemma~\ref{invdecomp} by constant translation.
The word flags on $I$ are closed under finite sums
and positive dilations. Apply the metric product
identity \eqref{conemetric}, proved below for
arbitrary orthogonal cones, to this cone and the
ray of $u$. In the product, adding $(0,f)$ to
$(u,y)$ gives $(u,y\boxplus f)$. Restoring the
invariant translation proves \eqref{mixedsupport}.
More explicitly, write $p=\Pi S_1$ and $T_p(w)=w\boxplus p$.
On component $i$ this adds the constant $p_i$ to all weights.
Thus $T_p$ is an isometry and
$T_p(w)\boxplus f=T_p(w\boxplus f)$, by the common
two-flag grid on that component. Consequently
\[
 (S_1\boxplus y)\boxplus f
 =T_p((u\boxplus y)\boxplus f)
 =T_p(u\boxplus(y\boxplus f))
 =S_1\boxplus(y\boxplus f).
\]
The map $w\mapsto S_1\boxplus w$ is an isometry on
the cone of flags on $I$, being the composite of the
isometry $w\mapsto u\boxplus w$ there and $T_p$.
It therefore preserves the midpoint of $y,f$.
Neither $p$ nor $u$ enters a height estimate.

This argument requires no support assertion for
$\Pi S_1$ and no independence between $y$ and $f$.

Here the finite set $I$ may be chosen after the
two projection corrections. First put the joint
observations underlying $\widehat y,F_*$ on one
block and the independent inputs of $S$ on another
by matching fibres as in Section~\ref{experimenttransport}.
Move any additional coordinates of the first
approximants off the second block by a permutation
fixing the first block.

All local tests in $\nu$
are determined on the first block, so their pairings
are preserved. Make the corrections with fresh
coordinates and let $I$ include the resulting
supports and the first block. Move the auxiliary
coordinates of the approximant of $S$ off $I$ by
a separate permutation fixing the second block.

Only ordinary height and distance to $S$ are
needed for this last move. Round it to mesh
$\delta$ without recentering. In
Proposition~\ref{lowerIndependent} the weights
then belong to $\delta\Z$, so the final clipping
there fixes $S_1$ even at the last mesh point.

\subsection{Correcting the invariant projection at bounded height}
\sectionopening{In this subsection, we use the coordinates \eqref{projcoord} and the height estimate \eqref{meshadd}~(\S\ref{heightaddition}) to correct the invariant component by a rational flag.}

Here we prove the rational adjustment of Section~\ref{geometry}
under the density and symmetry assumptions above.
Choose finite-support words $T_j$ over $L$ with
$\partial(T_j,A_j)\le1/(10d^2)$ by density in the
rank completion. They need not be fixed by $G$.
Indeed if $T_j$ were fixed, then transitivity on the
$A_i$ would make $r(A_i\cap T_j)/r_i$ independent of $i$.
Fix them
once for the field. They may be moved simultaneously off any
prescribed finite coordinates, since each $A_j$ is invariant.
Let
\[
           M_{ij}=\frac{\operatorname{rk}(A_i\cap T_j)}{r_i}.
\]
Since $k\le d$ and $r_i\ge1/d$, we have
\[
 |M_{ij}-\delta_{ij}|\le\frac{\partial(T_j,A_j)}{r_i}
 \le \frac1{10d},\qquad
 \|M-I_k\|_{\infty\to\infty}
 =\max_i\sum_j|M_{ij}-\delta_{ij}|\le\frac1{10}.
\]

For centered $x$ set $v_i=(\Pi x)_i$, $\theta=|\Pi x|$.
Then $|v_i|\le d\theta$. Solve
\[
               Mc=2d\theta\,\mathbf 1-v.
\]
The inverse has norm at most $10/9$ in the maximum norm, and
$|c_i-(2d\theta-v_i)|\le d\theta/3$. In particular
$0\le c_i\le4d\theta$. Put
\[
     u=\mathop{\boxplus}_j c_j e_{T_j},\qquad
                   \phi=u-2d\theta
\]
where subtraction translates all weights. By \eqref{projcoord}
the projection of $u$ has coordinates $(Mc)_i$, and its mean
is $2d\theta$ since $\sum_i r_i v_i=0$.

Hence
\[
      \Pi(x\boxplus\phi)=0,\qquad
      R(\phi)\le 8d^2\theta,\qquad H(\phi)\ll_L\theta .
\]
For the last assertion there are finitely many possible steps
of $u$ as the nonnegative $c_j$ vary. Induct on the number of
terms. The new steps are sums of subsets of the finitely many
pairwise intersections of previous steps with the next flag.
The maximum step height is therefore bounded independently of
$x$, and the range controls the integral. Moving the entire
list preserves this bound.

For a centered rational $x$ of range $R\ge1$ and
$0<\delta\le1$, round $x,\phi$
to mesh $\delta/8$ without increasing their heights, add and
center. This gives a rational $x'$ of range $O_L(R)$ with
\[
 \operatorname{dist}(x',x)\ll_L\theta+\delta,\qquad
 |\Pi x'|\le\delta,\qquad
 H(x')\le H(x)+O_L(R\log(2R/\delta))
\]
by \eqref{meshadd}, contraction and $\theta\le R$.
Equation~\eqref{lipschitz} gives the modified bound with
the additional term $r_\nu\operatorname{dist}(x',x)$.
For the use in Section~\ref{geometry}, round $x'$ once
more to $\delta\Z$ without increasing height and do not
recenter. Call the result $u_1$. Each of the first two
roundings moves its input by at most $\delta/8$, and
centering contracts distance to $x\boxplus\phi$, whose
mean is zero. Consequently
\[
 \operatorname{dist}(u_1,x\boxplus\phi)\le\delta+\delta/4,\qquad
 |\Pi u_1|\le 5\delta/4,\qquad
 \operatorname{dist}(u_1,x)\le 8d^2\theta+5\delta/4 .
\]
Here $\Pi$ on uncentered flags includes the constant
direction in \eqref{projcoord}. For an uncentered initial
flag first subtract its mean. Its range at most doubles,
the mean has absolute value at most the original projection
norm, and centering cannot increase that norm. This gives
the bounds of Section~\ref{geometry} after increasing $C_0$,
using \eqref{lipschitz} for the final modified height.

\subsection{A lower bound after addition of a term with small projection}
\sectionopening{In this subsection, we give the lower bound for $H(S_1\boxplus x)$ used in
Lemma~\ref{twice}. It requires an initial perturbation of the
independent summand. The proof combines a variational argument
with repeated halving of the squared norm.}

\begin{proposition}\label{lowerIndependent}
Let $S_0$ be rational of mesh $\delta$, range $\le R+1$,
height $\le B$, and supported away from a prescribed finite
coordinate set $I$. Suppose $R\ge1$, $0<\kappa\le1$ and
$\delta\le\kappa/(B+3)$. Under the preceding assumptions
there is such an $S_1$, with the height bound enlarged to
$B+1$, at distance $\le\kappa$ from $S_0$, satisfying
\[
 H(S_1\boxplus x)\ge H(S_1)-O_L(1+R\log^2(2R/\delta))
\]
for every rational $x$ supported on $I$, of mesh $\delta$,
range $\le R$ and $|\Pi x|\le\kappa/(B+3)$.
\end{proposition}
\begin{proof}
Let $s=(B+3)/\kappa$.

On the set of rational flags with weights in
$\delta\Z\cap[-R-1,R+1]$ supported away from $I$,
choose $S_1$ within one of the infimum of
$H(w)+s\operatorname{dist}(w,S_0)$. The set is nonempty
and the height is nonnegative. Comparing with $S_0$ gives
both upper bounds in the assertion. For every candidate $w$
the triangle inequality gives
\begin{equation}\label{quasimin}
     H(S_1)\le H(w)+1+s\operatorname{dist}(w,S_1).
\end{equation}
The choice is made before $x$.

Move a copy $v_0$ of $x$ outside the supports of $S_1$ and
$I$, so $H(S_1\boxplus v_0)=H(S_1\boxplus x)$. At each step
make another disjoint copy $v'_j$ of $v_j$ and take
$v_{j+1}=\operatorname{mid}(v_j,v'_j)$, using only fresh
coordinates for the new copy. By \eqref{projcoord} and
\eqref{exactdisjoint},
\[
 \Pi v_j=\Pi x,\qquad
 |v_j|^2=|\Pi x|^2+2^{-j}(|x|^2-|\Pi x|^2).
\]
Also
\[
 S_1\boxplus v_{j+1}
   =\operatorname{mid}(S_1\boxplus v_j,S_1\boxplus v'_j).
\]
Indeed take the union of the supports of $v_j,v'_j$
as the block in \eqref{mixedsupport}. Translation by
$S_1\boxplus(-\Pi S_1)$ is isometric on this block
by \eqref{conemetric}, and translation by $\Pi S_1$
is isometric on the whole cone by \eqref{projcoord}.
Their composition is translation by $S_1$, hence
preserves the midpoint.

The range of $v_j$ is at most $R$ and its mesh is
$\delta/2^j$. By symmetry both terms of the midpoint have
the same height. Apply \eqref{meshadd} and homogeneity at
each stage. At the least $k$ with $2^k\ge(R/\delta)^2$ we
obtain
\begin{align*}
 |v_k|&\le\sqrt{s^{-2}+\delta^2}\le2/s,\\
 H(S_1\boxplus v_k)&\le H(S_1\boxplus x)+
 O_L\big(kR\log(6R2^k/\delta)\big).
\end{align*}
Round $S_1\boxplus v_k$ back to mesh $\delta$ without height
increase and clip at $\delta\lfloor(R+1)/\delta\rfloor$.
The result $w$ is admissible for \eqref{quasimin}.
Clipping fixes $S_1$ and is nonexpanding, so the distance in
that formula is at most $\delta+|v_k|\le3/s$. Since
$k=O(\log(2R/\delta))$ the proposition follows.
\end{proof}

\subsection{The modified mesh inequality}
\sectionopening{In this subsection, we compute the local correction to \eqref{meshadd} for the modified height $H_\nu$.}

There is a local correction to \eqref{meshadd} for the modified
height. We give the length calculation, retaining as input
the lattice description of local points. Fix a place $\iota$,
a full local lattice $L'$ contained in the standard lattice,
and put
\[
 l_{L'}(A)=\ell(A^\circ:A^\circ\cap L'),\qquad
       b_{L'}(A)=\operatorname{rk}A\,l_{L'}(\top)-l_{L'}(A).
\]
For $A,B$ let
$c_\iota=\ell((A+B)^\circ:A^\circ+B^\circ)$.

Then
\begin{equation}\label{indexlocal}
 b_{L'}(A+B)+b_{L'}(A\cap B)
                  \ge b_{L'}(A)+b_{L'}(B)-c_\iota .
\end{equation}
Indeed in the quotient by $L'$ the images of $A^\circ,B^\circ$
have intersection containing the image of $(A\cap B)^\circ$.
Their sum has colength at most $c_\iota$ in the image of
$(A+B)^\circ$. Apply additivity of lengths~\cite[Tag~00IV]{stacks} and modularity of
rank. Scaling the lattice by a common power of the uniformizer
does not change the centered expression.

For the application each $\nu_\iota$ in Section~\ref{heights}
is $\jmath(z)$ with $z$ centered and square integrable.
Take finite flags $z_j$ by clipping and rounding $z$ and
subtracting the mean. For $h_j\ge\|z_j\|_\infty$
put $L'_j=p^{h_j}M(z_j)\subset O$. By \eqref{raydegree},
\[
 b_\iota(x,\jmath(z_j))
             =\int_{\R} b_{L'_j}(x(t))\dd t .
\]
Indeed $[O:L'_j]=h_j$ by centering. For a step $A$
take $x$ of weights one on $A$ and zero elsewhere,
subtracting its mean.

The integrand vanishes on
the two extreme steps, so the formula gives $b_{L'_j}(A)$.
By \eqref{localraycontract} and the Lipschitz bound in the
second variable the pairings converge simultaneously on
each finite list. Thus the same step formula holds in
the limit for finite flags, and \eqref{indexlocal} holds
with $b_\iota(\,\cdot\,,\nu_\iota)$ in place of $b_{L'}$.
Use \eqref{commoncut} with $T(a,b)=a-b$ on $A\times B$.
Its kernel is $\Delta(A\cap B)$, where $\Delta v=(v,v)$.
The projection to the first coordinate and \eqref{fieldprojection}
give $h(A\cap B)\le h(\Delta(A\cap B))$.
The actual integral image is $A^\circ+B^\circ$, whereas
the pure lift of the image is $(A+B)^\circ$. Thus the
retained length at $\mathfrak p$ is precisely their index.
For the unramified embeddings used here,
\[
 \sum_{\iota\mid\mathfrak p}\omega_\iota
 \le f_{\mathfrak p}\log p/d=\log N\mathfrak p/d ,
\]
where the sum is restricted to the selected embeddings.
Dropping the other nonnegative indices gives
\[
 h(A+B)+h(A\cap B)+\sum_\iota\omega_\iota c_\iota
 \le h(A)+h(B)+O_L(1).
\]
Subtracting the weighted local inequalities gives the same
submodular bound for $h_\nu=h-\sum_\iota\omega_\iota b_\iota$,
with no local error remaining. Both extreme steps have modified
height zero.

The binary recursion of Section~\ref{heightaddition}
now applies verbatim, even if some modified heights are negative.
This proves \eqref{boxheight} under the lattice description.
Together with Proposition~\ref{lowerIndependent} and the
projection correction above it supplies the height inequalities
used in Section~\ref{geometry}. The density, local realization,
disjoint-coordinate rank formula and symmetry of the underlying
construction are still needed.

\subsection{Keeping the reduction term in the height inequality}
\sectionopening{In this subsection, we strengthen \eqref{boxheight}~(\S\ref{geometry}) by retaining the reduction terms at a finite set of unramified embeddings.}

We estimate the reduction terms simultaneously.
Let $S'$ be a finite set of unramified residue embeddings
whose underlying rational primes avoid the support of $\nu$.
Let $x,y$ be finite rational flags of mesh $\delta$
and range at most $R$, where $0<\delta\le R$. Write
\[
 u_\iota=r_\iota x\boxplus r_\iota y,\qquad
 v_\iota=r_\iota(x\boxplus y).
\]
Then
\begin{equation}\label{jointbox}
 \begin{split}
 H_\nu(x\boxplus y)
 +\sum_{\iota\in S'}\omega_\iota
 \frac{\|u_\iota\|^2-(v_\iota,u_\iota)}{4R}
 \le H_\nu(x)+H_\nu(y)+O_L(R\log(2R/\delta)).
 \end{split}
\end{equation}
The estimate also holds for translated meshes.

Fix the tests
$u_\iota$ before any binary subdivision. At one such embedding
write $r=r_\iota$, $u=u_\iota$ and
\[
 g(A)=\frac{([rA],u)-\operatorname{rk}(A)\operatorname{mean}(u)}{4R},
\]
where $[D]$ has weight one on $D$ and zero on the quotient.
This vanishes on the two extreme steps. We claim that
\[
 g(A+B)+g(A\cap B)\ge g(A)+g(B)-\delta_\iota(A,B)
\]
with the excess intersection rank of Section~\ref{heightaddition}.
Indeed set $C=rA$, $D=rB$, $E=r(A+B)$, $F=r(A\cap B)$.

Then $C+D\subset E$ and $F\subset C\cap D$ with both
codimensions equal to $\delta_\iota(A,B)$. For every step $Z$,
\[
 \begin{aligned}
 \operatorname{rk}(E\cap Z)+\operatorname{rk}(F\cap Z)
 &\ge \operatorname{rk}((C\cap Z)+(D\cap Z))
       +\operatorname{rk}(C\cap D\cap Z)-\delta_\iota(A,B)\\
 &=\operatorname{rk}(C\cap Z)+\operatorname{rk}(D\cap Z)
       -\delta_\iota(A,B).
 \end{aligned}
\]
Integrate at $Z=u(t)$ over $[-2R,2R]$. All terms linear in
the single ranks cancel by modularity. This proves the claim
and explains the divisor $4R$.

The full index at each additional place bounds this excess
rank by \eqref{embedloss} applied to the difference map.
Thus \eqref{commoncut} covers \eqref{indexlocal} on the
support of $\nu$ and the last inequality on $S'$ in
one application. In particular
$h_\nu-\sum_{\iota\in S'}\omega_\iota g_\iota$
satisfies the same submodular inequality with the same
additive constant. Its integral on a flag $w$ equals
\[
 H_\nu(w)-\sum_{\iota\in S'}\frac{\omega_\iota}{4R}
 \big((r_\iota w,u_\iota)
       -\operatorname{mean}(w)\operatorname{mean}(u_\iota)\big).
\]
Apply the binary recursion to this integral. The means cancel.
In the joint splitting of $r_\iota x,r_\iota y$, the weight
of $u_\iota$ is their sum, whence
$(r_\iota x,u_\iota)+(r_\iota y,u_\iota)=\|u_\iota\|^2$.
This proves \eqref{jointbox} without assuming that reduction
preserves the sum.

\subsection{Range and height in the final comparison}\label{finalsizes}
\sectionopening{In this subsection, we verify the size assumptions at the end of Section~\ref{heights}.
This requires controlling the range separately from the height.
In this paragraph write $\mathcal T=T_2$, $D=T'$ and
$S_{\rm aux}=S$ for the independent summand. In particular
$S_{\rm aux}$ is a point, distinct from the numerical precision
$S=m^{40c}$ of the height construction.}

For the grid of Section~\ref{rescost} we have, for large $m$,
\[
 J+\lceil\eta^{-1}\log\mathcal T\rceil\le D,\qquad
 \beta\e^{J\eta}\mathcal T\e^\eta\le\beta D^2 .
\]
Write $n=2m$. For $p\le Z$ one has
$D_p<p(\beta\mathcal T)^3\le(\beta D)^4$.
For $1\le j\le2n+1$,
\[
 \frac{M_i}{D_p^{n+3+j}}\ge
 \frac{(2Y)^{n+2}(\beta D)^{c_*(n+2)}}{(\beta D)^{4(3n+4)}}
 \ge (2Y)^{n+2}(\beta D)^{(c_*-12)(n+2)} .
\]
Thus the auxiliary boxes satisfy the lower bound in
Section~\ref{singlearray}, even after rounding down. Their
log cardinalities are at most $d\log Q_*\le\mathcal T$.
For the same reason the middle boxes satisfy these bounds.

Count each automorphism separately and write $T_{\rm b}$
for the parameter $T$ of Section~\ref{scales}.
There are at most $dZ$ places, $kN$ choices of a block
and copy, $2n+1$ further positions per such choice, and
at most $d$ automorphisms. Since
$Z(2n+1)\le T_{\rm b}$, $k\le T_{\rm b}$ and
$N\le 2\mathcal T/T_{\rm b}^2$, their total number is at most
\[
 d^2 Z kN(2n+1)\le 2d^2\mathcal T\le\mathcal T^4
\]
for large $m$. For each
summand choose a prime $P$ satisfying \eqref{rawgrid}
for its rational approximant $y_i$. The corresponding
single-coordinate residue flag $\Gamma_i$ has Gaussian
weight law of variance
$\|a\|_{\log}^2\le n\log P\le\mathcal T$
by \eqref{arraygaussian}. No joint law at a common prime
is used here.
By Section~\ref{singlearray}, the reduction of $y_i$ lies within
$O(D^{-200})$ of $\Gamma_i$. Clip $y_i$ at
$A=\mathcal T^3$ and center. By preservation of the rank law
under reduction, contraction of clipping and the moment
estimate of Section~\ref{spectral},
\begin{align*}
 \operatorname{dist}(y_i,C_A y_i)
 &\le O(D^{-200})+
       \operatorname{dist}(\Gamma_i,C_A\Gamma_i)\\
 &\ll D^{-200}+\mathcal T^{101/2} A^{-100}
     \ll \mathcal T^{-200}.
\end{align*}
The centered clipping has range at most $2A$ and height at most
$H(y_i)$, by nonnegativity of step heights. Centering does not
increase its distance to the centered target. Thus the prime
used here need not work for the other terms.

Write $J_i$ for the centered target of the $i$th summand
and $\widetilde y_i$ for the centered clipping. Choose $y_i$
by transport from the orbit representative used for $J_i$.
Then Lemma~\ref{stabilizerpoint} gives
\[
 d(\widetilde y_i,J_i)
 \le d(C_Ay_i,y_i)+14D^{-240}.
\]
In particular each estimate is now in the original space.
For $\eta=\mathcal T^{-40}$ round each $\widetilde y_i$ by
$q_s(t)=\eta\lfloor t/\eta+s\rfloor$ with $0<s<1$.
Since $\int_0^1 H(q_s(\widetilde y_i))\,\dd s=H(\widetilde y_i)$,
choose $s_i$ separately with no height increase. For the
prescribed bracketing let $w$ be the sum of these rounded
flags. Contraction at each addition and centering give
\[
 d(w-\operatorname{mean}(w),S_{\rm aux})
 \le \sum_i\big(\eta+d(C_Ay_i,y_i)+14D^{-240}\big).
\]
The error is $O(\mathcal T^{-36})<\delta_0$, and the range
is $O(\mathcal T^7)$. By \eqref{meshadd} the height is at most
\[
 \mathcal T^4\beta D^{1000012}
              +O_L(\mathcal T^{11}\log\mathcal T)\le\mathcal G
\]
after the choice of $g$. The coordinates outside the prescribed
input factors can be moved to avoid any fixed finite set, as in
Proposition~\ref{manydebit}. The subsequent rounding to mesh
$\delta$ in Section~\ref{geometry} is separate.

For $\Phi_1,\Phi_2,\rho F_*$ the standard deviations of the
Gaussian rank laws are at most
$\rho\sqrt{kNz}\le 2\mathcal T^{11}$.
Assume the observation steps are admissible rational subobjects
with the step height bound used for \eqref{linearentropy}.
Clip at $\mathcal T^{14}$, sample on mesh $\mathcal T^{-30}$
and center. The same moment estimate gives a clipping error
$O(\mathcal T^{1111-1400})$. The resulting errors are
$<\delta_0$, the ranges $\le 3\mathcal T^{14}$ and the height bounds
$O_L(\mathcal T^{11})$ by \eqref{linearentropy}.
The unscaled observations have the same bounds.

Finally $y_A,y_B$ have ranges $O_L(N(m^{120c}+1))$
and heights $\le N\mathcal G+\beta$ by
Proposition~\ref{manydebit}. Thus we may use a common upper
bound $B$ also covering the approximation to $S_{\rm aux}$.
The upper bounds for $R,B_1,B_2$ before
Section~\ref{geometry} hold with strict inequality. In particular no
power of $\beta$ has entered $R$. Choose $c_0$ after $c_1,b'$,
then enlarge $c_*,r,s,g,a_0$ in that order as in
Sections~\ref{scales} and~\ref{singlearray}. Increasing $a_0$
changes the constant in $\log Y=O_{L,B}(\log m)$, which the
final choice of $\ell$ absorbs. This verifies the size estimates
subject to the stated realization and approximation properties.

\subsection{The smallest box and the finest mesh}\label{powercheck}
\sectionopening{In this subsection, we check the rectangle bound \eqref{roughrect} and the local approximation errors at the extreme scales of Section~\ref{finalsizes}.}

We check explicitly the interaction between the rectangle
construction and the local moves. Write $D=T^{2c_*}$ for the
precision of Section~\ref{singlearray}, and $T_{\rm r}=D^{500}$
for its parameter in \eqref{roughrect}. The two local
precisions $T_2^{20},T_2^{30}$ and the height parameter
$S=m^{40c}$ may all be taken $\le D$. First fix $c,b,b'$
as in Section~\ref{construction} and Input~\ref{threecost},
with $b'\ge120c$. More explicitly, take the exponent
$c_{\rm t}$ in \eqref{tentbase} first and then
\[
 c_{\rm el}\ge\max(2000,c_{\rm t}+14),\qquad
 c\ge c_{\rm el}+100,\qquad b\ge40c^2+10.
\]

Here $c_{\rm el}$ occurs only in the elementary
height estimates. In particular $k_0\ge S^c$,
$S^{c_{\rm el}}\le k_0$ and $m^{40c_{\rm el}+1}\ll m^{b+1}$.
Fix $A=b+b'+3$ before prescribing $B\ge A$.
The separate exponent $c_1$ of Section~\ref{heights}
can now be taken as large as needed.
In Section~\ref{singleplace} the precision called $T'$ is
$T^{20}$. Thus both inequalities with exponent $a'$ there
follow from $c_0>20a'$ independently of $c_*$.
For this and the comparison of scales in Section~\ref{singleplace}
take $c_0>\max\{20a',51(20c_1+2)\}$.

For \eqref{qsizes} use $U$ the least power of $q$
above $T_2^{20001}$, so that
\[
 (T_2^{20})^{1000}\le U\le qT_2^{20001}
       \le T^{1+20001(20c_1+2)} .
\]
Here $q\le T$ by Section~\ref{scales}. Take
$2c_*>1+20001(20c_1+2)$ after these choices to get $U\le D$.
Increase $c_*$ further so
$\max(T_1^3,T_2^{30})^4\le D$,
$c_*>5\cdot10^6$ and the fixed modulus exponents in
Sections~\ref{resample}, \ref{splitcost} and \ref{singleplace}
are smaller than $c_*-100$. They can themselves be taken
larger than $250010$. We have
\[
 \tau\le D^{-c_*},\qquad \beta\ge D^{c_*},\qquad
 \mathcal G\ge(\beta D)^{c_*},\qquad
 \zeta\le (T_{\rm r}^{24})^{-400}
\]
by the choices of $r,s,g$.

For clarity, write $T_{\rm b}$ for the base parameter,
$H=20c_1+2$ and $C=c_*$. For the following simultaneous choice denote the base exponent by $u$, so $T_{\rm b}=m^u$.
First take $c_2\ge 3a'+3003$ and $c_F,c_3,c_H$ at least
$250011$ and at least the fixed lower bounds for the corresponding
constructions. Take $c_1$ larger than these exponents and $b,b'$.
In addition to the preceding inequalities take
\[
 c_0>\max\{20(c_2+179),2c_1(20c_1+b'+20),
             2H(c_1+110),2(20c_1+H)(c_1+2)\}.
\]
It suffices to take
\[
 C=10^7+20002H+c_0+c_F+c_3+c_H+c_2+b'+10c,\qquad
 (r,s,g)=(3C^2,8C^2,16C^3).
\]
Then $D=T_{\rm b}^{2C}$,
$\tau=D^{-3C/2}$, $\beta=D^{4C}$,
$\mathcal G=D^{8C^2}$ and $\zeta=D^{-C}$.
In particular $T_2^{120}\le D$ and
$\beta^{-1}\le\tau\le D^{-C}$.
For any required fixed polynomial exponent $A'$ in
the simultaneous specialization estimate, increase $a_0$ also to satisfy
\[
 a_0>2C^2(d+1)+(s+2C)(A'+1).
\]
This is done before choosing $D_1$ in $\ell=D_1\log m$.
For instance $D_1=10+(a_0+s+2C+4)u+4B+b$ suffices
when $T_{\rm b}=m^u$. These last exponents may depend on $B$.
Neither $A=b+b'+3$ nor $2b+8$ changes.

In particular
$x\ge\beta\ge T_{\rm r}^{4000}$ on the extended grid.
For its upper endpoint $y\le\beta D^2$ we have
\[
 (yT_{\rm r}^{2000})^4\le(\beta D^{1000002})^4
                  \le\mathcal G,\qquad
 T_{\rm r}^{24\cdot400}(1+\max_i\lambda_i)^2
                  \le \mathcal G^2 .
\]
For the second inequality use
$\max_i\lambda_i\ll T_{\rm r}^3 y T_{\rm r}^{1440}$
in Section~\ref{singlearray}'s application of \eqref{roughrect}.
Consequently the same cluster works for the deeper
auxiliary moduli and for the original grid.

Put $n=2m$. For the split-place construction take
$R'=\lceil Y^n(\beta T_2^{20})^{c_F}\rceil$.
It exceeds $16Y^nD^{250000}$, and for $D_0\le n+1$
rectangles the local multiplier $S_0=U^{2D_0}$ satisfies
\[
 \frac{M_i}{S_0^2R'}\ge
 \frac{(2Y)^{n+2}(\beta D)^{c_*(n+2)}}
      {2D^{4(n+1)}Y^n(\beta D)^{c_F}}
       \ge D^{1000}.
\]
This absorbs the factor $q$, the rounding loss $S_0 U$
and the stronger error in Section~\ref{dependenttail}.
At a Frobenius place put $\Gamma=D_p$. Use the larger
threshold $H_0=\lceil(2Y)^n(\beta T_3)^{c_F}\rceil$
directly. Since $T_3\le D$ and $\Gamma\le(\beta D)^4$,
\[
 \frac{M_i}{2\Gamma^{3n+4}H_0}
 \ge \frac{(2Y)^2}{4}
 (\beta D)^{c_*(n+2)-12n-16-c_F}\ge1 .
\]
Thus the same $H_0$ works after the divisions by
$\Gamma^4$ and $s_0$ in the three translations. Only the final modulus in
\eqref{roughrect} needs the improvement from $(2Y)^n$
to $2Y^n$ when using the lower bound $R'$.

These checks compare powers before fixing $a_0$.
In particular the bounds $\log Y=O(\log T)$ and
$\log Q_*=O(m\log T)$ are used only after this choice.
The exponent of $m$ in $T$ can depend on the upper
prime exponent $B$ of Input~\ref{finite}. Neither the
lower prime exponent $A=b+b'+3$ nor the logarithmic
error exponent $2b+8$ has this dependence.

\paperpart{Tensor valuations and degrees}\label{part:tensors}

\section{Separation for the tensor order}\label{duality}
\sectionopening{In this section, we prove Input~\ref{tensordual} for the unrestricted
threshold functions of Section~\ref{ambient}.}

In Strassen's asymptotic spectrum~\cite{strassen}, the functions
are additive under direct sum, multiplicative under tensor product
and monotone under restriction. For $\preceq_{\rm a}$ the comparison
requires approximation of every $\theta S^{\otimes m}$ modulo $\Z$
by sums of dyadically rescaled signed contractions of $T^{\otimes m}$.
We prove separation for this order directly.

We use a relative valuation and give a
compactness proof of the multiplicativity step. We work on a
fixed nonempty finite set $V$ of positions, using finite numbered
alphabets at the legs. Write $AB=A\otimes B$, $A^n=A^{\otimes n}$,
$\mathbf1$ for the tensor of singletons with value one and
$\Delta_J=D_V(J)$. The tensor $\Delta_J B$ is a direct sum
of $J$ copies of $B$. We use the definition of $\preceq_{\rm a}$
also at zero.

We use $A^0=\mathbf1$ on the same positions and regard
tensors related by separate bijections of the alphabets
as equivalent for the order. Since $V\ne\varnothing$,
$\Delta_0$ is zero. For $J\ge1$ the diagonal
$\Delta_J$ has exactly $J$ nonzero entries, all one.
In particular
\[
 \Delta_J\Delta_{J'}\simeq\Delta_{JJ'},\qquad
 (\Delta_J B)\oplus(\Delta_{J'} B)
       \simeq\Delta_{J+J'} B ,
\]
where $\simeq$ denotes such reindexing.

Only zero is below zero, since for $S(x)\ne0$
one can take $\theta=1/(2S(x)^n)$ and evaluate on the constant
word $x$. For completeness, the separation conclusion
for a tensor without legs is automatic. Given nonzero
integers $S,T$, approximate the fractional part of
$\theta S^n/T^n$ by its first
$\lceil n(C+\log|T|)/\log 2\rceil$ binary places.
Each retained digit one contributes a dyadic multiple of
$T^n$. The omitted integer part contributes an integer
after multiplication by $T^n$ and the error is at most
$\exp(-Cn)$.

\subsection{Calculus of integral approximations}
\sectionopening{In this subsection, we control the errors modulo $\Z$ under tensor products and sums to prove Lemma~\ref{ordertwosums}.}

Here are details about the errors modulo $\Z$. For fixed
integral tensors all entries of powers, their sums of absolute
values, and the dimensions at each leg are $\le\exp(O(n))$
for powers of order $\le n$. The implied constants may depend
on the finitely many tensors, but are independent of the
accuracy requested. We use two observations.
\begin{enumerate}
\item An integral contraction with matrices of entries bounded
by $\exp(O(n))$ decomposes into $O((1+n)^{|V|})$ signed
contractions with integral coefficients of size $\exp(O(n))$.
Expand the signed binary digits of each matrix, one leg at a
time. Furthermore a real multiple of any one signed contraction
of an integral tensor can be approximated modulo $\Z$ to
$\e^{-Cn}$ with $O_C(1+n)$ allowable terms.

Indeed, if $W$ is a signed contraction of $T^n$, put
$H=\max(1,\|T\|_1)$ and
$b=\lceil(C+2+\eta+\log H)n/\log 2\rceil$.
For $\xi\in\R$ write $z=\lfloor 2^b(\xi-\lfloor\xi\rfloor)\rfloor$.
Then $\lfloor\xi\rfloor W$ is integral and
\[
 \|(\xi-\lfloor\xi\rfloor-2^{-b}z)W\|_\infty
 \le 2^{-b}H^n\le\e^{-(C+2+\eta)n}.
\]
The binary digits of $z$ give at most $b$ summands, uniformly in $\xi$.
Thus real multiples and integral matrices of the stated
size can be used by starting with $\eta/2$ and $C+2+\eta$
in place of $\eta,C$.
\item An integral matrix $A$ with
$\max_i\sum_j|A_{ij}|\le\exp(Kn)$ carries entrywise errors modulo $\Z$ of size
$\epsilon$ to errors $\le \exp(Kn)\epsilon$.

If \(E=Z+R\), with \(Z\) integral and
\(\|R\|_\infty\le\epsilon\), the integral contraction
\(\mathcal A=\bigotimes_v A_v\) satisfies
\[
 \mathcal A E=\mathcal A Z+\mathcal A R,\qquad
 \|\mathcal A R\|_\infty
 \le\epsilon\prod_v\max_i\sum_j |(A_v)_{ij}|.
\]
A real multiplier need not have this property. It must be
included in the target \emph{before} the approximation is made.

For instance, if $dA=(\bigotimes_v M_v)B$ with integral
$M_v$ and $d\ge1$, then
\[
 \theta A^n=\theta d^{-n}
   \big(\bigotimes_v M_v^{\otimes n}\big)B^n .
\]
Expand the integral matrices first, and truncate the resulting
real multiples of signed contractions separately. This identity
is exact before truncation.
\end{enumerate}

It follows first that $A\preceq B$ implies
$A\preceq_{\rm a} B$ for integral tensors. Clear one fixed
denominator at each leg and include its inverse power in the
multiplier. To compose $A\preceq_{\rm a} B$ and
$B\preceq_{\rm a} C_1$, approximate $\theta A^n$ by a sum
of signed contractions of $B^n$ with coefficients $b_i$.
For each $i$ approximate $b_i B^n$ by contractions of $C_1^n$,
then apply the outer signed matrix.

The composed matrices are
integral of exponential size. Use count exponent $\eta/4$ in each comparison.
For the outer and inner accuracies use respectively
$C+2$ and $C+2+K+\eta$, where $\exp(Kn)$ bounds
the product of the maximal absolute row sums of the
outer matrices. The two thresholds are independent of
the multipliers $b_i$. Before binary expansion the count
is at most $\exp(\eta n/2)$ and the error is at most
\[
 \e^{-(C+2)n}+\e^{\eta n/4+Kn}\e^{-(C+2+K+\eta)n}
 \le 2\e^{-(C+2)n}.
\]
The expansion of the integral matrices adds a factor
$P(n)=O((1+n)^{|V|})$ in the count. Converting each
scalar at accuracy exponent $C+2+\eta$ gives total error at most
\[
 2\e^{-(C+2)n}+P(n)\e^{\eta n/2}\e^{-(C+2+\eta)n}
 \le \e^{-Cn}
\]
for large $n$, with count $O_C((1+n)P(n)\e^{\eta n/2})$
at most $\e^{\eta n}$.

The same observations prove stability under tensoring with a
fixed integral $U$. Tensor each approximation with $U^n$,
which is integral, and absorb $\max|U^n|$ in the accuracy.
For two approximations one can therefore tensor in succession.
Regrouping legs also preserves the comparison. The signed
matrices at all legs combined at one position are replaced by
their tensor product, whose entries are still $0,\pm1$.

\begin{lemma}\label{ordertwosums}
Suppose $A,A'$ have the same alphabets, $B,B'$ are nonzero,
and all four tensors are integral. Then
\[
 A\preceq_{\rm a} B,\quad A'\preceq_{\rm a} B'
             \quad\Longrightarrow\quad
 A+A'\preceq_{\rm a} B\oplus B'.
\]
\end{lemma}
\begin{proof}
Fix $\eta,C$. For each $0\le k\le n$ approximate
$\theta A^k(A')^{n-k}$ by contractions of $B^k(B')^{n-k}$
with error at most $\exp(-(C+2)n)$ and count at most
$\exp(\eta n/2)$, uniformly in $k$.

To justify uniformity,
for either input power $j=k,n-k$ one can approximate any
multiple at any fixed accuracy exponent $C_1$ relative to $n$
with count $\le\exp(\eta n/8)$. For $j\ge\alpha n$ use the
order with exponent $C_1/\alpha$ and count exponent $\eta/8$.
More precisely, let $D$ be the larger of $1$ and the numbers of entries
of $A,A'$. Choose $0<\alpha<1$ with
$\alpha\log D<\eta/16$. For $j<\alpha n$ and
$c\ne0$ an entry of $B$, expand the fractional part of
$\theta A^j(x)/c^j$ at each $x$ to
$\lceil(C_1n+j\log|c|)/\log2\rceil$ places.
Selecting $c^j$ and imposing the output indicator of $x$
gives error at most $\e^{-C_1n}$, with the same argument
for $A',B'$. If the first list for $\theta A^k$ is
$\sum_i b_i W_i$, apply the second approximation to
$b_i(A')^{n-k}$ for each $i$. Since $W_i$ is integral,
the resulting error modulo $\Z$ is bounded by
\[
 \e^{-C_1n}\bigl(\|(A')^{n-k}\|_\infty+
             \e^{\eta n/8}\|B\|_1^k\bigr).
\]
Thus $K'=\eta/8+\log\max(1,\|A'\|_\infty,\|B\|_1)$
suffices in the choice $C_1=C+4+2K'$.
The tensor products of the signed matrices are signed.

For fixed $k$ the same list works for all the words in the
expansion having $k$ occurrences of $A$. At each leg of
$(B\oplus B')^n$ the column specifies its own sector word.
On columns with $k$ first sectors use the corresponding matrix
of the list after permuting positions to the given word.
On other columns put zero. A nonzero entry of the source has
the same sector word at every leg. Consequently each such
contraction sums the contributions over all these words at once.

The coefficients are common to the words, so the number of terms is at
most $(n+1)\exp(\eta n/2)$, while the error is at most
$2^n\exp(-(C+2)n)$. These are within the required bounds.
\end{proof}
\subsection{From failure of comparison to a positive functional}
\sectionopening{Lemma~\ref{relativetensorcriterion} detects failure of comparison by exponential growth of $\nu_{T^m}(S^m)$. We use this growth to construct a separating functional.}

For $B\ne0$ and integral $W$ let
\[
          \nu_B(W)=\min\{J\ge0:W\preceq_{\rm a}\Delta_J B\}.
\]
The minimum exists by restricting to a nonzero entry of $B$
and expressing $W$ as a sum of rank-one tensors.

By
Lemma~\ref{ordertwosums}, $\nu_B$ is subadditive on tensors of
the same shape. It vanishes at zero, is increasing for the
order and satisfies
\begin{equation}\label{ordertensor}
             \nu_{BU}(WU)\le\nu_B(W)\qquad(U\ne0).
\end{equation}
For a zero summand subadditivity follows from
$\nu_B(0)=0$. Otherwise both minimizing indices
are positive and the two sources in
Lemma~\ref{ordertwosums} are nonzero. Their direct
sum gives the sum of the minimizing indices.

Use transitivity and stability under tensor products.

\additionalresult
\begin{lemma}\label{relativetensorcriterion}
For nonzero integral tensors $S,T$ on $V$ one has
\begin{equation}\label{ordercriterion}
 S\preceq_{\rm a}T
 \quad\Longleftrightarrow\quad
 \inf_{m\ge1}m^{-1}\log\nu_{T^m}(S^m)=0.
\end{equation}
\end{lemma}
\begin{proof}
If $S\preceq_{\rm a}T$, stability under products gives
$\nu_{T^m}(S^m)=1$ for every $m$.
Conversely, assume the infimum vanishes. Given $\eta>0$
choose $m,J$ with $J\le\exp(\eta m/3)$ and
$S^m\preceq_{\rm a}\Delta_J T^m$. Fix $\theta\in\R$, $C\ge1$ and write $n=lm+r$, $0\le r<m$.
Use the comparison at power $l$ with count exponent
$\eta/3$ and accuracy exponent $4m(C+1)$. Above one
threshold this is possible simultaneously for every
choice of the multiplier. Take an entry $b=T^r(y^*)\ne0$,
with $b=1$ if $r=0$. For each output word $x$ of $S^r$
request the multiplier $\theta S^r(x)/b$.
Open the $J^l$ diagonal sectors exactly. On the remaining
$r$ letters append to each local matrix the selectors
of $y_v^*$ at the input and $x_v$ at the output. At each
output exactly one suffix $x$ contributes, and the
corresponding error is multiplied by the integer $b$.
Since $n\le 2lm$ for large $n$, the error is
$O_{m,T}(\exp(-4m(C+1)l))\le\exp(-Cn)$.
With $D_S$ the number of entries of $S$, the count is at most
\[
 D_S^r\exp(\eta l/3)J^l
 \le D_S^m\exp(2\eta n/3)\le\exp(\eta n)
\]
for all sufficiently large $n$, uniformly in $\theta$.
\end{proof}\endgroup

Suppose $S\not\preceq_{\rm a}T$. Choose $\eta>0$ strictly
below the infimum in \eqref{ordercriterion}, and put
\[
 p_j(W)=\e^{-\eta j}\nu_{T^j}(S^jW),\qquad
 f_N(W)=\frac{\sum_{j=0}^N p_j(W)}{\sum_{j=0}^N p_j(\mathbf1)} .
\]
Every $p_j(\mathbf1)\ge1$. The $f_N$ are nonnegative, increasing
for the order, zero at zero, normalized to one at $\mathbf1$
and subadditive. Any function with these properties is at least
one on nonzero tensors and bounded above by the number of entries,
by restriction to and decomposition into rank-one tensors.
Take a coordinatewise limit point $f$ as $N\to\infty$.
There are only countably many tensors under consideration.
By \eqref{ordertensor},
\[
 \e^\eta p_{j+1}(TW)\le p_j(SW),\qquad
                  \e^\eta f(TW)\le f(SW).
\]
For the second inequality sum and divide, observing that the
term $\e^\eta p_0(TW)/(N+1)$ tends to zero.

\subsection{Multiplicativity and the logarithm}
\sectionopening{In this subsection, we use Lemma~\ref{ordertilt} to obtain a multiplicative functional whose logarithm gives the valuation in Proposition~\ref{exactrelative}.}

Let $\mathcal K$ consist of all functions with the properties
of $f$ just obtained, including the last inequality for all $W$.
For each nonzero $W$ with $e(W)$ entries take the compact
interval $[1,e(W)]$, and prescribe zero on zero tensors.
Inside this product the normalization, subadditivity, each
fixed comparison and the inequalities
$\e^\eta h(TW)\le h(SW)$ are closed affine constraints.
Their intersection is compact and convex and contains $f$.
Here and below a comparison is a condition on the tensors
fixed before passing to a limit of functions. For each $U\ne0$ the map
\[
           L_U h(W)=h(UW)/h(U)
\]
is a continuous self-map of $\mathcal K$. This uses stability
under tensor products, and invariance under legwise reindexing
follows by restrictions in both directions.
Indeed $h(U)\ge1$, and the inequality for $L_Uh$ is
the one for $h$ at $UW$ divided by $h(U)$. The coordinate
bounds follow again by restriction and subadditivity.
Since $L_U L_V=L_{UV}$ on nonzero tensors, the maps commute. We prove the simultaneous
fixed point assertion directly. The estimate below
also applies to the extensions to more positions.

\begin{lemma}\label{ordertilt}
Let $\mathcal H$ be a nonempty compact convex family
of functions on a commutative monoid, with the
topology of pointwise convergence. Suppose
$h(\mathbf1)=1$, $h(W)\ge1$, and $L_Uh\in\mathcal H$
for all $U,W$ and $h\in\mathcal H$. For one chosen
$U$ set
\[
 M_j=\max_{h\in\mathcal H}h(U^j),\qquad
 a=\inf_{j\ge1}M_j^{1/j}.
\]
For each $\lambda>a$ there is $g\in\mathcal H$ with
\begin{equation}\label{tilterror}
   |g(UW)-a g(W)|
     \le(\lambda-a)\max_{h\in\mathcal H}h(W)
                                      \qquad\text{for every }W.
\end{equation}
There is a multiplicative member taking value $a$
at $U$.
\end{lemma}
\begin{proof}
We have $M_{i+j}\le M_i M_j$ by applying $L_{U^i}$.

Choose $b$ with $M_b<\lambda^b$ and group exponents
as $bj+r$, $0\le r<b$. Thus $\sum_j M_j\lambda^{-j}$
converges. Write
\[
 Z(h)=\sum_{j\ge0}\lambda^{-j}h(U^j),\qquad
                   Z_*=\max_{h\in\mathcal H}Z(h).
\]
The maximum exists by uniform convergence. From
$Z(h)=1+\lambda^{-1}h(U)Z(L_Uh)$ one obtains
\[
 h(U)\le\lambda(1-Z_*^{-1})\,\frac{Z(h)}{Z(L_Uh)}.
\]
Multiply along $h,L_Uh,\ldots,L_{U^{n-1}}h$.
The left side telescopes to $h(U^n)$, whence
\[
 a^n\le M_n\le Z_*\big(\lambda(1-Z_*^{-1})\big)^n,
 \qquad \lambda/Z_*\le\lambda-a .
\]

For a maximizer $h_*$ put
\[
 g(W)=Z_*^{-1}\sum_{j\ge0}\lambda^{-j}h_*(U^jW).
\]
This belongs to $\mathcal H$ as a limit of normalized
convex combinations of $L_{U^j}h_*$. Shifting the
index gives
\[
 g(UW)-a g(W)=(\lambda-a)g(W)-(\lambda/Z_*)h_*(W).
\]
Both terms on the right before subtraction are between
zero and the bound in \eqref{tilterror}.

For each integer $n\ge1$ impose \eqref{tilterror} with
$\lambda=a+1/n$ simultaneously for all $W$. These closed
subsets of $\mathcal H$ are nonempty and nested. Compactness
gives a member of their intersection, hence
$g(UW)=a g(W)$ for every $W$. This closed affine
condition is preserved by every $L_V$ by commutativity.
On the resulting compact convex subset repeat the
argument for any further finite list, each time taking
the maximum on the current subset. Thus the closed
conditions $g(VW)=g(V)g(W)$ for all $V,W$, together
with $g(U)=a$, have the finite intersection property.
Compactness proves the assertion.
\end{proof}

\begin{proof}[Proof of Input~\ref{tensordual}]
Suppose $S\not\preceq_{\rm a}T$. Choose $\eta>0$ by
\eqref{ordercriterion} and take the compact family $\mathcal K$
constructed above for this pair and $\eta$.
On nonzero arrays modulo separate reindexings the
tensor product is a commutative monoid operation.
Every member of $\mathcal K$ descends to these classes
by mutual restriction. We impose subadditivity on the
classes of every triple $A,B,A+B$ formed with the same
numbered alphabets, keeping the value zero on zero arrays.
This only uses closed linear inequalities on the coordinates.

Apply Lemma~\ref{ordertilt} to $\mathcal K$ on
nonzero tensors modulo reindexing, extending every
function by zero at zero. We obtain $\phi$ with
\[
 \phi(UW)=\phi(U)\phi(W),\qquad
          \phi(S)\ge\e^\eta\phi(T)>\phi(T).
\]
Fixing the eigenvalue before imposing the next equation is
what preserves convexity.

For rational tensors clear denominators. The value of $\phi$
on the resulting integral tensor is independent of the choice,
since nonzero rational scalar multiples of one another are
mutual restrictions. Subadditivity follows by a common
denominator. For a finite set of legs $I$ and $y:I\to V$ use at $v$
the alphabet $\prod_{i:y(i)=v}Y_i$, a singleton when
the fibre is empty. Group the local matrices by the
same tensor products, using $(1)$ on empty fibres.
Two successive groupings agree up to reindexing.

Define $F$ to be $\log\phi$ on the grouped nonzero
tensor, and zero on zero. Grouping is compatible with products,
reindexing, ordinary restrictions and the approximate order.
When all positions coincide a nonzero tensor becomes rank one.
This proves the first two valuation rules.

For the addition rule take $U,U'$ with the same alphabets,
both nonzero. In $(U+U')^m$ collect the words with $j$
occurrences of $U$. Their sum is a restriction of
$\Delta_{2^m} U^j(U')^{m-j}$, by choosing a separate diagonal
index for each word and performing the corresponding permutation
of positions locally. Here the diagonal is on the original
legs, then grouped according to their positions.

Thus if
some positions are unused they have singleton alphabets in
this diagonal. A group of several legs reads the same sector
index on every leg of the group. For the empty set of legs
the addition rule is automatic. Subadditivity
and multiplicativity give
\[
 \phi(U+U')^m\le(m+1)\phi(\Delta_2)^m
                            \max(\phi(U),\phi(U'))^m .
\]
Taking $m$th roots and passing to the limit proves the remaining
rule for nonzero $U+U'$, with precisely the diagonal on its legs.

Thus $F$ is admissible and $F(S;\mathrm{id})>F(T;\mathrm{id})$,
proving the contrapositive.
\end{proof}

This gives the separation used in Proposition~\ref{fourpoints}. The quantitative crossing bound
in Input~\ref{crossing} is a separate question.
\begin{proposition}\label{exactrelative}
For nonzero integral $S,T$ on $V$, write
\[
 \eta_*=\inf_{j\ge1}\frac{\log\nu_{T^j}(S^j)}j,\qquad
 h_F=F(\Delta_2;\mathrm{id})/\log2 .
\]

Then, with the identity assignment understood,
\begin{equation}\label{relativeceiling}
 \eta_*=\max_{h_F\le1}\big(F(S)-F(T)\big),\qquad
       \nu_{T^m}(S^m)=\lceil\exp(m\eta_*)\rceil
                                  \quad(m\ge1).
\end{equation}
Here $F$ ranges over admissible valuations.
\end{proposition}
\begin{proof}
As for a pair of legs, powers and coordinate restriction
give $F(\Delta_J)=h_F\log J$ for $J\ge1$.

Hence
\[
       F(S)-F(T)\le h_F\eta_* .
\]
The normalized sums defining $f_N$ work at
$\eta=\eta_*$ itself, since $p_j(\mathbf1)\ge1$
even at this endpoint. Apply Lemma~\ref{ordertilt}
and take the logarithm as above. The resulting
valuation has gap at least $\eta_*$ and satisfies
$h_F\le1$, since the two diagonal entries decompose
$\Delta_2$ into two rank-one tensors and $\phi$ is
subadditive. This proves attainment, including
$\eta_*=0$.

For $J=\lceil\exp(m\eta_*)\rceil$ the first bound,
without normalization, gives
\[
        F(S^m)\le F(T^m)+h_F\log J
                       =F(\Delta_J T^m).
\]
The separation argument just proved gives the comparison
of these two tensors. The reverse bound on $J$ follows
from the infimum defining $\eta_*$. This proves the
ceiling formula. The value here already allows arbitrary
large powers in the comparison defining $\nu$.
\end{proof}

For \(\preceq_3\) both identities hold with the corresponding
valuations, by the threshold estimates of Section~\ref{cross1}.
For ordinary rational restriction define $\nu$ by the same
minimum with $\preceq$, and take the maximum over valuations
satisfying the same rules with monotonicity required only
for ordinary rational restriction. Juxtaposing the leg matrices gives
\(X+X'\preceq Y\oplus Y'\) for \(X\preceq Y\) and
\(X'\preceq Y'\) of the same output shape.
Thus the construction of \(f_N\) at \(\eta=\eta_*\) and
Lemma~\ref{ordertilt} prove the maximum formula directly.
Neither the converse of \eqref{ordercriterion} nor the
ceiling formula is used for this order.

\subsection{The exact exponent for a four-point gap}\label{cycleexponent}
\sectionopening{In this subsection, we identify the optimal exponent in the four-point comparison with the maximal normalized gap in \eqref{exactgap}.}

We give a quantitative form of Proposition~\ref{fourpoints}.
Let $\chi$ be the infimum of $\rho\ge0$ such that for every
$\epsilon>0$ and $K\ge1$, for all sufficiently large $n$ and
every real $\theta$, at most $2^{(\rho+\epsilon)n}$ terms of
\eqref{cycletensor} approximate $\theta X_n$ entrywise modulo
$\Z$ with error at most $2^{-Kn}$. This set is nonempty.
Use an external indicator for each of the $2^{2n}$ pairs
of values in the support, one internal assignment and
$O_K(n)$ binary digits per pair.

For an admissible valuation on $V=\{0,1,2,3\}$ put
\[
 h_F=F(D_V(2);\mathrm{id})/\log 2,\qquad
 g_F=d_{02}+d_{13}-\max(d_{01}+d_{23},d_{03}+d_{12}),
\]
where $d_{ij}=d(i,j)$.

\begin{theorem}\label{gapduality}
For the unrestricted order of Section~\ref{ambient},
\begin{equation}\label{exactgap}
 \chi=\max_{h_F\le1}g_F
 =\sup\big(\{0\}\cup
 \{\delta>0:\text{\eqref{crossingineq} holds as in
 Input~\ref{crossing} for some }C\}\big).
\end{equation}
In particular the fixed-size estimates of
Proposition~\ref{onesizecross} for the cubic plane of
Theorem~\ref{allcross} imply $\chi\ge\sqrt2-1$.
The maximum in \eqref{exactgap} is therefore attained
by an unrestricted valuation with $h_F=1$ and
$g_F\ge\sqrt2-1$.
\end{theorem}
\begin{proof}
As for pairs, $F(D_V(J))=h_F\log J$.

Thus $d_{ij}\le h_F$
by forgetting the other indices. After grouping the legs at
each position, every nonzero tensor is a restriction of a
diagonal of size at most its number of entries. Therefore
the normalized family $h_F\le1$ is coordinatewise bounded.
It is compact by the closed valuation rules, and contains
the zero valuation. Write $\lambda$ for the maximum.
Scaling, and treating $h_F=0$ separately, gives
$g_F\le\lambda h_F$ without normalization.

Take the two integral tensors $S_L,T_L$ called $S,T$ in
Lemma~\ref{cycleopening} at size $2^L$. For all $F$,
with $M_F=\max(d_{01}+d_{23},d_{03}+d_{12})$,
\[
 LM_F\le F(T_L)/\log2\le LM_F+h_F,\qquad
 F(S_L)/\log2=L(M_F+g_F).
\]
The upper bound pads the two sectors by zeros and uses
the addition rule. For $J=\lceil2^{L\lambda}\rceil$ the
separation just proved gives
\[
            S_L\preceq_{\rm a}D_V(J)\otimes T_L .
\]
Opening the sectors at $n=Lm+r$ as in that lemma
now requires $(2J)^m2^{2r}$ per contraction. The accuracy
exponent may be increased for each fixed $L,K$, and the
count exponent in the order is arbitrarily small. Hence
$\chi\le(1+\log_2 J)/L$. Let $L\to\infty$.

Conversely take $\rho>\chi$ and $J=\lceil2^{L\rho}\rceil$.
We prove the same comparison by assembling contractions.
For the $m$th power use $n=L(m-1)$, leaving one block unused.
For every fixed $K$ and all large $m$ the number of
summands needed at $n$ is at most $J^m$. This follows
by using a count exponent strictly between $\chi$ and
$\rho$. Discard terms with
\[
 h>(K+2+\rho)n+1 .
\]
There are $2^{2n}$ internal assignments per term, so
the total discarded absolute value is at most
$2^{-Kn}$, using the count $2^{\rho n}$ at size $n$.
There remain $O_{K,\rho}(n)$ different exponents $h$.

For a fixed $h$ assign a distinct index of $D_V(J)^m$
to each remaining term with that exponent. In this sector
of $T_L^m$ retain just one sector word with
$s=\lceil l/L\rceil$ first choices. Its four internal
alphabets have bit lengths $Ls,Ls,L(m-s),L(m-s)$,
and
\[
          Ls\ge l,\qquad L(m-s)\ge n-l .
\]
Inject the old edge indices into these alphabets, using
the same injection at the two ends, and pad by zeros.
Each leg sees the common index and sector word.

It can
therefore use the prescribed signed array independently
in every retained sector and zero in all other sectors.
This gives one signed contraction divided by $2^h$ for
the entire group. For the remaining $L$ external bits
multiply by the four indicators of a fixed pair of common
values and sum over the $2^{2L}$ pairs. At most one pair
contributes at any entry. The count is $O_{K,\rho,L}(m)$,
and the error is at most $2^{1-KL(m-1)}$. Choosing $K$
after the desired accuracy proves the comparison.
Consequently
\[
 Lg_F\le(1+\log_2 J)h_F,\qquad \lambda\le\rho
\]
on passing to the limit. This proves the first equality.

Any $\delta$ in the supremum is at most $\chi$, by
specializing $\theta$ and increasing the accuracy.
Suppose $0<\delta<\chi$ and that every positive integer
$C$ fails to give the assertion of Input~\ref{crossing}.
For fixed $C$ and every sufficiently large $n$ we can
then approximate $2^{-Cn}X_n$ with error $2^{-2Cn}$
and count at most $2^{\delta n}$. Put
$a=\lfloor2^{Cn}\{\theta\}\rfloor$. Multiplying the
approximation by the integer $a$ gives error at most
$2^{1-Cn}$ for $\theta X_n$ modulo $\Z$.

Use the binary
digits of $a$ to express each multiple in at most $Cn$
terms, dropping the integral terms. Taking $C>K+1$
gives $\chi\le\delta$, a contradiction. This proves
\eqref{exactgap}. When $\chi>0$, every maximizer has
$h_F=1$ by scaling. In particular, the cubic plane constructed
in the proof of Theorem~\ref{allcross} gives, by
Proposition~\ref{onesizecross}, an exponent $C(\delta)$
for each $0<\delta<\sqrt2-1$. Hence $\chi\ge\sqrt2-1$.
The numerical lower bound is a consequence of the later
construction. That construction uses only the cubic comparison
at the failed powers and the implication from a strict gap to
a plane in Proposition~\ref{gapplanarvaluation}. Neither
\eqref{exactgap} nor the existence of an unrestricted planar
valuation enters it.

Choose any maximizer $F_*$ in \eqref{exactgap} for the
unrestricted order. Since $\chi>0$, we have
$h_{F_*}=1$ and $g_{F_*}=\chi\ge\sqrt2-1$. No uniform choice of
$C(\delta)$ as $\delta\uparrow\sqrt2-1$ is needed.
\end{proof}

The implication from the crossing estimate to a strict
four-point gap uses just the first comparison. In particular
the plane construction below needs no estimate for the
reverse packing.

\section{Adjoining segments to the space of positions}\label{segments}
\sectionopening{Let $F$ be admissible on $P$. Given maps
$\sigma_\omega:Z\to P$ with probabilities $w_\omega$ on a finite
index set, extend each to $r_\omega:P\sqcup Z\to P$ by the identity
on $P$. Proposition~\ref{adjoin} gives an extension dominated
by the weighted average of the pullbacks.}

For the extension argument fix a comparison $\sqsubseteq$ on
integral tensors. We use either $\preceq_{\rm a}$ of
Section~\ref{ambient} or $\preceq_3$ of Section~\ref{cross1}.
In the latter case admissibility means the same axioms
with monotonicity for $\preceq_3$ in place of
$\preceq_{\rm a}$. Ordinary rational restrictions remain
available in both cases. We keep this choice through
Proposition~\ref{gapplanarvaluation}. The separate
variant in Lemma~\ref{ordinaryextension} only uses ordinary
restrictions.

\begin{proposition}\label{adjoin}
There is an admissible extension $\widetilde F$ with
\begin{equation}\label{dominated}
 \widetilde F(T;y)\le\sum_\omega w_\omega F(T;r_\omega y)
\end{equation}
for every tensor and every assignment of positions in $P\sqcup Z$.
\end{proposition}
\begin{proof}
The addition rule involves a maximum. In general
$\max_i\sum_\omega w_\omega a_{i\omega}
 \le\sum_\omega w_\omega\max_i a_{i\omega}$
can be strict, so averaging the pullbacks alone does not suffice.

\proofstep{A bound on a tensor on the old positions}

First let both sets be finite with $P$ nonempty. Put
$g=F(\Delta_2;\mathrm{id}_P)/\log 2$, $G=g+1$. As for the
pair formula, $F(\Delta_N;\mathrm{id}_P)=g\log N$ for $N\ge1$.
For old tensors $B$ and enlarged tensors $U$ put
\[
 \phi(B)=\exp(F(B;\mathrm{id}_P)/G),\qquad
 u(U)=\exp\left(\sum_\omega w_\omega F(U;r_\omega)/G\right)
\]
at nonzero tensors, and set both functions to zero at zero.
Write $\widehat B$ for $B$ with singleton new legs, so that
$u(\widehat B)=\phi(B)$. Both functions are multiplicative.

We will use the direct sum bound
\begin{equation}\label{sectormax}
 F\left(\bigoplus_{i=1}^s B_i;\mathrm{id}_P\right)
 \le \max_i F(B_i;\mathrm{id}_P)+g\log s .
\end{equation}
Indeed split the sum of the tensors extended by zero into
two equal groups, padding to a power of two. Iteration contributes
$\lceil\log_2s\rceil g\log 2$. Remove the ceiling by applying
this argument to tensor powers, which have $s^n$ sectors,
and dividing by $n$. Zero sectors may be omitted.

Suppose $B\ne0$, $U_1,\ldots,U_h\ne0$ are integral and
$\widehat B\sqsubseteq\sum_i U_i$. We claim
\begin{equation}\label{oldbound}
                 \phi(B)\le\Lambda:=\sum_i u(U_i).
\end{equation}
Here and below $B$ can also be taken integral by clearing
denominators. Fix $L\ge1$ and for
$b\in\{0,\ldots,L\}^h$ put
\[
 V_b=\prod_i U_i^{b_i+1},\qquad
       N_b=\left\lfloor 2\Lambda^L/\prod_i u(U_i)^{b_i}\right\rfloor .
\]
Choose $\omega_b$ for which $F(V_b;r_{\omega_b})$ is at most
its weighted average. Let $C_b$ be $V_b$ with legs grouped by
$r_{\omega_b}$. We prove
\begin{equation}\label{oldcompare}
 B^L\sqsubseteq D,\qquad
 D=\bigoplus_{b:N_b>0}\Delta_{N_b} C_b .
\end{equation}

For the comparison at power $n$ use the given approximation at
power $Ln$. Fix $L$ throughout this argument. For the cubic
order we use the threshold calculation in Section~\ref{cross1}
for \eqref{oldcompare} before passing to the limit in $L$.
In each signed contraction expand the source
$(\sum U_i)^{Ln}$ into words. Assign a word with counts $k_i$
to $b_i=\lfloor k_i/n\rfloor$. The number of words assigned
to $b$ is at most
\[
       \Lambda^{Ln}\Big/\prod_i u(U_i)^{n b_i}
                       \le N_b^n
\]
whenever the group is nonempty. Indeed the sum of the weights
of the words is $\Lambda^{Ln}$, each $u(U_i)\ge1$, and
$\lfloor2x\rfloor\ge x$ for $x\ge1$.

For this group use only the sector of $D^n$ with constant
choice $b$. Its diagonal indices give $N_b^n$ distinguishable
copies of $C_b^n$, one available for each word. There are
$n(b_i+1)\ge k_i$ factors of type $i$ in each such copy.
Use $k_i$ of them, permuting into the word order, and on
the others select a fixed nonzero entry of $U_i$. This
introduces the nonzero scalar $\prod_i a_i^{n(b_i+1)-k_i}$
if $a_i$ are the entries selected.

For fixed counts the scalar
is common. At an old leg the output is the old index together
with singleton outputs for the new positions assigned to it.
Thus the product of the signed matrices on the assigned legs
is again a signed matrix, even if each individual matrix couples
all $Ln$ positions.

On a given diagonal column use the matrix
for its assigned word. Unused columns and all unwanted sectors
are set to zero. This realizes the sum for the fixed counts in
one contraction up to the common scalar.
For fixed \(k=(k_i)\), put
\(c_k=\prod_i a_i^{n(b_i+1)-k_i}\).
If \(W_\alpha\) is the contraction on the word \(\alpha\)
in the expansion of the given summand, the new contraction
\(Q_k\) satisfies the exact identity
\[
 Q_k=c_k\sum_{\alpha:\,\#_i\alpha=k_i\ \forall i}W_\alpha .
\]
Consequently the original summand with coefficient \(\xi\)
equals \(\sum_k(\xi/c_k)Q_k\) over \(\R\), before any
dyadic truncation.

There are at most $(Ln+1)^h$ count vectors. With $L$ fixed
this polynomial and the factor for binary conversion fit inside
$\exp(\eta n)$ by starting with count exponent $\eta/(3L)$
at power $Ln$ and using accuracy exponent $C+2+\eta$ in both
approximations. The expansion before conversion is exact.
This proves \eqref{oldcompare}. In particular there is no
multiplication of a preexisting error modulo $\Z$ by the inverse
of the selected scalar.

For every $b$ with $N_b\ge1$ we have
\[
 \log N_b+\sum_i b_i\log u(U_i)\le L\log\Lambda+\log2 .
\]
Since $g\le G$ and $\log N_b\ge0$, each nonempty
sector in $D$ has value at most
\[
 g\log N_b+G\sum_i(b_i+1)\log u(U_i)
 \le GL\log\Lambda+G\log2+G\sum_i\log u(U_i).
\]
By \eqref{sectormax} the total value is bounded by this plus
$gh\log(L+1)$. Apply \eqref{oldcompare}, divide by $L$ and let
$L\to\infty$ to obtain \eqref{oldbound}.
\proofstep{Extending without changing the old values}

Set $h(0)=0$. For a nonzero integral enlarged tensor $W$ put
\begin{equation}\label{extendedcost}
 h(W)=\inf\left\{\frac{\sum_{j=1}^s u(U_j)}{\phi(B)}:
    s\ge1,\quad\widehat B W\sqsubseteq\bigoplus_{j=1}^s U_j\right\},
\end{equation}
where $B,U_1,\ldots,U_s$ are nonzero integral tensors.
A direct sum may be written as an ordinary sum of the sector
tensors padded by zeros, without changing their individual
values.

Thus \eqref{oldbound} shows $h(\mathbf1)\ge1$.
Taking $B=\mathbf1$ gives $h(W)\le u(W)$ and equality at the unit.
The function is increasing for $\sqsubseteq$. Moreover
\[
 h(WV)\le u(V)h(W),\qquad
 h(W\widehat A)=\phi(A)h(W).
\]
For the first inequality tensor the comparison by $V$, distributing
the product over the direct sum. For the reverse inequality in
the second formula absorb $A\ne0$ into $B$ in a candidate for
$W\widehat A$. The case $A=0$ is immediate.

If $W=0$, $W'=0$ or $W+W'=0$, subadditivity is immediate.
Otherwise take two candidates with denominators
$\phi(B),\phi(B')$.
Tensor the first by $\widehat B'$
and the second by $\widehat B$. Lemma~\ref{ordertwosums} gives
a candidate for $W+W'$ with denominator $\phi(BB')$ and
numerator $\phi(B')\sum u(U_j)+\phi(B)\sum u(U'_j)$.
Take infima.

Consider all increasing subadditive functions $H$ for this
order with $H(0)=0$, $H(\mathbf1)=1$ and
\[
 H(WV)\le u(V)H(W),\qquad
 H(W\widehat A)=\phi(A)H(W)
\]
for all $W,V,A$. This family contains $h$. For $W\ne0$,
restriction to a nonzero entry and the first inequality
at the unit give $1\le H(W)\le u(W)$. The family is closed
and convex in the product of these intervals with the zero
coordinates fixed. For $U\ne0$ both displayed conditions
for $L_U H$ follow by replacing $W$ by $UW$ and dividing
by $H(U)$. Tensor stability and distributivity give
monotonicity and subadditivity of $L_U H$.

Thus
Lemma~\ref{ordertilt} on the nonzero tensors modulo
reindexing gives a multiplicative $\psi$ in this family. Define $\widetilde F$
by $G\log\psi$ after grouping legs, and zero on zero.
As in Section~\ref{duality}, mutual restrictions give
invariance under nonzero rational rescaling, so clearing
denominators defines the function on rational tensors.
The power expansion of a sum in Section~\ref{duality}
gives the addition rule, and multiplication by $G>0$
preserves all the valuation rules.

At
$W=\mathbf1$ the two conditions give
$\psi(V)\le u(V)$ and $\psi(\widehat A)=\phi(A)$.
For an arbitrary assignment $y$ group the legs first by
$y$ and then by $r_\omega$. This agrees up to reindexing
with grouping by $r_\omega y$. Therefore the bound on
$\psi$ gives \eqref{dominated} for every assignment, and
the equality on old tensors preserves every old value.

For arbitrary position sets impose all the valuation conditions,
agreement on old tensors and \eqref{dominated} on the product
of the closed intervals from zero to the upper bounds in \eqref{dominated}.
Use numbered legs and alphabets up to reindexing. All
conditions are closed, each involving only finitely many
coordinates.

In a finite subsystem retain the positions of
each of its tensors, including unused positions in any
grouping, and all the images of its new positions under the
finitely many maps. Include one old position if $P$ is
nonempty. The finite construction gives values within the
prescribed intervals on these coordinates. Set the other
coordinates to zero for this subsystem. The finite
intersection property gives the required extension. If $P$ is
empty then $Z$ is empty since a map $Z\to P$ exists.
\end{proof}

\subsection{Dyadic subdivision and geodesic extension}
\sectionopening{The midpoint case of Proposition~\ref{adjoin} gives the
dyadic points. The estimate \eqref{transportlegs} determines
the valuation on their limits.}

\additionalresult
\begin{lemma}[Geodesic extension]\label{segmentextension}
Every admissible valuation extends, after identifying positions
at distance zero, to a space in which every two positions
are joined by an isometric interval. For a tensor with nonempty
alphabets $X_v$ one has
\begin{equation}\label{transportlegs}
 |F(T;y)-F(T;y')|\le\sum_v d(y_v,y'_v)\log |X_v|.
\end{equation}
\end{lemma}
\begin{proof}
Adjoin a midpoint for every old pair $x,y$, sending the new
point to $x$ and $y$ with equal weights in the two maps of
Proposition~\ref{adjoin}. Its distances to $x,y$ are at most
$d(x,y)/2$, hence both equal that number. For an old $q$,
\[
 d(q,m_{xy})\le\frac{d(q,x)+d(q,y)}2 .
\]
Repeat on the enlarged space and take the union, with valuations
well defined since every tensor uses finitely many positions.
On the dyadic subdivisions of a given segment the distances
are exact by the triangle inequality between its endpoints.
Iteration of the midpoint inequalities bounds the distance
to each position present at the start by the linear
interpolation of the two endpoint distances. Convexity
on every subinterval will follow after we prove uniqueness
of geodesics and joint convexity for pairs.

To prove \eqref{transportlegs}, attach at each leg a
pair tensor with alphabet $X_v$ joining the two positions.
At the first position contract the given leg and the corresponding
end of the pair with the Kronecker delta. This leaves the
original tensor at the new positions.

Apply monotonicity and
additivity, then interchange the two assignments. Thus positions at
zero distance can be identified. For a tensor on the
completion, approximate each distinct position by a single
Cauchy sequence, using it at every occurrence of that
position. By \eqref{transportlegs} the values converge
independently of the sequences. For each valuation rule
make these choices simultaneously on its finite set of
positions.

All prescribed coincidences and groupings then
hold at every stage, and the rule passes to the limit. The dyadics on each segment
give an isometric interval. This construction works for every original pair. To have segments
between all completion points one may repeat the construction
of the preceding paragraphs, adding the completed intervals
after each stage and taking a countable union. Every pair
then occurs together at a finite stage.
\end{proof}\endgroup

\subsection{Extension with ordinary restrictions alone}
\sectionopening{For the indexed extensions of Section~\ref{conext} we
will need Lemma~\ref{segmentextension} under the ordinary
restriction order alone.}

\begin{lemma}\label{ordinaryextension}
Suppose the valuation rules of Section~\ref{ambient} are imposed
without the comparison for $\preceq_{\rm a}$. Then
Proposition~\ref{adjoin} and the segment construction hold
for these rules as well.
\end{lemma}
\begin{proof}
Use rational tensors throughout. For \eqref{oldbound} suppose
$\widehat B\preceq\sum_i U_i$ by an exact rational restriction.
At power $L$ assign each word to its exact count vector
$b=(b_1,\ldots,b_h)$.

The number of words of type $b$ is
at most $\Lambda^L/\prod_i u(U_i)^{b_i}\le N_b$ when the
type occurs. Thus one copy of $D$ in \eqref{oldcompare}
suffices. In its $b$ sector use one diagonal letter per word.
In $C_b$ permute the required factors into word order and
select one nonzero entry $a_i$ in each remaining factor $U_i$.

Group the restriction matrices over $r_{\omega_b}$ as before.
Multiply the matrix at one old position by $(\prod_i a_i)^{-1}$
on these columns. This is permitted over $\Q$, and all
positions see the sector and its diagonal letter. We have
proved $B^L\preceq D$. Applying the sector bound and letting
$L$ increase gives \eqref{oldbound}.

In \eqref{extendedcost} now use $\preceq$ throughout. For
the common denominator step, if $X\preceq Y$ and
$X'\preceq Y'$ with the same output dimensions, juxtapose
the two matrices at each leg to get
$X+X'\preceq Y\oplus Y'$. This gives subadditivity.
The unit, product and old tensor identities follow as
before, since exact restrictions compose and tensor.
The compact fixed point argument and subdivision therefore
apply with just the ordinary rules.
\end{proof}

In particular the uniqueness argument using \eqref{fork}
below applies also to a position set obtained by retaining
only the ordinary external tensors of an indexed extension.
This use of the lemma preserves the values at all existing
positions, including the points of any existing segment.
\section{Tensor inequalities for the metric}\label{curvature}
\sectionopening{Write $ab=d(a,b)$, take logarithms of sizes
to base two and divide tensor values by $\log 2$. We prove uniqueness of geodesics using \eqref{fork}
and derive the parallelogram law from the eight-point estimate
of Proposition~\ref{eight}.}

\subsection{Tensor bounds and the symmetric power identity}
\sectionopening{In this subsection, we use tensor rank bounds and symmetric powers to derive the distance inequality \eqref{fork}.}

Take \(A,B,R\) positive integers in the following rank bound.

A four-index tensor with positions $a,b,c,e$ and alphabet sizes
$A,B,A,B$ can be regarded as a matrix with first indices at $a,b$
and columns at $c,e$. If its rank is at most $R\ge1$, its
normalized value is at most
\begin{equation}\label{rankpath}
 (\log_2 A)(ap+cp')+(\log_2 B)(bp+ep')+(\log_2 R)pp'
\end{equation}
for any two positions $p,p'$. Factor the matrix through $R$
indices. Place the two factors at $p,p'$ by contracting
a pair tensor of size $R$ between them with the four
external pair tensors of sizes $A,B,A,B$.

The two auxiliary
outputs are scalars. Contraction and grouping give the bound.
One can equally use the matrix with first indices at $a,e$ and columns
at $c,b$ with a different rank and different positions. For a sum
of $k$ tensors the value is bounded by their maximum plus
$O(\log(2k))$ by the addition rule. The constant depends only
on the finite list of external positions.

\proofstep{The identity from symmetric powers}
Take $m\ge1$, $0\le v\le m$ integral, $B=2^m$, $h=2^{m-v}$,
and $A_j=\binom{B+j-1}{j}$. For multisets $x,z$ of size $h$
on $B$ letters and letters $y,w$, let $n_y(t)$ count occurrences
of $y$ in $t$. We use the identity
\begin{align*}
 1_{x=z}1_{y=w}
 &=\sum_{|t|=h+1}1_{x+y=t}\, n_y(t)\,1_{t=z+w}\\
 &\quad-\sum_{|t|=h-1}1_{x=t+w}\,1_{t+y=z}\, n_y(z).
\end{align*}
Here $+$ on multisets adjoins a letter.

For $y\ne w$ the
terms cancel by removing $w$ from $x$ when possible. For
$y=w$ the difference is $n_y(x+y)-n_y(x)=1$ if $x=z$.
The two sums have the two ranks at most $A_{h+1},A_{h-1}$
in the respective arrangements. Moreover
\[
 A_{h+1}/A_h=(B+h)/(h+1)\le2^{v+1},\qquad
 A_{h-1}/A_h=h/(B+h-1)\le2^{-v}.
\]
Use \eqref{rankpath} with $p=b,p'=b'$ for the first sum and
$p=e,p'=e'$ for the second. The left side is a product of
pairs. With $l=\log_2 A_h$ this gives
\begin{align*}
 l\,ac+m\,be\le O(1)+\max\big\{&
 l(ab+bb'+b'c)+m\,b'e+(v+1)bb',\\
 &l(ae+ee'+e'c)+m\,be'-v\,ee'\big\}.
\end{align*}

If both paths from $a$ to $c$ have length $ac$ and
$bb'=ee'=r>0$, interchange the paths to have $b'e\le be'$.
Then $0\le be'-b'e\le2r$ by the triangle inequality.
Take $v=\lfloor m(be'-b'e)/(2r)\rfloor$, cancel $l\,ac$,
divide by $m$ and let $m\to\infty$. Thus
\begin{equation}\label{fork}
          2d(b,e)\le d(b',e)+d(b,e').
\end{equation}
The case $r=0$ is automatic.

In particular two geodesics between the same endpoints agree
at equal parameters. To see this, start at two points $b,e$
at the same distance $D$ from the end. Divide the remaining
length on each path into $N$ equal steps. Until one path
reaches the end choose independently with probability $1/2$
which path to advance. By \eqref{fork} the expected distance
at the stopping time $\tau\le2N$ is at least $d(b,e)$.
At that time the distance equals $D|S_\tau|/N$ where $S_j$
is the difference of the two counts. Optional stopping
for the martingale $S_j^2-j$ and its negative
\cite[Theorem~4.4.1]{durrett} gives $\mathbb E S_\tau^2=\mathbb E\tau$.
Thus
\[
 d(b,e)\le\frac DN\mathbb E|S_\tau|
 \le\frac DN\sqrt{\mathbb E\tau}
 \le D\sqrt{2/N}\longrightarrow0.
\]

\subsection{Convexity of the tensor values}
\sectionopening{Uniqueness identifies the positions produced by
Proposition~\ref{adjoin} with the points on the given geodesics.}

\additionalresult
\begin{lemma}[Joint convexity]\label{geodesicconvexity}
If $y_v(t)$ traverse geodesics at constant speeds, then
\begin{equation}\label{jointconv}
 F(T;y(t))\le(1-t)F(T;y(0))+tF(T;y(1)),\qquad0\le t\le1.
\end{equation}
\end{lemma}
\begin{proof}
Adjoin one position per leg by Proposition~\ref{adjoin} using
the two endpoint maps with weights $1-t,t$. Each new
position is at the required distances from both endpoints by
the triangle inequality. It agrees with $y_v(t)$ by uniqueness
in the geodesic extension of Lemma~\ref{segmentextension}.
Indeed the two segments from the
endpoints to the new position concatenate to a geodesic
since their lengths add to the endpoint distance. The
original geodesic remains isometric in the extension.
Now use \eqref{transportlegs} to identify positions at
distance zero.

This proves \eqref{jointconv},
including convexity of distance between geodesics for a pair
tensor.
\end{proof}\endgroup

\subsection{Simultaneous rank bounds for two matrix presentations}\label{twoflatten}
\sectionopening{In this subsection, we decompose the tensor of two equality tests so that each summand satisfies both rank bounds of Lemma~\ref{simulrank}.}

For a finite sequence of nonnegative integers $a=(a_r)_{0\le r<n}$
put $|a|=\sum_r a_r$, $\omega(a)=\sum_r(2r+1)a_r$. Let
\[
 \mathcal A(n,m,l)=\{a:\omega(a)=m,\ |a|=l\},\qquad
 \mathcal X=\mathcal A(n,m,l)^2,\qquad
 \mathcal Y=\mathcal A(n',m',l')^2 .
\]
Write $R(j)$ for the number of pairs of finitely supported
sequences with combined weight at most $j$. Put $D=4(m+m')$.

\begin{lemma}\label{simulrank}
The tensor $1_{x=z}1_{y=w}$ on
$\mathcal X\times\mathcal Y\times\mathcal X\times\mathcal Y$
is a sum of $D+1$ tensors $\Psi_j$, $0\le j\le D$, with
\begin{align*}
 \operatorname{rank}_{xy\mid zw}\Psi_j&\le(j+1)R(j),\\
 \operatorname{rank}_{xw\mid zy}\Psi_j&\le(D-j+1)R(D-j).
\end{align*}
\end{lemma}
\begin{proof}
Use an indeterminate $t$. Define polynomials $H_{rb}$ by
\[
 \sum_{b\ge0}H_{rb}z^b=\frac{(1+z)^r}{(1+t^2z)^{r+1}} .
\]
They have degree at most $2b$ in $t$. The key identity in
formal power series is
\begin{equation}\label{horth}
 (1-t^2)\sum_{r\ge0} H_{ra}t^{2r+1}H_{rb}
                         =1_{a=b}t^{2a+1}.
\end{equation}
Indeed the generating function in $z,z'$ for the left side is
\[
 \frac{t(1-t^2)}
 {(1+t^2z)(1+t^2z')-t^2(1+z)(1+z')}
                    =\frac{t}{1-t^2zz'} .
\]
Thus \eqref{horth} holds modulo every power of $t$.

Take two species of indices $A_a$ for $0\le a<n$ and
$B_b$ for $0\le b<n'$. Define the matrix $P$ by
\[
 \begin{array}{ll}
 P_{A_a,A_c}=1_{a=c}t^{2a+1},&
 P_{A_a,B_b}=t^{2a+1}H_{ab},\\
 P_{B_b,A_a}=(1-t^2)H_{ab}t^{2a+1},&
 P_{B_b,B_c}=1_{b=c}t^{2b+1}.
 \end{array}
\]
Assign output and column degrees
\[
 (u_{A_a},v_{A_a})=(2a+1,2a+1),\qquad (u_{B_b},v_{B_b})=(2b+2,2b).
\]
Each entry has degree
$\le u_i+v_k$. Write $P^*_{ik}(t)=t^{u_i+v_k}P_{ik}(1/t)$.
Make two copies of the index set, numbered $0,1$. Between
different copies take the entries $P$ and within each copy
take $P^*$ on unlike species and zero on like species.
Call the resulting matrix $M$. Interchanging the two copies
on species $B$ only, in both index sets, reverses every
entry in its assigned degree. Indeed the like-species
diagonal entries of $P$ equal their own reversals.

For $x=(x_0,x_1)$ and likewise $y,z,w$, prescribe output and
column multiplicities in species order $(A,B)$ as follows:
\[
 \begin{array}{c|cc}
      &\text{output }I&\text{column }J\\\hline
 0 &(x_0,y_0)&(x_1,y_1)\\
 1 &(z_1,w_1)&(z_0,w_0).
 \end{array}
\]
Set
\[
     \Psi(t)=[Z^J]\prod_i\left(\sum_k M_{ik}(t)Z_k\right)^{I_i}.
\]
Each monomial has total assigned degree
$\sum u_i I_i+\sum v_k J_k=D$, since $I$ and $J$ have the same total
multiplicity on species $B$. Thus the actual degree is at most $D$,
and interchanging $y,w$ with their two components reversed
gives the reversal in degree $D$. At $t=1$ all entries from
$B$ to $A$ vanish. Equality of the total $B$ counts excludes
any use of $A$ to $B$ as well. What remains is the permutation
exchanging the copies. Its coefficient is $1_{x=z}1_{y=w}$.
Consequently the coefficients $\Psi_j=[t^j]\Psi(t)$ sum
to the required tensor.

It remains to bound the first rank, since reversal with a
permutation of components then gives the second. By
\eqref{horth} each cross-copy block factors as
\[
 P_{ik}=\sum_{r\ge0} L_{ir} t^{2r+1} U_{rk},\qquad
 L_{A_a,r}=U_{r,A_a}=1_{a=r},\quad
 L_{B_b,r}=(1-t^2)H_{rb},\quad U_{r,B_b}=H_{rb}.
\]
Modulo $t^{j+1}$ only finitely many terms matter. To expand
the product of the linear forms belonging to copy zero,
use the local variables
$Z_0$ and temporary variables $V_r$ for the forms
$\sum_k U_{rk}(Z_1)_k$ in the other copy. A monomial $V^a$
contributes the factor $t^{\omega(a)}$. Do the same in copy
one with exponents $b$.

For fixed $a,b$, substitute the forms
back. The coefficient of $Z^J$, after the indicated powers
of $t$ are removed, is a product of two polynomials, one
depending on $x,y$ and the other on $z,w$. Indeed on side
zero one multiplies its local coefficient of $V^a$ by the
forms with exponents $b$ from side one, then extracts its
prescribed column exponents. The other side uses $a,b$ in
reverse order. To obtain $[t^j]$ we need
$\omega(a)+\omega(b)\le j$ and at most $j+1$ ways to
split the remaining degree. Each choice contributes rank
at most one.
\end{proof}
\proofstep{The two factors at each degree}
We give the coefficient formula, including the multiplicities.

Write $\bar x=(x_1,x_0)$ and likewise for the other
double indices. In one copy write $C$ for the within-copy
block, $C_i(Z)=\sum_k C_{ik}Z_k$ and
$U_r(Z)=\sum_k U_{rk}Z_k$. For two finitely supported
sequences $\alpha,\beta$ of nonnegative integers put
\[
 P_{xy}^{\alpha,\beta}
  =[V^\alpha Z^{(x_1,y_1)}]
    \prod_i\left(C_i(Z)+\sum_{r\ge0}L_{ir}V_r\right)^{(x_0,y_0)_i}
    \prod_r U_r(Z)^{\beta_r}.
\]
In extracting the coefficient, omit all $V_r$ outside
the support of $\alpha$.

The polynomial is even in $t$,
since all $L,U$ are even and every nonzero within-copy
entry reverses an odd polynomial in odd assigned degree.
Ordinary degree in $Z$ forces
$|\alpha|=|\beta|$, since each copy has $l+l'$ output coordinates
and as many columns counted with multiplicity. Then
\[
 \Psi(t)=\sum_{|\alpha|=|\beta|}
 t^{\omega(\alpha)+\omega(\beta)}
 P_{xy}^{\alpha,\beta}(t)
 P_{\bar z\,\bar w}^{\beta,\alpha}(t)
\]
as a formal power series. Indeed in the first copy
substitute $V_r=t^{2r+1}U_r(Z_1)$, using the column
variables of the second copy, and conversely in the
second. Multinomial coefficients occur in the extraction
of $V^\alpha,V^\beta$ and require no further factorials.
Every fixed degree uses only finitely many indices.

In particular $\Psi_j=0$ for odd $j$. For even $j$ the
first rank is at most
\[
 \sum_{\substack{|\alpha|=|\beta|,\ \Omega\le j\\
              \Omega=\omega(\alpha)+\omega(\beta)}}
                   \left(1+\frac{j-\Omega}2\right).
\]
In this sum one may also require $|\alpha|\le l+l'$.
The same bound with $D-j$ holds for the second rank,
since the reversal is explicitly
$\Psi_j(x,y,z,w)=\Psi_{D-j}(x,\bar w,z,\bar y)$.
The displayed factorizations have integral coefficients,
so these bounds even hold after reduction in any
characteristic.

\subsection{Counting multiplicities and taking the limit}
\sectionopening{In this subsection, we count the multiplicities in Lemma~\ref{simulrank} and apply \eqref{rankpath} to obtain the eight-point inequality \eqref{eightpoint}.}

Put
\[
 \kappa=\sup_{\substack{n,l\ge0,\ m\ge1\\
                    \mathcal A(n,m,l)\ne\varnothing}}
          \frac{\log_2|\mathcal A(n,m,l)|}{\sqrt m}.
\]
The two partitions \(1+5=3+3\) give \(\kappa>0\).
For \(\epsilon>0\), using the natural logarithm,
\[
 \ln\prod_{r\ge0}(1-\e^{-\epsilon(2r+1)})^{-1}
 =\sum_{k\ge1}\frac1{2k\sinh(\epsilon k)}
 \le\epsilon^{-1}\sum_{k\ge1}k^{-2}.
\]
With \(\epsilon=m^{-1/2}\) the coefficient bound gives
\(\log_2|\mathcal A(n,m,l)|
 \le(1+\sum_{k\ge1}k^{-2})\sqrt m/\ln2\). Also
\[
 R(j)\le(j+1)^4 2^{\kappa\sqrt{2j}},
\]
by summing over the two weights and lengths and using
$\sqrt{m_1}+\sqrt{m_2}\le\sqrt{2j}$ when $m_1+m_2\le j$.
Zero weight contributes one sequence. Truncation at $n=j+1$
suffices for these counts.

If $\kappa'<\kappa$ is positive, choose one triple $(n,m,l)$
attaining a ratio larger than $\kappa'$. For every integer
$k\ge1$ we have
\begin{equation}\label{dilatecounts}
 |\mathcal A(nk,k^2m,kl)|\ge|\mathcal A(n,m,l)|^k .
\end{equation}
Indeed interlace $k$ sequences by assigning sequence $i$ to
indices $kr+i$, $0\le i<k$. The contribution of sequence $i$
to the weight is $km+(2i+1-k)l$. This proves the claim with
the same $m$ for all $k$.

\begin{proposition}\label{eight}
For all eight positions $a,b,c,e,p,p',q,q'$ and $x,y\ge0$,
\begin{align}
 2(x\,ac+y\,be)
 &\le x(ap+cp'+aq+cq')+y(bp+ep'+eq+bq')\notag\\
 &\quad+x^2+y^2+\tfrac12\big((pp')^2+(qq')^2\big).
 \label{eightpoint}
\end{align}
\end{proposition}
\begin{proof}
First take positive integers $x,y$. Use \eqref{dilatecounts}
with $k=tx,ty$, $t$ a large positive integer, for the two
alphabets of Lemma~\ref{simulrank}. Put $h=t\sqrt m$.
Their logarithms to base two lie between $2\kappa'h x$
and $2\kappa h x$, respectively between $2\kappa'h y$
and $2\kappa h y$.

Here $D=4h^2(x^2+y^2)$.
For each nonzero $\Psi_j$ apply \eqref{rankpath} twice
and add, using the second arrangement at $q,q'$. The
contribution from the ranks is at most
\begin{align*}
 &\kappa\big(\sqrt{2j}\,pp'+\sqrt{2(D-j)}\,qq'\big)
                      +O(\log(D+2))\\
 &\hspace{8mm}\le
  2\kappa h\sqrt{2(x^2+y^2)((pp')^2+(qq')^2)}
                      +O(\log(D+2)).
\end{align*}
Taking the maximum and adding $O(\log(D+2))$ bounds twice
the normalized value of the entire sum.

The latter doubled
value is at least $4\kappa'h(x\,ac+y\,be)$ by the pair
formula. Divide by $2\kappa h$, let $t\to\infty$ and then
$\kappa'\uparrow\kappa$. This proves the inequality with
the last line of \eqref{eightpoint} replaced by the square
root above. This stronger inequality is homogeneous in $x,y$,
so it extends first to rationals and then to nonnegative reals.
Use $2uv\le u^2+v^2$ to conclude.
\end{proof}

\subsection{The parallelogram law for the induced seminorm}
\sectionopening{We apply \eqref{eightpoint} to two pairs of distant
points chosen by the finite difference estimate \eqref{farpoint}.}

\additionalresult
\begin{lemma}\label{eightparallelogram}
Let $N$ be a seminorm for which $d(u,v)=N(u-v)$ satisfies
\eqref{eightpoint}. Then
\[
 N(s+\delta)^2+N(s-\delta)^2=2N(s)^2+2N(\delta)^2 .
\]
\end{lemma}
\begin{proof}
For vectors $s,\delta$ and $k\ge1$ an
integer we can find $z$ with
\begin{equation}\label{farpoint}
 N(z+\delta)+N(z-\delta)+2N(s)\le 2N(z+s)+6N(\delta)/k.
\end{equation}
Indeed among $z_j=k^2s+j\delta$, $1\le j\le k$, one
second difference of $N(z_j)$ is at most $2N(\delta)/k$
by telescoping the first differences, whose absolute values
are at most $N(\delta)$. At that $z=z_j$,
\[
 N(z+s)\ge(1+k^{-2})N(z)-jk^{-2}N(\delta)
           \ge N(z)+N(s)-2N(\delta)/k.
\]
This proves \eqref{farpoint}. Take also $w$ from the
interchanged pair $\delta,s$. In \eqref{eightpoint} use
\begin{align*}
 a=-c=z+s,\qquad b=-e=w+\delta,\qquad
 p=-p'=s+\delta,\qquad q=-q'=s-\delta,\\
 x=2N(s),\qquad y=2N(\delta).
\end{align*}
The first bracket on the right is
$2N(z-\delta)+2N(z+\delta)$, the second
$2N(w-s)+2N(w+s)$. After \eqref{farpoint} and $k\to\infty$
we obtain
\[
       2N(s)^2+2N(\delta)^2
                           \le N(s+\delta)^2+N(s-\delta)^2.
\]
Substitute $(s+\delta,s-\delta)$ for $(s,\delta)$ and use
$N(2s)=2N(s)$, $N(2\delta)=2N(\delta)$ for the reverse inequality.
\end{proof}\endgroup

\section{From the metric to the plane}\label{flatplane}
\sectionopening{At an interior point of a segment we rescale the metric
and the tensor values by the same factor. Lemma~\ref{eightparallelogram}
determines the limiting seminorm. The gap in \eqref{strictfour}~(\S\ref{ambient})
ensures that this seminorm has rank two.}

\subsection{A rescaled quadrant}
\sectionopening{Lemma~\ref{geodesicconvexity} controls the distances
between the segments from $\gamma(\epsilon s)$ to a fixed $z$
as $\epsilon\downarrow0$.}

Let $\gamma$ be a unit speed segment defined in a neighborhood
of zero, and let $z$ be any point. Put $L(s)=d(\gamma(s),z)$
and $l=L(0)$. Work in a geodesic extension constructed above.
Use $[a,b]_r$ for the point at fraction $r$ of a segment,
temporarily unrelated to the observation notation. For $s,t\ge0$
consider
\[
           P_\epsilon(s,t)=[\gamma(\epsilon s),z]_{\epsilon t}.
\]
Only sufficiently small $\epsilon>0$ for each argument is required.
Rescale distances and values by $1/\epsilon$ and pass to a common
limit as $\epsilon\downarrow0$. More precisely, take a nonprincipal
ultrafilter on $\epsilon=1/n$ and use all sequences of points
at distance $O(\epsilon)$ from $\gamma(0)$. In the pointed
metric ultralimit~\cite[Definition~2.3 of the preprint]{bds},
$(x_n)$ and $(y_n)$ represent the same point precisely when
$\lim_{\omega} n\,d(x_n,y_n)=0$, where $\omega$ is this ultrafilter.

The rescaled values
of any fixed tensor with prescribed positions are bounded by \eqref{transportlegs}
with every position moved to $\gamma(0)$. Taking the ultralimit
preserves the valuation rules for the chosen order. For each fixed
comparison the value inequality holds at every coordinate after
rescaling, hence also in the limit. The pair formula identifies
the metric with the limit of the rescaled distances.
In particular the set of sequences is closed under
termwise interpolation, since for $o=\gamma(0)$
\[
 d(o,[x_\epsilon,y_\epsilon]_r)
 \le(1-r)d(o,x_\epsilon)+r d(o,y_\epsilon)=O(\epsilon).
\]
By \eqref{transportlegs} changing representatives at
rescaled distance tending to zero along the ultrafilter
does not change any value. By \eqref{jointconv} it does
not change the class of any interpolated point either.
Termwise segments therefore give segments on the
quotient, unique by \eqref{fork}. Distance
between segments is convex by \eqref{jointconv}.

Write $P(s,t)$ for the point represented by $P_\epsilon(s,t)$.
Horizontal distances are $\le|s-s'|$ by \eqref{jointconv},
with equality on $t=0$. Vertical distances are $l|t-t'|$ by
the exact parameterization. We claim that $P$ carries affine
segments in the quadrant to constant speed segments.

Let $(s,t)=(1-r)(s_0,t_0)+r(s_1,t_1)$, $0\le r\le1$,
and let $U_\epsilon$ be the corresponding interpolation
of the two image sequences. Put $B_\epsilon=\gamma(\epsilon s)$.
Convexity of distance gives
\begin{align*}
 d(B_\epsilon,U_\epsilon)&\le
 \epsilon\sum_{i=0}^1 r_i t_i L(\epsilon s_i)
                         =\epsilon tl+o(\epsilon),\\
 d(U_\epsilon,z)&\le
 \sum_{i=0}^1r_i(1-\epsilon t_i)L(\epsilon s_i)
                    =L(\epsilon s)-\epsilon tl+o(\epsilon),
 \qquad (r_0,r_1)=(1-r,r).
\end{align*}
For the second equality $L$ is convex and $1$-Lipschitz,
so $L(\epsilon s_i)=l+\epsilon s_iL'_+(0)+o(\epsilon)$
for fixed $s_i\ge0$. This is why one quadrant suffices.
The triangle inequality forces equality to first order in
both estimates.

Set $U_\epsilon^+=[U_\epsilon,z]_{\epsilon t}$.
In the limit $U$ is a midpoint from $B$ to $U^+$.
Indeed both successive distances after rescaling tend to
$tl$, and the distance from $B_\epsilon$ to $U_\epsilon^+$
is at least $L(\epsilon s)-d(U_\epsilon^+,z)
=2\epsilon tl+o(\epsilon)$. The same midpoint assertion
holds for $V_\epsilon=P_\epsilon(s,t)$ and its advance
$V_\epsilon^+$. Thus
\[
 d(U,V)\le\tfrac12 d(U^+,V^+)\le\tfrac12 d(U,V)
\]
by \eqref{jointconv}, first in the limit and then before
passage to the limit. This proves the claim also for $tl=0$.

\subsection{Translation invariance and a comparison inequality}
\sectionopening{In this subsection, we prove translation invariance in the interior of the quadrant and use \eqref{eightpoint}~(\S\ref{curvature}) to obtain the quadratic form \eqref{planarnorm}.}

For an interior point $x$ of the quadrant and $v\in\R^2$,
let $N_x(v)$ be the speed of $P(x+hv)$ in the parameter $h$
near zero. For another interior point $y$ write
$y=(1-r)x+rw$ with $0<r<1$ and $w$ in the quadrant, by
taking $r$ near one. Compare the two segments from $x,x+hv$
to $w$. Then
\[
 (1-r)|h|N_y(v)\le(1-r)|h|N_x(v).
\]
Interchanging $x,y$ shows the speed is independent of $x$.

It is a seminorm $N(v)$ by homogeneity of speed and the triangle
inequality applied to two small successive increments. Hence
$d(P(x),P(y))=N(x-y)$ throughout the closed quadrant by
continuity. Any finite configuration in the plane can be
translated into this quadrant. Therefore \eqref{eightpoint}
holds for $N$ on the whole plane. Lemma~\ref{eightparallelogram}
and real polarization give
\begin{equation}\label{planarnorm}
         N(a,b)^2=a^2+2\lambda ab+l^2b^2,\qquad |\lambda|\le l .
\end{equation}
Here $N(1,0)=1$ and $N(0,1)=l$.

For $a\ge-1$ with $a$ in the interior of the original parameter
interval, compare the segments from $\gamma(\epsilon)$ to
$\gamma(\epsilon+a)$ and to $z$ at fraction $\epsilon$.
Their distance is at most $\epsilon L(\epsilon+a)$. The
first point is $\gamma(\epsilon(1+a))$. Passing to the limit
gives
\begin{equation}\label{planarcontact}
              a^2-2\lambda a+l^2=N(a,-1)^2\le L(a)^2 .
\end{equation}
In particular $L(a)^2-a^2$ has a local affine support at zero.

The same holds at every interior point after recentering.
A continuous function with such supports is convex. Indeed,
on a compact subinterval subtract its chord and add
$\epsilon(t-t_0)(t-t_1)$, where $t_0,t_1$ are the endpoints
and $\epsilon>0$. At any interior point the average of two
nearby symmetric values is strictly larger than the central
value. Thus the maximum is at an endpoint. Let $\epsilon$
decrease to zero.

This gives
\begin{equation}\label{labelcat}
 d([a,b]_r,z)^2\le(1-r)d(a,z)^2+r d(b,z)^2-r(1-r)d(a,b)^2,
\end{equation}
the curvature inequality for the metric on positions.
\subsection{A homogeneous planar valuation}
\sectionopening{In this subsection, we use \eqref{planarcontact} to
construct a planar valuation from a given four-point gap.
Theorem~\ref{allcross} uses Proposition~\ref{gapplanarvaluation}
for the cubic order. Corollary~\ref{compactplanes} concerns
only the unrestricted order.}

\additionalresult
\begin{proposition}[A planar valuation from the four-point gap]\label{gapplanarvaluation}
Fix either the cubic or the unrestricted order as in
Section~\ref{segments}. Suppose a valuation admissible for
this order has four positions with
\[
 d(0,2)+d(1,3)>
 \max\{d(0,1)+d(2,3),d(0,3)+d(1,2)\}.
\]
Then a valuation $F_{\rm pl}$ admissible for the same order
on $\R^2$ has Euclidean pair distances and satisfies
\[
 F_{\rm pl}(T;c+\lambda y)=\lambda F_{\rm pl}(T;y)
       \qquad(c\in\R^2,\ \lambda\ge0).
\]
\end{proposition}
\begin{proof}
Use Lemma~\ref{segmentextension} and take $t,z,l,\delta$
from Proposition~\ref{gapcentre}.
Recenter the segment at $t$, put $u=D-t$ and use
$L(s)=f_z(t+s)$ on $[-t,u]$. The support
\eqref{planarcontact} for $L(s)^2-s^2$ holds on
this whole interval. Indeed this function is convex
by \eqref{labelcat}, so a local affine support extends
to the endpoints by the chord inequality.

We claim the altitude in \eqref{planarnorm} satisfies
\[
 H=\sqrt{l^2-\lambda^2}\ \ge\
       \frac{\delta(D-\delta)}{D-2\delta}>0,
            \qquad 2\delta<D .
\]
In fact the two endpoints give
\[
 \begin{aligned}
 t^2+2\lambda t+l^2&\le L(-t)^2\le(t+l-\delta)^2,\\
 u^2-2\lambda u+l^2&\le L(u)^2\le(u+l-\delta)^2 .
 \end{aligned}
\]
Put $c_0=\delta(2l-\delta)/2>0$. Thus
\[
 l-\lambda\ge\delta+c_0/t,\qquad l+\lambda\ge\delta+c_0/u.
\]
Since \(t+u=D\) and \(tu\le D^2/4\),
\[
 H^2\ge\delta^2+\frac{\delta D c_0+c_0^2}{tu}
       \ge\left(\delta+\frac{2c_0}{D}\right)^2.
\]
Using \(l\ge H\) gives
\[
 (D-2\delta)H\ge\delta(D-\delta)>0
\]
because \(0<\delta\le D/2\). Thus \(D>2\delta\)
and the asserted altitude bound follows.
The bound is sharp already in the Euclidean plane.
Take $a,b=(\mp D/2,0)$ and $p,q=(0,\pm H)$,
where $H>0$. Then $t=D/2$, $\lambda=0$ and
$\delta=D/2+H-\sqrt{D^2/4+H^2}$ gives equality.
Thus \eqref{planarnorm} gives an isometric Euclidean quadrant
in oblique coordinates. In particular the interior contains
a Euclidean ball. Use $c$ in this ball and write $V$ for the
valuation on the ball obtained by the isometry. Define
\[
 F_{\rm pl}(T;y)=
        \lim_{h\downarrow0}\frac{V(T;c+h y)}{h},
                 \qquad y_v\in\R^2 .
\]

For any fixed finite set of positions, all of $c+h y_v$
belong to the ball for sufficiently small $h>0$. The
numerator is convex in $h$ by \eqref{jointconv} and
vanishes at zero. Consequently for $0<h\le k$ sufficiently
small and nonempty alphabets,
\[
 0\le\frac{V(T;c+h y)}h
   \le\frac{V(T;c+k y)}k
   \le\sum_v |y_v|\log|X_v|.
\]
Thus the limit exists, with zero assigned to zero tensors.
For each fixed rule choose the same $h$ on all its
positions, divide by $h$ and pass to the limit. In
particular a comparison passes through this construction
for the order with which we started.

We obtain Euclidean pair distances, positive homogeneity in the
positions and convexity on simultaneous segments.

For fixed $T,y$ the function $b\mapsto F_{\rm pl}(T;y+b)$
is convex on every line and bounded by
$\sum_v |y_v|\log|X_v|$ by comparison with the constant position
$b$. Thus it is constant.
\end{proof}\endgroup

\additionalresult
\begin{corollary}[Compactness for the unrestricted order]\label{compactplanes}
Under Input~\ref{crossing} the family of valuations in the
conclusion of Proposition~\ref{gapplanarvaluation} for the
unrestricted order is nonempty and compact for pointwise
convergence. It has a pointwise minimal member.
\end{corollary}
\begin{proof}
Section~\ref{duality} proves Input~\ref{tensordual}. Thus
Proposition~\ref{fourpoints} gives a valuation for the
unrestricted order satisfying \eqref{strictfour}. Applying
Proposition~\ref{gapplanarvaluation} proves nonemptiness.

For the unrestricted order each nonzero tensor gives a
coordinate in the compact interval
$[0,\sum_v|y_v|\log |X_v|]$ by \eqref{transportlegs}.

With zero coordinates fixed, the valuation rules, Euclidean
pair distances, translation invariance and homogeneity are
intersections of closed conditions in this product. Thus
the class is compact for pointwise convergence. In the
following selection arguments we assume its nonemptiness,
as supplied by Input~\ref{crossing} and the implication above.

In particular there is a minimal one for the pointwise order.
For each totally ordered subfamily, the closed sets of elements
below its members have the finite intersection property.
Their intersection gives a lower bound, so Zorn's lemma
gives a minimal member.
\end{proof}\endgroup

\subsection{Selecting the valuation by a single series}
\sectionopening{We refine the choice in Corollary~\ref{compactplanes}
so that a single integral test controls each prescribed
comparison in Proposition~\ref{singletest}.}

Use
numbered finite alphabets and enumerate the nonzero integral
tensors $T_j$ with rational plane coordinates in the closed
unit disk, starting at $j=1$. Include all assignments of positions. For such
a tensor put
\[
 n(T)=\sum_v\log|X_v|,\qquad
 s_j=\lceil1+n(T_j)+\log\|T_j\|_\infty\rceil,\qquad
 w_j=2^{-j}/s_j .
\]

Here $X_v$ are the alphabets, which can be reduced to active
letters. Minimize $\sum_jw_j F(T_j)$ on the compact family
of homogeneous Euclidean planar valuations. This series is
uniformly convergent since $0\le F(T_j)\le n(T_j)$ by
\eqref{transportlegs}. A minimizer is pointwise minimal.
Indeed a strict decrease at one tensor with no increases
would persist at an enumerated test by scaling the positions,
approximating them by rational points and clearing the
coefficient denominators.

\begin{proposition}\label{singletest}
Fix such a minimizer $F$. Given a nonzero rational tensor $T$
on arbitrary plane positions and $\epsilon>0$, one can choose
a nonzero integral disk tensor $Z$, an integer $R\ge1$ and
$0<\delta\le1$, with
\[
 n(Z)+\log\|Z\|_\infty\le R,\qquad
 G(Z)\le F(Z)+R\delta\ \Longrightarrow\
             G(T)>F(T)-\epsilon
\]
for every member $G$ of the family. The choices depend only on
$T,\epsilon$ and the enumeration.
\end{proposition}
\begin{proof}
Choose $M\ge1$ so the positions divided by $M$ belong to the unit
disk.

By \eqref{transportlegs} choose an index $i$ by rational
rounding and clearing denominators with
\[
        |G(T_i)-G(T)/M|<\epsilon/(4M)
\]
uniformly in $G$. Set $\delta=\min(1,w_i\epsilon/(4M))$,
choose $J\ge i$ with $2^{-J}<\delta$ and take
\[
 R=2^J\prod_{j\le J}s_j,\qquad
 Z=\bigotimes_{\substack{j\le J\\j\ne i}}T_j^{\otimes Rw_j}.
\]
Use the unit for an empty product. The exponents are integers.
The union of the position sets is taken before forming the
product, with singleton alphabets at the unused positions.
In particular
\[
 n(Z)+\log\|Z\|_\infty
 \le R\sum_{\substack{j\le J\\j\ne i}}w_j s_j\le R,\qquad
 \sum_{j>J} w_j\bigl(G(T_j)-F(T_j)\bigr)\le2^{-J}.
\]
All these choices are independent of which minimizer was
taken for the fixed series.
Minimality of the series gives
\[
 0\le\sum_j w_j(G(T_j)-F(T_j))
 \le w_i(G(T_i)-F(T_i))+\frac{G(Z)-F(Z)}R+2^{-J}.
\]
Hence $G(T_i)>F(T_i)-2\delta/w_i$. The two rounding errors
give the conclusion.
\end{proof}

\section{One degree for all rational subspaces}\label{degcert}
\sectionopening{We write the degree inequalities of Section~\ref{degrees}
as linear constraints on one function $h$. Lemma~\ref{freecycle}
excludes an inconsistent finite subsystem, and
Proposition~\ref{onedegree} gives a simultaneous solution.}

In this section $S$ runs over finite words in the distinguished
steps, in all finite powers. At each prime fix one pure lift on
these words. Besides preservation of ranks, products and order,
we use, for every integral matrix $T$,
\[
 T(S^\circ)\le (TS)^\circ,\qquad
 (S\cap T^{-1}V)^\circ=S^\circ\cap T^{-1}(V^\circ).
\]
In particular the second equality concerns the closed inverse
image, obtained by imposing the equation at all depths.
For actual images we use \eqref{closedexact}.
For the second rule see the graph argument in the proof of
Proposition~\ref{stackedlift}. Intersect the graph of $T$
with the product of the source and target lifts before
projecting to the source. This construction
precedes the choice of a height.
Write $r(S)=\operatorname{rk}S$ and use $\oplus$ for a product on
disjoint coordinate sets. For integral maps $D,E$ put
\[
 l(D,S)=\sum_p(\log p)\operatorname{length}_p
 \big((DS)^\circ/D(S^\circ)\big)\in[0,\infty].
\]
Here the circles at a summand refer to that prime. Use the same
normalization as in $\mathcal L$. We allow infinity provisionally.
Lengths add on block sums, and for successive maps
\begin{equation}\label{lengchain}
 l(ED,S)\le l(D,S)+l(E,DS).
\end{equation}
Indeed modulo $ED(S^\circ)$ the image of $E((DS)^\circ)$
is a quotient of $(DS)^\circ/D(S^\circ)$. Equality holds if $E$
is injective on $DS$. These rules use the induced lattices on
subspaces. A coordinate permutation has length zero.

\subsection{Elimination with weights}
\sectionopening{In this subsection, we define the functional associated with weighted elimination and derive the rules of Lemma~\ref{elrules} for cuts and integral injections.}

Give each coordinate $i$ weight $a_i\in\R$. Choose a coordinate $i$
and delete it after the integral operations
\[
 D_i x=(x_j-v_{ji}x_i)_{j\ne i},\qquad
 v_{ji}\ne0\ \Longrightarrow\ \log|v_{ji}|\le a_i-a_j .
\]
The next space is $D_iS$ with the remaining weights. Continue to
the empty set. Let $S_i$ be the space immediately before deleting
$i$, and $c_i$ the number of earlier deletions $k$ with
$v_{ik}\ne0$. The value of the functional is
\begin{equation}\label{elscore}
 \sum_i\big\{l(D_i,S_i)+a_i(r(S_i)-r(D_i S_i))-\log(1+c_i)\big\}.
\end{equation}
The count is taken in the successive operations, before multiplying
their matrices. A common increase $t$ in all weights adds $t r(S)$
by telescoping.

\begin{arithinput}[Elimination on steps]\label{elstep}
For $U=\bigoplus_i U_i$ with each $U_i$ a distinguished
one-coordinate step, every such value is at most
\begin{equation}\label{stepcharge}
 C(U,a)=\sum_i\{a_i r(U_i)+b(r(U_i))\}.
\end{equation}
Here a distinguished step means $F_x(b)$ for a finitely
supported partition filtration $x$ and $b\in\R$. In particular
$F_0(1)=0$ and $F_0(0)=\mathbf1$. We use
$b(u)=-u\log u-(1-u)\log(1-u)$ with $0\log0=0$.
\end{arithinput}

Let $D(S)$ be the supremum of these values on $S\oplus U$ with
weights $0,a$, less $C(U,a)$, over all such auxiliary products,
weights and procedures. It is nonnegative by taking no auxiliary
coordinates and zero coefficients. Write $D_a(S)$ for the same supremum with prescribed weights
$a$ on $S$. Translating every weight, including the auxiliary
weights, by $t$ increases the score by $t(r(S)+r(U))$
and the subtracted allowance by $t r(U)$. Hence
\[
        D_{a+t\mathbf1}(S)=D_a(S)+t r(S).
\]
In particular $D_{\alpha\mathbf1}(S)=D(S)+\alpha r(S)$.
Input~\ref{elstep} implies
\begin{equation}\label{stepdiscard}
 D(S\oplus U)\le D(S)+C(U,0),\qquad D(0_{\emptyset})=0 .
\end{equation}
The inequality just treats $U$ as additional auxiliary coordinates.

\begin{lemma}\label{elrules}
Let $P$ keep the first block, $I=PW$ and $K=W\cap\ker P$
in the second block. For injective integral $g$, take $R\ge1$
bounding its absolute entries and put
$d(g)=\sum_j\log(1+\#\{i:g_{ji}\ne0\})$. Then
\begin{align}
 D(W)&\ge D(I)+D(K)+l(P,W),\label{elcut}\\
 D(S)+r(S)\log R+d(g)&\ge D(gS)+l(g,S).\label{elinj}
\end{align}
In particular $D(S\oplus T)\ge D(S)+D(T)$.
\end{lemma}
\begin{proof}
For \eqref{elcut} perform the procedure for $K$ on the second
block first, including its own auxiliary coordinates. Throughout,
the image in the first block is $I$ and the kernel is the
transformed second-block kernel.

Thus the rank drops and counts
are precisely those of the kernel procedure. For a single such
operation $D_i$, write $W'=D_i W$, $K'=D_iK$ and use $P'$
for the new projection. Locally the sequence
\[
 0\longrightarrow K'^\circ/D_i K^\circ
 \longrightarrow W'^\circ/D_i W^\circ
 \longrightarrow P'(W'^\circ)/P(W^\circ)\longrightarrow0
\]
is exact by subtracting a lift from $W^\circ$. To check
this at the level of lengths, apply \eqref{closedexact}
with $A=W'^\circ$, $B=D_iW^\circ$ and $T=P'$.

The identities needed are
\[
 A\cap\ker P'=K'^\circ,\qquad
 B\cap\ker P'=D_iK^\circ,\qquad P'B=P(W^\circ).
\]
The first is the pure inverse image rule. For the
second use $P'D_i=P$ and project to precision $m$
after imposing the equation at $n\ge m$. In fact
\[
 \pi_{nm}\big(B_n\cap\ker P'_n\big)
   =D_{i,m}\pi_{nm}\big((W^\circ)_n\cap\ker P_n\big).
\]
The decreasing limit on the right is $D_{i,m}(K^\circ)_m$
by continuity of the finite image.

This proves the
second equality at every precision, without saturating
$D_iK^\circ$. The third follows from the composite.
The last terms
telescope along the increasing chain from $P(W^\circ)$ to
$I^\circ$. The argument includes the auxiliary blocks by taking
their products with the kernel or image as appropriate. Now perform
the procedure for $I$. Taking both suprema gives \eqref{elcut}.

More generally, if $a,b$ are the weights on the retained
and discarded coordinates, respectively, the same argument gives
\[
 D_{(a,b)}(W)\ge D_a(I)+D_b(K)+l(P,W).
\]
Adjoin both auxiliary products at the outset. On the first
use the identity projection and on the second the zero
projection. Neither changes the projection length.
During the procedure on the discarded coordinates the retained
coordinates undergo no modifications. Since the retained
image is constant, every rank drop is the rank drop of the
corresponding kernel, with the same weight on the deleted
coordinate. The two auxiliary charges add.

For \eqref{elinj} start with $S$ of weight $\log R$ and add a
zero block of weight zero indexed by the output coordinates. Delete the input
coordinates, using $v_{ji}=-g_{ji}$ in the new output coordinates and zero
elsewhere. The composite on $S$ is $g$, so there is no rank
drop and the sum of lengths is at least $l(g,S)$ by
\eqref{lengchain}. Perform any procedure for $gS$ with its
auxiliaries. The $j$th output coordinate has already been modified
$m_j=\#\{i:g_{ji}\ne0\}$ times. Its additional penalty is at most
$\log(1+m_j)$ since $1+c+m_j\le(1+c)(1+m_j)$.

The auxiliary
zero block contributes zero. Use the weight shift and take the
supremum.
\end{proof}
\subsection{Adjoining a fixed summand}
\sectionopening{The estimate \eqref{contextbound} bounds the increase
in the elimination supremum independently of the other summand.}

For the height we use the finite expressions in the steps.
The passage to the rank completion in Section~\ref{ranklift}
concerns the pure lifts. No extension of the height by
continuity is needed for the present comparisons. The
admissible spaces are generated
from steps by products, permutations, integral injections
and the two outputs $I,K$ of a cut.

Indeed an arbitrary integral image is obtained by the
graph injection $x\mapsto(x,Tx)$ and projection, and its kernel
by the other output. Clear denominators for rational maps.
Sums are images of products under addition, intersections are
projections of kernels of subtraction on products, and inverse
images follow by intersecting a graph with a product and projecting.
Equivalently one may impose the ambient equations by adjoining
their values as extra coordinates and cutting at zero.

\additionalresult
\begin{lemma}\label{eliminationincrement}
Under Input~\ref{elstep}, for each admissible $S$ there
exists $B_S<\infty$ such that
\begin{equation}\label{contextbound}
 D(S\oplus T)\le B_S+D(T)\qquad\text{for all }T .
\end{equation}
In particular $0\le D(S^{\oplus n})\le nB_S$ for $n\ge1$.
\end{lemma}
\begin{proof}
Induct on the construction of $S$. For steps use \eqref{stepdiscard}.
Products and permutations are immediate. To see the injection
case without a contribution depending on $T$, begin a procedure for
$S\oplus T$ with weights $\log R,0$, and perform just the
deletions for $g$ in Lemma~\ref{elrules}, leaving $T$ alone.

Write $D_a(V)$ for the same supremum with prescribed weight
vector $a$ on $V$. Then
\[
 D(gS\oplus T)\le D_{(\log R,0)}(S\oplus T)+d(g).
\]
Use the stronger inductive assertion
$D_{(0,a)}(S\oplus T)\le B_S+D_a(T)$ for arbitrary $a$.
The common shift gives
\[
 D_{(\log R,a)}(S\oplus T)
 \le B_S+D_{a-\log R}(T)+(r(S)+r(T))\log R
 =B_S+D_a(T)+r(S)\log R .
\]
The step, product and permutation arguments work unchanged with
$a$.

For a cut, apply \eqref{elcut} with $T$ attached to either
output and its weights retained. The other output contributes
at least zero. This proves the stronger assertion and hence
\eqref{contextbound}. Iterate it from $D(0_{\emptyset})=0$ to obtain
the estimate for $n$ copies.
\end{proof}\endgroup

Lemma~\ref{eliminationincrement} also gives $l(T,S)<\infty$
for integral $T$. Apply
\eqref{elcut} to the graph of $T$ projected to the value
coordinates. Its integral graph lattice identifies with $S^\circ$
because $T$ is integral. Thus we may write $\mathcal L=l$.

\subsection{Combining inequalities on a cycle}
\sectionopening{In this subsection, we combine the improvements from injections and cuts around a cycle to prove Lemma~\ref{degcycle}.}

A single operation consists of $g$ followed by a cut $P$ of
$W=gS$. Write $Y=I\oplus K$, and assign the net contribution
\[
 v=l(g,S)+l(P,W)-r(S)\log R-d(g).
\]
An injection alone uses the full projection. A cut alone uses
$g=1$, $R=1$, so $d(g)=n\log2$ on $n$ coordinates.
Operations can be put in direct sum with net contributions added. Indeed
take positive integral bounds $R_i$, a common multiple $R$,
and replace $g_i$ by $(R/R_i)g_i$.

This preserves the rational
outputs and increases $l(g_i,S_i)$ by
$r(S_i)\log(R/R_i)$ by the scalar index formula. Here
only rational integers are used. Indeed for a pure
$P=(g_i S_i)^\circ$ and $a=R/R_i$ one has
\[
 [P:a g_i S_i^\circ]
 =\operatorname{ord}_p(a)r(S_i)+[P:g_i S_i^\circ].
\]
Insert $aP$, use purity, and cancel $a$ in the second
quotient by Lemma~\ref{closedlength}. Sum with weights
$\log p$. Thus this use of the formula precedes
Proposition~\ref{localscalar} over a number field.
The increase
cancels the change of bound. Permute the output coordinates to collect the
retained coordinates together.

\begin{lemma}[Cycle inequality]\label{degcycle}
Suppose up to a coordinate permutation that
\[
 Y\oplus U=S\oplus T,\qquad U=\bigoplus_j U_j
\]
for steps $U_j$. Then $v\le C(U,0)$. The same holds with a
common extra summand $Z$ on both sides, provided $Z$ is admissible.
\end{lemma}
\begin{proof}
Write $D_n(X)=D(X^{\oplus n})$ and $H=C(U,0)$. Then
\[
 D_n(Y)\ge D_n(S)-nH
\]
by \eqref{stepdiscard} and superadditivity.

For $L\ge2$ we have
\begin{equation}\label{stagger}
 D_{Ln}(W)\ge Ln\,l(P,W)+(L-1)D_n(Y).
\end{equation}
Indeed first cut one group of $n$ copies into kernel and image,
putting all the other copies on the image side. In the next cut
keep the first image with the second kernel on one side and
the second image with all later copies on the other.

This is a
coordinate cut retaining the second image and all later copies,
with the previous image among the discarded coordinates. Repeat.
Each cut contributes $n\,l(P,W)$ and the intermediate outputs are
$L-1$ copies of $I^{\oplus n}\oplus K^{\oplus n}$. The initial
kernel and final image have nonnegative values. This proves
\eqref{stagger} without assuming additivity of $D$.

Applying \eqref{elinj} to all $Ln$ copies and dividing gives
\[
 \frac{D_{Ln}(S)}{Ln}\ge
 \left(1-\frac1L\right)\frac{D_n(S)}n+v-H+\frac HL .
\]
Taking the supremum over positive $n$ on the right and using
the same finite supremum $B$ as an upper bound on the left yields
$v-H\le (B-H)/L$. Let $L\to\infty$.

If $Y\oplus U\oplus Z=S\oplus T\oplus Z$, reuse the same $Z$
to get the equality for $m$ copies with just one $Z$ on each side,
by induction. Append the identity operation on $Z$ once, with
fixed net contribution $v_Z$. The case already proved gives
$mv+v_Z\le mH$ for every $m$.
\end{proof}
\subsection{Coordinate cuts with zero contribution}
\sectionopening{In this subsection, we use \eqref{contextbound} to remove the contribution of the identity map in Lemma~\ref{degcycle} for operations consisting only of a coordinate cut.}

The contribution $n\log2$ for an identity in the cycle argument
can be removed. The issue is that rescaling all the maps
to the same entry bound inserts a scalar multiplication
also on the coordinates to be left untouched.

\begin{lemma}\label{freecycle}
Lemma~\ref{degcycle} holds for a sum of operations with
net contribution $l(P,W)$ for each operation consisting solely of
a coordinate cut. In particular an identity operation
may be assigned net contribution zero. We may also use arbitrary
integral images $S\mapsto gS$, with net contribution
\[
       l(g,S)-r(gS)\log R-d(g)
\]
for any positive integer $R$ bounding the absolute entries.
\end{lemma}
\begin{proof}
Combine the integral image operations by the common
multiple argument preceding Lemma~\ref{degcycle}.
Indeed replacing $g_i$ by $b g_i$ for a positive integer
$b$ increases the length by $r(g_i S_i)\log b$,
independently of the kernel. Leave the blocks undergoing
only a cut unchanged.

Thus write
\[
 S=S_1\oplus S_0,\qquad W=gS_1\oplus S_0,\qquad
 Y=PW\oplus(W\cap\ker P),
\]
allowing empty blocks. The second block passes unchanged
to the cut. For $a=\log R$, or $a=0$ in the absence
of image operations, the desired net contribution is
\[
 v=v_1+v_2,\quad
 v_1=l(g,S_1)-a\,r(gS_1)-d(g),\qquad v_2=l(P,W).
\]

For a list of spaces $X_j$ each with constant weight
$w_j$, use the normalized supremum
\[
 \mathcal D((X_j,w_j)_j)
    =D_{(w_j)_j}\left(\bigoplus_jX_j\right)
                    -\sum_j w_j r(X_j)
\]
with weights repeated throughout each block. Adding
$(X,w)$ to any list increases $\mathcal D$ by a number
in $[0,B_X]$, independently of $w$. For the lower
bound use separate procedures, and for the upper bound
subtract $w$ from every weight and apply the strengthened
form of \eqref{contextbound}. The normalization cancels
the common translation. For a product $U$ of steps use
$C(U,0)$ as the upper bound.

Fix an integer $h\ge1$ and let $D_{h,n}^*(X)$ denote
$\mathcal D$ on $n$ copies of $X$ at each weight
$0,a,\ldots,(h-1)a$, counted with multiplicity.
Apply the insertion of $g$ in \eqref{elinj} at each
level $ja$ with new output coordinates at weight $(j-1)a$. Leave
the entire $S_0$ block at $ja$. The coefficient
constraint holds because the difference is $a$.
The insertions contribute at most $d(g)$ each in additional
penalties and contribute at least $l(g,S_1)$ each
in local lengths by \eqref{lengchain}. All deleted
input coordinates have weight $ja$.

The rank drops
telescope, so together with the normalization they
contribute precisely
\[
 ja\big(r(S_1)-r(gS_1)\big)+(j-1)a\,r(gS_1)-ja\,r(S_1)
       =-a\,r(gS_1).
\]
Thus
\begin{equation}\label{weightlevels}
 D_{h,n}^*(S)\ge
 D_{h,n}^*(W)+nh\,v_1-nB_{gS_1}.
\end{equation}
Indeed the output list has the levels
$-a,0,\ldots,(h-2)a$ on $gS_1$ only. Remove the
$n$ copies at $-a$ and allow $nB_{gS_1}$ for
the missing copies at $(h-1)a$.

Now repeat the cuts of \eqref{stagger} on $L$ groups,
each group containing all $nh$ copies. The kernel and
image of a copy retain its weight, so the subtracted
rank terms add exactly at every cut. This gives
\[
 D_{h,Ln}^*(W)\ge Lnh\,v_2+(L-1)D_{h,n}^*(Y).
\]
Under $Y\oplus U=S\oplus T$ the same permutation
works at each level, whence
$D_{h,n}^*(Y)\ge D_{h,n}^*(S)-nhH$ with $H=C(U,0)$.
Set $b_h=\sup_n D_{h,n}^*(S)/(nh)\le B_S$. Use
\eqref{weightlevels} with $Ln$ copies per level and
take the supremum in $n$ to obtain
\[
 b_h\ge v-B_{gS_1}/h+(1-1/L)(b_h-H).
\]
First let $L\to\infty$, then $h\to\infty$. This gives
$v\le H$. In case of a common summand $Z$ append the
identity on it with zero net contribution before applying the
argument.
\end{proof}

\subsection{Separation and symmetries}
\sectionopening{In this subsection, we use Lemma~\ref{freecycle} and separation to construct a common additive height satisfying \eqref{injheight} and \eqref{cutheight}~(\S\ref{degrees}).}

\begin{proposition}\label{onedegree}
Under Input~\ref{elstep} and the preceding rank and lattice rules
there is a common nonnegative additive height satisfying
\eqref{injheight}, \eqref{cutheight} and $h(U_i)\le b(r(U_i))$
for every step. The same height may be chosen to satisfy
\begin{equation}\label{freeprojection}
 h(PW)+h(W\cap\ker P)+\mathcal L(P,W)\le h(W)
\end{equation}
for every coordinate projection and
\begin{equation}\label{freeimage}
 h(gS)+\mathcal L(g,S)\le h(S)+r(gS)\log R+d(g)
\end{equation}
for every integral matrix $g$ as in Lemma~\ref{freecycle},
with invariance under any given locally finite group
preserving the data.
\end{proposition}
\begin{proof}
Use variables $f_S=-h(S)$ indexed by spaces up to coordinate
permutation. Impose
\[
 -f_S\ge0,\qquad f_{U_i}\ge-b(r(U_i)),\qquad
 f_{S\oplus T}=f_S+f_T,\qquad f_Y-f_S\ge v .
\]

For the last inequality use integral images and cuts
separately, with net contribution $l(P,W)$ on cuts as in
Lemma~\ref{freecycle}. All coefficients of the variables
are integral.
By the finite Farkas alternative~\cite[\S5.8]{boyd}, an inconsistent finite subsystem
would give a nonnegative combination with zero coefficient vector
and strictly positive right side, using both signs of each equality.
The multipliers may be taken integral. Indeed on their positive
support the homogeneous cancellation equations have a rational
basis of solutions. Approximate in this basis preserving positivity
and clear denominators.

Combine the operations in the resulting list by direct sum.
The positive step terms give $U$ with contribution $H$, and the
nonpositivity terms give $T$. In the commutative monoid of
coordinate permutation classes, cancellation of the coefficients
gives $Y\oplus U=S\oplus T$ after adjoining a common summand.
Explicitly each product equality moves one copy of a product
against the same two factors, so the total positive and negative
contributions of all product equalities represent one and the same
summand. Lemma~\ref{freecycle} gives $v-H\le0$, a contradiction.

For each $S$, finitely many constraints imply a lower bound
$f_S\ge -B'_S$ by the generation argument above. At a cut use
$f_I+f_K\ge f_W+v$ and $f_I,f_K\le0$. For any finite list of
constraints append these bounding constraints for each variable
in the list. Thus the original list is feasible inside the product
of the compact intervals $[-B'_S,0]$, filling unused coordinates
by zero.

In detail, fix one finite construction for each $S$.
We may take $B'_S=b(r(S))$ on a step, add the two bounds on
a product, and use $B'_S+r(S)\log R+d(g)$ for an integral
injection of $S$. Each output of a cut of $W$ admits the
bound $B'_W$ since the other height and the length are
nonnegative. These bounds need not be invariant under the
group. Every solution satisfies all of them, including
every translate of a solution, since the constraints
themselves are preserved.

Compactness gives a simultaneous solution.
The solution set is compact and convex since the bounds hold
for every solution. Averaging over a finite subgroup preserves it.
Any finite list of required symmetries generates a finite subgroup,
so compactness again yields an invariant solution. Indeed,
finitely many renamings are supported on one finite box
and act there by permutations.
\end{proof}
\section{From the entropy bound to elimination on steps}\label{degsteps}
\sectionopening{For the ordered columns in \eqref{coldefect} we first
let the dilation $\xi$ tend to infinity at fixed depth $m$.
We then let $m\to\infty$ to recover the local indices.
Proposition~\ref{elproved} converts this estimate into
Input~\ref{elstep}.}

For a local pair write
\[
 [A:B]_p=\operatorname{length}_p((A+B)/B),\qquad
 O=\text{unit lattice in one coordinate},\qquad O^r=\Lambda .
\]
Thus $[A:C]_p\le[A:B]_p+[B:C]_p$ by passing through $B+C$.
We specify the local comparison needed in addition to
\eqref{entropyheight}.

\begin{arithinput}[Local comparison of filtrations]\label{liftcompare}
Suppose the rational filtrations $F_x=\mathcal F x$ admit dilations
$F_{\xi x}(t)=F_x(t/\xi)$ for $\xi>0$, with
$F_0(t)$ full for $t\le0$ and zero otherwise. At each prime use
lattice shifts $p^a$ ($a\in\R$) in the local model, decreasing
on $O$ as $a$ increases. Assume pure lattices $S^\circ$ satisfy
$S^\circ\cap p^m\Lambda=p^m S^\circ$ for $m\ge0$, and length
is invariant under simultaneous shifts. Use continuity
$[A:B+p^m\Lambda]_p\uparrow[A:B]_p$ for integral lattices
as $m\to\infty$.

Use one order-preserving pure lift on all the rational
spaces in these tests, preserving ranks and products, with
$\mathbf1^\circ=O$. For every integral matrix $T$ we use
\[
 T S^\circ\subseteq(TS)^\circ .
\]
The left side denotes the actual image, before saturation.
For example $pO\subsetneq O$ although
$p\mathbf1=\mathbf1$ over $\Q$. Inclusions and lengths
of closed integral objects are tested in the compatible
quotients of Section~\ref{satproof}. In particular, writing
$A_m,B_m$ for their images modulo $p^m\Lambda$,
\[
 [A:B+p^m\Lambda]_p
   =\dim(A_m+B_m)-\dim B_m
   \uparrow[A:B]_p
\]
by Lemma~\ref{closedlength}, also for an infinite limit.

For each $x$ let $N_p(x)$ be a local lattice
with $N_p(0)=O$. Require, for fixed $b$ and fixed $m>0$,
\begin{equation}\label{liftlimit}
 [p^{\xi b}N_p(\xi x)\cap O:F_x(b)^\circ+p^m O]_p
       \longrightarrow0\qquad(\xi\to\infty).
\end{equation}
For a test $(V,x,\beta)$ defining $J,J_p$ assume there exists
a lattice $B$ with
\begin{align}
 p^{-t}\left(\sum_i v_i F_{x_i}(t-\beta_i)\right)^\circ
     &\subseteq B\qquad(t\in\R),\notag\\
 \left[B:\sum_i v_i p^{-\beta_i}N_p(x_i)\right]_p
     &\le J-J_p .\label{liftdefect}
\end{align}
The lattice
notation includes the corresponding inclusions and length
identities in a continuous rank space.
\end{arithinput}

\subsection{Ordered columns and triangular matrices}
\sectionopening{In this subsection, we derive the ordered column estimate \eqref{coldefect} from \eqref{entropyheight}~(\S\ref{degrees}) and apply it to the elimination in Input~\ref{elstep}.}

Start with $U=\bigoplus_{j=1}^r U_j$ where $U_j=F_{x_j}(b_j)$.
Take integral columns $v_i$ in order, $1\le i\le n$, and form
\[
 S_0=U,\qquad S_i=S_{i-1}+v_i\mathbf1,\qquad
 S_n=\mathbf1^r,\qquad d_i=r(S_i)-r(S_{i-1}).
\]
Here $\mathbf1$ denotes the full rational coefficient object,
and the integer $r$ in a superscript counts coordinates.
Set $V=(I_r\mid v_1\ \cdots\ v_n)$.

For nonnegative $w$ supported on $V$ with
$\sum_k w_{jk}=1$ for each $j$, write
\[
 E_V(w)=\sum_{j,k:w_{jk}>0} w_{jk}\log\frac{|V_{jk}|}{w_{jk}} .
\]
\begin{proposition}\label{orderedcols}
Under Input~\ref{liftcompare}, the rank rules and
\eqref{entropyheight}, one has
\begin{equation}\label{coldefect}
 \sum_p(\log p)\sum_{i=1}^n
  [S_i^\circ:S_{i-1}^\circ+v_iO]_p
 \ \le\ \max_w E_V(w),
\end{equation}
where the required column sums are
$(r(U_1),\ldots,r(U_r),d_1,\ldots,d_n)$.
\end{proposition}
\begin{proof}
Use partition filtrations $\xi x_j$ with shifts $-\xi b_j$ on the identity
columns, and zero partition filtrations with shifts $-i m$ on the other
columns, where $m$ is a positive integer. First let $\xi$ increase
with $m$ fixed.

\emph{Column sums.}
Let $s_k$ be the supporting slopes in \eqref{entropyheight}.
Increase just the shift of column $r+i$ by $0<h<m$.
Only $-im<t\le-im+h$ contributes to the increase of $J$.
Before the change the other columns on this interval span at
least $S_{i-1}$, since $t<0$ and all preceding extra columns
are present. The rank increment is at most $d_i$ by submodularity.
Thus $s_{r+i}\le d_i$.

Next increase the shift of identity column $j$ by $h$ with
$0<h\le1$. Below $-nm$ the extra columns need not span all the
coordinates. Nevertheless the sum is already full there, since
it includes $S_n$. Above $-nm$ the increment is at most the difference
between the two ranks of the changed column. Integration gives
\[
 h s_j\le
 \int_{-nm-h}^{-nm} r\big(F_{x_j}(b_j+t/\xi)\big)\dd t
 \le h\,r\big(F_{x_j}(b_j-(nm+1)/\xi)\big).
\]

By left continuity in rank the last factor tends to $r(U_j)$.
The limiting upper bounds sum to $r$, the sum of all coordinate
masses. Consequently every limit of the weights has exactly
the prescribed column sums. This also proves their feasibility.
Left continuity here follows from \eqref{normalrank} for a
single filtration, including at the atom of the zero partition filtration.
\emph{Local lengths.}
Fix $p$. Put $P_i=S_i^\circ$, $V_i=v_iO$ and
\[
 A=\bigoplus_j p^{\xi b_j}N_p(\xi x_j),\qquad
 L=P_0+\sum_i p^{im}V_i+p^{(n+1)m}\Lambda .
\]

By \eqref{liftdefect} at $t=-im$, $B\cap\Lambda$ contains
$p^{im}P_i$. The second line of that comparison and the triangle
inequality imply
\begin{equation}\label{ldupper}
 [B\cap\Lambda:L]_p\le J-J_p+o_{\xi\to\infty}(1).
\end{equation}
Indeed intersecting both arguments of a relative length with
$\Lambda$ can only decrease it, and
\[
 (A+\textstyle\sum_i p^{im}V_i)\cap\Lambda
  =(A\cap\Lambda)+\textstyle\sum_i p^{im}V_i .
\]
The excess over $L$ is bounded by the sum of the errors in
\eqref{liftlimit} at depth $(n+1)m$.

Starting from $L$, adjoin $p^{im}P_i$ successively. The sum
of the length increases is bounded by the left side of
\eqref{ldupper}. Immediately before step $i$ the current
lattice is contained in
\[
 P_{i-1}+p^{im}V_i+p^{(i+1)m}\Lambda .
\]
Intersect this upper bound with $p^{im}\Lambda$ and use purity
of $P_{i-1}$. The intersection equals
$p^{im}(P_{i-1}+V_i+p^m\Lambda)$. Thus
\[
 \sum_i [P_i:P_{i-1}+V_i+p^m\Lambda]_p
 \le J-J_p+o_{\xi\to\infty}(1).
\]
This explains the extra depth $m$ at the end of the list.

\emph{Limits.}
Multiply by $\log p$ and sum over a fixed finite set of primes.
Apply \eqref{entropyheight} with $\varepsilon\downarrow0$ as
$\xi\to\infty$. The weights range over a compact product of
simplices and $E_V$ is continuous at zero entries. Pass to a
convergent subsequence. The prescribed column sums follow from
the first part, so the right side is at most the maximum in
\eqref{coldefect}. This maximum is independent of $m$ and the
prime set. Now increase $m$ to infinity, then take the supremum
over finite sets of primes.
\end{proof}

\begin{proposition}\label{directordered}
In Proposition~\ref{orderedcols} one can omit
\eqref{liftdefect}. Use the local volume identity
\eqref{localvol}, two-column equality with the zero
partition filtration, and the pure lift preserving ranks, inclusions,
products and integral maps in the sense of
Proposition~\ref{localfromsteps}. Retain \eqref{liftlimit}.
With the notation of the proof above, put
\[
 H=(n+1)m,\qquad
 D=P_0+\sum_{i=1}^n p^{im}P_i .
\]

For the same test at any $\xi>0$ one has
\begin{equation}\label{layerordered}
 \begin{aligned}
 \sum_{i=1}^n [P_i:P_{i-1}+V_i+p^m\Lambda]_p
 &\le [D:L]_p\\
 &\le J-J_p+[A\cap\Lambda:P_0+p^H\Lambda]_p .
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
Start with $p^{nm}\Lambda=p^{nm}P_n$. Adjoin
$p^{im}P_i$ for $i=n-1,\ldots,0$. At step $i$
the old lattice lies in $p^{(i+1)m}\Lambda$ and
contains $p^{(i+1)m}P_i$, so by purity its intersection
with the new term is exactly $p^{(i+1)m}P_i$.

Hence
\[
 \nu(D)=m\sum_{i=0}^{n-1}(r(S_i)-r).
\]
Let $B=A+\sum_i p^{im}V_i$, so $J_p=\nu(B)$.
Writing $A=\prod_j A_j$, the positive part of the
global integral is
\[
 C_\xi=\sum_j\mathbb E(\xi(G_j-b_j))_+
      =\sum_j\nu(A_j+O)=\nu(B+\Lambda).
\]
The first equality to a local volume uses only the
two-column tests against zero. Modularity gives
$J_p-C_\xi=\nu(B\cap\Lambda)$. At
$-(i+1)m<t\le-im$ the rational image contains $S_i$,
and below $-nm$ it is full. Consequently
\[
 J-C_\xi\ge\nu(D),\qquad
 B\cap\Lambda=(A\cap\Lambda)+\sum_i p^{im}V_i .
\]

The second identity uses that the extra columns are
integral. Now $L\subseteq D$, and
\[
 \nu(D)-\nu(L)\le J-J_p+[B\cap\Lambda:L]_p .
\]

Indeed, put $C=B\cap\Lambda$. Since $P_n=\Lambda$ and
$V_i\subseteq P_i$, we have $L\subseteq D$. Moreover
\[
 \nu(D)-\nu(C)\le J-J_p,\qquad
 \nu(C)-\nu(L)=[C:L]_p-[L:C]_p\le [C:L]_p .
\]
The latter inequality requires no inclusion between $C$ and $L$.
Adding the same extra columns contracts the directed
loss, giving the upper bound in \eqref{layerordered}.
For the lower bound adjoin $p^{im}P_i$ to $L$ in
increasing order as in the proof of \eqref{ldupper}
and the calculation following it. The final lattice
is $D$. The last comparison uses the floor $p^H\Lambda$
in $L$, one interval below the last prescribed column.

At fixed $m$ the last error tends to zero at each
prime by \eqref{liftlimit} on the $r$ coordinates.
Use the column sums proved above and take the same
limits, first on a finite prime set. This proves
\eqref{coldefect}.
\end{proof}

\begin{proposition}\label{elproved}
Under the preceding pure lift rules, the estimate
\eqref{coldefect} of Proposition~\ref{orderedcols} or
Theorem~\ref{finiteorder} implies Input~\ref{elstep}.
\end{proposition}
\begin{proof}
The assertion is immediate for the empty product. Otherwise
number the $r$ coordinates in deletion order and put
$Q_0=I_r$, $Q_i=D_iQ_{i-1}$, $T_i=Q_iU$. Thus the space
immediately before deleting $i$ is $T_{i-1}$. In
\eqref{coldefect} take
\[
 v_i=e_i+\sum_{j>i}v_{ji}e_j,\qquad
 S_i=U+\sum_{k\le i}v_k\mathbf1 .
\]
The columns $v_1,\ldots,v_i,e_{i+1},\ldots,e_r$ form a
unit lower triangular matrix. The first $i$ are killed by
$Q_i$, since $Q_{k-1}v_k$ has first entry one and remaining
entries $v_{jk}$, $j>k$. The others map to the standard basis.
Thus, with $s_i$ denoting insertion of $i$ initial zeroes,
\[
 Q_i s_i=I,\quad S_i=Q_i^{-1}T_i,\quad
 r(S_i)=i+r(T_i),\quad
 1-d_i=r(T_{i-1})-r(T_i).
\]
In particular $S_r=\mathbf1^r$.

Fix a prime and put $P_i=S_i^\circ$,
$K_i=\sum_{k\le i}v_kO$. The integral triangular change
of coordinates and its integral inverse give
$\ker(Q_i|_{O^r})=K_i$. The lift rules give
$Q_iP_i\subseteq T_i^\circ$ and $s_iT_i^\circ\subseteq P_i$,
so $Q_iP_i=T_i^\circ$. Also
\[
 K_i\subseteq P_{i-1}+v_iO,\qquad
 Q_i(P_{i-1}+v_iO)=D_i(T_{i-1}^\circ).
\]
Consequently, for every positive integer $h$,
\[
 \begin{aligned}
 [P_i:P_{i-1}+v_iO+p^hO^r]_p
   &=[T_i^\circ:D_i(T_{i-1}^\circ)+p^hO^{r-i}]_p .
 \end{aligned}
\]
Indeed let $B=P_{i-1}+v_iO+p^hO^r$ and reduce modulo $p^h$,
writing bars for the images. The matrix
$M_i=(v_1,\ldots,v_i,e_{i+1},\ldots,e_r)$ is unimodular and
$Q_iM_i=(0,I_{r-i})$. Thus $\ker\overline Q_i=\overline K_i$
is contained in $\overline B$. The restrictions of
$\overline Q_i$ to $\overline{P_i+B}$ and $\overline B$
have this same kernel. Write $\ell$ for the additive length
on the quotient by the indicated floor. By rank additivity,
\[
 \ell(\overline{P_i+B})-\ell(\overline B)
 =\ell(\overline{T_i^\circ})
  -\ell(\overline{D_i(T_{i-1}^\circ)}).
\]
Here $D_i(T_{i-1}^\circ)\subseteq T_i^\circ$ is the actual
image, since $Q_{i-1}P_{i-1}=T_{i-1}^\circ$.
Let $h\to\infty$, multiply by $\log p$ and sum. Thus the
left side of \eqref{coldefect} is the finite quantity
$X=\sum_i l(D_i,T_{i-1})$.

Take a maximizing allocation $w$ in \eqref{coldefect},
which exists by compactness. The identity column at $j$
is supported only at $j$, hence takes mass $u_j=r(U_j)$.
For $u_j<1$ divide the remaining entries by $1-u_j$.
Their normalized entropy is at most $\log(1+c_j)$ since
the available positions are the pivot and the $c_j$
earlier nonzero operations. Thus
\[
 -\sum_k w_{jk}\log w_{jk}
 \le b(u_j)+(1-u_j)\log(1+c_j).
\]
This holds also at $u_j=1$, when there are no positive
remaining masses.
Also
$\log|(v_i)_j|\le a_i-a_j$ on the support. Therefore
\begin{align*}
X&\le\sum_j\{b(u_j)+(1-u_j)\log(1+c_j)\}
  +\sum_{j,i} w_{j,r+i}(a_i-a_j)\\
 &=\sum_j\{b(u_j)+(1-u_j)\log(1+c_j)\}
     +\sum_i d_i a_i-\sum_j(1-u_j)a_j .
\end{align*}
Rearranging and using
$1-d_i=r(T_{i-1})-r(T_i)$ gives
\[
 X+\sum_i a_i\big(r(T_{i-1})-r(T_i)\big)-\sum_i\log(1+c_i)
 \le C(U,a)-\sum_i u_i\log(1+c_i)\le C(U,a).
\]
This proves \eqref{stepcharge}.
\end{proof}

Thus the common height of Proposition~\ref{onedegree} depends
on the supporting slopes and local comparison for the same
model. The binary entropy arises by separating an identity
entry from the other entries in its coordinate. The logarithmic
penalty counts the remaining possible entries, including the
pivot.

For arbitrary ordered columns the same calculation gives the
following estimate. Write
$u_j=r(U_j)$, $d_i=r(S_i)-r(S_{i-1})$ and $X$ for
the left hand side of \eqref{coldefect}. Take $c_j\ge0$
integral and suppose
\[
 N_j=\max\{1,c_j+\#\{i:v_{ji}\ne0\}\},\qquad
 \log|v_{ji}|\le b_i-a_j\quad(v_{ji}\ne0).
\]
Separating the identity mass as above gives
\begin{equation}\label{entryscore}
 X+\sum_j(1-u_j)a_j-\sum_i d_i b_i
 \le\sum_j\{b(u_j)+(1-u_j)\log N_j\}.
\end{equation}
Indeed the conditional entropy on the extra entries
is at most $\log N_j$ when $u_j<1$.

If there are no
such entries, the coordinate constraint forces $u_j=1$.
Replacing $1-u_j$ by $1$ in the logarithmic term
gives the stated score convention, with zero penalty
when the count is zero. The same entry bounds imply that the weights
$a_j-\log N_j$ satisfy
\[
        \sum_i |v_{ji}|\e^{-b_i}
               \le N_j\e^{-a_j}.
\]
Thus one may also deduce \eqref{entryscore} from the
weighted coordinate estimate below.

\subsection{Uniform bounds for kernels and images}
\label{stepindexbound}
\sectionopening{In this subsection, we use Proposition~\ref{orderedcols} to bound the index loss at finite precision and obtain the weighted height inequality of Theorem~\ref{weightedcut}.}

\additionalresult
\begin{lemma}[Index of a matrix image]\label{stepmatrixindex}
For an $r\times k$ integer matrix $V$ set
\[
 U=\bigoplus_i F_{x_i}(b_i),\qquad u_i=r(F_{x_i}(b_i)),\qquad S=VU.
\]
Put
\[
 A_p=V U^\circ,\qquad
 C(V,U)=\sum_{i=1}^k b(u_i)
        +\sum_{j=1}^r\log\left(1+\sum_i|V_{ji}|\right),
\]
where $b$ is binary entropy. Under the hypotheses of
Proposition~\ref{orderedcols} one has
\begin{equation}\label{matrixindexbound}
 \sum_p(\log p)[S^\circ:A_p]_p\le C(V,U).
\end{equation}
In particular the first term of $C(V,U)$ can always
be replaced by $k\log 2$.

\end{lemma}
\begin{proof}
Start in $k+r$ coordinates with $U\oplus0^r$,
using zero steps of the zero partition filtration in the last $r$
coordinates. Adjoin in order the columns
\[
       (e_i,-V_i)\quad(1\le i\le k),\qquad
       (0,e_j)\quad(1\le j\le r).
\]
The last group ensures fullness. In the first $k$
coordinates the two available entries have absolute value one
and masses $u_i,1-u_i$. In target coordinate $j$ the initial
identity mass is zero. Jensen's inequality on the
remaining entries gives at most
$\log(1+\sum_i|V_{ji}|)$, even on forgetting all
their prescribed column sums. This proves the required
upper bound on the sum of the ordered defects.

To see that these defects cover the entire index,
write $P_i$ for the pure lift after $i$ additions
and $D_i$ for the integral sum of the initial lift
and the first $i$ column images. For $i\le k$,
with $W_i=(e_i,-V_i)O$,
\[
 [P_i:D_i]_p
 =[P_i:P_{i-1}+W_i]_p+[P_{i-1}+W_i:D_i]_p
 \le [P_i:P_{i-1}+W_i]_p+[P_{i-1}:D_{i-1}]_p .
\]
These comparisons hold first with the same floor added
to all terms, then by increasing precision.
Put $T(z,w)=Vz+w$ and $i(w)=(0,w)$. Rationally the space
after the first $k$ additions is $T^{-1}S$, since the added
columns span $\ker T$. Hence
\[
 T P_k\le S^\circ,\qquad iS^\circ\le P_k,\qquad
 Ti=1,\qquad TD_k=VU^\circ .
\]
It follows that $TP_k=S^\circ$ and
$[S^\circ:VU^\circ]_p\le[P_k:D_k]_p$.
This and $D_0=P_0$ give
\eqref{matrixindexbound}, discarding only nonnegative
defects.
\end{proof}\endgroup

Write $\ell_m(A_p)$ for the dimension of the image
at precision $m>0$. By purity, the inclusion $A_p\subseteq S^\circ$
and Lemma~\ref{stepmatrixindex},
\begin{equation}\label{uniformprecision}
 0\le\sum_p(\log p)
       \left(r(S)-\frac{\ell_m(A_p)}m\right)
 \le\frac{C(V,U)}m .
\end{equation}
Indeed the unnormalized loss at each prime is
$[S^\circ:A_p+p^m\Lambda]_p$. Thus at a single prime
the error is at most $C(V,U)/(m\log p)$, including
$m=1$. For a presentation \eqref{rowpresentation},
subtract the two finite-precision ranks for
$\binom{C}{B}$ and $C$ on the same variables.
The resulting normalized rank differs from the rational
one in absolute value by at most the sum of the two
individual bounds, also after summation with weights
$\log p$.

There is a sharper statement for equations solved before
or after reduction. Write $W=\binom{C}{B}$,
$K=U\cap\ker C$, $T=BK$, and
\[
 d_m(V)=m\,r(VU)-\ell_m(VU^\circ).
\]
At a fixed prime let $Q_m$ be the image under $B$ of
the kernel of $C$ on $(U^\circ)_m$ at precision $m$.
Then
\begin{equation}\label{presentationloss}
 \begin{aligned}
 \dim Q_m&=m\,r(T)+d_m(C)-d_m(W),\\
 [Q_m:(BK^\circ)_m]_p&\le d_m(C),\\
 [(T^\circ)_m:(BK^\circ)_m]_p&\le d_m(W).
 \end{aligned}
\end{equation}
The first identity follows by projecting the joint
image onto its first coordinates.

The kernel of $C$
at precision $m$ contains $(K^\circ)_m$, with excess
dimension exactly
\[
 m\,r(U)-\ell_m(CU^\circ)-m\,r(K)=d_m(C),
\]
since $K^\circ\le U^\circ$ and
$CK^\circ\le(CK)^\circ=0$, and purity gives
$\dim(K^\circ)_m=m\,r(K)$. Apply
$B$ to get the second line. Subtract it from the
first identity and use purity of $T^\circ$ for the
last line. In particular, with $\Delta$ the dimension
distance on this quotient,
\[
 \Delta(Q_m,(T^\circ)_m)\le d_m(C)+d_m(W),\qquad
 \sum_p(\log p)[T^\circ:BK^\circ]_p\le C(W,U).
\]

For the last assertion increase $m$ at each prime
and use \eqref{matrixindexbound} for $W$. Thus the
two possible failures, a solution which does not lift
and an integral image smaller than its saturation,
are controlled separately. For fixed matrices the
bounds are uniform over all choices of steps. The
estimate is used only after the pure lift has been
obtained by Section~\ref{ranklift}.

\Needspace{4\baselineskip}\proofstep{One height for the kernel and the image}
There is a second construction starting directly with
\eqref{coldefect}. It allows the weights on the two sides
of a map to differ, even in the presence of unrelated
summands. This removes the contribution of the extra input coordinates
in the graph argument of Section~\ref{degrees}.

\begin{theorem}\label{weightedcut}
Assume the rank and pure lift rules of Section~\ref{degcert}
and \eqref{coldefect} for products of steps. One can
choose the height of Proposition~\ref{onedegree} so that
for every integral $c$ by $n$ matrix $g$ and word $S$
in $n$ coordinates,
\begin{equation}\label{weightedrowcost}
 \begin{split}
 h(K)+h(I)+\mathcal L(g,S)&\le h(S)+C_g(\rho),\\
 I=gS,\quad K=S\cap\ker g,&\qquad \rho=r(I),\\
 C_g(\rho)&=\inf_{t>0}
  \left\{\sum_{j=1}^c\log(1+tR_j)-\rho\log t\right\},
 \qquad R_j=\sum_i|g_{ji}|.
 \end{split}
\end{equation}
The free projection inequality \eqref{freeprojection}
holds for this same height.
\end{theorem}
\begin{proof}
A list $X$ consists of word blocks $(S,a)$ with $a$
constant on each block.
Throughout this proof a step means $F_x(b)$ for a finitely
supported partition filtration $x$ and $b\in\R$, including
$F_0(0)=\mathbf1$ and $F_0(1)=0$. Only such steps are
adjoined in the auxiliary list. All occurrences, including
repetitions, are taken on the same rank space with its fixed
pure lifts. They need not have disjoint supports.

Write $X+Y$ for concatenation,
and put
\[
          q(X)=\sum_{(S,a)\in X} a(n_S-r(S)),
\]
where $n_S$ is the number of coordinates of $S$.
Start with the product $W$ of the blocks, append a list
$U$ of one-coordinate steps with arbitrary weights, and
call the result $W_0$. Use any ordered integral columns
$v_i$ and numbers $b_i\in\R$ such that
\[
 W_i=W_{i-1}+v_i\mathbf1,\quad W_N=\top,\qquad
 \sum_i |v_{ji}|\e^{-b_i}\le\e^{-a_j}
                       \quad\text{in every coordinate }j .
\]

Here $a_j$ is the weight in $X+U$. Put
$d_i=r(W_i)-r(W_{i-1})$ and
\[
 L_i=\sum_p(\log p)[W_i^\circ:W_{i-1}^\circ+v_i O]_p .
\]
Define $D_*(X)$ as the supremum of
\begin{equation}\label{columnscore}
       q(X+U)+\sum_i(L_i-d_i b_i)
                       -\sum_{(B,a)\in U}b(r(B)).
\end{equation}
In the last term $b$ denotes binary entropy.
Initially allow infinite values. Concatenating procedures
on disjoint blocks gives superadditivity. Identity columns
at the corresponding coordinate weights give $D_*(X)\ge0$,
since the sum of their rank increments on a block is
$n_S-r(S)$. Adding $u$ to every weight and every $b_i$
leaves the score unchanged by the same telescoping identity.

The value $D_*(X)$ depends only on the finite multiset of
weighted blocks in $X$. Indeed let $P$ permute these blocks
and act identically on the auxiliary coordinates. Replace
$W_0,v_i$ by $PW_0,Pv_i$, retaining the order of the
columns and the numbers $b_i$. This permutes the coordinate
inequalities and gives $W'_i=PW_i$ at each stage. Since
$P$ and $P^{-1}$ are integral, $(PW_i)^\circ=PW_i^\circ$.
Thus every $d_i$ and every local summand of $L_i$ is unchanged.
The inverse permutation gives the converse comparison.
Henceforth $X+Y$ denotes addition in the commutative monoid
of finite multisets of weighted blocks, with repetitions counted.

If $X$ consists of steps, let $u_j$ denote the ranks
of all the steps of $X+U$. Separate the identity mass
$u_j$ in \eqref{coldefect}. With $w_{ji}$ now indexing
only the extra columns, Jensen gives
\[
 \sum_{i:w_{ji}>0}w_{ji}
  \log\frac{(1-u_j)|v_{ji}|\e^{a_j-b_i}}{w_{ji}}
 \le(1-u_j)\log\sum_i |v_{ji}|\e^{a_j-b_i}\le0
\]
for $u_j<1$. In a coordinate of rank one the extra masses
are zero. Since $\sum_j w_{ji}=d_i$, we get
\[
 \sum_i L_i\le\sum_j b(u_j)-q(X+U)+\sum_i d_i b_i .
\]
If $u_j<1$ the positive extra masses divided
by $1-u_j$ form a probability distribution on nonzero
entries. Expanding the preceding logarithms gives
\[
 -u_j\log u_j+
 \sum_{i:w_{ji}>0} w_{ji}\log\frac{|v_{ji}|}{w_{ji}}
 \le b(u_j)-(1-u_j)a_j+\sum_i w_{ji} b_i .
\]
For $u_j=1$ both sides vanish. Thus for every procedure
starting from a list $X$ of steps and auxiliary steps $U$,
\[
 q(X+U)+\sum_i(L_i-d_i b_i)
      -\sum_{(B,a)\in U} b(r(B))
 \le\sum_{(B,a)\in X} b(r(B)).
\]
The right hand side is independent of the number and
weights of the auxiliaries and of the added columns.
The same inequality holds after truncating any of the
nonnegative local losses. With no added columns the
starting product must be full and the inequality is an
equality. Taking the supremum therefore gives
$D_*(X)\le\sum_{(B,a)\in X} b(r(B))$.

In particular $D_*(\varnothing)=0$. Moving a step
from the input list to the auxiliary list gives
\begin{equation}\label{weightincrement}
 0\le D_*(X+(B,a))-D_*(X)\le b(r(B))
\end{equation}
whenever $D_*(X)<\infty$.

\emph{A cut with two lists.}
Let $P$ project $S$ onto one coordinate block, with
image $I$ and kernel $K$ in the other. Then
\begin{equation}\label{cutcontexts}
 D_*(X+Y+(S,a))\ge
 D_*(X+(K,a))+D_*(Y+(I,a))+\mathcal L(P,S).
\end{equation}
Extend the projection by zero on $X$ and the auxiliary
coordinates for the first procedure, and by the identity
on $Y$ and those for the second. During the first procedure
the rational projection is constant. The modular law for a
summand in the discarded block gives
\[
 (W_{i-1}+v_i\mathbf1)\cap\ker P
     =(W_{i-1}\cap\ker P)+v_i\mathbf1 .
\]
We apply the pure lift to the kernel only after this rational
calculation. For the local quotient we keep the actual sum
$W_{i-1}^\circ+v_i O$ in the denominator.

Use the columns for $X+(K,a)$ first in the discarded
coordinates, including their auxiliaries. They complete
that block. During these additions the projection onto
the retained coordinates stays fixed and the spaces
$K_i=W_i\cap\ker P$ are exactly the successive
spaces of the first procedure.

Thus the $d_i$ are the same. At every prime
\[
 \begin{aligned}
 [W_i^\circ:W_{i-1}^\circ+v_iO]_p
 &= [K_i^\circ:K_{i-1}^\circ+v_iO]_p\\
 &\quad+[P(W_i^\circ):P(W_{i-1}^\circ)]_p .
 \end{aligned}
\]
Indeed use \eqref{closedexact}. To compute the kernel
on the denominator, impose the equation at depth $n$,
truncate to depth $m\le n$ and then let $n$ increase.
At depth $n$ the image of $v_i O$ is contained in the
kernel, so modularity gives
\[
 \big((W_{i-1}^\circ)_n+(v_i O)_n\big)\cap\ker P_n
 =\big((W_{i-1}^\circ)_n\cap\ker P_n\big)+(v_i O)_n .
\]
After truncation the first summand decreases to
$(K_{i-1}^\circ)_m$, and the second is $(v_i O)_m$.
The projection terms telescope from the actual image
to the pure image, since at the end the discarded
coordinates are full. Their weighted sum is
$\mathcal L(P,S)$, the other retained blocks contributing
zero. Use the columns for $Y+(I,a)$ next. Coordinate bounds
are unchanged on both blocks and $q$ adds by rank-nullity.
This proves \eqref{cutcontexts}.

For general $g$ in \eqref{weightedrowcost}, choose
$a,b\in\R$ and put $t=\e^{b-a}$. We claim
\begin{equation}\label{shearcontexts}
 \begin{aligned}
 D_*(X+Y+(S,a))\ge{}&
 D_*(X+(K,a))+D_*(Y+(I,b))+\mathcal L(g,S)\\
 &+\rho\log t-\sum_j\log(1+tR_j).
 \end{aligned}
\end{equation}
Run the same two lists on the graph $(x,gx)$, with
input weights $a$ and output weights $b$. Only the
column and length calculations of \eqref{cutcontexts}
are needed here. Projection of the pure graph has
image $gS^\circ$, so the telescoping term is exactly
$\mathcal L(g,S)$.

Apply the integral automorphism
$(x,y)\mapsto(x,y-gx)$ to the graph and every column.
This preserves all increments and lengths, since
the inverse is integral too. The new initial block is
$S\oplus0^c$. A new output coordinate has weighted absolute
sum at most
\[
       \e^{-b}+R_j\e^{-a}
                 =\exp\big(-b+\log(1+tR_j)\big).
\]
Use the $c$ zero steps as additional auxiliaries,
with weights $b-\log(1+tR_j)$ and zero entropy.

The change in the constant term of \eqref{columnscore}
from the two separate procedures is
\[
 a(n-r(S))+cb-\sum_j\log(1+tR_j)
       -a(n-r(K))-b(c-\rho)
   =\rho\log t-\sum_j\log(1+tR_j).
\]
This proves \eqref{shearcontexts}, including its sign.

\emph{Bounded increments.}
For each word $S$ there exists $B_S<\infty$ such that
\[
 D_*(X+(S,a))\le D_*(X)+B_S
                  \qquad(a\in\R,\ D_*(X)<\infty).
\]
Use \eqref{weightincrement} for steps and add the
bounds for products, viewing a product at one weight
as two entries of that weight. In \eqref{shearcontexts}
take $a=b$, attach the given list to either output
and leave the other list empty. Both right hand
suprema are nonnegative. Thus $B_S+\sum_j\log(1+R_j)$
works for either output. These operations suffice for
all words. Indeed for $U,V$ in $n$ coordinates and
$D$ an integral matrix with $n$ output coordinates,
\[
 \begin{aligned}
 U+V&=(I_n,I_n)(U\oplus V),\\
 U\cap V&=P_1\big((U\oplus V)\cap\ker(I_n,-I_n)\big),\\
 D^{-1}V&=P_1\big((\top\oplus V)\cap\ker(D,-I_n)\big),
 \end{aligned}
\]
where $P_1$ retains the first block and $\top$ has as
many coordinates as $D$ has columns. Clearing denominators
does not change rational images or inverse images.
This proves finiteness on every list and hence, by
\eqref{shearcontexts} with $a=b=0$ and both lists empty,
finiteness of $\mathcal L(g,S)$ for every integral $g$.

\emph{An additive function on lists.}
Write $mX$ for $m$ copies. Define
\[
 H(X)=\lim_{m\to\infty}D_*(mX)/m
     =\sup_{m\ge1}D_*(mX)/m .
\]
The equality follows by superadditivity and the linear
bound. In particular $H(2X)=2H(X)$. Both inequalities
\eqref{cutcontexts} and \eqref{shearcontexts} hold
with $H$ in place of $D_*$, by using the block sum
of $m$ operations. The term $\rho$ and the coordinate contribution
are both multiplied by $m$. The increments
$f_Z(A)=H(A+Z)-H(A)$ lie in $[0,\sum_{(S,a)\in Z}B_S]$.

For a finite set $\mathcal E=\{Z_1,\ldots,Z_l\}$ in this monoid
and $N\ge1$, define, on bounded real functions of a multiset,
\[
 M_{\mathcal E,N}f=N^{-l}
 \sum_{0\le j_1,\ldots,j_l<N} f\left(\sum_{i=1}^l j_i Z_i\right).
\]
All tuples are counted even when their sums coincide.
For $Z_i\in\mathcal E$, translation by $Z_i$ increments the
$i$th index. Summing first over this index gives
\[
 \left|M_{\mathcal E,N}f(\,\cdot+Z_i)-M_{\mathcal E,N}f\right|
 \le 2\|f\|_\infty/N .
\]
Direct the pairs $(\mathcal E,N)$ by inclusion and increase
of $N$. A cluster point in the product of the intervals
$[-\|f\|_\infty,\|f\|_\infty]$ defines a positive normalized
linear functional $M$, invariant under every translation.
Define $h_*(Z)=M f_Z$.
The identity
\[
        f_{Z+Z'}(A)=f_Z(A)+f_{Z'}(A+Z)
\]
gives additivity. The step bound follows from
\eqref{weightincrement}. Most importantly, if either
comparison has outputs $Z_1,Z_2$, input $Z$ and net contribution $v$,
use \emph{two} copies of the operation with $X=Y=A$.
Homogeneity gives
\[
       2 f_Z(A)\ge f_{2Z_1}(A)+f_{2Z_2}(A)+2v .
\]
Averaging gives $h_*(Z)\ge h_*(Z_1)+h_*(Z_2)+v$.
This step uses no additivity of either supremum.

Here $2Z$ means two coefficient blocks with the same weight,
on the original rank space.  Their direct product has the
same column procedures as the two separate entries of the
list, since the coordinate bounds agree and the codimensions
add.  The two copies of the map have index
$2\mathcal L(g,S)$ by additivity at each prime.  In particular
\[
 H(2A+2Z)\ge H(A+2Z_1)+H(A+2Z_2)+2v .
\]
We subtract $2H(A)$ before applying the invariant mean.
Only bounded differences occur.

Finally average $h_*((S,a+u))$ over $u\in\R$ by
the same construction with real translations. The
bound $B_S$ is independent of $a+u$. The result $h(S)$
is independent of $a$, additive on products and
nonnegative. Both comparisons persist since $b-a$
is unchanged.
In fact $f_Z(A)\ge H(Z)$ by superadditivity.
For $Z+u$ obtained by translating all the weights of $Z$
by $u$, one has $H(Z+u)=H(Z)$, since the same translation
of the auxiliary and column weights changes the score by
\[
 u\left(\sum_{(S,a)\in Z+U}(n_S-r(S))-\sum_i d_i\right)=0.
\]
By additivity of the first mean, averaging the inequality
$f_{Z+u}(A)\ge H(Z+u)$ first in $A$ and then in $u$ gives
\[
 \sum_{(S,a)\in Z} h(S)\ge H(Z).
\]
The two-copy argument allows different weights on the two
input blocks. One groups the two copies of each block at
its own weight before applying the first mean.

Average over the locally finite symmetry
group as in Proposition~\ref{onedegree}, using the
step and generation bounds for compactness.
Taking the infimum over $t$ proves \eqref{weightedrowcost}.
Taking $t=1/R$ for an entry bound $R\ge1$ gives
\eqref{freeimage} even with $h(K)$ on the left.
\end{proof}

For instance, if exactly $s>0$ of the sums $R_j$ are
nonzero and all of these equal $D$, then
\[
             C_g(\rho)=\rho\log D+s\,b(\rho/s).
\]
For $0<\rho<s$ take $t=\rho/(D(s-\rho))$. At $0,s$
use the respective limits $t\downarrow0,t\uparrow\infty$.
In particular on $s$ copies of the full coordinate,
$g=D I_s$ with $D$ a positive integer gives equality
by the scalar index formula. The coefficient of
$\log D$ is also attained on $s$ copies of a fixed
step of positive rank, up to the constant entropy term,
since scalar multiplication leaves the word unchanged.

\proofstep{One finite average for several comparisons}
We give a second proof of the simultaneous choice in
Theorem~\ref{weightedcut}. It will also apply to the
comparison of sums below. Use $B_X=\sum_{(S,a)\in X}B_S$,
with $B_S=b(r(S))$ for a step, and set
\[
 Q_i(X)=2^{-i}D_*(2^iX),\qquad
 U_m(X)=\frac1m\sum_{i=0}^{m-1}Q_i(X),\qquad
 f_Z(A)=U_m(A+Z)-U_m(A).
\]
By the increment bound, $0\le f_Z(A)\le B_Z$ and
$0\le Q_i(X)\le B_X$. A comparison with input $Z$,
outputs $Y,W$ and net contribution $v$ gives, for every $A$,
\[
 Q_i(A+2Y)+Q_i(A+2W)+2v\le 2Q_{i+1}(A+Z).
\]
Indeed take $2^{i+1}$ copies of the map and use $2^i A$
as each of the additional lists in \eqref{cutcontexts}
or \eqref{shearcontexts}.

The index is additive on
these copies at each prime. Upon summing, the endpoint
term on the right is $2(Q_m-Q_0)(A+Z)/m$ after
division by $m$. Thus
\begin{align*}
 f_Y(A)+f_Y(A+Y)+f_W(A)+f_W(A+W)+2v
 \le 2f_Z(A)+\frac{2(B_A+B_Z)}m .
\end{align*}

Fix finitely many such comparisons. Let $G_1,\ldots,G_l$
include all their output lists, and put
\[
 A=\sum_{j=1}^l a_jG_j,\qquad
 0\le a_j<N,\qquad
 h_{N,m}(Z)=\frac1{N^l}\sum_{(a_j)} f_Z(A).
\]
The $a_j$ are integers. For any $X$, averaging $f_X(A+G_j)$
instead of $f_X(A)$ changes the value by at most $B_X/N$,
by cancellation along the $j$-th coordinate. In particular
for every comparison in the family,
\begin{align*}
 h_{N,m}(Y)+h_{N,m}(W)+v
 &\le h_{N,m}(Z)+\frac{B_Y+B_W}{2N}
                    +\frac{B_Z+N\sum_j B_{G_j}}m .
\end{align*}
If $G_j=X$, then
\[
 \big|h_{N,m}(X+Z)-h_{N,m}(X)-h_{N,m}(Z)\big|
 \le B_Z/N
\]
by writing $f_{X+Z}(A)=f_X(A)+f_Z(A+X)$.
The same finite average therefore gives the cut
inequalities and additivity to arbitrary prescribed
accuracy, by including the required $X$ and taking
$m=N^2$, then increasing $N$.

By Tychonoff's theorem~\cite[Theorem~4.42]{folland},
$\prod_Z[0,B_Z]$ is compact, where $Z$ runs over all weighted lists. Require additivity and
all the cut comparisons with zero error, including
all real coordinate weights. Every finite family of these
closed conditions has a solution by taking a cluster
point with its lists $G_j$ fixed. The finite intersection
property gives one solution for all the conditions.
Include also the identifications of a product with two
blocks at the same weight. The finite differences
already satisfy these equalities.

The common weight translation and the finite symmetry
averages can now be taken as in the proof above. In
particular no choice of height depends on a truncation
of the sum over primes. One can also include the
comparisons with net contributions restricted to arbitrary finite
sets of primes, since the omitted indices are nonnegative,
and take their supremum with the height fixed.

\proofstep{Splitting the precision between the two outputs}
In fact the construction can start with bounded
precisions in each evaluation of the column functional. We give the local
inequality first. Fix $p$ and write $A_d$ for the
image of a closed integral object at depth $d$,
$\ell_d(A)=|A_d|_p$ and
\[
 \delta_j(A,B)=\ell_j(A)-\ell_j(B)\qquad(B\le A).
\]
Use the finite length and intersection rules of
Section~\ref{satproof}. If $A$ is pure, $P$ is a
coordinate projection and $K=A\cap\ker P$, then for
all nonnegative integers $s,t$,
\[
 \boxed{\delta_{s+t}(A,B)\ \ge\
       \delta_s(PA,PB)+\delta_t(K,B\cap K).}
\]
The sum of the depths is necessary. For example take
$A=\Z_p^2$, $P(x,y)=y$ and
$B=\Z_p(1,p^s)+\Z_p(p^t,0)$. The two terms on the
right are $s,t$. On the left $A/B$ is cyclic of
order $p^{s+t}$, by eliminating the first coordinate.
Thus $\delta_j(A,B)=\min(j,s+t)$.

To prove the inequality work at depth $h\ge s+t$.
Write $|\cdot|$ for length there and put
\[
 C=B_h+K_h,\qquad E=C+p^sA_h .
\]
By purity $A_h\cap\ker\pi_{h,s+t}=p^{s+t}A_h$,
where $\pi$ denotes truncation. Since $p^{s+t}A_h
\le p^t E$, we have
\begin{align*}
 \delta_{s+t}(A,B)
 &=|A_h|-|B_h+p^{s+t}A_h|\\
 &\ge |A_h|-|E|+|E|-|B_h+p^tE|.
\end{align*}
The first difference is at least $\delta_s(PA,PB)$ by
projection followed by truncation to $s$.

For $B_h\le C\le E$, multiplication by $p^t$ induces
a surjection
\[
 E/C\longrightarrow (B_h+p^tE)/(B_h+p^tC).
\]
Thus
\[
 |E|-|B_h+p^tE|\ge |C|-|B_h+p^tC|.
\]
This is the finite image inequality, so it holds also
for the finite intervals obtained by completion.
Now use modularity to obtain
\begin{align*}
 |E|-|B_h+p^tE|
 &\ge |C|-|B_h+p^t C|\\
 &=|K_h|-|(B_h\cap K_h)+p^tK_h|\\
 &\ge |K_t|-|\pi_{h,t}(B_h\cap K_h)|.
\end{align*}
At fixed $t$ the last image decreases to $(B\cap K)_t$
as $h$ increases. This proves the assertion. In general
one cannot put $(B\cap K)_h$ in place of the intersection
at the start of the argument.

\proofstep{Column scores at increasing depths}
Fix a finite set $\mathcal P$ of primes. In
\eqref{columnscore} replace $L_i$ by
\[
 L_{i,d}=\sum_{p\in\mathcal P}(\log p)\,
       \delta_d(W_i^\circ,W_{i-1}^\circ+v_i O).
\]
Denote the resulting supremum by $D_{\mathcal P,d}$.
The coordinate estimate for an initial product of steps
uses just the finite bound of Theorem~\ref{finiteorder}.
Indeed at spacing $d>0$ the sum of the truncated
losses is bounded by the length between the two
layered objects there.
At $d=0$ use any feasible allocation furnished at a positive
spacing. All truncated losses vanish, and the entropy expression
is nonnegative since $|v_{ji}|\ge1$ on nonzero entries and
$0\le w_{ji}\le1$. Thus the same calculation applies.
Thus the empty list has score zero and
\eqref{weightincrement} holds at every depth.

In the first procedure of \eqref{cutcontexts} apply the
boxed inequality to $A=W_i^\circ$ and
$B=W_{i-1}^\circ+v_i O$. Its kernel terms use
\[
 K=K_i^\circ,\qquad B\cap K=K_{i-1}^\circ+v_i O.
\]
For the second equality, intersect at a higher
precision with the kernel of the projection there.
The added column is killed by $P$, so it comes out of
the intersection by modularity. Truncate and let the
higher precision increase.

The projection terms
telescope at depth $s$ since $PB=P(W_{i-1}^\circ)$.
The second procedure on the retained block needs
only depth $t$, by monotonicity of the losses. The
integral shear of \eqref{shearcontexts} is invertible
at every depth. Consequently, in both comparisons,
\[
 D_{\mathcal P,s+t}(X+Y+Z)\ge
 D_{\mathcal P,t}(X+Z_1)+D_{\mathcal P,t}(Y+Z_2)
       +v_{\mathcal P,s}.
\]
Here $Z$ denotes the input and $Z_1,Z_2$ the outputs.

In the net contribution for the map $g$, use
\[
 \sum_{p\in\mathcal P}(\log p)\,\delta_s((gS)^\circ,gS^\circ)
\]
in place of the index, keeping all coordinate terms unchanged.
With $s=0$ the bounded increment proof now gives the
same $B_Z$ for every $\mathcal P,t$. In particular
the suprema are finite.

For a prescribed precision $s$ take
\[
          Q_i(X)=2^{-i}D_{\mathcal P,is}(2^i X).
\]
The comparison just proved at $t=is$ gives exactly
the inequality between $Q_i$ and $Q_{i+1}$ in the
finite average. For a finite family of requirements
take the union of their prime sets and the largest
of their prescribed precisions. All the net contributions can
only increase.

Thus the same compactness argument
gives one height for every finite set and every
depth. With the height fixed let $s$ increase for
each finite set, then take the supremum over those
sets. This also proves finiteness of the full index
in each comparison from the bounded increments.

\proofstep{One sequence of values of the column functional for all words}
There is a way to take the preceding limits with the
same sequence of prime sets, depths and multiplicities
for every comparison. Put
\begin{equation}\label{cofinalheight}
 \mathcal P_i=\{p:p\le i\},\qquad d_i=\frac{i(i+1)}2,\qquad
 Q_i(X)=2^{-i}D_{\mathcal P_i,d_i}(2^iX),\qquad i\ge0 .
\end{equation}
Fix a finite prime set $P$ and an integer $s\ge1$.
Write $v_{P,s}$ for the net contribution at this set and depth,
including the coordinate terms in \eqref{shearcontexts}.

For either operation, with input $Z$ and outputs $Y,W$,
\begin{equation}\label{cofinalgain}
 Q_i(A+2Y)+Q_i(A+2W)+2v_{P,s}\le2Q_{i+1}(A+Z)
\end{equation}
whenever $P\subseteq\mathcal P_i$ and $s\le i+1$.
Indeed use $2^{i+1}$ copies and attach $2^i A$ to
each output. Use depth $d_i$ in both output procedures
and depth $d_i+i+1=d_{i+1}$ on the input. The net contribution
at $\mathcal P_i,i+1$ is at least $v_{P,s}$.
Enlarging the prime set on the input to $\mathcal P_{i+1}$
can only raise the score. This proves \eqref{cofinalgain}
without requiring a maximizer in \eqref{columnscore}.

Fix a free ultrafilter $\mathcal U$ on the positive integers.
For every weighted list define
\[
 H(X)=\lim_{n\to\mathcal U}\frac1n\sum_{i=0}^{n-1}Q_i(X).
\]
The increments of each $Q_i$ are in $[0,B_X]$ on adding
$X$, by adding its copies successively. Also $Q_i(0)=0$.
Thus $H$ exists and has the same increment bounds.
With $A$ fixed, moving the right side of
\eqref{cofinalgain} back one place in this average contributes
at most $2(B_A+B_Z)/n$. Omitting any fixed initial
segment also contributes $o(1)$. Hence
\[
 H(A+2Y)+H(A+2W)+2v_{P,s}\le2H(A+Z).
\]
The argument also permits an error tending to zero in
\eqref{cofinalgain} for each fixed choice of all the data.

Permuting the weighted input blocks and applying the same
coordinate permutation to every column preserves each finite
precision loss. Thus $Q_i$ and $H$ are functions of the
multiset of weighted blocks. Apply the translation average
on this commutative monoid to $H(A+X)-H(A)$.
Additivity of the resulting $h_*$ gives
$h_*(Y)+h_*(W)+v_{P,s}\le h_*(Z)$. The order here
matters since the preceding endpoint error depends on $A$.
Average next over a common translation of the real
weights. In \eqref{shearcontexts} these weights are
$u,u,u+\log t$ on $Z,Y,W$ respectively, so the net contribution
does not change with $u$. For a finite list of coordinate
symmetries average the result over the finite group they
generate. Every translate satisfies the same inequalities
for the translated words.

For a fixed word the bound
from its construction by images and kernels is uniform
over these translates, since the matrices and the ranks
of the initial steps have not changed. A cluster point
over the finite lists is therefore invariant and still
satisfies every inequality. In particular for the
resulting $h$ and each $t>0$,
\[
 \begin{aligned}
 h(K)+h(I)&+\sum_{p\in P}(\log p)
       \big(s\,r(I)-\ell_s(gS^\circ)\big)\\
 &\le h(S)+\sum_j\log(1+tR_j)-r(I)\log t .
 \end{aligned}
\]
Use $\ell_s(gS^\circ)$ before saturation.

Let $s$
increase at fixed $P$, take the supremum over $P$
and then the infimum over $t$. For a projection use
the same argument without the coordinate terms. This gives
\eqref{weightedrowcost} and \eqref{freeprojection}
simultaneously. Only the finite column bounds and the
pure lift rules were used to choose the height.

\proofstep{The common supremum}
In fact the sequence in \eqref{cofinalheight} already
gives the homogenized function used in the first proof.
Write $H_0(X)=\sup_{d\ge1}D_*(dX)/d$ and denote the
preceding ultrafilter limit by $H_{\mathcal U}(X)$.
Then
\begin{equation}\label{cofinalidentity}
 Q_i(X)\ \uparrow\ H_0(X)=H_{\mathcal U}(X).
\end{equation}
Indeed reduction at a fixed depth commutes with products,
so two disjoint procedures at that depth may be juxtaposed.
Every term of the loss increases under enlargement of the
prime set and refinement of the depth. Consequently
\[
 2D_{\mathcal P_i,d_i}(2^i X)
 \le D_{\mathcal P_{i+1},d_{i+1}}(2^{i+1}X),
 \qquad
 Q_i(X)\le 2^{-i}D_*(2^iX)\le H_0(X).
\]
Fix $d$ and a procedure on $dX$ with score $s$.
Its score $s_i$ at $\mathcal P_i,d_i$ tends to $s$
by monotone convergence on its finitely many columns.
Repeat it $\lfloor 2^i/d\rfloor$ times and fill the
remaining copies by identity columns of nonnegative
score. Then
\[
 Q_i(X)\ge 2^{-i}\lfloor 2^i/d\rfloor s_i
 \quad\Longrightarrow\quad
 \lim_i Q_i(X)\ge s/d .
\]
Take both suprema. The ordinary limit is therefore $H_0(X)$, as is the limit
of its arithmetic means. We henceforth write $H$ for
this common function. The sequence of sets, depths and
multiplicities is independent of $X$, while convergence
is asserted separately for each list.

\proofstep{Cancellation of a finite family of comparisons}
We give a direct separation argument for the choice
of height, including the lower bounds
\begin{equation}\label{balancedheight}
                 \sum_{(S,a)\in X} h(S)\ge H(X)
                         \qquad\text{for every }X .
\end{equation}
For weighted lists $Z,Y$ and $v\in\R$ write
$Z\succeq_v Y$ here if for some list $C$
\[
 H(A+C+Z)\ge H(A+C+Y)+v \qquad\text{for every }A .
\]
These comparisons add. Use the sum of the two lists
$C$, replacing first one input and then the other.
By superadditivity $X\succeq_{H(X)}0$. By the increment
bound $0\succeq_{-B_S}(S,a)$. At a common weight
the two presentations of a product have identical
starting spaces and coordinate bounds. Thus
\[
 H(A+(S\oplus T,a))=H(A+(S,a)+(T,a)).
\]
The two comparisons of value zero give additivity. For a
step $U$, \eqref{weightincrement} gives $B_U=b(r(U))$.
Consequently the inequalities imposed below include
\[
 \begin{gathered}
 0\le H((S,a))\le h(S)\le B_S,\qquad h(U)\le b(r(U)),\\
 h(S\oplus T)=h(S)+h(T).
 \end{gathered}
\]

For an operation with input $Z$, outputs $Y,W$ and
net contribution $v$, the two-copy inequality for arbitrary lists
$X,T$ reads
\[
 H(X+T+2Z)\ge H(X+2Y)+H(T+2W)+2v .
\]
Take $X=A+2W$, $T=A+2Y$. By homogeneity,
\begin{equation}\label{scoreexchange}
 H(A+Y+W+Z)\ge H(A+2Y+2W)+v,
 \qquad Z\succeq_v Y+W .
\end{equation}
This applies to \eqref{cutcontexts} and \eqref{shearcontexts}
with the full indices. Every comparison here remains
valid on translating all its weights by one real number.
Indeed $H$ is unchanged since the auxiliary weights and
the $b_i$ in \eqref{columnscore} can be translated with
the input.

Write $[Z]$ for the list obtained by forgetting weights.
Impose $h([Z])-h([Y])\ge v$ for these comparisons,
where $h$ on an unweighted list denotes the sum of
the variables for its words. By the integral certificate
argument of Proposition~\ref{onedegree}, a finite
inconsistency would give, with repetitions,
\[
          \sum_j[Z_j]=\sum_j[Y_j],\qquad v=\sum_j v_j>0 .
\]
Match equal words on the two sides, counting occurrences.

For the $i$-th match let $a_i,b_i$ be its input and
output weights, $1\le i\le l$. If $l=0$, cancellation
in the defining inequality gives $v\le0$ immediately.
Otherwise take all $N^l$ translates of each comparison by
\[
              u(m)=\sum_i m_i(a_i-b_i),
                       \qquad m\in\{0,\ldots,N-1\}^l .
\]
Since $a_i+u(m)=b_i+u(m+{\bf e}_i)$, each match
cancels except on the two end faces in direction $i$.

This counts occurrences even if translation parameters
coincide. With $D$ the common part and $X,T$ the
unmatched input and output lists we obtain
\[
 D+X\succeq_{N^l v}D+T,\qquad
 N^l v\le H(C+D+X)-H(C+D+T)
       \le B_X=N^{l-1}\sum_i B_{S_i},
\]
where $S_i$ is the matched word and $C$ is the list
in the definition of this comparison. Let $N$ increase.
This contradicts $v>0$. Compactness of the intervals
$[0,B_S]$ gives one solution for every list and every
weight.

The symmetry average of Proposition~\ref{onedegree}
preserves \eqref{balancedheight} since transporting a
procedure and transporting it back give $H(gX)=H(X)$.
For the first proof let $T_uX$ add $u$ to every
weight of $X$. Superadditivity gives
$H(A+T_uX)-H(A)\ge H(T_uX)=H(X)$ for every $A,u$.
First average in $A$ to obtain $h_*(T_uX)\ge H(X)$.
If $M$ denotes the translation invariant average on
$\R$, the height $h_0$ before averaging over symmetries
therefore satisfies
\begin{equation}\label{mixedtagbound}
 \sum_{(S,a)\in X}h_0(S)
 =M_u\sum_{(S,a)\in X}h_*((S,a+u))
 =M_u h_*(T_uX)\ge H(X).
\end{equation}

In the first equality use translation invariance
separately for each of the finitely many summands.
The inequality uses a common $u$, preserving all
weight differences. Finally apply the same estimate
to each translate of the whole list by a coordinate
symmetry and use $H(gX)=H(X)$.

\subsection{Sums and intersections of flags}
\sectionopening{In this subsection, we apply Theorem~\ref{weightedcut} to sums and intersections of flags, keeping track of the rank added at each level.}

We refine \eqref{hsubmod} for the very height just
constructed. The improvement is significant when one space
adds little rank to the other. Write
\[
 \mathcal E(a,t)=a\,b(t/a)\quad(0\le t\le a,\ a>0),
             \qquad \mathcal E(0,0)=0
\]
with $b$ the binary entropy. For words $U,V$ in $n$
coordinates put $I=U+V$, $K=U\cap V$, $u=r(U)$,
$v=r(V)$, $w=r(I)$ and
\[
  \mathcal D(U,V)=\mathcal L(P,U\oplus V),
                        \qquad P(x,y)=x+y .
\]
Thus the local quotient is $I^\circ/(U^\circ+V^\circ)$
with the usual length normalization.

\begin{theorem}\label{entropymerge}
Choose the height by the two averages in the proof of
Theorem~\ref{weightedcut}, or include the comparisons below
in the finite cancellation argument for \eqref{balancedheight}.
For this same height and its extension \eqref{hregular} one has
\begin{align}
 &h(I)+h(K)+\mathcal D(U,V)\notag\\
 &\qquad\le h(U)+h(V)
   +\min\{\mathcal E(n-u,w-u),\mathcal E(n-v,w-v)\}.
 \label{sumprice}
\end{align}
\end{theorem}
\begin{proof}
Work first over $\Q$. Apply the two procedures of
\eqref{cutcontexts} to
\[
             S=\{(x+y,y):x\in U,\ y\in V\}.
\]
With projection onto the first block the two outputs
are $K$ in the second block and $I$ in the first.

The integral shear and its inverse carry pure objects
to pure objects, so the net contribution is exactly $\mathcal D(U,V)$.
Allow coordinate weights $a$ on the first block and $b'$ on
the second. The proof of \eqref{cutcontexts} still
works with these separate bounds, counting the constant
terms with the output weights. Explicitly, run the
$K$ procedure to fill the discarded block, then run
the $I$ procedure. The projection terms in the first
procedure telescope as there. The constant contributed
by the two outputs is $a(n-w)+b'(n-r(K))$.

Apply $(z,y)\mapsto(z-y,y)$ to the starting space
and all added columns. All increments and local
lengths are unchanged. The starting space becomes
$U\oplus V$. The absolute coordinate bounds become at most
$\e^{-a}+\e^{-b'}$ and $\e^{-b'}$, respectively.
Write $s=b'-a$, $l=\log(1+\e^{-s})$. The new input
weights $a-l,b'$ therefore work, and the difference
of constant terms is
\[
 (a-l)(n-u)+b'(n-v)-a(n-w)-b'(n-r(K))
             =-(n-u)l-s(w-u).
\]

In particular for arbitrary additional lists $X,Y$,
\begin{align*}
 D_*(X+Y+(U,a-l)+(V,b'))\ \ge{}&
 D_*(X+(K,b'))+D_*(Y+(I,a))\\
 &+\mathcal D(U,V)-(n-u)l-s(w-u).
\end{align*}
Here the shear is the identity on the additional lists
and the auxiliary coordinates. Pass to many disjoint copies,
then to two copies with the same additional list on
each side, exactly as after \eqref{shearcontexts}.
The mean over lists gives the comparison for $h_*$.
A common translation leaves $s,l$ fixed. Taking the
second mean and the symmetry average proves the
inequality for the original $h$ at every real $s$.

For the finite cancellation proof, use \eqref{scoreexchange}
with $Z=(U,a-l)+(V,b')$, outputs $(K,b')$ and $(I,a)$,
and
\[
 v=\mathcal D(U,V)-(n-u)l-s(w-u).
\]
The comparison holds after every common translation of
the weights. Thus it may be imposed for each $s$ and both
orders of $U,V$ in the same finite systems.

With $A=n-u$, $t=w-u$ use
\[
 \inf_s\{A\log(1+\e^{-s})+st\}=\mathcal E(A,t).
\]
For $0<t<A$ take $\e^{-s}=t/(A-t)$ and at the endpoints
take limits. Exchange $U,V$ for the other bound.
Over $L$ use restriction of scalars on every conjugate.
The operation $P$ remains coordinate addition, both
arguments of $\mathcal E$ multiply by $d$, and the
full index averages by \eqref{fieldweights} as in
Section~\ref{commonheight}. The homogeneity of $\mathcal E$
and \eqref{hregular} give \eqref{sumprice}.
\end{proof}

\Needspace{4\baselineskip}\proofstep{Addition without a common mesh}
Use the modified height for the local tests of
\eqref{indexlocal}. Take any further finite set $S'$
of unramified embeddings at primes away from these
tests, with weights as in \eqref{jointbox}. Write
$r_\iota$ for reduction and $\mathfrak d$ for the
integrated rank distance of \eqref{meanrankdist}.
For $0<a\le b$ put
\[
             C(a,b)=a(10+3\log(b/a)),\qquad C(0,b)=0.
\]

\begin{theorem}\label{meshfree}
Let $x,y$ be finite word flags of arbitrary real
weights. Write $a\le b$ for their two widths, each
the difference between largest and smallest weights.
Then
\begin{align}
 H_\nu(x\boxplus y)
 &+\frac12\sum_{\iota\in S'}\omega_\iota
  \mathfrak d\big(r_\iota(x\boxplus y),
                    r_\iota x\boxplus r_\iota y\big)\notag\\
 &\le H_\nu(x)+H_\nu(y)+C(a,b).
 \label{widthprice}
\end{align}
In particular $C(a,b)\le10b$. All constants are
independent of the field, the number of steps and
the precision of their weights.
\end{theorem}
\begin{proof}
For the comparison $(U,V)\mapsto(I,K)$ the two
rank errors at $\iota$ sum to $2\delta_\iota(U,V)$
as in Proposition~\ref{treeheight}.

The full index
in \eqref{sumprice} covers $\delta_\iota$ at the
additional places by \eqref{embedloss} and
\eqref{indexlocal} at the original places. Thus the
same comparison holds for $h_\nu$, retaining the
weighted half sum of both errors. Rank errors
propagated through a comparison can only decrease
in total, by the intersection argument of
Proposition~\ref{treeheight}. We may therefore sum
the errors of a sequence of comparisons in which
each intermediate output is used once.

First translate to nonnegative integral weights, of
widths $M\le N$. A constant summand merely translates,
so take $M\ge1$. We shall use the following estimate
on any group of $l\ge1$ comparisons. If the chosen
directed rank increments $t_i=r(U_i+V_i)-r(U_i)$
sum to at most one, their total error is at most
\begin{equation}\label{batchentropy}
 \sum_i\mathcal E(1-r(U_i),t_i)
 \le\sum_i t_i\log(\e/t_i)\le 1+\log l .
\end{equation}
Indeed $\mathcal E(A,t)\le t\log(\e A/t)$ for $t>0$.
Use concavity and the increase of $T\log(\e l/T)$
on $0<T\le1$ for $T=\sum_i t_i$, with zero terms
omitted.

When the shorter flag has width one, denote its
positive step by $V$. Write $X_i$ for the longer
flag's steps, $X_0=\top$. For $i=1,\ldots,N$ compare
$X_i$ with $V\cap X_{i-1}$. The sum is the required
step at $i$ by \eqref{gridflag}, and the intersection
$V\cap X_i$ continues to the next comparison, ending
as the step at $N+1$. The increments are
\[
               r(V\cap X_{i-1})-r(V\cap X_i).
\]
They telescope. This gives $1+\log N$ for this case.

In general split into floor and ceiling halves as
in the proof of \eqref{meshadd}. With $U,V$ there
the comparisons are of $U(i)$ with $V(i+1)$.
For either pair of widths at most $n$ they number
at most $n+1$. Since $V(i+1)\subseteq U(i-1)$,
their directed increments sum to at most
$\sum_i(r(U(i-1))-r(U(i)))\le1$. Thus a whole
recombination contributes at most $1+\log(n+1)$.

Use $j=\lceil\log_2 M\rceil$ subdivisions in depth.
At level $l<j$ there are at most $2^l$ recombinations
with widths at most $\lceil N/2^l\rceil$. At level
$j$ the smaller input has width at most one and it
is nonconstant at most $M$ times since widths add
under the subdivision. With $B=1+\log(3N/M)$ the
total error is bounded by
\[
 MB+\sum_{l<j}2^l\big(B+(j-l)\log2\big)
 \le M(3B+4\log2)\le C(M,N).
\]
Here $\lceil N/2^l\rceil+1\le3N/2^l$ for $l<j$,
and $\sum_{i\ge1}i/2^i=2$. Summing all comparisons
cancels the intermediate heights and gives
\eqref{widthprice} by the error propagation above.

Scale to a common mesh and approximate arbitrary
weights by rounding down to meshes tending to zero.
For each fixed flag the integrated height converges
since the steps are fixed between the finitely many
weights. For the sum, every step is a sum of some of
the finitely many intersections of the original steps.

Outside the finite set of pairwise weight sums the
rounded step eventually agrees with the original one.
All these heights are bounded on this finite set of
objects, and the ranges stay bounded. The same argument
works after reduction and for the distance integral.
Pass to the limit by bounded convergence. Finally
$C(a,b)$ increases with $a$ up to $b$.
\end{proof}

For example the right side of \eqref{treeheightloss}
can now use $\sum_v C(a_v,b_v)$ as a bound for the total increase,
where $a_v\le b_v$ are the widths of the two summands at $v$.
Apply \eqref{widthprice} at each vertex and use
contraction for $\mathfrak d$ as before. In
Proposition~\ref{lowerIndependent} the average of
the two translated copies contributes $O(R)$ at each
halving, independently of the shrinking mesh.
This replaces the height loss there by
$O(1+R\log(2R/\delta))$.

\Needspace{4\baselineskip}\proofstep{The bound for two nearby flags}
For $0\le t\le W$ put
\[
 \Psi_W(t)=t\log(\e W/t)\quad(t>0),\qquad \Psi_W(0)=0 .
\]
It is increasing and homogeneous jointly in $W,t$.
The next estimate uses both orders of the shear in
Theorem~\ref{entropymerge}.

\begin{theorem}\label{closeprice}
In \eqref{widthprice} suppose all weights of the two
flags lie in an interval of length $W$. One may replace
$C(a,b)$ on the right by
\begin{equation}\label{closecost}
                   O\big(\Psi_W(\mathfrak d(x,y))\big)
\end{equation}
with an absolute implied constant. In particular
the loss is zero for identical flags.
\end{theorem}
\begin{proof}
Start with integral weights in $[0,N]$, $N\ge1$,
and set $L_0=2^k$, $k=\lceil\log_2 N\rceil$.

Take the full binary subdivision to depth $k$.
All calculations of rank increments can be made on
the original two-flag grid of \eqref{gridflag}.
Indeed each intermediate step is a union of lower
sets in the increasing grid, with intersections and
sums calculated as intersections and unions of sets.
Write $a,b$ for the two initial integer weights on
a random cell with probability its rank increment.
Then $D=\mathbb E|a-b|=\mathfrak d(x,y)$.

At a vertex with current weights $a',b'$ write
\[
 u=\lfloor a'/2\rfloor+\lfloor b'/2\rfloor,\qquad
 v=\lceil a'/2\rceil+\lceil b'/2\rceil .
\]
For the comparison at $i$ of $U(i)$ and $V(i+1)$
in Section~\ref{heightaddition}, choose the increment
in \eqref{sumprice} according to the parity of $i$.
\[
 \begin{array}{c|c|c}
 i&\text{rank increment}&\text{event on the grid}\\ \hline
 \text{even}&r(U(i)+V(i+1))-r(U(i))&u=i-1,\ v=i+1\\
 \text{odd}&r(U(i)+V(i+1))-r(V(i+1))&u=v=i .
 \end{array}
\]
The event description follows from $u\le v\le u+2$.

For a given cell at most one event occurs as $i$
varies. In either event $a'-b'\equiv2\bmod4$.
Indeed in the first case both weights are odd and
$\lfloor a'/2\rfloor+\lfloor b'/2\rfloor$ is odd.
In the second case both weights are even and the same
sum is again odd. In particular an internal comparison
requires $|a'-b'|\ge2$. At a leaf the two weights
belong to $\{0,1\}$. The single comparison there contributes
at most the mass of the unequal pairs in rank increments.

At depth $l$ put $m=2^l$. The $m$ pairs of current
weights on the cell are precisely
\[
 \left(\left\lfloor\frac{a+r}m\right\rfloor,
       \left\lfloor\frac{b+r}m\right\rfloor\right),
                 \qquad 0\le r<m .
\]
Indeed halving sends $r$ to $r$ and $r+m$ at
denominator $2m$. Put $\Delta=|a-b|$.
The absolute differences are $\lfloor\Delta/m\rfloor$
or $\lceil\Delta/m\rceil$ and sum to $\Delta$.
Thus the number at least two is
\[
 \min\{m,(\Delta-m)_+\}
             =(\Delta-m)_+-(\Delta-2m)_+ .
\]
At the leaves the number of unequal pairs is $\Delta$.
Consequently the total chosen rank increase $T_l$
at each depth satisfies
\begin{equation}\label{levelmass}
 \begin{aligned}
 T_l&\le\mathbb E\big((\Delta-2^l)_+-(\Delta-2^{l+1})_+\big)
                                      &&(l<k),\\
 T_k&\le D,\qquad
 \sum_{l=0}^k T_l\le D+\mathbb E(\Delta-1)_+\le2D .
 \end{aligned}
\end{equation}
There are at most $2L_0$ comparisons at each depth,
since each vertex uses at most $L_0/m+1$.
By the concavity argument of \eqref{batchentropy}
the error at depth $l$ is at most
$T_l\log(2\e L_0/T_l)$, interpreted as zero at zero.

For $D>0$ sum first over $2^l\le D$, using $T_l\le2^l$
and monotonicity of the error bound. With $m_0$
the largest such power, if any, the sum is at most
\[
           2m_0\big(\log(2\e L_0/m_0)+\log2\big).
\]
This is $O(D\log(\e L_0/D))$ since $D/2<m_0\le D$
when these depths occur. On the remaining at most
$1+\log_2(L_0/D)$ depths use
\[
 T_l\log(2\e L_0/T_l)
 \le T_l\log(2\e L_0/D)+D/\e .
\]
The first terms sum to at most $2D\log(2\e L_0/D)$
by \eqref{levelmass}. Since $N\le L_0<2N$ this
proves \eqref{closecost}. For $D=0$ use
\eqref{levelmass} directly. Error propagation and
the passage to real weights are as in
Theorem~\ref{meshfree}, now rounding both flags
from a common lower endpoint. All bounds are
homogeneous and $\Psi_W$ is continuous at zero.
\end{proof}

\begin{corollary}\label{closeindependent}
In Proposition~\ref{lowerIndependent} the same $S_1$
works for every finite word flag $x$ satisfying the
stated support, range and projection constraints,
without a mesh condition on $x$. For
$\sigma^2=|x|^2-|\Pi x|^2$ one has
\begin{equation}\label{independentprice}
 H(S_1\boxplus x)\ge H(S_1)-O(1+\Psi_R(\sigma)).
\end{equation}
In particular the error is $O(1+R)$ uniformly in the
mesh of $S_1$ and the size of the height bound $B$.
\end{corollary}
\begin{proof}
Choose $S_1$ by \eqref{quasimin} as before.

For the
copies $v_j,v'_j$ in that proof put
$X_j=S_1\boxplus v_j$, $X'_j=S_1\boxplus v'_j$.
The two translates have equal height, with midpoint
$X_{j+1}$ by \eqref{mixedsupport}. Their weights
lie in $[-3R,3R]$. By \eqref{exactdisjoint} and
the norm calculation there,
\[
 \mathfrak d(X_j,X'_j)\le d(X_j,X'_j)
     \le d(v_j,v'_j)=2^{(1-j)/2}\sigma .
\]
Apply Theorem~\ref{closeprice} with no local terms
and divide by two.

The total possible height increase
at all halvings is at most a constant times
\[
 \sum_{j\ge0}\Psi_{6R}(2^{(1-j)/2}\sigma)
                        \ll \Psi_R(\sigma),
\]
since $\sum_{j\ge0}(j+1)^2 2^{-j/2}<\infty$.

The rounding argument of Lemma~\ref{heightmeshrule} uses only
the finitely many jumps. For a real jump $a$ the rounded value
$\delta\lfloor(a+\theta)/\delta\rfloor$, with $\theta$ uniform
on $[0,\delta)$, has mean $a$ and differs from $a$ by at most
$\delta$. Thus the expected lengths of the successive constant
intervals are unchanged, even when some rounded jumps coincide.
An offset with no increase of ordinary height therefore exists.
With the same offset at all jumps the order is preserved.
If $w_a$ is the rank drop at $a$, the squared distance
to the rounded flag is at most $\delta^2\sum_a w_a=\delta^2$.
Clipping at $\delta\lfloor(R+1)/\delta\rfloor$ fixes $S_1$
and removes only intervals of nonnegative ordinary height.

At the last step round to the prescribed mesh and
clip as in Proposition~\ref{lowerIndependent}.
This is the only use of the mesh. The rounded $w$
still has $s\,d(w,S_1)\le3$ in \eqref{quasimin},
proving \eqref{independentprice}.
\end{proof}

\subsection{Correction and centering}

\sectionopening{In this subsection, we combine Theorems~\ref{meshfree} and~\ref{closeprice} to control the height of a correction to the invariant projection.}

\begin{theorem}\label{onecorrection}
Use the finite word flags and heights of
Theorems~\ref{meshfree} and~\ref{closeprice}, with
the field symmetries, density and disjoint copies of
Section~\ref{fixedproj}. Write $B_j$ for the restriction
of $B_\nu$ to $\mathcal P_j$. Suppose $S_0,y,f$ are
centered finite word flags with weights in $[-R,R]$,
$R>0$. Only $S_0$ has to be supported off the joint
support $I$ of $y,f$. For $U_0=S_0\boxplus y$ one has
\begin{equation}\label{lastcorrection}
 \begin{split}
 0\le{}&H_\nu(y)+H(f)-B_\nu(S_0)+B_1(U_0)\\
       &+B_2(U_0\boxplus f)-B_2(f)+O_L(R).
 \end{split}
\end{equation}
The constant is independent of the local tests, the
three heights and the projections of the flags.
\end{theorem}
\begin{proof}
Put $x=y\boxplus f$. Use the fixed list $T_j$ in
Section~\ref{fixedproj} off $I$, with the exact real
coefficients there, to form a centered word flag $\phi$
such that
\[
 \Pi\phi=-\Pi x,\qquad
 R(\phi)+H(\phi)\ll_L|\Pi x|\le 2R .
\]
The list can also avoid $S_0$. Enlarge $I$ to include
the support of $\phi$. Put $z=x\boxplus\phi$, so
$\Pi z=0$ by \eqref{projcoord} and $R(z)\ll_L R$.

For $t\ge1$ minimize
$H(w)+t\,d(w,S_0)$ to within $1/t$ among centered
finite word flags off $I$ of width at most $2R$.
Denote a choice by $S_t$. By comparison with $S_0$
and then with any competitor $w$,
\begin{align}
 d(S_t,S_0)&\le (H(S_0)+1/t)/t,\notag\\
 H(S_t)&\le H(w)+1/t+t\,d(w,S_t).
 \label{widthcompetitor}
\end{align}
Here $H\ge0$. All weights of $S_t$ lie
in $[-2R,2R]$ since its mean vanishes.

Move $z$ to a copy $v_0$ off $I$ and $S_t$ and
iterate $v_{j+1}=\operatorname{mid}(v_j,v'_j)$,
with $v'_j$ a fresh copy off all coordinates used
so far. For $X_j=S_t\boxplus v_j$ and
$X'_j=S_t\boxplus v'_j$, the calculation in
Corollary~\ref{closeindependent} gives
\begin{align*}
 |v_j|&=2^{-j/2}|z|,\qquad
 X_{j+1}=\operatorname{mid}(X_j,X'_j),\\
 H(X_j)&=H(X'_j),\qquad
 \mathfrak d(X_j,X'_j)\le 2^{(1-j)/2}|z|.
\end{align*}
Indeed the invariant part is zero for every copy
by \eqref{projcoord}, the two copies are orthogonal
by \eqref{exactdisjoint}, and translation by $S_t$
preserves their midpoint by \eqref{mixedsupport}
and \eqref{conemetric}. All the translated weights
lie in a common interval of length $W\ll_L R$.
By \eqref{closecost} and homogeneity,
\[
 H(X_j)\le H(S_t\boxplus z)
 +O_L\left(R\sum_{i\ge0}2^{-i/2}(1+i)^2\right).
\]
For example take $W=4R+2R(z)$, so the arguments
$2^{(1-i)/2}|z|$ lie in $[0,W]$.

Clip $X_j$ to the interval from the least to the
greatest weight of $S_t$ and center. The result
$w_j$ is admissible in \eqref{widthcompetitor},
since the copies used in $X_j$ are off $I$.
Clipping deletes nonnegative step terms and
centering preserves height. Both operations
contract distances and fix $S_t$, whence
\[
 H(w_j)\le H(X_j),\qquad
 d(w_j,S_t)\le d(X_j,S_t)\le 2^{-j/2}|z|.
\]
Letting $j\to\infty$ for this fixed $t$ yields
\[
 H(S_t)\le H(S_t\boxplus z)+O_L(R)+1/t .
\]

Set $U_t=S_t\boxplus y$, $V_t=U_t\boxplus f$.
Twice using \eqref{mixedsupport} gives
$S_t\boxplus z=V_t\boxplus\phi$. Apply
\eqref{widthprice} successively with all places,
with only $\mathcal P_2$, and with no places.
Every width is $O_L(R)$, so
\begin{align*}
 H(U_t)-B_\nu(U_t)
 &\le H(S_t)-B_\nu(S_t)+H_\nu(y)+O(R),\\
 H(V_t)-B_2(V_t)
 &\le H(U_t)-B_2(U_t)+H(f)-B_2(f)+O(R),\\
 H(S_t\boxplus z)&\le H(V_t)+H(\phi)+O_L(R).
\end{align*}
In particular no local pairing with $\phi$ occurs.
Add these inequalities to the preceding bound for
$H(S_t)$. All heights involving $S_t$ cancel.
Now send $t\to\infty$ by \eqref{lipschitz} and
nonexpansion in each variable of $\boxplus$.
This proves \eqref{lastcorrection} without any
continuity assertion for $H$.
\end{proof}

\begin{corollary}\label{onelower}
In the same setting let $y_A,y_B,\phi_1,\phi_2,f,S_0$
be centered finite word flags of range at most $R$,
the last on separate coordinates. Suppose
\begin{align*}
 d(y_j,p_j)&\le E\quad(j=A,B),&
 d(\phi_i,\Phi_i)&\le\delta_0\quad(i=1,2),\\
 d(f,\rho F_*)&\le\delta_0,& d(S_0,S)&\le\delta_0,\\
 H(\phi_i)&\le b_\Phi,&H(f)&\le b_F .
\end{align*}
Take $p_A,p_B,\Phi_1,\Phi_2,F_*,S,\widehat y$ in the
centered cone.

Assume $\rho>0$, $a_2\ge0$ and $B_\nu(S)\ge0$, with
$\nu_\iota=\jmath(a_2F_*)$ on $\mathcal P_2$ and
\[
 d\big((p_A\boxplus(p_B\boxplus\Phi_1))\boxplus\Phi_2,
       \widehat y\big)\le E_0,\qquad Y_*=S\boxplus\widehat y .
\]

Then the lower comparison of Section~\ref{heights} holds,
namely
\[
\begin{aligned}
0\le{}&H_\nu(y_A)+H_\nu(y_B)-B_\nu(\Phi_1)-B_\nu(\Phi_2)
 +\sum_{\mathcal P_1}\omega_\iota b_\iota(Y_*,\nu_\iota)\\
 &+\sum_{\mathcal P_2}\omega_\iota a_2
 \left((Y_*,F_*)_0+\frac{|Y_*|^2}{2\rho}\right)+\mathcal E',
\end{aligned}
\]
with $\mathcal E'$ bounded by
\begin{equation}\label{oneallowance}
 2b_\Phi+b_F+O_L(R)+(2E+E_0+8\delta_0)r_\nu .
\end{equation}
\end{corollary}
\begin{proof}
Take $y=(y_A\boxplus(y_B\boxplus\phi_1))\boxplus\phi_2$.
The three applications of \eqref{widthprice} give
\begin{align*}
 H_\nu(y)&\le H_\nu(y_A)+H_\nu(y_B)
 -B_\nu(\Phi_1)-B_\nu(\Phi_2)
 +2b_\Phi+O(R)+2\delta_0r_\nu,\\
 R(y)&\le4R,\qquad d(y,\widehat y)\le2E+E_0+2\delta_0 .
\end{align*}

For the last bounds use addition of ranges and
nonexpansion in each variable. In \eqref{lastcorrection}
with range $4R$, replace $S_0$ by $S$ in the negative
pairing with error $\delta_0 r_\nu$. Replacing $U_0$
by $Y_*$ in the two positive pairings contributes at most
$(2E+E_0+3\delta_0)r_\nu$ in total since their sets
of places are disjoint. Replacing $f$ by $\rho F_*$
in the two local terms contributes $2\delta_0 r_\nu$.

Finally use \eqref{rhodiff} in the form
\[
 B_2(Y_*\boxplus\rho F_*)-B_2(\rho F_*)
 \le\sum_{\mathcal P_2}\omega_\iota a_2
 \left((Y_*,F_*)_0+\frac{|Y_*|^2}{2\rho}\right).
\]
Adding the errors gives \eqref{oneallowance}.
\end{proof}

\begin{lemma}\label{contractprojection}
Under the assumptions of Theorem~\ref{onecorrection}
let $x$ be a centered finite word flag with weights
in $[-R,R]$ on a finite block $I$. Given $0<\lambda\le1$
there is a centered finite word flag $u$ with
\begin{align}
 \Pi u&=0,\qquad R(u)\ll_L R,\qquad H(u)\le H(x)+O_L(R),
 \notag\\
 d(u,J)^2&\le d(x,J)^2-(1-\lambda)|\Pi x|^2
 \label{contractgain}
\end{align}
simultaneously for all $J$ fixed over $I$ with $\Pi J=0$.

The extra support of $u$ may avoid any prescribed
finite set, and the constants are uniform in $\lambda$.
\end{lemma}
\begin{proof}
Put $\theta=|\Pi x|$. If $\theta=0$ use $u=x$.
Otherwise start with the flag $v_0$ of Section~\ref{fixedproj}
off $I$ having
\[
 \Pi v_0=-\Pi x,\qquad R(v_0)\le8d^2\theta,\qquad
 H(v_0)\ll_L\theta .
\]
Here $d$ in the coefficient is the field degree.
Recursively take the midpoint $v_{i+1}$ of $v_i$
and its disjoint copy $v'_i$.

By \eqref{exactdisjoint}
and \eqref{projcoord},
\[
 \Pi v_i=-\Pi x,\qquad
 |v_i|^2=\theta^2+2^{-i}(|v_0|^2-\theta^2),\qquad
 d(v_i,v'_i)^2=2^{1-i}(|v_0|^2-\theta^2).
\]
All weights remain in $[-8d^2\theta,8d^2\theta]$.
Equation~\eqref{closecost} and permutation invariance
give
\[
 H(v_{i+1})\le H(v_i)+
 O_L\big(\theta\,2^{-i/2}(1+i)^2\big),
 \qquad \sup_i H(v_i)\ll_L\theta .
\]
Take $2^i\ge64d^4/\lambda$ and $u=x\boxplus v_i$.

The height bound follows from \eqref{widthprice}.
Since $(v_i,x)_0=-\theta^2$ and $(v_i,J)_0=0$
by disjointness, \eqref{super} gives
\[
 d(u,J)^2\le d(x,J)^2+|v_i|^2-2\theta^2
           \le d(x,J)^2-(1-\lambda)\theta^2 .
\]
All choices can be made before $J$.
\end{proof}

\begin{theorem}\label{linearcopies}
Assume the hypotheses of Proposition~\ref{manydebit}
and Lemma~\ref{contractprojection}. Suppose each $J_l$
has a centered finite word approximant $x_l$ of
range at most $R$, height at most $U_j$ and
distance at most $e$. Assume that \eqref{closecost} holds for the ordinary
height and for the modified heights attached to the
tests $\nu'_\iota$ of \eqref{jointgain}, with uniform
constants. After the projection corrections choose one
fresh auxiliary factor per place, common to all the copies
and disjoint from the union of their enlarged supports.
For the original tests one may then choose a single $y_j$ with
\begin{align}
 \Pi y_j&=0,\qquad
 d\left(y_j,\mathop{\boxplus}_l J_l\right)\le\sqrt N e,
 \qquad R(y_j)\ll_L NR,\notag\\
 H(y_j)&\le NU_j+O_L(NR),\notag\\
 H_\nu(y_j)&\le NU_j+O_L(NR)
 -\sum_\iota\omega_\iota
 \left(N\gamma_\iota-
 [Ne+\sqrt N(\zeta+e)]\rho_\iota\right).
 \label{linearcopycost}
\end{align}
\end{theorem}
\begin{proof}
Move the additional coordinates of the $x_l$ to
disjoint blocks as in Proposition~\ref{manydebit}.
Include the entire input for $J_l$ in its block.
Use Lemma~\ref{contractprojection} with $\lambda=1$
on each block, keeping all enlarged blocks disjoint.
For the resulting $u_l$ the distance to $J_l$ is
at most $e$. Choose the auxiliary inputs off all the
enlarged blocks. Thus \eqref{jointgain} holds with
$y_l=u_l$.

Pad to $M$ leaves, the least power of two at least
$N$, with zero flags. Add in a balanced binary tree.
Each node has projection zero by
\eqref{projcoord} and, by \eqref{exactdisjoint},
squared norm equal to the sum
of the squared norms of its leaves. The root $y_j$
is independent of the grouping by Section~\ref{fixedproj}.
Equation~\eqref{producterror} at zero projection error
gives the first line and $|y_j|\le\sqrt N(\zeta+e)$.

Two sibling sums $v,w$ with $n=2^a$ leaves each
have weights bounded by $C_L nR$, and
\[
 \mathfrak d(v,w)\le d(v,w)
       =\big(|v|^2+|w|^2\big)^{1/2}
       \le C_L\sqrt{2n}\,R .
\]
Use \eqref{closecost} with $W=2C_L nR$ at each of
the $M/(2n)$ nodes joining such siblings, once
for ordinary height and separately for the same
modified height $H_{\nu'}$ throughout the tree.
The total loss in either estimate is
\[
 \ll_L \sum_{2^a<M}\frac M{2^{a+1}}\,
                   2^{a/2}R(1+a)^2\ll_L NR .
\]
Thus $H(y_j)\le NU_j+O_L(NR)$ and
\[
 H_{\nu'}(y_j)\le NU_j+O_L(NR)-
       N\sum_\iota\omega_\iota(\gamma_\iota-e\rho_\iota).
\]
Returning to $\nu$ contributes at most
$|y_j|\sum_\iota\omega_\iota\rho_\iota$ by the
Lipschitz estimate in the second argument. This
proves \eqref{linearcopycost}.
\end{proof}

Center the approximants in Lemma~\ref{globaldistance}.
Translation preserves their ordinary heights, and centering
contracts distance to the centered targets. Their weights
now lie in $[-2S^3,2S^3]$. Thus with $R=2S^3$ and
$e=\epsilon\sqrt k$ the distance is at most
$\epsilon\sqrt{kN}$. The term $NR$ is absorbed by
$\beta$ by the same choice of scales as in
Proposition~\ref{manydebit}. For the remaining errors use
\[
 e\rho_\iota\le 10k\epsilon s_\iota^*\sqrt z,\qquad
 (\zeta+e)\rho_\iota/\sqrt N\ll k\beta/T_1
\]
by $N\ge T_1^9$, $k,z\le T_1$. Consequently
\eqref{debit} and Corollary~\ref{onelower} can be
used together with no rounding of the sums.

\subsection{Second moments and relative heights}
\sectionopening{In this subsection, we refine the addition estimate of Theorem~\ref{meshfree} by measuring the second moments of the weights about a common level.}

Very large weights on small subobjects need not
determine the contribution of addition. We keep the position
of a comparison as well as its depth.

\begin{theorem}\label{momentmerge}
In Theorem~\ref{meshfree} let $a,b$ be the weights
on the common grid. Put $\Delta=|a-b|$, $D=\mathbb E\Delta$
and, for any real $c$,
\[
 R_c=|a-c|+|b-c|,\qquad
 \sigma_c=(\mathbb E|a-c|^2)^{1/2}+(\mathbb E|b-c|^2)^{1/2}.
\]
In \eqref{widthprice}, including the additional
reduction errors there, $C(a,b)$ may be replaced by
an absolute constant times
\[
 D+\mathbb E\left[\Delta\log(1+R_c/D)\right]
                      \ll D\log(\e\sigma_c/D) .
\]
Both quantities are taken to be zero for $D=0$.

In particular the error is $O(|x|+|y|)$.
\end{theorem}
\begin{proof}
For $D>0$, Jensen with density $\Delta/D$ gives
\[
 \mathbb E\left[\Delta\log(1+R_c/D)\right]
 \le D\log(1+\mathbb E(\Delta R_c)/D^2)
 \le D\log(1+\sigma_c^2/D^2).
\]
Here $D\le\sigma_c$, so it remains to prove the first
bound. Work with the integer subdivision of
Theorem~\ref{closeprice}, translating $c$ by the same
amount as the two flags.

At an internal vertex with $m=2^l$ and offset
$0\le r<m$, assign position $z=mi-r$ to comparison
$i$. Given $m,z$ the comparison is unique. On a cell
contributing to it we have $m<\Delta$ and
\[
 u=\left\lfloor\frac{a+r}{2m}\right\rfloor+
   \left\lfloor\frac{b+r}{2m}\right\rfloor,\qquad
 i\in\{u,u+1\}.
\]
Consequently $|z-(a+b)/2|\le2m$, so $|z-c|\le3R_c$.
For a leaf use the separate index $m=0$ and
$z=L_0-r$. At a contributing leaf $z$ lies between $a,b$.
In particular every contributing cell has $R_c\ge\Delta\ge1$.

Denote the chosen increments by $t_{m,z}$. They are
the masses of the contributing cells. A cell occurs
at most $2\Delta$ times by the count in \eqref{levelmass}
before averaging. Put
\[
 \alpha_0=1,\qquad \alpha_m=\min(m/D,D/m)\quad(m>0),
 \qquad q_{m,z}=\alpha_m\frac{D}{1+D}
                      \left(1+\frac{|z-c|}D\right)^{-2}.
\]
The sum of the $\alpha_m$ is at most five by the two
geometric series. The sum over integer positions of
the last factor is at most $2+2D$ by integration on
each side of $c$.

Thus $\sum q_{m,z}\le10D$.
By \eqref{batchentropy} on individual comparisons,
the total error is at most
\[
 \sum_{m,z}t_{m,z}\log(\e/t_{m,z})
 \le \sum_{m,z}\left(q_{m,z}
              +t_{m,z}\log(1/q_{m,z})\right).
\]
For $0<m<D$ the contribution of $\log(1/\alpha_m)$
is at most $\sum_{m<D}m\log(D/m)\ll D$, summing
only over positive powers of two including $1$.
For $m\ge D$ it is bounded on each contributing cell by
$\log(1+R_c/D)$. The two other logarithms are bounded
there and at all other contributing comparisons by
\[
 \log(1+1/D)+2\log(1+3R_c/D)\ll\log(1+R_c/D).
\]
More explicitly, if $m_0$ is the largest dyadic integer
strictly below $D$, then
\[
 \sum_{0<m<D}m\log(D/m)
 \le m_0\log2\sum_{j\ge0}2^{-j}(j+1)\le4D\log2.
\]
The sum is zero if no such $m_0$ exists. The other
logarithms together are at most $8\log(1+R_c/D)$ on
each contributing cell. Summing first on each cell,
using its multiplicity at most $2\Delta$, bounds the
entropy sum by
\[
 (10+4\log2)D+16\mathbb E[\Delta\log(1+R_c/D)] .
\]
The bound is independent of the widths.

For real weights round on a common mesh, scaling
$c$ with the weights. The grid can be held fixed
since ties merely combine its cells. The expression
is homogeneous and continuous for $D>0$, and the
second moment estimate gives continuity at $D=0$
on bounded lists. The limit on the left is as in
Theorem~\ref{meshfree}. Take $c=0$ for the last claim.
\end{proof}

\begin{corollary}\label{momentcorrection}
In \eqref{lastcorrection} the error can be taken to be
$O_L(|S_0|+|y|+|f|)$. Likewise the term $O_L(R)$
in \eqref{oneallowance} can be replaced by a constant
depending only on $L$ times the sum of the norms of
the six finite flags. In Theorem~\ref{linearcopies}
the two height errors $O_L(NR)$ can be replaced by
$O_L(\sum_l |x_l|)$.
\end{corollary}
\begin{proof}
For \eqref{lastcorrection} put $B=|S_0|+|y|+|f|$.

The case $B=0$ is immediate. Keep the correction
$\phi$ of Theorem~\ref{onecorrection}, so
$|\phi|+H(\phi)\ll_L B$. In \eqref{widthcompetitor}
minimize over all centered finite word flags off $I$,
without a restriction on width. For $t$ sufficiently
large $|S_t|\le2B$ by comparison with $S_0$.
For the translated copies in the proof of
Theorem~\ref{onecorrection} choose $C_L$ so that
\[
 \sigma_0(X_j,X'_j)\le C_L B,\qquad
 D_j=\mathfrak d(X_j,X'_j)\le C_L B\,2^{-j/2}.
\]
The first bound follows from $|S_t|\le2B$ and
$|v_j|=|v'_j|=2^{-j/2}|z|$. For the second use
$\mathfrak d\le d$ and the midpoint construction.
Here the block in \eqref{mixedsupport} at step $j$ is
the union of the supports of $v_j$ and $v'_j$, disjoint
from the support of $S_t$. Translation by $S_t$ preserves
the midpoint on this block. Since $\Pi v_j=\Pi v'_j=0$,
\eqref{exactdisjoint} gives
\[
 d(X_j,X'_j)^2=2|v_j|^2=2^{1-j}|z|^2,\qquad
 d(X_j,S_t)=2^{-j/2}|z|.
\]
The permutation taking $v_j$ to $v'_j$ fixes $S_t$.
Only the ordinary height is used in this averaging.

Since $u\log(\e C_LB/u)$ increases on $[0,C_LB]$,
Theorem~\ref{momentmerge} and homogeneity give
\[
 H(X_{j+1})-H(X_j)\ll_L B\,2^{-j/2}(1+j).
\]
Each $X_j$ is centered and supported off $I$. Summing
and using $X_j$ in \eqref{widthcompetitor} gives
\[
 H(S_t)\le H(S_t\boxplus z)+O_L(B)+t^{-1}
              +t\,2^{-j/2}|z|.
\]
Indeed $H(X_0)=H(S_t\boxplus z)$ by a permutation
fixing the support of $S_t$. Send $j\to\infty$ at fixed $t$, then
apply the same theorem to the three additions with
the three prescribed sets of places. Every input
has norm $O_L(B)$ by the triangle inequality.
The cancellation and the limit in $t$ are unchanged.
The three additions in Corollary~\ref{onelower}
give the second assertion by the same norm estimate.

For the copies in Theorem~\ref{linearcopies} apply
Lemma~\ref{contractprojection} on each input. In
its proof $\theta\le |x_l|$, so the auxiliary height
and norm are $O_L(|x_l|)$. Use Theorem~\ref{momentmerge}
for the final addition in that lemma. The corrected
input $u_l$ has norm at most $|x_l|$ by
\eqref{contractgain} with $J=0$. To sum with unequal
norms use a single tree for both height estimates.
At each step combine
the two smallest positive norms, discarding zero
summands.

If $a\le b$ are these norms, the new norm
is $\sqrt{a^2+b^2}$. When $b\le2a$ the error $O(a+b)$
is bounded by a constant times the drop
$a+b-\sqrt{a^2+b^2}$. When $b>2a$ assign the error
$O(b)$ to $b$. Unless this is the last merge, the
two smallest remaining norms are then both at least
$b$. Thus the drop
at the next merge is at least $(2-\sqrt2)b$.

Each drop is used at most twice. A last unpaired
term is at most a constant times the initial sum
of norms. This proves the linear bound for ordinary
and modified height on the same tree. The final norm,
approximation and return to the original tests use
the same orthogonal sum as before.
\end{proof}

\par{The shear in Theorem~\ref{entropymerge} also gives a
relative estimate for a general matrix. It permits the
same choice of a real parameter throughout all the
levels in Proposition~\ref{blockheight}.}

\begin{lemma}[Relative shear over the rationals]\label{rationalrelative}
With the rational heights of Theorem~\ref{weightedcut}, one can
impose the following inequalities together with \eqref{balancedheight}.
Let $D\in M_{a,b}(\Z)$, let $V,U$ be words in $b,a$ coordinates,
respectively, and put
\[
 \begin{gathered}
 K=V\cap D^{-1}U,\qquad Y=DV+U,\qquad
 \delta=r(Y)-r(U),\\
 J=\mathcal L((D,I_a),V\oplus U),\qquad
 R\ge\max\{1,\max_j\textstyle\sum_i |D_{ji}|\}.
 \end{gathered}
\]
For every $t>0$ the same height satisfies
\[
 h(K)+h(Y)+J\le h(V)+h(U)
             +(a-r(U))\log(1+tR)-\delta\log t .
\]
\end{lemma}
\begin{proof}
On
$\{(x,Dx+y):x\in V,\ y\in U\}$ use projection to the
last $a$ coordinates. Its kernel in the first block
is $K$. Its image is $Y$, with index $J$ because the
shear and its inverse are integral on the full product.

In the two procedures of \eqref{cutcontexts} give $K$
weight $\alpha$ and $Y$ weight $\beta$, where
$t=\exp(\beta-\alpha)$. Return to $V\oplus U$ by
subtracting $Dx$ in the second block, also on each
added column. The first bound remains $\e^{-\alpha}$.
The second is at most
\[
 \e^{-\beta}+R\e^{-\alpha}=\e^{-\beta+l},\qquad l=\log(1+tR).
\]
The improvement in the constant term of
\eqref{columnscore} is
\[
 \begin{aligned}
 &\alpha(b-r(V))+(\beta-l)(a-r(U))\\
 &\qquad-\alpha(b-r(K))-\beta(a-r(Y))
    =\delta\log t-(a-r(U))l ,
 \end{aligned}
\]
since $r(V)-r(K)=\delta$.

Thus for any additional
lists $X_1,X_2$,
\[
 \begin{aligned}
 D_*(X_1+X_2+(V,\alpha)+(U,\beta-l))
 &\ge D_*(X_1+(K,\alpha))+D_*(X_2+(Y,\beta))\\
 &\quad +J+\delta\log t-(a-r(U))l .
 \end{aligned}
\]
To see why this yields one height for all the comparisons, put
\[
 \begin{gathered}
 Z=((V,\alpha),(U,\beta-l)),\quad
 Y_1=((K,\alpha)),\quad Y_2=((Y,\beta)),\\
 v=J+\delta\log t-(a-r(U))l .
 \end{gathered}
\]
Use the preceding construction with the block diagonal matrix
$D^{\oplus 2n}$ on the product of $2n$ copies of the two
domains. Its absolute coordinate bound is still $R$, and
the kernel, image and actual integral image are products.
Hence the net contribution is $2nv$. Use the two procedures
on these enlarged blocks with lists
$n(A+2Y_2)$ and $n(A+2Y_1)$. Before homogenization this gives
\[
 D_*(2n(A+Y_1+Y_2+Z))
    \ge 2D_*(n(A+2Y_1+2Y_2))+2nv .
\]
Divide by $2n$ and use \eqref{cofinalidentity} to obtain
\[
 H(A+Y_1+Y_2+Z)\ge H(A+2Y_1+2Y_2)+v .
\]
Thus $Z\succeq_v Y_1+Y_2$ in \eqref{scoreexchange}.
Translation of both weights preserves $v$. We may include
all these comparisons in the same finite cancellation argument
as the inequalities of Theorem~\ref{weightedcut} and
\eqref{balancedheight}. Permuting the boxes transports the
four words and preserves the index, so the final symmetry
average retains each inequality. No extension of scalars
enters the choice of this height.
\end{proof}

\begin{theorem}\label{relativeshear}
Choose the height of Theorem~\ref{weightedcut}
satisfying Lemma~\ref{rationalrelative} and use its
extension \eqref{hregular}. Let $D$ be an $a$ by $b$ matrix
over $\mathcal O_L$, and $V,U$ words in $b,a$ copies
respectively. Put
\[
 Y=DV+U,\quad K=V\cap D^{-1}U,\quad
 \delta=r_L(Y)-r_L(U),\qquad
 J=\mathcal L_L((D,I_a),V\oplus U).
\]
In the integral basis take $R\ge1$ with
\[
 \sum_i |([\sigma D]_\omega)_{ji}|\le R
             \qquad(\sigma\in G,\ \text{every output coordinate }j).
\]

Then, for every $t>0$,
\[
 \begin{aligned}
 h_L(K)+h_L(Y)+J-h_L(V)-h_L(U)
   &\le (a-r_L(U))\log(1+tR)-\delta\log t .
 \end{aligned}
\]
The infimum on the right is
$\delta\log R+\mathcal E(a-r_L(U),\delta)$.
If $U\le DV$, then
\[
             J=\mathcal L_L(D,V)-\mathcal L_L(D,K).
\]
\end{theorem}
\begin{proof}
Apply Lemma~\ref{rationalrelative} to each $[\sigma D]_\omega$
with the same $t$ and $R$. Under restriction of scalars,
\[
 \begin{aligned}
 ad-r_\Q(e(\sigma U))&=d(a-r_L(U)),\\
 r_\Q(e(\sigma Y))-r_\Q(e(\sigma U))&=d\delta .
 \end{aligned}
\]
Sum over the $d$ conjugates and divide by $d^2$.
The heights and indices combine by \eqref{hregular}
and \eqref{fieldweights}, respectively.
Put $A=a-r_L(U)$. If $0<\delta<A$, the minimum occurs at
$tR=\delta/(A-\delta)$ and equals
$\delta\log R+\mathcal E(A,\delta)$.
The limiting values of the entire expression at $\delta=0,A$
are $0,A\log R$, respectively. For $A=0$ it is identically zero.

For the last identity work on a component and write
$P$ for its pure lift. Since $DK=U$, the equality
$DP(V)\cap P(U)=DP(K)$ follows by taking the inverse
image on $P(V)$. Thus between $DP(V)$ and $P(DV)$
the intermediate term $DP(V)+P(U)$ contributes
$[P(U):DP(K)]$ below and the local term of $J$
above. Add lengths and sum with the field weights.
\end{proof}

\begin{corollary}\label{bandentropy}
With the common height and the hypotheses of
Proposition~\ref{blockheight},
\[
 H(F)\le\sum_v H(z_v)
          +O_L\big(s^2\log(2H_0)+s\log(m+2)\big).
\]
In particular the error in \eqref{blockcor} can be taken
to be
\[
 O_L\big((k\rho)^2\log(2H_0)+k\rho\log(2+R/\rho)\big),
\]
where $R$ here is the range of the common filtration.
\end{corollary}
\begin{proof}
Keep the square matrix $D$ of \eqref{bandupper},
of size $a=3s+1$.

In Theorem~\ref{relativeshear} take
\[
 V=B_n\times Z_n,\qquad
 U=\left(\bigcap_v z_v((n+1)s_v)\right)^a .
\]
Since $D$ is invertible over $L$ and preserves this
product, $K=U$ and $Y=A_{n+1}$. By the inclusions
in that proof,
\[
 0\le\delta_n=r_L(V)-r_L(U)\le a(w_{n-3}-w_{n+2}),
 \qquad\sum_{n=-m}^{m+2}\delta_n\le5a.
\]
Use $R_0=C_L da(2H_0)^{3s}$ as the coordinate bound
with $C_L\ge1$ as in \eqref{sparsefield}. Take
$t=1/((m+2)R_0)$ for every $n$. Cancelling $h_L(U)$
and summing yields
\[
 \sum_{n=-m}^{m+2}
   \big(h_L(A_{n+1})-h_L(B_n)-h_L(Z_n)+J_n\big)
 \le 2a+5a\log((m+2)R_0),
\]
where $J_n$ is the index of Theorem~\ref{relativeshear}.
Indeed $(2m+3)\log(1+1/(m+2))\le2$.
Use \eqref{fieldprojection} on the successive kernels
in \eqref{bandlower}, with zero error.

The same
telescoping as in Proposition~\ref{blockheight} gives
the assertion, even with the $J_n$ and the projection
indices added on the left. Finally substitute the
parameters of \eqref{blockcor}.
\end{proof}

\begin{theorem}\label{bandreduction}
Keep the hypotheses and notation of
Corollary~\ref{bandentropy}. At an unramified residue
embedding $\iota$ where the nodes and $o$ remain distinct
let $F^\iota$ be the interpolation of the reduced flags
evaluated at $\bar o$. Then
\[
 \begin{aligned}
 H(F)+\sum_n J_n
 &+\frac12\sum_{\iota}\omega_\iota
                 \mathfrak d(R_\iota F,F^\iota)\\
 &\le\sum_v H(z_v)+2a+5a\log((m+2)R_0).
 \end{aligned}
\]
Here $a=3s+1$, and $J_n,R_0$ are from the preceding proof.
One may sum over any set of the indicated embeddings.
\end{theorem}
\begin{proof}
Use the coefficient projections from \eqref{bandlower}.

For $-m\le n\le m+3$ and $0\le i<s$ write
\[
 X_{ni}=V_n(3s+1-i),\qquad
 b=(n-3)s+i,\qquad P=\operatorname{ev}_o .
\]
Thus $PX_{ni}=F(b)$. In the successive kernels the
identification with $X_{ni}$ drops $i$ zero coefficients.
This and its inverse are integral, so the projection
indices retained in Corollary~\ref{bandentropy} are
precisely $\mathcal L_L(P,X_{ni})$.

By integral image inclusion $P R_\iota X_{ni}$ lies in
$R_\iota F(b)$. It also lies in $F^\iota(b)$. Indeed
the reduced forms satisfy the reduced coefficient
constraints by the same inclusion applied to each jet.
Multiply by the reduction of $D_0^{m+3-n}$. This raises
the required levels to $(m+3)s_v$ at every node, and
the resulting homogeneous degree is
\[
           3s-i+(m+3-n)s=(m+3)s-b .
\]
Thus the product is admissible for \eqref{polypres}
with padded ranges $(m+3)s_v$. Its value at $\bar o$
differs by a nonzero scalar. Padding does not change the
evaluation flag by division by the added factors.
This argument does not require the auxiliary chain
$U_j$ in the residue space.

Write $A_b=R_\iota F(b)$ and $B_b=F^\iota(b)$.
Proposition~\ref{ramifiedlayer} gives
\[
 r(A_b)-r(A_b\cap B_b)
 \le r_L(PX_{ni})-r(P R_\iota X_{ni})
 \le\ell_{\mathfrak p}(P,X_{ni})
 \qquad(\iota\mid\mathfrak p).
\]
The consecutive $b$ cover both flags up to constant
tails. Indeed using ranges $m s_v$ gives zero above
$ms$ and full value at and below $-ms$, the latter
by taking a multiple of $D_0^{2m}$. Both flags have
the same mean by \eqref{hilbert} and preservation of
the input ranks. In fact, put $R=ms$ and use
\eqref{polypres} with ranges $ms_v$. At $o$ the kernel
in length $e$ is $XW_{e-1}$, choosing $X$ to vanish at $o$.
Consequently
\[
 \sum_{b=-R+1}^{R}r_L(F(b))
 =\sum_{e=1}^{2R}(r_L(W_e)-r_L(W_{e-1}))
 =R+\sum_v\operatorname{mean}(z_v).
\]
Indeed for $R>0$ the scalar map from forms of degree $2R-1$
to the first $2ms_v$ local coefficients at each $v$ is an
isomorphism. Both dimensions are $2R$, and its kernel consists
of forms divisible by $\prod_v l_v^{2ms_v}$, of degree $2R$.
The same argument works over the residue field, since the
forms $\bar l_v$ are pairwise nonproportional and the local
coordinate matrices remain invertible. In these coordinates
the permitted coefficients form a product of the prescribed
steps, of rank $R+\sum_v\operatorname{mean}(z_v)$ on either
side of reduction. For $R=0$ both sums are empty. Thus
\[
 \sum_b\big(r(A_b)-r(A_b\cap B_b)\big)
 =\frac12\sum_b\big(r(A_b)+r(B_b)-2r(A_b\cap B_b)\big).
\] Sum over the embeddings with
the weights of Section~\ref{commonheight}. Each component
is used at most $f_{\mathfrak p}$ times, so the
projection indices cover the entire sum.
\end{proof}

\proofstep{A strict projection loss}
In ordinary vector spaces with unnormalized ranks take
$L=\Q$, $p=5$, $m=1$, $s_v=1$ at $v=1,2,3,4$, and
\[
 z_v(1)=\Q(1,d_v),\qquad(d_1,d_2,d_3,d_4)=(5,15,10,45).
\]
Take $z_v(t)=\Q^2$ for $t\le0$,
$z_v(t)=\Q(1,d_v)$ for $0<t\le1$,
and $z_v(t)=0$ for $t>1$. The common
chain full through $0$ and zero afterwards satisfies
\eqref{sandwichsteps}. At $n=3$, $i=2$, hence $b=2$,
divide both degree at most ten coordinates by
$\prod_{v=1}^4(X-v)^2$.

The initial two coefficients
at every node vanish. This monic division preserves
integrality and changes evaluation at zero by a unit
at $5$. The remaining conditions on two quadratics are
\[
                         g(v)=d_v f(v).
\]
Over $\Q$ the four coefficient vectors $(-d_v,-vd_v,1,v)$ have
determinant $-1250$. Thus the solution space has
dimension two and evaluation at zero is injective,
since a vanishing pair could be divided by $X$ to
give a solution of degree at most one. Hence $A_2$ is
full. Over $\mathbb F_5$ the conditions just give
$g=0$, so $B_2$ is the first axis.

For any integral solution over $\Z_5$ write $g=5h$,
since its reduction vanishes. Now $vd_v/5\equiv1\bmod5$
at all four nodes, so $Xh-f$ reduces to a polynomial
of degree at most three with four roots. Thus $f(0)$
also vanishes modulo $5$. Consequently
$P R_\iota X_{3,2}=0$, although $A_2\cap B_2$ is a line.
Here the left side of the step comparison is one and
the first upper bound is two.

\section{Lifting a decreasing chain to a local lattice}\label{volchain}
\sectionopening{Lemma~\ref{chainvol} expresses the volume of a lattice
generated by a decreasing chain as an integral of ranks.
Proposition~\ref{localfromsteps} applies the formula to the
lattice in \eqref{steptolocal} and proves Input~\ref{liftcompare}
under the stated compatibility hypotheses.}

Suppress $p$ from the notation.
Local volume $\nu$ is normalized by $\nu(\Lambda)=0$, with
$\nu(A)-\nu(B)=[A:B]$ for nested lattices $A\supseteq B$
of finite relative distance to $\Lambda$. In particular
$\nu(p^a\Lambda)=-ar$ on $r$ coordinates. Assume that the
metric $[A:B]+[B:A]$ on these lattices is complete with
closed order. We work in the class of closed subobjects where
intersections, finite sums, allowed preimages and shifts are
defined.

We use continuity of the relative lengths under metric
limits, which follows from the triangle inequality. We also use
separation by truncations, so that $H$ lies in $B$ if
$[H:B]=0$. For a pure integral lattice $P$ of rank $s$ use
\[
 [P:p^aP]=as,\qquad P\cap p^a\Lambda=p^aP\quad(a\ge0).
\]
Real shifts are order automorphisms compatible with integral
matrices. The rules here concern the completed local space.

\begin{lemma}\label{chainvol}
Let $P(t)$ be a decreasing chain of pure integral lattices
with ranks $s(t)$ and
$\int_\R |s(t)-r\mathbf1_{t<0}|\dd t<\infty$. Then the least
closed upper bound
\[
 B=\bigvee_{t\in\R}p^{-t}P(t)
\]
has finite distance to $\Lambda$ and
\begin{equation}\label{chainint}
 \nu(B)=\int_\R(s(t)-r\mathbf1_{t<0})\dd t .
\end{equation}
\end{lemma}
\begin{proof}
For $a=t_0<\cdots<t_k=b$, $a<0<b$, start with $p^{-a}\Lambda$
and add $p^{-t_i}P(t_i)$ for $1\le i\le k$. Before addition
$i$, the current sum lies in $p^{-t_{i-1}}\Lambda$ and contains
$p^{-t_{i-1}}P(t_i)$. Its intersection with the new term is
exactly the latter by purity.

Thus the volume is
\[
 ar+\sum_{i=1}^k(t_i-t_{i-1})s(t_i).
\]
Refinement increases the sum of lattices. For mesh $\delta$,
the difference of the two Riemann sums satisfies
\[
 0\le\sum_{i=1}^k (t_i-t_{i-1})(s(t_{i-1})-s(t_i))
 \le\delta(s(a)-s(b))\le r\delta .
\]
It follows by a common refinement and completeness that the
limit $B_{a,b}$ exists, with volume $ar+\int_a^b s(t)\dd t$.
Inserting any prescribed $t$ in the partition shows that this
limit contains every term up to $b$, since the initial lattice
also covers $t\le a$. It is minimal subject to containing the
initial lattice and these terms, by closedness of order.

For the mixed sums here we use Lemma~\ref{mixedadd} below,
which follows from the finite quotients independently of
the construction of the chains.
For fixed $a$, let $b\to\infty$. The lattices increase and
their volumes converge, hence they converge in the metric.
Now decrease $a$ to $-\infty$. Only the initial lattice is
decreasing, so the limits decrease. Their volumes converge to
\eqref{chainint}. The resulting lattice contains each prescribed
term.

For the finite sum $B_\pi$ on the partition above, write
$B_{a,\infty}=\lim_{b\to\infty}B_{a,b}$. The inclusions
$B_\pi\subseteq B_{a,b}\subseteq B_{a,\infty}\supseteq B$
give, by adding the three volume differences,
\[
 d_1(B_\pi,B)\le r\delta+\int_b^\infty s(t)\,\dd t
                      +\int_{-\infty}^a(r-s(t))\,\dd t .
\]
No inclusion between $B_\pi$ and $B$ is needed.

If a closed subobject $H$ contains every term, then for
every $m>0$ and $a\le-m$ the approximants lie in
$H+p^m\Lambda$. More precisely, intersect with any
$O_c^r$, $c\le m$. In this quotient the resulting bound is
$(H\cap O_c^r)+O_m^r$, by modularity in a common larger
box containing the finite approximation. The bound is
closed for metric convergence. Pass through all three
limits, then let $m$ increase with $c$ fixed. Separation
in the box gives the asserted inclusion. This proves minimality.
\end{proof}

\begin{proposition}\label{localfromsteps}
Use the completed local space and the purity and shift rules
above, with the continuity of relative lengths in
Lemma~\ref{closedlength}. Assume the marginal rank law
of \eqref{normalrank} and use the rank integral of
Section~\ref{degrees} for matrices containing all standard
basis columns. Suppose $F_{\xi x}(t)=F_x(t/\xi)$ for $\xi>0$,
with the zero flag full for $t\le0$ and zero for $t>0$.
Let $S\mapsto S^\circ$ be a rank-preserving pure lift
preserving products and inclusions, with $\mathbf1^\circ=O$
and $TS^\circ\le(TS)^\circ$ for every integral matrix $T$. Suppose that
\begin{align}
 F_x(b)^\circ&\subseteq p^b N_p(x),\qquad
 \nu(N_p(x))=0,\label{steptolocal}\\
 J_p(V,x,\beta)&=\nu\left(\sum_i v_i p^{-\beta_i}N_p(x_i)\right).
 \label{localvol}
\end{align}
Then \eqref{liftlimit} and \eqref{liftdefect} hold. In fact the
inequality in \eqref{liftdefect} is an equality.
\end{proposition}
\begin{proof}
For $B=\bigvee_t p^{-t}F_x(t)^\circ$, Lemma~\ref{chainvol}
and centering in \eqref{normalrank} give
\[
 \nu(B)=\int_\R\big(r(F_x(t))-\mathbf1_{t<0}\big)\dd t
        =0=\nu(N_p(x)).
\]
By \eqref{steptolocal}, $B\subseteq N_p(x)$. Hence
\[
 [N_p(x):B]=\nu(N_p(x))-\nu(B)=0,\qquad B=N_p(x).
\]
In particular $N_p(0)=O$.

Put $A=p^{\xi b}N_p(\xi x)$, $P=F_x(b)^\circ$
and $D=\xi(G-b)$, where $G$ has the marginal law
in \eqref{normalrank}. By dilation and \eqref{steptolocal},
$P\subseteq A\cap O$. For every $h\in\R$,
\[
 \nu(A+p^hO)=\mathbb E\max(D,-h).
\]
Indeed the chain for $A$ has step $F_x(b+t/\xi)^\circ$
at $t$, by the preceding identification of $N_p(\xi x)$
and a change of parameter. Replace this chain by the
full step for $t\le-h$. Its least closed upper bound
after the shifts $p^{-t}$ is $A+p^hO$, since the
new term at $-h$ contains all the replaced terms.
Apply Lemma~\ref{chainvol} to this chain.

For $m>0$, modularity now gives
\[
 \begin{aligned}
 [A\cap O:p^mO]_p
 &= [A:p^mO]_p-[A:O]_p\\
 &= \nu(A+p^mO)+m-\nu(A+O)\\
 &= \mathbb E\big((D+m)_+-D_+\big).
 \end{aligned}
\]
Subtract $[P:p^mO]_p=m\Pr(G\ge b)$ by purity. Thus
\[
 \begin{aligned}
 [A\cap O:P+p^mO]_p
 &=\int_0^m\Pr(b-u/\xi\le G<b)\,\dd u\\
 &\le m\big(r(F_x(b-m/\xi))-r(F_x(b))\big)
 \longrightarrow0.
 \end{aligned}
\]
The integral follows by integrating
$\mathbf1_{D\ge-u}$ in $u$. An atom at $G=b$
contributes $m$ before subtraction and zero afterwards.
If $\|x\|>0$, the integral is at most
$m^2/(2\xi\sqrt{2\pi}\,\|x\|)$.
The limit at fixed depth is independent of $p$.

Finally form $B$ by Lemma~\ref{chainvol} from the chain
$(\sum_i v_i F_{x_i}(t-\beta_i))^\circ$. The centered ranks
are integrable. On the positive half-line bound the rank by
the sum of column ranks and on the negative half-line bound
the deficiency by that of an identity block. Thus $\nu(B)=J$.
For each $i$ and each $b$,
\[
 v_i p^{-b-\beta_i} F_{x_i}(b)^\circ\subseteq B
\]
by the term at $t=b+\beta_i$. We justify passing the
column map through the join.

Fix an output precision $m$
and write $V_m(C)=VC+p^m\Lambda$ for an integral matrix
$V$ acting on a source of the appropriate arity.
On bounded lattices
\begin{equation}\label{floorimage}
 [V_m(C):V_m(D)]\le[C:D],\qquad
 V_m(C+D)=V_m(C)+V_m(D).
\end{equation}
Indeed a common lower floor can be taken at precision
$e\ge m$ so its image vanishes at precision $m$.
The image of $C$ modulo the image of $D$ is a quotient
of $C/(C\cap D)$. The two assertions extend by continuity
to the finite-volume completion of Section~\ref{localmodel}.

For a partition as in Lemma~\ref{chainvol} starting at
$a<0$ take the finite approximation $C$ to $N_p(x_i)$.
Every term of $p^{-\beta_i}C$ has image in $B+p^m\Lambda$
after adding the output floor, provided $-a-\beta_i\ge m$.
Indeed the initial term maps into the floor and all other
terms satisfy the displayed inclusion above. Thus
\[
 (v_i)_m(p^{-\beta_i}C)\subseteq B+p^m\Lambda .
\]
Apply \eqref{floorimage} first as the mesh tends to zero,
then as the upper endpoint tends to infinity and the lower
endpoint to minus infinity. For fixed $m$ the constraint
$-a-\beta_i\ge m$ holds throughout the last tail.
Writing $C_i=p^{-\beta_i}N_p(x_i)$, we obtain
\[
 A_m:=\sum_i(v_i)_m(C_i)\subseteq B+p^m\Lambda .
\]
The notation for the image in \eqref{localvol} is
$A=\lim_{m\to\infty}A_m$ in $d_1$.
Indeed, select one basis column for each coordinate and
let $C$ be their product in that order. For $f\ge m$,
$A_f\supseteq C$ and $A_f+p^m\Lambda=A_m$ by
projection between the two precisions. Hence
\[
 d_1(A_m,A_f)=[p^m\Lambda:A_f]_p
 \le [p^m\Lambda:C]_p\longrightarrow0 .
\]
For any finite-volume lattice $U$,
$U+p^m\Lambda\to U$ by approximation by bounded
lattices and contraction of addition. This applies to
$C$ and $B$. Section~\ref{localmodel} identifies
$\nu(A)$ with $J_p$ by removing the appended identity
columns. Closedness of order gives $A\subseteq B$,
whence $[B:A]_p=\nu(B)-\nu(A)=J-J_p$.
\end{proof}
\begin{corollary}\label{commonfloorloss}
Under the hypotheses of Proposition~\ref{localfromsteps}
append the identity columns with zero partition filtrations and
common shift $-m$ to an admissible test. Write $\Delta_m$
for $J-J_p$ on this enlarged test and $\Delta$ for
the original loss.

For every real $m$,
\[
 \Delta_m=[B:A+p^m\Lambda]_p,\qquad
 \Delta-\Delta_m=[B\cap p^m\Lambda:A\cap p^m\Lambda]_p ,
\]
where $B$ is the chain lattice in that proof and
$A=\sum_i v_i p^{-\beta_i}N_p(x_i)$. Thus $\Delta_m$
increases from zero to $\Delta$ as $m$ goes from
$-\infty$ to $+\infty$.
\end{corollary}
\begin{proof}
The added columns make the global image full at
$t\le-m$ and leave it unchanged above. Its chain
lattice is therefore $B+p^m\Lambda$. The actual
image is $A+p^m\Lambda$. Subtract volumes and use
$A\le B$ and modularity for the two formulas.
Approximation by bounded lattices gives both limits.
\end{proof}

The common shift is necessary. Take the columns
$e_1,e_2,e_1+p e_2$ with zero partition filtrations and shifts
$0,0,1$. Both values are one, since the third
column is primitive. Append the two identity
columns with shifts $1,0$. The global value is now
two. Locally $p^{-1}(e_1+p e_2)O$ is already
contained in $p^{-1}O\oplus O$, so the value remains
one. The different coordinate depths below will accordingly
be counted separately.

\begin{theorem}\label{clippedgraph}
Suppose the pure lift preserves products, intersections
and kernels of integral matrices. Use \eqref{steptolocal},
\eqref{localvol}, the local length rules of
Proposition~\ref{localmodule} and two-column equality
against zero. Fix an integral $r$ by $k$ matrix $V$,
partition filtrations $x_i$ with shifts $\beta_i$ and coordinate depths
$H_a\ge0$. Write $\Delta$ for $J-J_p$. Compare
\[
 D=[V,I_r],\qquad
 W=\begin{pmatrix}I_k&I_k&0\\0&-V&I_r\end{pmatrix}.
\]
Use the given inputs in the first block, zero partition filtrations
of shifts $-H_a$ in the last block and zero partition filtrations
of shift zero in the middle block of $W$. Put
\[
 \begin{aligned}
 U(t)&=\prod_i F_{x_i}(t-\beta_i),&
 K(t)&=U(t)\cap\ker V,\\
 A&=\prod_i p^{-\beta_i}N_p(x_i),&
 C&=V(A\cap O^k),\qquad \Lambda_H=\prod_a O_{H_a}.
 \end{aligned}
\]
Then
\[
 \begin{aligned}
 \Delta(D)-\Delta(W)
   &=\left([A\cap\ker V:O^k]_p-
                    \int_0^\infty r(K(t))\,\dd t\right)\\
   &\quad+[VA\cap\Lambda_H:C\cap\Lambda_H]_p .
 \end{aligned}
\]
Both terms are nonnegative.

Thus the graph loss is
bounded by the direct loss even for unequal depths.
\end{theorem}
\begin{proof}
Use $r(\cdot)$ for rational rank. Above zero the
two ranks are $r(VU(t))$ and $r(U(t))$. Below zero
eliminating the middle graph adds exactly $k$ to
the first rank, cancelled by the reference step.
Hence $J(W)-J(D)=\int_0^\infty r(K(t))\,\dd t$.

Put $A_0=A\cap O^k$. First perform the local calculations
with $A$ replaced by $A_j=A\cap p^{-j}O^k$ for $j\ge0$,
leaving $A_0$ and $C$ unchanged. Thus the calculations
take place in translated integral boxes. We give the
identities in the limit notation.

Project the image lattice of
$W$ onto its first $k$ coordinates. The image is
$A+O^k$ and the kernel in the remaining coordinates
is $C+\Lambda_H$. The projection formula for volume
follows also by adding $0\oplus O^r$ and subtracting
the missing length there. Thus
\[
 \begin{aligned}
 J_p(W)-J_p(D)
 &= [A:A_0]_p+[C:\Lambda_H]_p-[VA:\Lambda_H]_p\\
 &= [A\cap\ker V:O^k]_p+[VA\cap\Lambda_H:C\cap\Lambda_H]_p.
 \end{aligned}
\]
Indeed $[A:A_0]_p=[A\cap\ker V:O^k]_p+[VA:C]_p$
by \eqref{closedexact} on $A_j\supseteq A_0$ after
translation into the unit box, and the remainder is
modularity. To see the passage to the limit, the image
of $W$ contains a fixed floor, since its middle and last
blocks together contain $p^hO^{k+r}$ for any $h\ge0$
with $h\ge H_a$ for every $a$. The
image of $D$ likewise contains $\Lambda_H$. Their volumes
therefore converge by \eqref{floorimage} and $A_j\to A$.

For $l\ge j$ the increases in the two terms
\[
 [A_j\cap\ker V:O^k]_p,\qquad
 [VA_j\cap\Lambda_H:C\cap\Lambda_H]_p
\]
are each at most $[A_l:A_j]_p$ by intersection and
image contraction. The first length is computed in
the increasing boxes. In the second, the intersections
have an increasing join in $O^r$, which is the closed
image restricted to $\Lambda_H$.

Indeed at any depth
$m>h$ intersection with $\Lambda_H$ is a
condition on the image modulo $p^m O^r$ and commutes
with its increasing limit there. The directed length
of the join is the supremum of the lengths, by taking
the supremum over $j,m$ in either order. This justifies
both limits even when $V$ has deficient rank.

For $t>0$, $p^{-t}K(t)^\circ\subseteq A\cap\ker V$
by the step inclusion and commutation of shifts with
integral maps. Starting with $O^k$ adjoin these terms
on a partition $0=t_0<t_1<\cdots<t_l$ in increasing
order. The preceding sum is contained in $p^{-t_{i-1}}O^k$.
Thus the increment at $t_i$ is at least
$(t_i-t_{i-1})r(K(t_i))$ by purity. Take the supremum
of the right endpoint sums. The integral converges
by the individual positive tails. This proves the
asserted sign.
\end{proof}

In particular the following calculation uses only
one dilation parameter. Fix $U=\prod_i F_{x_i}(b_i)$
and use the data $(\xi x_i,-\xi b_i)$ in the first
block of both tests.
For a common depth $m>0$, the graph calculation
\eqref{graphcancellation} gives
\[
 m\,r(VU)-[VU^\circ:p^m O^r]_p
     \le\liminf_{\xi\to\infty}\Delta(D).
\]
Indeed the integral over $[-m,0]$ tends to $m\,r(VU)$
by left continuity. The projected image of $A_0$
converges at this depth by \eqref{liftlimit} and
\eqref{steptolocal}. For $V=(1,1)$ use here the equality for the pair
$(\xi x_1,\xi x_2)$ at the relative shift $\xi(b_1-b_2)$
from Proposition~\ref{prepair}, or from Lemma~\ref{pairexact}
after replication. Translation by $-\xi b_1$ gives equality
for the two original columns. Corollary~\ref{commonfloorloss}
then gives $\Delta(D)=0$ at every scale. As
$P_{x_1}(b_1)+P_{x_2}(b_2)\le(VU)^\circ$, the preceding
bound and purity of $(VU)^\circ$ show that these two objects
have equal images at every depth. This proves \eqref{stepjoins}.
The construction of the lift uses Proposition~\ref{graphatdepth}
first, without assuming this equality of integral sums.

\section{Recovering the common rational ranks at a prime}\label{ranklift}
\sectionopening{The inclusion in \eqref{steptolocal}~(\S\ref{volchain}) requires a single realization
of \emph{all} rational steps. We reconstruct this realization
from two-column comparisons, dilation and the rules of a complete
local space.}

\subsection{Equality of the local and global values for two columns}
\sectionopening{For the matrix $(1,1)$, the two orientations of the
test enter the same local squared distance.
Lemma~\ref{pairexact} recovers each oriented value separately.}

Fix $p$. For the coefficient vector $(1,1)$ with partition filtrations $x,y$ and shifts $0,t$
denote the values by $J(x,y;t)$ and $J_p(x,y;t)$. Write
\[
 W_d(t)=\mathbb E(dZ-t)_+,\qquad
 H_p(x,y;t)=J_p(x,y;t)+J_p(y,x;t)-2t
\]
with $Z$ standard normal. The following hypotheses are used in
this section in addition to \eqref{entropyheight} and the completed
lattice rules of Section~\ref{volchain}.

\begin{arithinput}[Pair and product rules]\label{pairrules}
For all pairs of partition filtrations the intersection ranks are given by
a centered joint Gaussian as in \eqref{normalrank} with covariance
given by the filtration pairing. For pairs outside a common chain
the covariance need not be given by the integral of
$\lambda_x\lambda_y$ in \eqref{normalrank}.
Write $d(x,y)$ for the filtration distance. Distances squared add
for products of pairs on disjoint coordinate boxes, and copies can
be made on arbitrarily many such boxes.

The global filtrations
admit positive dilations. Assume \eqref{localvol} with
$N_p(0)=O$ and $\nu(N_p(x))=0$. The function $H_p$ is unchanged
by simultaneous renaming or by adjoining the same independent
factor to both arguments. Assume the local squared distance
\[
 d_p(x,y)^2=2\int_0^\infty H_p(x,y;t)\dd t
\]
satisfies the quadrilateral inequality, with sum of squared
diagonals bounded by sum of squared sides.
\end{arithinput}

The Gaussian assertion is made separately for each pair.
For example, on a uniform two-bit box let
\[
 U_1=A,\qquad U_2=B,\qquad U_3=A+B\bmod 2,\qquad H=(A,B).
\]
Put $h=\log 2$. Each pair $U_i,U_j$ with $i\ne j$
is a permutation of the original coordinates. By the
disjoint product rule and renaming,
\[
 ([U_i],[U_j])_0=0,\qquad
 ([U_i],[H])_0=|[U_i]|^2=h,\qquad |[H]|^2=2h .
\]
The three inverse entropy functions coincide.
If all four flags had scalar representatives on one
probability space with these pairings, the variance of
the representative of $[H]$ minus the sum of the other
three representatives would equal $2h+3h-6h=-h$.
Thus even a common scalar realization of these four
pair laws is impossible. One rank space nevertheless suffices to compute all the intersections.

\begin{lemma}\label{pairexact}
Under Input~\ref{pairrules}, \eqref{entropyheight}
and the local lattice rules above,
\[
 J_p(x,y;t)=J(x,y;t)=t+W_{d(x,y)}(t)
 \qquad(t\in\R).
\]
\end{lemma}
\begin{proof}
The second equality follows as in \eqref{gaussmax} since the
difference of the two Gaussian variables has variance $d(x,y)^2$.
The one-output entropy bound gives
\[
 0\le J(x,y;t)-J_p(x,y;t)\le\frac{\log2}{\log p}\le1 .
\]
By the volume formula $J_p(x,y;t)\ge t$ and
$J_p(x,y;t)-t=[p^t N_p(x):N_p(y)]_p$, a continuous function
of $t$ (shifting one lattice by $h$ contributes at most $|h|$).
Consequently for $t\ge0$,
\[
 2W_d(t)-2\le H_p(x,y;t)\le 2W_d(t),\qquad H_p\ge0 .
\]
Integration gives
\[
 d_p^2\le4\int_0^\infty W_d(t)\dd t=2\mathbb E(dZ)_+^2=d^2.
\]

For $k$ disjoint copies let $x_s$ be the product choosing $x$
or $y$ in each box according to $s\in\{0,1\}^k$. Use $\bar s$
for the complement and $s^{(i)}$ for one bit flipped. Then
\begin{equation}\label{pcube}
 \sum_s d_p(x_s,x_{\bar s})^2
 \le\sum_s\sum_{i=1}^k d_p(x_s,x_{s^{(i)}})^2
 =2^k k\,d_p(x,y)^2.
\end{equation}
Indeed for each complementary pair in the first $k-1$ bits,
apply the quadrilateral inequality to the four points obtained
by filling in the last bit both ways.

The sides are the two
diagonals of the smaller cubes and the two last-bit edges.
Sum and induct, using the common-factor rule for the last equality.
Every large diagonal has global length $\sqrt{k}d$. For fixed
$A>0$ its squared local length is at least
\[
 2\int_0^{\sqrt{k}A}\big(2W_{\sqrt{k}d}(t)-2\big)\dd t
 =4k\int_0^A W_d(t)\dd t-4\sqrt{k}A .
\]
Divide \eqref{pcube} by $2^k k$, let $k\to\infty$ and then
$A\to\infty$. Thus $d_p=d$. The two nonnegative continuous
losses have sum of integral zero on $[0,\infty)$, hence both
vanish there. For $t<0$ exchange columns and translate both
shifts by $-t$.
\end{proof}

\subsection{Two-column equality before replication}
\sectionopening{The first equality of Lemma~\ref{pairexact} holds at
an earlier stage of the construction. This matters when
the Gaussian law has only been proved along one chain.}

\begin{proposition}\label{prepair}
In Input~\ref{pairrules} replace joint normality by
centered Gaussian marginals, keeping the other assumptions
and the one-output entropy estimate. Let $(X,Y)$ have the
pair law of the flags of $x,y$. Then for every prime $p$
and every $t\in\R$,
\[
 J_p(x,y;t)=J(x,y;t)=t+\mathbb E(X-Y-t)_+ .
\]
The same proof works if the two marginals for each
complementary pair of $k$-fold products have fourth
moments bounded by $C_{x,y} k^2$ and are centered.
\end{proposition}
\begin{proof}
For $t\ge0$ write
\[
 H(x,y;t)=J(x,y;t)+J(y,x;t)-2t
                =\mathbb E(|X-Y|-t)_+ .
\]
This uses only the dimension formula and centering.
Consequently $2\int_0^\infty H\,\dd t=d(x,y)^2$.
The one-output estimate and local volumes give
$0\le H_p\le H$ and $H-H_p\le2$. Thus $d_p\le d$.

For a pair of complementary vertices in \eqref{pcube}
let $D_s$ be the difference of the two scalar weights
in their pair law. Put $M=\max(\|X\|_2,\|Y\|_2)$.
The product distance formula applied with the zero
flag gives each marginal variance at most $kM^2$.
Hence
\[
 \mathbb E D_s^2=k d(x,y)^2,\qquad
 \mathbb E D_s^4\le48 k^2 M^4
\]
by $(a-b)^4\le8(a^4+b^4)$ and the individual Gaussian
fourth moments. No independence between the two weights
is used.

For $T>0$ the omitted global integral equals
$\mathbb E(|D_s|-T)_+^2\le\mathbb E D_s^4/T^2$.
Comparison up to $T$ therefore gives
\[
 d_p(x_s,x_{\bar s})^2
 \ge k d(x,y)^2-4T-48k^2 M^4/T^2 .
\]
Average in $s$, apply \eqref{pcube}, and take $T=k^{2/3}$.
It follows that
\[
 0\le d(x,y)^2-d_p(x,y)^2
       \le (4+48M^4)k^{-1/3}.
\]
Let $k$ tend to infinity. Each directional loss is
nonnegative and continuous, and their sum has integral
zero. Thus both vanish on $[0,\infty)$ and the shift
identity gives the result for negative $t$.
\end{proof}

In particular, after constructing the local spaces of
Sections~\ref{localmodel}--\ref{locquad} for the signed
system of Section~\ref{signed}, one already has equality on
the two-column tests by \eqref{signedmetric}. Finiteness
of the integral in \eqref{energydef} follows from
$H_p\le H$ as above. On a single ray the difference
is Gaussian by the common-chain law, which suffices for
the next calculation. Replication in Section~\ref{replica}
still supplies the prescribed joint distribution for
arbitrary pairs and the identity \eqref{reptest} for
matrices with more columns.

\subsection{A simultaneous bound using second moments alone}
\sectionopening{The supporting condition in \eqref{entropyheight}~(\S\ref{degrees}) lets us
drop both the marginal normality and the fourth moment
assumptions in the preceding argument.}

\begin{lemma}\label{quantileentropy}
For a square-integrable real variable $D$ with distribution
function $F$ and increasing quantile $Q$,
\begin{equation}\label{logitbound}
 \int_{\R} b(F(t))\dd t
     =\int_0^1 Q(u)\log\frac{u}{1-u}\dd u
     \le\frac{\pi}{\sqrt3}\sqrt{\operatorname{Var}(D)} .
\end{equation}
Here $b$ is binary entropy with natural logarithms.
For positive variance equality holds exactly for
$Q(u)=a+c\log(u/(1-u))$ almost everywhere with $c>0$.
\end{lemma}
\begin{proof}
Put $l(u)=\log(u/(1-u))$.

Then
$\int_z^1 l(u)\dd u=b(z)$ and $\int_0^1 l(u)\dd u=0$.
Moreover
\[
 \int_0^1\log u\log(1-u)\dd u
    =\sum_{m\ge1}\frac1{m(m+1)^2}=2-\frac{\pi^2}6 ,
 \qquad \int_0^1 l(u)^2\dd u=\frac{\pi^2}3 .
\]
Expand the second logarithm, use monotone convergence
and sum by partial fractions. For $0<u<1$ set
$Q(u)=\inf\{t:F(t)\ge u\}$. Then
\[
 b(F(t))=\int_0^1
  \big(\mathbf1_{Q(u)>t}-\mathbf1_{0>t}\big)l(u)\dd u .
\]
The absolute double integral is $\int_0^1|Q(u)l(u)|\dd u$,
finite by Cauchy--Schwarz. Integrate in $t$, subtract
the mean of $Q$ and use Cauchy--Schwarz again. Its
equality condition gives the assertion, including
sharpness of the scalar constant.
\end{proof}

\begin{proposition}\label{allprimecube}
Retain the product, local volume and quadrilateral
assumptions of Input~\ref{pairrules}, with centered
square-integrable global flags and the one-output case
of \eqref{entropyheight}. If $k$ disjoint copies of
the pair are available, then
\begin{equation}\label{cubetotal}
 0\le \sum_p(\log p)\big(d(x,y)^2-d_p(x,y)^2\big)
           \le\frac{2\pi}{\sqrt{3k}}\,d(x,y).
\end{equation}

Thus arbitrarily many copies give exact agreement
on the two-column tests for all shifts.
\end{proposition}
\begin{proof}
In the pair law put $D=X-Y$. Outside the at most
countably many atoms of $D$, the derivative of
$t+\mathbb E(D-t)_+$ is $F(t)$. The supporting
inequality with both signs of the shift increment
therefore forces the second column mass to be $F(t)$.
Letting the tolerance tend to zero in
\eqref{entropyheight}, for any finite set $P$ we have
\[
   \sum_{p\in P}(\log p)(J(x,y;t)-J_p(x,y;t))\le b(F(t))
                    \quad\text{for almost every }t .
\]
Translation of both shifts turns the loss at $-t$ into
the loss for the exchanged pair at $t$. Thus twice the
integral over $\R$ on the left is
$\sum_{p\in P}(\log p)(d^2-d_p^2)$. Since $\mathbb E D=0$
and $\mathbb E D^2=d^2$, Lemma~\ref{quantileentropy}
gives the bound $2\pi d/\sqrt3$.

Apply this last bound to each complementary pair in
\eqref{pcube}, of global distance $\sqrt k\,d$. For each
prime, subtract \eqref{pcube} from the corresponding
global equality to obtain
\[
 k(d^2-d_p^2)\le
   2^{-k}\sum_s\big(kd^2-d_p(x_s,x_{\bar s})^2\big).
\]
Sum over $P$ with weights $\log p$, divide by $k$
and take the supremum over finite $P$. This gives
\eqref{cubetotal}. In fact put
$D_p(t)=J(x,y;t)-J_p(x,y;t)$.
Column monotonicity and translation give, for $h\ge0$,
\[
 0\le J_p(x,y;t+h)-J_p(x,y;t)\le h,
\]
and similarly for $J$. Thus $D_p$ is nonnegative and
$1$-Lipschitz. For every $s\in\R$,
\[
 D_p(t)\ge (D_p(s)-|t-s|)_+,\qquad
 D_p(s)^2\le\int_\R D_p(t)\dd t
                 =\tfrac12(d^2-d_p^2).
\]
Taking the supremum separately at each prime in this
inequality and using \eqref{cubetotal} gives
\[
 \sum_p(\log p)\sup_{s\in\R}D_p(s)^2
   \le \frac{\pi d}{\sqrt{3k}}.
\]
Arbitrarily many disjoint copies therefore give both
oriented equalities at every shift, including atoms.
\end{proof}

\subsection{Local steps from a ray}
\sectionopening{In Lemma~\ref{pureonray}, the two-column calculation determines the truncation
lengths on a ray. Purity then identifies the rank at
each threshold, even when the marginal has an atom.}

Assume decreasing intersections of closed integral subobjects
exist and lengths of their images modulo $p^m\Lambda$ converge
to those of the intersection for fixed $m>0$. We use the purity
criterion that an integral subobject $P$ with
$[P:p^m\Lambda]=m s$ for all $m>0$ is pure of rank $s$.
For general closed integral $A$ let $\widehat A$ be its saturation,
the closed supremum of $p^{-t}A\cap\Lambda$ for $t\ge0$.
We use the local saturation and rank rules
\begin{equation}\label{satlimit}
 \widehat A\text{ is pure},\qquad
 r(\widehat A)=\lim_{m\to\infty}m^{-1}[A:p^m\Lambda].
\end{equation}
These are local structural hypotheses.

\additionalresult
\begin{lemma}[Pure steps on a ray]\label{pureonray}
Under the preceding local hypotheses and the two-column
formula of Lemma~\ref{pairexact} on the ray of $x$, put
\[
 P_x(b)=\bigcap_{\xi>0}\big(O\cap p^{\xi b}N_p(\xi x)\big).
\]
Then $P_x(b)$ is pure of rank $r(F_x(b))$, and
\begin{equation}\label{rayrep}
 P_{\xi x}(\xi b)=P_x(b)\quad(\xi>0),\qquad
 N_p(x)=\bigvee_b p^{-b}P_x(b).
\end{equation}
\end{lemma}
\begin{proof}
Put $A_\xi=p^{\xi b}N_p(\xi x)$ for $\xi>0$, $A_0=O$.
For $0\le\eta\le\xi$, Lemma~\ref{pairexact} on this ray gives
\[
 \nu(A_\eta+A_\xi)
 =\mathbb E\max\{\eta(G-b),\xi(G-b)\},\qquad
 G=\|x\| Z,
\]
where $\|x\|$ is the standard deviation of $F_x$. Hence
\[
 [A_\eta:A_\xi]+[A_\xi:A_\eta]=(\xi-\eta)\mathbb E|G-b|.
\]
In particular equality holds in both directed triangle inequalities
along $O,A_\eta,A_\xi$. This implies
$O\cap A_\xi\subseteq A_\eta$. Indeed
\[
 [O:A_\xi]\le[O:O\cap A_\eta\cap A_\xi]
 \le[O:A_\eta]+[A_\eta:A_\xi]=[O:A_\xi],
\]
so the first inclusion of intersections has zero defect.

Thus $O\cap A_\xi$ decreases to $P_x(b)$ as
$\xi\to\infty$, and $P_x(b)$ decreases with $b$.
For $m>0$, by the modular law and Lemma~\ref{pairexact},
\begin{align*}
 [O\cap A_\xi:p^mO]
 &=\nu(p^{-m}A_\xi+O)-\nu(A_\xi+O)\\
 &=\mathbb E\{(\xi(G-b)+m)_+-(\xi(G-b))_+\}
 \longrightarrow m\,\Pr(G\ge b).
\end{align*}
For the first equality use
$[O\cap A_\xi:p^m O]=[A_\xi:p^m O]-[A_\xi:O]$.

The difference in braces is bounded by $m$ and equals $m$
at $G=b$. Thus $P_x(b)$ is pure of rank $r(F_x(b))$.
For $\xi>0$ it satisfies $P_{\xi x}(\xi b)=P_x(b)$
by reparametrization.
Finally $P_x(b)\subseteq p^bN_p(x)$ gives the inclusion
$\bigvee_b p^{-b}P_x(b)\subseteq N_p(x)$. By Lemma~\ref{chainvol}
the volume of the left side is $\mathbb E G=0$, which
equals $\nu(N_p(x))$. This proves \eqref{rayrep}.
\end{proof}\endgroup

\subsection{Recovering ranks at a fixed precision}
\sectionopening{In this subsection, we compare graph lengths at depth $m$ with rational ranks to obtain the index estimate \eqref{preindex}.}

There is a finite calculation giving both the rational
rank and the index bound \eqref{matrixindexbound} before
any lift of a general subspace has been constructed.

\begin{proposition}\label{graphatdepth}
Assume \eqref{entropyheight}, \eqref{localvol}, the
two-column equality with zero and the conclusions of
Lemma~\ref{pureonray}. For an arbitrary integral $r$ by $k$
matrix $V$ put
\[
 U=\prod_i F_{x_i}(b_i),\quad P=\prod_i P_{x_i}(b_i),
 \quad u_i=r(F_{x_i}(b_i)).
\]
Write $\ell_m(VP)$ for the length of the actual image
modulo $p^m$ at the prime in question. Then for every
$m>0$,
\begin{equation}\label{preindex}
 \begin{gathered}
 0\le m\,r(VU)-\ell_m(VP),\\
 \sum_p(\log p)\big(m\,r(VU)-\ell_m(VP)\big)
 \le\sum_i b(u_i)+\sum_j\log\left(1+\sum_i|V_{ji}|\right).
 \end{gathered}
\end{equation}
In particular $r(\widehat{VP})=r(VU)$.
\end{proposition}
\begin{proof}
Use the admissible matrix and column data
\[
 W=\begin{pmatrix} I_k&I_k&0\\0&-V&I_r\end{pmatrix},
 \qquad
 \begin{array}{c|ccc}
 &1&2&3\\\hline
 \text{partition filtrations}&(\xi x_i)&0&0\\
 \text{shifts}&(-\xi b_i)&0&-m .
 \end{array}
\]
For a zero-variance column with $b_i=0$ first replace
$b_i$ by $-1$. Both steps are full in either case.
Put $A_i=p^{\xi b_i}N_p(\xi x_i)$,
$A=\prod_i A_i$ and $C_\xi=\sum_i\nu(A_i+O)$, which
is independent of $p$ by the two-column equality.

Let $U(t)=\prod_i F_{x_i}(b_i+t/\xi)$. We claim
\begin{equation}\label{graphcancellation}
 \begin{aligned}
 J(W)-C_\xi+rm&=\int_{-m}^0 r(VU(t))\,\dd t,\\
 J_p(W)-C_\xi+rm&=\ell_m\big(V(A\cap O^k)\big).
 \end{aligned}
\end{equation}
Above zero only the first block contributes to $J$,
giving $C_\xi$. On $(-m,0]$ the graph $(z,-Vz)$
contributes rank $k$ and the residual image is $VU(t)$.
Below $-m$ the image is full. For the second line add
$0\oplus O^r$ to the image lattice.

This gives
$(A+O^k)\oplus O^r$, of volume $C_\xi$. The original
intersection with $0\oplus O^r$ has second coordinate
\[
                  V(A\cap O^k)+p^m O^r ,
\]
since the first coordinate equation is $a+z=0$.

Take $A_N=(A\cap p^{-N}O^k)+p^NO^k$ with $N\ge m$ and put
\[
 Z_N=(A_N\oplus0)+\{(z,-Vz):z\in O^k\}
                       +(0\oplus p^mO^r).
\]
This contains $p^mO^{k+r}$ since $V$ is integral. Thus
$Z_N$ is a fixed-floor image and converges in $d_1$ to
the image lattice for $W$. Moreover
\[
 \begin{aligned} Z_N+(0\oplus O^r)&=(A_N+O^k)\oplus O^r,\\
 Z_N\cap(0\oplus O^r)
 &=0\oplus\big(V(A_N\cap O^k)+p^mO^r\big).
\end{aligned}
\]
Modularity gives
$\nu(Z_N)=\nu(A_N+O^k)-rm+\ell_m(V(A_N\cap O^k))$.
Since $p^NO^k\subset O^k\subset p^{-N}O^k$, we have
$A_N\cap O^k=(A\cap O^k)+p^NO^k$. The last length is
therefore independent of $N$. Passing to the limit gives
the second equality of \eqref{graphcancellation}.

As $\xi\to\infty$ the first line of \eqref{graphcancellation}
tends to $m\,r(VU)$ by left continuity. The second
tends to $\ell_m(VP)$ by convergence on the fixed
quotient. Since $J_p\le J$ this gives the sign.
To obtain the rank identity first, fix one prime $p$ and put
\[
 C(W)=k\log 2+\sum_{j=1}^r
           \log\!\left(1+\sum_i |V_{ji}|\right).
\]
Jensen's inequality in each output coordinate of $W$
in \eqref{entropyheight}, followed by letting its tolerance
decrease to zero, gives
\[
 0\le J(W)-J_p(W)\le C(W)/\log p .
\]
This estimate is independent of the shifts, $\xi$ and $m$.
By \eqref{graphcancellation}, first letting $\xi\to\infty$
with $m$ fixed and then letting $m\to\infty$, we obtain
\[
 0\le r(VU)-m^{-1}\ell_m(VP)
       \le \frac{C(W)}{m\log p},
 \qquad r(\widehat{VP})=r(VU)
\]
by \eqref{satlimit}. Here the generators $P_{x_i}(b_i)$
have already been fixed by Lemma~\ref{pureonray}.
Only these generators are used in the local calculation,
even when $V$ has no basis columns. In particular this
proof does not use an assigned lift of $VU$.

We now estimate the sum of the unnormalized losses.

Fix a finite prime set and take $\varepsilon=\xi^{-1}$
in \eqref{entropyheight}. Write $J_i(h)$ and $C_{\xi,i}(h)$
for the values after adding $h$ to the first-block shift
of column $i$. For $\|x_i\|>0$ put
$L_i=(\sqrt{2\pi}\|x_i\|)^{-1}$ and $G_i=\|x_i\|Z$.
For $h=\pm1$ only the $i$th cut in $U(t)$ changes,
by $-h/\xi$. The products are nested, so their image
ranks differ by at most the change in the marginal rank.
Consequently the integral in \eqref{graphcancellation}
changes by at most $mL_i/\xi$. Also
\[
 \begin{aligned}
 C_{\xi,i}(h)-C_{\xi,i}(0)
 &=\mathbb E\big[(\xi(G_i-b_i)+h)_+-(\xi(G_i-b_i))_+\big]\\
 &=\int_0^h\Pr(G_i>b_i-v/\xi)\,\dd v,\\
 |C_{\xi,i}(h)-C_{\xi,i}(0)-hu_i|&\le L_i/(2\xi).
 \end{aligned}
\]
For a constant column we have $G_i=0$ and $b_i\ne0$ after
the initial replacement. Both bounds hold with $L_i=0$
once $\xi|b_i|>m+1$. The supporting inequalities now give
\[
 J_i(0)-J_i(-1)\le s_i\le J_i(1)-J_i(0),\qquad
 |s_i-u_i|\le (m+1/2)L_i/\xi .
\]
The first-block column occupies only coordinate $i$.
The two allocations there are $s_i,1-s_i$. Use continuity
of binary entropy in those coordinates and Jensen's
inequality in the last $r$ coordinates. Let $\xi\to\infty$
on the fixed finite prime set before taking the supremum
over such sets. This proves
\eqref{preindex}. Divide by $m$ and use \eqref{satlimit}
at each prime.
\end{proof}

\subsection{Recovering ranks by clipping at a moving level}
\sectionopening{In this subsection, we clip the ray in \eqref{rayrep} at a moving level and use Lemma~\ref{chainvol} to recover the rank of a matrix image.}

Clipping from below allows us to estimate the integral from
below by finite right endpoint sums.

\begin{lemma}\label{matrixrankequal}
For every integer matrix $V$ with $r$ output coordinates, without any
identity-column restriction, and every list of steps,
\begin{equation}\label{matrixrankequation}
 r\left(\widehat{\sum_i v_i P_{x_i}(b_i)}\right)=
 r\left(\sum_i v_i F_{x_i}(b_i)\right).
\end{equation}
\end{lemma}
\begin{proof}
Put $A(t)=\sum_i v_i P_{x_i}(b_i+t)$ and
\[
 u(t)=r(\widehat{A(t)}),\qquad
 v(t)=r\Bigl(\sum_i v_i F_{x_i}(b_i+t)\Bigr).
\]
Both functions decrease and are bounded by the sum of the individual
Gaussian tails on $[0,\infty)$, by subadditivity of ranks.

For arbitrary $a\in\R$ append an identity block of zero partition filtrations
with shifts $a$. Use shifts $-b_i$ on the initial columns.
Dilate partition filtrations and all shifts by $\xi>0$. The global value
divided by $\xi$ is exactly
\[
 ar+\int_a^\infty v(t)\dd t .
\]
By \eqref{entropyheight} the difference from the local value
after division is nonnegative and at most
\[
 \frac1{\xi\log p}\sum_j\log(1+\textstyle\sum_i |V_{ji}|).
\]

The local value is the volume of
\[
 L_\xi=p^{-\xi a}\Lambda+\sum_i v_i p^{\xi b_i}N_p(\xi x_i).
\]
By \eqref{rayrep}, $L_\xi$ contains every $p^{-\xi t}A(t)$
and is the least closed upper bound of these terms and the
initial lattice. For minimality apply \eqref{floorimage}
to the finite approximations of $N_p(\xi x_i)$ in
\eqref{rayrep}, using $b=\xi(b_i+t)$ in the $i$th column.
Each shifted term maps into $p^{-\xi t}A(t)$ and the
initial term maps into the chosen output floor once its
starting level is sufficiently negative.

The same three
limits give containment in any finite-volume upper bound.
Let $H$ be any closed upper bound, specified in the boxes
$L_a=p^a\Lambda$ as in Section~\ref{satproof} and the
construction preceding Lemma~\ref{mixedadd}. Put
$B=p^{-\xi a}\Lambda$ and for integers $j$ sufficiently
large that $B\le L_{-j}$ form
\[
 C_j=H_{-j}\cap(L_\xi\cap L_{-j}).
\]
These are bounded lattices since $B\le C_j\le L_{-j}$.
They increase and lie below $L_\xi$. Their volumes
increase to a finite limit, so they are Cauchy in the
length metric. Their limit $C$ contains $B$ and every
$p^{-\xi t}A(t)$, each of which already lies in $C_j$
for sufficiently large $j$ at fixed $t$. The preceding
finite-volume argument gives $L_\xi\le C$, and the reverse
inclusion holds by construction. At each fixed box
$L_b$ the intersections $C_j\cap L_b$ are eventually
$H_b\cap(L_\xi\cap L_b)$. Passing to the limit gives
$L_\xi\cap L_b\le H_b$ for every $b$. Hence $L_\xi\le H$.

Replacing each
$A(t)$ for $t>a$ by its saturation gives an upper bound.
Use Lemma~\ref{chainvol} with the full chain below $a$ and
the saturated chain above, rescaling levels by $\xi$. This gives
\[
 \xi^{-1}\nu(L_\xi)\le ar+\int_a^\infty u(t)\dd t.
\]

Conversely take a fixed partition $a=t_0<\cdots<t_k$.
Starting with $p^{-\xi a}\Lambda$ adjoin $p^{-\xi t_i}A(t_i)$
in order. The preceding sum lies in $p^{-\xi t_{i-1}}\Lambda$.
Its relative length increment is therefore at least
$[A(t_i):p^{\xi(t_i-t_{i-1})}\Lambda]$. By \eqref{satlimit},
\[
 \liminf_{\xi\to\infty}\xi^{-1}\nu(L_\xi)
 \ge ar+\sum_{i=1}^k(t_i-t_{i-1})u(t_i).
\]
First refine the partition, then increase its upper endpoint.
We obtain $\int_a^\infty u=\int_a^\infty v$ for every $a$.

Finally each rank drop between $t-h$ and $t$ is at most
\[
 \sum_i\big\{\Pr(G_i\ge b_i+t-h)-\Pr(G_i\ge b_i+t)\big\},
 \qquad G_i=\|x_i\|Z .
\]
For $u$ this follows by applying rank submodularity in the
saturated space, or bounding the change modulo $p^m\Lambda$
by the sum of the individual changes and using \eqref{satlimit}.
The bound tends to zero as $h\downarrow0$. Subtract the two
integral identities at $a=t-h,t$, divide by $h$ and take the
limit. Thus $u(t)=v(t)$ everywhere, in particular at zero.
\end{proof}

\subsection{Extension from columns to subspaces}
\sectionopening{In this subsection, we apply \eqref{preindex} to the matrices in \eqref{rowpresentation} to extend the rank comparison to subspaces.}

We use the following structural assumptions
on the pure local objects. Joins and images are taken with
saturation. Meets are intersections, and the inverse image for
an integral matrix is the ordinary inverse image intersected
with the unit lattice of its source.

Use rank-nullity,
the dimension formula and scalar invariance for nonzero integers
in this calculus. Assume completeness for
$\delta(A,B)=r(A)+r(B)-2r(A\cap B)$ and separation by this metric.
Assume also that rational steps generate the rational space
in this metric. We prove the comparison for
the generated objects first.

A rational subspace obtained by finitely many operations has a
presentation
\begin{equation}\label{rowpresentation}
 S=\{Bz:z\in U,\ Cz=0\},\qquad
 U=\bigoplus_i F_{x_i}(b_i),
\end{equation}
with $B,C$ integral after clearing denominators. This notation
means the image of the kernel of $C$ on $U$. It is valid in
the pure calculus as well, with $P_{x_i}(b_i)$ in place of
$F_{x_i}(b_i)$ and images saturated. To combine two presentations
use disjoint variables.

For rational equations $Cz=0$ and output $Bz$,
choose positive integers $a,d$ with $aC,dB$
integral. Over $\Q$ the kernel of $aC$ is the
kernel of $C$, and multiplication of the entire
output by $d$ preserves its image subspace.
It is important to use the same denominator for
the whole output when the variables are constrained.
For $U=\{(u,u):u\in\Q\}$, clearing the columns of
$\operatorname{diag}(1,1/2)$ separately would replace the
line spanned by $(2,1)$ by $U$. In particular clear the whole relation $Tz-Bu=0$
when introducing an inverse image.

For a rational matrix $T$ and pure local objects $P,Q$
use an integer $n>0$ with $nT$ integral. The operations
corresponding to image and inverse image are
\[
 \widehat{(nT)P},\qquad
 \Lambda_{\rm src}\cap(nT)^{-1}Q .
\]
They are independent of $n$. Indeed for $c\ne0$
integral, multiplication by $c$ on a closed integral
object is translation by $v_p(c)$, since the unit
factor acts invertibly in every finite interval.
Thus $\widehat{cA}=\widehat A$ and
$cA\le Q$ if and only if $A\le Q$ by purity.
Compare two denominators with their common multiple.
These assertions concern the saturated image and the
restricted inverse image. The actual image used for
a length calculation retains its specified matrix.

For a sum add the outputs, for an
intersection equate them and keep the first output. For an
inverse image introduce unrestricted variables from the full
step and equate their transformed value to the old output.
Products and images are immediate. The equality constraints
express rational relations in the pure calculus. Equivalently,
the operation equating two outputs takes the kernel of their
difference and maps it to the common output.

Here are the details for the saturated calculus. Let
$D_i$ be the \emph{actual} integral images of the two
kernels in presentations $(B_i,C_i,U_i)$ before saturation.
At precision $n$ put all the equations, including
$B_1z_1=B_2z_2$, on the two lists of integral variables.
Project the common output to precision $m\le n$.

In the
limit $n\to\infty$ the possible outputs form $D_1\cap D_2$.
Indeed one may impose the two kernel conditions first,
since their solution images at fixed precision are decreasing
limits. More explicitly, for each fixed $l\ge m$ the limit
of the outputs lies in the projection of
$(D_1)_l\cap(D_2)_l$ by continuity of meet at $l$.

Conversely that intersection at $l=n$ projects into the
possible outputs at $m$ for the equations at $n$. Now
use the intersection rule of Section~\ref{satproof}. The same
argument permits a fixed linear map on one output before
equating them. By rank exactness there,
\[
 \widehat{D_1\cap D_2}=\widehat D_1\cap\widehat D_2,\qquad
 \widehat{T D_1}=\widehat{T\widehat D_1}.
\]
For inverse image under $T$ take the first image to be
the graph of $T$ on the unit lattice, the second the
product of that lattice with $D_2$, then project to
the source. The graph is pure by its identity coordinate.
This proves the required assertion even when the integral
image itself misses part of the reduction of its saturation.

In either realization the rank of \eqref{rowpresentation} equals
\[
 r\left(\binom{C}{B}U\right)-r(CU).
\]
It agrees by Lemma~\ref{matrixrankequal}.
In fact the column rank identity follows directly
from \eqref{preindex} and \eqref{satlimit}, by
division by $m$ and passage to infinity at a fixed
prime. Write $P=\prod_i P_{x_i}(b_i)$ and $W=\binom C B$. Let $T$ project to
the first block. Since $\ker T$ in the unit lattice
is pure, Section~\ref{satproof} gives
\[
 \widehat{WP}\cap\ker T
 =\widehat{WP\cap\ker T}
 =0\oplus\widehat{B(P\cap\ker C)} .
\]
The middle intersection imposes the exact equation
at all precisions. Also
$\widehat{T\widehat{WP}}=\widehat{CP}$.
Rank-nullity on $\widehat{WP}$ therefore gives
\[
 r\big(\widehat{B(P\cap\ker C)}\big)
   =r(WU)-r(CU)=r(S).
\]

The same is true of
an intersection of any two presentations, hence of their distance.
Zero distance proves independence of presentation. Thus all
finite expressions have a common isometric lift $S\mapsto S^\circ$.
Products, meets and inverse images commute with the lift by
construction, and $T S^\circ\subseteq (TS)^\circ$ for integral
$T$.

For the passage to completions, intersection with a fixed
space and image under a fixed matrix do not increase $\delta$.
Indeed on a nested pair the rank drop cannot increase, and for
general pairs one passes through their meet. Inverse images obey
the same estimate by intersecting with the range before lifting.
Therefore these identities extend continuously.

For equivariance let $g$ be a renaming preserving both $J$
and $J_p$ on every matrix test with the same shifts.
This is precisely \eqref{experimentinvariance}, proved
by applying $g$ on all copies before taking limits.
Then
\eqref{precision} is unchanged on applying $g$ to every
occurrence of each filtration in a presentation, with the
matrices, shifts and standard intervals fixed.
By Lemma~\ref{presentationisometry} the resulting map on
generated intervals preserves distances and projections.
Its inverse is induced by $g^{-1}$.  It commutes with
translations, since these change only the levels.
Consequently the limits defining $N_p(x)$ are carried
to those defining $N_p(gx)$.  Taking the decreasing
intersection in Lemma~\ref{pureonray} now gives
$gP_x(b)=P_{gx}(b)$.  Equivariance follows on finite
presentations by the kernel and image formulas above,
and on their closure by continuity.

In particular $F_x(b)^\circ=P_x(b)$. This proves the missing
inclusion in \eqref{steptolocal} and thus the local comparison,
under the pair, saturation and completeness assumptions of this
section. The rank in \eqref{matrixrankequation} uses saturation.
For example, multiplication by $p$ and by $p^2$ on the full
line both reduce to zero, whereas their local indices have
lengths $1$ and $2$, respectively.

To summarize, first construct $N_p$ from \eqref{precision}
as in Section~\ref{localmodel}. The two-column equality
gives the pure cuts of Lemma~\ref{pureonray}.
Proposition~\ref{graphatdepth} then computes the ranks of
the saturated images of their products, before extending
the lift to words. This supplies the realization needed in
Proposition~\ref{localfromsteps}, including
\eqref{steptolocal} at every real threshold.

\begin{proposition}\label{stackedlift}
Assume the column estimate \eqref{preindex} and the
finite intervals, projections and shifts of
Section~\ref{satproof}. In \eqref{rowpresentation} put
$W=\binom C B$, let $P$ be the product of the given
local steps and put $u_i=r(F_{x_i}(b_i))$. Write
\[
 c(V)=\sum_i b(u_i)+\sum_j\log\left(1+\sum_i|V_{ji}|\right).
\]
There is a construction of $S^\circ$ from $WP$ which
does not use lifts of kernels or of images. At depth
$m\ge1$, given integers $s,v\ge0$, set $l=m+v$,
$n=s+l$. At each prime form the following subobject
in the quotient of the output lattice at $m$:
\begin{equation}\label{graphslice}
 Q_p=\left\{p^{-s}Bz\bmod p^m:
     z\in P_n,\quad Cz=0\bmod p^n,\quad
                           Bz=0\bmod p^s\right\}.
\end{equation}

Here division identifies the last $l$ layers with
the interval of length $l$, before projection to $m$.
With $\delta_p$ denoting the sum of the two directed
lengths in the quotient,
\begin{equation}\label{graphsliceerror}
 \sum_p(\log p)\,\delta_p(Q_p,(S^\circ)_m)
 \le \frac{m}{m+v}c(C)+\frac{m}{m+s}c(W).
\end{equation}
Thus for positive integers $k,m$, taking $s=v=(k-1)m$ gives error at most
$(c(C)+c(W))/k$ from the single depth $(2k-1)m$,
uniformly in the output depth.

The right side is bounded
independently of the steps since $b(u_i)\le\log 2$.
\end{proposition}
\begin{proof}
Fix $p$. For a compatible integral image $A$ write
$A_j$ for its projection, $\ell_j(A)=|A_j|_p$ for
its length, and
\[
 A^{(t)}=p^{-t}(A\cap p^t\Lambda),\quad
 E_A=\bigvee_{t\ge0}A^{(t)},\qquad
 d_j(A)=j r(E_A)-\ell_j(A).
\]
The lattice $\Lambda$ here has the arity of $A$.
By \eqref{incsat}, $d_j$ is increasing and concave,
$d_0=0$, and
\begin{equation}\label{shiftedmissing}
 j r(E_A)-\ell_j(A^{(t)})=d_{t+j}(A)-d_t(A)
                  \le\frac j{t+j}d_{t+j}(A)\quad(j>0).
\end{equation}
This uses only the compatible images, before identifying
any rational subspaces.

\proofstep{The joint image}
Take $A=WP$, $E=E_A$, let $T$ be projection to the
$C$ output coordinates and identify the last coordinates with $\ker T$.
Define the lift by $H=E\cap\ker T$. Since
$CP\le TE\le E_{CP}$, \eqref{preindex} gives
\[
 r(E)=r(WU),\quad r(TE)=r(CU),\qquad d_j(TE)\le d_j(CP).
\]
Indeed $T A^{(t)}\le(CP)^{(t)}$ at every $t$.
For the following calculation allow any pure $E$ and any
integral map $T$. Put $H=E\cap\ker T$, write $T_l$ for
the induced map at depth $l$, set $D_l=E_l\cap\ker T_l$,
and write $\pi_{lm}$ for projection to depth $m$.
At depth zero use the zero object.

For $l\ge m$ let $T_l$ denote the induced matrix at depth $l$.
By purity,
\[
 E_l\cap\ker\pi_{lm}=p^m E_{l-m}.
\]
Here the right side is the translate into the last $l-m$ layers.
As $T_l$ on those layers is the translate of $T_{l-m}$,
\[
 D_l\cap\ker\pi_{lm}=p^m D_{l-m}.
\]
Moreover $\bigcap_{l\ge m}\pi_{lm}D_l=H_m$ by the
compatible-family intersection rule. In general $D_m$ alone
need not equal $H_m$. Hence
\begin{align*}
 |\pi_{lm}D_l|_p
 &=m r(E)-\ell_l(TE)+\ell_{l-m}(TE)\\
 &=m\big(r(E)-r(TE)\big)+d_l(TE)-d_{l-m}(TE).
\end{align*}
As $l$ increases, the left side decreases to $|H_m|_p$
and the last difference tends to zero by \eqref{incsat}.
Return to $E=\widehat{WP}$ and take $T$ to be the
projection onto the $C$ coordinates. Thus $H$ is pure of rank $r(WU)-r(CU)=r(S)$.
The same calculation proves rank-nullity for a pure
domain without any inverse image assertion about the lift.

For two presentations, with joint outputs $(c,b)$ and
$(c',b')$, use the integral change of coordinates
\[
 (c,b,c',b')\longmapsto(c,c',b-b',b).
\]
It and its integral inverse commute with all shifts and
projections. The saturation of a product is the product
of the saturations, since the two shifts can be taken
equal by increasing the smaller one. Consequently the
lift obtained for the intersection is exactly the
intersection of the two lifts. Equality of
presented rational spaces therefore gives equality of
the lifts by rank and inclusion. More explicitly,
for presentations $a,b$ write $a\wedge b$ for the joint
presentation just constructed, $S_a$ for its individual
rational output at $a$ and $H_{p,a}$ for the corresponding
local kernel. Then
\[
 \begin{aligned}
 r(H_{p,a})&=r(W_a U_a)-r(C_a U_a)=r(S_a),\\
 H_{p,a\wedge b}&=H_{p,a}\cap H_{p,b},\\
 r(H_{p,a})+r(H_{p,b})-2r(H_{p,a\wedge b})
 &=r(S_a)+r(S_b)-2r(S_a\cap S_b).
 \end{aligned}
\]
Thus $S_a\mapsto(H_{p,a})_p$ is well defined and isometric
for the supremum of the pure rank distances over all primes.
For a rank Cauchy sequence of words the same Cauchy bound
holds at every prime. Taking the limit at each prime first
and then the supremum gives convergence in this product
distance, independently of the presenting sequence.

The identity
presentation gives back each original step. Products
are preserved, and for an integral $V$ applying
$(c,b)\mapsto(c,Vb)$ gives $VH(S)\le H(VS)$.
In fact the saturation of $VH(S)$ has rank $r(VS)$:
intersect $S$ with $\ker V$ using the presentation on
unrestricted variables, for which the local kernel is
$\ker V$ in the unit lattice. Apply the rank-nullity
identity just proved.

Finally the graph of $V$ on
unrestricted variables is pure by its first coordinate.
Its intersection with the product of the full source
and $H(S)$ gives the inverse image rule by projection,
since projection of this graph intersection is pure
by the shift condition. This proves the lift identities
on presentations, with the same extension by continuity
as above. In particular $H=S^\circ$.

\proofstep{The two directed lengths}
In the interval at $l$ put $L=(A^{(s)})_l\le E_l$.
Then \eqref{graphslice} is precisely
$Q_p=\pi_{lm}(D_l\cap L)$ on the last coordinates.
Indeed first divide the joint image by $p^s$ on
the divisible part, then impose zero on the first
coordinates through depth $l$. The test on $Cz$ thus runs
through depth $s+l$, even when $v>0$. As $Q_p\le\pi_{lm}D_l$,
\[
 [Q_p:H_m]_p
 \le d_l(TE)-d_v(TE)
 \le (m/l)d_l(CP).
\]

In the opposite direction $H_m\le\pi_{lm}D_l$.
Put $D'=D_l+L$ and $Y=E_l/L$. For a subobject $A$
of the interval at $l$ write $p^mA$ for the translated
full lift projected back to this interval. Translation of full lifts preserves sums. Hence
\[
 p^mD'=p^mD_l+p^mL,\qquad
 p^mD_l\le D_l,\qquad p^mL\le L.
\]
By modularity,
\[
 D_l\cap(L+p^mD')=D_l\cap(L+p^mD_l)=(D_l\cap L)+p^mD_l .
\]
Its projection is $Q_p$, since $\pi_{lm}(p^mD_l)=0$.
The quotient of $D_l$ by this intersection has length
$[D':L+p^mD']_p$ by modularity. Projection cannot increase
this length, whence
\[
 \begin{aligned}
 [H_m:Q_p]_p
 &\le [D':L+p^mD']_p
 \le [E_l:L+p^mE_l]_p\\
 &= |Y|_p-|p^mY|_p,\qquad p^mY=(p^mE_l+L)/L .
 \end{aligned}
\]
For the second inequality use the finite interval consequence
of Theorem~\ref{closedshift}. Indeed the full lifts of
$L,D',E_l$ have equal rank. The two lengths are therefore
the lengths over the full lift of $L$ of the intersections
of the respective upper lifts with the translate $p^{-m}L$.
This argument works also at nonintegral depths.
Now $|Y|_p=d_n(A)-d_s(A)$ by \eqref{shiftedmissing}.
In the last $v$ layers of the interval at $l$, division
by $p^m$ identifies $p^m E_l$ with $E_v$, and
$L\cap p^m E_l$ with $(A^{(s+m)})_v$.

For the latter,
the additional $m$ zeros after removing $s$ zeros
mean precisely $s+m$ initial zeros in $A_n$.
Consequently
\[
 |p^mY|_p=d_n(A)-d_{s+m}(A),\qquad
 [H_m:Q_p]_p\le d_{s+m}(A)-d_s(A)
             \le\frac{m}{s+m}d_{s+m}(A).
\]
At $v=0$ the last interval is zero. Sum the two
bounds by \eqref{preindex} for $C$ and $W$. No index
estimate for a kernel and no choice of height has
entered the argument.
\end{proof}

\section{Weighted copies and simultaneous Gaussian laws}\label{replica}
\sectionopening{The initial law \eqref{normalrank}~(\S\ref{degrees}) concerns comparable chains.
We now derive the pair law
in Input~\ref{pairrules} for arbitrary chains and, at the same
time, a replication identity for every matrix test. We specify
the preliminary realization that this passage needs.}

\begin{arithinput}[Preliminary realization]\label{prelimreal}
Suppose a global rank model with mass one realizes
\eqref{normalrank} for comparable chains. It has the dilation
and disjoint product rules, including multiplicativity of
intersection ranks for objects from disjoint boxes. Two flags
have a joint law whose upper rectangle masses are their step
intersection ranks.

In independent boxes the product adds
the weights on the common refinement of the flags.
Assume enough disjoint copies.
We require invariance under simultaneous renaming of the
supported coordinates for the rank model and for each of
$J,J_p$. A renaming is applied to the entire finite family
of columns, with all repetitions retained.
Use \eqref{indarray} for finite presentations on disjoint
boxes in every arity. For $J,J_p$ assume the matrix comparisons,
additivity, identity and shift rules of
Proposition~\ref{directcolumns}, together with $J_p\le J$,
the prime compensation rule and \eqref{entropyheight}.
For every admissible matrix test, every partition filtration
$z$ supported off the union of the supports of its columns,
and $f=J,J_p$, require
\[
 f(V,(x_i\boxplus z)_i,\beta)=f(V,x,\beta).
\]
Here $J$ is the global rank integral.
All comparisons hold with an arbitrary unchanged direct
summand.  If further columns are added in the same output
space, the common factor rule applies to the enlarged test
with $z$ added to every column and supported off the
supports of all its columns.
\end{arithinput}

The estimate \eqref{removeblocks} below will be used before constructing local lattices. For $J$ the common factor identity follows from
\eqref{indarray} by the argument after \eqref{signedlimit}.
For $J_p$ we use Theorem~\ref{freshfactors} before binary
decoding and take the limits of Sections~\ref{binarylift}
and~\ref{signed}. Indeed on a union of two disjoint boxes
the positive translate of $x_i\boxplus z$ is the sum
of $x_i^{[a]}$ and $z^{[a]}$ on the respective boxes.
The common factor identity thus passes to the limit.
For two columns, apply the identity in both orders and
subtract $2t$ to obtain the invariance of $H_p$.

For each output $j$ choose a column $i_j$ equal to the
$j$th standard basis vector. Column selection and the
global upper bound give
\[
 \sum_{j=1}^{r}\beta_{i_j}
 \le f(V,0,\beta)\le J(V,0,\beta)
 \le r\max(0,\max_i\beta_i).
\]
The empty test has value zero. Suppose that all the $y_i$
are supported off the union of the supports of the $x_i$.
For the pair of flags of $x_i$ and $x_i\boxplus y_i$
write $G_i,G'_i$ for their two scalar weights. The
disjoint sum rule gives
$\mathbb E(G'_i-G_i)^2=\|y_i\|^2$.
Apply Proposition~\ref{directcolumns} in both directions
at $c=0$. Since $\mathbb E(G'_i-G_i)=0$,
\begin{equation}\label{removeblocks}
 \left|f(V,(x_i\boxplus y_i)_i,\beta)-f(V,x,\beta)\right|
 \le\frac12\sum_i\mathbb E|G'_i-G_i|
 \le\frac12\sum_i\|y_i\|.
\end{equation}
This argument uses neither joint normality for incomparable
pairs nor a realization by local lattices.

\subsection{Divisor weights and independent copies}
\sectionopening{The Gaussian limit in Lemma~\ref{gaussall} requires $\max w_{d,k}\to0$.
Replication also requires matching the weights after each
one is replaced by $q$ copies scaled by $q^{-1/2}$.}

For $n\ge2$ take the positive divisors $\mathcal D_n$ of $(n!)^n$
and put $D_n=|\mathcal D_n|$. Form the array
\begin{equation}\label{divweights}
 w_{d,k}=(D_n d)^{-1/2},\qquad
 d\in\mathcal D_n,\quad 0\le k<d.
\end{equation}
\additionalresult
\begin{lemma}\label{divisormatching}
For the array \eqref{divweights},
\[
 \sum_{d,k}w_{d,k}^2=1,\qquad
 \max_{d,k}w_{d,k}=D_n^{-1/2}\le(n+1)^{-1/2}.
\]
For every fixed positive integer $q$, the array of
$q$ copies scaled by $q^{-1/2}$ can be matched to the
original array with equal weights on matched entries and
unmatched squared mass on each side equal to
\[
 \epsilon_n(q)=D_n^{-1}\#\{d\in\mathcal D_n:qd\notin\mathcal D_n\}
 \le\sum_{\ell\mid q,\ \ell\ {\rm prime}}
 \frac{\operatorname{ord}_\ell q}{1+n\operatorname{ord}_\ell(n!)}
 \longrightarrow0 .
\]
\end{lemma}
\begin{proof}
Each $d$ contributes $d/(D_nd)=1/D_n$.
The divisors $2^a$ for $0\le a\le n$ give $D_n\ge n+1$. For the bound on $\epsilon_n(q)$ use
the union over primes dividing $q$.
Indeed the divisor exponents are independently uniform on their
integer ranges. Replace each weight by $q$ copies divided by
$\sqrt q$. On the good divisors this list injects into the old
one, preserving weights, by
\[
 (d,k,h)\longmapsto(qd,qk+h),\qquad 0\le h<q .
\]
Indeed $w_{qd,qk+h}=q^{-1/2}w_{d,k}$. The matched
squared mass on either side is $1-\epsilon_n(q)$.
\end{proof}\endgroup

For each partition filtration $x$ let $T_n x$ be the product of independent
copies of $x$ with weights \eqref{divweights}. Use the same
copies for all partition filtrations of a matrix, so the dependence between
different columns is retained. For each $n$ fix disjoint
injections of the entire countable coordinate set into
itself, one for each copy, preserving alphabet sizes.
Restrict these injections to the union of the supports
in any finite test. The restrictions are compatible under
enlargement and are unique up to simultaneous renaming.

\begin{lemma}\label{gaussall}
The pair laws of $T_nx,T_ny$ tend to the centered Gaussian
with the covariance matrix of the original pair, even if
this matrix is singular. The same holds for the joint upper
rectangle probabilities at all fixed thresholds.
\end{lemma}
\begin{proof}
The pair law of a disjoint sum is the convolution of the pair
laws. For finite flags refine both chains in each box into
successive joint pieces by taking double differences of the
intersection ranks. More explicitly the piece for two steps
$A,B$ with next smaller steps $A',B'$ has rank
\[
 r(A\cap B)-r(A'\cap B)-r(A\cap B')+r(A'\cap B').
\]

We justify multiplication of these masses for the actual
joins defining the two sums. In each box $i$ use the
increasing grid $D_{i,j}$ of \eqref{gridflag}, where
$j$ is a pair of indices. Put
\[
 D_{i,j}^-=\bigvee_{h<j}D_{i,h},\qquad
 p_{i,j}=r(D_{i,j})-r(D_{i,j}^-).
\]
For a tuple $J=(j_i)_i$ take $D_J=\bigcap_i D_{i,j_i}$
on the common box, extending each step trivially.
For any lower set $H$ of tuples,
\begin{equation}\label{boxgridlaw}
      r\left(\bigvee_{J\in H}D_J\right)
                 =\sum_{J\in H}\prod_i p_{i,j_i}.
\end{equation}

To see this order all tuples by a linear extension
starting with $H$. When adjoining $D_J$, the previous
join contains each face obtained by changing one
$D_{i,j_i}$ to $D_{i,j_i}^-$. Indeed intersection with
an object from the other boxes preserves joins on box
$i$, by multiplicativity of ranks and modularity.
Indeed, for $A,A'$ in the first box and $B$ in the
union of the other boxes,
\[
 \begin{aligned}
 r((A\cap B)+(A'\cap B))
  &=\bigl(r(A)+r(A')-r(A\cap A')\bigr)r(B)\\
  &=r((A+A')\cap B).
 \end{aligned}
\]
The inclusion and faithfulness of rank give equality.
Iterating gives the required assertion for the whole
join defining $D_{i,j_i}^-$. If $C$ is the intersection
in the first $m$ boxes and $C^-$ its sum of faces, adjoining
$B^-\le B$ in a new box gives
\[
 r(C\cap B)-r((C^-\cap B)+(C\cap B^-))
             =(r(C)-r(C^-))(r(B)-r(B^-)).
\]
Here the common part is $C^-\cap B^-$. This proves the
codimension formula by induction, including zero increments.
Hence every rank increment is at most the stated product.
All increments sum to one since the last tuple is full,
and all products sum to one. Every bound is therefore
an equality, proving \eqref{boxgridlaw}.

The map from lower sets to joins preserves unions and
therefore also intersections, by modularity and
\eqref{boxgridlaw}. The two weight sums at any two
thresholds are represented by the lower sets on which
the respective sums exceed or equal those thresholds.

Indeed for a single sum the unused index in each box
can be set to its maximum, and successive additions
use \eqref{gridflag}. Intersecting the two lower sets
gives exactly convolution of the pair laws. Clipping
and rounding give the same identity for square-integrable
weights by metric continuity, or by passage to the limit
at continuity points of the joint distribution.

Let $\phi$ denote the characteristic function of the original
pair and $\Sigma$ its covariance. The one-variable laws are
centered by \eqref{normalrank}. For fixed $z\in\R^2$,
\[
 \phi(u z)=1-\tfrac12 u^2 z^{\mathsf T}\Sigma z+o(u^2).
\]
Thus $\prod_{d,k}\phi(w_{d,k}z)\to
\exp(-z^{\mathsf T}\Sigma z/2)$ by summing logarithms near one.
L\'evy's continuity theorem~\cite[Theorem~3.10.5]{durrett}
gives weak convergence to $N(0,\Sigma)$, even for singular $\Sigma$.
Each marginal is already Gaussian, with variance unchanged by
$T_n$. Nonconstant marginals have no atoms.

If a marginal is
constant zero, its threshold condition is deterministic for all
$n$ and can be removed or gives probability zero. The remaining boundary lies in a finite union
of coordinate hyperplanes of Gaussian measure zero. The probabilities
therefore converge by \cite[Theorems~3.10.1(v) and~3.10.2]{durrett}.
\end{proof}
\subsection{One limit for all tests}
\sectionopening{In this subsection, we take a common limit over the weighted copies of Lemma~\ref{gaussall} to obtain the simultaneous replication of Proposition~\ref{simrep}.}

Fix a free ultrafilter on the positive integers. For each prime
and each admissible test put
\[
 f^*(V,x,\beta)=\lim_{\mathcal U} f(V,T_n x,\beta)
 \qquad(f=J,\ J_p).
\]
The limits exist by \eqref{removeblocks} applied with the first
argument zero and $\|T_n x_i\|=\|x_i\|$.

The inequality $J_p\le J$,
renaming invariance, shift identities and the common-factor
identity pass to this limit.
Indeed $T_n(x_i\boxplus z)=T_nx_i\boxplus T_nz$
for a common independent factor, and $T_nz$ remains
supported off every $T_nx_i$. A comparison between two
matrix tests is carried to one between their copied tests
by the same injections on the union of both lists.
In particular equal partition filtrations remain equal
wherever the column substitution requires it. The zero
filtration is unchanged, so the identity normalizations
and the bounds at zero are uniform in $n$.
For \eqref{entropyheight} fix $V,x,\beta$
and the finite prime set. Use accuracy $1/n$ and take the
ultralimit of the weights in the compact product of probability simplices for the output coordinates.

For every $\beta'$ the same limiting weights support $J^*$,
and continuity of $E_V$ passes the prime inequality to the
limit. The supporting inequality is preserved simultaneously
for all shifts, since the ultrafilter and the weights have been
fixed before evaluating it at $\beta'$.

For the rational realization form the metric ultraproduct in
each finite arity using the rank distance $\delta$ of
Section~\ref{ranklift}. Rank, intersection, sum, integral
images and inverse images descend by their rank Lipschitz
estimates. Represent the step at $t$ by the sequence
$(F_{T_nx}(t))_n$. This defines a left-continuous filtration
since its ranks are the fixed left-continuous marginal tails
and it is nested.

The limits at both ends follow likewise.
Lemma~\ref{gaussall} gives its pair law. Rank of any fixed
matrix of steps is the ultralimit of the ranks. For integrating
over the level, truncate first to $[-A,A]$. The integrand
before centering is decreasing and lies in $[0,r]$, so mesh
$\delta_0$ gives error at most $r\delta_0$, uniformly in $n$.
The omitted tails are uniformly small by the fixed marginal
laws and an identity block.

Thus the rank integral is $J^*$.
The same approximations by finite flags preserve the disjoint
sum rule. Multiplicativity on finite expressions from disjoint
boxes passes directly by taking limits of the ranks. Restrict
to the metric closure of the generated spaces. This gives
the density needed in Section~\ref{ranklift}. For a concrete
vector space realization of all the finite equation systems
at once see Proposition~\ref{exactvectors}. The limits above
are in the rank metric.

Write $F^*_x$ for the filtration just obtained. We check
the pair and product rules for these replicated functions. For a pair $(x,y)$ let $(X,Y)$ have the original
pair law. The copied pair has the law of
\[
 \sum_{d,k}w_{d,k}(X_{d,k},Y_{d,k})
\]
for independent copies of this pair. Its covariance matrix
is unchanged. Thus Lemma~\ref{gaussall} gives a centered
Gaussian pair for the limiting steps, with
$d(x,y)^2=\mathbb E(X-Y)^2$. On disjoint boxes the
preliminary pair laws convolve by \eqref{boxgridlaw}, so
these squared distances add. For $\xi>0$ the copied
dilations satisfy $T_n(\xi x)=\xi T_nx$, whence
$F^*_{\xi x}(b)=F^*_x(b/\xi)$ at every cut. A renaming acts
by its conjugate on each copy. For a common independent
factor $z$, the equality
$T_n(x\boxplus z)=T_nx\boxplus T_nz$ holds on the same
copies for both arguments. Applying the two invariances to
$J_p$ in both column orders and passing to the limit gives
the required invariances of $H_p$.

For each prime use \eqref{precision} with $J_p^*$.
The appended identities admit all rectangular integral
matrices, and the triangular and substitution inequalities
pass to these tests as in Section~\ref{localmodel}. The
two truncation losses for the tag $(x,h)$ on $[a,e]$
are bounded in sum by
\[
 \mathbb E(G_x+h+a)_++\mathbb E(-e-h-G_x)_+ .
\]
Letting first $a\to-\infty$ and then $e\to\infty$ gives
$p^{-h}N_p(x)$ of volume $h$ and $N_p(0)=O$. For a matrix
with a designated basis the sum of the second losses on
that basis bounds the error in removing the output floor.
This identifies the volume of the sum with $J_p^*$ before any use of pure lifts. Proposition~\ref{finiteflagquad}
applies to these same matrix values and gives the
quadrilateral inequality in Input~\ref{pairrules}.

\begin{proposition}[Simultaneous replication]\label{simrep}
For a matrix of partition filtrations $x_{ij}$ supported, for each $j$, on a
box disjoint from the other boxes, take positive integers $q_j$.
Let $x_{ij}^{(h)}$ be copies on disjoint boxes indexed by $(j,h)$,
using the same renaming for the entire column family indexed by
$i$. Then for $f^*=J^*,J_p^*$,
\begin{equation}\label{reptest}
 f^*\left(V,\left(\mathop{\boxplus}_j x_{ij}\right)_i,\beta\right)
 =
 f^*\left(V,\left(\mathop{\boxplus}_{j}
   \mathop{\boxplus}_{h=0}^{q_j-1} q_j^{-1/2}x_{ij}^{(h)}
                  \right)_i,\beta\right).
\end{equation}
\end{proposition}
\begin{proof}
Before taking the limit apply Lemma~\ref{divisormatching}
on each box with $q=q_j$.

For fixed $j$ the matching of $(d,k,h)$ with
$(q_jd,q_jk+h)$ uses the same coordinate bijection
for every $i$. These partial bijections have disjoint
domains and disjoint ranges as $j$ varies. Their union
extends, separately for each alphabet size, to a
permutation of the coordinates by matching the two
complements. Thus the matched terms agree under one
renaming, with $V$ and $\beta$ unchanged.
On either side the squared norm omitted from partition filtration $i$ is
$\sum_j\epsilon_n(q_j)\|x_{ij}\|^2$. Remove the unmatched
terms on both sides with \eqref{removeblocks}. The difference
is bounded by
\[
 2\sum_i\left(\sum_j\epsilon_n(q_j)\|x_{ij}\|^2\right)^{1/2}
 \longrightarrow0.
\]
\end{proof}

The global identity also gives the rank of every integral
matrix of steps, even without standard basis columns.
Write $z_i,z'_i$ for the two families in \eqref{reptest}.
For the limiting filtrations $F^*$ and thresholds $b_i$ put
\[
 R_z(t)=r\Big(\sum_i v_i F^*_{z_i}(b_i+t)\Big).
\]
Append $I_r$ with the zero filtration and shift $a$ on every
new column. With shifts $-b_i$ on the original columns,
\eqref{reptest} gives
\[
 ar+\int_a^\infty R_z(t)\,\dd t
 =ar+\int_a^\infty R_{z'}(t)\,\dd t
 \qquad(a\in\R).
\]
Subtract the identities at $a=-h$ and $a=0$, divide by
$h>0$ and let $h\downarrow0$. Both ranks are left continuous
since their changes are bounded by the sum of the marginal
rank changes. Hence $R_z(0)=R_{z'}(0)$. This argument retains
the full step at a zero-variance threshold. Applying the same
identity to the two matrices in \eqref{rowpresentation}
preserves the rank of every finite presentation.

For rational coefficients clear the denominators in each
column of the stacked matrix, using the same multiplier in
its restriction to the equations. Multiplication by a
nonzero rational scalar maps each rational step onto
itself. This argument concerns rational ranks only. For
integral lengths keep the original integral matrices in
\eqref{precision} with their appended identity columns.

The transformation of a
residue spectral parameter under replication requires the
additional local identification used in \eqref{logmeasure}.
The identity here concerns the matrix tests before that
identification.
\section{Making the prime functionals additive}\label{primeadd}
\sectionopening{Proposition~\ref{addprimes} replaces each subadditive
$q_p$ by an additive minorant $J_p$ while retaining the
single bound $\sum_{p\in P}(\log p)(J-J_p)\le R$.
The comparisons in \eqref{primecontext} control what
happens when another block is adjoined.}

Work first with a finite prime set $P$, a finite coordinate box
and a finite set of partition filtration breakpoints.
The shifts of the columns may still be arbitrary real numbers.
Write $a=(V,x,\beta)$ for a test, $a+b$ for block sum, and
identify tests up to output and column permutations. This gives
a commutative monoid with the empty test as zero. Suppose $J$
is additive and equals $\sum_i\beta_i$ on identity matrices.

Let $\mathcal W(a)$ consist of nonnegative weights $w$ supported
on $V$, with $\sum_i w_{ji}=1$ for each $j$, such that the column
sums $\sum_j w_{ji}$ support $J$ at $\beta$ as in \eqref{entropyheight}.
Assume this set is nonempty. It is compact by the closed
supporting inequalities. Define
\[
 R(a)=\max_{w\in\mathcal W(a)} E_V(w),\quad
 \lambda_p=\log p,\quad W=\sum_{p\in P}\lambda_p,\quad
 B(a)=WJ(a)-R(a).
\]
Then $R$ is additive.

The weights split on a block diagonal
support, and the supporting inequalities split by varying
the shifts of just one block. Conversely, one may combine the
two supports by addition. In particular $R(d)=0$ for an
identity test $d$.

\Needspace{6\baselineskip}
\begin{proposition}\label{addprimes}
Suppose real functions $q_p$ on the tests satisfy
\begin{align}
 q_p(a+b)&\le q_p(a)+q_p(b),&
 q_p(a)&\le J(a),\notag\\
 B(a)&\le\sum_{p\in P}\lambda_p q_p(a).\label{rawprime}
\end{align}
Then there are additive $J_p\le q_p$ such that
\[
 \sum_{p\in P}\lambda_p\big(J(a)-J_p(a)\big)\le R(a),
 \qquad J_p(d)=J(d)\quad(d\text{ an identity test}).
\]
They preserve every comparison
\begin{equation}\label{primecontext}
 \big(\forall u,\ q_p(a+u)\le q_p(b+u)+c\big)
 \quad\Longrightarrow\quad J_p(a)\le J_p(b)+c .
\end{equation}
\end{proposition}
\begin{proof}
Assume $P\ne\varnothing$, the empty case being immediate.
On an identity test $d$, \eqref{rawprime} and positivity of
$\lambda_p$ give $q_p(d)=J(d)$ for each $p$, including
the empty test.

Use variables $z_p(a)=\lambda_p J_p(a)$. Impose additivity,
$\sum_p z_p(a)\ge B(a)$ and all the upper bounds
$z_p(a)-z_p(b)\le\lambda_p c$ from \eqref{primecontext}.
These include $z_p(a)\le\lambda_p q_p(a)$ by subadditivity
and $z_p(0)=0$. The joint inequality at $a$ and the
upper bounds at the other primes give
\[
 \lambda_p J(a)-R(a)\le z_p(a)\le\lambda_p q_p(a).
\]
Each interval is thus forced by finitely many constraints.

An inconsistent finite system would give a cancelling linear
combination with a strict contradiction among the constants.
All variable coefficients are integers, since $\lambda_p$ has
been absorbed in $z_p$. The multipliers may be taken to be nonnegative integers.
Indeed, split each equality into two inequalities. Write the resulting system as $Az\le b$.
On the support $I$ of a Farkas certificate we have
\[
 A_I^{\mathsf t}u=0,\qquad u>0,\qquad b_I^{\mathsf t}u<0.
\]
The kernel of $A_I^{\mathsf t}$ has a rational basis.
Approximation in this basis preserves both strict inequalities.
Extend the resulting rational vector by zero outside $I$.

Then clear denominators. This step works for arbitrary
real shifts and comparison constants. Add the tests of the joint lower
bounds with their multiplicities to obtain $A$ with total lower
bound $B(A)$. For a given $p$ combine the comparisons used
with their multiplicities into a single one
\[
 q_p(X_p+u)\le q_p(Y_p+u)+c_p\qquad\text{for every }u.
\]
This follows by replacing one summand at a time. Cancellation
of the coefficients, accounting for the additivity equations,
gives a common summand $Z_p$ with
$X_p+Z_p=A+Y_p+Z_p$. Indeed the positive and negative lists
from the additivity equations represent the same monoid element.
The contradiction among constants is
$B(A)>\sum_p\lambda_p c_p$.

Put $T_p=Y_p+Z_p$ and $T=\sum_{p\in P}T_p$. Then
\[
 q_p(A+T_p+u)\le q_p(T_p+u)+c_p
                       \qquad\text{for all }u.
\]
At step $j$ use $u=jA+\sum_{\ell\in P\setminus\{p\}}T_\ell$.
This gives the same two arguments at every prime. Summing
for $0\le j<m$ and then applying \eqref{rawprime} yields
\[
 mB(A)+B(T)\le\sum_p\lambda_p q_p(mA+T)
               \le\sum_p\lambda_p q_p(T)+m\sum_p\lambda_p c_p .
\]
In particular $m(B(A)-\sum_p\lambda_p c_p)\le R(T)$
for every positive integer $m$, contradicting strictness.
All finite systems are feasible. Adjoining finitely many
coordinate intervals preserves feasibility since each
is implied by finitely many constraints. Compactness of
the product of these intervals and closedness of each
constraint now give a simultaneous solution. The joint
lower bound and individual upper bounds force equality
on identity tests.
\end{proof}

The proof specializes the separation problem to the
additive lower bound $B=WJ-R$ on the whole test monoid.
This allows the common summand $T$ in the argument above.
In particular neither doubling nor a separate identity
minorant is needed here.

\subsection{A common averaging formula at all primes}
\sectionopening{In this subsection, we average the preliminary functionals in \eqref{rawprime} and bound the total additivity error uniformly over finite sets of primes by \eqref{jointaverageerror}.}

There is also a direct construction from the preliminary
values. It gives finite approximations with a bound on
the sum of the additivity errors over all primes.
In particular one can perform the additive selection
before taking any limit over finite prime sets.

\begin{proposition}\label{jointaverages}
Suppose $J,R$ are additive on the test monoid and
\eqref{rawprime} holds on every finite prime set for
the same subadditive functions $q_p\le J$. For tests
$a_1,\ldots,a_s$ and an integer $n\ge2$ put
\[
 C=1+\sum_i R(a_i),\qquad N=6n\lceil\log_2 n\rceil.
\]
There is a finitely supported random sum
\[
 V=\sum_i m_i a_i,\qquad m_i\in\Z_{\ge0},\qquad \sum_i m_i\le 2nNC,
\]
for which the functions
\[
 J_{p,n}(a)=\mathbb E\big(q_p(V+a)-q_p(V)\big)\le q_p(a)
\]
satisfy \eqref{primecontext} and, for $a,b$ on the list,
\begin{align}
 \sum_p\lambda_p\big(J(a)-J_{p,n}(a)\big)
    &\le R(a)+(1+R(a))/n,\notag\\
 \sum_p\lambda_p
   |J_{p,n}(a+b)-J_{p,n}(a)-J_{p,n}(b)|
    &\le 6C/n .\label{jointaverageerror}
\end{align}
An additive selection for all primes satisfying
Proposition~\ref{addprimes} on every finite prime set
can be obtained as a pointwise limit along a filter of
these averages.
\end{proposition}
\begin{proof}
Define
\[
 g_p(a)=\lambda_p(J(a)-q_p(a)),\qquad
 \Phi(a)=R(a)-\sum_p g_p(a).
\]
Each $g_p$ is nonnegative and superadditive. The
hypotheses give $0\le\Phi\le R$ by taking finite sums
first. Set
\[
 d_p(v,b)=g_p(v+b)-g_p(v)-g_p(b)\ge0,\qquad
 \sum_p d_p(v,b)=\Phi(v)+\Phi(b)-\Phi(v+b).
\]
In particular the sum is at most $R(v)+R(b)$.

Put
\[
 I=\{i:R(a_i)>C/n\},\qquad |I|\le n(C-1)/C .
\]
For $i\in I$ take independent counts $X_i$ with
\[
 \Pr(X_i=k)=w_k=
 \frac{(1+1/n)^{-|k-N|}}
 {\sum_{j=0}^{2N}(1+1/n)^{-|j-N|}},\qquad 0\le k\le2N .
\]
Then $\mathbb E X_i=N$. Adjacent probabilities satisfy
$|w_{k-1}-w_k|\le w_k/n$ for $1\le k\le2N$.
At the two ends $w_0=w_{2N}\le n^{-6}$ since
$(1+1/n)^n\ge2$. Set $X_i=0$ off $I$.
For $m\in\N^s$ allowing zero,
put $V_m=\sum_i(m_i+X_i)a_i$. Minimize
\[
 \mathbb E\Phi(V_m)+\frac1n\sum_i m_i(1+R(a_i)).
\]
At zero this is at most $N\sum_i R(a_i)$, so
only finitely many $m$ need be considered.

For a
minimizer take $V=V_m$. Then
\[
 \begin{aligned}
 \sum_i m_i(1+R(a_i))&\le nN(C-1),\\
 \sum_i(m_i+X_i)&\le N(n(C-1)+2|I|)\le 2nNC,\\
 R(V)&\le(n+2)N(C-1).
 \end{aligned}
\]
This bounds the number of summands even for arbitrarily
many tests of zero allowance. Comparison with
$m+e_i$ gives for $a=a_i$
\[
 \mathbb E\big(\Phi(V)-\Phi(V+a)\big)
      \le(1+R(a))/n .
\]
The left side equals
$\sum_p\lambda_p(J(a)-J_{p,n}(a))-R(a)$.
This proves the first estimate. The comparison rules
and upper bounds hold before averaging, by using the
same $V$ on both sides and applying subadditivity.

Write $L_p(a)=\lambda_p(J(a)-J_{p,n}(a))$. Since
$g_p$ is nonnegative and superadditive,
\[
 L_p(a+b)\ge L_p(a)\ge0 .
\]
If $a=a_i,b=a_j$ with $i,j\notin I$, comparison with
$m+e_i+e_j$ and with $m+e_j$ gives
\[
 \begin{aligned}
 \sum_p L_p(a+b)&\le R(a)+R(b)+(2+R(a)+R(b))/n
                      \le 4C/n,\\
 \sum_p L_p(b)&\le R(b)+(1+R(b))/n\le 2C/n .
 \end{aligned}
\]
These inequalities also hold for $i=j$. Hence
\[
 \sum_p |L_p(a+b)-L_p(a)-L_p(b)|\le 6C/n.
\]

Otherwise by symmetry take $a=a_i$ with $i\in I$.
For this $a$ and $b$ on the list the second sum in
\eqref{jointaverageerror} equals
\[
 \sum_p\left|\mathbb E d_p(V+a,b)-\mathbb E d_p(V,b)\right|.
\]
Condition on the other counts and compare the laws of
$X_i+1$ and $X_i$. On $1\le k\le2N$ the probability
difference is at most $w_k/n$ in absolute value.
After averaging, this part contributes at most
\[
 n^{-1}\sum_p\mathbb E d_p(V,b)
 \le n^{-1}\big(\Phi(b)+(1+R(b))/n\big)\le 2C/n.
\]
At $k=0,2N+1$ each unmatched probability is at most
$n^{-6}$. Even with one extra copy of $a_i$, the sum
of the $d_p$ is at most
$(n+2)N(C-1)+R(a)+R(b)\le(n+3)NC$.
Together the two ends contribute at most
\[
 \frac{2(n+3)NC}{n^6}\le\frac{4C}{n},
\]
since $\lceil\log_2 n\rceil\le n-1$ and
$3(n+3)(n-1)\le n^4$ for $n\ge2$.
This proves \eqref{jointaverageerror}.

Direct the choices by inclusion of finite lists of tests
and by $n/C$ tending to infinity. For each fixed test
the first bound eventually bounds all its prime losses,
which are nonnegative. Take a common ultrafilter limit.
The second bound gives additivity, and the first passes
to the limit on each finite prime set. The comparisons
hold for every averaging law. On identity tests $R=0$,
so all the limiting prime values equal $J$.
\end{proof}

\proofstep{An exact choice on an arbitrary index set}
We give a direct argument which also applies to the
exponential objectives in Section~\ref{pstruct}. In this
argument the allowance is only required to be additive.
In particular it need not be defined by a maximum on
a set of supporting weights.

\begin{theorem}\label{jointselection}
Let $\mathcal M$ be a commutative monoid written
additively and $J,R:\mathcal M\to\R$ additive. For
$i$ in any set $I$ let $\lambda_i>0$ and let $q_i\le J$
be subadditive. Suppose for every finite $S\subset I$
and every $a\in\mathcal M$,
\[
           \sum_{i\in S}\lambda_i(J(a)-q_i(a))\le R(a).
\]
There are additive $J_i\le q_i$ satisfying the same
inequalities for all $S,a$ and preserving every
comparison \eqref{primecontext} with $i$ in place
of $p$. In particular $J_i(a)=J(a)$ whenever $R(a)=0$.
\end{theorem}
\begin{proof}
Write $g_i=\lambda_i(J-q_i)$. These functions are
nonnegative and superadditive. We will majorize them
by additive functions with the same joint bound.

Put $M=\mathcal M^I$. Consider triples $(X,Y,c)$
in $M\times M\times\R$. Start with all triples
admitting $a\in\mathcal M$ and a finitely supported
real family $d$ such that
\[
 \begin{aligned}
 R(a)+\sum_i d_i&\le c,\\
 g_i(X_i+u)&\le g_i(Y_i+a+u)+d_i
                &&(i\in I,\ u\in\mathcal M).
 \end{aligned}
\]
This set contains $(0,0,0)$ and is closed under
addition. Indeed apply the first comparison with the
second left argument appended, then the second
comparison with the first right argument and its $a$
appended.

We claim that every triple $(X,X,c)$ has $c\ge0$.
For a finite $S$ containing the support of $d$ put
$Z=\sum_{i\in S}X_i$. Iterating the comparison with
$u=0,a,\ldots,(n-1)a$ gives, for $i\in S$,
\[
 -nd_i\le g_i(X_i+na)\le g_i(Z+na).
\]
The last inequality uses nonnegativity and
superadditivity. Sum and use the hypothesis at
$Z+na$ to get $-nc\le R(Z)$ for all $n\ge1$.

By Zorn's lemma enlarge this set to a maximal additive
submonoid $P$ with that property. Unions of chains
preserve the property. For $x\in M$ with
$(x,0,C),(0,x,0)\in P$ we claim there is a unique
$r$ with
\[
                (x,0,r),\ (0,x,-r)\in P .
\]
Take
\[
 r=\inf\{d/m:m\ge1,\ (A+mx,A,d)\in P
                            \text{ for some }A\in M\}.
\]
The set contains $C$ and is bounded below by zero
by adding $m$ copies of $(0,x,0)$. Whenever
$(B,B+nx,c)\in P$ with $n\ge1$, adding $m$ copies
to $n$ copies of $(A+mx,A,d)$ gives equal first
and second entries.

Thus $mc+nd\ge0$, whence
$c+nr\ge0$. Consequently adjoining $(x,0,r)$
and closing under addition preserves the property
of $P$. Indeed a new triple with equal entries
would have to arise from $(B,B+nx,c)$ in just
this way. Similarly $d-mr\ge0$ permits adjoining
$(0,x,-r)$. Maximality proves the claim, and adding
opposite triples for any two choices forces equality.
The argument used no cancellation in $M$.

For the vector $e_i(a)$ supported at $i$ with
entry $a$, the two initial bounds hold with $C=R(a)$.
For the first, use $a$ and $d=0$ in the starting
set, and for the second use zero and $d=0$. Call
its unique value $f_i(a)$. Adding the two triples
for each of two elements proves additivity by
uniqueness. For any finite $S$ the starting set contains
\[
             \Big(\sum_{i\in S} e_i(a),0,R(a)\Big).
\]
Add the opposite triples to obtain
$\sum_{i\in S}f_i(a)\le R(a)$. Moreover,
\[
 \big(\forall u,\ g_i(a+u)\le g_i(b+u)+c\big)
       \quad\Longrightarrow\quad f_i(a)\le f_i(b)+c .
\]
Indeed $(e_i(a),e_i(b),c)$ is in the starting set,
using the zero element and $d_i=c$ with all other
entries zero. Add the two opposite bounds as before.
Since $g_i(u)\le g_i(a+u)-g_i(a)$, this implies
$f_i(a)\ge g_i(a)$.

Set $J_i=J-f_i/\lambda_i$. For a comparison of
$q_i(a+u)$ with $q_i(b+u)+c$, use the last implication
with $a,b$ interchanged and constant
$\lambda_i(J(b)-J(a)+c)$. This gives precisely
$J_i(a)\le J_i(b)+c$. The singleton bound proves
the last assertion.
\end{proof}

\subsection{Application to the local axioms}
\sectionopening{In this subsection, we use the comparisons in \eqref{primecontext} to verify the local rules for the additive prime functionals of Proposition~\ref{addprimes}.}

Selecting one standard basis column for each coordinate and
retaining its partition filtration and shift gives an identity test $d$.
Monotonicity under column selection in a direct sum thus
gives $J_p(a)\ge J(d)$ by \eqref{primecontext}.
More generally, the preliminary comparisons include
unimodular elementary operations and
integral combinations of columns of the same partition filtration with
nonincreasing shifts.

They include the inequality from a block
diagonal matrix to an admissible block upper triangular matrix,
the equality under multiplication of a column by $p$ with a unit
increase of its shift, renaming, adjoining an independent common
partition filtration, and translation of shifts by a constant.

The last
operation adds the constant times the number of output coordinates.
For a simultaneous change $V\mapsto PVQ$ use $P\oplus I$
and $Q\oplus I$ in \eqref{finitecolumnmap}. Only the
initial and final tests have to contain the basis columns.
For the triangular comparison reorder the blocks, and
for compensated multiplication leave the appended block
unchanged. The shift calculation following \eqref{pblock}
and the permutation and independent extension comparisons
of Section~\ref{pstruct} also allow an arbitrary appended
block. Thus \eqref{primecontext} preserves each relation,
using both directions for equalities.

For increasing finite coordinate, breakpoint and prime sets,
take an ultrafilter containing each final segment.
For each fixed test and prime the eventual interval
\[
 J(a)-\frac{R(a)}{\log p}\le J_p(a)\le J(a)
\]
is independent of the sets. Here $R$ only uses the fixed test
and its shift variations. The limits therefore exist and preserve
the comparisons. For a fixed finite prime subset drop the other
nonnegative losses before taking the limit. Maximizing $E_V$ on
$\mathcal W(a)$ now gives \eqref{entropyheight}.

This proves
the simultaneous passage on the union of the finite systems.
An extension to partition filtrations outside that union requires continuity
and density in the chosen partition filtration metric.
\begin{proposition}\label{directcolumns}
Assume invariance under permutations and the simultaneous integral
operations of \eqref{finitecolumnmap} after passage to the limit
with zero error, the triangular lower bound,
monotonicity under column selection, translation of all shifts,
additivity on blocks, the identity values and $J_p\le J$.
Let $V$ be admissible with $r$ output coordinates and $k\ge1$
columns. For $r=0$ both values are zero by convention, and the
infimum on the right below is zero by letting $c\to+\infty$.
In the matrix comparison assume $r>0$. In the global pair law for $x_i,y_i$
write the two centered weights as $G_i,G_i'$ and put
\[
 D_i=G_i'+\gamma_i-G_i-\beta_i,\qquad
 d_i^2=\mathbb E(G_i'-G_i)^2 .
\]

For $f=J_p$ or $J$ one has
\[
 f(V,y,\gamma)-f(V,x,\beta)
       \le\inf_{c\in\R}\left\{rc+\sum_i\mathbb E(D_i-c)_+\right\}.
\]
In particular for equal shifts the absolute difference
is at most
\[
      \min\left\{\tfrac12\sum_i d_i,\
       \left(r(1-r/k)\sum_i d_i^2\right)^{1/2}\right\}.
\]
No common law of all $2k$ weights is required.
\end{proposition}
\begin{proof}
Write $t_i=\beta_i+c$. At the three groups of columns
put the data $(x,t),(x,t),(y,\gamma)$ respectively.
Use the two matrices
\[
 \begin{pmatrix}V&0&0\\0&I_k&I_k\end{pmatrix}
 \quad\longmapsto\quad
 \begin{pmatrix}V&0&V\\0&I_k&I_k\end{pmatrix}.
\]
Add $V$ times the last $k$ output coordinates to the first $r$
output coordinates, subtracting the first group of columns from
the second. Use this as a single comparison
$A\mapsto PAQ$. Both displayed matrices contain
the standard basis and the inverse operations are
permitted as well. Put the last $k$ output coordinates and the
middle $k$ columns first in the result.

The matrix
is now
\[
                 \begin{pmatrix}I_k&0&I_k\\0&V&V\end{pmatrix}.
\]
First take the triangular lower bound, with diagonal
blocks $I_k$ and $[V,V]$. Only in the latter block
delete the old columns. We get
\[
 \sum_i t_i+J_p(V,y,\gamma)
 \le J_p(V,x,t)+\sum_i
        J_p((1,1),(x_i,y_i),(t_i,\gamma_i)).
\]
The global value of each pair on the right is
$\mathbb E\max(G_i+t_i,G_i'+\gamma_i)
=t_i+\mathbb E(D_i-c)_+$ by the step dimension
formula. Use the global upper bound and the common
shift rule. For $J$ itself the same matrix argument
works by ordinary rank inequalities at each level.

When $\gamma=\beta$, take $c=0$ and use centering
and Cauchy--Schwarz for the first estimate.
For the second put mass $1/k$ on each of the $k$
pair laws, on their disjoint union, and write $D$
for the resulting variable. For $0<r<k$ take a
threshold $c$ and a function $0\le h\le1$ equal
to one above the threshold and zero below it, with
$\mathbb E h=r/k$. This is possible by taking a
quantile and splitting its atom. Then
\[
 rc+k\mathbb E(D-c)_+
 =k\mathbb E\big((h-r/k)D\big)
 \le k\sqrt{(r/k)(1-r/k)\mathbb E D^2}.
\]
For $r=0,k$ let $c$ tend to $+\infty,-\infty$
respectively, using $\mathbb E D=0$ in the latter
case. Interchange the two lists to finish.
\end{proof}

For instance in \eqref{removeblocks} one has
$d_i=\|y_i\|$ by the disjoint product law. Both
changes, global and local, are therefore bounded by
$\tfrac12\sum_i\|y_i\|$ before using any lattice
description. For a change in shifts alone the
infimum is the sum of the $r$ largest differences
$\gamma_i-\beta_i$, by taking $c$ at the $r$th
largest for $r>0$. This bound is attained by
placing the standard columns at those positions
and zeros elsewhere.

\section{The tensor giving the entropy allowance}\label{types}
\sectionopening{In this section, we construct the tensor used to estimate the entropy term. We first work with nonnegative
partition filtrations on a finite binary box $\Omega$ of size $2^b$,
equal to the equality relation at nonpositive levels. The
reductions to this case and back are separate from the estimates
in this section. Let $E\subset(0,\infty)$ be a finite set containing all their
positive breakpoints. As in Section~\ref{degrees}, take an integral
matrix $V$ containing every standard basis column.
Write $r\ge1$ for its number of output coordinates, $k$ for its
number of columns and $x_i$ for the partition filtration of column $i$. The
zero-output case has zero values and no weights.
The tensor in \eqref{testtensor} connects the count in \eqref{typeranks} to Proposition~\ref{typeentropy}.}

\subsection{Balanced words and the positions}
\sectionopening{In this subsection, we construct the tensor \eqref{testtensor} on balanced words and count the horizontal and vertical arrangements in \eqref{typeranks}.}

For $j\ge b$ put $M=2^j$, $\sigma=\sqrt{2/M}$ and let $\Omega_j$
be the words of length $M$ with every letter of $\Omega$ occurring
$M/|\Omega|$ times. For a partition $Y$ write $Y\omega$ for the
word of parts, and set
\[
 H_j(Y)=\log|\{Y\omega:\omega\in\Omega_j\}|,\quad
 h_j=\log|\Omega_j|,\qquad
 c_j(x)=\frac{\sigma}{2}\int_0^\infty H_j(x(t))\dd t .
\]
If $a_D=|D|/|\Omega|$ for the parts $D$, then
\[
 H_j(Y)=\log\frac{M!}{\prod_D(Ma_D)!}=M H(Y)+O_\Omega(\log(M+1)).
\]
Indeed every ordered list of the prescribed parts can be filled
in independently within each part. Thus the term $c_j(x)$ may
grow like $\sqrt M$. It must be subtracted before passage to a
limit.

For $L\ge2$ use two distinguished legs $0,*$ and one leg for
each $e\in E$. Their positions and the tensor are
\begin{align}
 y_0&=(0,0),\qquad y_*=(0,L),\qquad y_e=(\sigma e,0),\notag\\
 T&=\sum_{a,i}\sum_{\omega\in\Omega_j}
 V_{ai}\,{\bf e}_{(i,\omega)}\otimes{\bf e}_{(a,\omega)}
 \otimes\bigotimes_{e\in E}{\bf e}_{(i,x_i(e)\omega)} .
 \label{testtensor}
\end{align}
In $T^{\otimes n}$ retain only those coordinates for which
\[
 \#\{\nu:i_\nu=i\}=n_i,\qquad
 \#\{\nu:a_\nu=a\}=m_a,\qquad
 \sum_i n_i=\sum_a m_a=n .
\]
Denote the restriction by $U$ and assume $U\ne0$.

The column counts automatically agree on leg $0$ and every
$e$. Write $h_v$ for the logarithm of the size of its support
on leg $v$, $\alpha_a=m_a/n$, $\gamma_i=n_i/n$ and
$\mathcal H(\alpha)=-\sum_a\alpha_a\log\alpha_a$.
One has exactly
\begin{align}
 h_*&=nh_j+\log\frac{n!}{\prod_a m_a!},
 & h_0&=nh_j+\log\frac{n!}{\prod_i n_i!},\notag\\
 h_e&=\log\frac{n!}{\prod_i n_i!}+\sum_i n_i H_j(x_i(e)).
 \label{typeranks}
\end{align}
In fact one admissible arrangement of the output and column indices
gives every arrangement on either leg by permutation of the $n$
positions, with arbitrary balanced words at all positions.
There is no coefficient cancellation for fixed endpoint words
and tags.

Permuting the $n$ tensor factors and, independently in each
factor, the $M$ places in its word preserves the coefficients.
These permutations act transitively on the active indices at
each endpoint separately. The index at the leg $e$ is determined
by the index at the first endpoint. For $e<e'$ the partition
$x_i(e')$ is coarser than $x_i(e)$, so the index at $e$ also
determines the index at $e'$.

Put $Y=\sigma\max(E\cup\{0\})$ and
\[
 C_U=\frac12\int_0^\infty
  \max\big(\{h_e:e\in E,\ \sigma e\ge s\}\cup\{0\}\big)\dd s.
\]
Since $h_e$ is decreasing along the ordered breakpoints,
\eqref{typeranks} gives
\begin{gather}
 C_U=\sum_i n_i c_j(x_i)+\tfrac12Y\log(n!/\textstyle\prod_i n_i!),
 \qquad h_0-h_*\le n\log k,\notag\\
 h_*\le n(h_j+\mathcal H(\alpha)),\qquad
 Y^2\max(h_*,h_0)=O_{E,\Omega,r,k}(n).\label{typeest}
\end{gather}
The last estimate uses $h_j\le M\log|\Omega|$.
Thus the scale of the horizontal positions cancels the growth
of the endpoint supports in the quadratic error.

\subsection{Two estimates on the valuation}
\sectionopening{In this subsection, we state the upper bound \eqref{chainmajor} and the implication \eqref{chainminor} that controls the change in valuation on copying when the valuation is near this bound.}

For a family of plane positions $z=(z_a)_{a\in A}$, $A$ nonempty,
put
\[
 g(z)=\frac12\int_0^{2\pi}\max_a
       \langle z_a,(\cos\theta,\sin\theta)\rangle\dd\theta .
\]
Let $U^{[A]}$ be obtained by copying each leg index identically
across $A$, using the old coefficient when those copies agree
and zero otherwise. For $c\in\R$ consider the condition
\begin{equation}\label{copyheight}
 G(U^{[A]};(y_v+z_a)_{v,a})\ge G(U;y)+c\,g(z)
 \quad\text{for all }A,z .
\end{equation}
The quantifier over valuations in the following statement is
needed for the arithmetic comparison.

\begin{arithinput}[Chain and prime estimates]\label{chainprime}
Fix a pointwise minimal $F$ in the full family $\mathcal K$
of Corollary~\ref{compactplanes}. For each nonzero chain tensor
$U$ above and every $G\in\mathcal K$, suppose
\begin{align}
 G(U;y)&\le (L-1)h_*+h_0+C_U+h_0Y^2/4,\label{chainmajor}\\
 G(U;y)&\ge Lh_*+C_U-D
 \quad\Longrightarrow\quad
 \eqref{copyheight}\ \text{with }\
 c=h_*-4(D+\delta+Q)/L,\label{chainminor}
\end{align}
where $D,\delta,Q\ge0$, $h_0\le h_*+\delta$ and
$Y^2\max(h_*,h_0)\le Q$. For the fixed $F$, use the local values $F_p$ of
\eqref{localinf} with $g(y)>0$. Assume $F_p\le F$ on
nonzero integral tensors.

Let $u\ge0$. If \eqref{copyheight} holds with $c=h_*-u$
for every $G\in\mathcal K$ satisfying
$G(U;y)\ge F(U;y)-1$, then
\begin{equation}\label{fibreloss}
 \sum_{p\in P}(\log p)(F(U;y)-F_p(U;y))
 \le u+\log\max_z\sum_{w:w_*=z}|U(w)|.
\end{equation}
Here $P$ is any finite prime set.
\end{arithinput}
\subsection{Supporting weights for the column integral}
\sectionopening{In this subsection, we use Input~\ref{chainprime} to choose one support and one set of weights for the entropy estimate of Proposition~\ref{typeentropy}.}

For a valuation $G$ write
\begin{align}
 B_G(U)&=\frac{G(U;y)-\sum_i n_i c_j(x_i)}n
                     -L(h_j+\log r),\notag\\
 A_G(\beta)&=r\sup_{n,U}\left(B_G(U)+\sum_i\gamma_i\beta_i\right).
 \label{valsup}
\end{align}
The supremum is over the nonzero restrictions described above.
Initially the counts distinguish every index
on every leg. Passing to the coarser tags gives
the same supremum if restrictions do not increase the value
and a sum of $N$ tensors has value at most the maximum value plus
$g(y)\log N$. Indeed for fixed $j,L$ there are polynomially
many fine count vectors in degree $n$. Repeat a coarse restriction
$m$ times. Its tensor power is a restriction of the coarse type
in degree $mn$ with multiplied counts.

The power rule gives $m$ times the original value.
Let $C$ be the sum of the alphabet sizes at the legs.
Every nonzero part of this finer partition has the same
coarse counts $mn_i,mm_a$, hence the same linear term
$m\sum_i n_i(\beta_i-c_j(x_i))$. The error in the supremum
before multiplication by $r$ is bounded by
\[
       \frac{g(y)C\log(mn+1)}{mn}\longrightarrow0.
\]
This identifies the suprema over all positive degrees.
For maxima at a prescribed degree we keep the coarse
counts. We use these valuation rules for both $F$ and
$F_p$ in \eqref{valsup}.

Assume the following relation between the global values and the rank integral.
\begin{equation}\label{globaltype}
 A_F(\beta)\longrightarrow J(V,x,\beta)
\end{equation}
in the common limit of the construction, first in $j$ along
the chosen free ultrafilter and then as $L\to\infty$.
Equivalently use a joint ultrafilter refining this iterated
filter for the bounded local expressions. The same limit
must work for all tests, including all shift variations.

\begin{proposition}\label{typeentropy}
Under Input~\ref{chainprime}, \eqref{globaltype} and the
valuation rules above, the limits $q_p$ of $A_{F_p}$ along
such a refining ultrafilter exist, satisfy $q_p\le J$ and
obey the joint lower bound in \eqref{rawprime}.
\end{proposition}
\begin{proof}
For an empty output list take the values and the entropy
bound to be zero. Assume henceforth that $r\ge1$.

Choose $U$ with $B_F(U)+\gamma\cdot\beta$
within $1/L$ of the supremum in \eqref{valsup}.
Write $K=1+\|\beta\|_\infty+|J|/r$.
By \eqref{globaltype}, eventually $B_F(U)\ge-K-1$.
The bound \eqref{chainmajor} gives
\[
 B_F(U)\le
 -L(\log r-\mathcal H(\alpha))
 +\log k+\tfrac12Y\log k+\frac{Y^2h_0}{4n}.
\]
The last three terms are bounded independently of
$j,L,n$. Thus $\mathcal H(\alpha)\to\log r$,
so $\alpha$ tends to the uniform distribution.
For every $G$ with $G(U;y)\ge F(U;y)-1$ we have
\[
 Lh_*+C_U-G(U;y)
 \le n(K+1)+1+\tfrac12 nY\log k .
\]
Take this last bound as $D$, put $\delta=n\log k$
and $Q=Y^2\max(h_*,h_0)$. Then \eqref{chainminor}
gives \eqref{copyheight} with $c=h_*-u$,
$u=4(D+\delta+Q)/L=O(n/L)$ by \eqref{typeest}. In particular the same
$u$ works for all the indicated valuations and primes.

Fix a sequence of output indices $(a_1,\ldots,a_n)$ of the prescribed type
and balanced words at the second endpoint. The absolute sum
in its fibre is exactly
\[
 Z=\sum_{\substack{i_1,\ldots,i_n\\ \#\{s:i_s=i\}=n_i}}
           \prod_{s=1}^n |V_{a_s i_s}|.
\]
Indeed the column word determines every remaining index. The
same positive $Z$ works for every such endpoint. Give the
column words probability proportional to their summands. Define
$\pi_{ai}$ as the expected fraction of positions with tags
$(a,i)$. Its margins are $\alpha,\gamma$ and its support lies
on that of $V$.

The chain rule, conditioning inequality and concavity for finite
distributions~\cite[\S\S2.5--2.7]{cover} give
\begin{align}
 \frac1n\log Z
 &\le\sum_{a,i:\pi_{ai}>0}
        \pi_{ai}\log\frac{|V_{ai}|\alpha_a}{\pi_{ai}}
 =E_V(\pi)-\mathcal H(\alpha).\label{fibreentropy}
\end{align}
Indeed let $\nu$ be the above probability on column words. At
positions of output $a$ use the probability
$\rho_a(i)=\pi_{ai}/\alpha_a$, omitting $a$ of zero
frequency. Every word of positive $\nu$-mass has
positive probability under $\rho=\prod_s\rho_{a_s}$.
Jensen's inequality gives
\[
 0\ge \mathbb E_\nu\log\frac{\rho}{\nu}
 =\log Z-n\sum_{a,i:\pi_{ai}>0}
     \pi_{ai}\log\frac{|V_{ai}|\alpha_a}{\pi_{ai}} .
\]
This proves \eqref{fibreentropy} without a term depending
on the number of types.

Test each prime supremum with this very $U$. By
\eqref{fibreloss} and \eqref{fibreentropy},
\begin{align*}
 0&\le\sum_{p\in P}(\log p)(A_F(\beta)-A_{F_p}(\beta))\\
 &\le\frac rn\sum_{p\in P}(\log p)(F(U;y)-F_p(U;y))
          +\frac rL\sum_{p\in P}\log p\\
 &\le r(E_V(\pi)-\mathcal H(\alpha))+O_P(1/L).
\end{align*}
Taking singletons proves boundedness of the local values.
In the same ultralimit let $w=\lim r\pi$. Since $\alpha_a\to1/r$, we have $\sum_i w_{ai}=1$ for each $a$.
The identity $E_V(r\pi)=rE_V(\pi)-r\log r$ and the limit
$\mathcal H(\alpha)\to\log r$ give $E_V(w)$ on the right. For every other shift vector
$\beta'$ we have
\[
 A_F(\beta')\ge A_F(\beta)-r/L+
            r\sum_i\gamma_i(\beta_i'-\beta_i).
\]
Consequently the column sums of $w$ give a supporting slope
for $J$. Thus $w\in\mathcal W(a)$ and the prime loss is at
most $R(a)$.
\end{proof}

The proof separates the joint entropy inequality from the
subadditivity and comparison axioms for the preliminary $q_p$.
Both are needed for Proposition~\ref{addprimes}. The loss
in \eqref{fibreloss} involves a single fibre of the long
vertical leg. Using the sum of all absolute coefficients instead
would introduce the factor $\exp(h_*)$, destroying the bound.
\subsection{A bound uniform in the finite prime set}
\sectionopening{In Proposition~\ref{uniformprimematrix} we choose the supporting matrix at fixed $j,L$.
Only after this choice do we take the supremum over finite
prime sets.}

\additionalresult
\begin{proposition}\label{uniformprimematrix}
Under the hypotheses of Proposition~\ref{typeentropy},
fix $V,x,\beta$ with $r\ge1$ and retain
the indices $j,L$ where $A_F(\beta)$ is bounded below
by a fixed constant, as ensured on a set of the iterated
filter by \eqref{globaltype}. For these indices there is
a probability matrix $\pi$ on the support of $V$ with
output and column margins $\alpha,\gamma$ such that
\begin{align}
 \log r-\mathcal H(\alpha)&\ll L^{-1},\notag\\
 A_F(\beta')-A_F(\beta)&\ge r\sum_i\gamma_i(\beta'_i-\beta_i)
                                    \quad(\beta'\in\R^k),\notag\\
 \sum_p(\log p)\big(A_F(\beta)-A_{F_p}(\beta)\big)
   &\le r(E_V(\pi)-\mathcal H(\alpha))+O(L^{-1}).
 \label{finiteprimeall}
\end{align}
We can take $\pi$ to be a limit of the matrices in
\eqref{fibreentropy} along a maximizing sequence in
\eqref{valsup} for $A_F(\beta)$ at these fixed $j,L$.
The constants may depend on the fixed test and the
lower bound. None depends on the number of primes.
\end{proposition}
\begin{proof}
At this fixed $j,L$ take a sequence of admissible
restrictions $U_t$ with deficit at most $1/t$ in
\eqref{valsup} before the factor $r$. There is no
restriction on their degrees. All the bounds for
$D,\delta,Q$ in Proposition~\ref{typeentropy} hold
with the same implied constants because $1/t\le1$.
Pass to a subsequence on which the probability matrices
of \eqref{fibreentropy} converge.

The coordinate entropy bound
follows as before, and testing the supremum at any
$\beta'$ contributes at most $r/t$, giving the exact supporting
inequality on this subsequence. For every finite set $P$
the only error depending on $P$ is
$r\sum_{p\in P}(\log p)/t$. Send $t$ to infinity with
$P$ fixed. The subsequence has already been chosen
independently of $P$. Taking the supremum over $P$
now proves \eqref{finiteprimeall}.
\end{proof}\endgroup

For the matrix in Proposition~\ref{uniformprimematrix}, put
$h_a=\sum_i\pi_{ai}\log(|V_{ai}|\alpha_a/\pi_{ai})$
with zero terms omitted. For sufficiently large $L$ all
$\alpha_a>0$, and $w_{ai}=\pi_{ai}/\alpha_a$ satisfies
$\sum_i w_{ai}=1$ for every $a$. Then
\[
 \begin{aligned}
 \sum_i\left|\sum_a w_{ai}-r\gamma_i\right|
     &\le r\|\alpha-r^{-1}\mathbf1\|_1,\\
 |E_V(w)-r\sum_a h_a|
     &\le r\|\alpha-r^{-1}\mathbf1\|_1
                \max_a\log\sum_i|V_{ai}|.
 \end{aligned}
\]
Indeed $0\le h_a/\alpha_a\le\log\sum_i|V_{ai}|$ by
Jensen.

The norm is $O(L^{-1/2})$ since
$t\log t$ has second derivative at least one on $(0,1]$,
so the entropy deficit dominates half the squared Euclidean
distance to the uniform probability vector. Thus normalizing coordinates
perturbs the slope and entropy by $O(L^{-1/2})$.
The supporting slope in \eqref{finiteprimeall} is given by
the column sums of $r\pi$. At finite $L$ we may have
$\sum_i r\pi_{ai}=r\alpha_a\ne1$.
Proposition~\ref{rowcapacities} below improves the two
normalization errors to $O(L^{-1})$ on a common set in
the iterated filter.

\proofstep{One degree for all the primes}
There is also a choice with a prescribed degree and
an attained maximum. In \eqref{valsup} keep the coarse
tags of \eqref{testtensor}. Write $A_{G,d}$ for the
maximum restricted to degree $d\ge1$, with $G=F$ or
$F_p$. Use the power, product, restriction and sum
rules stated after \eqref{valsup} and in Section~\ref{pval}.
Then at the fixed box and positions,
\begin{equation}\label{fixedtypeerror}
 0\le A_G(\beta)-A_{G,d}(\beta)
 \le r g(y)(r+k)\frac{\log(d+1)}d .
\end{equation}
This holds simultaneously for all shifts and primes.

Indeed put $w(U)=\sum_i n_i(\beta_i-c_j(x_i))$ and
$M_d=\max_{\deg U=d}(G(U)+w(U))$. Given any nonzero
type $U$ of degree $m$, form $U^{\otimes d}$. Read the
$md$ positions in $m$ consecutive blocks of length $d$.
Split each block by its output and column counts. There are
at most $(d+1)^{m(r+k)}$ resulting lists.

For a fixed
list the summand is a restriction of a product of $m$
types of degree $d$. In fact one imposes the original
counts in the $d$ intervals of length $m$ by zeroing
indices on the two endpoint legs. The sum of the new
weights on every nonzero summand is $d w(U)$. Thus
\[
 d(G(U)+w(U))\le m M_d+g(y)m(r+k)\log(d+1).
\]
Divide by $md$, subtract $L(h_j+\log r)$ and multiply
by $r$. This proves \eqref{fixedtypeerror} without a
remainder block or a restriction on the original degree.

Take $d=L^3$ for integer $L$. Since $g(y)=L+O(\sigma)$
the error is $O_{V,E}(\log(2L)/L^2)$. For an attaining
type $U$ for $A_{F,d}(\beta)$ use its probability matrix
$\pi$ of \eqref{fibreentropy}. At the indices used in
\eqref{finiteprimeall} the lower bound for $A_F$ therefore
gives $B_F(U)\ge-C$ with $C$ independent of $j,L$.
The proof of Proposition~\ref{typeentropy} gives
$\log r-\mathcal H(\alpha)\ll L^{-1}$ and
$u=O(d/L)$ in \eqref{fibreloss}.

Now
\begin{equation}\label{fixedtypeloss}
 \begin{aligned}
 A_{F,d}(\beta')-A_{F,d}(\beta)
   &\ge r\sum_i\gamma_i(\beta'_i-\beta_i),\\
 0\le A_{F,d}(\beta)-A_{F_p,d}(\beta)
   &\le \frac rd(F(U)-F_p(U)),\\
 \sum_p(\log p)(A_{F,d}(\beta)-A_{F_p,d}(\beta))
   &\le r(E_V(\pi)-\mathcal H(\alpha))+O(L^{-1}).
 \end{aligned}
\end{equation}
The second line uses $U$ as a competitor in the local
maximum. It need not maximize that expression.

The last
line follows on every finite prime set with the same
right side, hence on their union. Consequently we may
obtain the supporting matrix directly from these maxima.
Use \eqref{fixedtypeerror} on each finite set when
passing to the limit. Its error is never summed over
all primes.

\section{Copying an index between tensor legs}\label{copyindex}
\sectionopening{Copying a colour from $S$ to $q$ changes the
diagonal exponent by $h(S\cup\{q\})-h(S)$.
Lemma~\ref{copycolourupper} gives the corresponding upper
bound. For the transitive action in Lemma~\ref{copycolourlower}
we also use the perimeter formula of
Proposition~\ref{diagonalperimeter}.}

We use joint
convexity in the positions and the diagonal rule
\begin{equation}\label{planardiag}
 G(D_S(m);y)=g(y_S)\log m .
\end{equation}
Here $y_S$ is the set of positions at legs in $S$, with repetitions
irrelevant. In this section these extra properties of the
valuation are assumed except where stated otherwise. Write $g(S)=g(y_S)$. In particular $g$
is monotone, invariant under translation, and additive under
Minkowski sum since the support functions add. We use the
ordinary restriction, product and grouping rules from
Section~\ref{duality}. Unused coordinates can be replaced by
singletons. Multiple legs at one position can be combined before
a restriction is performed.

\subsection{The upper bound from the valuation rules}
\sectionopening{In this subsection, we bound the change in valuation on copying a colour to a new leg in terms of the increase in $h$, as in \eqref{copyup}.}

Here we dispense with the perimeter formula. Put
\[
 h(S)=G(D_S(2);y)/\log 2,\qquad G(D_S(m);y)=h(S)\log m .
\]
For the second equality compare the diagonal of size $m^k$ with
the diagonals of sizes $2^a$ and $2^{a+1}$ for
$a=\lfloor k\log_2 m\rfloor$. Restriction and additivity on
products bound $k G(D_S(m);y)$ between $aG(D_S(2);y)$ and
$(a+1)G(D_S(2);y)$. Divide by $k$ and let $k\to\infty$.

First the value of a nonzero sum of $N$ terms is at most the
largest value plus $h(S)\log N$ when $S$ comprises all active
legs. To see the constant, take a large tensor power, expand
and use the binary sum bound with zero padding to a power of
two.

Here a leg can be omitted only if its index is fixed to the
same letter throughout the union of the supports. Apply the
binary valuation inequality to this common set of legs, also
for the intermediate partial sums.

If every leg is omitted, the nonzero sum has only one
possible supporting tuple and value zero. In this case
we take $h(\varnothing)=0$.

Divide by the exponent and pass to the limit. Thus a
polynomial degeneration also cannot increase value. If a product
of polynomial matrices applied to $T$ has lowest nonzero
coefficient $U$, its $n$th power has lowest coefficient
$U^{\otimes n}$. Interpolation at $O(n+1)$ distinct rational
points expresses this coefficient as a sum of restrictions of
$T^{\otimes n}$. The resulting error is $O(\log(n+1))$.

Second, for nonzero blocks $T_1,\ldots,T_m$ in a direct sum
on every active leg,
\begin{equation}\label{blocklower}
 G\left(\bigoplus_j T_j\right)\ge
       m^{-1}\sum_j G(T_j)+h(S)\log m .
\end{equation}
In the $n$th power with $m\mid n$, keep just the block words
containing each letter $n/m$ times. By permutations inside each
block these become identical tensor products. Their direct sum
is the common product times a diagonal of size
$n!/((n/m)!)^m$. Divide by $n$ and use Stirling's formula~\cite[Eq.~(5.11.3)]{dlmf}.
For one active leg the diagonal term is zero.

\begin{lemma}[Bound for repeated copies of a colour]\label{copycolourupper}
Suppose the same colour $c$ with alphabet size $m$ can be read
from each of the legs in a nonempty set $S$ on the support of
a nonzero tensor $T$. Let $T'$ append this colour to the index at $q$.
Then
\begin{equation}\label{copyup}
 G(T')-G(T)\le\{h(S\cup\{q\})-h(S)\}\log m .
\end{equation}
\end{lemma}
\begin{proof}
We give the interpolation argument for
\cite[Proposition~5.2]{openaiGeom} in the present notation.
For $q\in S$, relabeling gives $G(T')=G(T)$ and
$h(S\cup\{q\})=h(S)$. Suppose $q\notin S$.
Put $s=|S|$, choose $u\in S$ and use indices $0,\ldots,m-1$. Append a
variable $a_v$ to each $v\in S$ and $b$ to $q$. Impose the
single relation
\[
 \sum_{v\in S\setminus\{u\}} a_v-(s-1)a_u+b-c=0
\]
by coefficient extraction. Indeed the expression is a sum
of single-leg integers, assigning $-c$ to $u$. Shift the powers
of a formal variable to be nonnegative and extract the
coefficient at the total shift. The polynomial degree is
$D=O_s(m)$. Write $P(t)$ for the resulting polynomial tensor
and $k$ for the total shift. At $N=D+1$ distinct rational points
$t_1,\ldots,t_N$, Lagrange interpolation~\cite[\S3.3(i)]{dlmf} gives
\[
 [t^k]P(t)=\sum_{i=1}^N
 \left([t^k]\prod_{j\ne i}\frac{t-t_j}{t_i-t_j}\right) P(t_i).
\]
The legs in $S\cup\{q\}$ read $i$ from $D_{S\cup\{q\}}(N)$
and evaluate their own maps at $t_i$. Absorb the scalar in
parentheses at $u$. All other maps are independent of $i$.
This is a restriction of $T\otimes D_{S\cup\{q\}}(N)$.
For the related separation of a common variable in a sum of
$M$ trilinear forms, L\"u~\cite[Proposition~2.1]{lu} uses
$M+n-1$ distinct field elements for an auxiliary space of
dimension $n$.

On this relation $d=b-c=sa_u-\sum_{v\in S}a_v$. Hence
\[
 d^2=b^2-c^2-2c\left(sa_u-\sum_{v\in S}a_v\right).
\]
The right side is a sum of single-leg terms since each leg in
$S$ can read $c$. Use as a degeneration exponent
\[
 (sm^2+1)d^2+\sum_{v\in S}a_v^2-sa_u^2 .
\]
After a common shift this comes from polynomial weights on the
individual legs. When $d\ne0$ it is positive. When $d=0$ it is
$\sum_{v\in S}(a_v-a_u)^2$. The lowest coefficient is therefore
$T'\otimes D_S(m)$. This gives
\[
 G(T')+h(S)\log m\le G(T)+h(S\cup\{q\})\log N.
\]
Apply the argument to powers with the combined colour of size
$m^n$, then divide by $n$. This proves \eqref{copyup}.
\end{proof}

\subsection{A lower bound by transitivity}
\sectionopening{In this subsection, we derive \eqref{copydown} from transitivity on the colours.
We now use $h=g$ by \eqref{planardiag}. The two bounds agree
when every active leg reads the colour and $S$ consists of these legs.}

\begin{lemma}[Bound under a transitive action]\label{copycolourlower}
Let $T$ be nonzero and let $S$ contain all its active legs.
Suppose a leg $u\in S$ reads a colour $c$ in an alphabet of size $m\ge1$. Suppose a group acts on the individual
indices preserving $T$ and induces a transitive action on the
colours at $u$. Add a new leg at position $b$ reading this
colour. Then the value $f(b)$ of the enlarged tensor satisfies
\begin{equation}\label{copydown}
 f(b)\ge G(T)+\{g(S\cup\{b\})-g(S)\}\log m ,
\end{equation}
where union with a point denotes union of position sets.
\end{lemma}
\begin{proof}
Discard old legs outside $S$ throughout this proof. On the support
each has a single index, so this changes neither $G(T)$ nor $f(t)$.
Retain every leg in $S$, even one with a single index. Thus the old
legs to which we append the common index below are precisely $S$.

For three points $a,p,b$ in order along the ray
from the position of $u$, with $p=(a+b)/2$, put
$g_t=g(S\cup\{t\})$. We claim
\begin{equation}\label{copymid}
 f(b)-f(p)\ge(g_p-g_a)\log m .
\end{equation}

Choose $l=\lceil m/2\rceil$ group elements $w_j$ and colour
sets $A_j$ occupying at least half the alphabet, such that
$(c,w_j c)$ determines $j$ when $c\in A_j$.
Indeed, after the first $j-1$ choices, the expected number
of colours colliding with an earlier image under a random group
element is at most $j-1$, by transitivity. Average over the
finite permutation image.

Choose an element realizing at most
that many collisions and retain the noncolliding colours.
A set of at least half the colours has $R=O(1+\log m)$
translates covering all colours, by repeatedly covering at
least half the uncovered set. Thus restricting the copy at $p$
to colours in $A_j$ has value at least $f(p)-g_p\log R$.
To see this, partition the colours among the covering translates,
sum the corresponding restrictions and use symmetry.

Form a tensor by appending a common index $j$ at every old
leg, and two new legs at $p,t$ reading respectively $c,w_j c$.
Write its value as $H(t)$. At $t=p$ combine the new legs.
Restrict on $u$ to $c\in A_j$. The combined leg can now read
$j$ and the remaining blocks are the restricted copies just
considered. By \eqref{blocklower},
\[
 H(p)\ge f(p)+g_p(\log l-\log R).
\]
We also have
\[
 H(a)\le f(p)+g_a\log l,\qquad
 H(b)\le f(b)+g_p\log l .
\]

For the first inequality start with two identical copies of
$c$ at $p,a$. The second copy contributes nothing by convexity as
$a$ runs between the position of $u$ and $p$, since at both
endpoints the duplicate is redundant. Use the diagonal of size $l$ on the old legs and $a$.
Its common index is $j$. Keep $(x_v,j)$ at each old
leg and $c(x)$ at $p$. Only at $a$ use the map
$(c,j)\mapsto w_j c$, forgetting $j$ there.
The two new letters are therefore $(c(x),w_j c(x))$,
as required for $H(a)$.

For the second inequality the
redundant copy is at $p$ between $u$ and $b$. Use the diagonal
on the old legs and $p$. In block $j$ send the old index tuple
$x$ to $x'=w_j^{-1}x$ and apply $w_j^{-1}$ to the colour at $p$.
The coefficient is unchanged. The leg at $p$ now reads $c(x')$,
whereas the untouched leg at $b$ reads $c(x)=w_j c(x')$.
Discard the auxiliary index at $p$ and retain it on the old legs.

By convexity $2H(p)\le H(a)+H(b)$. It follows that
\[
 f(b)-f(p)\ge(g_p-g_a)\log l-2g_p\log R .
\]
Apply this to the $n$th power with the product group on $m^n$
colours. Divide by $n$ and let $n\to\infty$ to get
\eqref{copymid}. On a uniform subdivision from $u$ to $b$
sum \eqref{copymid} over consecutive triples. The initial
increment of $f$ and the final increment of $g$ tend to zero
by continuity. The copy at $u$ is redundant, giving
\eqref{copydown}.
\end{proof}
\section{A vertical leg and a horizontal chain}\label{planarchain}
\sectionopening{We append the horizontal indices in order of increasing
position. The change in half-perimeter at each step enters
the upper bound \eqref{chainmajor}~(\S\ref{types}). The lower estimate
\eqref{chainminor} uses convexity in the positions.}

Write $f(L)=G(U;y)$ with the horizontal
positions fixed. We use
\[
 g(\{(0,0),(0,L),(s,0)\})=
       \tfrac12(L+s+\sqrt{L^2+s^2}),\quad L,s\ge0 .
\]
Indeed for a convex polygon integrate its support function over
the successive normal sectors at its vertices. The integral on
each sector is the scalar product of that vertex with the
difference of the corresponding rotated normals. On summation
each edge contributes its length. Thus $g$ is half the perimeter,
with a segment counted twice.

\begin{proposition}\label{chainsufficient}
Suppose $G$ satisfies joint convexity, \eqref{planardiag}
and the valuation rules of Section~\ref{copyindex}.
For a chain as in \eqref{testtensor} and $L\ge2$ one has
\[
 f(L)\le (L-1)h_*+h_0+C_U+\tfrac14 h_0Y^2 .
\]
Let $D,\delta,Q\ge0$ satisfy
$h_0\le h_*+\delta$ and $Y^2\max(h_*,h_0)\le Q$. Then
\[
 f(L)\ge Lh_*+C_U-D
 \quad\Longrightarrow\quad
 \eqref{copyheight}\ \text{with }\ c=h_*-4(D+\delta+Q)/L .
\]
\end{proposition}
\begin{proof}
\emph{Upper estimate.}
Keep the tensor and its restriction fixed. In $f(u)$ only
the position of the vertical leg changes, to $(0,u)$.
The estimate \eqref{coarsechain} is valid for all $u>0$,
with $L$ denoting this variable height.

Initially give the vertical leg the entire support tuple.
With the origin as the only other leg the rank is at most
$\exp h_0$, so the value is at most $Lh_0$. Append the
horizontal indices in increasing order of position. Each new
index is read from the origin, the preceding horizontal index
and the enlarged vertical leg.

For a step from $s$ to $s'$
with new index at leg $e$, \eqref{copyup} bounds the increase by
\[
 \frac{h_e}{2}\big(s'-s+\sqrt{L^2+(s')^2}-\sqrt{L^2+s^2}\big).
\]
Finally project away the extra vertical indices. The linear
increments sum to $C_U$, and $h_e\le h_0$. Therefore
\begin{equation}\label{coarsechain}
 f(L)\le Lh_0+C_U+\frac{h_0Y^2}{4L}\qquad(L>0).
\end{equation}
Use this at $L=1$ and move the actual vertical leg to height
$L\ge1$. By \eqref{transportlegs} this increases the value by at most
$(L-1)h_*$. Thus \eqref{chainmajor} holds for every $L\ge1$,
in particular at $L/2$ when $L\ge2$.

\emph{A lower estimate for vertical motion.}
Suppose $f(L)\ge Lh_*+C_U-D$, $L\ge2$.
By \eqref{coarsechain} at $L$ and the upper estimate just
proved at $L/2\ge1$,
\begin{align}
 h_0&\ge h_*-(D+Q/8)/L,\notag\\
 f(L+s)&\ge f(L)+s\big(h_*-2(D+\delta+Q/4)/L\big)
                      \qquad(s\ge0).\label{verticalpush}
\end{align}
For the second inequality use convexity and the slope from
$L/2$ to $L$.

\emph{Completing the horizontal copies.}
For any tensor $W$ the function $s\mapsto G(W;x+s v)$,
where $v$ translates every position, is convex on $\R$.
By \eqref{transportlegs} it is bounded above by
$\sum_i |x_i|\log |X_i|$, since the value with all positions
at $sv$ is zero by grouping. Thus it is constant. In particular
a common translation of $z$ leaves the value at every $t$ unchanged.

Translate the finite set $z$ so that its largest first coordinate
and smallest second coordinate are zero. Let $w$ be its horizontal
width, choose $(0,\eta)\in z$ and put
$Z=z\cup\{(-w,0),(0,0)\}$. Write $g_+,g_-$ for the contributions
to $g(z)$ of the upper and lower semicircles. The added points
leave the upper support function unchanged and make the lower
one that of the horizontal segment. Thus
\[
 g(Z)-g(z)=w/2-g_-,\qquad
 0\le g_\pm\le g(z),\qquad 0\le w,\eta\le g(z).
\]
For nonnegativity use a point of smallest second coordinate
on the lower semicircle and $(0,\eta)$ on the upper one.

Let $H(t)$ denote the value of the tensor with copies at
$y_v+t z_a$, for $t\ge0$. Enlarge the horizontal legs only,
using all the translates in $tZ$. Call the new value $K(t)$.
Then
\begin{equation}\label{cornerupper}
 K(t)\le H(t)+t(w/2-g_-)h_0 .
\end{equation}
Indeed, along the horizontal chain the alphabets are successive
quotients of the alphabet at the origin, with all fibres of each
quotient the same size. This follows from equivariance and
transitivity at the origin. Number the fibres so that each index
is a tuple of successive choices, read from the coarsest quotient
to the finest. Each choice is read on an initial segment $B$
of the horizontal legs. Copy it from the positions $y_B+tz$
to $y_B+tZ$ by \eqref{copyup}, one new position at a time.

The total increase of $g$ is
$g(y_B+tZ)-g(y_B+tz)=t(g(Z)-g(z))$ by Minkowski addition.
The logarithms of the choice counts sum to $h_0$. This proves
\eqref{cornerupper}, including chains with repeated partitions.

\emph{Lower bound for the enlarged tensor.}
Start from the original horizontal positions and the vertical
leg at $(0,L+t\eta)$. These positions are among the enlarged
ones. Add a copy of the origin index at $(-tw,0)$ by
\eqref{copydown}. The increase in half-perimeter is at least
$tw/2$ since the base increases by $tw$ and the left side
does not shorten.

Now add all the copies of the vertical index at
$(0,L)+tz$. Write $b(t)$ for the resulting additional increase
of $g$. The transitive action on the vertical alphabet is
preserved by the preceding operation. Each added copy is
equivariant, so the lower bounds telescope. All missing indices
can be forgotten from the fully enlarged tensor. This proves
\[
 K(t)\ge f(L+t\eta)+\tfrac12 tw h_0+b(t)h_* .
\]

For completeness, a first variation of the support function gives
\begin{equation}\label{cornerlower}
 \liminf_{t\downarrow0}\frac{b(t)}{t}
       \ge g_+-\eta-g(z)(Y/L)^2 .
\end{equation}
Indeed let $s_0\le Y$ be the rightmost original horizontal
position. In each upper direction $u=(\cos\theta,\sin\theta)$
with $L\sin\theta>s_0\max(0,\cos\theta)$, the original top
strictly dominates at $t=0$. The increment divided by $t$
there tends to
$\max_{a}\langle z_a,u\rangle-\eta\sin\theta$.
The translated upper vertex $(0,L+t\eta)$ itself occurs
among the new vertices. The increments are nonnegative,
so Fatou's lemma applies to their quotients by $t$.
The only omitted upper
sector, up to endpoints, is $0\le\theta\le\arctan(s_0/L)$.
There the difference is at most $g(z)\sin\theta$, since
all first coordinates are nonpositive and the vertical range
is at most the diameter, bounded by $g(z)$. The omitted
integral is at most
\[
 \frac{g(z)}2\left(1-\frac{1}{\sqrt{1+(s_0/L)^2}}\right)
 \le \frac{g(z)s_0^2}{4L^2}.
\]
This proves \eqref{cornerlower}.

Combining the two estimates for $K(t)$ and
\eqref{verticalpush} now gives
\begin{align*}
 H'(0+)&\ge g_-h_0+g_+h_*
 -2\eta(D+\delta+Q/4)/L-g(z)(Y/L)^2 h_*\\
 &\ge g(z)\big(h_*-4(D+\delta+Q)/L\big).
\end{align*}
Here $H(0)=f(L)$ by grouping identical positions and removing
the redundant copies. Convexity yields
$H(1)-H(0)\ge H'(0+)$, which proves \eqref{chainminor}.
\end{proof}

The first variation in \eqref{cornerlower} shows that the loss from the omitted sector is quadratic
in $Y/L$, which is essential for the uniform bound in
\eqref{typeest}.
\section{Prime tensor values and congruences}\label{pval}
\sectionopening{In this section, we define the local tensor functional used in
\eqref{valsup}~(\S\ref{types}). Throughout $y$ is fixed, $g=g(y)>0$, $p$ is a
prime, and $F$ is the chosen global planar valuation.
In applying Input~\ref{congbound} we take $F$ pointwise minimal
as in Input~\ref{liouinput}. All tensor values without an indicated position use $y$. The normalization is
such that multiplication by $p$ subtracts one unit. The factor
$\log p$ occurs outside the local value.}

\subsection{Decompositions, tensor powers and diagonal factors}
\sectionopening{In this subsection, we introduce the three infima in \eqref{localinf} and extract a congruence approximation from a decomposition of a tensor power.}

For a nonzero rational tensor $T$ let $v_p(T)$ be the least
$p$-adic valuation of a nonzero entry. Put
\begin{align}
 a_p(T)&=\inf_{\substack{T=\sum_j T_j\\T_j\ne0}}
         g\log\sum_j\exp((F(T_j)-v_p(T_j))/g),\notag\\
 b_p(T)&=\inf_{n\ge1}n^{-1}a_p(T^{\otimes n}),\notag\\
 F_p(T)&=\inf_D\{b_p(T\otimes D)-F(D)\}.
 \label{localinf}
\end{align}
Here $D$ varies over finite tensor products of diagonals of
positive sizes supported on nonempty subsets of the legs,
including the empty product.

In a decomposition some summand
has valuation at most $v_p(T)$, so
\[
 -v_p(T)\le a_p(T)\le F(T)-v_p(T).
\]
Taking products of decompositions shows
$a_p(S\otimes T)\le a_p(S)+a_p(T)$. Therefore the infimum
for $b_p$ is a limit by subadditivity. It has the same two
bounds, is subadditive for products and satisfies
$b_p(T^{\otimes n})=n b_p(T)$. Multiplication by a nonzero
rational $\lambda$ subtracts $v_p(\lambda)$ at both stages,
since the decompositions correspond under scaling.
Integral restrictions with nonzero result do not increase
$a_p$ or $b_p$, since divisibilities are preserved and the
global value cannot increase.

\begin{lemma}[Congruence extraction]\label{congex}
Let $T$ be nonzero integral. For every $\epsilon>0$ and all
sufficiently large $n$, for any $\eta>0$ there are $d\ge0$
integral and an integral tensor $U$ with
\begin{align}
 U&\equiv T^{\otimes n}\pmod {p^d},&
 d&\ge n(F(T)-b_p(T)-\epsilon)-\eta,\notag\\
 U\ne0&\quad\Longrightarrow\quad F(U)\le nF(T)-\eta .
 \label{extractcong}
\end{align}
\end{lemma}
\begin{proof}
Take a decomposition of $T^{\otimes n}$ of value at most
$n(b_p(T)+\epsilon)$ and denote the lower bound on $d$ in
\eqref{extractcong} by $B$.

For $B\le0$ take $d=0,U=0$.
Otherwise set $d=\lceil B\rceil$. Discard all terms with
$v_p(T_j)\ge B$ and call the remaining sum $W$. It is $p$-integral
and has the required congruence. For nonzero $W$ the global
sum rule in its weighted form gives
\[
 F(W)\le g\log\sum_{j:v_p(T_j)<B}\exp(F(T_j)/g)
       \le n(b_p(T)+\epsilon)+B .
\]
Indeed, write $W=\sum_{j=1}^r W_j\ne0$ with all $W_j\ne0$.
In $W^{\otimes k}$ the words of multiplicities $\nu_j$ have
common value $\sum_j\nu_j F(W_j)$. Apply the sum bound of
Section~\ref{copyindex} first within each class, then to the
at most $(k+1)^r$ classes, omitting zero sums. Thus
\[
 kF(W)\le gr\log(k+1)+
 \max_{\sum_j\nu_j=k}\left\{
 \sum_j\nu_j F(W_j)+g\log\binom{k}{\nu_1,\ldots,\nu_r}\right\}.
\]
The multinomial theorem bounds the maximum by
$kg\log\sum_j\exp(F(W_j)/g)$. Divide by $k$ and let $k\to\infty$.
For the retained terms use $F(T_j)<F(T_j)-v_p(T_j)+B$.
Choose a common denominator $a$ of $W$ prime to $p$, possible
by $p$-integrality, and $b\in\Z$ with $ab\equiv1\pmod{p^d}$.
Then $U=abW$ is integral, $U-W\in p^d\Z_{(p)}$ entrywise,
and $F(U)=F(W)$ if $W\ne0$. Both integral tensors $U$ and
$T^{\otimes n}$ therefore agree modulo $p^d$.
\end{proof}

\subsection{The simultaneous congruence bound}
\sectionopening{In this subsection, we apply Lemma~\ref{congex} to reduce the estimate for the prime valuations to the simultaneous bound in Input~\ref{congbound}.}

Write the index at leg $v$ as $(a_v,b_v)\in A_v\times B_v$,
and order the legs. Call $h$ an admissible bound if there are
nonnegative weights $p_v(a_v\mid x_{<v})$, depending on the
earlier full indices and the current $a_v$, with
\begin{equation}\label{causalheight}
 \sum_{a_v}p_v(a_v\mid x_{<v})\le1,\qquad
 |T(x)|\le e^h\prod_v p_v(a_v\mid x_{<v}).
\end{equation}
Here $b_v$ is unrestricted at its step. Put $B=\sum_v\log|B_v|$.
Zero padding and deletion of unused indices are harmless when
done by integral restrictions in both directions.

For the fibre in \eqref{fibreloss} take the distinguished leg
first, with its entire active index as $b_v$, and all other
legs with trivial $B_v$. Then $B=h_*$ and the logarithm of
the maximum fibre sum is admissible. Indeed normalize absolute
coefficients in each nonzero fibre and use their successive
conditional probabilities. For a fibre of zero mass, or after any initial segment of
conditional probability zero, set the remaining weights to zero.

\begin{arithinput}[Simultaneous congruence bound]\label{congbound}
Let $\mathcal K$ be the full family of homogeneous Euclidean
planar valuations for $\preceq_{\rm a}$ and $F$ a pointwise
minimal member.

Suppose $T$ is nonzero integral with \eqref{causalheight}.
Suppose there is an $\epsilon_0>0$ such that \eqref{copyheight}
holds with the same coefficient $c$ for every $G\in\mathcal K$
with $G(T)\ge F(T)-\epsilon_0$. Let $R\ge1$ be integral with
$B\le c+\log R$.
For each prime in a finite set $P$ fix an integer $d_p\ge0$
and an integral tensor $U_p$ with
$U_p\equiv T\bmod p^{d_p}$ and
$F(U_p)\le F(T)-\eta$ when $U_p\ne0$.

Then
\begin{equation}\label{congboundeq}
 (1-\kappa)\sum_{p\in P}d_p\log p\le h+\log R
 \qquad(0<\kappa<1,\quad\kappa\eta>g\log4).
\end{equation}
\end{arithinput}

We use a nonempty ordered list of legs. For an empty list
take $g=0$. The tensor is a scalar of value zero. Since $\eta>0$,
every $U_p$ must vanish, and divisibility gives
$\sum_p d_p\log p\le\log |T|\le h$.
\begin{proposition}\label{pvalconseq}
Input~\ref{congbound} implies \eqref{fibreloss}.
Moreover $F_p$ in \eqref{localinf} is finite on nonzero rational
tensors, is subadditive on products, agrees with $F$ on diagonal
products, and satisfies
\[
 F_p(T\otimes D)=F_p(T)+F(D),\qquad
 F_p(pT)=F_p(T)-1 .
\]
\end{proposition}
\begin{proof}
First assume \eqref{causalheight} and the copy condition with
$c=B-u$, $u\ge0$.

For $T^{\otimes n}$ take products of the
conditional weights to obtain $nh$, with unrestricted log size
$nB$. The copy condition holds with coefficient $nc$ whenever
$G(T^{\otimes n})\ge F(T^{\otimes n})-\epsilon_0$, since the
copy operation commutes with powers. Take $R=\lceil e^{nu}\rceil$.
Fix $\kappa$, then $\eta>g\log4/\kappa$. Use
Lemma~\ref{congex} at every prime, for the same sufficiently
large $n$. Input~\ref{congbound} gives
\[
 (1-\kappa)\sum_{p\in P}(\log p)
   \left(F(T)-b_p(T)-\epsilon-\frac{\eta}{n}\right)
 \le h+u+\frac{\log2}{n}.
\]
Let $n\to\infty$, then $\epsilon,\kappa\downarrow0$.
This proves the assertion for $b_p$.

Next take a diagonal of size $m$ on a nonempty set of legs
$S$. Its first occurrence in the order gives one unrestricted
index and all later occurrences are forced, so $B=\log m$ and
$h=0$. The copy condition holds with $c=\log m$ for every
planar valuation under \eqref{planardiag}, since the new position
set is $y_S+z$ and $g(y_S+z)=g(y_S)+g(z)$. Products of these
diagonals satisfy the same assertions with the logarithms added.
In a diagonal formula only the legs carrying its index enter
the support function. Throughout \eqref{localinf} we keep the
same ambient legs and the same $g=g(y)>0$, including positions
whose alphabets have been reduced to singletons.

Thus $b_p(D)=F(D)$
by taking a singleton prime set and using $b_p(D)\le F(D)$.
Restricting a nonzero coordinate of $T$ of valuation $v_p(T)$
in $T\otimes D$ now proves
\[
 -v_p(T)\le F_p(T)\le b_p(T)\le F(T)-v_p(T).
\]
Subadditivity follows by using separate auxiliary diagonals
and then multiplying them. The infimum for $F_p(T\otimes D)-F(D)$
is over diagonal products having $D$ as a factor, so it is at
least $F_p(T)$, with reverse inequality by subadditivity.
Scaling is immediate from $b_p$.

Finally choose a separate auxiliary $D_p$ for each prime,
and put $D=\bigotimes_{p\in P}D_p$. For $T\otimes D$ the
admissible bound is still $h$, and both $B$ and the copy
coefficient increase by the same sum of logarithms. The
neighbourhood condition on $G$ is unchanged because all planar
valuations agree on $D$. Hence the bound for $b_p$ applies
to this common product with the same $h+u$. At every prime
\[
 F(T\otimes D_p)-b_p(T\otimes D_p)
 \le F(T\otimes D)-b_p(T\otimes D)
\]
by subadditivity and $b_p(D')=F(D')$ for the other factors.
Indeed for $\varepsilon>0$ choose each $D_p$ independently so that
\[
 b_p(T\otimes D_p)-F(D_p)
 \le F_p(T)+\varepsilon\bigg/\Big(1+\sum_{q\in P}\log q\Big).
\]
After weighting by $\log p$ and summing, the total loss from
these choices is at most $\varepsilon$. Letting $\varepsilon$
tend to zero proves \eqref{fibreloss}.
\end{proof}

\subsection{Power, sum and degeneration rules}
\sectionopening{In this subsection, we derive the rules for powers, sums and degenerations used in \eqref{valsup}~(\S\ref{types}) from the infima in \eqref{localinf}.}

For $T\ne0$ and a product of diagonals $D$,
\[
 b_p(T^{\otimes n}\otimes D)+(n-1)F(D)
 \ge b_p((T\otimes D)^{\otimes n})=n b_p(T\otimes D).
\]
Subtract $nF(D)$ and take the infimum to get
$F_p(T^{\otimes n})\ge nF_p(T)$, with equality by subadditivity.
Integral restrictions pass to $F_p$. The function
$\exp(a_p/g)$ is subadditive on sums by concatenation of
decompositions.

For nonzero summands $T_i$ and their nonzero
sum, group its $n$th power by multiplicities. Given
$\epsilon>0$, for every $m\ge1$,
\[
 a_p(T_i^{\otimes m})\le m(b_p(T_i)+\epsilon)+C_\epsilon
\]
with a common constant for the finite list. Apply product
subadditivity to each word, then sum exponentials and divide
the logarithm by $n$. This gives
\[
 b_p(\textstyle\sum_i T_i)\le
       g\log\sum_i\exp(b_p(T_i)/g).
\]
Tensor every summand with the product of a list of nearly
optimal diagonal factors, one per summand, and subtract its
global value. As in the proof above this proves the same sum
rule for $F_p$.

For an integral polynomial degeneration with nonzero leading
tensor $U$, the coefficient of the lowest degree in the $n$th
power can be extracted without rational interpolation. Expand
the polynomial map at each leg in powers of the parameter
\emph{after} taking its $n$th tensor power.

The coefficient
at the desired total degree is a sum over degree assignments
to the finitely many legs, each between zero and $O(n)$.
Each term is an integral restriction of $T^{\otimes n}$.
Using the sum rule and dividing by $n$ gives $F_p(U)\le F_p(T)$.
This argument avoids denominators divisible by $p$.

\additionalresult
\begin{lemma}[Factorial powers]\label{factorialapproximation}
For a nonempty leg set $V_0$ put
\[
 D_l=\bigotimes_{\varnothing\ne S\subseteq V_0}D_S(l!),
 \qquad
 C_{p,l}(U)=\frac1{l!}a_p((U\otimes D_l)^{\otimes l!})-F(D_l)
 \qquad(l\ge1).
\]
Then for each nonzero integral $U$,
\begin{equation}\label{factorialprime}
 F_p(U)\le C_{p,l+1}(U)\le C_{p,l}(U)\le F(U),\qquad
 C_{p,l}(U)\longrightarrow F_p(U).
\end{equation}
\end{lemma}
\begin{proof}
Since $l!\mid(l+1)!$, $D_l$ is a factor of $D_{l+1}$.

For the extra
factor $D'$ use $a_p(D')\le F(D')$, and for the
increase of the power use subadditivity under products.
Given a product $D$ as in \eqref{localinf} and a
power $m$, for all sufficiently large $l$ each
combined alphabet size on a subset divides $l!$, as
does $m$. Hence $D_l=D\otimes D''$ up to reindexing
and
\[
 C_{p,l}(U)\le m^{-1}a_p((U\otimes D)^{\otimes m})-F(D).
\]
Taking both infima proves the limit. This argument
leaves the infimum over rational decompositions in $a_p$.
\end{proof}\endgroup

Apply Lemma~\ref{factorialapproximation} at fixed $j,L,d$.
Write $A_{p,d,l}$ for $A_{F_p,d}$
with $C_{p,l}$ in place of $F_p$. Then
\begin{equation}\label{factorialuniform}
 \begin{aligned}
 0&\le A_{p,d,l}(\beta)-A_{F_p,d}(\beta)
      \le\frac rd\sum_{\deg U=d}(C_{p,l}(U)-F_p(U)),\\
 &\sum_p(\log p)\sup_{\beta\in\R^k}
       |A_{p,d,l}(\beta)-A_{F_p,d}(\beta)|\longrightarrow0 .
 \end{aligned}
\end{equation}
The sum in the first line ranges over the finitely
many nonzero types. Test the lower maximum with a
maximizer of the upper one.

For each of these types
the differences are dominated by $F(U)-F_p(U)$.
The latter are summable with weights $\log p$ by
\eqref{fibreloss}, even using $u=h_*$ there. Indeed
\eqref{copyheight} holds with $c=0$ by retaining the
same one copy at every leg and summing out the other
indices. Thus dominated convergence proves the second
line. The bound \eqref{fixedtypeloss} remains true
with $A_{p,d,l}$ in place of $A_{F_p,d}$ since it
lies between the local and the global maxima.

\proofstep{Finite lists of integral tensors}
We can remove the last infimum at each stage, keeping
the limit in \eqref{factorialuniform}. Fix $U$ and take
an integer $H_0\ge\|U\|_\infty$. Write
\[
 X_l=(U\otimes D_l)^{\otimes l!},\qquad
 H_l=(2^l H_0)^{l!},\qquad e_l=\#\{\text{index tuples of }X_l\}.
\]
List all solutions
\begin{equation}\label{boundedintlist}
 b X_l=\sum_{i=1}^s T_i,\qquad
 1\le b\le H_l,\quad 1\le s\le e_l,\quad
 1\le\|T_i\|_\infty\le H_l
\end{equation}
in integers, including the list $(1,X_l)$.

This is
one finite set independent of $p$. Put
\begin{equation}\label{boundedintcost}
 \widehat C_{p,l}(U)=
 \frac1{l!}\min_{\eqref{boundedintlist}}
 \left\{v_p(b)+g\log\sum_{i=1}^s
        \exp\frac{F(T_i)-v_p(T_i)}g\right\}-F(D_l).
\end{equation}
The plus sign before $v_p(b)$ comes from dividing
every summand by $b$. Then
\begin{equation}\label{boundedintlimit}
 \widehat C_{p,l}(U)\downarrow F_p(U),\qquad
 \widehat C_{p,l}(U)=F(U)\quad(p>H_l).
\end{equation}
Indeed the value of every list is at least $C_{p,l}(U)$
after normalization. For $p>H_l$ all the valuations
inside the minimum vanish. The weighted sum inequality
for $F$ gives a lower bound $F(bX_l)=F(X_l)$ there,
attained by the one-term list.

For monotonicity write $D_{l+1}=D_l\otimes D'$ up to
reindexing. Take all products of $l+1$ members of a
list, in order with repetition, and append
$(D')^{\otimes(l+1)!}$ to each. The new denominator is
$b^{l+1}$. Both height bounds follow from
$H_l^{l+1}\le H_{l+1}$, and $s^{l+1}\le e_{l+1}$.
The expression in braces becomes $l+1$ times the old
one plus $(l+1)!\,F(D')$, by multiplicativity of
the sum of the exponential weights. The normalized
value is unchanged.

To prove convergence, fix $p$, a diagonal product
$D$ and a power $m$ in \eqref{localinf}. A rational
decomposition of $(U\otimes D)^{\otimes m}$ may be
assumed linearly independent. In fact, given a
nontrivial rational relation $\sum_i c_i W_i=0$
among the summands, take $c_j\ne0$ of least valuation
among the nonzero coefficients. Replace $W_i$ by
$(1-c_i/c_j)W_i$ and omit zero terms. The sum is
unchanged, the $j$th term disappears, and no remaining
term increases its exponential weight. Iterate.
This argument is made before imposing any height bound.

Clear denominators, and let $H$ bound the resulting
positive denominator and all the absolute entries.
For sufficiently large $l$ write $D_l=D\otimes D''$
and $l!=mt$. Use all ordered products of length $t$
and append $(D'')^{\otimes l!}$. Independence bounds
the original length by the number of entries, so the
new length is at most $e_l$. Also $H^t\le H_l$
eventually. The normalized value equals the original
logarithmic value divided by $m$ minus $F(D)$. Taking
the infima proves \eqref{boundedintlimit}.

Thus \eqref{factorialuniform} holds also with
$\widehat C_{p,l}$, by the same domination. For fixed
degree one may take $H_0$ common to all types, and the
loss from the global maximum at this degree vanishes
for $p>H_l$. This gives finite comparisons in terms
of values of the single global $F$. No rate for the
convergence of the minima or algorithm for evaluating
$F$ is asserted.
\section{From modular approximants to the simultaneous bound}\label{liou}
\sectionopening{For $M=(m+1)^d$ copies, Lemma~\ref{boxcontract}
controls the coefficients of each contraction of $W^{\otimes\nu}$.
Lemma~\ref{gridcutoff} retains the required congruences.
Proposition~\ref{lioucong} compares the two estimates as
$\nu$ increases, with the box fixed.}

\begin{arithinput}[Quantitative Liouville property]\label{liouinput}
Let $F$ be pointwise minimal in the full compact family $\mathcal K$
of homogeneous Euclidean planar valuations for $\preceq_{\rm a}$.
Take a finite list of tests
$L_0$ with positions in the unit disk, $\delta,\alpha>0$, and write
\[
 \mathcal K_0=\{G\in\mathcal K:G(l)\le F(l)+\delta
                           \text{ for all }l\in L_0\}.
\]
There exists $C\ge0$ with the following property.

Suppose a
nonzero integral tensor $X$ with positions in the unit disk has
sum of logarithms of active alphabet sizes at most $N$, $N\ge1$,
and $G(X)\ge v$ for every $G\in\mathcal K_0$. Suppose for a
fixed finite prime set $P$ and arbitrarily large $n$ there are
integral tensors $Y_p$ and integers $b_p\ge0$ such that
\begin{gather}
 X^{\otimes n}\equiv Y_p\pmod{p^{b_p}},\qquad
 \|Y_p\|_\infty\le \exp(Hn),\qquad
 Y_p\ne0\ \Rightarrow\ F(Y_p)\le ns,\notag\\
 \|X^{\otimes n}\|_\infty\exp(CNn)\le\prod_{p\in P}p^{b_p}.
 \label{lioumod}
\end{gather}
Here the norm is maximum absolute coefficient and $H$ is fixed
as $n$ varies. Then $v-\alpha N\le\max(s,0)$.
The constant $C$ must be chosen before
the tensor, its size, and $H$.
In particular $C$ is independent of the finite set $P$ of
rational primes. For every good exponent $n$ the congruences
hold simultaneously for all $p\in P$. The exponents $b_p$
and tensors $Y_p$ may depend on $n$.
\end{arithinput}

\begin{arithinput}[Contraction with prescribed outputs]\label{contractinput}
Fix a planar valuation $G$ with Euclidean pair distances,
the ordinary valuation rules, \eqref{jointconv} and
\eqref{planardiag}. All alphabets below are finite and
nonempty, and the tensor has rational coefficients.

In a nonzero tensor $W$ distinguish a nonempty set of external legs with positions
$y'$ and internal legs $q$ with alphabets $Z\times D$.
For each $q$ copy its whole index to every point in an arbitrary
nonempty finite list $K_q$ of plane positions. Suppose for every
choice of lists the resulting tensor has value at least
\[
 s+\sum_q g(K_q)\log|D|
\]
under $G$. Then for every $\epsilon>0$ some positive power
$\nu$ admits a nonzero external tensor of value at least
$\nu(s-\epsilon)$ by the following contractions of $W^{\otimes\nu}$.
At each $q$ sum over a subset of $Z^\nu$, using a single
prescribed $D^\nu$-index for each selected $Z^\nu$-index.
The prescriptions may differ between legs.
\end{arithinput}

Write $K_q=(k_{q,j})_{1\le j\le h_q}$, $h_q\ge1$.
The tensor on the external legs and the displayed copies is
\[
 \widehat W_K(x,(u_{q,j}))=
 \sum_{z,d}W(x,z,d)\prod_q\prod_{j=1}^{h_q}
                 \mathbf1_{u_{q,j}=(z_q,d_q)} .
\]
There are no other legs. Repeating a position for the same
$q$ leaves the value unchanged by grouping and the two
local maps $e_u\mapsto e_u\otimes e_u$ and
$e_u\otimes e_v\mapsto\mathbf1_{u=v}e_u$.
At a point shared by different $q$ keep the ordered tuple
of their letters. Grouping imposes no equality between them.

\subsection{The box and its boundary}
\sectionopening{In this subsection, we place copies of the tensor on a box and estimate the boundary contribution to the contraction in Lemma~\ref{boxcontract}.}

Let $T$ be nonzero and integral on $d\ge1$ ordered legs
$v$ with the factorization of the alphabets and the
bound \eqref{causalheight}. Fix positive integers $m,R$. At each $t\in\{0,\ldots,m\}^d$ place $T$ with leg
$v$ at
\[
 y(t,v)=\sum_i t_i y_i+y_v .
\]
There are $M=(m+1)^d$ copies. The $d$ indices
$(q+\mathbf1-e_v,v)$ for $q\in\{0,\ldots,m-1\}^d$ occur
at the same point $P_q=\sum_i(q_i+1)y_i$. Group them into
a single internal leg at $q$ with
\[
 Z=\left(\prod_v A_v\right)\times\{1,\ldots,R\},
 \qquad D=\prod_v B_v .
\]
The extra index of size $R$ is free and the coefficient is
independent of it. The other legs form the external boundary,
with positions denoted by $y'$. Their number is
$d((m+1)^d-m^d)\le d^2 M/(m+1)$, and all positions have norm at
most $(m+1)\sum_i\|y_i\|$. Write $W$ for this tensor.

\begin{lemma}\label{boxcontract}
If $G$ satisfies \eqref{copyheight} for $T$ with
$c+\log R\ge B$, Input~\ref{contractinput} applies to $W$
with $s=M G(T)$. Every allowed contraction $A$ of a power
$\nu$ is integral and satisfies
\begin{equation}\label{gridabs}
 \|A\|_\infty\le\exp(\nu M(h+\log R)).
\end{equation}
\end{lemma}
\begin{proof}
Copy each internal leg to a list $K_q$. The free indices give
diagonal factors contributing $\sum_q g(K_q)\log R$.

The
remaining value is the sum over $t$ of the values of the
individual copied tensors, by grouping equal positions. Use
as a common copy set the choices $a=(a_q)_q\in\prod_q K_q$.
A leg belonging to $q$ goes to $a_q$, and a boundary leg
stays fixed. Repetitions at an identical position can be
removed by grouping. For each $t$ translate all its positions
by $-\sum_i t_i y_i$. For a fixed $(v,a)$ the average position
over $t$ becomes
\[
 y_v+M^{-1}\sum_q(a_q-P_q),
\]
since each $q$ occurs once for this $v$.
Write $z_a=M^{-1}\sum_q(a_q-P_q)$ and index $a$ by
tuples of list indices, retaining repetitions. After
duplicating each letter at equal positions the $M$ tensors
are all the same $T^{[A]}$ with $A=\prod_q\{1,\ldots,h_q\}$.
Thus their mean value is at least
$G(T^{[A]};(y_v+z_a)_{v,a})$. In each direction the maximum
over $a$ separates into a sum over $q$, whence
$M g(z)=\sum_q g(K_q)$. By \eqref{copyheight} the sum is
therefore at least $M G(T)+c\sum_q g(K_q)$.
Adding the free indices proves the hypothesis since $\log|D|=B$.

For the second assertion take absolute values before summing.
On a power use products of the probabilities in
\eqref{causalheight}. Drop the boundary factors, each at most
one. A probability for the $v$th leg at $q+\mathbf1-e_v$
depends on its own $a_v$ and earlier legs $u$ of that tensor.
Such a leg is external or belongs to $q'=q-e_v+e_u$ with
$\sum_i q'_i\operatorname{ord}(i)<\sum_i q_i\operatorname{ord}(i)$.
Sum in decreasing order of this integer. At the current $q$
no factor left at a different node depends on its index.

For fixed earlier data write $S_q\subset Z^\nu$ for the
selected inputs and $\phi_q:S_q\to D^\nu$ for the outputs.
The current output does not enter the remaining probabilities.
Even if $\phi_q$ couples all $\nu$ copies, we have
\[
 \sum_{z_q\in S_q}\prod_{j=1}^\nu\prod_v
 p_v(a_{v,j}\mid x_{q,v,<v,j})
 \le R^\nu\prod_{j,v}\sum_{a\in A_v}p_v(a\mid x_{q,v,<v,j})
 \le R^\nu ,
\]
where $x_{q,v,<v,j}$ denotes the earlier data for this factor.
This gives
$\exp(\nu Mh) R^{\nu m^d}$, proving \eqref{gridabs}.
\end{proof}
\subsection{Truncating the congruence expansion}
\sectionopening{In this subsection, we use the entropy bound \eqref{entropycutoff} to truncate the expansion while retaining the congruence in \eqref{gridcong}.}

Write $b(u)=-u\log u-(1-u)\log(1-u)$ for $0<u<1$.
We can replace the condition $\kappa\eta>g\log4$ by
\begin{equation}\label{entropycutoff}
             \Delta=\kappa\eta-g b(\kappa)>0 .
\end{equation}
In particular every $\eta>0$ permits some $\kappa<1$.
The improvement comes from combining identical words before
estimating the value. Their integer multiplicities affect
the coefficient bound alone.

\begin{lemma}\label{gridcutoff}
Keep the box $W$ of Lemma~\ref{boxcontract}, formed from a
nonzero integral tensor $T$ on the given alphabets.
Use the planar valuation rules for $F$ and put $g=g(y)$.

Fix $0<\kappa<1$ satisfying \eqref{entropycutoff}.
For the prime $p$ suppose $d_p\ge0$ is integral,
$U_p\equiv T\bmod p^{d_p}$ with $T,U_p$ integral, and
$F(U_p)\le F(T)-\eta$ if $U_p\ne0$. For any allowed contraction $A$
of a power $l\ge1$ of $W$, there is an integral $A_p$ with
\begin{align}
 A_p&\equiv A\pmod{p^{d_p\lceil(1-\kappa)lM\rceil}},
 &\|A_p\|_\infty&\le\exp(H_p l),\notag\\
 F(A_p)&\le lM(F(T)-\Delta)
            +M g(y')\log(l+1)\qquad(A_p\ne0).
 \label{gridcong}
\end{align}
Here $H_p$ can depend on $m,T,U_p,R$.
\end{lemma}
\begin{proof}
Put $n=lM$, $r=\lceil(1-\kappa)n\rceil$. Before the
contraction expand each occurrence as $(T-U_p)+U_p$ and
keep the terms with fewer than $r$ difference factors.
All discarded terms are divisible by $p^{d_p r}$, and the
contraction is integral. Expanding the retained differences
back out gives at most $3^n$ signed terms.

Hence
\[
 \|A_p\|_\infty\le |Z|^{lm^d}
             \big(3\max\{1,\|T\|_\infty,\|U_p\|_\infty\}\big)^n .
\]
Fix the subset of the $n$ positions occupied by $T$ in the
second expansion, of size $j<r$. Its coefficient is
\[
 \sum_{i=j}^{r-1}(-1)^{i-j}\binom{n-j}{i-j}
      =(-1)^{r-1-j}\binom{n-j-1}{r-j-1}.
\]
Indeed all $j$ positions must come from differences, and
the remaining $i-j$ differences contribute $-U_p$. The
last equality follows by Pascal's identity. In particular
the coefficient depends only on $j$.

Let $\mathcal C$ denote the fixed integral contraction, including
regrouping, and let $E$ be the tensor of free indices.
For $J\subseteq\{1,\ldots,l\}$ write $W_J$ for the ordered
product with $T$ in $J$ and $U_p$ elsewhere. Put
$S_i=\sum_{|J|=i}W_J$. With $j=\sum_t j_t$ we have
\[
 A_p=\sum_{\boldsymbol j:\,j<r}
 (-1)^{r-1-j}\binom{n-j-1}{r-j-1}
 \mathcal C\left(E\otimes\bigotimes_t S_{j_t}\right).
\]
Indeed for fixed counts the subsets at distinct sites vary
independently before applying $\mathcal C$. This identity
uses linearity even when a prescribed output depends on
all $l$ input letters.
The factor
at $t$ is a sum of $\binom l{j_t}$ words at a translate
of $y$. Its value when nonzero is at most
\[
       l F(T)-(l-j_t)\eta+g\log\binom l{j_t}.
\]
The binomial probabilities with parameter $1-\kappa$ give
\[
 \sum_t\log\binom l{j_t}
 \le -j\log(1-\kappa)-(n-j)\log\kappa .
\]
The sum of the resulting bounds is affine increasing in
$j$, since its slope is
\[
 \eta+g\log\frac{\kappa}{1-\kappa}
 =\frac{\Delta-g\log(1-\kappa)}{\kappa}>0 .
\]
Substitution of $(1-\kappa)n>j$ gives $n(F(T)-\Delta)$.
Contract at the common positions $P_q$ and only then
recombine at most $(l+1)^M$ lists at the boundary.
This proves \eqref{gridcong}, including the case $U_p=0$
when every retained word vanishes.
\end{proof}

\subsection{Comparison with the Liouville property}
\sectionopening{In this subsection, we combine the Liouville estimate of Input~\ref{liouinput} with the contraction of Lemma~\ref{boxcontract} to deduce Input~\ref{congbound}.}

\begin{proposition}\label{lioucong}
Inputs~\ref{liouinput} and~\ref{contractinput}, with the planar
valuation rules above, imply Input~\ref{congbound} for the
same pointwise minimal $F$ even with the weaker condition \eqref{entropycutoff}.
\end{proposition}
\begin{proof}
Write $\sigma=\sum_p d_p\log p$ and suppose
$\lambda=(1-\kappa)\sigma-h-\log R>0$. If all $U_p$ vanish,
choose $x$ with $T(x)\ne0$. Divisibility and \eqref{causalheight}
give the contradiction
\[
 e^\sigma=\prod_p p^{d_p}\le |T(x)|\le e^h<e^\sigma .
\]

Thus $f=F(T)\ge\eta$. Choose
\[
 0<\epsilon<\min\{\epsilon_0,\Delta/8\}.
\]
There is a finite list and a $\delta>0$ as in
Input~\ref{liouinput} forcing $G(T)>f-\epsilon$ throughout
$\mathcal K_0$. Otherwise compactness gives a $G$ with
$G(T)\le f-\epsilon$ and $G(l)\le F(l)$ for every test with
positions in the unit disk. Homogeneity gives the latter comparison
for all tests, contrary to minimality.
For the minimizer of Proposition~\ref{singletest} one may take
just $Z_{\rm test}$ with tolerance $R_{\rm test}\delta$,
where $R_{\rm test}$ bounds its size as in that proposition.
Corollary~\ref{singleliou}
below gives a bound for the resulting $C$ before the choice
of the lattice of copies.

Put
\[
 D_0=1+\sum_v\|y_v\|,\qquad
 D_1=1+\max_v\log(|A_v||B_v|),\qquad
 \alpha=\epsilon/(d^2D_0D_1).
\]
Take $C$ from Input~\ref{liouinput} and then $m$ so large that
\[
 \lambda M\ge C d^2 D_1 M/(m+1).
\]
For $G\in\mathcal K_0$ the copy hypothesis holds since
$G(T)>f-\epsilon>f-\epsilon_0$. Apply
Input~\ref{contractinput} with $s=M G(T)$ and error
$M\epsilon$ to the tensor of Lemma~\ref{boxcontract}.
This gives a fixed nonzero contraction $A_G$ at some power
$\nu_G>0$ with
\[
 G(A_G)\ge\nu_G M(G(T)-\epsilon)>\nu_G M(f-2\epsilon).
\]
This strict inequality persists in a neighbourhood of $G$.
Compactness gives a finite list of $r$ contractions covering
$\mathcal K_0$. Raise them to powers to use a common multiple
$\nu$ of all $\nu_G$ in that list. The contractions are still
allowed, by applying the prescriptions on successive blocks.
Increase $\nu$ until
\[
 r\le\nu+1,\qquad
 g(y')\log(l+1)\le\epsilon l\quad(l\ge\nu).
\]
Call the resulting tensors $A_1,\ldots,A_r$.

Form $X=\bigoplus_i A_i$ with all boundary positions rescaled by
$t=1/((m+1)D_0)$. They lie in the unit disk. Projection onto
a summand and homogeneity give
\[
 G(X)\ge t\nu M(f-2\epsilon)\quad(G\in\mathcal K_0),\qquad
 N=\frac{d^2D_1\nu M}{m+1},\qquad \alpha N=t\nu M\epsilon .
\]
Since $F(T)\ge\eta>0$, the positions cannot all coincide.
Hence $d\ge2$ and $N\ge1$,
and the boundary is nonempty, since $(t,v)$ with $t_v=m$
is external. Each boundary leg contributes at most
$\nu(D_1-1)+\log r\le\nu D_1$ to the sum of log alphabet
sizes. Thus $N$ bounds this sum.
For $X^{\otimes n}$ the $r^n$ blocks are contractions as in
\eqref{gridcong} with $l=n\nu$. Take their direct sum of
approximants. At each boundary leg the sector index is a word
in $\{1,\ldots,r\}^n$. Both tensors vanish unless all legs
have the same word. Denote the direct sum at $p$ by $Y_p$. By disjointness
and \eqref{gridcong},
\[
 \begin{gathered}
 X^{\otimes n}\equiv Y_p\pmod{p^{b_p}},\qquad
 b_p=d_p\lceil(1-\kappa)n\nu M\rceil,\\
 \|Y_p\|_\infty\le\exp(Hn),\quad H=\nu\max_{p\in P}H_p .
\end{gathered}
\]
For instance the expansion in Lemma~\ref{gridcutoff} permits
\[
 H_p=m^d\log|Z|+
 M\log\!\bigl(3\max\{1,\|T\|_\infty,\|U_p\|_\infty\}\bigr),
\]
where $Z$ is the alphabet of Lemma~\ref{boxcontract}.
The direct sum over sector words uses the maximum of the
coefficient bounds, since its summands have disjoint support.
Thus $H$ is fixed before varying $n$,
although the choice of $C$ preceded even that of $m$.

The set $P$ is nonempty since some $U_p\ne0$. The constants
$H_p$ are uniform in the chosen contraction, so $H$ is
independent of $n$. For $Y_p\ne0$, omitting zero summands, we obtain
\[
 \begin{aligned}
 F(Y_p)&\le t n\nu M(f-\Delta)
 +t M g(y')\log(n\nu+1)+tn g(y')\log r\\
 &\le tn\nu M(f-\Delta+2\epsilon).
 \end{aligned}
\]
The first logarithm counts the possible lists at the sites
of a single sector, and the second counts the sector words.
The latter estimate uses $r\le\nu+1$ and $M\ge1$.
The product of moduli has logarithm at least
\[
 (1-\kappa)n\nu M\sigma
 \ge n\nu M(h+\log R)+CNn
 \ge\log\|X^{\otimes n}\|_\infty+CNn
\]
by \eqref{gridabs}. Apply Input~\ref{liouinput} and cancel
$t\nu M$ to obtain
\[
 f-3\epsilon\le\max(0,f-\Delta+2\epsilon).
\]
Both alternatives contradict $f\ge\eta>\Delta$ and the choice of
$\epsilon$. This proves \eqref{congboundeq}.
\end{proof}
\section{Contractions and extensions of a valuation}\label{conext}
\sectionopening{In this section, we turn to Input~\ref{contractinput}. Write $T$ for $W$ there,
$B$ for the internal legs, $y$ for the external positions,
$R=\operatorname{conv} y$ and $c=g(R)$.}

If $B=\varnothing$, take $\nu=1$ and use $T$ itself.
Otherwise a slice with nonzero coefficient is obtained by taking
one input and its corresponding output at every $b$.

When $c=0$, copying
everything to one point of $R$ shows $s\le0$. One nonzero
slice suffices. Suppose $c>0$. Write $F$ for the given valuation
on $R$. Here we need only ordinary rational restriction, the
tensor product, grouping, and the addition inequality. We will
use
\[
 f(A)=\begin{cases}\exp(F(A)/c)& A\ne0,\\0&A=0.\end{cases}
 \qquad f(A+A')\le f(A)+f(A').
\]
Indeed in degree $n$ group words according to the number $i$
of occurrences of $A$. For each group use a diagonal of size
$\binom ni$ on all the positions to perform the permutations.
Its value is at most $c\log\binom ni$. A balanced binary tree
on the $n+1$ groups contributes $O(c\log(n+1))$. Taking $n$th roots
proves the inequality.

\subsection{An extension with upper bounds}
\sectionopening{In this subsection, we use the separation argument of Section~\ref{duality} to extend the valuation to indexed tensors subject to prescribed upper bounds.}

Allow additional external positions $J$ disjoint from $R$.
Write an indexed tensor as $X(z,d,x)$, where $x$ denotes
the external indices. At each $b\in B$ allow the operation
\begin{equation}\label{internalop}
 X'(z',d',x)=
 \sum_{z:\,h_b(z_b)=z'_b\ \forall b}
 \left(\prod_b a_b(z_b,d'_b)\right)
 X(z,(\kappa_b(z_b,d'_b))_b,x).
\end{equation}
All alphabets are finite and nonempty, and weights are rational.
Ordinary external matrices act after grouping legs at a common
position. A complete contraction takes the new internal
alphabets to singletons and applies an arbitrary linear form
at each $j\in J$, leaving the $R$ legs intact. Thus the internal
part uses one output $u_b(z_b)$ and one weight $\theta_b(z_b)$
per input. Write $P(X)$ for the supremum of $f$ of the results.

\begin{lemma}\label{capextension}
Suppose $\mathcal W$ consists of pairs $(U,r)$ of nonzero
indexed tensors and real numbers, contains $(\mathbf1,0)$,
is closed under products with addition of values, and satisfies
$P(U)\le\exp(r/c)$. There is a function $\psi$ extending $F$
on ordinary tensors on $R$, additive on nonzero products,
invariant by grouping at each position, and satisfying
$\psi(U)\le r$ for every pair. If $X'\ne0$ is obtained from $X$
by ordinary external restrictions or \eqref{internalop}, then
$\psi(X')\le\psi(X)$. The function
\[
 h_\psi(X)=
 \begin{cases}
 \exp(\psi(X)/c),&X\ne0,\\
 0,&X=0
 \end{cases}
\]
is subadditive.
\end{lemma}
\begin{proof}
To construct the extension, put
\[
 h(X)=\sup_{(U,r)\in\mathcal W}\e^{-r/c}P(XU).
\]
Complete contractions composed with \eqref{internalop} are
complete contractions, by substitution of $h_b(z_b)$ in the
next output and weight. External maps at $J$ are absorbed in
the forms and those on $R$ act on the result. These comparisons
persist after multiplication by an arbitrary tensor using
identity maps on its indices.

Hence $h$ is monotone. Linearity
for fixed contractions gives subadditivity. Also
$h(\mathbf1)=1$, $h(0)=0$. Every nonzero tensor restricts
to a nonzero scalar, and each single-entry tensor is obtainable
from $\mathbf1$ by external matrices and \eqref{internalop}.
Consequently $1\le h(X)\le\#\{\text{entries of }X\}$ for
$X\ne0$. For ordinary $A$ on $R$ and $(U,r)\in\mathcal W$,
\[
 h(XA)=f(A)h(X),\qquad h(XU)\le\e^{r/c}h(X).
\]
The equality holds because the complete contraction leaves
$A$ untouched. The inequality uses closure under products.

Impose the comparison $h(X'Y)\le h(XY)$ for every allowed
restriction $X\mapsto X'$ and every $Y$, including the equalities
for regrouping and permutation of factors. These closed linear
conditions hold for the displayed supremum by using the identity
on $Y$. For $V\ne0$ we have $h(V)\ge1$.
Thus $h_V(X)=h(VX)/h(V)$ obeys the same comparisons,
the two product conditions, normalization and subadditivity.
The single-entry argument gives the coordinate bounds anew for
$h_V$. The resulting family is compact and convex in the product topology. The maps are continuous and commute since
$(h_V)_W=h_{VW}$. After obtaining a fixed point for $V$, retain
its value $\beta=h(V)$ and impose $h(VX)=\beta h(X)$ for every
$X$. This closed convex nonempty subset is preserved by all the
remaining maps.

For clarity, let $K$ be the current nonempty compact convex
set and $T:h\mapsto h_V$ its continuous self-map.
For finitely many coordinates $E$ and $\eta>0$ choose
$h_1,\ldots,h_m\in K$ whose open $\eta$-balls for
$\|\cdot\|_E$ cover $K$, where $\|h\|_E=\max_{X\in E}|h(X)|$.
Normalize the functions
$(\eta-\|h-h_i\|_E)_+$ to have sum one, writing the
results as $w_i(h)$. The map
$h\mapsto\sum_i w_i(Th)h_i$ preserves the convex hull of
the $h_i$. In their affine span choose a closed Euclidean ball
containing the hull. Precompose the map with nearest-point projection
onto the hull. By Brouwer's theorem~\cite[Satz~4, p.~115]{brouwer},
the resulting self-map of the ball has a fixed point. This point
lies in the hull, where the projection is the identity.
Thus $\|h-Th\|_E\le\eta$ is possible in $K$.
The corresponding closed conditions have the finite
intersection property, so $T$ has a fixed point in $K$.
After fixing its value on $V$ as above we may repeat the
argument for any finite list. Compactness applied to the
closed fixed point sets gives the simultaneous assertion.
A common fixed point gives $\psi=c\log h$ on nonzero tensors.
Set $\psi(0)=0$. In what follows $\exp(\psi/c)$ denotes
$h_\psi$, with value zero at the zero tensor.
\end{proof}

On ordinary tensors over $R\sqcup J$ the resulting valuation
vanishes at coincident positions by restriction in both
directions. It satisfies the ordinary addition inequality with
the actual diagonal value by the word argument at the end of
Section~\ref{duality}, applied to $\exp(\psi/c)$.
All indexing extensions obeying the lemma's structural rules
form a compact space before imposing the upper bounds. This
follows from the same entry bound and the closed equations
for products. We use no approximation order on indexed tensors.

\subsection{Copying an internal index}
\sectionopening{For a fixed internal input $b$, the difference
$I_\psi(b,A)-g_\psi(A)$ decreases under enlargement of
the set of external positions $A$. This is the comparison
needed for the minimization in \eqref{phimin}.}

Let $I_\psi(b,A)\log m$ be the value of a free input at $b$
with $m$ letters copied to a nonempty finite list $A$ of
external positions. All other internal indices are trivial.
The coefficient is the indicator that all copies agree with
the input. The formula with the same $I_\psi$ for all $m$
follows by powers and rounding between powers of two, using
\eqref{internalop} to select the input subset.

Write $g_\psi$
for the ordinary diagonal value per logarithm. Then
\begin{align}
 g_\psi(A)&\le I_\psi(b,A)\le c,\label{tagcost}\\
 0\le I_\psi(b,A')-I_\psi(b,A)&\le g_\psi(A')-g_\psi(A)
                  \qquad(A\subset A').\label{tagdiff}
\end{align}
Summing over the input gives the ordinary diagonal. Expanding
over its $m$ letters and applying subadditivity gives
\[
 \exp\big(I_\psi(b,A)\log m/c\big)\le m
\]
since each term is a product of one-letter factors.
This proves \eqref{tagcost} by taking $m\ge2$. Forgetting
external copies gives monotonicity. For the upper bound
in \eqref{tagdiff} apply \eqref{copyup} one position at a time.

Indeed, in the proof of \eqref{copyup} the colour is read
on the external legs alone. For a fixed polynomial family
of degree $D$, on taking the $n$th power its first nonzero
coefficient becomes the $n$th tensor power of that coefficient.
Interpolation at $nD+1$ rational points therefore loses at
most $c\log(nD+1)$ in value by subadditivity of
$\exp(\psi/c)$. The internal maps throughout are identities.
Divide by $n$ before enlarging the colour alphabet.

More explicitly, let $Y$ be the tag of size $m$ on $S$,
and $Y'$ the tag on $S\cup\{q\}$. The first interpolation
in Lemma~\ref{copycolourupper} uses an ordinary diagonal on
$S\cup\{q\}$ of size $N=O_{|S|}(m)$ to impose the linear
relation. Write $P(t)$ for the subsequent polynomial
degeneration of degree $D'$. After the common shift let \(a\) be the least exponent with
nonzero coefficient in this polynomial \(P\). By the
sum-of-squares calculation in Lemma~\ref{copycolourupper},
\[
 [t^{ka}]P(t)^{\otimes k}
     =(Y'\otimes D_S(m))^{\otimes k}.
\]
Interpolation at \(kD'+1\) points and subadditivity of
\(h_\psi\) give
\[
 k(\psi(Y')+g_\psi(S)\log m)
 \le k(\psi(Y)+g_\psi(S\cup\{q\})\log N)
     +c\log(kD'+1).
\]
First let $k\to\infty$ at fixed $m$. Then apply the resulting
bound with $m$ replaced by $m^n$ and divide by $n$.
In particular moving one point contributes at most its displacement
in the pair metric, by attaching a two-leg diagonal and
forgetting the old point.
\subsection{The smallest sets of positions}\label{conmin}
\sectionopening{In this subsection, we minimize $\sum_b g(K_b)$ among the tuples attaining $\Phi(K)=a$ and prove the strict increase in \eqref{philoss}.}

For nonempty compact convex $K_b\subset R$ put
\begin{equation}\label{phimin}
 \Phi(K)=\min_\psi\psi(T),\qquad
 I_\psi(b,A)\le g(K_b)\quad
                  (\varnothing\ne A\subset K_b\text{ finite}).
\end{equation}
Use extensions on $R$ alone, so $J=\varnothing$.

If $K_b$
is generated by a finite set $S_b$, it suffices to require
$I_\psi(b,S_b)=g(S_b)$ by \eqref{tagdiff}. More generally
the excess $I_\psi(b,A)-g(A)$ is decreasing under enlargement.
Indeed suppose $K_b\subset K'_b$ and $\psi$ is feasible for $K$.
For finite nonempty $S\subset K_b$, $A\subset K'_b$,
\[
 I_\psi(b,A)\le I_\psi(b,A\cup S)
 \le g(A\cup S)+g(K_b)-g(S)\le g(K'_b)+g(K_b)-g(S).
\]
Taking $S$ successively finer finite nets in $K_b$ gives
$g(S)\to g(K_b)$ by uniform convergence of the support functions.
Thus $\psi$ is feasible for the larger tuple and $\Phi$ is
decreasing under inclusion.

To check existence fix $p_b\in K_b$. Take the family generated
under products by $T$ with value $C$ and binary tags at $p_b$
with value zero. In every contraction of $T^n$ with these tags,
fixing all $z,d$ leaves the external slice of $T^n$ times
one vector at each $p_b$. Indeed the weights and the test for
the selected output factor over $b$ and all tags for $b$ are
grouped there. Expanding also in the external entries gives
at most $\exp(nC/c)$ simple tensors, where
\[
 C=c\log\left((|Z||D|)^{|B|}\prod_v |X_v|\right)
\]
and $X_v$ are the external alphabets of $T$.
Lemma~\ref{capextension} gives an extension with
$I_\psi(b,\{p_b\})=0$. It is feasible by \eqref{tagdiff}.
Compactness now gives the minimum. This also handles products
of tags without $T$.

Let $a$ be the supremum over $n\ge1$ of $F(U)/n$ for nonzero
complete contractions $U$ of $T^n$ with weights in $\{0,1\}$.
Rational weights give the same supremum. Indeed, for a fixed
rational contraction raise $U$ to power $m$. At each $b$
partition the $m$ inputs by their count vector in $Z^n$.
Within a class the product of the weights is constant, and the
output remains a function of the input. There are at most
$(m+1)^{|B||Z|^n}$ joint classes. Hence
\[
 mF(U)\le mn a+c|B||Z|^n\log(m+1).
\]
Let $m\to\infty$. Lemma~\ref{capextension} applied to the
powers of $T$ with value $na$ gives $\psi(T)\le a$. Every such
extension is feasible on $(R)_b$ by \eqref{tagcost}. Conversely
contraction cannot increase $\psi$. Thus
\begin{equation}\label{bestcon}
                   a=\Phi((R)_b).
\end{equation}

We need two consequences of compactness.
The graph of feasibility is closed for Hausdorff convergence
of the sets and pointwise convergence of the extensions.
Approximate any fixed list by lists in the varying sets.
The error is bounded by the sum of displacements, uniformly
in $\psi$, and $g$ is continuous by the support integral.

The nonempty compact convex subsets of $R$ form a compact
space in this metric. Indeed the distance functions are
uniformly bounded and $1$-Lipschitz. A uniform limit is the
distance to its zero set by taking limits of nearest points,
and convexity passes to that set.

It follows that $\Phi$ is
lower semicontinuous. Among the tuples with $\Phi(K)=a$
choose one minimizing $G(K)=\sum_b g(K_b)$. For every
$\delta>0$ there is $\theta>0$ such that
\begin{equation}\label{philoss}
 K'\subset K,\quad G(K')\le G(K)-\delta
                \quad\Longrightarrow\quad \Phi(K')\ge a+\theta.
\end{equation}
Indeed the left side specifies a compact set with no minimizer
of value $a$.

We can also choose finite nonempty $S_b\subset K_b$ with
$\Phi(\operatorname{conv} S)\le a+\epsilon$ for any
$\epsilon>0$, taking convex hulls componentwise. To see this
choose $p_b$ in the relative interior and put
$K_b(t)=(1-t)K_b+tp_b$ for $0<t<1$. Use a minimizing
extension for $K$. In a product of $T^n$ and binary tags
on arbitrary lists in $K_b$, the contracted value is at most
$na+\sum_b m_b g(K_b)\log 2$ if $m_b$ tags are used at $b$.
Here all tag coordinates are kept as individual external legs,
even when their positions coincide. The internal maps are fixed
throughout the displacement. Consequently the contracted array
is the same at both endpoints and at each intermediate position,
so that joint convexity applies before grouping.

Moving all their positions to $p_b$ gives the bound $nC$ above.
By joint convexity, moving them a fraction $t$ gives
\[
 n((1-t)a+tC)+\sum_b m_b g(K_b(t))\log 2 .
\]
Apply Lemma~\ref{capextension} to the family generated by
these moved tags and $T$ at the indicated values. This proves
$\Phi(K(t))\le (1-t)a+tC$. A sufficiently fine finite net
in $K_b$ has convex hull containing $K_b(t)$. In the affine
span this follows by comparing support functions, since
a relative ball of radius $r_b>0$ around $p_b$ lies in $K_b$
and the contraction loses at least $tr_b$ in every unit
direction. Singletons are immediate. Take $t$ small and
use monotonicity. Additional points of $K_b$ may be included
freely.
\section{Contraction by moving the copied indices}\label{concaps}
\sectionopening{In this section, we use the extensions of Section~\ref{conext}
to prove Input~\ref{contractinput}. Lemma~\ref{uniformcontractiondegree}
then gives one power for the compact family of valuations.}

Fix $\epsilon>0$ and a minimizing tuple $K$ as above.
If $K_b=\{p_b\}$ for every $b$, fix an extension $\psi$
attaining $a$ for this tuple. At $b$ multiply $T$ by
two independent free input indices of sizes $|Z|,|D|$,
each copied to $p_b$. Both factors have value zero by
\eqref{phimin}. In the contraction use the first new
index to require equality with the old input, and the
second to prescribe the old output. The resulting tensor
is exactly $\widehat T_K$, so $s\le F(\widehat T_K)\le a$.
In a mixed tuple the same operation with the first index
alone displays the chosen input at a singleton leg.
For each
nonsingleton $K_b$ choose finitely many distinct exposed points
$P_b$ with $g(P_b)\ge g(K_b)-\epsilon$. To see this, cover the circle by the four charts of directions
proportional to $(\pm1,t)$ or $(t,\pm1)$. In the first two charts
the function $t\mapsto\max_{x\in K_b}(\pm x_1+tx_2)$ is convex.
At a differentiability point every maximizer has second
coordinate equal to the derivative, and then its first coordinate
is determined by the maximum. The exceptional slopes are at
most countable, since the open intervals between distinct
one-sided derivatives are disjoint. Interchanging the coordinates
handles the other charts. Thus we may take a finite $\eta$-net
of unit directions with unique maximizers. If $P_b$ consists of
these maximizers and $M_b=\max_{x\in K_b}|x|$, the support
functions satisfy
\[
 0\le h_{K_b}(u)-h_{P_b}(u)\le2M_b\eta\qquad(|u|=1).
\]
Integration and sufficiently small $\eta$ give the assertion.
Add two distinct exposed points if necessary.

For each chosen point choose a small open ball about it,
disjoint within that $b$ from the other balls, so that
the sum of $g$ of their closures over all $b$ is at most
$\epsilon$. Call the intersections of these balls with the
finite $S_b$ the caps $C_i$, and include all $P_b$ in $S_b$.
The sets $S_b$ may otherwise be enlarged at will inside $K_b$.
Use $S_b=K_b$ for singletons and give them no caps. Write
$b(i)$ for the leg of cap $i$. There exists $\gamma_0>0$,
independent of the enlargement, such that
\begin{equation}\label{capgain}
 \Gamma_i=g(S_{b(i)})-g(S_{b(i)}\setminus C_i)\ge\gamma_0.
\end{equation}
Indeed at an exposing direction the chosen point strictly
beats the compact complement of the ball in $K_{b(i)}$.
The gap persists on an open arc. Integrate and take the
minimum over the finitely many caps. With no caps any
$\gamma_0>0$ works.

For each cap introduce a list of pairs $j=(a_j,a'_j)$
with $a_j\in C_i$, $a'_j\in S_{b(i)}\setminus C_i$, using
all pairs. Write $j\in i$, $b(j)=b(i)$ and
$\ell_j=|a_j-a'_j|>0$. In directions $u$ with a unique
maximizer $a_j$ in $S_{b(i)}$ and unique maximizer $a'_j$
after deleting the cap, assign the support loss to $j$.
Half its integral in angle is denoted by $\gamma_j$.
Ties have measure zero. Thus $\gamma_j\ge0$ and
$\sum_{j\in i}\gamma_j=\Gamma_i$.

Let $S_b(t)$ consist of
the unmarked points (outside all caps) and the positions
$a_j(t_j)=(1-t_j)a_j+t_ja'_j$ with $b(j)=b$. For all
$t\in[0,1]^J$,
\begin{equation}\label{caplinear}
 G(S(t))\ge G(S)-\sum_j t_j\gamma_j .
\end{equation}
In each assigned direction use the moving pair that received
the loss. An unmarked maximizer stays fixed. This proves the
inequality after integration. Let $E_b$ be the union of
the caps for a nonsingleton leg, and $S_b$ itself for a
singleton leg.

Then $E_b\ne\varnothing$ and
$g(E_b)\ge g(S_b)-\epsilon$. The unique point of a
singleton leg is unmarked throughout. It retains its
letter $l_b$ in \eqref{Utest} and also displays the
selected copy number from the start of the exchange.

\subsection{An auxiliary tensor}
\sectionopening{In this subsection, we use Lemma~\ref{capextension} to construct a tensor with simultaneous lower bounds on its value and the quantities $H_i$ in \eqref{exchangebudget}.}

Choose $\delta>0$ and then $0<\kappa\le1$ with
$\kappa G(K)\le\theta$ in \eqref{philoss}. This gives
\begin{equation}\label{shrinkineq}
 \Phi(\operatorname{conv} S(t))\ge e_0+\kappa(G(S)-G(S(t))),
                   \qquad e_0=a-\kappa\delta .
\end{equation}
For a loss below $\delta$ use $\Phi\ge a$, and otherwise
apply \eqref{philoss} to the hulls. The choices of
$\delta,\kappa$ can precede the finite approximation to $K$.

Use finite alphabets of sizes $L,M,D_j$, writing the same
letter for an alphabet and its size when taking a logarithm.
For each $b$ choose maps
$\theta_b:Z^N\times L\to\Q$ and $u_b:Z^N\times L\to D^N$.
For $l\in L^B$ put
\[
 T_l(x)=\sum_{z\in(Z^N)^B}
  \left(\prod_b\theta_b(z_b,l_b)\right)
  T^N\bigl(z,(u_b(z_b,l_b))_b,x\bigr).
\]
The same maps are used for every $l$.
With arbitrary rational arrays $\eta_j$ form
\begin{equation}\label{Utest}
 U=\sum_l T_l\otimes
  \bigotimes_b\bigotimes_{p\in S_b\ \mathrm{unmarked}} e_{l_b}
  \otimes\bigotimes_j
       \big(\eta_j(l_{b(j)},d_j,m_j)\big)_{d_j,m_j}.
\end{equation}
The basis vectors occur at $p$ and the last matrices have
their legs at $a_j,a'_j$ respectively. Put
\begin{align}
 V&=G(S)\log L+\sum_j\ell_j\log M,\notag\\
 H_i&=\Gamma_i\log L+\sum_{j\in i}\ell_j\log(M/D_j).
 \label{exchangebudget}
\end{align}

\begin{lemma}[Lower bounds for multiplicities at the caps]\label{tester}
For every $\rho>0$ and integer $q\ge1$ there are arbitrarily
large multiples $N$ of $q$ with a nonzero tensor
\eqref{Utest} satisfying
\[
 F(U)\ge V+N(e_0-\rho),\qquad H_i\ge N\kappa\Gamma_i.
\]
\end{lemma}
\begin{proof}
We argue by compactness. Add distinct formal positions
$u_j$ and use the extensions of Lemma~\ref{capextension} on
$R\sqcup\{u_j\}$. Write $A_b$ for the unmarked list together
with $u_j$ for $b(j)=b$.

For $\lambda>\kappa$ and $\mu>0$
consider
\begin{align*}
 B_{\lambda,\mu}(\psi)={}&\psi(T)
      +\lambda\left(\sum_b I_\psi(b,A_b)-G(S)\right)\\
  &+\sum_j\mu\big(d_\psi(a_j,u_j)+d_\psi(u_j,a'_j)-\ell_j\big)
    +(\lambda-\kappa)\sum_j\gamma_j d_\psi(a_j,u_j)/\ell_j .
\end{align*}
We claim that for some $\lambda,\mu$ this is uniformly
$\ge e_0-\rho/2$. First impose exact triangle equality for
each $j$. On the ordinary external tensors of $\psi$ use
Lemma~\ref{ordinaryextension} to add segments.

The paths
from $a_j$ to $u_j$ and from $u_j$ to $a'_j$ concatenate
to a segment, since the lengths sum to $\ell_j$. By
\eqref{fork} and the uniqueness argument following it,
this segment agrees with the old one. Thus $u_j$ has
distance zero to $a_j(t_j)$ with
$t_j=d_\psi(a_j,u_j)/\ell_j$. This is an identity about
distances between old positions of the extension. Apply the
tag displacement bound in the original indexed system to
compute the contributions at $S_b(t)$.

On this closed set the coefficient of $\lambda$ is
\[
 \sum_b(I_\psi(b,A_b)-g(S_b(t)))
       + G(S(t))-G(S)+\sum_j t_j\gamma_j\ge0.
\]
If zero, feasibility holds for the hulls of $S_b(t)$, and
$\sum_j t_j\gamma_j=G(S)-G(S(t))$. By \eqref{shrinkineq},
\[
 \psi(T)-\kappa\sum_jt_j\gamma_j\ge e_0.
\] Compactness gives the bound
$e_0-\rho/4$ for large fixed $\lambda$ on this set.
Indeed a subnet of violations as $\lambda\to\infty$ would
have vanishing coefficient and remaining quantity at most
$e_0-\rho/4$. Now let $\mu$ grow, using the same argument
on the nonnegative sum of triangle defects. This proves
the claim, including the case when the equality set is empty.

Here is a second verification with an explicit
choice of the triangle penalty. It also bounds the
error when the new points only approximately lie
between their prescribed endpoints. On the original
positions $R$ alone take \emph{any} indexed extension
$\chi$ and any $t\in[0,1]^J$. Put
\[
 \begin{aligned}
 A(\chi,t)&=\sum_b I_\chi(b,S_b(t))-G(S)+\sum_j\gamma_jt_j,\\
 B(\chi,t)&=\chi(T)-\kappa\sum_j\gamma_jt_j .
 \end{aligned}
\]
Here $J$ indexes the moving pairs.

Then $A\ge0$
by \eqref{tagcost} and \eqref{caplinear}. At $A=0$
each tag attains its diagonal value. By \eqref{phimin}
and \eqref{shrinkineq}, $B\ge e_0$. These functions
are jointly continuous by the uniform tag displacement
bound. On the compact set $B\le e_0-\rho/4$,
if nonempty, $A$ has a positive minimum $a_*$.
Choose $\lambda>\kappa$ with
\[
 \lambda a_*\ge\max\{0,e_0+\kappa\textstyle\sum_j\gamma_j\}.
\]
Omit this requirement for the empty set. Since
$\chi(T)\ge0$, we have $B+\lambda A\ge e_0-\rho/4$
everywhere.

For an extension $\psi$ on the larger set restrict to
$\chi$ on $R$. Write
\[
 x_j=d_\psi(a_j,u_j),\quad y_j=d_\psi(u_j,a'_j),
 \quad \delta_j=x_j+y_j-\ell_j,\quad
 t_j=\frac{x_j}{x_j+y_j}.
\]
The denominator is at least $\ell_j>0$. The comparison
\eqref{labelcat} applies to the ordinary external
valuation. Indeed Lemma~\ref{ordinaryextension}
supplies the segments and the two tensor rank
calculations use ordinary restrictions only.
All the distances below are between the original
positions of $\psi$.

Since $x_j,y_j,\ell_j\le c$,
\[
 \begin{aligned}
 d_\psi(u_j,a_j(t_j))^2
 &\le (1-t_j)x_j^2+t_j y_j^2-t_j(1-t_j)\ell_j^2\\
 &=t_j(1-t_j)\delta_j(x_j+y_j+\ell_j)
 \le c\,\delta_j .
 \end{aligned}
\]
In particular $x_j/\ell_j\ge t_j$. Displacing
each tag once and using $\lambda>\kappa$ gives
\[
 \begin{aligned}
 B_{\lambda,\mu}(\psi)
 &\ge B(\chi,t)+\lambda A(\chi,t)
       +\sum_j(\mu\delta_j-\lambda\sqrt{c\delta_j})\\
 &\ge e_0-\rho/4-\frac{|J|c\lambda^2}{4\mu}.
 \end{aligned}
\]
Thus any $\mu>0$ with $\mu\rho\ge |J|c\lambda^2$
works for this choice of $\lambda$. This proof uses
the comparison inequality only on the external positions.
The first argument above needs only uniqueness of
segments.

For a large multiple $n$ of $q$ take
\[
 L=\lceil\e^{n\lambda}\rceil,\quad M=\lceil\e^{n\mu}\rceil,
 \qquad D_j=\left\lfloor M\exp\left(
             (\log L-n\kappa)\gamma_j/\ell_j\right)\right\rfloor.
\]
Then $H_i\ge n\kappa\Gamma_i$. Form $X$ from $T^n$ by
multiplying by a tag of size $L$ at each $(b,A_b)$, and by
pair diagonals of sizes $D_j,M$ joining $u_j$ to $a_j,a'_j$
respectively. We have uniformly
\[
 (\psi(X)-V)/n=B_{\lambda,\mu}(\psi)+o(1)
\]
by the tag bound and $d_\psi\le c$. Indeed,
\begin{align*}
 \psi(X)&=n\psi(T)+\sum_b I_\psi(b,A_b)\log L
                  +\sum_j(x_j\log D_j+y_j\log M),\\
 0&\le\log M+(\log L-n\kappa)\gamma_j/\ell_j-\log D_j
 \le 2/M
\end{align*}
for large $n$, where $x_j=d_\psi(a_j,u_j)$ and
$y_j=d_\psi(u_j,a'_j)$. The lists are fixed and
$I_\psi,x_j,y_j\le c$,
so $\psi(X)>r:=V+n(e_0-\rho)$ uniformly for large $n$.
If all nonzero complete contractions of $X^k$ had value
at most $kr$ for every $k\ge1$, Lemma~\ref{capextension}
with $\mathcal W=\{(X^k,kr): k\ge0\}$ would give
$\psi(X)\le r$. Choose a violating contraction. At $b$
its prescription reads $Z^{nk}\times L^k$ and outputs in
$D^{nk}$, and at $u_j$ its form has coordinates indexed by
$L^k\times D_j^k\times M^k$. These are precisely the maps
and arrays of \eqref{Utest}. Replacing the sizes by their
$k$th powers multiplies both $V$ and each $H_i$ by $k$,
and $N=nk$ is still a multiple of $q$.
\end{proof}
\subsection{Exchanging copies}\label{rowexchange}
\sectionopening{In this subsection, we exchange the selected copies in the tensor of Lemma~\ref{tester} to bound the value of the copied tensor in \eqref{exchangemain}.}

Let $T_0=T^{n_0}$, with internal alphabets of sizes
$r=|Z|^{n_0}$ and $w=|D|^{n_0}$. Denote by $\widehat T_0$
the tensor with the input and output at $b$ copied to $S_b$.

Write $\Phi_S=\Phi(\operatorname{conv} S)$. If $H_i\ge c\log r$ for
all caps, then
\begin{align}
 F(\widehat T_0)+F(U)
 &\le (N+n_0)\Phi_S+G(S)\log w+V\notag\\
 &\quad +(1+|B|)\epsilon\log r+\#\{\text{caps}\}\,c\log 2 .
 \label{exchangemain}
\end{align}

\proofstep{Copies before any replacement}
At $b$ a free copy consists of a diagonal letter $l_b$ at
all of $S_b$, and independent letters $m_j$ shared by
$a_j,a'_j$ for $b(j)=b$. At $a_j$ retain access to $l_b$
as often as needed by local duplication. This tensor has value
\[
 V_b=g(S_b)\log L+\sum_{b(j)=b}\ell_j\log M,\qquad
 \sum_b V_b=V.
\]
Use $r$ copies at every leg, numbered by the possible inputs
$z_b$ of $T_0$. Sum over inputs $z$ and outputs $d$ of $T_0$.
In a summand include the external slice $T_0(z,d)$,
a copy of $d_b$ at all $S_b$, and the external tensor $T_l$
of \eqref{Utest} using for each $b$ the letter in copy $z_b$
at $b$. The copy variables run freely with their displayed
external copies. Allow $z_b$ to be restricted to arbitrary
subsets $s_b$. At singleton legs expose $z_b$ as well at the
unique point. Call this tensor $X_\varnothing(s)$.

For nonzero results one has
\begin{equation}\label{emptyrows}
 F(X_\varnothing(s))\le
      (N+n_0)\Phi_S+G(S)\log w+rV .
\end{equation}
Indeed take an extension attaining $\Phi_S$. Multiply
$T^N T_0$ by $r$ tags of size $L$ copied to $S_b$ per leg,
one tag of size $w$ copied there to prescribe $d_b$, and
at singleton legs one further tag of size $r$ of value zero.
Set the last tag equal to $z_b$ by a weight. The internal
contraction reads all letters of its own leg, chooses the
output of $T^N$ from the indicated copy, and includes the
weight and subset indicator. The independent pair diagonals
supply the $m_j$ at the stated value. This proves
\eqref{emptyrows}.

\proofstep{The replacement at one cap}
For caps in a set $H$ make the following changes at $C_i$
in copy $z_{b(i)}$. Expose this copy number at every point
of $C_i$, erase the local copy of the selected $l_b$ there,
and for $j\in i$ replace the local $(l_b,m_j)$ at $a_j$
by the vector with entries $\eta_j(l_b,d_j,m_j)$ in $d_j$.
The other end at $a'_j$ retains $m_j$.

In particular an end
$a'_k$ lying in this cap retains its own letter, even when
$k$ belongs to a different cap. The copy number specifies
which slot has been removed, so the remaining slots may be
listed in their original order. Denote this tensor by $X_H(s)$.

Suppose $F(X_H(s))\le A$ for all subsets giving nonzero
results. For $i\notin H$ first perform the change at a
common trial copy $h$ at every point of $C_i$, writing $h$
in place of the exposed number. Sum over $1\le h\le r$.
This uses only local maps from $X_H(s)$ and a new diagonal
of size $r$ on $C_i$, hence contributes at most $A+g(C_i)\log r$.
For the exact subtraction put $b=b(i)$ and let
$E_{i,h}$ be the product of these local maps for
fixed $h$, including its exposed number.

Write
$s^{(-h)}$ for $s$ with $h$ removed from $s_b$. Then
\[
 X_{H\cup\{i\}}(s)
  =\sum_{h=1}^r E_{i,h}X_H(s)
        -\sum_{h=1}^r E_{i,h}X_H(s^{(-h)}).
\]
Indeed the difference for fixed $h$ keeps exactly
$z_b=h$. This uses linearity before any estimate of
values. At each point of $C_i$ the local map uses
the same $l_b$ on every outgoing pair and leaves
every incoming $m_j$ unchanged. No map needs to
read $z_b$ from another point.

For fixed $h$ in the second sum, copy $h$ is an independent free factor of
$X_H$ for the reduced subsets. Indeed it neither supplies
$T_l$ nor receives a replacement at an earlier cap. The
earlier exposed numbers allow its slot to be located even
where another slot was removed.

For $s^{(-h)}$ every earlier exposed number on this leg
differs from $h$. At a point where the earlier number was
$j$, the slot of $h$ among the remaining copies is
$h-1_{\{j<h\}}$. Move it to the first place, using the
displayed $j$ for the inverse permutation as well. At
each incoming end, where no slot was removed, use the
original number $h$. These are invertible local maps on
the support. In these coordinates the tensor factors as
the free copy of value $V_b$ times a tensor independent
of all its letters. If this latter tensor vanishes, so
does the trial term.
We may therefore subtract $V_b$. After the trial replacement
this factor has contribution
at most
\[
 g(S_b\setminus C_i)\log L+
 \sum_{\substack{b(j)=b\\ j\notin i}}\ell_j\log M+
 \sum_{j\in i}\ell_j\log D_j=V_b-H_i .
\]

To see this, distribute $l_b$ only to the complement.
For $j\in i$ share $d_j$ between $a_j,a'_j$ and apply
the matrix $\eta_j(l_b,d_j,m_j)$ at $a'_j$, which still
knows $l_b$. The number $h$ is fixed.
Explicitly, let $\mathcal P_b$ denote the free tensor of value
$V_b$, and let $Q_i$ be the product of diagonals in the
preceding display, of value $V_b-H_i$. Then
\[
 (E_{i,h}X_H(s^{(-h)}))\otimes \mathcal P_b
      \preceq X_H(s^{(-h)})\otimes Q_i .
\]
Indeed, move the old free copy $h$ to the separate factor
$\mathcal P_b$ by the indicated local permutations. Fill its vacated
places from $Q_i$, applying $\eta_j$ at the complementary
end of each outgoing pair. At each previous deletion restore
the order using its displayed number, which differs from $h$.
At the new deletion the displayed number is the fixed $h$.
This constructs the restriction coefficientwise. For a
nonzero left side, monotonicity and the product rule give
\[
 F(E_{i,h}X_H(s^{(-h)}))+V_b\le A+V_b-H_i .
\]
The sum contributes at most
$A-H_i+c\log r\le A$. Combining the two sums gives
\[
 F(X_{H\cup\{i\}}(s))\le A+g(C_i)\log r+c\log 2
\]
when nonzero.
If one sum vanishes simply use the other bound.

\proofstep{All caps replaced}
Use full subsets and all caps. The copy number $z_b$ is now
visible at $E_b$. By \eqref{copyup} it can be copied to all
of $S_b$ for a total increase at most $|B|\epsilon\log r$.
This comparison uses a nonzero tensor. Equivalently, first
construct the tensor with the extra copies and observe that
forgetting them cannot cancel terms since $E_b$ already
specifies every $z_b$. At each position permute the selected
copy to the first slot. The result is exactly
\[
       \widehat T_0\otimes U\otimes
       \bigotimes_b(\text{free copy at }b)^{\otimes(r-1)}
\]
up to repeated local copies. In particular it is nonzero.
Use \eqref{emptyrows}, sum the cap contributions and subtract
$(r-1)V$. Since $\sum_i g(C_i)\le\epsilon$, this gives
\eqref{exchangemain}.

\begin{proof}[Conclusion of Input~\ref{contractinput}]
After fixing the caps choose
\[
 A_0\ge\frac{c\log |Z|+1}{\gamma_0},\qquad
 0<\delta\le\frac{\epsilon}{A_0+1}.
\]
Take $\kappa$ as in \eqref{shrinkineq} and put
$q=\lceil A_0/\kappa\rceil$.
Choose $S$ containing the prescribed exposed points so that
$(q+1)(\Phi_S-a)\le\epsilon$. In Lemma~\ref{tester} take
$\rho=\epsilon/q$ and put $n_0=N/q$. Then
\[
 H_i\ge N\kappa\gamma_0\ge c n_0\log |Z|=c\log r.
\]
Copying commutes with powers, so the hypothesis gives
$F(\widehat T_0)\ge n_0 s+G(S)\log w$. Insert this and the
tester bound in \eqref{exchangemain}. Divide by $n_0$ and
let $N$ increase with the finite configuration fixed.

We get
\[
 s-a\le(q+1)(\Phi_S-a)+q(\kappa\delta+\rho)
      +(1+|B|)\epsilon\log |Z|
 \le (3+(1+|B|)\log|Z|)\epsilon .
\]
Thus $s\le a$ and \eqref{bestcon} proves the assertion.
In particular the only planar assumptions used in this step
beyond the ordinary tensor rules are the Euclidean metric,
joint convexity and \eqref{planardiag}.
\end{proof}

\proofstep{A minimum with a prescribed coefficient}
There is a way to make the choice of $\kappa$ before
the choice of the sets and caps. It gives a useful
restriction on the positions to be tested. For fixed
$0<\kappa\le1$ minimize
\[
                \Phi(K)+\kappa G(K)
\]
over the nonempty compact convex sets $K_b\subset R$,
using lower semicontinuity as in \eqref{philoss}.
Write $a_\kappa=\Phi(K)$ at this minimum.
Comparison with the full tuple and with the hulls of
the displaced lists gives
\begin{align}
 a\le a_\kappa&\le a+\kappa |B|c,\notag\\
 \Phi(\operatorname{conv} S(t))
 &\ge a_\kappa+\kappa\big(G(S)-G(S(t))\big).
 \label{penaltyphi}
\end{align}
Indeed $G(S)\le G(K)$.

Choose the exposed points and
balls for this $K$, and then $q\ge1$ with
$q\kappa\gamma_0\ge c\log|Z|$. The finite approximation
after \eqref{philoss} applies with $a_\kappa$ in place
of $a$. Its proof uses a minimizing extension for $K$,
and moving the tags a fraction $t$ now contributes at most
$n((1-t)a_\kappa+tC)$ besides their new tag contributions.
Thus we can include the exposed points and arrange
\[
              (q+1)(\Phi_S-a_\kappa)\le\epsilon .
\]
Use Lemma~\ref{tester} with $e_0=a_\kappa$ and
$\rho=\epsilon/q$. Its proof uses \eqref{shrinkineq}
only for the lower bound supplied by \eqref{penaltyphi}.

Since $H_i\ge n_0q\kappa\gamma_0$, the exchange applies.
Inserting the lower bounds on the left side of
\eqref{exchangemain} and cancelling the two common
contributions $V,G(S)\log w$ gives
\[
 \begin{aligned}
 s+q a_\kappa-\epsilon
 &\le (q+1)\Phi_S+(1+|B|)\epsilon\log|Z|
                  +\#\{\text{caps}\}\,c\log 2/n_0 .
 \end{aligned}
\]
Let $n_0$ tend to infinity, then $\epsilon$ to zero,
then $\kappa$ to zero.

This again gives $s\le a$.
In this argument the lower bound on copied tensors
was only needed at finite sets $S_b\subset R$. For
$c=0$ the same restriction suffices by the slice
argument of Section~\ref{conext}.

\additionalresult
\begin{lemma}[A common degree of contraction]\label{uniformcontractiondegree}
Fix $W$ and the external positions $y'$ as in
Input~\ref{contractinput}.
Let $\mathcal K$ be the family in
Input~\ref{liouinput}. For $j\ge1$ let $R_j$ consist of
the means of $j!$ external positions with repetitions.
Let $\mathcal A_j$ be the finite list of all nonzero
contractions allowed in Input~\ref{contractinput} at
power $j!$.

It is nonempty by taking a slice. Put
\[
 \begin{aligned}
 A_j(G)&=\max_{U\in\mathcal A_j}G(U;y')/j!,\\
 B_j(G)&=\min_{\varnothing\ne S_b\subset R_j}
     \left(G(\widehat W_S)-\sum_b g(S_b)\log|D|\right).
 \end{aligned}
\]
Here $\widehat W_S$ copies the entire internal index
at $b$ to $S_b$. For each $\eta>0$ there is $j_0$
such that
\begin{equation}\label{uniformcopy}
             B_j(G)<A_j(G)+\eta
        \qquad(j\ge j_0,\ G\in\mathcal K).
\end{equation}
\end{lemma}
\begin{proof}
Taking $j+1$ independent copies of each prescription on
consecutive blocks gives $A_{j+1}(G)\ge A_j(G)$, and
its limit is the supremum over all powers by divisibility.
The grids are nested and dense in the external convex
hull in the limit, by rounding convex coefficients.
Consequently $B_j$ decreases to the infimum for all
finite lists in this hull. To see this, approximate any
fixed list point by point and use \eqref{transportlegs}
and continuity of the support integral. Repeated
copies at one point are redundant.

If $\inf_j B_j(G)>-\infty$, use this infimum for $s$
in the preceding contraction argument. In either case
\[
 \inf_j B_j(G)\le\sup_j A_j(G).
\]
The sets $\{G:B_j(G)-A_j(G)<\eta\}$ are open, since
the maxima and minima are finite and continuous.
They increase to $\mathcal K$. Compactness gives
\eqref{uniformcopy}.
\end{proof}\endgroup

In the box of Lemma~\ref{boxcontract} put
$\eta=M\epsilon$ and fix such a $j$. For the entire
neighbourhood in Proposition~\ref{lioucong},
\[
 A_j(G)>B_j(G)-M\epsilon
       \ge M(G(T)-\epsilon)>M(f-2\epsilon).
\]
Write $r=|\mathcal A_j|$.
After fixing $r$ take a multiple $\nu$ of $j!$ so large that
\[
 r\le \nu+1,\qquad
 g(y')\log(l+1)\le\epsilon l\quad(l\ge\nu).
\]
In particular both $Mg(y')\log(n\nu+1)$ and
$ng(y')\log r$ are at most $\epsilon Mn\nu$ for every
integer $n\ge1$. The bound $\log r\le\nu$ alone is used
only to estimate the alphabet sizes.
Before rescaling the positions use the single integral tensor
\begin{equation}\label{allcontractions}
 X_0=\bigoplus_{U\in\mathcal A_j}U^{\otimes(\nu/j!)},
 \qquad
 G(X_0)\ge\nu A_j(G),\qquad
 \|X_0\|_\infty\le\exp(\nu M(h+\log R)).
\end{equation}
In the last bound $R$ is the integer in the box
construction. Projection gives the lower bound and
\eqref{gridabs} gives the upper bound, since the
summands occupy disjoint blocks. Every external
alphabet has grown by at most a factor $r$ over
that in power $\nu$.

Thus $\log r\le\nu$ gives the
same $N$ as in Proposition~\ref{lioucong}. In power
$n$ each of the $r^n$ blocks is an allowed contraction
of $W^{\otimes n\nu}$, so the additional error before
rescaling is at most $ng(y')\log r$.
The maximizing contraction may vary with $G$.
The tensor and the bound on its coefficients do not.
\section{A nearly extremal square and a uniform comparison}\label{rigidsq}
\sectionopening{In this section, we specialize the family in Input~\ref{liouinput} to
the full compact family of homogeneous Euclidean planar
valuations respecting $\preceq_{\rm a}$ constructed in
Section~\ref{flatplane}.}

For the comparison, put $o=(0,-3)$ and take
the four distinguished positions
\[
        A=o-8e_1,\quad B=o+8e_1,\quad Q=o+8e_2,\quad Q'=o-8e_2.
\]
Use a finite set $\Lambda$ of these points and points of the
closed unit disk. Call all distinct pairs except $AB,QQ'$
edges. For an admissible valuation $f$ on $\Lambda$ write
$D_f=d_f(A,B)+d_f(Q,Q')$. For $X\ne0$ restrict each
alphabet to the letters occurring in the support and write
$n(X)$ for the sum of the logarithms of their sizes.
Omit singleton legs, which can be moved freely by
\eqref{transportlegs}. In a direct sum pad the summands
by singletons only on the union of the indicated positions.
Thus $X$ itself uses at most $n(X)/\log 2$ positions.

\begin{lemma}[Comparison with a planar valuation]\label{nearflat}
Under the edge bounds $d_f(p,q)\le |p-q|$ one has $D_f\le32$.
For every $\tau>0$ there is $\gamma>0$ such that for every
admissible $f$ satisfying these edge bounds and $D_f\ge32-\gamma$
there exists $G\in\mathcal K$ satisfying
\[
       G(X)-f(X)\le\tau n(X)
\qquad\text{for every nonzero tensor on the disk positions of }\Lambda .
\]
\end{lemma}
\begin{proof}
Work in the geodesic extension. The squared diagonal bound
from \eqref{labelcat}, applied at the midpoint $m$ of $AB$,
gives
\[
 d_f(A,B)^2+d_f(Q,Q')^2\le4\cdot128 .
\]
Indeed use $d_f(Q,Q')^2\le 2(d_f(Q,m)^2+d_f(Q',m)^2)$.
This proves $D_f\le32$. Along any sequence tending to equality
both diagonal lengths tend to $16$ and
$d_f(Q,m),d_f(Q',m)\to8$ by the same midpoint bounds.

Parameterize $AB$ by arc length with midpoint at zero.
For $L(s)=d_f(\gamma_{AB}(s),Q)$ we have
$L(s)^2\le128-d_f(A,B)^2/4+s^2$ by \eqref{labelcat}.
Choose differentiability points $s_0\to0$. Then
$L(s_0)\to8$ and $L'(s_0)\to0$. Indeed for any fixed small
$h>0$ the limiting upper bound on the absolute values of
the derivatives by the two secants to $\pm h$ is
$(\sqrt{64+h^2}-8)/h$. Let $h\downarrow0$.

At each sufficiently late member of the sequence use the
rescaling of Section~\ref{flatplane} based at
$x=\gamma_{AB}(s_0)$ with $z=Q$. Now the entire half-plane
$s\in\R$, $t\ge0$ is available since differentiability gives
the same expansion for both signs of $s$. Indeed
\[
 L(s_0+a)^2-a^2\ge l^2-2\lambda a,\qquad l=L(s_0).
\]
Equality at $a=0$ and the two one-sided difference quotients
give $2lL'(s_0)=-2\lambda$. Thus $l\to8$, $\lambda\to0$,
and $l^2-\lambda^2>0$ eventually. In Euclidean coordinates
the isometry is given by
\[
 (s,t)\longmapsto(s+\lambda t,\sqrt{l^2-\lambda^2}\,t),
 \qquad l=L(s_0),\qquad\lambda=-lL'(s_0).
\]
For any old point $p$ let $p^*$ denote the rescaled limit of
$[x,p]_\xi$ with scale $1/\xi$.

The tensor valuation $V$
in this limit satisfies
\[
 V(X;(p_v^*)_v)\le f(X;(p_v)_v),\qquad
 d(p^*,q^*)\le d_f(p,q)
\]
by \eqref{jointconv} with common initial position $x$.
The three points $A^*,B^*,Q^*$ belong to the half-plane
and have coordinates tending to $A-o,B-o,Q-o$ respectively.
The first two coordinates on the horizontal line are the
signed distances from $x$, and $Q^*$ is the image of $(0,1)$.

For every disk point $p$ take barycentric coordinates
$\alpha_i$ of $p-o$ in the triangle of $P_i-o$, where
$(P_1,P_2,P_3)=(A,B,Q)$. These are nonnegative since
$0\le p_2+3\le8-|p_1|$. Write $Y_i$ for the coordinates
of $P_i^*$ and $\bar Y=\sum_i\alpha_iY_i$. Twice applying
\eqref{labelcat} inside the isometric triangle gives
\[
 d(p^*,\bar Y)^2
 \le \sum_i\alpha_i d(p^*,P_i^*)^2
                  -\sum_{i<j}\alpha_i\alpha_j |Y_i-Y_j|^2
 \le \sum_i\alpha_i|p-P_i|^2
                  -\sum_{i<j}\alpha_i\alpha_j |Y_i-Y_j|^2=o(1).
\]

Put $b=\alpha_1+\alpha_2$. If $b>0$ put
$Y_{12}=(\alpha_1Y_1+\alpha_2Y_2)/b$. Applying
\eqref{labelcat} first at $\bar Y=bY_{12}+\alpha_3Y_3$
and then at $Y_{12}$ subtracts
\[
 b\alpha_3|Y_{12}-Y_3|^2+
 \frac{\alpha_1\alpha_2}{b}|Y_1-Y_2|^2
 =\sum_{i<j}\alpha_i\alpha_j|Y_i-Y_j|^2 .
\]
Only distances within the triangle have been evaluated
in Euclidean coordinates. For $b=0$ the assertion is immediate.

The last equality is uniform in $p$ by the Euclidean variance
identity. Hence $d(p^*,p-o)=o(1)$ uniformly.
For the homogeneous limit of Section~\ref{flatplane} put $c_*=-o$ and use
\[
 G(X;p)=\lim_{h\downarrow0} h^{-1}V(X;c_*+hp).
\]
Every fixed family of positions is in the half-plane for
all sufficiently small $h$. For disk positions this holds even
at $h=1$, so convexity and the common initial position give
$G(X;p)\le V(X;p-o)$. Each comparison on a fixed finite
family passes to this same limit. Thus $G$ lies in the full
family of Corollary~\ref{compactplanes}.
Moving each position back to $p_v^*$
contributes $o(1)n(X)$ by \eqref{transportlegs}. This proves the
claim by contradiction along any sequence of violations.
The rescaling was performed for each individual valuation.
Taking a limit of the original valuations alone would give
bounds only for each fixed tensor separately.
\end{proof}
\proofstep{An explicit tolerance}
One can use $\gamma=\min(10^{-2},(\tau/20)^4)$ in
Lemma~\ref{nearflat}. Indeed put $a=d_f(A,B)/2$,
$b=d_f(Q,Q')/2$, $r=\sqrt{128-a^2}$.

Then
\[
 \begin{aligned}
 a^2+b^2&\le128,\qquad a+b\ge16-\gamma/2,\\
 (a-8)^2+(b-8)^2&\le8\gamma,\qquad
 0\le r^2-b^2\le128-(a+b)^2/2\le8\gamma .
 \end{aligned}
\]
In particular $7<a,b\le r+1$, $7<r<9$ and $r-b\le\gamma$.
Both distances from the midpoint to $Q,Q'$ are at most $r$,
so $2b-r\le L(0)\le r$. By \eqref{labelcat} the function
$J(s)=L(s)^2-s^2$ is convex on $[-a,a]$ with $J\le r^2$.
Choose any differentiability point $|s_0|<\gamma$ of $L$.
Lipschitz continuity gives $r-3\gamma\le l=L(s_0)\le r+\gamma$,
whence
\[
 0\le r^2-J(s_0)\le55\gamma,\qquad
 |J'(s_0)|\le\frac{55\gamma}{a-\gamma}<10\gamma .
\]

The second inequality follows from the two secants to the
endpoints. Thus $|\lambda|=|s_0+J'(s_0)/2|\le6\gamma$,
and the rescaling is nondegenerate. The three vertices
$Y_i$ above differ from $P_i-o$ by at most $5\sqrt\gamma$.
For the horizontal vertices use $|a-8|+|s_0|$. For the
third use
\[
 |l-8|+|\lambda|+\frac{\lambda^2}{l}
 \le \sqrt{8\gamma}+10\gamma+36\gamma^2/7 .
\]
Consequently the squared side lengths change by at most
$10\sqrt\gamma(32+10\sqrt\gamma)\le330\sqrt\gamma$.

Since $\sum_{i<j}\alpha_i\alpha_j\le1/2$, the variance
bound above gives
\[
 d(p^*,p-o)\le\sqrt{165}\,\gamma^{1/4}
                       +5\sqrt\gamma\le20\gamma^{1/4}.
\]
The same rescaling and the same homogeneous valuation
therefore work for every disk tensor with valuation error at
most $\tau n(X)$. In particular no bound on its entries
or on the number of mesh points enters this choice.

\begin{lemma}[Tolerance with the center included]\label{centersquare}
If the disk positions include its center, one may take
\[
       \gamma=\min\{10^{-2},(\tau/12)^2\}
\]
in Lemma~\ref{nearflat}.
\end{lemma}
\begin{proof}
The path from $Q$ to $Q'$ through the disk center gives
\[
 2b\le 5+11=16,\qquad a\ge16-\gamma/2-b\ge8-\gamma/2 .
\]
In particular
\[
 256-|Y_1-Y_2|^2=256-4a^2\le32\gamma .
\]
For the other two sides retain the signed first derivative
in the tangent coordinates. Put $s=s_0$, so
\[
 Y_1=(-a-s,0),\quad Y_2=(a-s,0),\quad
 Y_3=(\lambda,\sqrt{l^2-\lambda^2}),\quad
             2\lambda=-2s-J'(s).
\]

Since $l^2=J(s)+s^2$,
\begin{align*}
 |Y_1-Y_3|^2&=a^2+J(s)-(a+s)J'(s),\\
 |Y_2-Y_3|^2&=a^2+J(s)+(a-s)J'(s).
\end{align*}
Both squared lengths are at least
$128-(55+9\cdot10)\gamma$ by the preceding estimates.
The variance inequality only needs these one-sided bounds.
Indeed with the same barycentric coordinates it gives
\[
 d(p^*,\bar Y)^2
 \le\big(32\alpha_1\alpha_2+
             145\alpha_3(1-\alpha_3)\big)\gamma
 \le\tfrac{177}4\gamma .
\]
Using $|\bar Y-(p-o)|\le5\sqrt\gamma$ yields
$d(p^*,p-o)\le12\sqrt\gamma$. The conclusion follows
by \eqref{transportlegs} and the same homogeneous limit.
\end{proof}

\subsection{A finite test for comparison}\label{lioucert}
\sectionopening{In this subsection, we combine Lemmas~\ref{nearflat} and~\ref{centersquare} to reduce the valuation comparison to the finite inequality \eqref{squarecert}.}

Write $P_w$ for the tensor of two independent equalities
of size $w$ along $AB$ and $QQ'$. Its value is
$D_f\log w$. Suppose the tests $L_0$, tolerance $\delta$
and lower bound $v$ on $X$ are as in Input~\ref{liouinput}.
Discard zero tests and add the scalar one.
For any $\eta>0$ choose a finite $\tau$-net in the disk
including the center, and take $\Lambda$ to be its union
with the four corners.

Use $\gamma$ from Lemma~\ref{centersquare}.
Round disk positions to net points within $\tau$, denoting
the rounded, grouped tensor by a bar. Take
$4\tau n(l)\le\delta$ for all tests, $2\tau\le\eta/2$.
Clear denominators on the remaining tests. Here and below alphabet sizes may be
reduced to active letters before grouping.

We prove that for some fixed integer $k\ge1$ and constant $B_0$
depending only on the tests and tolerances, there is an integral
nonzero $b$ on $\Lambda$ and $w\ge2$ with
\begin{align}
 P_w&\preceq_{\rm a}\bar X^k b,\qquad
 F(b)\le32\log w-k(v-\eta N),\label{squarecert}\\
 \max\{kN,n(b),\log\|b\|_\infty,\log w\}&\le B_0N .
 \label{certsize}
\end{align}
Let $f$ be any admissible
valuation on $\Lambda$ normalized by
$\max_{\rm edges}d_f(p,q)/|p-q|=1$. Then at least one holds:
\begin{enumerate}
\item $D_f\le32-\gamma$,
\item $f(\bar l)\ge F(\bar l)+\delta/4$ for some test,
\item $f(\bar X)\ge u=\max(0,v-2\tau N)$.
\end{enumerate}
Indeed if the first two fail, Lemma~\ref{nearflat} and
rounding give $G(l)\le F(l)+\delta/4+3\tau n(l)$, hence
$v\le G(X)\le f(\bar X)+2\tau N$. Also $v\le F(X)\le N$
by moving all positions to zero.

For the moment fix $k$. Choose
$a=\lceil4kN/\delta\rceil$ and an integer $w\ge2$ with
$\log w=O(kN)$ large enough that
\[
 \gamma\log w\ge kN,\qquad
 \Gamma=32\log w-ku\ge a\max_l F(\bar l).
\]
For every test and every edge $e=pq$ take the tensor
\[
 B_{l,e}=\bar l^a D_e\left(
   \left\lceil\exp((\Gamma-aF(\bar l))/|p-q|)\right\rceil
                      \right).
\]
Set $b=\bigoplus_{l,e}B_{l,e}$, padding unused positions by
singletons. Its alphabet logarithms and coefficient logarithm
are $O(kN)$ since the net is fixed.

By the sum rule and the
rounding of the diagonal size,
$F(b)\le\Gamma+C_0$ with $C_0$ independent of $k,N,X$.
At a maximizing edge for $f$, projection gives
\[
             f(b)\ge\Gamma+a(f(\bar l)-F(\bar l))
\]
for each test. The scalar test gives $f(b)\ge\Gamma$.
In each of the three cases above we conclude
$k f(\bar X)+f(b)\ge D_f\log w$. All valuations with
nonzero maximum edge ratio reduce to this normalization
by scaling.

If all edge distances vanish the connected
graph gives $D_f=0$. Apply Input~\ref{tensordual}, proved in
Section~\ref{duality}. Finally fix $k$ with $C_0\le k\eta/2$
to obtain \eqref{squarecert} and \eqref{certsize}.

\subsection{Keeping the original disk positions}\label{originaldisk}
\sectionopening{In this subsection, we use the bound for moving tensor factors in \eqref{transportlegs}~(\S\ref{segments}) to obtain \eqref{squarecert} at the original points of the disk.}

There is also a way to make \eqref{squarecert} uniform
without rounding any disk points. The estimate below
keeps track of the dependence on both tolerances.
For a tensor $Y$ with disk positions write $n_p(Y)$ for
the sum of the logarithms of the active alphabet sizes
at the point $p$. Thus $\sum_p n_p(Y)=n(Y)$. In this
subsection $p$ denotes a point of the disk.

\begin{proposition}[Comparison at the original positions]\label{squarecost}
For the fixed finite tests $L_0$, with $0<\eta,\delta\le1$,
we may take $\bar X$ to be $X$ grouped by its exact positions
in \eqref{squarecert}. The bounds \eqref{certsize} hold with
\[
 k\ll_{L_0}1/\eta,\qquad
 B_0/k\ll_{L_0} (\eta^{-1}+\delta^{-1})^2 .
\]
The set of positions may depend on $X$.
\end{proposition}
\begin{proof}
Write $\mathcal L^+$ for the list of integral representatives
of the nonzero tests together with the unit. All maxima over
$l$ in this proof are over $\mathcal L^+$.

Take the four corners, the disk center
$O$, and every active disk position of $X$ and of the tests.
Use as reference edges
\[
 \mathcal E=\{AQ,AQ',BQ,BQ',OQ,OQ'\}.
\]
For any admissible $f$ with positive maximum ratio on
these edges, scale to
$\max_{e\in\mathcal E}d_f(e)/|e|=1$, with $|e|$ the
Euclidean length. If all six distances vanish then
$D_f=0$ and the desired comparison is automatic.
The normalized case gives $D_f\le32$ by the midpoint
inequality. Define
\[
 \epsilon_p=\max_{P\in\{A,B,Q\}}
       \left(\frac{d_f(p,P)}{|p-P|}-1\right)_+,\quad
 \tau=\frac12\min\left(\eta,\frac{\delta}{1+\max_l n(l)}\right),
 \qquad \gamma=(\tau/24)^2 .
\]

If $D_f\ge32-\gamma$, one $G$ in the full family satisfies
for every nonzero disk tensor on these positions
\begin{equation}\label{weightedcorners}
 G(Y)\le f(Y)+\tau n(Y)+
             \frac{110}{\tau}\sum_p n_p(Y)\epsilon_p .
\end{equation}
Indeed the construction of the tangent half-plane in
Lemma~\ref{nearflat} uses only the four sides, and the
lower bound for $a$ in Lemma~\ref{centersquare} uses
the last two reference edges.

For the variance estimate
at $p$, replace $|p-P_i|$ by
$(1+\epsilon_p)|p-P_i|$. Since $|p-P_i|\le10$,
\begin{align*}
 d(p^*,p-o)
 &\le 5\sqrt\gamma+
   \sqrt{177\gamma/4+100(2\epsilon_p+\epsilon_p^2)}\\
 &\le12\sqrt\gamma+10\sqrt{2\epsilon_p}+10\epsilon_p
 \le \tau+110\epsilon_p/\tau .
\end{align*}
Here $10\sqrt{2u}\le\tau/2+100u/\tau$.
As before take the homogeneous limit at $-o$ and
use \eqref{transportlegs}. This proves \eqref{weightedcorners}.

For $z\ge0$ put $D_e[z]=D_e(\lceil\exp(z/|e|)\rceil)$.
Choose an integer $k\ge1$ to be fixed below and set
\[
 a=\lceil 2kN/\delta\rceil,\qquad
 L_p=\frac{110}{\tau}\left(k n_p(X)+a\sum_l n_p(l)\right),
 \qquad L=\sum_p L_p.
\]
For $L_p>0$ define
\[
 U_p=\bigoplus_{e\in\mathcal E\cup\{pA,pB,pQ\}} D_e[L_p].
\]
Form the direct sum on just the incident positions, then
adjoin singleton legs elsewhere. This order keeps
$n(U_p)=O(1+L_p)$ since there are at most six positions,
nine sectors and $4\le |e|\le16$. Projection to one
sector and the sum bound give
\[
       f(U_p)\ge L_p(1+\epsilon_p),\qquad
       F(U_p)\le L_p+O(1).
\]
The last constant is absolute since moving all positions
to $O$ bounds the value of one binary diagonal on at
most six positions. Thus a large distance at a position
appearing in only one small alphabet contributes in
proportion to that alphabet's logarithmic size.

Put $u=(v-\tau N)_+$, so $0\le u\le N$ by $F(X)\le N$.
Choose the least integer $w\ge2$ satisfying
\[
 \gamma\log w\ge kN,\qquad
 \Gamma_*=32\log w-ku-L\ge a\max_l F(l).
\]
For the remaining factor use only the reference edges
and the positions of the tests, writing
\[
 U_*=\bigoplus_{l\in\mathcal L^+,\ e\in\mathcal E}
          \bar l^{\,a}D_e[\Gamma_*-aF(l)],\qquad
 b=U_*\bigotimes_{p:L_p>0}U_p .
\]
Here $l$ runs over the enlarged test list and $\bar l$
means grouping by actual positions. Again pad by singletons
after forming the direct sum.

We get
\begin{align*}
 f(b)&\ge32\log w-ku+\sum_p L_p\epsilon_p+
                          a\max_l(f(l)-F(l)),\\
 F(b)&\le32\log w-ku+O_{L_0}(N).
\end{align*}
Indeed there are at most $(N+\sum_l n(l))/\log2$
positive $L_p$, and the number of sectors and positions
in $U_*$ is bounded in terms of $L_0$. The maximum
in the first line is nonnegative by the unit test.

We verify $k f(X)+f(b)\ge D_f\log w$. For
$D_f\le32-\gamma$ use $\gamma\log w\ge kN$. Otherwise
take $G$ from \eqref{weightedcorners}. If some
$G(l)>F(l)+\delta$, then
\[
 a(f(l)-F(l))+\sum_p L_p\epsilon_p
 \ge a(\delta-\tau n(l))\ge kN .
\]
If all tests pass, $G(X)\ge v$, so
$k f(X)+\sum_p L_p\epsilon_p\ge ku$ by
\eqref{weightedcorners} and nonnegativity. This proves
the comparison in all cases. Apply Section~\ref{duality}
to this finite set of positions.

Fix $k=O_{L_0}(1/\eta)$ large enough that the error
in $F(b)$ is at most $k\eta N/2$. Since $\tau\le\eta/2$,
this gives \eqref{squarecert}. Finally
\[
 a\ll kN/\delta,\qquad
 L\ll_{L_0} kN/(\tau\delta),\qquad
 \log w\ll_{L_0} kN/\tau^2 .
\]
The alphabet logarithms in $U_*$ total
$O_{L_0}(1+a+\log w)$ and its largest coefficient
has logarithm $O_{L_0}(a)$. All $U_p$ have entries
zero or one. Summing the alphabet bounds proves
\eqref{certsize} with the stated dependence.
\end{proof}

\subsection{Substituting the modular approximants}
\sectionopening{In this subsection, we combine the congruences in \eqref{lioumod}~(\S\ref{liou}) by the Chinese remainder theorem and deduce Input~\ref{liouinput} from the estimate for two equalities.}

We need the following estimate.
\begin{arithinput}[Two equalities modulo integers]\label{modsquare}
Let $F$ be a translation invariant, positively homogeneous
planar valuation with Euclidean pair distances, admissible
for $\preceq_{\rm a}$. Write $P_R$ for the two equalities
on $AB$ and $QQ'$ at the positions of Section~\ref{rigidsq}.

For fixed $K>0$, as $R\to\infty$, every rational four-leg
tensor $D$ with
\[
 \|D\|_\infty\le R^K,\qquad
 \max_x\|\tfrac12 P_R(x)-D(x)\|_{\R/\Z}\le R^{-6}
\]
has $F(D)\ge(32-o(1))\log R$ at the four distinguished
positions.
\end{arithinput}
Equivalently it suffices to prove a lower bound
$(4-o(1))\log R$ at the four unit axis points. The map
$z\mapsto o+8z$ takes $-e_1,e_1,e_2,-e_2$ to $A,B,Q,Q'$
in that order. It preserves opposite pairs and multiplies
the valuation by eight by translation invariance and homogeneity.

\begin{proof}[Deduction of Input~\ref{liouinput} for the full family]
In \eqref{squarecert} take $\eta=\alpha/3$ and impose
$\tau\le\alpha/3$ in addition to the rounding conditions.
After increasing $B_0$ to at least one, put $C=10B_0+2$.
First reduce the alphabets of $X$ to active letters and
restrict every $Y_p$ to the corresponding words. In
\eqref{lioumod} set $M=\prod_p p^{b_p}$. For each real
$\theta$ choose $h\in\Z$ with $|\theta-h/M|\le1/M$.
By the Chinese remainder theorem write
\[
 h/M\equiv\sum_p h_p/p^{b_p}\pmod{\Z},
 \qquad 0\le h_p<p^{b_p}.
\]

Explicitly, take $h_p(M/p^{b_p})\equiv h\pmod{p^{b_p}}$
for $b_p>0$ and $h_p=0$ otherwise. By \eqref{lioumod},
$(h/M)X^n-D_\theta$ is integral, where
$D_\theta=\sum_p(h_p/p^{b_p})Y_p$. Hence
\[
 \|\theta X^n-D_\theta\|_{\R/\Z,\infty}\le\e^{-CNn},\quad
 \|D_\theta\|_\infty\le |P|\e^{Hn},\quad
 F(D_\theta)\le n\max(0,s)+O(1).
\]
The notation in the first bound means taking distance to
integers separately at every entry. All bounds are uniform
in $\theta$. Rounding the positions adds at most $\tau nN$
to the last bound. Grouping acts by reindexing and preserves
the approximation. Append fewer than $k$ copies of $\bar X$
to reach exponent $km$ with $m=\lceil n/k\rceil$.

Writing $\widetilde D_\theta$ for the grouped approximant
with the same copies appended, we have
\[
 \theta\bar X^{km}=\widetilde D_\theta+J_\theta+E_\theta,
 \qquad J_\theta\ \text{integral},\qquad
 \|E_\theta\|_\infty\le C_X\e^{-CNn},
 \quad C_X=\max(1,\|X\|_\infty)^{k-1}.
\]
The appended tensor is integral and contributes a bounded amount
in value. Thus for arbitrarily large $m$
we can approximate every multiple of $(\bar X^k)^m$ modulo
integers with error $\le\e^{-(10B_0+1)Nm}$, coefficient bound
$\exp(O(m))$ and value at most
\[
              km(\max(0,s)+\tau N)+O(1).
\]

For clarity, let $\mathcal N$ be the unbounded set of good
exponents in \eqref{lioumod}. For each $n\in\mathcal N$
fix the simultaneous congruences before choosing any scalar.
The Chinese remainder calculation for that $n$ works for
every $\theta$, with the same bounds, since
\[
 \frac hM X^n-D_\theta
 =\left(\frac hM-\sum_p\frac{h_p}{p^{b_p}}\right)X^n
   +\sum_p h_p\frac{X^n-Y_p}{p^{b_p}} .
\]
The first coefficient is integral and every quotient on the
right is integral. The set
$\{\lceil n/k\rceil:n\in\mathcal N\}$ is unbounded.
For each fixed precision and count exponent the definition of
$\preceq_{\rm a}$ applies to every sufficiently large member of
this set.

Fix $0<\xi<1/2$. Apply \eqref{squarecert} to approximate
$\tfrac12 P_w^m$ with at most $\exp(\xi m)$ signed
contractions of $(\bar X^k b)^m$, with error at most
$\exp(-(7B_0N+1)m)$. In each summand substitute the preceding
approximation for the required multiple of $(\bar X^k)^m$,
then tensor with the integral $b^m$ and apply the signed
matrices. In particular the dyadic scalar in each summand
is included in $\theta$ before making this substitution.
The signed matrices send $J_\theta\otimes b^m$ to an integral
tensor. The amplification is at most $\exp(3B_0Nm)$
by \eqref{certsize}, counting both sets of columns and
the entries of $b^m$.

Indeed for the signed contraction $A_i$ in the $i$th term put
$\theta_i=2^{-h_i}$. Linearity gives
\[
 \theta_i A_i\big((\bar X^k b)^m\big)
 =A_i(\widetilde D_{\theta_i}\otimes b^m)
  +A_i(J_{\theta_i}\otimes b^m)
  +A_i(E_{\theta_i}\otimes b^m).
\]
The middle term is integral. Each output entry is a sum
over at most $\exp(m(kN+n(b)))$ input indices, and
$\|b^m\|_\infty\le\exp(B_0Nm)$.

For $C=10B_0+2$ we have $n\ge m$. For the alternative
$C=12B_0/k$ below we have
\[
 Cn-(10B_0+1)m\ge(2B_0-1)m-12B_0
\]
since $0\le km-n<k$. In both cases $N(Cn-(10B_0+1)m)\ge\log C_X$ eventually.
Consequently
\[
 C_X\e^{\xi m+3B_0Nm-CNn}
 \le \e^{-(7B_0N+N-\xi)m}
 \le \e^{-(7B_0N+1-\xi)m}.
\]
Thus along the unbounded
sequence of good powers, the total error is at most
\[
 \e^{-(7B_0N+1)m}+C_X\e^{\xi m+3B_0Nm-CNn}
 \le 2\e^{-(7B_0N+1-\xi)m}\le w^{-6m}
\]
for all sufficiently large $m$.
The approximating sum has maximum
absolute entry at most
\[
 C_X |P|\exp\big((k\max(H,0)+3B_0N+1/2)m\big).
\]
This is at most $(w^m)^K$ for some fixed $K$ independent
of $m,\xi$, since $w\ge2$.
Discard the singleton output legs and group the equality words
into letters of size $w^m$. At a diagonal entry the target
is $1/2$ modulo one, so the approximating sum is nonzero.
Put $h_F(\Lambda)=F(D_\Lambda(2))/\log 2$.
By the binary sum inequality applied to tensor powers,
as in the proof of \eqref{sectormax}, the value of the sum
is at most
\[
 km(\max(0,s)+\tau N)+mF(b)+h_F(\Lambda)\xi m+O(1).
\]
For the fixed coefficient exponent $K$ apply
Input~\ref{modsquare} with $R=w^m$. Divide by $m$ and let
$m\to\infty$ along the preceding sequence. Thus
\[
 32\log w\le k(\max(0,s)+\tau N)+F(b)+h_F(\Lambda)\xi .
\]
Now let $\xi\downarrow0$.
By \eqref{squarecert} this gives
$v\le\max(0,s)+(\tau+\eta)N$.
\end{proof}

With Proposition~\ref{squarecost} we obtain the stronger
choice in Input~\ref{liouinput}
\begin{equation}\label{liouconstant}
 C\ll_{L_0}(1+\alpha^{-1}+\delta^{-1})^2 .
\end{equation}
Indeed decrease $\delta$ to at most one and use
$\eta=\min(1,\alpha)$. Take $B_0\ge k$ and $C=12B_0/k$.
Since $m=\lceil n/k\rceil$, for sufficiently large $n$
we have $Cn\ge(10B_0+1)m$. Thus the same modular
substitution applies, with no rounding error $\tau N$.
Although the position set can now vary with $X$, it is
fixed before the limits in $m$ and $\xi$. The final
inequality is $v\le\max(0,s)+\eta N$.

\begin{corollary}[One disk test]\label{singleliou}
For a single nonzero integral disk test $Z$ with
$n(Z)+\log\|Z\|_\infty\le R$, $R\ge1$, and the condition
$G(Z)\le F(Z)+R\delta$ with $0<\delta\le1$,
Input~\ref{liouinput} holds with
\[
                  C\ll(1+\alpha^{-1}+\delta^{-1})^2
\]
and an absolute implied constant.
\end{corollary}
\begin{proof}
Keep the exact positions in Proposition~\ref{squarecost}. Take
\[
 \eta=\min(1,\alpha),\qquad \tau=\min(\eta,\delta)/2,\qquad \gamma=(\tau/24)^2.
\]

Choose $k\ge R$ and replace the
test multiplicity by
\[
       a=\left\lceil\frac{2kN}{R\delta}\right\rceil ,
       \qquad aR\le 3kN/\delta .
\]
Use the same $L_p$ with tests $Z,\mathbf1$. A failed test
now gives, by \eqref{weightedcorners},
\[
 a(f(Z)-F(Z))+\sum_p L_p\epsilon_p
    \ge a(R\delta-\tau n(Z))\ge kN .
\]
For a passing test the comparison on $X$ is unchanged. Since
$aF(Z)\le aR$, the two requirements on $w$ and the formula
for $L$ give
\[
     L\ll kN/(\tau\delta),\qquad \log w\ll kN/\tau^2.
\]

We detail the dependence on the test size in $U_*$. There
are at most twelve sectors. Outside the four corners and
the center the sum of logarithms of their direct sum
alphabets is at most
$a n(Z)+(\log 12)n(Z)/\log2$. Indeed each active position
contributes at most $\log 12$ more than its largest sector.

At the five remaining positions add $O(1+\log w)$
for the reference diagonals, and count the contributions
of the test alphabets only once in $a n(Z)$.
The maximum coefficient contributes at most $a\log\|Z\|_\infty$
in logarithmic units. The loss in the upper bound for
$F(U_*)$ is $O(1+R)$ by moving the positions of its binary
diagonal to the origin in \eqref{transportlegs}.
There are $O(N+R)$ factors $U_p$, each contributing
$O(1)$ excess to the value and $O(1+L_p)$ to the
alphabet bound.

Thus the total excess in $F(b)$ is $O(N+R)$, with
absolute constants. Fix $k=\lceil C_1 R/\eta\rceil$
for an absolute $C_1$ large enough to absorb this in
$k\eta N/2$. Then \eqref{squarecert} and \eqref{certsize}
hold with $B_0/k\ll\tau^{-2}$. Use $C=12B_0/k$ as in
\eqref{liouconstant}. Here $k$ can grow with $R$ because
the exponent in \eqref{lioumod} tends to infinity after
the test is fixed.
\end{proof}

\begin{theorem}[A uniform constant for arbitrary disk tests]\label{alltestliou}
Let $F\in\mathcal K$, $0<\delta\le1$, $\alpha>0$.
For any collection $\mathcal L$ of nonzero integral disk
tensors give each test $Z$ a real number
\[
 R_Z\ge\max(1,n(Z)+\log\|Z\|_\infty).
\]
Use in Input~\ref{liouinput} the set
\[
 \mathcal K_0=\{G\in\mathcal K:
        G(Z)\le F(Z)+\delta R_Z\quad(Z\in\mathcal L)\}.
\]
Then the implication of that input holds with
\[
             C=240000/\min(1,\alpha,\delta)^2 .
\]

The collection may be infinite and may be chosen after $X$.
\end{theorem}
\begin{proof}
Fix $X$ and $v'<v$. By the hypothesis on $\mathcal K_0$,
\[
 \{G\in\mathcal K:G(X)\le v'\}\subseteq
 \bigcup_{Z\in\mathcal L}
 \{G\in\mathcal K:G(Z)>F(Z)+\delta R_Z\}.
\]
The set on the left is compact and the sets on the right are open.
Keep a finite subcover, adjoining the unit if needed,
and denote the resulting tests by $Z_i$, $1\le i\le J$.
Put $R=\max_i R_{Z_i}$, with size one for an added unit.
Choose
\[
 \eta=\min(1,\alpha),\quad \tau=\min(\eta,\delta)/2,\quad
 k=\left\lceil4096(1+R+\log J)/\eta\right\rceil,\quad
 w=\left\lceil\exp(576 kN/\tau^2)\right\rceil .
\]

For each $i$ use the construction of
Corollary~\ref{singleliou} with test $Z_i$, its own size
$R_{Z_i}$ and the same $k,w,u=(v'-\tau N)_+$.
Write $b_i$ for the resulting tensor. Indeed,
with the notation of Proposition~\ref{squarecost},
\[
 a_i R_{Z_i}\le3kN/\delta,\qquad
 L^{(i)}=\sum_p L_p^{(i)}
 \le110kN(1+3/\delta)/\tau\le220kN/\tau^2 .
\]
Hence $\gamma\log w\ge kN$ for $\gamma=(\tau/24)^2$,
and $\Gamma_*^{(i)}=32\log w-ku-L^{(i)}
\ge a_i F(Z_i)$ since $u\le N$.

Take $b=\bigoplus_i b_i$ on the union of all positions,
padding with singleton legs. For a valuation $f$
normalized on the six reference edges, we claim
\[
             kf(X)+f(b)\ge D_f\log w .
\]
For $D_f\le32-\gamma$ any sector suffices. Otherwise
construct $G$ by \eqref{weightedcorners} on the
\emph{union} of the positions. If $G(X)\le v'$, projection
onto a sector with a failed test gives the inequality
by the calculation in Corollary~\ref{singleliou}.
If $G(X)>v'$, every sector suffices by the estimate
for $X$ alone. The case of vanishing reference
distances is immediate. Thus $P_w\preceq_{\rm a}X^k b$.

Every disk point lies in the triangle $ABQ$ since
$y\ge-3$ and $|x|+y\le\sqrt2<5$ there. Adjoin all four
corners to the diagonal by copying its index. This can only
increase its value, by contraction with the all-ones forms.
Joint convexity in each disk position bounds the enlarged
value by the maximum obtained by moving those positions to
vertices of $ABQ$. Repeated copies at a vertex can be grouped
and identified with one diagonal index by opposite restrictions.
Thus the diagonal value per logarithm on any nonempty subset
is at most $4\cdot8=32$, by moving the four corners to $o$
in \eqref{transportlegs}. We use the weaker bound $35$.
Each of $U_*$ and the $U_p$ in one sector contributes at
most its prescribed value plus
$16\log 2+35\log 12<100$, by \eqref{sectormax}.
There are at most $(N+R)/\log2$ positive weights
$L_p^{(i)}$. Consequently
\begin{align*}
 F(b)&\le32\log w-ku+
 100\big(1+(N+R)/\log2\big)+35\log J\\
 &\le32\log w-k(v'-\eta N).
\end{align*}

For the substitution we need only the entry sum
$\|b\|_1=\sum_x|b(x)|$. Indeed the error of size
$\epsilon$ in each entry of a multiple of $X^{km}$
modulo integers, after tensoring with $b^m$ and
applying any signed matrices, is at most
\[
             \epsilon\,\exp(kNm)\|b\|_1^m .
\]
This follows coordinate by coordinate since the matrices are integral
and every entry of their tensor product has modulus at most
one. Large unused parts of the product alphabet contribute nothing.
Within sector $i$,
\begin{align*}
 \log\|U_p\|_1&\le\log18+L_p^{(i)}/4,\\
 \log\|U_*\|_1&\le\log24+a_i R_{Z_i}+\Gamma_*^{(i)}/5 .
\end{align*}

Here $|e|\ge4$ for all the edges used and $|e|\ge5$
on the reference edges. Also $\log\|Z_i\|_1\le R_{Z_i}$.
Taking products within sectors and a sum between them,
\[
 \begin{aligned}
 \log\|b\|_1
 &\le\log(24J)+(N+R)\log18/\log2\\
 &\quad+3kN/\delta+55kN/\tau^2+(32/5)\log w
 \le B_0 N,\qquad B_0=5000k/\tau^2 .
 \end{aligned}
\]
For the last inequality put $A_0=kN/\tau^2$. Then
$\log w\le576A_0+\log2$, $3kN/\delta\le3A_0$, and
\[
 \log(24J)+(N+R)\log18/\log2+(32/5)\log2\le A_0
\]
by the choice of $k$ and $N\ge1$.
In particular $\log w\le B_0N$. With $C=12 B_0/k$
and $m=\lceil n/k\rceil$, the modular substitution
used for \eqref{liouconstant} now applies with
amplification at most $\exp(2 B_0Nm)$. More explicitly,
$Cn-(10 B_0+1)m\ge(2B_0-1)m-12B_0\to+\infty$,
absorbing the fixed factor from the appended copies of $X$.
After at most $\exp(\xi m)$ substitutions,
$0<\xi<1/2$, the total error including that of the
signed comparison is at most $(w^m)^{-6}$ for large
$m$. The same summation with the absolute entries of the approximants
instead of their errors gives the coefficient bound
\[
 C_X |P|\exp\!\left((k\max(H,0)+2B_0N+1/2)m\right).
\]
In particular the coefficient exponent relative to $w^m$
is bounded for this fixed cover, uniformly in $0<\xi<1/2$.
Input~\ref{modsquare} gives, on sending $\xi$ to zero,
\[
        32\log w\le k\max(0,s)+F(b).
\]
Thus $v'\le\max(0,s)+\eta N$. Let $v'\uparrow v$.
The required $C$ is independent of the subcover.
\end{proof}

\section{The square grid for two equalities}\label{sqgeom}
\sectionopening{In this section, we prove Input~\ref{modsquare} in the unit axis normalization.}

Write $R$ for the alphabet size, $u=\log R$, and let $E$
be the tensor of equalities between opposite unit axis points.
The auxiliary square has sides parallel to the coordinate axes.
Use the grid $[-2,2]^2\cap m^{-1}\Z^2$.
Let $f$ be a valuation on this finite mesh whose distances
are at most Euclidean for all pairs except possibly the two
corner diagonals. Denote the sum of the latter lengths by
$d_*$, so $d_*\le8\sqrt2$ by the midpoint argument.
We use ordinary valuation rules in this geometric step.
Each corner diagonal is bounded by the sum of its two
distances to the central mesh point. In particular each is at
most $4\sqrt2$. We shall also use
\[
 d(A,C)^2+d(B,D)^2
 \le d(A,B)^2+d(B,C)^2+d(C,D)^2+d(D,A)^2 .
\]
Indeed apply \eqref{labelcat} at the midpoint of $AC$ with
third points $B,D$ and bound $d(B,D)^2$ by twice the sum
of their squared distances to that midpoint.

\subsection{Almost maximal diagonals}
\sectionopening{In this subsection, we use the curvature inequality \eqref{labelcat}~(\S\ref{flatplane}) to control the interpolation of a square whose diagonals have nearly maximal length.}

In the geodesic extension interpolate first along the bottom
and top edges, then vertically between corresponding points.
Write $\Phi$ for this map of the square. It is $1$-Lipschitz
along each axis by convexity. For fixed $m$ and any
$\zeta>0$, if $d_*\ge8\sqrt2-\gamma$ for sufficiently small
$\gamma>0$, then
\begin{equation}\label{axisnear}
 d(\Phi(p),p)\le\zeta\quad\text{at mesh points},\qquad
 d(\Phi(x),\Phi(y))\ge|x-y|-\zeta
                  \quad\text{on coordinate lines}.
\end{equation}

Here $p$ on the metric side means its original position.
To analyze equality, let $A,B,C,D$ be cyclic corners starting
at bottom left and $L=4$. Equality forces all sides $L$
and both diagonals $\sqrt2 L$. For $v_t=[A,C]_t$ the
nonnegative deficit
\[
 L^2(1-2t+2t^2)-d(v_t,B)^2
\]
is concave by \eqref{labelcat} and vanishes at $1/2$, since
the bounds for the distances to $B,D$ sum there to $d(B,D)$.
Hence it vanishes identically.

For $z=[A,B]_r$, $0<t<r$, the triangle inequality gives
\[
 d(z,v_t)\ge d(B,v_t)-d(B,z)
 =L\big(\sqrt{(1-t)^2+t^2}-(1-r)\big)\ge(r-t)L .
\]
Consequently
\[
 (r-t)^2 L^2\le(1-t)r^2L^2+t d(z,C)^2-2t(1-t)L^2.
\]
Subtract $r^2L^2$, divide by $t$ and let $t\downarrow0$.
This proves $d(z,C)^2\ge L^2(1+(1-r)^2)$, with equality
by \eqref{labelcat}. The endpoint $r=0$ is immediate.

Thus every edge point has exact Euclidean distances to the
corners. For $z'=[D,C]_r$, the squared diagonal inequality
for $A,z,z',D$ gives
\[
 2L^2(1+r^2)\le 2r^2L^2+d(z,z')^2+L^2 .
\]
So $d(z,z')=L$. The rotated statement holds too. Interpolating
toward a mesh point $p$ twice by \eqref{labelcat}, first on
the two edges and then on this segment of exact length $L$,
gives $d(\Phi(x),p)^2\le |x-p|^2$ since the corner bounds
are Euclidean. In particular $\Phi(p)=p$. Each horizontal
curve joins corresponding edge points at distance $L$ with
speed at most one, hence is isometric, as are the vertical
segments.

If \eqref{axisnear} fails along a sequence approaching equality,
take a metric ultralimit based at one corner. All points used
are at bounded distance and interpolation passes to the limit.
The mesh is finite. Any violating coordinate pairs have a
subsequence converging in the Euclidean square, and separate
Lipschitz continuity allows replacement by the limiting pair.
This contradicts the equality argument and proves
\eqref{axisnear}.

\subsection{Summing the displacement errors}
\sectionopening{In this subsection, we sum the displacement errors in both directions to pass from \eqref{axisnear} to the grid estimate \eqref{gridsummove}.}

Fix $\epsilon>0$ and take $m$ sufficiently large. For any
integer $h\ge1$ put $g=2mh$, $t=1/g$. Subdivide $[-1,1]^2$
into $g^2$ squares of side $2t$. For each center $x$ write
$p(x)$ for the lower left corner of the mesh cell of side
$1/m$ containing $x$. A side midpoint is $y=x+te$ with
$e\in\{\pm e_1,\pm e_2\}$. Let $c(x,e)$ be the mesh position
$p(x)+e$. In the nearly maximal case we have, uniformly in $h$,
\begin{equation}\label{gridsummove}
 \sum_{x,e} d\big([\Phi(x),c(x,e)]_t,\Phi(x+te)\big)
                  \le \epsilon g .
\end{equation}

In a line oriented
by $e$, divide centers into blocks of $h$ consecutive centers.
For each block let $b$ be the image under $\Phi$ of the first
center shifted by $e$. Then $d(b,c(x,e))\le 3/m+\zeta$
throughout this block. Replacing $c(x,e)$ by $b$ therefore
contributes at most $t(3/m+\zeta)$ per term. Put
$z=\Phi(x)$, $w=\Phi(x+te)$, $a=d(z,b)$ and
$\Delta=t-a+d(w,b)\ge0$. By \eqref{axisnear},
$|a-1|\le1/m+\zeta$. By \eqref{labelcat} and
$d(z,w)\le t$, $|d(w,b)-a|\le t$,
\[
 d([z,b]_t,w)^2
 \le (1-t)t^2+t d(w,b)^2-t(1-t)a^2
 \le t^2(a-1)^2+2ta\Delta .
\]

For the second inequality substitute $d(w,b)=a-t+\Delta$
and use $t\Delta(\Delta-2t)\le0$ since $0\le\Delta\le2t$.
The sum of $\Delta$ in a block is at most $\zeta$. Indeed
include the intervening half steps from side midpoints to
the next centers, with their nonnegative deficits for the
same $b$. The total telescopes and the initial distance to
$b$ is at least $1-\zeta$, while the final distance is at
most one minus the distance traveled. There are $4g^2/h$
blocks. Since \(a\le1\) and \(\sum_{x,e}\Delta\le4g^2\zeta/h\),
\[
 \sum_{x,e}\sqrt{2ta\Delta}
 \le \sqrt{4g^2\cdot 2t\cdot4g^2\zeta/h}
 =8g\sqrt{m\zeta}.
\]
Thus the sum in \eqref{gridsummove} is at most
\(g(16/m+8\zeta+8\sqrt{m\zeta})\).

Choose $m$ large, then $\zeta$ small depending on $m$, then
$\gamma$ in \eqref{axisnear}. On the boundary, moving each
side midpoint to the mesh point obtained by rounding its
tangential coordinate down contributes at most $1/m+\zeta$.
We take this at most $\epsilon$ as well.
\subsection{Valuation of a prescribed array of counts}
\sectionopening{In this subsection, we use \eqref{gridsummove} to bound the valuation of a tensor with prescribed multiplicities in each square.}

At the four unit axis points write
\[
 E=L_0+L_1+L_2,\qquad
 L_0=2D,\quad L_2=2Z,\quad L_1=E-2D-2Z,
\]
where each entry of $Z$ is a nearest integer to the
corresponding entry of $E/2-D$. Thus
$\|L_1\|_\infty\le2R^{-6}$.
Assume throughout this calculation that $\|D\|_\infty\le R^K$
and $\max_x\|E(x)/2-D(x)\|_{\R/\Z}\le R^{-6}$.
For $R\ge2$ these bounds give
\[
 \sum_z|L_1(z)|\le2R^{-2},\qquad
 \max_{i=0,2}\sum_z|L_i(z)|\le 8R^{\lceil K\rceil+4}.
\]

In this section $L_i$ denote
tensors, unrelated to the earlier test list.
At each of the $g^2$ centers take $l$ parallel copies of
the four legs. For counts $\tau_x=(\tau_{x,0},\tau_{x,1},
\tau_{x,2})$ of sum $l$ put the following tensor there:
\[
 B_x=\sum_{\omega:\ \#\omega^{-1}(i)=\tau_{x,i}}
                  \bigotimes_{\nu=1}^l L_{\omega(\nu)} .
\]
Contract at each common side midpoint by equating and
summing the two adjacent indices. Round boundary positions
as above. Denote the resulting tensor by $B_\tau$.

For the unrestricted sum over counts, each $E$ transmits
the horizontal and vertical letters independently, so this
sum is the equality tensor between opposite boundary legs
in every horizontal line and column. In particular every boundary
assignment agreeing across the square has exactly one
internal assignment for the product of the $E$'s.

On the coarse mesh make two nonzero integral tensors:
\begin{itemize}
\item $T_1$ is the direct sum of the translates of a common
integral multiple of $D$ to the four positions $p+e$, for
all lower left corners $p$ in $[-1,1)^2$ of mesh cells.
\item $T_2$ is the direct sum over all distinct pairs except opposite
corners of the pair diagonal of size
$\lceil R^{1/|p-p'|}\rceil$ on the pair $p,p'$.
\end{itemize}
For $R$ large $D\ne0$ by the half-integer requirement.
Write $F$ for the given homogeneous planar valuation.
By translation invariance and \eqref{sectormax},
\begin{equation}\label{Tcost}
 F(T_1)\le F(D)+O_m(1),\qquad F(T_2)\le u+O_m(1).
\end{equation}
For a mesh valuation $f$ normalized by the largest ratio
on the pairs used for $T_2$, we have
$\sigma=f(T_1)\ge f(L_0;(p+e)_e)$ and $f(T_2)\ge u$.

Append to $B_\tau$ a pair diagonal on each corner diagonal,
each of size $R^{hlq}$, where $q$ is an integer with
$q\gamma\ge32m$. Call the product $W_\tau$. Choose
$0\le\mu_x\le\tau_{x,0}$ integral and put $M=\sum_x\mu_x$.
We claim that for $u\ge(\log 2)/\epsilon$,
\begin{align}
 f(W_\tau)&\le (M/g)f(T_1)+b_\mu f(T_2),\notag\\
 b_\mu&=4(lg^2-M)/g+10\epsilon lg+8\sqrt2\,hlq .
 \label{gridvaluation}
\end{align}
This bound holds for all ordinary valuations.
A zero maximum ratio makes all distances zero, since each
opposite pair is joined through a third point.
For a nonzero maximum take
$\max_{p,p'}d_f(p,p')/|p-p'|$ over precisely these pairs
and divide the valuation by this maximum. The maximizing pair
contributes at least $u$ by the pair formula. Nonzero rational
scalar multiples give mutual restrictions, so clearing the
denominators of $D$ does not change the value of any sector. If $d_*<8\sqrt2-\gamma$, moving the $4g$
boundary legs to the origin contributes at most $16glu$ and the
deficit $hlq\gamma u$ covers this. Otherwise use
\eqref{gridsummove}.

At a center $x$ group the words by the positions of the
first $\mu_x$ occurrences of $L_0$. For a fixed subset their
contribution factors into $L_0^{\mu_x}$ and a tensor on
$l-\mu_x$ letters at each leg. The latter contributes at most
$4t(l-\mu_x)u$ by moving all positions to $\Phi(x)$.
Each $L_0$ at the four interpolated positions
$[\Phi(x),c(x,e)]_t$ contributes at most $t\sigma$ by
\eqref{jointconv}. Moving these positions to the side midpoints
contributes at most $u$ times the sum of the four discrepancies.

The sum over subsets contributes at most
$4t\log\binom l{\mu_x}$, since all four midpoint positions
are within $t$ of the common center. The internal contractions
act at common positions. Thus
\[
 f(B_\tau)\le M\sigma/g+4(lg^2-M)u/g
       +4lg\log2+5\epsilon lgu .
\]
The last term includes the rounding of $4g$ boundary legs.
Adding the corner diagonals proves \eqref{gridvaluation}.

\subsection{Exact restrictions before reducing modulo integers}
\sectionopening{In this subsection, we adapt the separation argument of Section~\ref{duality} to obtain exact tensor restrictions from \eqref{gridvaluation}.}

Suppose $S,T$ are nonzero and every ordinary valuation
on the mesh satisfies $f(S)\le f(T)$. We claim that
\[
 \inf_{j\ge1} j^{-1}\log\min\{J:S^j\preceq\Delta_J T^j\}=0.
\]
For rational $B\ne0$ and $W$ on the mesh put
\[
 \mu_B(W)=\min\{J:W\preceq\Delta_J B\},
 \qquad\mu_B(0)=0.
\]
This is finite by selection of one nonzero entry of $B$
and expansion of $W$ in the coordinate basis. Concatenating
the two sets of matrices proves subadditivity on tensors of
a common shape. Also $\mu_{BU}(WU)\le\mu_B(W)$ for $U\ne0$.
If the infimum of $j^{-1}\log\mu_{T^j}(S^j)$ is positive,
choose $\eta>0$ smaller than it and put
\[
 p_j(W)=\e^{-\eta j}\mu_{T^j}(S^jW),\qquad
 f_N(W)=\frac{\sum_{j=0}^Np_j(W)}
                {\sum_{j=0}^Np_j(\mathbf1)} .
\]
Then $p_j(\mathbf1)\ge1$ and
$\e^\eta p_{j+1}(TW)\le p_j(SW)$.
Each $f_N$ lies between one and the number of entries
on a nonzero tensor. Indeed $S^j\preceq S^jW$ by selecting a nonzero
entry, while expansion in the coordinate basis gives the
upper bound. Summing the shifted inequalities and using
$\sum_{j=0}^Np_j(\mathbf1)\ge N+1$ removes the initial
term $p_0(TW)$. A pointwise cluster point satisfies
$\e^\eta f(TW)\le f(SW)$ for every $W$.
On the monoid of nonzero rational tensors on the mesh modulo
local reindexing take the family of all functions $f$, extended
by $f(0)=0$, satisfying
\[
 \begin{gathered}
 1\le f(W)\le\#\{\text{entries of }W\}\quad(W\ne0),\\
 U\preceq V\ \Longrightarrow\ f(U)\le f(V),\qquad
 f(U+V)\le f(U)+f(V),\qquad
 \e^\eta f(TW)\le f(SW).
 \end{gathered}
\]
The sum condition is imposed on every pair of representatives
of the same shape. The cluster point belongs to this family.
Indeed the restriction and sum conditions hold for every
$p_j$ by composition and juxtaposition of the matrices on
the diagonal sectors. For the last condition sum the shifted
inequality and discard the nonnegative terminal term.
All conditions are closed and convex, and $f(\mathbf1)=1$.
For $U,W\ne0$, selection of one
entry and expansion in the coordinate basis give
\[
 f(U)\le f(UW)\le \#\{\text{entries of }W\}\,f(U).
\]
All the other inequalities for $f(U\,\cdot)/f(U)$
follow by tensoring by $U$, including the strict factor
$\e^\eta$ in the comparison. Lemma~\ref{ordertilt}
therefore gives a multiplicative member $\phi$.
On tensors whose legs are assigned to mesh points, group
the legs at each point, using singleton letters elsewhere.
Set the valuation equal to zero at the zero tensor and to
\(\log\phi\) elsewhere. It respects grouping and exact
restriction on nonzero tensors. When the occupied set has
at most one position every nonzero tensor has value zero,
by grouping and scalar restriction (or by padding a scalar
by a singleton leg). For the addition inequality we may
thus assume a nonempty occupied set and \(U,U',U+U'\ne0\).
Then
the expansion of $(U+U')^n$ by multiplicities uses at most
$n+1$ restrictions of $\Delta_{2^n}U^i(U')^{n-i}$,
with the diagonal on the occupied positions. For fixed \(i\) choose a distinct diagonal letter for each
of the \(\binom ni\) words. At each occupied position that
letter specifies the permutation of factors into word order.
Set the maps on unused letters equal to zero. Hence
\[
 \phi(U+U')^n\le(n+1)\phi(\Delta_2)^n
                    \max\{\phi(U),\phi(U')\}^n .
\]
Taking \(n\)-th roots and then logarithms gives the addition rule.
This valuation has gap at least $\eta$, a contradiction. Its geometric rules
are exactly those obtained by Lemma~\ref{ordinaryextension}
and the subsequent metric arguments.

We now pass from inequalities for valuations to tensor comparisons.
For a fixed finite collection of rational tensors $W_i$ with
$f(W_i)\le a_i f(T_1)+b_i f(T_2)$ for all ordinary valuations,
$a_i,b_i\ge0$, and any word of length $j$ in them, take
integers
\[
 A\ge j+\sum_\nu a_{i_\nu},\qquad
 B\ge j+\sum_\nu b_{i_\nu}.
\]
For all large $j$ their product is exactly a sum of at most
$\e^j$ rational contractions of $T_1^A T_2^B$, with matrix
entries having a common denominator per matrix and numerators
and denominator at most $\exp(O(j+A+B))$ in absolute value.

To see this, for each nonzero $W_i$ first compare $W_i^4$
to $T_1^{\lceil4a_i\rceil}T_2^{\lceil4b_i\rceil}$. By the preceding comparison choose $m_i\ge1$ so that
$W_i^{4m_i}$ is a sum of $J_i<\exp(2m_i)$ contractions
of $T_1^{m_i\lceil4a_i\rceil}T_2^{m_i\lceil4b_i\rceil}$.
Write the multiplicity of $W_i$ as $4m_i n_i+r_i$ with
$0\le r_i<4m_i$. Then
\[
 \prod_i J_i^{n_i}\le \exp\left(2\sum_i m_i n_i\right)
 \le\exp(j/2).
\]
Only finitely many remainder products $\prod_i W_i^{r_i}$
occur. Expand each into coordinate tensors. Each term
is a contraction of a fixed nonzero source tensor by
selecting one nonzero entry and multiplying the map at
one leg by the appropriate rational scalar. This introduces
a bounded factor in the number of terms.

The rounding uses at most
$j/4$ extra copies of each source. Unused source factors
are contracted to one. Only finitely many fixed rational
matrices occur before taking tensor products and permuting
coordinates. For each leg let $D$ be a common denominator
for that finite list, including the forms used to remove
unused factors. For a product with $s=O(j+A+B)$ maps
the denominator divides $D^s$ and the corresponding
numerators have size $\exp(O(s))$. This proves the bound.
Zero products are immediate.
\subsection{The two truncations}\label{sqend}
\sectionopening{In this subsection, we truncate the expansion in $L_0,L_1,L_2$ twice and use the cancellation in \eqref{twotrunc} to prove Input~\ref{modsquare}.}

Take $b=R^{\lceil K\rceil+7}$ and $e=1/R$. The sums of
absolute coefficients of $L_0,L_2$ are at most $b$ and that
of $L_1$ at most $e$, for large $R$.

Choose a fixed integer
$\rho>2(\lceil K\rceil+7)$ and $d=\rho+2$. For large $R$
\[
                    3^d e^\rho b^2\le1/2 .
\]
Use $l=kd$ and take $j$ grids of the preceding kind. Put
$M_0=jkg^2$. In the expansion by counts keep only the terms
with total occurrences of $L_2$ below $M_0$ and total
occurrences of $L_1$ below $\rho M_0$. The number of retained
arrays is at most $(kd+1)^{3jg^2}$.

Let $Y$ be the full equality tensor of the $j$ grids including
the appended diagonals. For any real $\theta$ choose
$\theta_1\in[0,1)$ of denominator dividing $2^{M_0}$ with
$\|\theta-\theta_1\|_{\R/\Z}\le2^{-M_0}$. Then
\begin{equation}\label{twotrunc}
 \left\|\theta Y-\theta_1
      \sum_{\rm retained}\bigotimes_{\nu=1}^j W_{\tau_\nu}
             \right\|_{\R/\Z,\infty}\le 2^{1-M_0}.
\end{equation}
Indeed $Y$ has entries zero or one. First specify only
the positions of $L_2$, summing the other positions as
$L_0+L_1=E-L_2$, which is integral.

Thus all terms discarded
by the first cutoff give multiples of $2^{M_0}$.
This divisibility need not hold after separating the other
two letters. Now expand them. Each further discarded word
has absolute entries at most $e^{\rho M_0} b^{2M_0}$ by
summing absolute values before imposing the contractions.
There are at most $3^{dM_0}$ words. This proves
\eqref{twotrunc}.

Each retained array has at least $M_0$ occurrences of $L_0$.
Choose $\mu_x$ across the $j$ grids with total exactly $M_0$.
The contributions on the right of \eqref{gridvaluation} then sum to
\[
 2m hkj,\qquad B_* hkj,\qquad
 B_*=8m(d-1)+20\epsilon md+8\sqrt2\,dq .
\]
Writing $M_\nu=\sum_x\mu_{\nu,x}$, we have
$\sum_\nu M_\nu=M_0=jkg^2$ and $l=kd$, $g=2mh$. Thus
\[
 \sum_\nu\frac{M_\nu}{g}=2mhkj,\qquad
 \sum_\nu\frac{4(lg^2-M_\nu)}g=8m(d-1)hkj .
\]
The two remaining contributions are
$10\epsilon jlg=20\epsilon mdhkj$ and
$8\sqrt2\,jhlq=8\sqrt2\,dqhkj$.

Let $S$ be the product of pair equalities of size $R^d$
between corresponding boundary mesh points of $[-1,1]^2$
(one per horizontal line and column of the $2m$ by $2m$ coarse array),
together with the two corner diagonals of size $R^{dq}$.
Regrouping at the mesh positions gives $Y=S^{hkj}$ up to local
reindexing. Each boundary mesh interval receives exactly $h$
side midpoints. We claim
\begin{equation}\label{sqorder}
       S\preceq_{\rm a} T_1^{2m+1}T_2^{\lceil B_*+1\rceil}.
\end{equation}

Fix accuracy exponent $C\ge1$ and count exponent $\xi>0$.
Choose $h$ large enough that $4m^2h\log2>C+1$, then $k$
with $hk>2$ so large that
\[
        (3g^2\log(kd+1)+1)/(hk)<\xi/2 .
\]
For exponent $n$ take $j=\lceil n/(hk)\rceil$. Restrict
$Y$ to $S^n$ by fixing all remaining equality letters to
one common letter. For large $n$ the exponents
$(2m+1)n,\lceil B_*+1\rceil n$ exceed $2mhkj+j,B_*hkj+j$
respectively. Indeed the two excesses are at least
$n-2mhk-j$ and $n-B_*hk-j$, respectively, since
$hkj\le n+hk$ and $j\le n/(hk)+1$.
Thus the exact restriction result applies to
every retained array with this common source.

Here the finite collection in the word estimate is indexed by
all pairs $(\tau,\mu)$ on one grid, with $0\le\mu_x\le\tau_{x,0}$.
It is fixed once $h,k$ are chosen. Consequently the threshold
in $j$ and the constants in the matrix bounds apply to every
retained word. They may depend on the fixed rational tensor
$D$ and are independent of $\theta$.

The count of
terms is at most $\exp((3g^2\log(kd+1)+1)j)$, and their
matrix numerators and denominators are $\exp(O(n))$ for fixed
$h,k$. Write each matrix as
$A_v=d_v^{-1}\sum_{i=0}^{O(n)}2^i A_{v,i}$ with signed
matrices $A_{v,i}$ having entries in $\{0,\pm1\}$.
There are only finitely many mesh positions, so expanding
the products multiplies the count by a polynomial in $n$.
Each new contraction is integral, since the common source
is integral. Its scalar
\[
                \theta_1\prod_v(2^{i_v}/d_v)
\]
may therefore be reduced modulo one. This reduction is made
only after the exact rational restrictions have been expanded.

Each signed contraction has maximum entry bounded by $\exp(cn)$
for a fixed $c$, by the sum of absolute entries of the common
source. The expanded count is at most $\exp(\xi n)$ for large
$n$ by our strict choice of $k$. Round each reduced scalar
down to a multiple of $2^{-L}$ with
$L=\lceil(C+1+c+\xi)n/\log2\rceil$.

The resulting total error
is at most $\exp(-(C+1)n)$. Expanding the rounded scalars
into at most $L$ binary digits still gives at most $\exp(\xi n)$
terms for large $n$, by the same strict inequality. Since
$M_0\log 2\ge 4m^2hn\log 2$, \eqref{twotrunc} now gives
\eqref{sqorder}. In particular $h,k$ vary with the requested
accuracy and count, while $S,T_1,T_2$ and both source
exponents in \eqref{sqorder} are independent of them.

\begin{proposition}[Two equalities at the unit axis points]\label{squareconclusion}
Let $F$ be a translation invariant, homogeneous admissible
valuation on the plane with Euclidean pair distances.
Fix $K>0$. For each alphabet size $R$ let $E$ be the tensor
of equalities between opposite unit axis points.
For every rational tensor $D=D_R$ on these four positions satisfying
\[
 \|D\|_\infty\le R^K,\qquad
 \max_x\|\tfrac12 E(x)-D(x)\|_{\R/\Z}\le R^{-6},
\]
the valuation at these points satisfies
\[
 \liminf_{R\to\infty}\frac{F(D)}{\log R}\ge4
\]
uniformly in the admissible tensors $D$ for fixed $K$.
\end{proposition}
\begin{proof}
By the Euclidean pair formula,
$F(S)=(8m+8\sqrt2\,q)du$. Thus \eqref{sqorder} and \eqref{Tcost} give
\[
 (8m+8\sqrt2\,q)du\le
 (2m+1)(F(D)+O_m(1))+(B_*+2)(u+O_m(1)).
\]
For an explicit uniform bound put $N_m=(4m+1)^2$ and
$c_m=4N_m\log(N_m^2)+4\sqrt2\log 2$.
In \eqref{Tcost} one may take $c_m$ for both errors.
Indeed the diagonal on the mesh has normalized value
at most $4N_m$ by moving its positions to the origin.
Each direct sum has at most $N_m^2$ sectors and
rounding the size of a pair diagonal adds at most
$4\sqrt2\log 2$. Subtracting the contribution of
the two corner pairs gives
\[
 (2m+1)F(D)\ge (8m-20\epsilon md-2)u
                   -(2m+3+B_*)c_m .
\]
Given $0<\delta<1$, take $\rho=2(\lceil K\rceil+7)+1$,
$d=\rho+2$, $\epsilon=\delta/(20d)$ and
$m\ge7/\delta$ sufficiently large for \eqref{gridsummove}.
Fix $\gamma$ and then $q$ as above. In addition to the preceding lower bounds on $R$, impose
\[
    R\ge 2\cdot 3^d,\qquad
    u\ge\max\{(\log 2)/\epsilon,(2m+3+B_*)c_m\}.
\]
Indeed $\delta(m+1)\ge7$ gives
$8m-\delta m-3\ge(4-\delta)(2m+1)$.
Thus $F(D)\ge(4-\delta)\log R$ for every such $D$.
\end{proof}

Translating the four positions and multiplying distances by eight
multiplies the valuation by eight, by translation invariance and
homogeneity. Proposition~\ref{squareconclusion} therefore proves
Input~\ref{modsquare}.

\section{The value of a planar diagonal}\label{perimeter}
\sectionopening{In this section, we prove \eqref{planardiag} for the
planar valuation. The corresponding mean width formula on Euclidean
flats is \cite[Theorem~5.3]{openaiGeom}. The normalization agrees,
since a segment of length one has
$\tfrac12\int_0^{2\pi}\max(0,\cos\theta)\,d\theta=1$.}

Let $G$ be any homogeneous
valuation with Euclidean pair distances. Straight segments
are geodesics, so \eqref{jointconv} applies, and the bounded
convex function argument of Section~\ref{flatplane} gives
translation invariance. Write
\[
 h(S)=G(D_S(2))/\log2,\qquad
 g(S)=\tfrac12\int_0^{2\pi}\max_{p\in S}\langle p,u_\theta\rangle
             \,d\theta,\qquad u_\theta=(\cos\theta,\sin\theta).
\]
\begin{proposition}[Planar diagonals]\label{diagonalperimeter}
For every nonempty finite set $S$ of positions and every integer $m\ge1$,
\[
             h(S)=g(S),\qquad G(D_S(m))=g(S)\log m .
\]
\end{proposition}
\begin{proof}
For $m\ge2$ put $a_n=\lfloor n\log_2 m\rfloor$. By restriction
of the alphabet and the power rule,
\[
 a_n G(D_S(2))\le nG(D_S(m))\le(a_n+1)G(D_S(2)).
\]
Division by $n$ and passage to the limit give
$G(D_S(m))=h(S)\log m$. For $m=1$ both sides vanish.
Repeated positions do not affect $h$, and forgetting copies
gives $h(S)\le h(T)$ for $S\subseteq T$.

By convexity one may append a convex combination
of the points without changing $h$, since each choice of a
vertex just duplicates an existing point. Hence $h$ is a
function of the hull. Subadditivity for Minkowski sums follows
by indexing on $S\times T$ and applying convexity and
homogeneity to the two projections.

For $S\cap T\ne\varnothing$ we have
\begin{equation}\label{diagsub}
 h(S\cup T)+h(S\cap T)\le h(S)+h(T).
\end{equation}
Indeed apply the argument of Lemma~\ref{copycolourupper} to the diagonal on $S$, using
the colour available on $S\cap T$, and append all points of
$T\setminus S$ one at a time. If $T\setminus S=\{t_1,\ldots,t_r\}$,
put $U_j=(S\cap T)\cup\{t_1,\ldots,t_j\}$. The copy estimate with
the reading set $U_{j-1}$ gives, after division by $\log 2$,
\[
 h(S\cup T)-h(S)
 \le \sum_{j=1}^r\big(h(U_j)-h(U_{j-1})\big)
 = h(T)-h(S\cap T).
\]

\proofstep{Upper bound}
For three points $a,b,c$ take independent pair diagonals
around the triangle, with indices $i,j,k$ between $0$ and
$2n$. At each point two of the three indices are present.
Restrict $i,j$ to even numbers and extract the lowest
coefficient in the weight
\[
                        t^{(i+j-2k)^2}.
\]
This is a product of local Laurent monomials since every
term in the expanded square involves at most two indices.

The remaining triples satisfy $k=(i+j)/2$. Each local pair
determines the triple, giving a diagonal of size $(n+1)^2$.
For fixed $n$, on the $r$th power take the sum of the
exponents and extract degree zero by interpolation at
$O_n(r+1)$ nonzero rational points. The addition penalty
divided by $r$ tends to zero. Consequently
\[
 2h(\{a,b,c\})\log(n+1)
       \le (|a-b|+|b-c|+|c-a|)\log(2n+1).
\]
Let $n$ increase. This proves the triangle bound.
Triangulate the convex polygon from
one vertex and use \eqref{diagsub} at each common edge.
Each inner diagonal occurs twice in the sum of triangle
perimeters and cancels against the common edge term. Hence
$h(S)$ is at most half the perimeter, namely $g(S)$ by
integration on the normal sectors. Pairs and singletons
give equality directly.

\proofstep{Lower bound}
For any vector $v$ put
$h_j=h(\bigcup_{i=0}^j(S+iv))$. By \eqref{diagsub} for this
union and its translate, $h_{j+1}+h_{j-1}\le2h_j$ for
$j\ge1$, since their intersection contains
$\bigcup_{i=1}^j(S+iv)$. Two points separated by $jv$
give the lower bound in
\[
 j|v|\le h_j\le h_0+j(h_1-h_0).
\]
It follows that adding the segment $[0,v]$ by Minkowski
sum increases $h$ by exactly $|v|$, the reverse bound being
subadditivity. In particular $h=g$ on sums of segments.
The difference polygon $P-P$ of $P=\operatorname{conv}S$
is such a sum up to translation. Indeed its oriented boundary
edges come in opposite pairs, and the sum of the segments
given by one from each pair has just these boundary edges
in angular order.

This last fact follows by maximizing each
segment separately in a rotating direction, with a single
endpoint switch at each edge normal after merging parallel
edges. Therefore
\[
 2g(S)=g(P-P)=h(P-P)\le h(S)+h(-S)\le2g(S).
\]
Both upper bounds are equalities, so $h(S)=g(S)$ for the full
family. The argument requires no rotational invariance
of the original tensor valuation.
\end{proof}
\paperpart{Global ranks and local lattices}\label{part:ranks}

\section{From weighted tensors to the rank integral}\label{taglink}
\sectionopening{In this section, we turn to \eqref{globaltype}~(\S\ref{types}). The order of the limits separates two rank functions. The first
is a matrix rank with a real parameter on each output coordinate and each column.
The second is the rank of a sum of filtration steps in a
space of mass one. We describe the passage explicitly.}

\subsection{The matrix with parameters}
\sectionopening{In this subsection, we assign real parameters to the output and input indices of the tensor of Section~\ref{types} and define its limiting matrix rank in \eqref{rankN}.}

In the ordinary construction, $x$ is a nonnegative partition filtration
on a finite binary box, as in Section~\ref{types}. Thus $x(t)$
is equality for $t\le0$, and we retain only the finitely many
positive breakpoints. We extend observations to a larger box by
projection for $t>0$ and by equality for $t\le0$.
A column or a test carries a tag $(x,h)$ with $h\in\R$.
Only tags with the same $x$ are ordered, by their heights.
All lists are finite, repetitions are allowed, and all matrices
and factorizations are over $\Q$. Fix one free ultrafilter
$\mathcal U$ for the word limits on all boxes. For any finite
list take a common box and, for all sufficiently large $j$,
use the balanced words of Section~\ref{types}. Put for $\omega\in\Omega_j$
\[
 u_x(\omega)={\bf e}_\omega\otimes
                  \bigotimes_{e\in E_x}{\bf e}_{x(e)\omega}.
\]

The first position is zero and the others are $(\sigma e,0)$.
Use the true positive breakpoints $E_x$. Attach scalar
weight $-c_j(x)$. For column tags $a_i=(x_i,h_i)$ and
output tags $b_k=(y_k,t_k)$ and a rational matrix $V$ form
\begin{equation}\label{tagtensor}
 T_j(b,a,V)=\sum_{k,i,\omega} V_{ki}\,
        ({\bf e}_k\otimes u_{y_k}(\omega))\otimes
        ({\bf e}_i\otimes u_{x_i}(\omega)).
\end{equation}
Translate the entire output side up one unit vertically.
Each tag letter is at the corresponding endpoint and carries
weight $-t_k-c_j(y_k)$ or $h_i-c_j(x_i)$.

In each sector
all legs belonging to other partition filtrations on its side have a
fixed blank letter. Equivalently group at equal positions.
For a tensor $T$ with weights $w$ on individual letters
define
\[
 \mathcal V_F(T,w)=\sup_{n,U}
          \frac{F(U)+w(U)}{n}
\]
over nonzero full count restrictions of $T^n$, using the
common total weight of each restriction. The exponential
for a zero tensor is set to zero.

The preliminary rank is
\begin{equation}\label{rankN}
 N(b,a,V)=\lim_{j\to\mathcal U}
    \exp\big(\mathcal V_F(T_j(b,a,V),w)-h_j\big).
\end{equation}
For the zero filtration the endpoint retains both the sector
index and the word $\omega$. There are no positive breakpoint
slots.

We spell out the properties required for the next calculation.
This also locates the further construction needed if starting
only with a planar $F$.
\begin{arithinput}[Realization of the matrix ranks]\label{taginput}
For such nonnegative partition filtrations on binary boxes,
the limits \eqref{rankN} exist, are finite and consistent on
enlarging the finite support. They admit a realization by
increasing subobjects $U_x(h)$ and $K_y(t)$ in a common
rational rank space, with
\begin{equation}\label{tagrel}
 N(b,a,PQ)=
 \dim\left(\sum_i Q_i U_{x_i}(h_i)\ \middle|\
                     \bigcap_k P_k^{-1} K_{y_k}(t_k)\right).
\end{equation}

Here $Q_i$ is the $i$th column of $Q$, $P_k$ is the form
$z\mapsto\sum_j P_{kj}z_j$, and
$\dim(S\mid T)=\dim((S+T)/T)$ is a relative dimension.
Use continuity under increasing joins and decreasing meets
in finite intervals and strictness of dimension. Translating
all column parameters by $c$ multiplies the rank by $\e^c$,
and translating all output parameters by $c$ multiplies it by
$\e^{-c}$. Write $K=K_0(0)$ and work modulo $K$, writing
$U_x(h)$ also for its image.

Let $B(c)=U_0(c)$, of dimension
$\e^c$. Use $a x$ for dilation of a partition filtration's levels by
$a\ge0$ with $0x=0$. Put
\begin{equation}\label{cuttag}
 S_x(c,b)=\bigcap_{a\ge0} U_{a x}(c-ab)\subset B(c).
\end{equation}
All intersections here are taken \emph{after} passage modulo
$K$. We need the following properties:
\begin{enumerate}
\item The step at $b$ of $\mathcal F x$ is $S_x(0,b)$ in
$B(0)$. For $Z_x$ a centered normal with variance
$\int\lambda_x^2\dd h$,
\[
 \dim S_x(c,b)=\e^c\Pr(Z_x\ge b),\qquad
 \dim U_{a x}(h)=\e^h\mathbb E\e^{a Z_x}.
\]
\item For any rational matrix $V$ with $r$ output coordinates set
\[
 Y(b,c)=\sum_i v_i S_{x_i}(c,b-\beta_i),\qquad f(b)=\dim Y(b,0).
\]

For $c'\le c$ require
\begin{align}
 \dim Y(b,c)&=\e^c f(b),\notag\\
 \dim\big(Y(b,c)+B(c')^r\big)
       &=r\e^{c'}+(\e^c-\e^{c'}) f(b).\label{cutstrip}
\end{align}
\end{enumerate}
\end{arithinput}
The second condition concerns a whole sum of steps. Having
only the one-column Gaussian formulas would leave the effect
of linear relations among the columns undetermined.

\subsection{Integration over the levels and passage to the limit}
\sectionopening{In this subsection, we integrate the dimensions in \eqref{cutstrip} over the levels and pass to the limit to obtain \eqref{globaltype}~(\S\ref{types}).}

For $a>0$ write
$N_a=\dim\sum_i v_i U_{a x_i}(a\beta_i)$.
We claim that
\begin{equation}\label{tagexp}
               N_a=\int_{\R}a\e^{ab}f(b)\dd b .
\end{equation}
Here is a direct derivation from Input~\ref{taginput}.
For $b_1<\cdots<b_l$ add $Y(b_i,ab_i)$ successively.
Before step $i\ge2$ the sum lies in $B(ab_{i-1})^r$ and
contains $Y(b_i,ab_{i-1})$.

By \eqref{cutstrip} the latter
is exactly the intersection of the new term with that box,
since its dimension is the dimension of the intersection.
Thus the resulting dimension is
\[
 \e^{ab_1}f(b_1)+\sum_{i=2}^l
                 (\e^{ab_i}-\e^{ab_{i-1}})f(b_i).
\]
The supremum over lists is the integral in \eqref{tagexp},
by monotonicity of $f$, or by the substitution $u=\e^{ab}$.
Every term lies in the sum defining $N_a$ by taking parameter
$a$ in \eqref{cuttag}.

For a single column with coefficient
one this lower estimate already reaches the upper bound:
\[
 \int_{\R}a\e^{ab}\Pr(Z_x\ge b-\beta)\dd b
       =\e^{a\beta}\mathbb E\e^{aZ_x}
       =\dim U_{a x}(a\beta).
\]
To choose one list for the $k$ columns put $u=\e^{ab}$ and
$W_i=\e^{a(Z_{x_i}+\beta_i)}$. Take $u_j=j\delta$,
$1\le j\le M$, and $b_j=a^{-1}\log u_j$. For the
$i$th column alone the dimension omitted by this list is
\[
 \mathbb E W_i-\delta\sum_{j=1}^M\Pr(W_i\ge j\delta)
 =\mathbb E\big(W_i-\delta\min(M,\lfloor W_i/\delta\rfloor)\big)
 \le \delta+\mathbb E(W_i-M\delta)_+ .
\]
The sum of the omitted dimensions bounds the loss
after applying $V$. Therefore
\[
 0\le N_a-\delta\sum_{j=1}^M f(b_j)
 \le k\delta+\sum_{i=1}^k\mathbb E(W_i-M\delta)_+ .
\]
Let $\delta\downarrow0$ with $M\delta\to\infty$.
Every $W_i$ is integrable, so the bound tends to zero.
This proves \eqref{tagexp}, including constant columns.

We now deduce \eqref{globaltype} from \eqref{tagexp} under Input~\ref{taginput}.
In \eqref{rankN} take output tags $(0,0)$ and column tags
$(a x_i,a\beta_i)$ with $a=1/L$. Dilating all positions
and weights by $L$ multiplies $\mathcal V_F$ by $L$ by
homogeneity. The horizontal positions become the original
$(\sigma e,0)$, and $L c_j(a x_i)=c_j(x_i)$ by change of
variables. Thus the resulting tensor has the form
\eqref{testtensor} with the following minor difference.

In \eqref{tagtensor} only the actual breakpoints of each
partition filtration carry letters in its sector. To pass to a common
list $E$, first distribute the column tag to each horizontal
leg with value at most $\sigma\log k\sum_{e\in E}e$ using
pair diagonals from the origin. Put a blank at a missing
breakpoint if its partition is trivial. In all other cases
the required word is the one at the next true breakpoint.

It is readable there and at the origin. For a fixed column
use the word on that sector and the blank elsewhere. Copy
this colour to the intermediate position without increasing the value by
\eqref{copyup} on a segment. Recombine locally using the
tags. The reverse operation is local deletion with blanks.
These operations preserve the weight at the origin. They
apply also on words with fixed endpoint counts, for which
the weight is constant.

In degree $n$ use the whole word of $n$ column indices
as colour. Its alphabet has size at most $k^n$.
For a missing nontrivial level $e$ of sector $i$, let $e'$
be its next true breakpoint. At both the origin and $e'$
read, at each of the $n$ coordinates, the observed word at
$e'$ if the column is $i$, and a blank otherwise. This
colour has zero copying increment at $e$, since the three
positions are collinear in the indicated order. At each
level keep the active observed word and the column index.
In the reverse direction that index selects exactly the
original slots, restoring the blanks at the other slots.
Thus the normalized increase is bounded by
$\sigma\log k\sum_{e\in E}e$, independently of $n$.

Thus the difference of weighted
values tends to zero for fixed $L$. Using \eqref{valsup}
and \eqref{tagrel} we obtain
\begin{equation}\label{innerN}
 \lim_{j\to\mathcal U} A_F(\beta)
       =r L\log\left(\frac{N_{1/L}}r\right).
\end{equation}
Here $r>0$ and the designated basis columns ensure positivity.

Write $f_0(b)=f(b)-r\mathbf1_{b<0}$. Since every basis
column is present, for suitable indices $i(k)$ we have
\[
 r-f(b)\le\sum_{k=1}^r
       \Pr(Z_{x_{i(k)}}< b-\beta_{i(k)}),\qquad
 f(b)\le\sum_i\Pr(Z_{x_i}\ge b-\beta_i).
\]
In particular $\e^{\max(b,0)}|f_0(b)|$ is integrable,
including degenerate variables. By \eqref{tagexp},
\[
 N_a=r+a\int_{\R}\e^{ab}f_0(b)\dd b
     =r+a J(V,x,\beta)+o(a)\quad(a\downarrow0).
\]
Substitution in \eqref{innerN} proves the desired limit.
The equality
at a jump of a degenerate filtration has no effect on this
integral.

\subsection{A one-sided estimate uniform in the shifts}
\sectionopening{In this subsection, we use \eqref{tagexp} to control the error in
\eqref{globaltype}~(\S\ref{types}) on compact sets of shifts.}

\additionalresult
\begin{proposition}[Uniformity on compact sets of shifts]\label{uniformrankintegral}
Assume Input~\ref{taginput}. Fix the partition filtrations and
a matrix with $r>0$ output coordinates containing every
standard basis column. Write $A_{j,L}=A_F$ in \eqref{valsup}
and $J_L=\lim_{j\to\mathcal U}A_{j,L}$. For every
compact set $K_0$ of shifts there is a constant $C_{K_0}$
independent of $L\ge2$ such that
\begin{equation}\label{uniformglobaltype}
 \begin{aligned}
 0\le J_L(\beta)-J(V,x,\beta)&\le C_{K_0}/L
                                      &&(\beta\in K_0),\\
 \lim_{j\to\mathcal U}\sup_{\beta\in K_0}
       |A_{j,L}(\beta)-J_L(\beta)|&=0
                                      &&(L\text{ fixed}).
 \end{aligned}
\end{equation}
Both conclusions include partition filtrations of variance zero.
\end{proposition}
\begin{proof}
Indeed $f(b)/r$ is the closed upper tail of a real random
variable $X_\beta$. It decreases from one to zero by the
basis and column bounds above. Left continuity follows since
the rank lost in a sum is at most the sum of the individual
losses. If $\|\beta\|_\infty\le B$ and $s>B$, then
\[
 r\Pr(|X_\beta|>s)\le
 \sum_i\Pr(Z_{x_i}\ge s-B)
       +\sum_{k=1}^r\Pr(Z_{x_{i(k)}}< B-s).
\]
Thus all exponential moments of $|X_\beta|$ are bounded
uniformly on $K_0$. Integration of the tail and
\eqref{tagexp} give
\[
 J=r\mathbb E X_\beta,\qquad
 N_a=r\mathbb E\e^{aX_\beta},\qquad
 J_L-J=rL\log\mathbb E\e^{(X_\beta-\mathbb E X_\beta)/L}.
\]

For the middle equality integrate $a\e^{ab}$ from
$-\infty$ to $X_\beta$ before taking the expectation.
Jensen gives the lower bound. With $W=X_\beta-\mathbb E X_\beta$
use $\e^u-1-u\le u^2\e^{|u|}/2$ and $\log v\le v-1$.
This gives the first line with
$C_{K_0}=(r/2)\sup_{\beta\in K_0}\mathbb E(W^2\e^{|W|})$.
In fact Taylor expansion with the same tail bound gives
\[
 J_L=J+\frac{r}{2L}\operatorname{Var}(X_\beta)+O_{K_0}(L^{-2}).
\]

Each affine function in the supremum for $A_{j,L}$ has
slope $r\gamma$ of $\ell^1$ norm $r$. Consequently the
functions and their pointwise limits are $r$-Lipschitz in
the maximum norm. Apply \eqref{innerN} simultaneously on
a finite $\eta$-net in $K_0$. The error elsewhere increases
by at most $2r\eta$, proving the second line. In particular
for each $L$ there is a set of $j$ in $\mathcal U$ on which
\[
 \sup_{\beta\in K_0}|A_{j,L}(\beta)-J(V,x,\beta)|
                              \le (1+C_{K_0})/L .
\]
For finitely many matrices and partition filtrations take the
intersection of these sets in $\mathcal U$. No rate in $j$ is needed.
\end{proof}\endgroup

For example take $\pi,\gamma$ from \eqref{finiteprimeall}
at such a pair $j,L$. If $\beta,\beta\pm t u\in K_0$,
$t>0$, put $E=(1+C_{K_0})/L$. Then
\begin{equation}\label{slopebracket}
 \frac{J(\beta)-J(\beta-tu)-2E}{t}
 \le r\gamma\cdot u\le
 \frac{J(\beta+tu)-J(\beta)+2E}{t}.
\end{equation}
Here the matrix and partition filtrations in $J$ are suppressed.
This follows by testing the same supporting vector at
both shifts. In particular, taking $t=L^{-1/2}$ gives
convergence to the directional derivative whenever the
two-sided derivative exists at an interior point. At a
corner the full supporting inequalities survive instead.
The common choice in \eqref{finiteprimeall} is essential
for retaining the prime estimate with these inequalities.

\subsection{Testing a subset of output coordinates}
\sectionopening{In this subsection, we apply Proposition~\ref{uniformrankintegral}
to submatrices. We use \eqref{uniformglobaltype} to estimate the deviation of the output masses
from the uniform distribution.}

Let $R,C$ denote the output and column sets. At $a=1/L$ use
the plain output tags at parameter zero and column tags
$(a x_i,a\beta_i)$. Denote their matrix rank by $N$,
and write $N_{I,D}$ for the rank with output coordinates $I\subseteq R$
and columns $D\subseteq C$ retained. Here an empty test
has rank zero. Thus $N=N_{R,C}=N_{1/L}>0$.

\begin{proposition}[Bounds for the two marginal masses]\label{rowcapacities}
Assume Input~\ref{taginput} and the basis condition of
Proposition~\ref{uniformrankintegral}. For the marginal
bounds alone use limits of the margins of any maximizing
sequence in \eqref{valsup}. For the accompanying prime
estimate assume also the hypotheses of
Proposition~\ref{uniformprimematrix} and take the common
matrix $\pi$ obtained there as a limit along a maximizing
sequence. The same sequence gives both margins.
Fix a compact set $K_{\rm sh}$ of shifts. For each $j,L$ and
$\beta\in K_{\rm sh}$ choose the two margins
$\alpha(j,L,\beta),\gamma(j,L,\beta)$ as above.
At fixed $L,\beta$ denote their respective limits along
$j\to\mathcal U$ by $\bar\alpha,\bar\gamma$.
Then for all $I\subseteq R$ and $D\subseteq C$,
\begin{equation}\label{tagcapacities}
 \begin{split}
 N-N_{R\setminus I,C}&\le N\bar\alpha(I)\le N_{I,C},\\
 N-N_{R,C\setminus D}&\le N\bar\gamma(D)\le N_{R,D}.
 \end{split}
\end{equation}
With $J_I=J(V_{I,C},x,\beta)$, $J_\varnothing=0$,
\[
 \bar\alpha(I)\le \frac{|I|}r+
   \frac{J_I-|I|J/r}{r L}+O_{K_{\rm sh}}(L^{-2}).
\]
Moreover, on a set of $j$ in $\mathcal U$ for each
sufficiently large $L$,
\begin{equation}\label{rowimprovement}
 \sup_{\beta\in K_{\rm sh}}\|\alpha-r^{-1}\mathbf1\|_1
                                      \ll_{K_{\rm sh}} L^{-1}.
\end{equation}

This order is best possible even for an identity matrix.
\end{proposition}
\begin{proof}
Lower the output parameters on $I$ from zero to $-u$,
$u>0$, denoting the new rank by $N(u)$. Before rescaling
in \eqref{innerN} this adds weight $Lu$ on each of
these output letters. Hence
\[
                   N(u)\ge N\exp(u\bar\alpha(I)).
\]
Indeed the same restriction of degree $n$ adds
$nLu\alpha(I)$ to the total weight, with the margin of
that restriction. Take the maximizing sequence first
and then the word limit. The conversion to the tensor
of \eqref{rankN} is unchanged since the extra weight
depends only on the output tag.

For the reverse estimate let $X$ be the sum of the
tagged column images before output tests, $K=K_0(0)$ and
$K'=K_0(-u)$. Put $Y=\operatorname{pr}_I X$.
Put $D_u=(K')^I\times K^{R\setminus I}\le K^R$ and
write $[S:T]=\dim(S\mid T)$ as in \eqref{tagrel}.
Additivity for the two nested tests gives
\[
 \begin{aligned}
 N(u)-N&=[X:D_u]-[X:K^R]=[X\cap K^R:D_u]\\
       &=[\operatorname{pr}_I(X\cap K^R):(K')^I]\\
       &\le [Y\cap K^I:(K')^I]
        =[Y:(K')^I]-[Y:K^I].
 \end{aligned}
\]
Indeed, on $K^R$ the kernel of projection to the coordinates
in $I$ modulo $(K')^I$ is $D_u$.
The last difference is $(\e^u-1)N_{I,C}$ by simultaneous
translation of the retained output parameters.
All the differences are computed in the finite image
of the joint tests. Divide by $u$ and decrease $u$
to zero.

The complementary output set gives the lower
bound. For the columns increase just the parameters
on $D$ by $u$. Modulo $K^r$ the corresponding partial
image increases from dimension $N_{R,D}$ to
$\e^u N_{R,D}$. Its sum with the unchanged columns
increases by at most the difference. Using the same types as
before gives the second line of \eqref{tagcapacities}.

Every nonempty output restriction retains a basis.
Thus \eqref{innerN} and \eqref{uniformglobaltype} give
\[
 N_{I,C}=|I|\exp\!\left(\frac{J_I+O_{K_{\rm sh}}(L^{-1})}
                                    {|I|L}\right)
         =|I|+\frac{J_I}L+O_{K_{\rm sh}}(L^{-2}).
\]
This proves the expansion. To retain the estimate before
the word limit take $u=1/L$. Use the two normalized
exponentials at finite $j$ tending to $N,N(u)$, directly
with the common breakpoint list as in \eqref{innerN}.
Their logarithms are $1/L$-Lipschitz in $\beta$ for
the maximum norm, by the type formula.

By a finite net
we may approximate both limiting logarithms to $L^{-2}$
on $K_{\rm sh}$ for every $I$ on one set in $\mathcal U$.
Hence on this set
\[
 \alpha(I)\le\frac{\log(N(u)/N)+2L^{-2}}u
       \le\frac{(\e^u-1)N_{I,C}}{uN}+\frac2L
       \le\frac{|I|}r+O_{K_{\rm sh}}(L^{-1}).
\]
Maximize the excess over $I$ to obtain half the norm
in \eqref{rowimprovement}. For the identity matrix with
zero partition filtrations the two bounds on $\bar\alpha(I)$ coincide,
giving $\bar\alpha_i=\e^{\beta_i/L}/\sum_j\e^{\beta_j/L}$.
For nonconstant shifts the coefficient of $1/L$ is
nonzero in at least one coordinate.
\end{proof}

For the prime comparison intersect the preceding set of
indices with the set in Proposition~\ref{uniformrankintegral}.
There $A_F$ has a common lower bound on $K_{\rm sh}$ by boundedness
of $J$ on $K_{\rm sh}$. In the proof of
Proposition~\ref{uniformprimematrix} one may therefore
use a common bound for $\|\beta\|_\infty$ and the same
lower bound for $A_F$ throughout. The resulting constants
are uniform on $K_{\rm sh}$, though the maximizing sequences
may depend on $\beta$.

In particular, on this set all $\alpha_a$ are positive for
large $L$. Normalize $w_{ai}=\pi_{ai}/\alpha_a$, so that
$\sum_i w_{ai}=1$ for each $a$. The two comparison estimates
following \eqref{finiteprimeall} and \eqref{rowimprovement}
give, for this same $w$,
\[
 \left\|\left(\sum_a w_{ai}\right)_i-r\gamma\right\|_1
       \ll_{K_{\rm sh}}L^{-1},\qquad
 \sum_p\log p\,(A_F-A_{F_p})\le E_V(w)+O_{K_{\rm sh}}(L^{-1}).
\]
The maximizing sequence here is for the global valuation.
The local suprema are tested on its terms.

\subsection{Elementary matrix rank laws}\label{taglaws}
\sectionopening{In this subsection, we derive the block inequality \eqref{tagblock} and the rules for outputs and inputs for the rank in \eqref{rankN}.}

We next justify finiteness and the matrix inequalities of
\eqref{rankN} on a fixed box.
Two rules for weighted values will be useful.
\begin{enumerate}
\item A grouped restriction cannot increase the weighted
value if every possible nonzero transition from a nonzero
source entry has target weight at most the source weight.
Fix the positions and the alphabets, and write $g$ for the value of the full diagonal per logarithm. Let $U$ be a nonzero
target type of degree $n$. Repeat its restriction $m$ times,
imposing the counts separately on successive blocks of
length $n$. With $N=mn$ and $d$ the sum of the sizes
of the source alphabets, there are at most $(N+1)^d$
source counts. Write $C$ for a source type in degree $N$
whose projected image is nonzero. Some nonzero source
entry then has a nonzero transition to the prescribed
target support, so $w(C)\ge m w(U)$. Thus
\[
 \begin{aligned}
 m(F(U)+w(U))
 &\le \max_C\{F(C)+w(C)\}+gd\log(N+1)\\
 &\le N\mathcal V_F(T,w)+gd\log(N+1).
 \end{aligned}
\]
Divide by $N$ and let $m\to\infty$ before varying
the alphabet, then take the supremum over $n,U$.

Grouping at coincident positions is allowed by the
same refinement of counts. The supremum over types is
unchanged on passing to coarser counts which still fix the
weight, by the argument following \eqref{valsup}.
\item For products on separate legs the weighted values add.
For two nonzero tensors on separate legs a full type in
degree $N$ factors into a type of each tensor, so its normalized
value is at most the sum of the two suprema. Conversely,
let $U_i$ have degree $n_i$ and take $N$ a common multiple.
The type of counts multiplied by $N/n_i$ restricts to
$U_i^{\otimes N/n_i}$ by imposing the original counts in
successive blocks. Both have weight $(N/n_i)w_i(U_i)$. Thus the product
of the enlarged types has normalized value at least
\[
 \sum_{i=1}^2\frac{F(U_i)+w_i(U_i)}{n_i}.
\]
Take the two suprema independently, then group any coincident
positions. This argument uses additivity of $F$ on nonzero
products.

For a sum $T=\sum T_i$ at
the same positions and weights, with $g$ the value of the
full diagonal per logarithm, we have for nonzero $T$
\begin{equation}\label{weightsum}
        \mathcal V_F(T)\le
   g\log\sum_{i:T_i\ne0}\exp(\mathcal V_F(T_i)/g)
                 \qquad(g>0).
\end{equation}
To see this, in a power group summands by the multiplicities
$n_i$ of the terms. Resolve each group further by full
counts within each term.

The contribution for the permutations
is at most $g\log(n!/\prod n_i!)$, by a common sector
diagonal. All other counts contribute $O(\log(n+1))$ in total
value, using the maximum bound for the sum. Adding the
common weight gives the following calculation.
Explicitly, repeat a fixed nonzero type of degree $n_0$
on $m$ successive blocks and set $N=mn_0$.
For fixed multiplicities $n_i$ and fixed internal counts,
one ordering gives a product of type tensors. A common
diagonal with $N!/\prod_i n_i!$ letters suffices to sum
over all orderings by permuting the coordinates at each leg
and then imposing the prescribed block counts. Writing $U$
for the original type, we obtain
\[
 m(F(U)+w(U))
 \le \max_{\sum n_i=N}
   \left(\sum_i n_i\mathcal V_F(T_i)
                +g\log\frac{N!}{\prod_i n_i!}\right)
       +O(\log(N+1)).
\]
Here zero summands are omitted, and the last term accounts
for the polynomial number of choices of internal counts
and multiplicities at fixed alphabets. Exponentiate after
division by $g$, use the multinomial formula, divide the
logarithmic inequality by $N$, and let $m\to\infty$.
In particular fixed positive scalar
normalizations of the exponential are harmless if the
same normalization is used on all terms.
\end{enumerate}

In particular, suppose a letter of size $m$ read on
$S$ is appended at the positions in $D$, with zero
additional weight. Write $v,v'$ for the weighted values
before and after copying. Then
\[
 0\le v'-v\le\big(g(S\cup D)-g(S)\big)\log m .
\]
The lower bound follows by erasing the copies. For the
upper bound fix any nonzero decorated type of degree $n$.
Forgetting the decorations in its counts gives an
original type of the same weight. On the latter copy
the entire word of $n$ letters, with at most $m^n$
possibilities, to the positions of $D$ in succession.
The bounds in \eqref{copyup} telescope. Projecting at
each receiving leg onto its prescribed joint counts
now gives precisely the decorated type. Divide by $n$
and take the supremum. In particular every copy inside
the convex hull of its readers is free.

\additionalresult
\begin{proposition}[Ranks of block triangular matrices]\label{triangulartags}
On a fixed box the rank $N$ of \eqref{rankN} is finite,
$N(0)=0$, and for compatible tags
\begin{equation}\label{tagblock}
 N\begin{pmatrix}A&D\\0&B\end{pmatrix}\ge
 N(A)+N(B)=N\begin{pmatrix}A&0\\0&B\end{pmatrix}.
\end{equation}
The permitted output and column operations do not increase $N$.
\end{proposition}
\begin{proof}
The zero rule follows from the definition.
For one output coordinate and one column with a nonzero coefficient
the unweighted value in \eqref{tagtensor} starts with the
endpoint diagonal of value $h_j$. At each of its two ends
append the chain as in \eqref{coarsechain}. Both endpoints
read the whole word. For each increment use just the two
endpoints and the preceding leg on the same chain as the
reading set. This gives
\[
 F(T_j)\le h_j+c_j(x)+c_j(y)
       +\tfrac14 h_j\sigma^2\big((\max E_x)^2+(\max E_y)^2\big)
\]
with empty maxima interpreted as zero.

The last term is
bounded. The weights cancel both $c_j$ terms. For finitely
many output coordinates and columns apply \eqref{weightsum} to their
separate entries. The full diagonal constant tends to one
since the positions lie within $O(\sigma)$ of the two endpoints.
Thus the normalized exponentials in \eqref{rankN} are
bounded and the limits exist. The zero partition filtration against
itself gives rank one at zero parameters.

The translation rules for $N$ follow by shifting all weights
on one side. Right multiplication by a rational matrix
$Q$ with $Q_{ii'}\ne0$ only when $x_i=x'_{i'}$ and
$h'_{i'}\le h_i$ cannot increase $N$. Use one copy of each
distinct partition filtration on the column side, with blank letters
when inactive, so changing among identical partition filtrations acts
only on the tag. Left multiplication has the corresponding
condition $y_k=y'_{k'}$, $t_k\le t'_{k'}$.

The choice of
one copy per partition filtration is equivalent to separate copies:
the active letter specifies its own slot in the latter
encoding. For the converse direction one may explicitly
send the tag from the endpoint to all the other positions
on that side. Its value tends to zero by \eqref{transportlegs}
applied to the extra copies. This permits either encoding
in the limit.
\proofstep{Block matrices}
For clarity, put $g_j$ equal to the full diagonal constant
on the union of the slots, padding each unused slot by a
single letter. Let $X_j,Y_j$ be the two normalized
exponentials in \eqref{rankN} for the diagonal blocks.
The normalized exponential for the block diagonal matrix
is at most
\[
 (X_j^{1/g_j}+Y_j^{1/g_j})^{g_j}
 \longrightarrow N(A)+N(B)
 \quad(j\to\mathcal U).
\]
Indeed the common subtraction of $h_j$ takes place
inside each term of \eqref{weightsum}, and $g_j\to1$.
The formula is continuous also at zero. No basis columns
are required in this rational rank comparison.

Conversely consider
a block upper triangular matrix. On a power of degree $n$
require the same number $l$ of first-block output and column
indices. This excludes every off-diagonal occurrence. Resolve
further by counts for the two diagonal blocks. We explain
how to make the sector readable even at a slot used by
only some of the tags of its block.

Before taking powers,
copy the output block bit to every non-endpoint output slot
and the column block bit to every non-endpoint column
slot. Retain the bit also on a blank letter. Call the
new weighted value $\widehat v_j$ and the old one $v_j$.

For the list of slots $D$ let $z_s$ be the position
and $o_s$ the endpoint on the same side. Then
\[
 0\le\widehat v_j-v_j\le
       (\log 2)\sum_{s\in D}|z_s-o_s|=o(1).
\]
For the lower bound erase the bits. For the upper bound
create each copy at its endpoint and use \eqref{transportlegs}
on the bit alone. In degree $n$ its alphabet has size
at most $2^n$. Project to the specified decorated counts
after moving the bits, starting with the corresponding
undecorated counts. All weights are unchanged. This
estimate also works for the displaced slots in
Section~\ref{eumodel}, where the error is $O(\rho+\sigma)$.

In the decorated tensor the output and column sector words
agree after the matching count restriction. At each leg
read this common word and separate the positions of the
two sectors in their natural order. This is an invertible
relabeling on the support.

The resulting tensor is the
product of the two specified type tensors and a diagonal
of size $\binom nl$ on all legs. Indeed every interleaving
is allowed and the coefficients are the products of
the two coefficients in that order.

The diagonal contributes at least $\log\binom nl$,
by restriction to the two endpoints. Fix $j$ and let
$U_i$ be a nonzero type restriction of degree $m_i$
on diagonal block $i=1,2$. Put
\[
 v_i=\frac{F(U_i)+w(U_i)}{m_i}-h_j,\qquad
 l=k_1m_1,\qquad n-l=k_2m_2 .
\]
At these
degrees one may select the repeated original counts
separately on each group of $m_i$ positions after
separating the sectors. This is a restriction on each
leg and preserves the total weight. The block bits are
constant within each sector. Hence
\[
 \widehat v_j-h_j\ge
 \frac{l}{n}v_1+\frac{n-l}{n}v_2+
             \frac1n\log\binom nl .
\]
Let $k_1,k_2\to\infty$ with $l/n\to\lambda\in(0,1)$.
By Stirling's formula~\cite[Eq.~(5.11.3)]{dlmf} the lower bound tends to
\[
 \lambda v_1+(1-\lambda)v_2
       -\lambda\log\lambda-(1-\lambda)\log(1-\lambda)
\]
for the chosen types. Taking
$\lambda=\e^{v_1}/(\e^{v_1}+\e^{v_2})$ gives
\[
 \exp(\widehat v_j-h_j)\ge \e^{v_1}+\e^{v_2}.
\]
Take the two suprema independently and then the
ultralimit in \eqref{rankN}. Since $\widehat v_j-v_j=o(1)$,
this gives the sum of the two ranks as a lower bound. A vanishing
block follows by projection.

This gives both the lower bound and equality for $D=0$.
\end{proof}\endgroup

\section{A realization by systems of linear equations}\label{tagsystems}
\sectionopening{In this section, we construct the relative dimensions in
\eqref{tagrel}. We first treat finite systems and then
pass to arbitrary tags. In this section $N$ can be
any function satisfying the block inequality of Proposition~\ref{triangulartags} and the output, column
and zero rules. All tests have output tags and all variables
have column tags. A permitted variable substitution or test
combination is one of the column or output operations above.}

In particular we use both assertions of \eqref{tagblock},
including equality on block diagonal matrices.  We require
finite nonnegative ranks on all finite lists, with repetitions.
In a substitution $J$ on variables we require
$J_{ij}\ne0\Rightarrow a'_j\le a_i$, and on output tests
$L_{ij}\ne0\Rightarrow b_j\le b'_i$.  These conditions are
stable under composition.  The proof also applies over $\Z$
when the matrix rules hold for integral coefficients and
every substitution is integral.

\subsection{Formal images of kernels}
\sectionopening{In this subsection, we use \eqref{tagblock}~(\S\ref{taglink}) to define the dimension of $X(\ker A)$ and compare such images by linear substitutions.}

First fix finite nonempty sets of column and output tags
$\mathcal C,\mathcal R$. For a fixed output list of tests
use a pair of matrices $(A,X)$ on common variables to
represent the image $X(\ker A)$. This notation is formal.
Assign it dimension
\[
             d(A,X)=N\binom A X-N(A).
\]
An empty matrix has rank zero. Permitted reversible operations
preserve $N$, including duplicating a group followed by
projection back.

We record the comparison rules.
\begin{enumerate}
\item Adding equations cannot increase $d$, since
\[
 N\begin{pmatrix}A\\B\\X\end{pmatrix}+N(A)
                   \le N\binom A B+N\binom A X .
\]
In the direct sum on the right use variables $(u,u+v)$
and subtract the two $A$ outputs. The tests on $u$ are
$A,B,X$, with an extra $Xv$ in the last one, and the
remaining test is $Av$. Apply \eqref{tagblock}.
\item Substitution of variables by $J$ gives
$d(AJ,XJ)\le d(A,X)$.

In the direct sum of
$\binom A X$ and $AJ$ use variables $(u+Jv,v)$ and
subtract the second $AJv$ from the first output. The
resulting block matrix satisfies
\[
 N\begin{pmatrix} A&0\\X&XJ\\0&AJ\end{pmatrix}
       \ge N(A)+N\binom{XJ}{AJ}
\]
by \eqref{tagblock}. Subtracting $N(A)+N(AJ)$ gives the claim.
\item Adding permitted combinations of equations to the
output does not change $d$. Combining output coordinates by a
permitted map cannot increase $d$.
\end{enumerate}
For permitted $J,H,L$ these rules give
\[
 BJ=HA,\quad YJ=X+LA
 \quad\Longrightarrow\quad d(A,X)\le d(B,Y).
\]
Indeed on $\ker A$ the substituted variables satisfy $BJ=0$
and $YJ=X$. Apply the substitution inequality. These
factorizations compose and hence define a preorder.

Addition and intersection in this order are given by
\begin{align*}
 (A,X)+(B,Y)&=\left(\begin{pmatrix}A&0\\0&B\end{pmatrix},
                                        (X,Y)\right),\\
 (A,X)\cap(B,Y)&=\left(
 \begin{pmatrix}A&0\\0&B\\X&-Y\end{pmatrix},(X,0)\right).
\end{align*}
These are the least upper and greatest lower bounds up to
mutual comparison. For the sum concatenate the substitutions
into a common upper bound.

For the intersection stack the two
substitutions from a common lower bound. The difference of
the outputs is a combination of the equations of that lower
bound, as required. Conversely the inclusions follow from
injections and projections. With $S,T$ denoting these images,
\[
 d(S+T)+d(S\cap T)=d(S)+d(T).
\]
Indeed the rank with the additional block of equations $(X,-Y)$ is the same
as with $(X,Y)$ by changing signs on the second group.
It cancels between the two differences. With $(X,0)$ also
present one obtains the two separate outputs by subtraction.

\subsection{The ambient space and the tests}
\sectionopening{In this subsection, we realize the relative rank in \eqref{tagrel}~(\S\ref{taglink}) by imposing coordinate equations on a common ambient image.}

Take one variable for each $c\in\mathcal C$ and one output
for each $b\in\mathcal R$. The ambient image $H$ has no
equations and output $J$ the all-ones rectangular matrix.
This is a matrix between \emph{different tags}. Ordinary
elimination between different tags is unavailable. Work in
the interval below $H$, and below its coordinate powers for
several outputs.

Define $U_c$ by retaining only variable $c$,
and $K_b$ by imposing that the $b$ component of $J$ vanish.
Both families are increasing. For $c\le c'$ place the old
variable at $c'$. For $b\le b'$ the equation at $b$ implies
the one at $b'$ by a permitted output map.

On a power of $H$ a rational coordinate matrix acts identically
on each output tag. Consequently the image of the $U_{a_i}$
under the columns $Q_i$ has, in coordinate $j$, the same
expression $\sum_i Q_{ji}u_i$ at every test. Applying $P_k$
and testing at $b_k$ therefore gives the equation
$\sum_i(PQ)_{ki}u_i=0$ at that tag. These are precisely
the conditions for membership in $\bigcap_k P_k^{-1}K_{b_k}$.

More explicitly, let $X$ have entries
$X_{(j,b),i}=Q_{ji}$ for $b\in\mathcal R$.
Select the $b_k$ copy of the output for the form $P_k$,
writing $L$ for the resulting map on the repeated coordinates.
Then $L$ is permitted and $LX=PQ$. The image in question
is $(0,X)$ and its intersection with the test kernels
is $(LX,X)$. Indeed, for a presentation $(A,Y)$ mapping
into $(0,X)$ write $Y=XJ_0+L_0 A$ by the defining
comparison. If $LY=H_0 A$, then
\[
              (LX)J_0=(H_0-LL_0)A ,
\]
so the same substitution gives a comparison with $(LX,X)$.
The converse follows by imposing the equations $LX$.
Consequently
\[
 d(0,X)-d(LX,X)
   =N(X)-N\binom{LX}{X}+N(LX)=N(b,a,PQ),
\]
since $LX$ is obtained by permitted combinations of the
outputs of $X$. Here all repeated coordinates carry their
own test types. No combination between distinct test
types has been used.

\subsection{Zero distance and completion}
\sectionopening{In this subsection, we identify images at distance zero and extend the dimension formula \eqref{tagrel}~(\S\ref{taglink}) to the completed lattice.}

Identify images at distance zero for
$\Delta(S,T)=d(S+T)-d(S\cap T)$. This is a pseudometric.
For example the one-sided loss $d(S+T)-d(T)$ satisfies
the triangle inequality by inserting a third image $Z$ in
the join and using
$d(S+Z+T)-d(Z+T)\le d(S+Z)-d(Z)$.
Adding the reverse inequality proves the assertion.
Join with a fixed term is nonexpanding by the same inequality,
and meet is nonexpanding by its dual.

In the quotient the
dimension is strict, and the lattice is modular since for
$S\le Z$ the inclusion $S+(T\cap Z)\le(S+T)\cap Z$
has equal dimensions on both sides. Images under rational
coordinate maps are nonexpanding as well. They preserve
joins, decrease dimension, and the loss of dimension is the
dimension of the intersection with the kernel by adjoining
the zero output equations, as above. Inverse images follow
by intersecting a graph with a coordinate condition and
projecting.

For clarity, if $S=(A,X)$, then $LS=(A,LX)$ and
$S\cap\ker L$ is represented by
$(\binom A{LX},X)$. Indeed a presentation mapping into
$S$ has output $XJ+H A'$ where $A'$ is its equation
matrix. If this output is killed by $L$ modulo its
equations, then $LXJ$ is a combination of $A'$ as well.
Thus the substitution factors through the augmented
equations. Conversely the augmented presentation satisfies
both constraints. Since adjoining $LX$ to $X$ leaves
the stacked rank unchanged, we have
\[
 d(S\cap\ker L)=
 N\binom A X-N\binom A{LX}=d(S)-d(LS).
\]
In particular $d(LS+LT)-d(LT)\le d(S+T)-d(T)$
by applying this identity to $S+T$ and $T$.

In this description the graph is a rational
image and powers use direct sums with additive dimension.
These constructions pass to metric completion. Monotone
families in a finite interval have limits by taking a
sequence approaching the supremum or infimum of dimensions
in the directed family of finite joins or meets. The
distance of comparable terms is their dimension difference.

Finally take an auxiliary ultrafilter $\mathcal V$ on triples
consisting of a finite set of column tags, a finite set of test
tags and a positive integer. Require all inclusion tails in
both sets and all upper tails in the integer. The numerical
ranks from $\mathcal U$ are already fixed. In the product put
\[
 d(S\mid T)=\lim_{\mathcal V}
      \big(d_i(S_i+T_i)-d_i(T_i)\big)\in[0,\infty].
\]
Use bottom or top at missing tags, respectively. Identify
mutual zero loss. The preceding comparisons and all relative
dimension identities on nested intervals pass to the limit
by addition of nonnegative quantities.

In particular every
finite test eventually has precisely its prescribed relative
dimension. Bounded intervals are complete.
Take representatives $D_i\le C_i$ for the endpoints
of the interval, replacing $D_i$ by $D_i\cap C_i$ if
necessary. Before forming the sets $E_k$ below, choose
each representative in this interval by
$X_i\mapsto(X_i+D_i)\cap C_i$. Its change in distance
is at most
\[
 d_i(D_i+X_i)-d_i(X_i)+d_i(X_i+C_i)-d_i(C_i),
\]
which tends to zero along $\mathcal V$.
Keep these representatives throughout.

Take a subsequence $S^j$ of a Cauchy
sequence with successive distances less than $2^{-j}$,
$j\ge1$. Write $\Delta_i$ for the distance at index $i$.
Let $E_k$ consist of those indices with integer
coordinate at least $k$ for which
\[
 \Delta_i(S_i^j,S_i^{j+1})<2^{1-j}\quad(1\le j\le k).
\]
Each $E_k$ belongs to the ultrafilter. At index $i$ take
$S_i^{k+1}$ for the largest $k$ with $i\in E_k$, and $S_i^1$
if there is no such $k$. The integer coordinate bounds $k$.
On $E_j$ the distance to $S_i^j$ is at most
$\sum_{\ell\ge j}2^{1-\ell}=2^{2-j}$.
Thus the resulting object is a limit of the given sequence.
In a finite interval an increasing family of finite partial
joins has a sequence of nested partial joins tending in rank
to its supremal rank. This sequence is Cauchy by additivity.
Adjoining any one further member has vanishing effect on
its limit, so the limit is the least upper bound. Reversing
the order gives the assertion for meets.

This proves the realization used in \eqref{tagrel}
for the matrix laws above. In a finite interval modulo $K$
all subsequent operations are understood in this quotient.

\Needspace{8\baselineskip}
\begin{lemma}[Rank subtraction on finite intervals]\label{tagfiniteinterval}
Write $[S:T]=d(S\mid T)$, allowing $+\infty$.
For a rational coordinate map $L$ and $T\le S$,
\[
 [S:T]=[LS:LT]+[S\cap\ker L:T\cap\ker L].
\]
For arbitrary $A,B$ the following estimates hold.
\[
 [LA:LB]\le[A:B],\qquad
 [L^{-1}A:L^{-1}B]\le[A:B]
\]
Here $A,B$ are in the domain for the first estimate and
in the target for the second. For $D\le C$ with
$[C:D]<\infty$, the interval $[D,C]$ has faithful
modular dimension $X\mapsto[X:D]$.

The map
\[
             X\longmapsto LX,\qquad
             [D,C]\longrightarrow[LD,LC]
\]
has right adjoint $Y\mapsto C\cap L^{-1}Y$ on these intervals.
In particular $L(C\cap L^{-1}Y)=Y$ for $LD\le Y\le LC$,
whereas $C\cap L^{-1}(LX)$ can strictly contain $X$.
\end{lemma}
\begin{proof}
At a finite stage, subtraction of the two identities
$d(X)=d(LX)+d(X\cap\ker L)$ gives the asserted sum for
nested objects. Apply it with $S=A+B$, $T=B$ to get
the first estimate. For the second take
$S=L^{-1}A+L^{-1}B$, $T=L^{-1}B$. Both contain
$\ker L$ and their images are respectively
$(A\cap\operatorname{im}L)+(B\cap\operatorname{im}L)$
and $B\cap\operatorname{im}L$. Use contraction by meet.
The image calculation follows by introducing one solution vector
for the input in each summand. The same solution vector gives
$L(C\cap L^{-1}Y)=LC\cap Y$.

These estimates descend under mutual zero loss. In
particular if $T\le S$ only in the limit, replace $T_i$
by $T_i\cap S_i$. The change has distance tending to zero
since it contributes $[T_i:S_i]$. Now the nested identity passes
as an addition of nonnegative numbers. For the interval
one may likewise take $D_i\le C_i$ and replace $X_i$ by
$(X_i+D_i)\cap C_i$. The resulting distance is at most
$[D_i:X_i]+[X_i:C_i]$, tending to zero.

Use the modular
identity at each index with $d_i(D_i)$ subtracted from
each dimension. All four resulting lengths are bounded
by $[C_i:D_i]$, bounded on a set in the ultrafilter.
They therefore yield the modular identity in the interval.
Strictness follows from the identification at zero loss.
On the indicated intervals the same finite-stage identities
and the two estimates give
\[
 LX\le Y\quad\Longleftrightarrow\quad X\le C\cap L^{-1}Y.
\]
\end{proof}

In particular, for any finite sum $C_0$ of tagged columns
and any finite meet $D$ of output kernels in a power, use
$C=C_0+D$. The length $[C:D]$ is the rank of the matrix
of their pairings by \eqref{tagrel}. This is finite even
if both $d(C)$ and $d(D)$ are infinite. Thus in passing
from such a system to equations on its quotient the
kernel calculation uses only finite lengths.

\subsection{Comparing realizations on a common set of tags}
\label{tagtransfer}
\sectionopening{In this subsection, we use the dimension difference in \eqref{presdimension} to compare two realizations of the same matrix ranks on their common generators.}

Fix $r$ output
coordinates and a finite list of output tests, written
as a matrix $P$ with output tags $b$. Put
$B=\bigcap_k P_k^{-1}K_{b_k}$. A presentation $S$ uses
variables with tags $a$, equations $A$ with output tags $c$,
and output $X$ with $r$ output coordinates, read modulo $B$.

\additionalresult
\begin{lemma}[Isometry on the generated intervals]\label{presentationisometry}
For the presentation above one has
\begin{equation}\label{presdimension}
 \dim S=N\left((c,b),a,\binom{A}{PX}\right)-N(c,a,A).
\end{equation}
Two realizations with equal matrix ranks on the given tags
therefore admit an isometry of their generated closures
matching the presentations and commuting with projections
to shorter output lists.
\end{lemma}
\begin{proof}
Apply the combined test to the product of the
variables and project the image onto the first group
of tests. The image of this projection has rank $N(c,a,A)$,
and its kernel consists of the outputs of the second
group under the first group of constraints.

Both ranks
are finite even when the product of the unrestricted
variables has infinite dimension. At a finite stage one
can equally use the formal image $(A,PX)$. The formula
therefore persists in the limit, with no subtraction
of infinite dimensions.

Put $M=\prod_i U_{a_i}$, $E=A^{-1}(\prod_j K_{c_j})$
and $D=X^{-1}B$. The relative image formula and
additivity give
\[
 [X(M\wedge E):B]=[M\wedge E:D]
                =[M:E\wedge D]-[M:E].
\]
The two terms on the right are the ranks of the finite
matrices $\binom A{PX}$ and $A$ on the listed tags,
respectively, by the definition of their realization.
For a coordinate map $X$ and an output subobject $B$ one has
\[
 [XZ:B]=[Z:X^{-1}B].
\]
Indeed $X(Z\wedge X^{-1}B)=XZ\wedge B$, and the two nested
inputs $Z$ and $Z\wedge X^{-1}B$ have the same intersection
with $\ker X$. Apply Lemma~\ref{tagfiniteinterval} to these
inputs. For $Z=M\wedge E$ use
\[
 [M:E\wedge D]=[M:M\wedge E]+[M\wedge E:M\wedge E\wedge D].
\]
Both matrix ranks are finite. To bound either one, use
one separate input and test for each nonzero entry,
duplicate variables of equal type and sum outputs of equal
type. The block diagonal equality and the two matrix
inequalities give the sum of the individual entry ranks
as an upper bound.

For another such presentation $T=(D,Y)$, form the
block equations $A\oplus D$ on disjoint variables and
use the output $(X,Y)$ for $S+T$. Adjoin the equations
$(PX,-PY)$ with tags $b$ and use $(X,0)$ for
$S\cap T$. In particular
\[
 \Delta(S,T)=2\dim(S+T)-\dim S-\dim T
\]
is determined by the matrix ranks. Matching presentations
therefore gives an isometry on their closures.

It is onto the corresponding
closure by completeness, preserves joins and meets,
and respects coordinate maps that descend to the chosen
quotients, by replacing $X$ by its composition with the
map. For a longer output test list the projection to
the shorter list is given on presentations by dropping
the additional output tests while retaining the equations.
It decreases distance by the image inequality of
Lemma~\ref{tagfiniteinterval}. Thus the isometry commutes
with these projections.
\end{proof}\endgroup

In a fixed finite interval the isometry of
Lemma~\ref{presentationisometry} also preserves arbitrary meets
of members of the generated closure.
Indeed choose finite subfamilies whose meet dimensions
approach the infimum and replace each by the union of
the first several subfamilies. Their meets converge
by the dimension difference formula.

Intersecting with
any one further member gives the same limit by minimality
of the limiting dimension, proving the assertion.
The dual argument applies to joins. This explains why
one may compute a cut such as \eqref{cuttag} using
a smaller set of partition filtrations whenever it contains all
the defining tags. No identification of arbitrary
subobjects in two ambient completions is required.
\section{Interpolation in the rank lattice}\label{tagsplit}
\sectionopening{In this section, we study interpolation in the rank lattice
under Input~\ref{euctag} by comparing the auxiliary ranks
in the lattice order.}

\begin{arithinput}[Euclidean tags]\label{euctag}
For each finite-dimensional real Euclidean space $E$ take
one system with tags $(\xi,c)\in E\times\R$ on both sides,
ordered by height at fixed vector. Require the matrix laws of
Section~\ref{taglaws} and their realization for all finite
lists and all rational matrices. With the other occurrences
fixed, require log-convexity in the pair $(\xi,c)$ at any one
occurrence of a nonzero matrix. The zero matrix has rank zero. Require also
\begin{equation}\label{taggauss}
  [U_\xi(c):K_\zeta(d)]=
        \exp(c-d+\tfrac12|\xi-\zeta|^2).
\end{equation}

In this section $[X:Y]=\dim(X\mid Y)$ before taking any
quotient. The dilation rules for simultaneous parameter shifts
on each side are required.
\end{arithinput}
Write $U(a)$ and $K(a)$ for a full tag $a$. Use $+$ or
$\vee$ for join and $\wedge$ for meet. For $s+t=1$, $s,t>0$,
a finite intersection $B$ of output kernels and a finite join
$T$ of column images we have
\begin{align}
 U(sa_0+ta_1)&\le U(a_0)+U(a_1)+B,\notag\\
 K(b_0)\wedge K(b_1)\wedge T&\le K(sb_0+tb_1).
 \label{tagchord}
\end{align}
Indeed adjoin the interpolating column to the two columns in
the calculation of the join modulo $B$ using the all-ones
matrix. At either endpoint the extra column duplicates one
already present. Log-convexity and monotonicity force equality
of ranks, hence inclusion. The argument for the output coordinates is dual.

Fix a sum $T$ of finitely many column images and a finite
meet $D$ of output kernels. In $[D,T+D]$ use the images
of columns modulo $D$ and of solutions of tagged equations.
Their finite joins and meets are presentations by
\eqref{presdimension}. In particular the intersection of
two images is obtained by testing the difference of their
outputs at each defining test of $D$. An equation imposed
before passage to the quotient retains its own test.
If a further test $Q$ contains $D$, append it to the
defining tests of $D$ and then project to the quotient by
$Q$ by Lemma~\ref{presentationisometry}. Simultaneous
translation of the input and output heights preserves all
these ranks. For the reverse order use the mutually inverse
length-preserving maps
\[
 [D,T+D]\longleftrightarrow[D\wedge T,T],\qquad
 X\longmapsto X\wedge T,\quad Y\longmapsto Y+D
\]
given by modularity.

The quotient is essential. In $\Q^2$ take
$D=\Q e_2$, $U=\Q e_1$, $V=\Q(e_1+e_2)$.
Then $(U+D)/D=(V+D)/D$ has dimension one, whereas
$((U\cap V)+D)/D=0$. Thus a meet taken before adjoining
$D$ cannot in general be recovered from the two images.

\subsection{An intersection estimate}
\sectionopening{In this subsection, we use \eqref{taggauss} and the interpolation inequalities \eqref{tagchord} to approximate the intersection of two column images modulo a finite meet of the test kernels.}

\begin{lemma}[Approximation by a finite meet]\label{tagmeetestimate}
Under Input~\ref{euctag}, take $s,t>0$ with $s+t=1$, set $a=sa_0+ta_1$ and let $B$ be a finite meet of output kernels. For every $\epsilon>0$ there exists a finite meet of output kernels
$B'\le B$ with
\begin{equation}\label{deepmeet}
 [(U(a_0)+B')\wedge(U(a_1)+B'):U(a)+B]\le\epsilon.
\end{equation}
\end{lemma}
\begin{proof}
First take a single target kernel $K(b)$ and provisionally
allow the target $K(b+1)$, where addition of a number to a
tag changes only the height.

Choose $b_i=b+a_i-a$, so that
$sb_0+tb_1=b$. Put
\[
 P_i(x)=U(a_i+x),\quad Q_i(x)=K(b_i+x),\qquad
 P(x)=U(a+x),\quad Q(x)=K(b+x).
\]
The three matched pairs have the same relative dimension
$v\e^{x-y}$ at heights $x,y$ by \eqref{taggauss}. The
crossed pairs have dimension at most $C\e^{x-y}$ for fixed
$C$. Write $D=Q_0(0)\wedge Q_1(0)\wedge Q(0)$.

Take integers $k\ge1$, $n>2k$, a mesh $0<\eta<1$ and
$H=k\eta$. Put $p=\lceil sn\rceil$, $q=\lceil tn\rceil$
and choose $\Lambda>n\eta+H$.
For $0\le i<p$ take $x=i\eta/s$ and form the increasing list
of pairs
\[
 X_i=\big(P_0(x)+P_1(x-H)+D,\quad
              Q_0(x)\wedge Q_1(x+H)\wedge(T+D)\big)
\]
where $T=P_0(\Lambda)+P_1(\Lambda)$ and $\Lambda$ exceeds
all the heights used in the two lists. Form $Y_j$, $0\le j<q$,
by interchanging indices $0,1$ and using $x=j\eta/t$.
For $Z=X_i$ or $Y_j$,
\[
 [Z_1:Z_2]\le v+(v+2C)\e^{-H}.
\] Indeed $D$
lies in both displayed kernels, the first component lies
in $T+D$, and the four individual comparisons give the bound.

For example, the four terms for $X_i$ are bounded by
\[
 v+C\e^{-H}+C\e^{-H}+v\e^{-2H}
 \le v+(v+2C)\e^{-H}.
\]
The same calculation applies to $Y_j$.
All entries lie in the square of the finite interval
$[D,T+D]$, since $[T:D]$ is bounded by the sum of six
single-tag ranks.

Merge the two increasing lists by lattice comparisons,
replacing two entries by their meet and join in the product
lattice. This cannot increase total rank loss since
\[
 [A\vee A':B\vee B']+[A\wedge A':B\wedge B']
                         \le [A:B]+[A':B'] .
\]
This follows by the dimension formula in the common finite
interval $[D,T+D]$, using
$(A\wedge A')\vee(B\wedge B')\le(A\vee B)\wedge(A'\vee B')$.
Number the merged entries $Z_m$ from zero.

In fact
\begin{equation}\label{mergebounds}
 \bigwedge_{i+j=m-1}(X_i\vee Y_j)
      = Z_m =
 \bigvee_{i+j=m}(X_i\wedge Y_j).
\end{equation}
Use bottom for negative indices and top at and beyond
the length of each list. To prove the second equality,
insert the $Y$'s in increasing order. Comparing a new
$y=Y_j$ from the largest slot down replaces slot $m$ by
$z_{m-1}\vee(z_m\wedge y)$, where $z$ was the merged
list before this insertion. Indeed the entry passed down
from the higher slots at $m$ is $z_m\wedge y$.

By induction, including the empty second list,
\[
 z_m=A\vee X_{m-j},\qquad
 A=\bigvee_{0\le i<j}(X_{m-i}\wedge Y_i)\le y .
\]
This also holds when $m$ is the past-the-end slot.
Modularity gives
\[
 z_m\wedge y=A\vee(X_{m-j}\wedge y),\qquad
 z_{m-1}\vee(z_m\wedge y)
 =A\vee(X_{m-j}\wedge y)\vee X_{m-1-j},
\]
since the earlier terms in $z_{m-1}$ are below $A$.
This is the required formula with second list length $j+1$.

For the first equality, for $-1\le k\le m$ one has
\[
 \bigwedge_{i=-1}^{k}(X_i\vee Y_{m-1-i})
   =Y_{m-1-k}\vee\bigvee_{i=0}^{k}(X_i\wedge Y_{m-i}).
\]
Start at $k=-1$. At each subsequent step the previous
join of intersection terms lies below $X_k$, and
$Y_{m-1-k}\le Y_{m-k}$. Apply modularity twice and
finish at $k=m$. Thus no distributive law on the full
lattice is required.

For $k+1\le m\le n-k$ put $u=(m-1)\eta$ and
$W=(P_0(u)+D)\wedge(P_1(u)+D)$. Then
\[
                 P(u)+W\le (Z_m)_1,\qquad (Z_m)_2\le Q(m\eta).
\]
For $i+j=m-1$ in range the two heights have weighted
mean $u$. The column chord gives $P(u)$ in the join
and the larger height gives $W$. The boundary term
$X_m$, if present, contains $W$ in its first component,
and its two column heights have weighted mean
\[
 m\eta/s-tH=u+\eta\big(1+t(m/s-k)\big)\ge u .
\]
The other boundary is symmetric. Terms equal to the top
impose no further condition since $P(u)+W\le T+D$.

For $i+j=m$ in range the test heights $i\eta/s,j\eta/t$
have weighted mean $m\eta$. For the two corresponding
kernels $Q'_0,Q'_1$ we have
\[
 (T+D)\wedge Q'_0\wedge Q'_1
 =D+(T\wedge Q'_0\wedge Q'_1)\le Q(m\eta)
\]
by modularity and \eqref{tagchord}. If $j\ge q$ the
largest possible term is $X_{m-q}$, provided $m\ge q$.
With $i=m-q$, the two tests in $X_i$ have weighted mean
$i\eta/s+tH$ and
\[
 m\eta-i\eta/s-tH
 =\frac{\eta}{s}(q-tm-stk)
 \ge\frac{\eta t}{s}(n-m-sk)\ge0 .
\]
Use the same chord and monotonicity. Interchange the
lists for $i\ge p$. Both indices cannot reach their
upper bounds since $m<n\le p+q$.
These comparisons give the two assertions by
\eqref{mergebounds}.

The rank loss of this slot is therefore at least
\[
 v\e^{-\eta}+[W:P(u)+Q(u+\eta)] .
\]
Here $D\le Q(u+\eta)$ and the meet defining $W$ is taken
after adjoining $D$. With $\pi$ the projection modulo
$Q(u+\eta)$ the quantity to be translated is
\[
 [W:P(u)+Q(u+\eta)]
 =\dim(\pi W+\pi P(u))-\dim\pi P(u).
\]
Take $z_0,z_1$ with the tags of $P_0(u),P_1(u)$ and impose
$z_0-z_1=0$ at each of the three output tags defining $D$.
Retain $z_0$ modulo $Q(u+\eta)$. This gives $\pi W$ since
$D\le Q(u+\eta)$. For $\pi W+\pi P(u)$ retain instead
$z_0+z$ with $z$ an independent variable of the tag of
$P(u)$. In \eqref{presdimension}, translating all input,
equation and output heights by $-u$ multiplies each of
the two ranks by $\exp(-u+u)=1$.

By averaging, for some such slot the bracket is at most
\[
 \frac{n+2}{n-2k}\big(v+(v+2C)\e^{-k\eta}\big)-v\e^{-\eta}.
\]
The displayed bound is the sum
\[
 v(1-\e^{-\eta})+(v+2C)\e^{-k\eta}
 +\frac{2k+2}{n-2k}\big(v+(v+2C)\e^{-k\eta}\big).
\]
Choose $\eta$ small, then $k$ large and finally $n$
large so that each term is at most $\epsilon/3$.
By simultaneous height translation the bracket equals
\[
 [(P_0(0)+D_-)\wedge(P_1(0)+D_-):P(0)+Q(\eta)],
 \qquad D_-=Q_0(-u)\wedge Q_1(-u)\wedge Q(-u).
\]
Since $D_-\le Q(0)\le Q(\eta)\le Q(1)$, this proves the
one-kernel assertion with target $K(b+1)$. Start one
unit lower to obtain the assertion for $K(b)$.

For a general $B$, set $S=U(a_0)+U(a_1)+U(a)$ and
$K_R=K_0(-R)$. We have $[S\wedge K_R:B]\to0$.
Indeed for a constituent $K_\zeta(d)$ of $B$, the output chord
at the midpoint implies
\[
 S\wedge K_R\wedge K_{2\zeta}(2d+R)\le K_\zeta(d).
\]
The remaining error is $O(\e^{-R})$ by \eqref{taggauss}.
Sum over constituents. Apply the one-kernel estimate to
$K_R$, intersect the resulting source meet also with $B$
and $K_R$, and call it $B'$. Inside $S+B'$ the target
$U(a)+K_R$ cuts out $U(a)+(S\wedge K_R)+B'$ by modularity.
Replacing this by $U(a)+B$ contributes at most $[S\wedge K_R:B]$.
This proves \eqref{deepmeet}.
\end{proof}

\subsection{Splitting an image}
\sectionopening{In this subsection, we apply \eqref{deepmeet} to split a column image into its intersections with two images at symmetric parameters.}

\additionalresult
\begin{lemma}[Splitting at symmetric tags]\label{symmetrictags}
Under Input~\ref{euctag}, let $B$ be a finite meet of output kernels
and write $U_w^B=U(w)+B$. For all full tags $a,v$ one has
\begin{equation}\label{splitimage}
 U_a^B=(U_a^B\wedge U_{a+v}^B)+(U_a^B\wedge U_{a-v}^B).
\end{equation}
The height component of $v$ may have either sign.
\end{lemma}
\begin{proof}
Fix $\eta>0$ and an integer $k\ge1$. Choose a single $B'\le B$
in \eqref{deepmeet} for the finitely many pairs
$a+v+i\eta,a-v-i\eta$, $-k\le i\le k$, with midpoint $a$,
using error $\delta$ for each. Put
\[
 P_i=U(a+v+i\eta)+B',\qquad Q_i=U(a-v-i\eta)+B'.
\]
Then $P_i$ increases and $Q_i$ decreases.
The midpoint of the two tags defining $P_i,Q_{i+1}$
is $a-\eta/2$, so for $-k\le i<k$ the chord and
monotonicity give
\[
 U(a-\eta)\le U(a-\eta/2)\le P_i+Q_{i+1}.
\]
It follows that
\[
 U(a-\eta)\le P_{-k}+
          \sum_{i=-k+1}^{k-1}(P_i\wedge Q_i)+Q_k .
\]
Indeed intersect successive bounds, using
$(A+Q_i)\wedge(P_i+Q_{i+1})
=A+(P_i\wedge Q_i)+Q_{i+1}$ for $A\le P_i$ and
$Q_{i+1}\le Q_i$. This identity follows by two modular laws.
Each middle term is below $U_{a+v}^B$ or $U_{a-v}^B$
according to the sign of $i$. Its loss relative to the
right side of \eqref{splitimage} is at most $\delta$ by
\eqref{deepmeet}. Denote the right side of \eqref{splitimage}
by $D$.
Indeed, for $i\le0$ put $X=P_i\wedge Q_i$.
As $X\le U_{a+v}^B$ we have
\[
 [X:D]\le [X:U_a^B\wedge U_{a+v}^B]
          =[X:U_a^B]\le\delta .
\]
Use $U_{a-v}^B$ instead for $i\ge0$.
Since $B'\le B\le D$, the two remaining losses satisfy
\[
 [P_{-k}:D]+[Q_k:D]
 \le\e^{-k\eta}\big([U(a+v):B]+[U(a-v):B]\big).
\]
Consequently
\[
 [U(a-\eta):D]\le (2k-1)\delta+O(\e^{-k\eta}).
\]
Let $\delta\downarrow0$, then $k\to\infty$, then $\eta\downarrow0$.
Height scaling gives $[U(a-\eta):B]\to[U(a):B]$,
so $[U(a):D]=0$ and \eqref{splitimage} follows.
For the dual statement reverse the order, interchange
columns and kernels and negate heights. The directed
rank becomes $[X:Y]^\vee=[Y:X]$. The two chord
inequalities interchange and \eqref{taggauss} is unchanged.
We check the simultaneous height translation used in
the proof of \eqref{deepmeet}. In the original order
the dual bracket has the form
\[
 [Y:W],\qquad
 W=(T\wedge K_0)+(T\wedge K_1),\qquad
 Y=K'\wedge U,\quad U\le T ,
\]
where $T$ is a finite sum of columns, $U$ is a column
and $K_0,K_1,K'$ are tagged kernels. Indeed the
dual denominator is $T$ and the dual test at height
$u+\eta$ is contained in $T$ in the original order.
Put $E=K_0\wedge K_1$. Since $E\wedge T\le W\le T$,
modularity gives $(W+E)\wedge T=W$, whence
\[
 [Y:W]=\dim((Y+W+E)/E)-\dim((W+E)/E).
\]
In both terms impose the indicated kernel equations
on the variables for $T$ or $U$ before reading the
output modulo $E$. Formula~\eqref{presdimension}
therefore proves invariance under the common height
translation. This proves the dual splitting inside
any finite join of column images.
Explicitly, let $K=K(a)$, $K_\pm=K(a\pm v)$ and take
any finite sum $T$ of columns. The reversed assertion is
\[
 T\wedge K=
 \big((T\wedge K)+(T\wedge K_+)\big)
 \wedge\big((T\wedge K)+(T\wedge K_-)\big).
\]
Under the interval isomorphism $Y\mapsto Y+K$ from
$[T\wedge K,T]$ to $[K,T+K]$, this gives
\[
 \big((T\wedge K_+)+K\big)\wedge
 \big((T\wedge K_-)+K\big)=K.
\]

\end{proof}\endgroup

\section{Gaussian coordinates in the finite interval}\label{gausstags}
\sectionopening{Under Input~\ref{euctag}, we derive the Gaussian law
of the cuts by finite decompositions.}

Put $K=K_0(0)$ and write
$V(a)=(U(a)+K)/K$. For a vector $e$ and $b\in\R$ define
\begin{equation}\label{raycut}
 C_e(b;a)=\bigwedge_{y\ge0} V(a+y(e,-b)).
\end{equation}
The meet is taken in $V(a)$, which has finite dimension
$\exp(a_h+|a_\xi|^2/2)$ for $a=(a_\xi,a_h)$. The cut
decreases with $b$ and is left continuous. Indeed passage
to the meet over $b'<b$ commutes with the meet over $y$,
and height continuity for each $y$ follows from the displayed
dimension. The following two statements are essential:
\begin{align}
 C_e(b;a)+C_{-e}(-b;a)&=V(a),\label{raycover}\\
 \left(\sum_i C_e(b;a_i)\right)
   \wedge\left(\sum_j C_{-e}(-b';a'_j)\right)&=0
                          \qquad(b'<b).\label{raysep}
\end{align}

For \eqref{raycover} take any two finite lists of nonnegative
parameters in the two meets, including zero, and let $x$
exceed both lists. For $y>0$ apply
Lemma~\ref{tagmeetestimate} to $a,a+x(e,-b)$ at the
fraction $y/x$ on the first list and to $a,a-x(e,-b)$
on the second, with target kernel $K$. At $y=0$ the
required inclusion holds already, since each endpoint
intersection is contained in $U(a)+K$ when $B'\le K$.
A common smaller meet $B'$ works since shrinking it can
only decrease the source.

By Lemma~\ref{symmetrictags}
modulo $B'$ the sum of the two endpoint intersections contains
$U(a)$. On passing modulo $K$ their losses relative to the
finite meets are at most the sums of the individual errors
by subadditivity of loss against an intersection. Let the
errors decrease to zero, then approximate the full meets
by finite ones in dimension. This proves \eqref{raycover}.

For \eqref{raysep} fix $b'<m<b$ and use the tests
$K_\pm=K_{\pm ye}(\mp ym)$ for $y>0$. Let $T$ be the sum
of the raw column images with tags
$a_i+y(e,-b),a'_j+y(-e,b')$. For the first group,
\[
 [U(a_i+y(e,-b)):K_+]=
       \exp((a_i)_h+|(a_i)_\xi|^2/2-y(b-m)).
\]
For the second group the analogous rank loss against $K_-$
decays as $\e^{-y(m-b')}$. The dual of \eqref{splitimage}
gives
\[
       ((T\wedge K_+)+K)\wedge((T\wedge K_-)+K)=K .
\]
Indeed the dual identity holds first in $[T\wedge K,T]$.
The isomorphism $X\mapsto X+K$ takes it to the displayed
identity in $[K,T+K]$. If $A_\pm$ denote the two sums
of cuts and $G_\pm$ the corresponding sums of raw columns,
put $L_\pm=((T\wedge K_\pm)+K)/K$. Then
\[
 \dim(A_+\wedge A_-)
 \le [A_+:L_+]+[A_-:L_-]
 \le [G_+:K_+]+[G_-:K_-] .
\]
The first inequality uses $L_+\wedge L_-=0$ and the
second uses the contraction under projection modulo $K$.

Each sum in \eqref{raysep} lies in the image modulo $K$
of its corresponding group. Replacing that group by its
intersection with the indicated test contributes at most the sum
of the exponentially small relative dimensions above.
The dimension of the intersection is therefore zero in
the limit.

\subsection{Simultaneous cuts}
\sectionopening{In this subsection, we use the splitting formula \eqref{splitimage}~(\S\ref{tagsplit}) to decompose a finite sum of images simultaneously along several cuts of the form \eqref{raycut}.}

Fix a direction $e$ and a finite sum $H=\sum_iV(a_i)$.
Put
\[
 H^+(b)=\sum_i C_e(b;a_i),\qquad
 H^-(b)=\sum_i C_{-e}(-b;a_i).
\]
Call $b$ regular for this sum if both dimensions are
continuous there. The exceptional set is countable by
monotonicity. For $b'<b$, \eqref{raysep} gives
$H^+(b)\wedge H^-(b')=0$. Letting $b'\uparrow b$ and
using \eqref{raycover}, we obtain at every regular $b$
\[
 H=H^+(b)+H^-(b),\qquad H^+(b)\wedge H^-(b)=0.
\]
For any subsum $L$ of $H$ we have
$L=L^+(b)+L^-(b)$ with $L^\pm(b)\le H^\pm(b)$.
The modular law gives $L\wedge H^\pm(b)=L^\pm(b)$.

For fixed regular $b$ write $P=H^+(b)$, $Q=H^-(b)$.
The objects $D\le H$ satisfying
\[
                  D=(D\wedge P)+(D\wedge Q)
\]
form a closed sublattice. Indeed the map
$(A,B)\mapsto A+B$ for $A\le P$, $B\le Q$ preserves
joins and recovers the two entries by intersection.
It preserves meets as well, since the sum of the two
componentwise meets is contained in the ambient meet
and has its dimension by the dimension formula.
Closedness follows by continuity in rank distance.

Let $D\le H$ be any finite expression in joins and
meets of images $V(a)$, allowing additional tags.
Adjoin those images to $H$ to obtain a finite sum $H'$.
Take $b_j\uparrow b$ regular for both sums.
The decomposition for $H'$ at $b_j$ splits $D$, since
it splits every image in this expression. Restriction
to $H$ therefore gives
\[
 D=(D\wedge H^+(b_j))+(D\wedge H^-(b_j)).
\]
Both components of $H$ converge in rank distance at
$b$ by regularity. Thus $D$ splits at $b$.
In particular this holds for cuts in any other
direction based at a summand of $H$, by taking finite
meets containing the initial constraint $y=0$ and
passing to their limit inside that summand.

For finitely many regular cuts on $H$ split successively
by their two components. Each old cell is an intersection
of preceding components and so splits under the next cut.
The new cells sum to $H$ and their dimensions add to
$\dim H$. Hence they form a direct decomposition. A join
of cells has the sum of their dimensions, and the meet
of two such joins is the join of the common cells by
the dimension formula.

We shall also use the restriction inequality
\[
 C_e(b;a)\wedge V(a')\le C_e(b;a') \qquad(b\in\R).
\]
At a regular level of $V(a)+V(a')$ this follows by
restriction of its positive component to $V(a')$.
Approximation from below by such levels and left
continuity prove the inequality at every $b$.
\subsection{The joint Gaussian law}
\sectionopening{In this subsection, we compute the moment generating function \eqref{mgftag} and identify the covariance of the variables defined by the cuts in \eqref{raycut}.}

On $V(0)$ of mass one define a real variable $X_e$ by
the decreasing cuts $C_e(b;0)$. Their dimensions tend to
zero at $+\infty$ by taking $y=1$ in \eqref{raycut}, and
to one at $-\infty$ by \eqref{raycover}.

For any finite
list of directions the dimensions of intersections give
joint upper probabilities. Indeed on finite meshes of
regular thresholds the component dimensions are nonnegative,
sum to one and are consistent under coarsening. Use a
countable dense set of regular thresholds in each coordinate
and take the consistent probability on the resulting nested
finite partitions.

The tail estimates give finite coordinates
almost surely, and left continuity yields the closed upper
probabilities at all real thresholds. Equivalently the
probability on the countable product is obtained by extending
the cylinder masses, which are countably additive on the
cylinder algebra by compactness of the product of finite sets.

More explicitly, take an increasing sequence of finite sets
of regular thresholds with dense union in each coordinate.
On the inverse limit of their finite partitions let $X_e$
be the supremum of the thresholds at which the positive
component was selected. The consistency of the partitions
follows by splitting each old cell with each new cut.
For thresholds $t_{ij}\uparrow t_i$ from the dense sets,
\[
 \Pr\{X_{e_i}\ge t_i\ (1\le i\le m)\}
 =\lim_j\dim\bigcap_{i=1}^m C_{e_i}(t_{ij};0)
 =\dim\bigcap_{i=1}^m C_{e_i}(t_i;0).
\]
Indeed a selected positive component forces selection
at every smaller threshold. Taking the increasing
approximations strictly below $t_i$ retains an atom
at $t_i$. This description also proves consistency under
enlargement of the finite list of directions.

Fix $r>0$. Choose mesh endpoints regular for the
$e$ decompositions of $V(0)$ and $V(re,0)$.
They are regular also for every $V(0,c)$, since
translating all column heights by $c$ multiplies the
dimensions of both cuts by $\e^c$. This follows on
finite meets by \eqref{presdimension} and then by
approximation. The law on $V(0)$ is unchanged since
all closed upper probabilities are fixed by \eqref{raycut}.
For each mesh interval $[b,b')$ put
\[
 V(a)_{[b,b')}=C_e(b;a)\wedge C_{-e}(-b';a).
\] Then
\begin{equation}\label{cellsandwich}
 V(0,rb)_{[b,b')}\le V(re,0)_{[b,b')}
                   \le V(0,rb')_{[b,b')}.
\end{equation}
In fact the positive cut of $V(0,rb)$ lies in $V(re,0)$
by taking $y=r$. The negative cut of $V(re,0)$ at $b'$
lies in $V(0,rb')$ by taking the same $y$.

For either inclusion, once a cell lies in the target
image, apply the restriction inequality of the preceding
subsection to both defining cuts. Here $V(\xi,c)$
abbreviates $V((\xi,c))$.
Scaling column heights shows that the dimension of the cell in $V(0,c)$
is $\e^c\Pr(b\le X_e<b')$. Sum \eqref{cellsandwich} over
a doubly infinite locally finite mesh of gaps at most
$\delta$. The two tails in $V(re,0)$ vanish by the same
$y=1$ comparison as on $V(0)$. Hence the lower and upper
exponential sums bound both $\mathbb E\e^{rX_e}$ and
$\dim V(re,0)$, and differ by a factor at most $\e^{r\delta}$.

Let $\delta\downarrow0$ to get
\begin{equation}\label{mgftag}
            \mathbb E\e^{rX_e}=\exp(r^2|e|^2/2).
\end{equation}
Choose a countable dense set of $b$ regular for $e$
with $-b$ regular for $-e$. In their joint law the
events $\{X_e\ge b\}$ and $\{X_{-e}\ge-b\}$ are
complementary up to null sets by the direct decomposition.
Outside the union of these null sets, density gives
$X_{-e}=-X_e$. This also covers the zero direction,
for which the level zero itself is excluded from the
regular set.
This extends \eqref{mgftag}
to all real $r$, identifying the centered normal law of
variance $|e|^2$, including the point mass at zero.

We next prove additivity in the direction $e$.
Fix $b,b'$ and $y\ge0$, and put $a_y=(ye,-yb)$.
By the restriction inequality,
\[
 V(a_y)\cap C_{e'}(b';0)\le C_{e'}(b';a_y).
\]
Applying \eqref{raycut} twice gives
\[
 C_e(b;0)\cap C_{e'}(b';0)
 \le C_{e'}(b';a_y)
 \le V(y(e+e'),-y(b+b')) .
\]
Take the meet over $y\ge0$ to obtain the cut at $b+b'$
in direction $e+e'$. In the joint law of these three
directions intersect the resulting implications for
rational $b,b'$. Thus $X_e+X_{e'}\le X_{e+e'}$ almost
surely. The difference has mean zero, so equality holds.
Rescaling $y$ gives
$X_{\lambda e}=\lambda X_e$ for $\lambda>0$. Together with
$X_{-e}=-X_e$ this yields, for every finite list,
\[
 \sum_i c_iX_{e_i}=X_{\sum_i c_i e_i}\quad\text{a.s.},\qquad
 \mathbb E X_e X_{e'}=\langle e,e'\rangle
\]
by polarization of the variance. For each fixed $c=(c_i)$, the projection
$\sum_i c_i X_{e_i}$ is centered normal with variance
$\|\sum_i c_i e_i\|^2$, with the point mass at zero in the
degenerate case. The joint law is therefore Gaussian by the
Cram\'er--Wold theorem~\cite{cramerwold}.
For each fixed coefficient vector we may adjoin the
finitely many intermediate sums to the list. Restriction
recovers the original joint law, since the upper probabilities
are unchanged. The exceptional null set may depend on the
coefficient vector. Evaluating the characteristic function
at each vector separately suffices.

In the zero direction
$C_0(b;0)$ is the entire interval top for $b\le0$ and
zero otherwise.

\subsection{Transfer from nonnegative rays}
\sectionopening{In this subsection, we determine which matrix comparisons on nonnegative rays suffice to recover the joint Gaussian law \eqref{normalrank}~(\S\ref{degrees}) and the dimension formula \eqref{cutstrip}.}

Suppose that in a matrix rank system the tests with
nonnegative dilations of partition filtrations $x_i$ on both sides agree
for all matrices and all heights with the corresponding
tests at vectors $a e_i$, $a\ge0$, in a system satisfying
Input~\ref{euctag}. Then the conclusions about $S_{x_i}$
transfer back even though the original system may have
no negative rays. Indeed every finite intersection in
\eqref{cuttag} has a presentation by testing differences
modulo $K$, and the images of finite sums under column
matrices have the same kind of presentation.

The difference in \eqref{presdimension} uses only the specified
rays and the zero tag. Apply Lemma~\ref{presentationisometry}
and approximate each meet by finite meets in rank distance.
We obtain the following conclusions.
\begin{enumerate}
\item The first condition of Input~\ref{taginput} follows
for each such partition filtration, with variance $|e_i|^2$. For a common
chain with Gram entries $\int\lambda_{x_i}\lambda_{x_j}\dd h$
this gives \eqref{normalrank}.
\item In one such family the strip formula
\eqref{cutstrip} holds. Indeed take simultaneous cells for
the thresholds in the columns and decompose $B(c)$ and
$B(c')$ on them.

Choose the thresholds regular for the sum $B(c)+B(c')$.
By restriction, if $D$ is a cell in $B(c)$, its counterpart
in $B(c')$ is $D\wedge B(c')$. For a cell of normalized
mass $p$ these dimensions are $p\e^c$ and $p\e^{c'}$,
respectively, by common height translation of the defining
finite presentations and passage to the limit.

In a cell with active columns $I$ the
rank contributed by the sum is the cell dimension times
$\operatorname{rank}_{\Q} V_I$, by rational change of basis.
Adjoining $B(c')^r$ gives this rank on the quotient cell
and full rank on the smaller cell. Summation gives the
formula. Limits from regular thresholds are allowed by
left continuity.
\end{enumerate}
This last argument alone does not handle a matrix whose
columns run over unrelated chains.

We next isolate the additional identity needed there.
\proofstep{The derivative at zero and the strip identity}
We compute the derivative in \eqref{innerN} and characterize
equality with the integral of the original ranks.

\begin{theorem}[The derivative of the normalized rank]\label{thininterval}
Use the rank realization of Section~\ref{tagsystems} with common
height scaling, and suppose the Euclidean comparison just
proved holds on each separate ray. Let $V\in M_{r,k}(\Q)$
have rank $r>0$. In the notation of \eqref{cutstrip} and
\eqref{tagexp} put
\[
 \begin{aligned}
 F_b(h)&=[Y(b,0):B(-h)^r],\qquad h\ge0,\\
 g(b)&=\inf_{h>0}\frac{F_b(h)}{1-\e^{-h}},
 &J_g&=\int_\R\big(g(b)-r\mathbf1_{b<0}\big)\dd b .
 \end{aligned}
\]
Then the infimum is the limit as $h\downarrow0$. These
limits are the ranks of sums of steps in a single
mass-one space for all lists. The marginal laws are unchanged.
On any collection of rays for which the Euclidean comparison
holds jointly, the joint laws are unchanged as well. One has
\[
  N_a\ge\int_\R a\e^{ab}g(b)\dd b\quad(a>0),\qquad
  \lim_{a\downarrow0}\frac{N_a-r}{a}
       =\lim_{a\downarrow0}\frac r a\log(N_a/r)=J_g .
\]

For this list the derivative equals the integral with $f$
in place of $g$ if and only if \eqref{cutstrip} holds at
every level and every pair of heights.
\end{theorem}
\begin{proof}
The dimensions of finite sums, meets and their images scale by
$\e^c$ on translating all column heights by $c$, by
\eqref{presdimension} with plain output tests. This holds also
for the defining meets by continuity in the finite intervals.

Since $Y(b,-h)\le Y(b,0)\cap B(-h)^r$, modularity gives
\[
 F_b(h+k)\ge F_b(h)+\e^{-h}F_b(k),\qquad
 0\le F_b(h)\le (1-\e^{-h})f(b).
\]
For fixed $H>0$, take $n=\lfloor H/h\rfloor$. Thus
\[
 (1-\e^{-nh})\,\frac{F_b(h)}{1-\e^{-h}}\le F_b(H).
\]
Take the upper limit as $h\downarrow0$, then the infimum
over $H$. This proves the limit assertion and $g\le f$.

Use the images of $S_x(0,t)$ in $B(0)/B(-h)$, dividing
all dimensions by $1-\e^{-h}$. In that quotient the
rank of the sum is precisely the ratio defining $g$.
On a single ray, the strip calculation for one column gives
\[
 \dim S_x(0,t)-\dim\big(S_x(0,t)\cap B(-h)\big)
     =(1-\e^{-h})\Pr(Z_x\ge t).
\]
Thus the normalized marginal tails are unchanged for every $h$. Take the metric
ultraproduct for $h=1/n$, simultaneously in all powers,
as in the construction preceding Lemma~\ref{tagfiniteinterval}.

The images of the
steps give decreasing flags, left continuous since their
nested differences have the original dimensions. Rational
coordinate images and sums pass to the limit. When the Euclidean
comparison holds jointly, decompose both $B(0)$ and $B(-h)$
on the same finite cells as above. A cell of mass $p$ has
dimensions $p$ and $\e^{-h}p$ respectively, so its normalized
dimension in the quotient is $p$.

This proves the joint
assertion, first at regular thresholds and then by left
continuity. In particular it applies to each common chain
treated in Section~\ref{eumodel}. Both $g$ and $f$ are left
continuous by the sum of the marginal losses. For
$W_i=\beta_i+Z_{x_i}$ and any basis $I$ of columns we have
\[
 0\le g(b)\le f(b)\le\sum_i\Pr(W_i\ge b),\qquad
 r-g(b)\le\sum_{i\in I}\Pr(W_i<b).
\]
These inequalities justify all the tail integrals below.

For a finite increasing list $b_1,\ldots,b_m$, adjoin
$Y(b_j,ab_j)$ successively. These terms are contained
in the image defining $N_a$ by \eqref{cuttag}. The
earlier terms lie in $B(ab_{j-1})^r$, so for $j>1$ the
increment is at least
\[
 \e^{ab_j}F_{b_j}(a(b_j-b_{j-1}))
       \ge(\e^{ab_j}-\e^{ab_{j-1}})g(b_j).
\]
The first term has dimension $\e^{ab_1}f(b_1)$.
Taking the supremum proves the integral lower bound.
After subtracting $r$ and dividing by $a$, dominated
convergence gives the lower limit $J_g$.

For the upper bound fix a mesh $-R=b_0<\cdots<b_m=R$
of maximum gap $\eta$, $R>0$. Start with $B(-aR)^r$
and add the same terms for $j=1,\ldots,m$. Write $D_a$
for the dimension obtained. Modulo this \emph{fixed}
initial box the intersection with the preceding sum
contains the image of $Y(b_j,ab_{j-1})$. Thus
\[
 D_a\le r\e^{-aR}+
 \sum_{j=1}^m\left(
 \e^{ab_j}F_{b_j}(a(b_j+R))-
 \e^{ab_{j-1}}F_{b_j}(a(b_{j-1}+R))\right).
\]
For this fixed mesh the upper limit of $(D_a-r)/a$
is at most $-rR+\sum_{j=1}^m (b_j-b_{j-1})g(b_j)$.
There is no assumption of equality for the intersection.

Let $Q$ round down on the mesh, clipping to $[-R,R]$.
The one-column calculation, using only the strip rule on
that ray, gives
\[
 N_a\le D_a+\sum_i\mathbb E
         \big(\e^{aW_i}-\e^{aQ(W_i)}\big)_+ .
\]
Indeed in the $i$th input take all its mesh terms together
with the plain initial box. Their sum has dimension
$\mathbb E\e^{aQ(W_i)}$ by the successive increments on this
ray. Without the box, take all the mesh terms
including the level $b_0$. Their sum lies in $U_{a x_i}(a\beta_i)$ and has dimension
$\mathbb E(\e^{aQ(W_i)}\mathbf1_{W_i\ge -R})$.

For $W_i<-R$ the missing contribution to the latter
space is already supplied by the box. More explicitly,
refine the mesh below $-R$ with finitely many levels.
All those terms are in the box and in the input, and
their additional dimension tends to
$\mathbb E(\e^{aW_i}\mathbf1_{W_i<-R})$ by the same
one-column increments. Apply the column maps and sum the
remaining losses.

Dividing the error by $a$ and letting $a\downarrow0$
bounds its limit by $\sum_i(\eta+\mathbb E(W_i-R)_+)$.
Let $\eta\downarrow0$ and then $R\to\infty$. This proves
the upper bound and the logarithmic formula follows
by differentiation at $r$. Finally the two candidate
integrals differ by $\int(f-g)$. Nonnegativity and left
continuity give equality precisely when $g=f$ everywhere.
Then every defining ratio equals $f(b)$ by the two bounds,
which is equivalent by scaling to \eqref{cutstrip}.
\end{proof}

\proofstep{Rank loss in a quotient}
The following model satisfies the Gaussian comparisons
separately on two rays. Take rational two-dimensional fibres
on $(t,s,z)\in\R^3$ with relative dimensions integrated
against
\[
 \frac{\e^{t-s}}{1+\e^d}\dd t\,\dd s\,\dd\Phi(z),
 \qquad d>0,\qquad \Phi=\text{standard normal law}.
\]
Use measurable subspaces up to null sets. Write $p_1=(1,0)$,
$p_2=(1,1)$ and $q=(0,1)$. On ray $i=1,2$ use the basis
$p_i,q$.

For parameters $a,u$ define the column $U_{i,a}(c)$
and output kernel $K_{i,u}(k)$ by including the indicated lines
under the following conditions:
\[
 \begin{array}{c|cc}
      &p_i&q\\ \hline
 U_{i,a}(c)&t\le c+az&t\le c+d-az\\
 K_{i,u}(k)&s<k+uz&s<k-uz .
 \end{array}
\]
At $a=u=0$ the plain column and kernel are independent
of $i$. Translating $t$ or $s$ gives the height rules,
including on mixed lists. Use fibrewise coordinate maps
for matrices.

Then the block inequalities hold by ordinary
rank at each fibre, with finite integrals by the sum of
the one-entry bounds. On either ray
\[
 [U_{i,a}(c):K_{i,u}(k)]
  =\frac{\e^{c-k}}{1+\e^d}
        \mathbb E\big(\e^{(a-u)Z}+\e^d\e^{-(a-u)Z}\big)
  =\e^{c-k+(a-u)^2/2},\qquad Z\sim\Phi .
\]
Even the separate log-convexity on that ray holds for
arbitrary real $a,u$. For fixed $s,z$ and a basis line,
retain the tests seen outside their kernels and integrate
the rank in $t$. With factors $\e^{h_j}$ for the column
endpoints $h_j$ of the table, this is the maximum of
$\sum_{j\in I}\e^{h_j}$ over independent sets of the
remaining columns.

Indeed take the columns greedily
in decreasing order of endpoint. The maximum is
log-convex in the column parameters. Integrate by
Hölder's inequality. For the tests integrate first
in $s$ with the negatives of their endpoints.

Work modulo the plain kernel $s<0$. In the cut at $b$
the first line of each ray has $t\le c$ and $z\ge b$,
and the second has $t\le c+d$ and $-z\ge b$. Take
$V=(1,1)$, one column from each ray, with zero shifts.
Write $\overline\Phi(b)=\Pr(Z\ge b)$. Then
\[
 g(b)=\overline\Phi(b),\qquad
 f(b)=\overline\Phi(b)+\frac{\overline\Phi(|b|)}{1+\e^d}.
\]
Indeed the extra line comes from $p_2-p_1=q$ on
$z>|b|$, $t\le0$. It lies in $B(-h)$ for every
$0<h\le d$.

The remaining first and second coordinates
give exactly the separate increments in the quotient.
Consequently $J_g=0$ whereas the integral with $f$ is
$\sqrt{2/\pi}/(1+\e^d)$. Directly,
\[
 N_a=\frac{\mathbb E(\e^{aZ}+\max(\e^{aZ},\e^{d-aZ}))}
                   {1+\e^d}
     =\e^{a^2/2}+
       \frac{\mathbb E(\e^{aZ}-\e^{d-aZ})_+}{1+\e^d}.
\]
Write $\overline\Phi(t)=\Pr(Z>t)$. For $a>0$ the excess is positive and equals
\[
 \frac{\e^{a^2/2}}{1+\e^d}
 \left(\overline\Phi\left(\frac d{2a}-a\right)
 -\e^d\overline\Phi\left(\frac d{2a}+a\right)\right).
\]
The Gaussian tail bound gives decay faster than any
power of $a$ as $a\downarrow0$. The same holds after
any fixed number of differentiations, since the new
terms are Gaussian densities times Laurent polynomials
and the common exponential factor. Thus the extension
by zero of the excess at $a=0$ has every right derivative
zero. The Taylor coefficients do not detect the extra line. This example concerns
only the inference from separate rays. It does not
give a realization by the weighted tensors.

\section{Comparing two vertical scales}\label{twoscale}
\sectionopening{In this section, we compare the ranks at heights $h<s$
by Lemma~\ref{twoscaleineq}. Taking powers gives the intersection
estimate used in \eqref{cutstrip} for partition filtrations
without a common Euclidean realization.}

To compare the two scales, allow an arbitrary
column tensor at each $\omega$, with auxiliary positions
in the disk of radius $R$ about the origin. Put all weights
at the origin for now. The test is plain, with letter
$(k,\omega)$ at vertical height $s$. Let $r$ be the number of
output coordinates and set $m=|\Omega|$, $D=rm$. For height $t$ put
\[
 N_t(a,V)=\lim m^{-1}\exp(\mathcal V_F(T_t)/t),
\]
where the column parameters contribute $t a_i$ in addition
to the internal weights. Assume the finite limits exist as
$R\to0$, with zero tensor contributing zero. Denote the
plain identity columns of parameter zero by $I$.

\begin{lemma}[Comparison at two heights]\label{twoscaleineq}
For $0<h<s$, $\lambda=h/s$ and $r>0$,
\[
 r\le N_s(\lambda a,V)+r^{1-\lambda}
           \big(N_h((a,0),[V,I])-N_h(a,V)\big)^\lambda .
\]
\end{lemma}
\begin{proof}
Keep weights $h a_i$ fixed. Temporarily allow a middle
index at height $h$. Write $\boxplus$ for a sum with the
sector recorded at the origin and middle only. Write $Y$
for $[V,I]$, $P$ for its $V$ part, initially with trivial
middle index. A subscript $h$ moves the top to the middle.

Use a common list of auxiliary slots in every comparison,
padding inactive slots by a fixed letter. Encode the $V$
part of $Y$ and the separate tensor $P$ by exactly the same
letters and weights in those slots. The sectors are
distinguished at the origin and middle. Further summands
$Z$ use these same positions or additional slots in the
same disk, with separate sectors at the origin and middle.

For any $A$, form $\widetilde A$ from $A_h$ by adjoining
an independent diagonal of size $D$ from middle to top.
Set $G=s+\pi R$ and $|A|_G=\exp(\mathcal V_F(A)/G)$.
Half the perimeter of the convex hull of all positions is
at most $G$ by containment in the radius $R$ neighbourhood
of the vertical segment.

Two comparisons hold with arbitrary further summand $Z$.
First,
\begin{equation}\label{blockswap}
 |Y\boxplus\widetilde P\boxplus Z|_G
 \le|\widetilde Y\boxplus P\boxplus Z|_G .
\end{equation}
Use origin tests and middle columns, leaving $Z$ in
its own output and column sector. Let $\rho$ project the
origin alphabet of $Y$ onto the $P$ letters, killing
the identity letters. At the origin and the middle
respectively apply the maps
\[
 \begin{array}{lll}
 \widetilde Y: & e_i\longmapsto (e_i,\rho e_i),&
 e_{k,d}\longmapsto
            (\mathbf1_{k=d}e_*,e_{k,d}),\\
 P: & e_i\longmapsto (0,-e_i),&
 e_*\longmapsto (e_*,0).
 \end{array}
\]
Here $k,d\in\{1,\ldots,D\}$ are the old top letter
and the new middle diagonal letter.

The top still
carries $d$, and $*$ is the trivial middle index.
Keep all other legs unchanged. On the first two sectors
the result is
\[
 \begin{pmatrix}Y&\widetilde Y\\ \rho Y-P&\widetilde P
 \end{pmatrix}
 =\begin{pmatrix}Y&\widetilde Y\\0&\widetilde P\end{pmatrix}.
\]
The two occurrences of $P$ have identical weights
and auxiliary letters. Every nonzero transition
preserves weight. In each nonzero full type of the
desired diagonal blocks together with $Z$, the number
of upper output coordinates equals the number of left columns.

In the triangular tensor the difference of these counts
is precisely the number of upper right occurrences.
Thus restricting to this type deletes them all. The
weighted restriction rule of Section~\ref{taglaws} proves
\eqref{blockswap}.

Second, for nonzero $A_h,A'_h$,
\begin{equation}\label{tildecomp}
 \mathcal V_F(A_h)\le\mathcal V_F(A'_h)
 \ \Longrightarrow\
 |\widetilde A\boxplus Z|_G\le
 \exp(2\pi R\log 2/G)|\widetilde A'\boxplus Z|_G .
\end{equation}
We prove this by factoring the two tensors.
Use a common list of auxiliary positions, adding trivial
legs if necessary. Copy the sector bit from origin and
middle to every auxiliary position, retaining it even
on blanks. This contributes at most $\pi R\log 2$ by telescoping
\eqref{copyup}. Forgetting the bit recovers the original
tensor. With the bit present place the active letters
of $A_h$ on separate legs, using blanks elsewhere.

More generally suppose a nonzero factor $T$ occurs
just at the positions of a marked sector in a power.
Its index at each leg is separate from the residual
index, and the sector bit is readable at each leg of
$T$. Write $R_0$ for the remaining tensor before
taking the power, retaining all bits. For each nonzero
residual type $D'$ in degree $k$, write $l(D')$ for
its number of marked positions. The weighted value
with $T$ inserted is exactly
\[
 \sup_{k,D'}
  \frac{ F(D')+w(D')+l(D')\mathcal V_F(T)}{k}.
\]
Indeed fix the residual counts and the counts of the
active letters of $T$ separately. These counts determine
the weight. They can be used in place of joint counts
by the count refinement argument in Section~\ref{taglaws}.

For each bit word read out the marked subsequence in
increasing order, leaving the bit word in the residual
tensor. This local change of indices is reversible
on the support. The result is the product of $D'$
with the chosen restriction of $T^{\otimes l(D')}$.
This proves the upper bound.

For $l(D')>0$ and a chosen
type of $T$ in degree $q$, repeat $D'$ exactly $q$
times and the chosen type $l(D')$ times. These repeated
restrictions are obtained by imposing the counts in
each consecutive group, also on the marked subsequence.
They realize the lower bound on taking the supremum
over the chosen type. When $l(D')=0$ nothing is inserted.

Apply this identity with $T=A_h$, retaining the independent
diagonal in $R_0$. The residual tensor with its bits
is identical for $A'_h$. Hence increasing the scalar
weight from $\mathcal V_F(A_h)$ to $\mathcal V_F(A'_h)$
cannot decrease the separated value. Forget the bits
on the first side and include the contribution from copying on the
second. Even one allowance $\pi R\log 2$ in log value
suffices for \eqref{tildecomp}.

Choose $p> N_h((a,0),[V,I])-N_h(a,V)$, $p>0$.
Let $C$ be a scalar of weight $h\log(pm)$ with blank
auxiliary letters.
In this application the notation $\widetilde A$ may
start with any tensor $A_h$ at the middle. The additional
diagonal between middle and top always has size $D$,
independently of the alphabet of $A_h$. Give $C_h$
one new letter at the origin and one at the middle.
Write $A'_h=P_h\boxplus C_h$, with the two choices
distinguished at both positions. Thus
\[
 \widetilde A'=\widetilde P\boxplus\widetilde C,\qquad
 |\widetilde C|_G=(pm)^{h/G}D^{(s-h)/G}.
\]
Indeed at the middle the new alphabet is the product of
the disjoint union with the $D$ letters of the diagonal.
The top has just the latter $D$ letters.

Eventually
\[
 \exp(\mathcal V_F(Y_h)/h)\le
 \exp(\mathcal V_F((P\boxplus C)_h)/h).
\]
Indeed the right side is at least
$\exp(-\pi R\log 2/h)(\exp(\mathcal V_F(P_h)/h)+pm)$
by copying the bit as above and using the block lower
bound with endpoints $0,h$. This includes $P=0$.
Restrict $Y$ to $I$ on the left of \eqref{blockswap}
and apply \eqref{tildecomp} on the right with $A=Y$,
$A'=P\boxplus C$. Splitting the latter at the middle gives
\[
 |I\boxplus\widetilde P\boxplus Z|_G\le
 \exp(2\pi R\log 2/G)
 |P\boxplus\widetilde C\boxplus\widetilde P\boxplus Z|_G .
\]
Iterate $n$ times, retaining one $\widetilde P$ throughout.

The $n$ copies of $I$ alone give diagonals of sizes $n,D$
on segments of lengths $h,s$. On the right, $n$ copies of
a term multiply its size by $n^{h/G}$. By \eqref{weightsum}
and monotonicity of the power means in the diagonal value,
\[
 n^{h/G}D^{s/G}\le \exp(2n\pi R\log 2/G)
 \left[n^{h/G}\big(|P|_G+(pm)^{h/G}D^{(s-h)/G}\big)
                   +|\widetilde P|_G\right].
\]
Write $X_h=m^{-1}\exp(\mathcal V_F(P_h)/h)$ and
$X_s=m^{-1}\exp(\mathcal V_F(P)/s)$ at this stage,
with value zero for the zero tensor. After division the
inequality becomes
\[
 r^{s/G}\le \e^{2n\pi R\log 2/G}
 \left(X_s^{s/G}+p^{h/G}r^{(s-h)/G}
       +n^{-h/G}X_h^{h/G}r^{(s-h)/G}\right).
\]
In particular no bound on $R\log m$ is required.
Pass to the indicated limit for fixed $n$.

The last term inside the brackets contributes
$n^{-\lambda}N_h(a,V)^\lambda r^{1-\lambda}$ after division.
Let $n\to\infty$ and then let $p$ decrease to the difference.
\end{proof}
\subsection{Taking powers of an intersection}
\sectionopening{In this subsection, we apply Lemma~\ref{twoscaleineq} to tensor powers of an intersection to obtain the formula independent of the scale ratio in \eqref{specialstrip}.}

We now remove $\lambda$ from the comparison.
Take columns with bounded radii along an inner ultrafilter.
Multiply internal weights and displacements by $\eta>0$,
leaving the parameters unchanged.

Suppose each one-column
normalized size against a plain test at height one has
bounded inner limit uniformly for $0<\eta\le1$. Include
the plain column. The same bound with a matrix-dependent
constant holds for each fixed matrix by \eqref{weightsum}.
The size is convex in $\eta$ by joint convexity of $F$,
the supremum formula and convexity of the exponential.
The inner limits are therefore convex and have finite
right limits at zero.

By homogeneity the computation at
height $t$ is the one at height one with $\eta/t$ in place
of $\eta$. Thus the iterated limit $N$ is independent
of $t$. The matrix rules of Section~\ref{taglaws} apply.
For example a sector letter of bounded alphabet can be
sent to all the auxiliary slots at a value tending to zero
by successively applying \eqref{copyup} starting at the
origin. This uses the radius bound even if the number of
slots is unbounded.

On products of two such families use pairs of indices
$\omega,\omega'$ and add the parameters. The product family
again satisfies the bounds. With $\star$ denoting the
corresponding pairing of lists,
\[
 N(a\star a',V\otimes V')=N(a,V)N(a',V').
\]
Indeed at each finite stage the product has this value
before rearranging the slots, by the product rule.
Distribute the paired column index from the origin at
vanishing value. It then permits the local reindexing of
the two families of slots to the paired list with blanks,
in both directions. Normalizing alphabet sizes multiply.

Let $X$ be the image of $(a,V)$ modulo the plain output kernel,
$B$ that of $I$, and put
\[
 i(X)=\dim(X\cap B)=N(a,V)+r-N((a,0),[V,I]).
\]
Apply Lemma~\ref{twoscaleineq} and the weighted arithmetic
and geometric mean inequality to obtain
\[
 \begin{aligned}
 r&\le N(\lambda a,V)+r^{1-\lambda}(r-i(X))^\lambda\\
  &\le N(\lambda a,V)+r-\lambda i(X).
 \end{aligned}
\]
Thus $\lambda i(X)\le N(\lambda a,V)$.
In the product realization denote the four column images
by $A=X\otimes X'$, $D=B\otimes B'$,
$L=B\otimes X'$ and $M=X\otimes B'$. These symbols
refer only to the indicated Kronecker matrices.

Then
\begin{align*}
 \dim(A\cap L)&=i(X)\dim X',&
 \dim(M\cap D)&=i(X)r',\\
 \dim((A+M)\cap(L+D))&=i(X)\dim(X'+B').
\end{align*}
For the last formula the sum of all four matrices is
the product of the two concatenations. Since the last
intersection contains $(A\cap L)+(M\cap D)$, we obtain
\[
 \dim(A\cap D)\ge\dim(A\cap L\cap M\cap D)\ge i(X)i(X').
\]
Repeated squaring gives
$\lambda i(X)^{2^k}\le N(\lambda a,V)^{2^k}$.
Taking roots and then $k\to\infty$ gives
$i(X)\le N(\lambda a,V)$.

Suppose now that each column at parameter $c$ lies below
the plain column at $c$ in the realization. Write $X(c)$
for the sum at common parameter $c$. For $c\ge0$,
\[
 X(0)\le X(c)\cap B,\qquad
 \dim(X(c)\cap B)\le\lim_{\lambda\downarrow0}
                  \e^{\lambda c}\dim X(0)=\dim X(0).
\]
Consequently for $c'\le c$, translating the column list,
\begin{equation}\label{specialstrip}
 \dim(X(c)+B(c')^r)=r\e^{c'}+(\e^c-\e^{c'})\dim X(0).
\end{equation}

It remains to represent the desired cuts by such columns.
\proofstep{A four-block calculation for every positive power}
The preceding power step also follows directly from
\eqref{tagblock} on numerical ranks. This gives a bound
at finite power and avoids realizing the paired columns
as subobjects. At a fixed height write $n(A,D)$ for the
rank of the concatenation of two input lists on the
same plain outputs. Allow any finite number of lists
inside $n$.

For four lists $A,D,L,M$ we have
\[
 \begin{aligned}
 &n(A,D,L,M)+n(A,D)+n(L)+n(M)\\
 &\qquad\le n(A,L)+n(A,M)+n(D,L)+n(D,M).
 \end{aligned}
\]
Indeed take the direct sum on the right. In its four
input blocks use respectively
\[
 (a+p,l+s),\quad(-p,m+t),\quad(d+q,-s),\quad(-q,-t).
\]
Each variable is combined only with a second occurrence
of the identical list. If the four outputs are $z_i$,
use the new outputs
\[
 (z_1+z_2+z_3+z_4,\ z_1+z_3,\ z_1,\ z_2).
\]
Both changes are invertible over the integers.

In the
input order $(a,d,l,m),(p,q),s,t$ the result is
\[
 \begin{pmatrix}
 Aa+Dd+Ll+Mm\\
 Aa+Dd+Ll+Ap+Dq\\
 Aa+Ll+Ap+Ls\\
 Mm-Ap+Mt
 \end{pmatrix}.
\]
Thus the four terms on the left are the diagonal ranks
of a lower triangular matrix. All output operations act
on copies of the same plain tests, so both the change
and the triangular lower bound are permitted.

At height $h$ take $X,B$ as above, with $B$ the plain
identity list. Write $x=n(X)$, $n(B)=r$,
$u=n(X,B)$, $i=x+r-u\ge0$, and use $x',r',u',i'$
for a second pair. Take
\[
 A=X\otimes X',\quad D=B\otimes B',\quad
 L=B\otimes X',\quad M=X\otimes B'.
\]
The rank of the full concatenation is $uu'$.
The four ranks on the right are $ux',xu',ru',ur'$.
Substitution and rearrangement give
\[
               xx'+rr'-n(A,D)\ \ge\ ii'.
\]

In particular, if $u_m=n(X^{\otimes m},B^{\otimes m})$,
\[
 x^{m+1}+r^{m+1}-u_{m+1}\ge i(x^m+r^m-u_m).
\]
Apply Lemma~\ref{twoscaleineq} at $0<h<s$ to the
$m$th power, with $\lambda=h/s$. Weighted arithmetic
and geometric means give
\[
 \lambda i^m\le\lambda(x^m+r^m-u_m)
                         \le N_s(\lambda a,V)^m .
\]
This uses only ranks at height $h$ for the four-block
comparison. At height $s$ it uses just the product of
$m$ copies of the original test with parameters
$\lambda a$. Each calculation takes the limit of
vanishing radii for a fixed $m$.

If necessary take a
common ultralimit of the bounded concatenation ranks
through this power. The bound on $i$ is independent of
that choice when the one-copy ranks have limits.
For example, if the common parameter is $c\ge0$ and
the one-copy ranks are independent of height, taking
$s=mh$ gives, for every $m\ge2$,
\[
              i\le (m\e^c)^{1/m}\dim X(0).
\]
Letting $m$ increase yields the required upper bound
on the intersection at height $h$. This calculation
applies also to the reflected columns below, by taking
their limits at the finitely many required heights.

\subsection{Recognizing a cut by positive tests}\label{recognize}
\sectionopening{In this subsection, we use the Gaussian law of Section~\ref{gausstags} to identify a cut from its ranks against the positive tests in \eqref{cuttests}.}

Suppose one partition filtration ray agrees with the Euclidean ray $e$
as above, $|e|>0$. In an enlargement preserving the original
matrix ranks and the dilation rule for output tags, take
a column $W(c)$ with the following properties.
For any finite meet $B$ of output kernels suppose
\begin{gather}
 W(c)\le U_0(c)+B,\notag\\
 {}[W(c):K_{yx}(0)]\le\e^{c-yb}\quad(y\ge0),\qquad
 [W(c):K]\ge\e^c\Pr(Z_x\ge b).\label{cuttests}
\end{gather}
To deduce the first inclusion from domination under replacement by a plain column, use the all-ones matrix with
two columns, $W(c)$ and $U_0(c)$, and one output for
each kernel defining $B$. Replacement of the first
column by the second and deletion of the duplicate give
\[
 [W(c)+U_0(c):B]\le[U_0(c):B]<\infty .
\]
The reverse inequality follows by inclusion. Strictness
in the resulting finite interval gives the assertion.
We claim that modulo $K$ the image of $W(c)$ equals
$S_x(c,b)$.

We first prove a stronger statement on the original ray.
For $y>0$ set
\[
  D_y(b)=\big((U_0(c)\wedge K_{yx}(-yb))+K\big)/K,\qquad
  v=|e|,\qquad
  \varphi_v(t)=\frac{\exp(-t^2/(2v^2))}{v\sqrt{2\pi}} .
\]
Thus one linear equation is imposed before taking the image
modulo $K$.

\begin{proposition}[Recovery of a cut from positive tests]\label{onerowcut}
For every real $b$ and $y>0$,
\begin{align}
 D_y(b)&\le S_x(c,b)=\bigvee_{s>0}D_s(b),\notag\\
 \Delta(D_y(b),S_x(c,b))
   &=\e^c\int_0^\infty \e^{-yu}\varphi_v(b+u)\dd u
     \le\frac{\e^c}{yv\sqrt{2\pi}} .
 \label{onerowerror}
\end{align}
In particular,
\[
 \lim_{y\to\infty}y\e^{-c}\Delta(D_y(b),S_x(c,b))=\varphi_v(b).
\]
\end{proposition}
\begin{proof}
All the dimensions required on the given ray can be
computed in its Euclidean realization by \eqref{presdimension}.
Indeed the extra equation in $D_y$ uses a positive test
and the defining meets of $S_x$ use positive columns.
One passes from finite expressions to the joins and meets
in the finite interval as in Section~\ref{tagtransfer}.

To compute the dimension of $J_b=\bigvee_{y>0}D_y(b)$,
we transpose the finite presentations.
Write $a=(0,c)$ and let $N$ now denote the numerical ranks
in the Euclidean model of this ray. For a tag $p=(\xi,h)$ set
$p^*=(\xi,c-h)$, and apply the star entrywise to lists.
Use the numerical ranks
\[
 N^\vee(\mathbf b,\mathbf a,M)
       =N(\mathbf a^*,\mathbf b^*,M^{\mathsf t}).
\]
They satisfy the rules of Section~\ref{taglaws}. Indeed
transposition interchanges the permitted operations since
the star reverses heights. Interchanging the order of the
two blocks on both sides restores upper triangular form.
The two height factors are interchanged and inverted, so
the column and output laws are unchanged.
Log-convexity is preserved by affine substitution, and
$(c-d)-(c-h)=h-d$ gives \eqref{taggauss}.
Realize these ranks by Section~\ref{tagsystems} and denote
the column images modulo its plain test at zero by $V^\vee$.
The Gaussian calculation of Section~\ref{gausstags}
therefore applies to this realization.

For $k\ge1$ and $y_1,\ldots,y_k>0$ put $p_i=(y_i e,-y_i b)$.
Use $k$ variables of tag $a$ with separate equations
of tags $p_i$ and take their sum modulo $K$.
Writing $\mathbf p=(p_i)_i$ and $\mathbf a=(a)_i$,
\eqref{presdimension} gives
\[
 \dim\sum_i D_{y_i}(b)
 =N\left((\mathbf p,(0,0)),\mathbf a,
                \binom{I_k}{\mathbf{1}^{\mathsf t}}\right)
       -N(\mathbf p,\mathbf a,I_k).
\]
After transposition all output tags are $(0,0)$.
The first $k$ columns give
$\prod_i V^\vee(p_i^*)$ and the additional column
gives the diagonal image of $V^\vee(a)$.
The diagonal map is injective, with left inverse any
coordinate projection. Its intersection with the product
is the diagonal image of the common intersection. Thus
\[
 \dim\sum_i D_{y_i}(b)
 =\e^c-\dim\left(V^\vee(a)\wedge
             \bigwedge_i V^\vee(a+y_i(e,b))\right).
\]
Take the supremum over finite lists on the left.
On the right the meets decrease inside $V^\vee(a)$ to
the ray cut at $-b$. By the normal law,
\[
       \dim J_b=\e^c\big(1-\Pr(Z_x\ge-b)\big)
                =\e^c\Pr(Z_x\ge b).
\]
The dual intersection for one $y$ has dimension
$\e^c\mathbb E\min(1,\exp(y(Z_x+b)))$.
Take mesh endpoints regular for the sum of the two
dual images and the plain image at height zero. The
decomposition of their sum restricts to each summand.
The intersection therefore splits into the intersections
of corresponding cells. All plain translates use the
same regular endpoints by height scaling.

Indeed in an $e$-cell $[t,t')$, \eqref{cellsandwich}
with height shift $c+yb$ bounds the second object
by the plain objects at heights $c+y(b+t)$ and
$c+y(b+t')$. Intersect with the plain object of
height $c$, then sum and let the mesh tend to zero.
Consequently
\[
 \dim D_y(b)=\e^c\mathbb E(1-\exp(-y(Z_x-b)))_+ .
\]
This proves the stated error formula with $J_b$ in
place of $S_x(c,b)$, including the limit by substituting
$w=yu$ and applying dominated convergence.

It remains to locate $J_b$ relative to the original
columns. Fix $t<b<q$ and use the raw column sum
\[
 T=U(a)+U(a+y(e,-q))+U(a+y(-e,t)),\qquad
 K_\pm=K_{\pm ye}(\mp yb).
\]
In the quotient by $K$ put $H_\pm=((T\wedge K_\pm)+K)/K$.
As in \eqref{raysep}, the dual splitting gives
$H_+\wedge H_-=0$. Since $D_y(b)\le H_+$,
testing the other two columns by \eqref{taggauss} yields
\[
 [D_y(b)+C_e(q;a):H_+]\le \e^{c-y(q-b)},\qquad
 [C_{-e}(-t;a):H_-]\le \e^{c-y(b-t)} .
\]

The intersection of $D_y(b)+C_e(q;a)$ with
$C_{-e}(-t;a)$ therefore has dimension at most the
sum of these bounds. Intersect successively with
$H_+,H_-$ to see this. By \eqref{raycover} the negative
cut has codimension at most $\dim C_e(t;a)$ in $V(a)$.
It follows that
\[
 [D_y(b):C_e(b;a)]\le [D_y(b):C_e(q;a)]
 \le \e^c\big(\Pr(t\le Z_x<q)+\e^{-y(q-b)}+\e^{-y(b-t)}\big).
\]
Let $y\to\infty$, using the convergence to $J_b$ already
proved, then let $t,q$ tend to $b$. We obtain
$J_b\le C_e(b;a)$ and equality by dimension. This proves
\eqref{onerowerror} after transfer.
\end{proof}

Fix $m<b$ and $y>0$. Put $L=K_{yx}(-ym)$,
$B=K\wedge L$ and $U=U_0(c)$. By \eqref{cuttests}
and modularity,
\[
 W(c)\wedge L\le (U+B)\wedge L=(U\wedge L)+B.
\]
Its image modulo $K$ is therefore contained in $D_y(m)$.
The loss on imposing this equation is at most
\[
 [W(c):W(c)\wedge L]=[W(c):L]
       =\e^{ym}[W(c):K_{yx}(0)]\le\e^{c-y(b-m)} .
\]
Consequently
\[
       [ (W(c)+K)/K:S_x(c,m)]\le \e^{c-y(b-m)}.
\]
Let $y\to\infty$ and then $m\uparrow b$. Left continuity
gives inclusion in $S_x(c,b)$, and the mass bound in
\eqref{cuttests} gives equality.

For a zero variance partition filtration the cut in $B(c)$ is either
zero or the whole box by its dimension. Discard the former
columns and take plain columns for the latter. Thus
\eqref{specialstrip} proves \eqref{cutstrip} once we construct
all the nondegenerate columns in \eqref{cuttests} together.
\section{A tensor with one omitted coordinate}\label{omitted}
\sectionopening{In this section, we construct the columns in
\eqref{cuttests} of Section~\ref{recognize} by omitting one coordinate and reflecting
the resulting tensor.}

Assume agreement with the Euclidean model on the given
positive ray for both orientations of the valuation. Write
$Z\sim N(0,v^2)$ with $v>0$ the norm of the ray, and
$u_y=u_{yx}$ for $y\ge0$, with $u_0$ plain. Equivalently
we may scale the displacements and internal weight of $u_1$
by $y$. At zero scale the extra letters collapse to the
origin where they may be added or removed using $\omega$.

Let $m=|\Omega_j|$, $H=1+\epsilon$, $\epsilon>0$, and
for $\Xi$ a large positive integer set
\[
 C=u_{H\Xi},\qquad P=\exp(\Xi^2v^2/2),\qquad
 z=\exp(-\Xi b),\qquad n=\lfloor zP/\Xi\rfloor .
\]
In this section write $L_s(A,B)$ for the weighted value
with test $A$ at height $s$ and column $B$ at zero, less
$s\log m$. Multiple independent coordinates use the log
of the corresponding product alphabet. For fixed $\Xi$
the radius $R$ of $C$ tends to zero as $j\to\mathcal U$.
Throughout this section limits, upper limits and lower
limits in $j$ are taken along this same ultrafilter.

\subsection{The value of a missing factor}
\sectionopening{In this subsection, we use the Gaussian law
\eqref{mgftag} of Section~\ref{gausstags} on a single ray to
compute the change in value when one factor is omitted.}

\proofstep{Two columns on one ray}
In the notation of \eqref{raycut}, let $|e|=v$ and $Z=X_e$.
For $a=(ye,h)$, $a'=(0,h')$ and $y\ge0$ we claim
\[
 \dim(V(a)+V(a'))=\mathbb E\max\{\e^{h+yZ},\e^{h'}\}.
\]
If $yv=0$ the columns are nested. Otherwise put
$P_a(t)=C_e(t;a)$ and $M_a(t)=C_{-e}(-t;a)$.
For any finite interval $[b,b')$ the two half-rays give
\[
 P_a(b)\wedge M_a(b')
  =\bigwedge_{w\in\R}V(we,h+\psi(w-y)),
 \qquad \psi(u)=\max\{-ub,-ub'\}.
\]
Since $yb\le\psi(w-y)-\psi(w)\le yb'$, this proves
\eqref{cellsandwich} with the common additional height $h$.
On a mesh of thresholds regular for both columns and
$V(0)$ the measure of each such cell is therefore between
$\e^{h+yb}$ and $\e^{h+yb'}$ times $\Pr(b\le Z<b')$.
Indeed simultaneous translation of the column heights
scales the dimensions of the finite meets modulo $K_0(0)$
by the exponential of the translation, and decreasing
limits preserve this equality.

Sum over mesh intervals above a regular $t$ and let the
mesh tend to zero as in \eqref{mgftag}. Left continuity
then gives, for every $t$,
\[
 \dim P_a(t)=\mathbb E\big(\e^{h+yZ}\mathbf1_{Z\ge t}\big).
\]
In particular this dimension is continuous in $t$.
At $t=(h'-h)/y$, taking the portions of the two rays
beyond parameter $y$ gives
\[
 P_{a'}(t)\le P_a(t),\qquad M_a(t)\le M_{a'}(t).
\]
Thus $V(a)+V(a')=P_a(t)+M_{a'}(t)$ by \eqref{raycover}.
The sum is direct by \eqref{raysep} applied first to
$P_a(t+\eta)$ and then by continuity as $\eta\downarrow0$.
The same calculation for $a'$ gives
$\dim M_{a'}(t)=\e^{h'}\Pr(Z<t)$. Adding proves the claim.

\proofstep{The omitted factor}

Use $n+1$ coordinates with independent words. Take plain
tests at height $H$. Let $D$ be the weighted value, less
$H(n+1)\log m$, of the sum with a column tag $i$ at zero
and factors $C$ except for a plain factor at $i$. Write
$A=L_H(u_0,C)$. For every $0<\vartheta<\Pr(Z<b)$, eventually
in $\Xi$, we have
\begin{equation}\label{omitcost}
 \lim_{j\to\mathcal U} A=H\log P,\qquad
 \lim_{j\to\mathcal U}D\ge
 H\big(\log(n+1)+n\log P+\log\vartheta\big).
\end{equation}
Here and below the limit of a logarithm is used only when
the limiting exponential is positive.

Indeed by rescaling to height one the single-coordinate
sum with weights $H\log z$ on $C$ and zero on the plain
column has limiting normalized size
\[
 T=\mathbb E\max(1,z\e^{\Xi Z})=zP+d,\qquad
 d=\mathbb E(1-z\e^{\Xi Z})_+\longrightarrow\Pr(Z<b).
\]
Write $T_j$ for the normalized size before taking the limit,
and $A_j,D_j$ for $A,D$ at this stage.
Apply the two-column formula above in the Euclidean realization
of this chain from Section~\ref{eumodel}.
At unit height the plain output and the two columns
give the dimension of $V(0,0)+V(\Xi e,\log z)$
by \eqref{tagrel}, where $|e|=v$.
At height $H$, division of the positions and weights by
$H$ replaces $C=u_{H\Xi}$ by $u_\Xi$ and $H\log z$
by $\log z$. Thus the two required limits are
\[
 \lim_{j\to\mathcal U}\e^{A_j/H}=\e^{\Xi^2v^2/2},
 \qquad
 \lim_{j\to\mathcal U}T_j=\mathbb E\max(1,z\e^{\Xi Z}).
\]
The same proof applies to the pullback of the valuation
by vertical reflection. Only the comparisons on one
chain occur here. Write $g_j$ for the diagonal
constant on the product positions. At fixed $\Xi,\epsilon$,
$n$ is fixed and $H\le g_j\le H+O_n(R)$. Projection onto
one omitted index and \eqref{weightsum} give
\[
 nA_j\le D_j\le nA_j+g_j\log(n+1),
 \qquad P^n\le N:=\lim_{j\to\mathcal U}\e^{D_j/H}
             \le(n+1)P^n .
\]
Indeed each summand has $n$ full factors and one plain
factor. In particular the exponential stays bounded and
bounded away from zero along the filter.

Put $p_j=H/g_j$. In the $(n+1)$-fold product group
together the terms with precisely one plain factor.
Use the same separate slots for the $n+1$ coordinates
on both sides of this comparison. In each factor the choice
of plain or full column is recorded at zero, and a plain
column has blanks at the auxiliary positions. In the part
with one plain column the resulting binary string at zero
is equivalent by a local bijection to its omitted index.
The other positions already have precisely the blanks
prescribed for $D_j$. Thus the weighted value of this
part before normalization is
$H(n+1)\log m+D_j+nH\log z$.
For a fixed set of $k$ full coordinates it is
$H(n+1)\log m+k(A_j+H\log z)$.
By \eqref{weightsum},
\[
 T_j^{(n+1)p_j}\le
 (z^n\e^{D_j/H})^{p_j}
 +\sum_{\substack{0\le k\le n+1\\ k\ne n}}
 \binom{n+1}k(z\e^{A_j/H})^{kp_j}.
\]
Since $p_j\to1$, taking the limit gives
\[
 T^{n+1}\le z^n N+(1+zP)^{n+1}-(n+1)(zP)^n.
\]
Since $0\le d\le1$ and
$(n+1)/(zP)\to0$, binomial expansion gives
\[
 \frac{N}{(n+1)P^n}\ge
 d-\sum_{l=2}^{n+1}\frac{\binom{n+1}l}{n+1}(zP)^{1-l}
 \ge d-O((n+1)/(zP)).
\]
This proves \eqref{omitcost} with the stated order of limits.

\subsection{Moving the index}
\sectionopening{In this subsection, we place the index of the omitted coordinate at the origin and derive the bounds in \eqref{omlow} and \eqref{omhigh}.}

Make a test tensor $\tau(\omega)$ with an index $i$ at its
origin, a word $(\omega_0,\ldots,\omega_n)$ at relative
height $\epsilon$, and $n$ copies of $C$ based at relative
height $-1$. Require $\omega_i=\omega$ and feed the other
letters into the copies in order. For $i\in\{0,\ldots,n\}$ let $\iota_i$ be the increasing
bijection from $\{1,\ldots,n\}$ to the complement of $i$.
For the tuple $\boldsymbol\omega$ at height $\epsilon$
and the private indices $z_p$ of the $n$ copies, the
coefficient array at this test is
\[
 \tau(\omega)_{i,\boldsymbol\omega,(z_p)}
 =\mathbf1_{\omega_i=\omega}
       \prod_{p=1}^n C(\omega_{\iota_i(p)})_{z_p}.
\]
The internal weight of $C$ is the scalar $-c_j(H\Xi x)$
on its entire support. Thus the sum of the $n$ internal
weights, and later its correction by $-B$ as defined below, can be assigned
to the sector at the endpoint. No private word needs to
be transmitted to that endpoint for this assignment.

Its weight is the sum of the $n$ internal weights.
Normalize by subtracting $B=L_0(\tau,u_0)$ from its weight,
writing $\tau_*$ for the resulting test. For any column
tensor $U$ at distance $s\ge0$,
\begin{equation}\label{rowdom}
 L_s(\tau_*,U)\le L_s(u_0,U).
\end{equation}

For the conditional form write the normalized factor
at distance zero as $\sum_{\omega}e_\omega\otimes
\tau_*(\omega)$, with $e_\omega$ at the output endpoint.
Its weighted value is zero, since a type of degree $k$ acquires
the constant $-kB$. Start with the plain test
in the designated sector of the matrix. Copy the bit
marking this sector from its endpoint to the auxiliary
slots of the new factor, retaining blanks elsewhere.
By \eqref{copyup} the total increase is at most
$\pi R_*\log 2$, where $R_*$ bounds the radius about
that endpoint. Insert the normalized factor only in
the marked sector.

The subsequence formula in the
proof of \eqref{tildecomp} leaves the value unchanged.
At the endpoint apply
\[
    e_{\omega'}\otimes e_\omega\otimes e_i
               \longmapsto \mathbf1_{\omega'=\omega}e_i
\]
in that sector, retaining the output tag. Here $i$ is
the omitted index, and $\omega'$ is the plain output
letter. Act identically elsewhere and erase the
auxiliary bits. The weight of the inserted factor
includes $-B$ and the old output parameter is unchanged.

The weighted restriction rule therefore bounds the
new value by the plain one plus $\pi R_*\log 2$.
For a single test no bits are needed, proving
\eqref{rowdom} exactly. For the matrix inequality
send $R_*$ to zero after the word limit.

Put $\theta=\epsilon/H$. We need the finite estimates
\begin{align}
 L_1(\tau_*,u_0)&\ge D-nA-(H+O(R))\log(n+1),\label{omlow}\\
 L_1(\tau_*,u_{\epsilon\Xi})&\le
 (n+\theta)A-D+(1+O(R))\log(n+1).\label{omhigh}
\end{align}
Write $I=n+1$ and $M=A+H\log m$. Give the top tuple
height $H$, the $n$ copies of $C$ base height zero,
and the omitted index $i$ height one. Denote the
unnormalized weighted value with the missing plain
input at height zero by $J_0$. In the tensor defining
$D$ use one slot for each of the $I$ factors at every
auxiliary position, with a blank for the omitted factor.
Move $i$ to height zero by \eqref{transportlegs}.
Distribute it from there to the auxiliary positions
of $C$. At each of them insert a blank at $i$ and put
the other letters in the order $\iota_i$. At zero put
the plain word into position $i$, keeping $i$ itself.
The top is unchanged. By \eqref{copyup} this gives
\[
 D+HI\log m\le J_0+(1+\pi R)\log I .
\]
For $B$ the plain input is instead at height one.
Start with $n$ full pairs and one plain pair between
heights $1,H$. Tensor with a diagonal of size $I$
at $1,H$ and use its top index to insert the plain
word at $i$ in the top tuple. Erase that top index.
Together with \eqref{rowdom} this proves
\[
 J_0-\log m\le B\le nM+\epsilon\log m+\epsilon\log I .
\]
Since $L_1(\tau_*,u_0)=J_0-B-\log m$, the lower
bound follows with $H+\pi R$ in place of $H+O(R)$.

To prove the other bound, let $J(s)$ be the unnormalized
value with $i$ at height $(1-s)H$ and the missing factor
equal to $C$ with every displacement and weight multiplied
by $s$, $0\le s\le1$. Keep its coefficient array and
its alphabet fixed even at $s=0$. Before identifying
coincident positions the full type restrictions are
independent of $s$. Their weighted values are convex
by joint convexity and affinity of the weights.
Taking the supremum gives
$J(\theta)\le\theta J(1)+(1-\theta)J(0)$.

For $s=1$ start with $I$ full pairs, generate $i$ freely
at zero and distribute it to the auxiliary positions.
There and at zero, move the $i$th factor to the separate
input slot and order the others by $\iota_i$. Hence
$J(1)\le IM+\pi R\log I$. For $s=0$ the missing
factor is equivalent at zero to its plain word since
all the observations are determined by that word.
The index $i$ can now be generated at the top itself
and used to insert that word in the top tuple.
Thus $J(0)\le nM+H\log m$. As $(1-\theta)H=1$
and $\theta H\Xi=\epsilon\Xi$, we conclude
\[
 \begin{aligned}
 L_1(\tau_*,u_{\epsilon\Xi})
 &=J(\theta)-B-\log m\le J(\theta)-J_0\\
 &\le (n+\theta)A-D+
              (1+(1+\theta)\pi R)\log I .
 \end{aligned}
\]
Here $(n+\theta)H+(1-\theta)H=HI$,
so the entire contribution in $\log m$ cancels.

\subsection{Dilation and reflection}
\sectionopening{In this subsection, we dilate and reflect the linear form constructed above to obtain columns satisfying the tests in \eqref{cuttests}~(\S\ref{twoscale}).}

By \eqref{omitcost}--\eqref{omhigh}, taking first the
$j$ limit for fixed $\Xi,\epsilon$ and then $\Xi$ large,
\begin{align*}
 \liminf_j L_1(\tau_*,u_0)&\ge H\log\vartheta,\\
 \limsup_j L_1(\tau_*,u_{\epsilon\Xi})&
 \le\epsilon\log P-\epsilon\log(n+1)-H\log\vartheta\\
 &\le\epsilon\Xi b+\epsilon\log\Xi-H\log\vartheta .
\end{align*}

We used $n+1>zP/\Xi$. For $0<\delta\le1$ dilate the
internal positions and weights of $\tau_*$ by $\delta$,
writing $\tau_\delta$. Its value against a plain letter
at distance zero remains zero. The radius is eventually
at most $\delta(2+\epsilon)$. By convexity in the distance
from the plain input and homogeneity,
\[
 L_1(\tau_*,u_0)=\delta^{-1}L_\delta(\tau_\delta,u_0)
             \le L_1(\tau_\delta,u_0).
\]
Here the function $L_s$ is convex since the subtracted
normalization is linear in $s$. At distance $\delta$ and
fixed $y\ge0$, interpolate the plain input and the input
$u_{\delta\epsilon\Xi}$ with second coefficient
$y/(\delta\epsilon\Xi)\le1$.

By \eqref{rowdom} at the
plain endpoint and homogeneity at the other,
\[
 \limsup_j L_\delta(\tau_\delta,u_y)
 \le yb+y\left(\frac{\log\Xi}{\Xi}
                    -\frac{H\log\vartheta}{\epsilon\Xi}\right).
\]
For $0<\alpha<1$ write $1=(1-\alpha)\delta+\alpha S$.
By \eqref{rowdom} and the plain Gaussian formula the
limiting value at $S$ is bounded above by $y^2v^2/(2S)$.
Hence
\[
 \limsup_{\Xi\to\infty}\limsup_j L_1(\tau_\delta,u_y)
 \le(1-\alpha)yb+\alpha y^2v^2/(2S).
\]
Send $\alpha\downarrow0$ to obtain the second estimate.

Take successive ultralimits in the order
\[
 j\to\mathcal U,\qquad \Xi\to\infty,\qquad
 \epsilon\downarrow0,\qquad\delta\downarrow0 .
\]
Use the same indices for every added test. Pair bounds
follow by \eqref{rowdom}, and arbitrary finite matrices
are bounded by \eqref{weightsum}. Thus we have an enlarged
rank system in which the new test is dominated by the plain
test, has size at least $\Pr(Z<b)$ against the plain column,
and has size at most $\exp(yb)$ against $u_y$. In the
mass estimate take the supremum over $\vartheta<\Pr(Z<b)$.
The original matrix ranks are unchanged because the extra
parameters do not occur on the original lists.

Write $R(z_1,z_2)=(z_1,-z_2)$ and
$F^R(T;z)=F(T;Rz)$. Both the plane metric and
the comparison rules are preserved under this pullback.
For ordinary lists $a,b$, let $a^-,b^-$ denote the
same lists with the heights negated and the two roles
interchanged. Then
\[
 N_{F^R}(b,a,V)=N_F(a^-,b^-,V^{\mathsf t}).
\]
Indeed the reflected positions are translated by $(0,1)$
and each active weight is unchanged. The ordinary word
alphabets and the filter are the same on both sides.
This proves the positive-ray comparisons for the other
orientation by transposition, without assuming $F=F^R$.

Apply this construction with threshold $-b$ for the
valuation obtained by reflecting the vertical coordinate.
Reflect back about height $1/2$, transposing the matrix
and negating tag parameters to preserve the weights.
The new column has size at least
$\Pr(Z<-b)=\Pr(Z\ge b)$ against the plain test and at most
$\exp(-yb)$ against $u_y$.

This proves \eqref{cuttests}
by translation of the scalar parameters. The radius and
uniform one-column bounds required for \eqref{specialstrip}
hold before the last limit by the radius estimate and
\eqref{rowdom}. This completes the derivation of
\eqref{cutstrip} under the single-ray agreement hypothesis
for the two orientations.

\subsection{Common parameters for the reflected columns}
\sectionopening{In this subsection, we choose common parameters for a finite list of reflected columns so that Lemma~\ref{twoscaleineq} applies to their joint matrix.}

Fix $V$ and a finite list of nondegenerate thresholds
$(x_i,b_i)$. The auxiliary word lengths of the normalized
tensors can differ. Their exposed word at the contraction
with the old test is always in $\Omega_j$. A sector records
$i$ at the endpoint, with blanks on the unused slots.

For any finite list of positions in a disk of radius $R$,
distributing a common bit from the center contributes at most
$\pi R\log 2$ by \eqref{copyup} and the half perimeter
of the disk. This estimate is independent of the number
of auxiliary slots.

Take the inner filter on $(j,\Xi,\epsilon)$ in the stated
order. The undilated normalized tensors have bounded
radii along this filter. Against the reflected plain test
their normalized sizes after any internal dilation
$0<\delta\le1$ are at most one by \eqref{rowdom}
and homogeneity.

Thus the power argument for
\eqref{specialstrip} applies to the new columns and
plain columns against plain tests. Its internal scale
$\eta$ is $\delta$, while the external parameter $c$
remains unchanged. For mixed tests with the original
partition filtrations take an ultrafilter at $0^+$ for the same
$\delta$. This preserves the ordinary right limits
on the restricted lists used in \eqref{specialstrip}.

In this enlarged system \eqref{cuttests} identifies
each new column with its cut modulo $K$. To compare
with the original system replace each cut by a finite
meet including the parameter zero. These meets, their
images under the columns of $V$, the sum of the images
and its join with $B(c')^r$ are finite systems on the
original tags. Their ranks agree in the two systems
by \eqref{tagrel} and Section~\ref{tagsystems}.

The losses
on passing to the full cuts are at most the sum of the
individual losses of the finite meets. These tend to
zero since all the meets are inside $B(c)$. Thus
\eqref{specialstrip} transfers to \eqref{cutstrip}
for the sum. Only the recognition of a single cut
uses the Euclidean model of its ray. The sum is taken
in the enlarged common system, so this step imposes
no joint Gaussian law on incomparable partition filtrations.
\proofstep{A single limit after the word limit}
We now choose $\epsilon$ and $\delta$ as functions of $\Xi$,
keeping both orientations of each ray. This permits a direct
comparison of the cuts at any two fixed heights.

\begin{proposition}[A simultaneous limit for reflected columns]\label{omitdiagonal}
Let $\epsilon=\epsilon_\Xi>0$, $\delta=\delta_\Xi>0$
satisfy
\[
     \epsilon,\delta\longrightarrow0,\qquad
                    \delta\epsilon\Xi\longrightarrow\infty .
\]
For example one may take $\epsilon=\Xi^{-1/2}$ and
$\delta=\Xi^{-1/4}$. Construct any fixed finite list
of the reflected columns above with these parameters,
including plain columns if desired. Against plain tests
at any fixed height $t>0$, take column parameters $a_i$
with weights $t a_i$.

Then after the word limit the
normalized sizes $N_t(a,V)$ converge as $\Xi\to\infty$
to the dimensions of the indicated sums of cuts in
the original system, independently of $t$. The strip
formula \eqref{cutstrip} follows with these choices.
\end{proposition}
\begin{proof}
We first give bounds before reflecting. For one ray put
\[
 \begin{aligned}
 q&=\Pr(Z<b),\qquad w=zP,\qquad
 \gamma_\Xi=(n+1)/w,\\
 \vartheta_\Xi&=q-\frac1{\Xi v\sqrt{2\pi}}
             -\frac{\exp(\gamma_\Xi)-1-\gamma_\Xi}{\gamma_\Xi}.
 \end{aligned}
\]
Since $w=\exp(\Xi^2v^2/2-\Xi b)$, we have
\[
 0<\gamma_\Xi\le\Xi^{-1}+w^{-1},\qquad
 \vartheta_\Xi=q+O_{b,v}(\Xi^{-1})>0
\]
for all sufficiently large $\Xi$.

In \eqref{omitcost} one may
use $\vartheta=\vartheta_\Xi$. Indeed
\[
 \begin{aligned}
 q-d&=\int_0^\infty \e^{-\Xi u}\varphi_v(b-u)\dd u
                      \le\frac1{\Xi v\sqrt{2\pi}},\\
 \sum_{l=2}^{n+1}\frac{\binom{n+1}l}{n+1}w^{1-l}
 &\le\sum_{l\ge2}\frac{\gamma_\Xi^{l-1}}{l!}.
 \end{aligned}
\]
Here $n$ is fixed throughout the word limit.

Take any $0<\delta'\le1$ at this fixed $\Xi$.
The convexity calculations above give, for
$0\le y\le\delta'\epsilon\Xi$,
\[
 \begin{aligned}
 \liminf_j L_1(\tau_{\delta'},u_0)&\ge H\log\vartheta_\Xi,\\
 \limsup_j L_1(\tau_{\delta'},u_y)
 &\le yb+y\left(\frac{\log\Xi}{\Xi}
              -\frac{H\log\vartheta_\Xi}{\epsilon\Xi}\right).
 \end{aligned}
\]
Fix $\Xi,\epsilon$ first and put
$E_\Xi=\log\Xi/\Xi-H\log\vartheta_\Xi/(\epsilon\Xi)$.
The internal dilation by $\delta'$ multiplies the
normalizing weight $-B$ as well as the other internal
weights. For $0\le y\le\delta'\epsilon\Xi$ the
coefficient $\lambda=y/(\delta'\epsilon\Xi)$ lies in
$[0,1]$. Convexity in the input displacement and
homogeneity give
\[
 \begin{aligned}
 \limsup_j L_{\delta'}(\tau_{\delta'},u_y)
 &\le \lambda\delta'
       \limsup_j L_1(\tau_*,u_{\epsilon\Xi})\\
 &\le y(b+E_\Xi).
 \end{aligned}
\]
The omitted plain term is nonpositive by \eqref{rowdom}.
At $S=\delta'+(1-\delta')/\alpha$ the same domination
bounds the limiting value by
$S\log\mathbb E\e^{(y/S)Z}=y^2v^2/(2S)$.
Consequently for every $0<\alpha<1$,
\[
 \limsup_j L_1(\tau_{\delta'},u_y)
 \le(1-\alpha)y(b+E_\Xi)+\alpha y^2v^2/(2S).
\]
Take $\alpha\downarrow0$ with all the other parameters
fixed. In particular the coefficient $E_\Xi$ is
independent of $y$ on the stated interval. No estimate
uniform in $S$ before the word limit has been used.

At height $t$ rescale to height one. The normalized
test then has internal scale $\delta'=\delta/t$,
eventually at most one. Each fixed $y$ is eventually
allowed, the upper error tends to zero, and the lower
bound tends to $\log q$. For the displayed example both
errors are $O_{b,v,y}(\Xi^{-1/2})$ after the word limit.
The radius after rescaling has upper limit at most
$(2+\epsilon)\delta/t$ in that limit.

For clarity, at physical height $t$ take the ordinary
letters $u_{ty}$ with output weights $-td$ and give each
special column the external weight $tc$. On dividing
positions and weights by $t$, the ordinary test is $u_y$
at parameter $d$, and the internal dilation of the
special column is $\delta/t$ at parameter $c$.
For a fixed list take the maximum of the finitely many
$y$ in the condition $y\le(\delta/t)\epsilon\Xi$.
The conditional replacement bound is independent of the
number of defining tests. More precisely, for
$B(a)=\bigwedge_j K_{y_jx_j}(d_j+a)$ the all-ones
matrix and simultaneous height scaling give in the limit
\[
 [W(c):B(a)]=\e^{c-a}[W(0):B(0)],\qquad
 W(c)\le U_0(c)+B(a).
\]
The scalar exponential estimate of \eqref{cuttests}
is applied to a single defining test at a time.

Construct the auxiliary test for $F^R$ with threshold
$-b$ and parameter $-c$. Reflect about physical height
$t/2$, leaving all internal weights unchanged. The
ordinary input at parameter $-d$ becomes an output
at parameter $d$. Thus the normalized pairing acquires
the factor $\e^{c-d}$. At $d=0$ the limiting upper
bound is $\e^{c-yb}$, and the plain lower bound is
$\e^c\Pr(Z<-b)=\e^c\Pr(Z\ge b)$ since $v>0$.
For the upper bound at $d=-ym_0$, $m_0<b$, the
corresponding value is at most $\e^{c-y(b-m_0)}$.
These are the two comparisons used in
Section~\ref{recognize}.
Include the original height-one tests after rescaling. Along any free
ultrafilter in $\Xi$ the enlarged matrix ranks exist:
on a single pair use \eqref{rowdom} against the original
opposite test, then \eqref{weightsum} for finite lists.
The block and conditional replacement arguments apply
since the radius goes to zero.

Thus \eqref{cuttests}
holds for every added column. Recognition and the finite
meet comparison above identify every resulting image
dimension with the same original one. The sequence of
normalized sizes after the word limit is bounded. Since
every free ultrafilter gives that limit, it converges.

Finally in the proof of \eqref{specialstrip} one can
keep the heights distinct even throughout the squaring
argument. At fixed $0<h<s$, $\lambda=h/s$, write
$i_h(X)$ for the intersection dimension at $h$.
Fix $0<h<s$ and $m\ge1$. At a given $(j,\Xi)$ use the
same reflected column tensor for each occurrence of $i$,
including its internal weight $-\delta B_i$ in the
normalization. The external weights at the two heights are
$h a_i=s(\lambda a_i)$, where $\lambda=h/s$.
Only after writing the two-height inequality do we divide
the positions and weights by the respective heights. The
internal dilations are then $\delta/h$ and $\delta/s$.
For any fixed finite family of ordinary tests with slopes
$y_i$, both inequalities $y_i\le\delta\epsilon\Xi/t$,
$t=h,s$, hold for large $\Xi$. At each fixed $m,h,s$ take the word limit first. For
all required concatenations of the Kronecker lists take
one common free ultrafilter in $\Xi$, as in the four-block
calculation above. Their normalized sizes are bounded
by \eqref{weightsum} and the individual product bounds,
since the number of factors is fixed. The one-copy
quantities have the ordinary limits already proved.
The auxiliary concatenation ranks will disappear from
the inequality before taking roots.

For $m=2^k$ the product formulas and the intersection
inequality at $h$, followed by Lemma~\ref{twoscaleineq}
on the product, give
\[
 \lambda i_h(X)^m\le
 \lambda i_h(X^{\otimes m})\le N_s(\lambda a,V)^m .
\]
Here the tensor notation denotes just the repeated
Kronecker lists.

For each fixed $m$ the product rules
at the two heights use vanishing radii and fixed sector
alphabets. The right side needs only the product of
the original tests, even though the intersection on
the left uses their concatenations with plain columns.
Take $m$th roots and then $k\to\infty$. By the common
identification just proved, for parameters all equal
to $c\ge0$ we obtain
$i_h(X)\le\e^{\lambda c}\dim X(0)$. Let $s$ tend to
infinity after the power limit. Monotonicity gives
the reverse bound $\dim X(0)\le i_h(X)$, and translation
finishes the strip calculation.
\end{proof}

\section{The Euclidean model and comparable partitions}\label{eumodel}
\sectionopening{In this section, we verify Input~\ref{euctag} for independent
letters and use the successive partitions of a chain to construct
these letters. Theorem~\ref{letterlaw} compares the alphabets
in Section~\ref{boxprod}.}

Fix a homogeneous Euclidean planar valuation $F$ as in
Corollary~\ref{compactplanes}. Identify $E$ with $\R^q$ by
an orthonormal basis. For existence one may take $n_l=2^M$
and $d_l=\log 2$ for all $l$. We give the calculation for
general sizes.

Fix $q$ coordinates with alphabet sizes $n_l=n_l(j)\ge1$ and suppose
\[
 \log n_l/M\longrightarrow d_l>0,\qquad
 M=2^j,\quad \sigma=\sqrt{2/M},\quad \rho=\sqrt{\sigma}.
\]
Use independent letters $\omega_l\in\{1,\ldots,n_l\}$,
$m=\prod_l n_l$. For $\xi\in\R^q$ put
$u_l=\sigma\xi_l/\sqrt{d_l}$. At each endpoint put
the tag at horizontal coordinate zero, the full word
at $-\rho$, and the separate letters at $u_l$. Use the
internal weight
\[
                -\tfrac12\sum_l(\rho+u_l)\log n_l .
\]
Use one sector per occurrence on each side, including
repeated tags. Give every sector its own full-word and
coordinate slots, with fixed blanks when inactive.
At horizontal coordinate zero the sector index is retained.
Use the weight $+c$ on the column and $-d$ on the output
in addition to the internal weights. Normalize by subtracting
$\log m$ as in \eqref{rankN}, using the same ultrafilter
$\mathcal U$. Since $\sigma/\rho\to0$, the full word
lies to the left of every coordinate for all sufficiently
large $j$ for each fixed finite list of real vectors.

Write $W_j=\prod_l\{1,\ldots,n_l\}$. Denote by $A_i(\omega)$
the basis tensor with column index $i$, word $\omega$ and
letters $\omega_l$ in the slots of $i$, and blanks in all
other column slots. Define $B_k(\omega)$ on the output side
in the same way. With weights on the endpoint indices only, put
\[
 T_j(V)=\sum_{k,i}\sum_{\omega\in W_j}V_{ki}
             B_k(\omega)\otimes A_i(\omega),\qquad
 X_j(V)=m^{-1}\exp\mathcal V_F(T_j(V),w).
\]
Set $X_j(0)=0$. The desired rank is
$N(V)=\lim_{j\to\mathcal U}X_j(V)$. The same $\mathcal U$
is used for every matrix and every assignment of tags.
For a single nonzero entry the total weight $w_0$ is constant,
and $\mathcal V_F(T_j,w)=F(T_j)+w_0$.
Indeed projection gives one inequality. Conversely the sum
over all full counts in degree $n$ has polynomially many terms
at fixed $j$, so
\[
 nF(T_j)\le\max_U F(U)+O_j(\log(n+1)).
\]
Divide by $n$ before varying $j$.
Forgetting constant indices and splitting the two word legs
into their components at the same positions now gives a
product of independent diagonals.

For a pair of tags write $w_l=\sigma\zeta_l/\sqrt{d_l}$
on the output side. At coordinate $l$ the tensor is a diagonal
of size $n_l$ at the four points
\[
             (-\rho,0),\ (u_l,0),\ (w_l,1),\ (-\rho,1).
\]
The tag is constant. Additivity and half the perimeter
give the log of the normalized size at parameters $c,d$:
\begin{align*}
 c-d+\sum_l\frac{\sqrt{1+(u_l-w_l)^2}-1}{2}\log n_l
        &\longrightarrow c-d+\tfrac12|\xi-\zeta|^2.
\end{align*}
Indeed the half-perimeter for letter $l$ is
\[
 \frac{2\rho+u_l+w_l+1+\sqrt{1+(u_l-w_l)^2}}2 .
\]
Adding the two internal weights and subtracting the
normalization leaves the coefficient of $\log n_l$
in the preceding display. More explicitly,
\[
 \frac{\sqrt{1+(u_l-w_l)^2}-1}{2}\log n_l
 =
 \frac{(\xi_l-\zeta_l)^2}{d_l}
 \frac{\log n_l/M}{1+\sqrt{1+(u_l-w_l)^2}}.
\]
For $V\ne0$ let $V^{ki}$ retain just entry $(k,i)$, and
use the union of the slots throughout, with blanks at unused
slots. If $g_j$ is the full diagonal value per logarithm, then
\[
 \max_{k,i}X_j(V^{ki})\le X_j(V)
 \le\left(\sum_{k,i}X_j(V^{ki})^{1/g_j}\right)^{g_j}.
\]
Indeed both sector indices can be projected at the endpoints.
The upper bound is \eqref{weightsum}, with the common
normalization inside the sum. For a nonzero matrix,
$1\le g_j\le 1+O(\rho+\sigma)$ by projection and
\eqref{transportlegs}. Thus $0<N(V)<\infty$.

The laws of Section~\ref{taglaws} apply as the radii
tend to zero. During interpolation keep distinct slots for all occurrences,
even at equal vectors. For each fixed degree and choice
of counts this leaves a fixed coefficient array, with
affine positions and weights. The supremum of its convex
logarithmic values is therefore convex.

To pass between separate and shared slots for equal
vectors on one side, copy the sector index from the
endpoint to all slots on that side. If their horizontal
coordinates and zero lie in an interval of length $R$
and there are $p$ sectors, the increase in the weighted
value is at most $R\log(1+p)$ by \eqref{copyup} and
Section~\ref{taglaws}. With the index present, splitting
or combining the slots is a local relabeling on the
support. Erase the extra indices afterward. The bound
works in either direction and $R=O(\rho+\sigma)$ for
any fixed list. This gives the matrix operations of
Section~\ref{taglaws} in the limit. The block proof there
uses the same estimate for the two block indices.
For comparisons use the union of the source and target slots.
After combining slots for equal vectors the permitted matrix
acts at the endpoint alone. A column change $c'\le c$
or an output change $d'\ge d$ decreases the weight, since
the internal weight at a fixed vector is unchanged.
For simultaneous shifts by $s$ on columns and $t$ on outputs,
every type of degree $n$ changes weight by $n(s-t)$. Hence
\[
 N((\zeta_k,d_k+t)_k,(\xi_i,c_i+s)_i,V)
 =\e^{s-t}N((\zeta_k,d_k)_k,(\xi_i,c_i)_i,V).
\]
For the convexity inequality keep the sectors separate
at its three arguments and take the common ultralimit.
The nonzero case has a positive finite limit and the
zero matrix is immediate. Section~\ref{tagsystems} now
gives the realization of Input~\ref{euctag}, also when
$q=0$.

\subsection{Returning the full word to zero}
\sectionopening{In this subsection, we use \eqref{copydown} and \eqref{copyup}~(\S\ref{copyindex}) to remove the displacement of the full word when all coordinates are nonnegative.}

Assume $u_l,w_l\ge0$ in every sector. For a nonzero
matrix with $p$ columns and $p'$ outputs denote the
weighted values before subtraction of $\log m$ at
offsets $0$ and $\rho$ by $v_0$ and $v_\rho$, respectively.
We prove
\[
 0\le v_\rho-v_0\le
 \rho\big(\log(1+p)+\log(1+p')\big).
\]

At offset zero combine the full words at each endpoint
into one common word, retaining the sector index there.
At degree $k$ prescribe only the counts of the column
and output indices. This gives the same supremum by
Section~\ref{taglaws}, since those counts fix the
weights. On any nonzero such restriction the group
\[
 \prod_{\nu=1}^k\prod_{l=1}^q
               \mathfrak S_{\{1,\ldots,n_l\}}
\]
acts transitively on the $m^k$ possible word tuples.
Use the same permutation at every reading of a letter
in a given factor, leaving all blanks fixed. Neither
the sector indices nor the matrix coefficients change.

Append the common word at $(-\rho,0)$ and at
$(-\rho,1)$, retaining both original words. The action
extends to the first copy, so \eqref{copydown} applies
successively. The two changes of half-perimeter telescope
to $\rho$, since the original convex hull is in the
right half-strip and contains the vertical segment
between the endpoints. The same total is obtained
in \eqref{copyup} by using the endpoints as readers,
then adjoining the first new point to the readers.
Thus the increase is exactly $\rho k\log m$.
The two changes of weight sum to $-\rho k\log m$.
The augmented tensor with both common copies therefore
has weighted value $v_0$.

Copy each sector index to the displaced point on its side.
By \eqref{copyup} the total increase per tensor factor
is bounded by $\rho(\log(1+p)+\log(1+p'))$.
At that point replace the common word and index by
the tuple of sector words with a blank in every inactive
sector. This is a local relabeling, and erasing the
words at zero gives the tensor of value $v_\rho$.

Conversely, from this latter tensor recover at zero
each coordinate of each sector, with a blank when
inactive. This letter is read at its displaced sector
word and at its coordinate slot. Their segment contains
the endpoint, so \eqref{copyup} gives zero increase.
At zero these coordinates give the full word. At the
displaced point forget the sector index, retaining the
active word. This gives the augmented tensor and proves
the lower bound. For the empty tuple the word is constant.
Thus the asserted estimate holds at each word
length, and its right side tends to zero as $j\to\infty$.

\subsection{Splitting the words of a chain}
\sectionopening{In this subsection, we decompose the words of a chain into successive letters to obtain the Gaussian law \eqref{normalrank} for comparable partitions.}

Suppose all partitions in the chosen list of partition filtrations
belong to one chain. Complete it by equality and the
trivial partition. Order its distinct members $Y_0,\ldots,Y_q$
from trivial to equality. Every word of $Y_{l-1}$ lifts to
the same number $n_l$ of words of $Y_l$. In fact, writing
$a_D=|D|/|\Omega|$ and arranging the finer symbols separately
in the positions occupied by each coarser symbol gives
\[
 n_l=\frac{\prod_{D\in Y_{l-1}}(Ma_D)!}
                {\prod_{D\in Y_l}(Ma_D)!}.
\]
Let $W_l$ be the words of $Y_l$ and
$\pi_l:W_l\to W_{l-1}$ the coarsening. For $j\ge b$,
where $|\Omega|=2^b$, choose a bijection
$\beta_{l,v}:\pi_l^{-1}(v)\to\{1,\ldots,n_l\}$
for each $v\in W_{l-1}$. Starting with the sole element
of $W_0$, the recursion
\[
 w_l=\beta_{l,w_{l-1}}^{-1}(\omega_l)
\]
gives a bijection from the first $l$ letters onto $W_l$.
In particular $m=|\Omega_j|$, and $\log m=h_j$ exactly.
Use this single bijection at each occurrence of each
observation in all matrices at depth $j$. A new choice
at another depth changes no rank, since the maps at a
fixed depth are relabelings and no tensor identifies
letters at different depths.

We have
\[
 \log n_l=H_j(Y_l)-H_j(Y_{l-1}),\qquad
 d_l=H(Y_l)-H(Y_{l-1})>0.
\]
The factorial estimate gives $M^{-1}\log n_l\to d_l$.
Strict positivity follows since some part splits into
at least two parts of positive mass. A chain with no
strict refinement gives the empty tuple.
Set $s_l(x)$ equal to the length of the interval of
positive levels at which $x$ observes at least $Y_l$.
Then $\lambda_x=s_l(x)$ on $(H(Y_{l-1}),H(Y_l)]$
up to endpoints, and
\[
 c_j(x)=\tfrac{\sigma}{2}\sum_l s_l(x)\log n_l,\qquad
 \xi_l(x)=s_l(x)\sqrt{d_l}.
\]
At a positive breakpoint $t$ let $x(t)=Y_a$. Then
\[
       l\le a\quad\Longleftrightarrow\quad 0<t\le s_l(x).
\]
Indeed the positive levels of observation of $Y_l$
form an initial interval closed at its positive right
endpoint. If $s_l(x)>0$ this endpoint is a true
breakpoint. Thus the slot of $x(t)$ is a bijective
encoding of the tuple of precisely those letters with
$s_l(x)\ge t$.

At offset zero give each occurrence its own slots
and retain the common word and sector index at the
endpoint. From the partition slots we may read the
$l$th letter at $\sigma s_l(x)$ whenever $s_l(x)>0$,
and at zero otherwise. In the reverse direction copy
the $l$th letter, with a blank outside the sector,
to $\sigma t$ for every required breakpoint $t$.
The endpoint and the slot at $\sigma s_l(x)$ both
read this letter, so each copy is free by \eqref{copyup}.
Group the letters at $\sigma t$ and invert the
bijection with the $Y_a$ word. These two operations
preserve the weights, since the internal weight at
offset zero is exactly $-c_j(x)$. Hence the two
weighted values agree at every $j\ge b$ with separate
sectors. The estimate above for combining repeated
slots and the bound on $v_\rho-v_0$ give agreement
of all the limiting positive-ray matrices, and the identity
\[
 \langle\xi(x),\xi(x')\rangle=\int\lambda_x\lambda_{x'}\dd h .
\]
Since $s_l(a x)=a s_l(x)$ for $a\ge0$, this is a single
comparison for every matrix with arbitrary heights and
nonnegative dilations of the listed filtrations on either
side. In particular \eqref{presdimension} applies to the
stacked tests for their intersections, including the
plain tag at dilation zero. Section~\ref{gausstags} now
gives \eqref{normalrank} and \eqref{cutstrip} on this chain.
The argument applies to the reflected valuation as well.

For a list of unrelated filtrations use the comparison
separately on each ray with the plain tag, in both
orientations. This gives the hypotheses of
Proposition~\ref{omitdiagonal}, which supplies
\eqref{cutstrip} for the whole list. Thus both conditions
on the cuts in Input~\ref{taginput} hold on each fixed box.
\proofstep{Restriction to a subset of letters}
We estimate the effect of restricting a letter read at
several positions. No transitivity assumption is needed.

\begin{theorem}[Restriction of a letter read at several positions]\label{letterlaw}
Use the weighted value of Section~\ref{taglaws} on a nonzero
tensor with a fixed finite list of legs. Let a letter
$\omega$ in a finite alphabet $A$ be readable at each
leg of a subset $S$ on the support. Retain only letters
that occur. Let $d>0$ be the diagonal constant on $S$,
and $g$ the diagonal constant on the entire list.
Write $v(t)$ for the weighted value after adding
$t_\omega$ at one reading leg.

Then $v$ is differentiable.
At every $t$ its gradient $\mu_t$ is a strictly positive
probability vector on $A$ and
\[
 g\log\sum_\omega\mu_t(\omega)\e^{h_\omega/g}
 \le v(t+h)-v(t)\le
 d\log\sum_\omega\mu_t(\omega)\e^{h_\omega/d}.
\]
In particular, if $v_B$ is the original weighted value
restricted to the letters in a nonempty $B\subset A$,
\[
       g\log\mu_0(B)\le v_B-v(0)\le d\log\mu_0(B).
\]
\end{theorem}
\begin{proof}
Absorb $t$ in the initial weights.

For a positive vector
$w$ put
\[
             C_a(w)=\exp\big(v(a\log w)/a\big)
                 \qquad (a>0).
\]
These functions are positively homogeneous and continuous,
since a constant shift adds that constant to the value
and the value is monotone in the shifts. We prove
\[
 C_d(w+w')\ge C_d(w)+C_d(w'),\qquad
 C_g(w+w')\le C_g(w)+C_g(w').
\]

\emph{The reading legs.} First let the $w_\omega$ be
positive integers. At the legs of $S$ append a common
index in $\{1,\ldots,w_\omega\}$ of weight zero.
The weighted value becomes $v(d\log w)$. Indeed in a
power fix the original full counts, leaving the new
indices unrestricted. The counts fix all the old weights
and the multiplicities $n_\omega$.

The enlarged tensor
of these counts is the old one times a diagonal on $S$
of size $\prod_\omega w_\omega^{n_\omega}$, by numbering
the available index strings at each reading leg in
the same order. These coarser counts suffice by the
count refinement rule of Section~\ref{taglaws}.

For $w+w'$ the appended range splits at $w_\omega$,
giving two sectors at all the reading legs. In degree
$k$ prescribe $l$ positions of the first kind in number,
allowing all $\binom kl$ interleavings. Use full counts
from a chosen type in each sector on the reading legs,
and their sums on each other leg.

Copy the sector word
to all remaining legs with value at most
$(g-d)\log\binom kl$ by \eqref{copyup}. At these legs
one can now impose the individual counts within each
sector. Reading the two subsequences in order gives
the product of the two prescribed types and a diagonal
on all legs of size $\binom kl$.

The increase net of copying
is at least $d\log\binom kl$. All restrictions preserve
the total weight. Repeating the chosen types to make
$l/k\to\lambda$ and taking their suprema gives
\[
 v(d\log(w+w'))\ge
 \lambda v(d\log w)+(1-\lambda)v(d\log w')
                  +d\mathcal H(\lambda,1-\lambda).
\]
For repetition one may impose the original counts in
each consecutive group of the corresponding subsequence.
Optimizing gives the first inequality, extended to real
weights by homogeneity and continuity.

\emph{All legs.} Put $w_0=w$, $w_1=w'$, $W=w_0+w_1$.
Fix a nonzero full type in degree $k$ with common
letter distribution $\alpha$. Repeat its counts $m$
times, writing $n=mk$. The new type contains the
$m$-fold product of the old one by restriction.
Choose joint counts $n_{\omega i}$ with first margin
$n\alpha$ and proportions tending to
\[
            \pi_{\omega i}=\alpha_\omega
                        \frac{w_i(\omega)}{W(\omega)},
                  \qquad i=0,1 .
\]

Write $n_i=\sum_\omega n_{\omega i}$ and $\gamma$ for
the second margin of $\pi$. A uniform binary word of
counts $n_i$ has these joint counts with any fixed
letter word of type $\alpha$ with probability
\[
 p_n=\frac{\prod_\omega\binom{n\alpha_\omega}{n_{\omega 0}}}
                 {\binom n{n_0}},\qquad
 -n^{-1}\log p_n\longrightarrow
        \mathcal H(\gamma)-\mathcal H_\pi(i\mid\omega).
\]
There is a cover of all the letter words by at most
$\lceil(1+n\log|A|)/p_n\rceil$ such binary words.
At each step some word covers at least the fraction
$p_n$ of those still uncovered, by averaging. Assign
each letter word to the first covering word, using
a projection at a single reading leg.

For one covering word, permute the $n$ positions into
its two groups. On group $i$ use instead the weights
with additional term $g\log w_i(\omega)$. This changes
the total added weight from that for $W$ by exactly
\[
               g\sum_{\omega,i} n_{\omega i}
                        \log\frac{w_i(\omega)}{W(\omega)} .
\]
The assigned tensor is a restriction of the product
of the two powers, of weighted value at most
$\sum_i n_i v(g\log w_i)$ with these new weights.
Indeed the full counts and the assignment are local
projections, and the new weight is constant on this
part by the joint counts. Return to the weights for
$W$ and sum the assigned tensors using \eqref{weightsum}.

The logarithmic term of the cover per position tends
to $g(\mathcal H(\gamma)-\mathcal H_\pi(i\mid\omega))$.
The error of returning the weights per position tends
to $g\mathcal H_\pi(i\mid\omega)$. Hence the original
normalized type value with the weights for $W$ is at most
\[
 \sum_i\gamma_i v(g\log w_i)+g\mathcal H(\gamma)
                  \le g\log\big(C_g(w_0)+C_g(w_1)\big).
\]
Take the supremum over the original types. This proves
the second inequality.

\emph{One probability vector.} In a sequence of types
approaching $v(0)$ take a limit $\mu$ of their common
letter distributions. Testing those types at every
shift gives
\[
 v(h)-v(0)\ge\sum_\omega\mu(\omega)h_\omega.
\]
For any vector $z$ with $\mathbf1+z>0$ it follows that
\[
 \frac{C_a(\mathbf1+s z)}{C_a(\mathbf1)}
    \ge \exp\left(\sum_\omega\mu(\omega)\log(1+s z_\omega)\right)
    =1+s\,\mu\cdot z+O_z(s^2)
\]
for small $s$ of either sign.

The homogeneous inequalities
prove convexity for $a=g$ and concavity for $a=d$.
Compare the slope to $s=1$ with the slope to small
positive $s$ for $g$, and with the slope from small
negative $s$ to zero for $d$. Thus
\[
 \frac{C_g(\mathbf1+z)}{C_g(\mathbf1)}
   \ge1+\mu\cdot z\ge
 \frac{C_d(\mathbf1+z)}{C_d(\mathbf1)} .
\]
Use $z_\omega=\exp(h_\omega/a)-1$ separately on the
two sides. The resulting logarithmic bounds agree to
first order, so $\mu$ is the unique gradient.

Finally
penalize the letters outside $B$ by a common shift $-R$.
The value tends to $v_B$ by projection from below
and \eqref{weightsum} applied to the two parts from
above. The bounds give the asserted restriction
inequalities, and every singleton has positive mass
since its restricted value is finite.
\end{proof}

\proofstep{A quantitative comparison on different rays}
We use the auxiliary columns only in the matrix tests.
The bound below concerns the limit in $j$ for each fixed $\Xi$.

\begin{theorem}[Rank approximation on different rays]\label{twoblocktransfer}
Use the hypotheses on the two orientations of the
separate rays in Proposition~\ref{omitdiagonal}.
Take its original counts $n$ with
$\epsilon=\Xi^{-1/2}$, $\delta=\Xi^{-1/4}$.
For fixed $t>0$ and large $\Xi$ use the reflected columns at height $t$
with parameters $c_i$, thresholds $b_i$, and coefficient
matrix $V=(v_i)$. Then after the word limit,
\[
 \left|N_t(c,V)-\dim\sum_i v_i S_{x_i}(c_i,b_i)\right|
 \ll \frac{1+\log\log\Xi}{\sqrt{\log\Xi}} .
\]

The constant may depend on $t$ and the fixed list.
One may include plain columns with arbitrary parameters.
The estimate implies \eqref{cutstrip} without first
realizing the added columns in the original rank space.
\end{theorem}
\begin{proof}
Rescale to height one with $\delta'=\delta/t$. Work at
fixed large $\Xi$ after taking the word limit. Write $W_i$
for the new column tag at parameter $c_i$, $U_i$ for
the plain tag at $c_i$, and $O$ for a plain output at
parameter zero. Use $\mathcal N$ for the normalized
exponential on lists including the new tags.

Only the
ordinary tags will be interpreted as subobjects.
The empty list is immediate. Zero steps can be omitted and full steps represented
by plain columns. Write $v_i^*>0$ for the standard
deviation on each remaining nonconstant ray.

We give the bounds controlling all uses of $\mathcal N$.
For a bounded number of blocks, write $A\lessdot B$
to mean $A\le\exp(C\delta')B$ with a constant independent
of $\Xi$. We use
\[
 \begin{aligned}
 \mathcal N(M+M')&\lessdot\mathcal N(M)+\mathcal N(M'),\\
 \mathcal N(M)+\mathcal N(M')&\lessdot
     \mathcal N\begin{pmatrix}M&D\\0&M'\end{pmatrix}.
 \end{aligned}
\]
Use common slots for duplicate tags, with a separate
index at the endpoint.

Thus insertion and deletion of
zero coefficient vectors or columns, duplication and reversible shears
on identical tags contribute zero. The first inequality
is \eqref{weightsum} with full diagonal constant
$1+O(\delta')$. For the second use the block proof
of \eqref{tagblock}, copying the bit also on blanks.
On each side the total value is bounded by $\pi R\log2$
for slots within radius $R$ of that endpoint by successive
uses of \eqref{copyup}.

The upper limit of the radii
is at most $(2+\epsilon)\delta'$ by the construction.
This applies also to ordinary test parameters depending
on $\Xi$, since they are fixed during the word limit.
The product of a fixed number of these error factors is
still $\exp(O(\delta'))$.

Replacing any $W_i$ by $U_i$ can only increase the value
up to the same factor by the conditional proof of
\eqref{rowdom}, after reflection. If its slots are
shared with another occurrence, first separate the
marked occurrence by distributing one bit, then erase
the bit afterwards. All contributions are independent of the
number of internal letters of $W_i$. No exact block
additivity at fixed $\Xi$ is asserted.

Choose $y>1$, $d_i=b_i-\theta$, with $\theta>0$ to
be specified. Let $R$ denote the diagonal list of tests
$K_{y x_i}(-y d_i)$, taken as zero tests on the plain
columns. In matrix notation $RU$ uses ordinary inputs
$u_i$ with tags $U_i$, reading input $i$ in test $i$.
Similarly $RW$ uses inputs $w_i$ with tags $W_i$.
Write $LW$ for the plain outputs $Lw$ and set
\[
 B_L=\binom{RU}{LU},\qquad
 A_L=\begin{pmatrix}RU&0\\LU&LW\end{pmatrix}.
\]
On the ordinary lists put $D_i=D_y(d_i)$ of
Proposition~\ref{onerowcut} at height $c_i$, or $B(c_i)$
for a plain column. Projection onto the first block gives
\[
 \mathcal N(B_L)=\mathcal N(RU)+\dim L\big(\textstyle\prod_i D_i\big) .
\]

The two bounds on the mixed test are
\[
 \mathcal N(RU)+\mathcal N(LW)\lessdot\mathcal N(A_L)
      \lessdot\mathcal N(B_L)+\mathcal N(RW).
\]
The first is triangular. For the second insert the
missing $Rw$ in the first output and subtract it as
an error. Replace $W$ by $U$ in the resulting main
matrix, then remove the duplicated columns. To go
in the other direction apply the following shear to
the direct sum of $VW$ and $A_I$, with $I$ the identity:
\[
 (V(w+w'),Ru,u+w')\longmapsto
                      (V(w-u),Ru,u+w').
\]

The inputs are $w,u,w'$ in that order. The change
$w\mapsto w+w'$ is permitted, and the last output
has plain tag on every output coordinate. Subtract its image under
$V$ from the first output. Up to signs and reordering
the diagonal blocks are $A_V$ and $IW$. Dropping the
$w$ inputs in $A_V$ leaves $B_V$, so
\[
 \mathcal N(B_V)+\mathcal N(IW)
   \lessdot\mathcal N(VW)+\mathcal N(A_I)
   \lessdot\mathcal N(VW)+\mathcal N(B_I)+\mathcal N(RW).
\]
Only the upper bound from splitting the direct sum was
needed on the right.

It remains to control subtraction of the large common
term. For $y\le\delta'\epsilon\Xi$, the one-entry
estimates in the proof of Proposition~\ref{omitdiagonal},
before the limit in $\Xi$, give
\[
 \begin{aligned}
 \mathcal N(RW)&\ll\exp(-y\theta+O(y/\sqrt\Xi)),\\
 \mathcal N(IW)&\ge\sum_i\dim S_{x_i}(c_i,b_i)
                           -O(\delta'+\Xi^{-1/2}),\\
 \mathcal N(RU)&=\sum_{i:\,v_i^*>0}
             \exp(c_i+y d_i+y^2(v_i^*)^2/2).
 \end{aligned}
\]
Here plain columns contribute their full mass to the
middle bound. Use the block estimates for the first
two bounds.

The constants in the single-entry upper
error before multiplying by $y$ are independent of $y$,
as follows from the displayed estimate with
$\vartheta_\Xi$ there. Also $\mathcal N(VW)=O(1)$
by replacement by plain columns. Put
\[
 y=\frac{\sqrt{\log\Xi}}{4(1+\max_i v_i^*)},\qquad
 \theta=\frac{\log y}{y},
\]
using zero standard deviation for plain columns.
For large $\Xi$ this choice is admissible. Then
$\mathcal N(RU)\ll\Xi^{1/8}$, $\mathcal N(RW)\ll1/y$,
and the errors from the multiplicative comparisons are
$O(\delta'\Xi^{1/8})$. Moreover
\[
  \sum_i\Delta(D_i,S_{x_i}(c_i,b_i))\ll 1/y+\theta
\]
by \eqref{onerowerror} and the bounded normal densities.
Put $R_0=\mathcal N(RU)$, $E_0=\mathcal N(RW)$ and
$D=\prod_iD_i$.  For the two fixed matrices $I,V$ the
upper estimates on $A_L$, together with $\dim LD=O(1)$,
bound all the mixed terms by $O(1+R_0+E_0)$.
Consequently expanding the multiplicative errors gives
\[
 \begin{aligned}
 \mathcal N(VW)&\le \dim VD+E_0+
               O\big(\delta'(1+R_0+E_0)\big),\\
 \mathcal N(VW)&\ge \dim VD+\mathcal N(IW)-\dim D-E_0-
               O\big(\delta'(1+R_0+E_0)\big).
 \end{aligned}
\]
Here the cancellation of $R_0$ takes place at fixed $\Xi$.
The last error is $O(\Xi^{-1/8})$ for the chosen $y$,
and $\dim D-\mathcal N(IW)\ll y^{-1}+\theta+\delta'$.
The rank loss under $V$ is
bounded by the sum of the input distances. This proves
the estimate.

In particular the two heights used on both sides
of Lemma~\ref{twoscaleineq} now give the same limit for
each original list and for its concatenation with the
plain identity. Apply the last power argument of
Proposition~\ref{omitdiagonal}, taking $\Xi$ to infinity
at each fixed number of copies. Products of the numerical
ranks use the slot rearrangement of Section~\ref{twoscale}
with vanishing radii. Thus the intersection bound there
applies and proves \eqref{cutstrip}.
\end{proof}

\section{Disjoint boxes}\label{boxprod}
\sectionopening{In this section, we compare the balanced words on two
disjoint boxes with those on their product by a covering argument.
Theorem~\ref{integratedkernel} gives the resulting rank formula.}

In two disjoint boxes the product of the two balanced
word sets is a set $A$. The balanced words for the joint
alphabet identify with a subset $B$ of $A$. Then
\[
             D=|A|/|B|\ge1,\qquad \log D=O(\log M)
\]
by the factorial formulas. Use pairs of partition filtrations on both
sides and the two corresponding families of auxiliary
letters. Denote the unnormalized weighted values with
common endpoint index ranging over $A,B$ by $v_A,v_B$,
using the same weights for now. The product of the two
position permutation groups acts transitively on $A$
and relabels each auxiliary slot. Both endpoints read
the full index. Write $g$ for the full diagonal constant,
$1\le g\le1+O(\sigma)$.

\additionalresult
\begin{lemma}[Comparison of the balanced alphabets]\label{balancedalphabets}
For each nonzero matrix and the same weights on the two alphabets,
\begin{equation}\label{boxcover}
 v_A\le v_B+g\log D,\qquad
 v_B+\log D\le v_A .
\end{equation}
\end{lemma}
\begin{proof}
Apply Theorem~\ref{letterlaw} with
the two endpoints as $S$, so $d=1$. The action on $A$
preserves weights and acts by local permutations.
Consequently the gradient at zero is invariant, hence
uniform by transitivity. The two inequalities follow
with $\mu_0(B)=1/D$. This argument works also for
an arbitrary nonempty subset of $A$ with the original
weights.
\end{proof}\endgroup

For the zero matrix both ranks vanish. Otherwise, subtracting
the log alphabet sizes in Lemma~\ref{balancedalphabets} gives
\[
 0\le(v_A-\log|A|)-(v_B-\log|B|)
              \le (g-1)\log D=O(\sigma\log M).
\]
The sign here uses the same weights on both tensors.
For disjoint
partition filtrations $x,x'$ the combined observation at level $t$
is the pair of observations at $t$. Its entropy is the
sum, so replacing the two centerings by the joint one
also contributes $O(\sigma\log M)$ by the factorial estimates.
A common breakpoint list is allowed by copying along
segments as in Section~\ref{taglink}.

Thus the two
normalized ranks agree in the limit. In particular
adjoining a box with plain letters on both sides leaves
all ranks unchanged. This proves consistency in
Input~\ref{taginput}. As every finite test occurs in
some box, the realization of Section~\ref{tagsystems}
applies to the resulting system on all finite supports.

For arbitrary lists on the two disjoint boxes we obtain
\begin{equation}\label{prodtag}
 N(b\star b',a\star a',V\otimes V')=
                N(b,a,V)N(b',a',V').
\end{equation}
Here $\star$ pairs the lists, combines each pair of
partition filtrations on their disjoint supports, and adds heights.
Write $T,T'$ for the two tensors in
\eqref{tagtensor} and use their separate centerings on $A$.
At either endpoint write the paired index as two indices.
Distribute the pair of matrix indices to the finitely many
auxiliary positions on that side as in Section~\ref{taglink}.

The change in weighted value in either direction is
$O(\sigma)$ for the fixed lists. At each common breakpoint
the letter of a pair is now split into its two observations,
using a blank for a trivial partition. The distributed indices
specify the slots in which to put them, even if several pairs
use the same partition filtration. The inverse operation first
uses the same indices and then groups the two observations.
Thus with $w,w'$ denoting the separate weights,
\[
 v_A=\mathcal V_F(T\otimes T',w+w')+O(\sigma)
     =\mathcal V_F(T,w)+\mathcal V_F(T',w')+O(\sigma).
\]
For the last equality keep the two sets of counts separately
at coincident legs. These counts determine the weight, so
the refinement argument of Section~\ref{taglaws} applies.
For fixed separate counts the restriction is the product
of the two restrictions. Repetition to a common degree
gives the reverse bound for the suprema. Subtract
$\log|A|=\log|\Omega_j|+\log|\Omega'_j|$ and apply
\eqref{boxcover} before taking the common limit.
If either matrix is zero both sides of \eqref{prodtag} vanish.

The same ranks are invariant under every permutation of the
alphabet of a finite box. Indeed a permutation acts letter
by letter on balanced words and carries the observations
to the corresponding observations of the transported
partitions, with all weights unchanged.
\subsection{Ranks of independent systems of equations}
\sectionopening{In this subsection, we use the comparison of balanced words in \eqref{boxcover} to prove the product formula \eqref{indarray} for systems of linear equations on disjoint boxes.}

\additionalresult
\begin{proposition}[Dimension of independent systems]\label{independentboxes}
Work at height zero in the mass-one space $E=B(0)$.
For $S\le E^r$, $T\le E^s$ write $S\odot T$ for the
subobject of $r$ by $s$ arrays $z$ defined by
$(z_{ij})_{i=1}^r\in S$ for every $j$ and
$(z_{ij})_{j=1}^s\in T$ for every $i$. In the two disjoint boxes form $S,T$ by
finite systems of rational equations with variables restricted
to steps of the respective partition filtrations, followed by rational
linear images. Then
\begin{equation}\label{indarray}
                 \dim(S\odot T)=\dim S\dim T .
\end{equation}

\end{proposition}
\begin{proof}
Use the joint auxiliary system obtained
by pairing the two enlarged lists, including the special
tests and columns from Section~\ref{omitted}. The same
product proof as for \eqref{prodtag} applies on the separate
alphabets, now with vanishing radii in the iterated limit.

Domination by the plain tag still holds in either factor
with the other fixed, by the same conditional contraction.
On ordinary tags the box comparison identifies the ranks
with those for the combined partition filtrations. All assertions
involving only the original cuts transfer by finite meets
and continuity.

Each nonconstant step $S_x(0,b)$ has two descriptions.
It is the image of its special column. It is also the
kernel in $E$ of the special test at threshold $b$.
Let $U=U_0(0)$ before passage modulo $K$ and let $K_*$ be
the kernel of the special test.  Apply output domination
to the two identical coefficient forms with kernels $K_*$
and $K$.  Replacing the first by the plain test gives
\[
 [U:K]\le[U:K_*\cap K]\le[U:K].
\]
Thus $U\cap K\le K_*$, and the kernel on $E$ is
$(U\cap K_*)/(U\cap K)$.  For $b'>b$ and $y\ge0$ the
cut $S_x(0,b')$ lies in the image of $U_{yx}(-yb')$
modulo $K$.  In comparing representatives one must retain
the plain equation if $K$ is not globally contained in
$K_*$.  Equivalently, take output domination on the sum
$U+U_{yx}(-yb')$ in place of $U$ above.  It gives
\[
      (U+U_{yx}(-yb'))\cap K\le K_* .
\]
By \eqref{cuttag} and the coordinate estimate of
Section~\ref{omitted}, the rank of the special test on this cut is therefore at
most $\exp(-y(b'-b))$.  Let $y\to\infty$ and then
$b'\downarrow b$.  The opposite dimension inequality is the
plain-input lower bound $\Pr(Z_x<b)$ for the test. Thus equality holds.
For $E$ itself use a plain column or no equation, and
for zero use no column or the plain test.

\proofstep{Compatibility of the two descriptions}
We specify the ranks being compared, since an image and
a kernel in two unrelated copies of the rank space would
not suffice here. Use the same $(j,\Xi,\epsilon,\delta)$
on both boxes in the order of limits in Section~\ref{omitted}.
For each finite list the individual omitted-coordinate
counts $n$ can differ. Only the contracted alphabet at
an endpoint has to agree within a box.

At fixed $\Xi$ take the common word limit first. Use one free
ultrafilter in $\Xi$ for all the auxiliary matrices, with
$\epsilon,\delta$ as in Proposition~\ref{omitdiagonal}.
For a single pair of tags apply the conditional replacement
on one side and then on the other, if needed, to bound its
normalized size by the ordinary one up to a factor tending
to one. Equation~\eqref{weightsum} gives boundedness for
each finite matrix.

For the lower bound on triangular matrices in \eqref{tagblock}
use the decoration by the two block bits as in
Section~\ref{taglink}. If the slots on the two sides lie
within radius $R$ of their respective endpoints, the sum of
the two increases is at most $2\pi R\log 2$ by
\eqref{copyup}, independently of the number of private slots.
The endpoint distance is one, and the full diagonal constant
is between $1$ and $1+2\pi R$ by the support function bound.
Thus the lower estimate and the upper estimate for a block
diagonal pass to the successive limits since
$\limsup_{j\to\mathcal U}R\le(2+\epsilon)\delta$.
Only the ordinary ranks
and the identified cuts must be independent of this outer
ultrafilter. A paired sector has a single external parameter,
the sum of the two parameters, so moving a summand from one
factor to the other leaves the paired tensor unchanged.

For two output lists
$b,b'$ and two column lists $a,a'$ made from ordinary,
plain and special tags, the resulting system satisfies
\begin{equation}\label{pairedalltags}
 N(b\star b',a\star a',P\otimes Q)
                      =N_1(b,a,P)N_2(b',a',Q).
\end{equation}
Indeed use separate slots for the two factors in the
finite product. To pass between them and the slots for
the paired list, send the paired sector at each endpoint
to the slots on its own side.

If the two radii there are
at most $R$ and the sector has $m$ choices, the contribution in
either direction is at most $\pi R\log m$, by telescoping
\eqref{copyup} for that single sector. Local reindexing
preserves all weights. The inner upper limit of $R$ is
at most $(2+\epsilon)\delta$ after taking the word limit,
and $m$ is fixed independently of the auxiliary word
lengths.

Thus the contribution vanishes. Apply the weighted product
rule before the rearrangement. The individual normalized
sizes are bounded in the successive limits by domination
and \eqref{weightsum}, so the product passes to the limit
also when one factor is zero.

With a plain partner of parameter zero, taking $Q=(1)$
therefore embeds all the first-box presentations
isometrically by \eqref{presdimension}, and likewise
for the other box. On ordinary tags these embeddings
agree with extension to the joint box by \eqref{boxcover}.
In particular the identification of a step by its column
or test survives simultaneous use of both embeddings.

To compare, for example, the column paired with a special
partner to the same column paired with a plain partner,
apply the conditional contraction in \eqref{rowdom} on
the second alphabet only, transposed for columns. Carry
the first alphabet unchanged. Append a duplicate of
the larger column to the test before replacing
the smaller one.

After replacement the duplicate can
be deleted, proving inclusion by equality of the two
join dimensions. The argument uses one bit to mark
the changed column, regardless of the sizes of the two
contracted alphabets. This supplies the domination used
below even in the presence of other paired tags.

First allow two forms on each side:
\[
     S=\sum_i v_i S_i
     \qquad\text{or}\qquad
     S=\{u:P u\in\prod_i S_i\},
\]
where $S_i$ are steps or trivial subobjects. For the
second form one can use a list of tests on $P$ with
the indicated kernels.

For two images it suffices to work at a single height.
Write $a=\dim S$,
$b=\dim T$, $d=\dim(S\odot T)$, and fix $z=\e^c>1$.
In the paired system write $X_c,Y_c$ for the two images
at parameter $c$ extended across the other coordinate by
the identity with plain tags. Let $D_c$ be the paired
image at total parameter $c$ and $B=E^{rs}$. Then
\[
 \dim(X_c+Y_c)=z(as+rb-d),\qquad \dim D_c=zab,\qquad
 D_c\le X_c\cap Y_c .
\]

The inclusion follows by domination of either factor and
rational column combinations. Thus $d\ge ab$. Multiply
the strip identities \eqref{specialstrip} in the separate
boxes. The product lists have four blocks, giving
\[
 (r+(z-1)a)(s+(z-1)b)
       =\dim(B+X_c+Y_c+D_{2c}).
\]
There are two overlaps to retain. By monotonicity in the
parameter,
\[
 \begin{aligned}
 B\cap(X_c+Y_c)&\ \supseteq\ X_0+Y_0,\\
 (B+X_c+Y_c)\cap D_{2c}&\ \supseteq\ D_c .
 \end{aligned}
\]
The two intersections have dimension at least $as+rb-d$ and $zab$, respectively.
Consequently
\[
 \begin{aligned}
 rs+(z-1)(as+rb)+(z-1)^2ab
 &\le rs+(z-1)(as+rb-d)+(z^2-z)ab,\\
                     (z-1)(d-ab)&\le0.
 \end{aligned}
\]
The four blocks have parameters $0,c,c,2c$.

The two with parameter $c$ are the two extended matrices
whose concatenation at zero has rank $as+rb-d$.
Translation therefore gives their joint dimension above.
The paired list at $c$ can put the parameter on either
factor by \eqref{pairedalltags} and the definition by
addition of parameters. Dominate the other factor by
the plain column in each case. Thus the common part
$D_c$ already present when $D_{2c}$ is adjoined has
exactly the dimension counted above. As $d\ge ab$,
we have $d=ab$ and both overlap inclusions are equalities.

\proofstep{Projection of a paired image}
We can now dispense with products of a special test
against a special column on different boxes. More
generally let $U,V$ be products of steps, put
\[
 R=\binom K P U,\quad R_0=KU,\quad
 S=P(U\cap\ker K),\qquad T=MV ,
\]
and let $\pi$ keep just the first block of $R$.
Here and below $\binom K P U$ denotes the image of
$U$ under the stacked matrix. The preceding calculation
identifies $R\odot T$ with the paired column image
$D_0$ for $\binom K P$ and $M$, by inclusion and
equality of dimensions.

The same holds for $R_0\odot T$.
Projecting the first image by $\pi\otimes I$ gives
the second one, since the paired input columns are
unchanged and
\[
 (\pi\otimes I)\left(\binom K P\otimes M\right)=K\otimes M.
\]
Thus
\[
 0\longrightarrow S\odot T\longrightarrow R\odot T
 \xrightarrow{\pi\otimes I} R_0\odot T\longrightarrow 0
\]
is exact. The kernel identification inserts a block of
zero output coordinates. Subtraction gives
$\dim(S\odot T)=(\dim R-\dim R_0)\dim T$.
This handles an arbitrary system against an image.
In particular it covers the mixed case, since
$\{u:Au\in U\}$ is the projection onto $u$ of
$\{(u,w):w\in U,\ Au-w=0\}$.

For arbitrary $T$, exchange the boxes to obtain the
two product dimensions for $R,R_0$ against $T$.
The same kernel identification now gives
\[
 \dim(S\odot T)-\dim S\dim T
 =\dim(R_0\odot T)-\dim\big((\pi\otimes I)(R\odot T)\big)
 \ge0 .
\]
An upper bound still requires a lifting argument.
We supply it using the two systems of tests.

For two systems of output equations use the numerical
transpose $N^\vee(a,b,M)=N(b,a,M^{\mathsf t})$,
reversing and negating the height parameters of
the tags as they change sides. Its column strips
are exactly the output strips obtained by running
Section~\ref{twoscale} from the other endpoint.

Indeed
reflect about height $1/2$ and use the reflected
valuation. The bounds on the radii and the one-column
estimate in that calculation are now the bounds for
the original special tests in \eqref{rowdom}.
This operation leaves the original numerical test
unchanged after transposition. The product identity
for $N^\vee$ is \eqref{pairedalltags} transposed.

Let the two output lists $P,Q$ cut out $S,T$ of ranks
$a,b$ on plain inputs of sizes $r,s$. Their transposes
in the new calculation give images of ranks $r-a,s-b$,
respectively. Apply the result for two images to
the concatenation of $P^{\mathsf t}\otimes I_s$ and
$I_r\otimes Q^{\mathsf t}$. The rank of the original
stacked equations is therefore
\[
       (r-a)s+r(s-b)-(r-a)(s-b)=rs-ab.
\]
Their kernel on the $rs$ plain inputs is $S\odot T$,
of rank $ab$. In particular no duality operation on
the completed lattice of subobjects is required.

Finally fix $T$ of either form and put $U=\prod S_i$.
For every rational $L$, the map on arrays induced by $L$
carries $U\odot T$ onto $(LU)\odot T$. In fact the kernel
has dimension $\dim(U\cap\ker L)\dim T$ by the result
for the second form, and the image therefore has the
dimension of the target by the first form. Take
$L=\binom K P$. Impose zero in the first output. Surjectivity
on the constrained output and subtraction of the kernel
give
\[
 \dim(P(U\cap\ker K)\odot T)
   =\big(\dim(U\cap\ker K)-\dim(U\cap\ker L)\big)\dim T .
\]
This proves \eqref{indarray} for arbitrary $S$ and
either form of $T$. Now fix that arbitrary $S$ and
write $T=M(V\cap\ker D)$ with $V$ a product of steps.
For $L'=\binom D M$ we have just proved multiplicativity
against $S$ for all three objects
\[
 V,\qquad V\cap\ker L',\qquad L'V .
\]
Indeed the first two are given by output equations
and the last is an image. Subtracting the first two
dimensions after forming arrays with $S$ therefore gives
\[
 \dim\big((I_r\otimes L')(S\odot V)\big)
       =\dim S\dim(L'V)=\dim(S\odot L'V).
\]
Hence the inclusion in $S\odot L'V$ is equality.
Imposing zero on the $D$ coordinates and subtracting
the kernel as above gives \eqref{indarray} for $S,T$.
Finite sums and intersections are covered by introducing
variables for the summands and equations for equality.
The identity extends by continuity in rank distance.
\end{proof}\endgroup

\proofstep{Transposing only the original tests}
We give a second verification of the two-kernel
calculation. It suffices to have the two-image
calculation separately for $F$ and its reflection.
In particular one need not identify a special test
in the same enlarged system as a special column.

Use a check accent for the reflected construction.
For a nonconstant ray write
\[
 S_i=S_{x_i}(0,b_i),\qquad
 \check S_i=\check S_{x_i}(0,-b_i).
\]
For a trivial step interchange the full and zero spaces.
If $P$ has $k$ output coordinates and $r$ columns, we claim
\[
 r-\dim\{z\in E^r:Pz\in\textstyle\prod_i S_i\}
       =\dim P^{\mathsf t}\textstyle\prod_i\check S_i .
 \tag{*}
\]
All the tests used to pass from one orientation to
the other have ordinary tags. Indeed reflection in
the horizontal line of height $1/2$ in \eqref{tagtensor}
interchanges the two endpoints. Negating the parameters
retains the weight of each letter, including the
centering term. Thus the numerical ranks for the two
orientations agree after transposition.

Write $U=U_0(0)$ before reduction modulo $K$, so
$E=U/(U\cap K)$. First take nonconstant rays. At
$y>0$ put $K_i=K_{yx_i}(-yb_i)$ and replace $S_i$ by
\[
 D_i=((U\cap K_i)+(U\cap K))/(U\cap K)
\]
as in Proposition~\ref{onerowcut}. Take plain input
columns of parameter zero. For outputs use first
the kernels $K_i$ and then $k$ plain kernels $K$.
With these tags take the difference of the ranks of
\[
 M=\begin{pmatrix}P&-I_k\\0&I_k\end{pmatrix},
 \qquad M_0=\binom{-I_k}{I_k}.
\]
This is the codimension on the left of $(*)$ for
the $D_i$. In fact quotienting the first image by
the second amounts to retaining $z\in U^r$ modulo
the solutions of
\[
     P_i z-w_i\in K_i,\qquad w_i\in U\cap K .
\]
These solutions contain $(U\cap K)^r$ and project
onto precisely the indicated constrained space.
The subtraction is needed even for a single test.

Transpose both matrices. In the reflected space
modulo $\check K$ the first image consists of
\[
       (P^{\mathsf t}u,v-u),\qquad
       u_i\in\check U_{yx_i}(yb_i),\quad
       v\in\check E^k .
\]
The second image is its projection to the last $k$
coordinates. Hence the rank difference is
$\dim P^{\mathsf t}\prod_i H_i$ where
$H_i=\check U_{yx_i}(yb_i)\cap\check E$.
In particular $\check S_i\le H_i$ by \eqref{cuttag}.

Using this same computation for one test $P=(1)$ gives
\[
 \dim H_i-\dim\check S_i
  =\dim S_i-\dim D_i
  \le\frac1{y\|x_i\|\sqrt{2\pi}}
\]
by symmetry of the normal law and \eqref{onerowerror},
with $\|x_i\|$ the standard deviation of the ray.
An unrestricted condition can be deleted. For a zero
step take $K_i=K$, so $D_i=0$ and $H_i=\check E$.
By contraction under inverse images and images the
two errors in $(*)$ are each at most the sum of
the individual losses. Let $y\to\infty$.

For two systems of tests $P,Q$ on disjoint boxes
apply $(*)$ to their stacked array equations.
In the reflected model the image is the sum of
the images of $P^{\mathsf t}\otimes I_s$ and
$I_r\otimes Q^{\mathsf t}$ on the respective reflected
inputs. Their
intersection has dimension $(r-a)(s-b)$ by the
two-image result there. Thus the codimension is
$(r-a)s+r(s-b)-(r-a)(s-b)=rs-ab$ as required.

The subtraction also works with hidden variables.
For $W=B(U'\cap\ker C)$ on a product $U'$ of
steps and with $l$ outputs, put
\[
 \check W=\{z\in\check E^l:
       B^{\mathsf t}z+C^{\mathsf t}t\in\check U'
                              \text{ for some }t\},
\]
where $\check U'$ is the product of the corresponding
reflected steps. Write $A=\check U'+\operatorname{im}
C^{\mathsf t}$ on unrestricted inputs. Apply $(*)$
to membership in $U'$ with $C=0$ imposed on the
input, then with both $C$ and $B$ vanishing there.
Subtracting yields
\[
 \dim W=\dim(A+\operatorname{im}B^{\mathsf t})-\dim A
       = l-\dim\check W .
\]

For a sum of two presentations use independent inputs
and concatenate the output matrices. Its reflected
presentation gives the intersection of their reflected
spaces. The rank distance is consequently preserved,
so the operation is independent of the presentation
and extends to the closure. Applying it twice recovers
$W$. Indeed in the second application the conditions
on an output $u$ are
\[
         u+Bv=0,\qquad Cv=0,\qquad -v\in U'
\]
for a single solution vector $v$. This constructs the reversal
on the generated words without choosing complements.

\subsection{Restriction to a vertical interval}
\sectionopening{In this subsection, we compute the effect of changing
the height of a presentation in \eqref{verticalstrict}.}

Write $E_c=B(c)$ modulo $K$, so $\dim E_c=\e^c$.
In any presentation $S$ on $E=E_0$ as in
\eqref{rowpresentation}, replace every step $S_x(0,t)$
by $S_x(c,t)$, including the full step $E_c$ for unrestricted
variables. Denote the result by $S_c$. We use nonnegative
partition filtrations in the original rank system.

\begin{proposition}[Restriction of presentations to a vertical interval]\label{verticalrestriction}
For $S$ in $r$ coordinates and $b<c$,
\begin{equation}\label{verticalstrict}
          S_c\cap E_b^r=S_b,\qquad \dim S_c=\e^c\dim S .
\end{equation}
The correspondence extends to the rank closure. In the section
$E_c/E_b$ the images of the $S_c$ preserve every finite
system of linear equations and auxiliary variables on this closure.
Their ranks are multiplied by $\e^c-\e^b$.

In particular for
$S,T$ on disjoint boxes in $r,s$ coordinates respectively,
\[
 \dim(S_c\odot T_{c'})=\e^{\min(c,c')}\dim S\dim T .
\]
Here the arrays are taken in the larger of the two boxes
of heights $c,c'$.
\end{proposition}
\begin{proof}
For a product of steps $U$ and a rational matrix $V$
with $l$ output coordinates, \eqref{cutstrip} gives
\[
 \dim(VU_c)=\e^c\dim(VU),\qquad
                  VU_c\cap E_b^l=VU_b .
\]
Indeed the left intersection contains the right side by
monotonicity and its dimension is $\e^b\dim(VU)$.
Use $V=\binom{C}{B}$ for a presentation $S=B(U\cap\ker C)$.

Then $0\oplus S_c=VU_c\cap(0\oplus E_c^r)$, proving
the intersection identity. Subtract the rank of $CU_c$
to prove the dimension identity. Apply the latter also
to the sum of two presentations. Distances scale by
$\e^c$, so equal presentations give equal objects and
the correspondence extends by continuity. All operations
on the presentations commute with change of height since
their defining matrices are unchanged.

Let $\pi$ denote passage to $E_c/E_b$. The formula just
proved gives $\dim\pi S_c=(\e^c-\e^b)\dim S$.
Products, sums and matrix images commute with $\pi$.
So do intersections by inclusion and the dimension
formula. Graphs of scalar matrices descend to their graphs
on the section. Thus inverse images and elimination of
auxiliary variables commute as well. The distance bounds pass these
rules to the closure. Finally an array in $S_c\odot T_{c'}$
has all entries in $E_{\min(c,c')}$. By \eqref{verticalstrict}
both conditions restrict there to that common height.
Apply the dimension identity to $S\odot T$ and use
\eqref{indarray}.
\end{proof}

\subsection{Adding weights in independent boxes}
\sectionopening{In this subsection, we apply Proposition~\ref{independentboxes} to express the cuts of a sum of independent weights in terms of the cuts on the two boxes.}

For partition filtrations $x,y$ in disjoint boxes write $x\boxplus y$
for their combined observation partition filtration. We claim
\begin{equation}\label{indweights}
 S_{x\boxplus y}(0,t)=
 \bigvee_{a+b\ge t}\big(S_x(0,a)\cap S_y(0,b)\big).
\end{equation}
In the paired realization each intersection on the right
is the image of the paired special columns. Indeed this
image is contained in the intersection by domination
and has its full dimension by \eqref{indarray} and
multiplicativity.

The rank against the paired ordinary
test $(ux,uy)$, $u\ge0$, is at most
$\exp(-u(a+b))$ by \eqref{cuttests}. Its domination
by the plain column and the inclusion part of
Section~\ref{recognize} give the forward inclusion from
right to left. A zero step can be omitted. For a whole
step of a zero variance partition filtration one can use the plain
tag, since in this case all positive observations are
trivial and $a\le0$ or $b\le0$ respectively. If both
variances vanish the formula is immediate.

We detail the finite dimension calculation for the reverse
inclusion and for the pair assertion of Section~\ref{replica}.
For increasing finite flags $A_i,B_j$ starting at zero and
ending at $E$, put $L_{ij}=A_i\cap B_j$. For any lower
set of grid points the sum of the $L_{ij}$ has dimension
the sum over that set of
\[
 m_{ij}=\dim L_{ij}-\dim L_{i-1,j}-\dim L_{i,j-1}
                                  +\dim L_{i-1,j-1}.
\]
Indeed when adding $(i,j)$ after its predecessors the
earlier sum lies in $A_{i-1}+B_{j-1}$.

By modularity
\[
 L_{ij}\cap(A_{i-1}+B_{j-1})=L_{i-1,j}+L_{i,j-1}.
\]
For example first intersect with $A_i$, then with $B_j$.
Thus the increment is exactly $m_{ij}$. Intersections of
the sums for two lower sets are the sums for their
intersection, by the dimension formula and the union
calculation. For single flags from independent boxes,
\eqref{indarray} gives the product masses. Approximate
the weights from below on finite grids, omitting the lower
tail and clipping the upper tail.

The right side of
\eqref{indweights} has dimension at least
$\Pr(Z_x+Z_y>t)$ for independent variables. Since the
variance of the combined partition filtration is the sum by entropy
additivity and the sum has no atom, equality follows.

For two flags in each box let $L_i,L'_j$ now denote
their respective grid terms, indexed by pairs, with
increments $m_i,m'_j$. For a lower set in the product
grid the sum of $L_i\cap L'_j$ has increments $m_i m'_j$.
Here is a justification when the two grid indices are
only partially ordered. Let $P$ be the sum of all $L_k$
with $k\not\ge i$ and $Q$ the corresponding sum in the
other box. Every earlier term belongs to $P+Q$.

By
\eqref{indarray} the intersection of $L_i\cap L'_j$
with $P+Q$ equals
\[
 (L_i\cap P\cap L'_j)+(L_i\cap L'_j\cap Q).
\]
Indeed $(L_i+P)\cap(L'_j+Q)$ contains the four pairwise
intersections. Their sum fills it by first distributing
one sum against a single object of the opposite box
using \eqref{indarray} and the dimension formula, then
distributing the other. More explicitly,
$(P+Q)\cap((L_i+P)\cap(L'_j+Q))$ equals
$P\cap(L'_j+Q)+Q\cap(L_i+P)$ by modularity.

The dimension difference from the whole intersection is
$(\dim(L_i+P)-\dim P)(\dim(L'_j+Q)-\dim Q)=m_i m'_j$.
Modulo $P+Q$ only $L_i\cap L'_j$ contributes, proving
the displayed equality by dimension. Its right side is
already in the earlier sum, by the single-grid calculation
and distributivity against one object of the opposite box.
The asserted increments follow. As before, intersection
of two lower-set sums corresponds to intersection of
their index sets.

Apply this to the two conditions on
sums of weights in \eqref{indweights} and pass to the
limit. The pair law is therefore the convolution of the
two pair laws, without requiring complements in the rank
lattice.

Clip both marginal grids at $\pm R$ and round down with
mesh $\eta$. Outside the marginal tails each sum changes
by at most $2\eta$. Thus for a joint upper rectangle
the error on each side is bounded by the sum of the four
marginal tails and the masses of strips of width $4\eta$
about the two boundary levels.
On the lattice side compare each sum cut separately with
its rounded version, using the two-flag grid of its own
summands. The rank distance between the intersections is
bounded by the sum of the two rank distances, since meet
with a fixed object is nonexpanding. On the probability
side use the product of the two pair laws with the same
roundings. For each sum the marginal law in both comparisons
is the convolution of the corresponding one-variable laws.
First let $\eta\downarrow0$ at continuity
levels, then let $R\to\infty$. Increasing the levels to any
prescribed pair from below gives the closed upper rectangles
also at atoms, by continuity of decreasing meets.

\proofstep{The law of a matrix output from ordinary tags}
We give a separate proof of the two-image calculation.
It will also give the common independent factor rule
for the global degree before any system of equations
with auxiliary variables is considered.

On a binary box take nonnegative partition filtrations $x_i$,
shifts $\beta_i$ and a rational matrix $V$ of $r>0$
output coordinates containing all basis columns. Use the output flag
and its probability law
\[
 A(t)=\sum_i v_i S_{x_i}(0,t-\beta_i),\qquad
             \mu_A([t,\infty))=r^{-1}\dim A(t).
\]
The steps are left continuous by the dimension bound
on the sum of the column losses. Use analogous notation
$B,W,s,y_j,\gamma_j$ on a disjoint box.

\begin{theorem}[Independence of matrix outputs]\label{outputmgf}
Assume the ordinary rank formulas \eqref{tagexp} and
\eqref{prodtag}, the Euclidean construction of
Section~\ref{eumodel} for chains of letters, and the
comparison \eqref{boxcover} for ordinary tests on
the two boxes. On $r$ by $s$ arrays
let $\bar A(t)$ impose $A(t)$ separately for each fixed
$j$, and $\bar B(u)$ impose $B(u)$ separately for each fixed
$i$, in the notation of \eqref{indarray}. Then the flag $C$ of the test
\[
 (V\otimes W,\ (x_i\boxplus y_j)_{ij},\
                                  (\beta_i+\gamma_j)_{ij})
\]
satisfies
\[
 C=\bar A\boxplus\bar B,\qquad
 \mu_C=\mu_A*\mu_B,\qquad
 \dim(A(t)\odot B(u))=\dim A(t)\dim B(u)
                              \quad(t,u\in\R).
\]

In the first identity the sum on the right uses the
two-flag grid. In particular $J$ does not change on
adjoining one common independent partition filtration to all columns.
The dimension assertion holds for arbitrary rational
column lists at the designated thresholds.
\end{theorem}
\begin{proof}
First consider one partition filtration $x$ in the first box
and one $y$ in the second. For their two chains use
the two lists of letters from Section~\ref{eumodel}.
After \eqref{boxcover} the full letter is a pair of
independent tuples. Each observation of $x$, $y$ or
$x\boxplus y$ reads an initial segment in each list,
possibly empty.

More precisely, allow any finite lists of tags on both
sides of one matrix. For $a\ge0$ the three choices of
partition filtration and their vectors on the concatenated
lists of letters are
\[
 \begin{array}{c|ccc}
 &a x&a y&a(x\boxplus y)\\ \hline
 & (a\xi,0)&(0,a\eta)&(a\xi,a\eta).
 \end{array}
\]
The third choice reads the two initial segments at each common
breakpoint. Insert intermediate readings along the segment
joining zero to the last reading of each letter. On the
jointly balanced subset the pairs of initial segments are exactly
the joint observations.

The centering error is
$O(\sigma\log M)$ for the fixed lists by the factorial
estimates. The comparison \eqref{boxcover} applies to
the whole matrix, including lists which mix the three
choices. This gives a joint Euclidean comparison even
when the two partitions on the product are incomparable.

Thus on the simultaneous cells of Section~\ref{gausstags}
the three variables are $X,Y,X+Y$, with $X,Y$ independent
centered normals. For $a+b\ge t$ the intersection of the
first two upper cuts at $a,b$ lies in the third at $t$,
since its part outside that cut has dimension zero.
Conversely the join over rational $a,b$ with $a+b>t$
has dimension $\Pr(X+Y>t)$ by increasing finite unions.

This equals the dimension of the third cut if the sum
has positive variance. If both variances vanish, take
$a=b=0$ for $t\le0$ and use the zero cut for $t>0$.
Section~\ref{tagtransfer} transports these inclusions
and dimensions to the original space. This proves
\eqref{indweights} for one pair without using
\eqref{indarray}.

Apply the sum rule to column $(i,j)$. An intersection
of input steps at shifted levels $t,u$ maps under
$v_i\otimes w_j$ into $\bar A(t)\cap\bar B(u)$.
Finite joins and the left limits therefore give
\[
                   C(b)\le(\bar A\boxplus\bar B)(b).
\]
No distribution of an intersection over the sum of
matrix images is used here.

For $a>0$ use \eqref{tagexp} and integrate first in
the level. With $N_a$ as there,
\[
       N_a(V,x,\beta)=r\int_{\R}\e^{at}\dd\mu_A(t).
\]
The weights of $A$ have finite exponential moments
of both signs at every scale. For the upper tail sum
the Gaussian column tails, and for the lower tail use
one basis of columns. This also holds for $B,C$.
Now \eqref{prodtag} on the ordinary dilated partition filtrations
multiplies these $N_a$ exactly, since the plain output
tags pair to plain output tags.

Thus for $a>0$,
\[
 \int\e^{at}\dd\mu_C(t)=
     \int\e^{at}\dd\mu_A(t)\int\e^{at}\dd\mu_B(t).
\]
The integrals are entire functions of $a$ by the
exponential bounds. Restricting their equality to
imaginary arguments proves the convolution identity.
In particular the degree of $C$ is
$s\deg A+r\deg B$, also the degree of
$\bar A\boxplus\bar B$ by the two-flag formula.
The inclusion therefore has zero integrated dimension
loss. Left continuity gives equality at every level.
Taking $W=(1)$ with shift zero gives the assertion on
$J$, since the added weight has mean zero.

For the intersection ranks one can isolate a single
atom. Translate the original flags by $-t,-u$ and
adjoin identity columns with zero partition filtration and shift
zero to each test. This replaces the weights by their
positive parts after translation. The new flags are
full at zero. Their strictly positive steps are
$A(t+),B(u+)$, with $A(t+)=\bigvee_{b>t}A(b)$.
Write $a_0=\dim A(t+)$, $b_0=\dim B(u+)$.
The sum flag has positive step
$\bar A(t+)+\bar B(u+)$ because both new weights
are nonnegative.

The convolution law gives mass at
zero $(1-a_0/r)(1-b_0/s)$. Consequently
\[
 \begin{aligned}
 s a_0+r b_0-\dim(A(t+)\odot B(u+))
   &=rs\big(1-(1-a_0/r)(1-b_0/s)\big),\\
 \dim(A(t+)\odot B(u+))&=a_0 b_0 .
 \end{aligned}
\]
Let both thresholds increase strictly from below to
obtain the closed steps. If either column list omitted
a basis, first adjoin identity columns with zero
partition filtrations and shifts strictly below the desired levels.
They make no contribution near those levels.
\end{proof}

\proofstep{Eliminating the auxiliary variables with ordinary tests}
After proving \eqref{cutstrip} we can work with ordinary tests.
We retain a finite intersection in one box and integrate
the ranks over all levels in the other.

\begin{theorem}[Independence after elimination]\label{integratedkernel}
Assume the hypotheses of Theorem~\ref{outputmgf}
in both orientations, \eqref{cutstrip} for ordinary
columns in each orientation, and the numerical
transposition of ordinary matrices with the heights
negated. Then \eqref{indarray} holds for all the
indicated systems.
\end{theorem}
\begin{proof}
Use $E_c$ as in Proposition~\ref{verticalrestriction}.
We use only \eqref{verticalstrict} from that proposition,
proved from \eqref{cutstrip} before the appeal to
\eqref{indarray}.

For clarity, let $S=B(U\cap\ker C)$ and put
$V=\binom C B$. By \eqref{cutstrip}, for $b<c$,
\[
 VU_c\cap E_b^{\,l}=VU_b,\qquad
 \dim VU_c=\e^c\dim VU ,
\]
where $l$ is the number of outputs. The first equality
follows by inclusion and the dimension formula for
$VU_c+E_b^{\,l}$. Restrict to zero on the $C$ coordinates
for the intersection identity of \eqref{verticalstrict},
and subtract the dimension of $CU_c$ for the dimension
identity. This applies also to the single presentation
obtained by writing down all equations of an array.
Inclusions persist at every height, since one may
compare the dimensions of a sum and of its containing
summand.

In the first box put
\[
 U=\prod_{i=1}^n S_{x_i}(0,b_i),\qquad H=U\cap\ker P .
\]
In the other take an output flag
$B(t)=\sum_j w_j S_{y_j}(0,t-\gamma_j)$ with all
basis columns present. Write $B_c(t)$ for its version
in $E_c^s$. Theorem~\ref{outputmgf} applied to $U$
and $PU$ gives
\[
 \begin{aligned}
 h(t)&=\dim(H\odot B(t))\\
     &=\dim(U\odot B(t))-\dim(P\otimes I_s)(U\odot B(t))\\
     &\ge (\dim U-\dim PU)\dim B(t)=\dim H\dim B(t).
 \end{aligned}
\]
Indeed the image lies in $(PU)\odot B(t)$. We prove
the opposite inequality after integration.

Take a finite set $L\subset[0,\infty)$ containing zero.
In the first box use the ordinary columns
$u_{i,a}\in U_{a x_i}(-a b_i)$ for $a\in L$, modulo
$K$. Set $u_0=(u_{i,0})_i$ and take the two matrices
\[
 M u=\big((u_{i,a}-u_{i,0})_{i,a\ne0},Pu_0\big),
                 \qquad M^+ u=(Mu,u_0).
\]
The difference of their image ranks, larger minus
smaller, is the dimension of
\[
 H_L=\left(\prod_i\bigcap_{a\in L}U_{a x_i}(-a b_i)\right)
                                            \cap\ker P .
\]

This follows by projecting away the final coordinates.
All output tests are plain, at height zero. In the other
box let $W$ have columns $w_j$ on $U_{y_j}(\gamma_j)$.
Denote the ranks of the resulting ordinary matrices
by $N(M)$, $N(M^+)$ and $N(W)$. By \eqref{prodtag},
\[
 \begin{aligned}
 N(M^+\otimes W)-N(M\otimes W)
       &=\big(N(M^+)-N(M)\big)N(W)
       \\
       &=\dim H_L\int_\R \e^t\dim B(t)\dd t ,
 \end{aligned}
\]
using \eqref{tagexp} with $a=1$. Before applying the
equations of $M$, each group indexed by $(i,a)$
has image
\[
 D_{i,a}=\sum_j w_j U_{(a x_i)\boxplus y_j}(\gamma_j-a b_i)
                     \pmod K .
\]
The input lists for distinct groups are disjoint
lists of variables. Hence the intermediate domain is
$\prod_{i,a}D_{i,a}$, irrespective of any relations
among these subobjects of the common ambient space.
Projection onto the $M\otimes W$ coordinates has kernel
identified by its last coordinates with
\[
 Z_L=\{z:z_{i,*}\in\bigcap_{a\in L}D_{i,a},\
                           (P\otimes I_s)z=0\}.
\]
Indeed the difference equations force all outputs
indexed by $(i,a)$ with the same $i$ to agree.
Thus the displayed rank difference is $\dim Z_L$.

For every real $t$ we claim
\[
                 F(t):=H_t\odot B_t(t)\le Z_L ,
\]
where $H_t$ denotes $H$ at height $t$.
For a fixed $i,a$ apply the flag equality of
Theorem~\ref{outputmgf} to the one column $(1)$
with partition filtration $a x_i$ and shift $-a b_i$, and to $W$.
At level zero the first flag contains $S_{x_i}(0,b_i)$,
by reparametrizing \eqref{cuttag} for $a>0$, and
because it is full for $a=0$. Its intersection with
the second flag at level $t$ therefore gives, on
changing height to $t$,
\[
 S_{x_i}(t,b_i)\odot B_t(t)
 \ \le\ \sum_j w_j S_{(a x_i)\boxplus y_j}
                            (t,t-\gamma_j+a b_i)
 \ \le\ D_{i,a}.
\]
The change of height preserves inclusions by
\eqref{verticalstrict} applied also to sums.
The last inclusion takes dilation one in \eqref{cuttag}.
The equation on the columns of $F(t)$ supplies the
remaining condition. This proves the claim.

If $t_1<\cdots<t_k$, all earlier terms when adjoining
$F(t_l)$ lie in $E_{t_{l-1}}^{ns}$. The intersection
of $F(t_l)$ with this box has dimension
$\e^{t_{l-1}} h(t_l)$ by \eqref{verticalstrict} on
the single word $H\odot B(t_l)$. With $\e^{t_0}=0$
we conclude
\[
 \sum_{l=1}^k(\e^{t_l}-\e^{t_{l-1}})h(t_l)
       \le\dim Z_L
       =\dim H_L\int_\R\e^t\dim B(t)\dd t .
\]
With $u=\e^t$ the function $k(u)=h(\log u)$ is
nonnegative and decreasing.  The supremum of the displayed
sums is $\int_0^\infty k(u)\,du$, by first taking lower
sums on a bounded interval and then increasing its endpoint.
The containing space $Z_L$ is fixed in this operation.
Next, if $\alpha=\inf_L\dim H_L$, choose finite sets
$L_j$ with $\dim H_{L_j}<\alpha+1/j$ and replace them
by their successive unions with $\{0\}$.  The decreasing
limit has dimension $\alpha$.  Adjoining any further fixed
finite set to all these unions leaves the limiting dimension
unchanged.  By inclusion and faithfulness the limit lies in
every $H_L$, hence equals $H$ by \eqref{cuttag}.
Consequently
\[
 0\le\int_\R\e^t\big(h(t)-\dim H\dim B(t)\big)\dd t\le0 .
\]
Both functions are left continuous, since the loss in
the array is at most $n$ times the loss in $B(t)$.
Hence equality holds pointwise, including at atoms.
As before, unused basis columns can be placed below
any designated level. This proves the kernel against
image assertion. A full or zero factor of $U$ can be
represented by a zero partition filtration at level zero or one.

Let $H=U\cap\ker P\le E^n$ and
$H'=U'\cap\ker P'\le E^{n'}$, of dimensions
$a,a'$. Use the ordinary rank comparison $(*)$ above
for the conditions $z\in U$, $Pz=0$ and for the
corresponding conditions on $H'$. Put
\[
 R=\check U+P^{\mathsf t}\check E^{\,k},\qquad
 R'=\check U'+(P')^{\mathsf t}\check E^{\,k'},
\]
where $k,k'$ count the equations. A zero condition
contributes a full reflected input. Thus
$\dim R=n-a$ and $\dim R'=n'-a'$.
Apply the same comparison once to the stacked array
conditions for $H\odot H'$. Their transpose has image
$\bar R+\bar R'$, imposing the first reflected image
separately in each column and the second separately
for each fixed first index. The two reflected objects $R,R'$ are
ordinary matrix images of products of steps. By
Theorem~\ref{outputmgf} in the reflected orientation,
\[
 \begin{aligned}
 nn'-\dim(H\odot H')
   &= n'\dim R+n\dim R'-\dim(R\odot R')\\
   &=n'(n-a)+n(n'-a')-(n-a)(n'-a')
     =nn'-aa'.
 \end{aligned}
\]
Only the transposition of ordinary numerical tests is
used in $(*)$.

Fix an image or kernel $T$. For a rational matrix $L'$ let
$\varphi:U\odot T\to(L'U)\odot T$ be the induced map.
The additional equation on the first factor gives
$\ker\varphi=(U\cap\ker L')\odot T$.
The preceding dimension formulas give
\[
 \begin{aligned}
 \dim\operatorname{im}\varphi
 &=\dim(U\odot T)-\dim((U\cap\ker L')\odot T)\\
 &=\dim(L'U)\dim T=\dim((L'U)\odot T).
 \end{aligned}
\]
Thus $\varphi$ is surjective.
Take $L'=\binom P Q$. In $(L'U)\odot T$ the
subobject with first block zero is $0\oplus((QH)\odot T)$.
Its full inverse image in $U\odot T$ is $H\odot T$.
Consequently the induced map onto this subobject gives
the exact sequence
\[
 0\longrightarrow (H\cap\ker Q)\odot T
  \longrightarrow H\odot T
  \xrightarrow{\,Q\otimes I\,} (QH)\odot T
  \longrightarrow0 .
\]
The two terms on the left have the product dimensions
already proved, so $\dim((QH)\odot T)=\dim(QH)\dim T$.
Exchange the two boxes. The three required dimensions
are now known with an arbitrary presentation fixed
on the other side, so the same subtraction finishes.
Rank continuity gives the result on the closure.
\end{proof}

\proofstep{Testing the strip identity by ordinary products}
The derivative in Theorem~\ref{thininterval} has a second
description using only disjoint repetitions. We state the
degree of a flag as its total mass times the mean of its
weight. The next calculation does not assume the mixed
strip identity, the array independence formula, or the
convolution conclusion above.

\begin{theorem}[The strip identity and the means of repeated outputs]\label{productmeans}
Assume the hypotheses of Theorem~\ref{thininterval} on
all finite boxes, consistency and permutation symmetry,
and \eqref{prodtag} for ordinary tests with plain tests.
Suppose that the rule for adding two individual partition filtrations
on disjoint boxes holds as in \eqref{indweights}.
For a test of full rank $r$ let $A_m$ be the output
flag on $m$ disjoint copies, using the Kronecker matrix
$V^{\otimes m}$ and adding the shifts and partition filtrations.
Use the original cuts for this flag. Put
\[
 \Pr(X_m\ge t)=r^{-m}\dim A_m(t),\qquad
 \chi(a)=\log(N_a/r),\qquad \nu=J_g/r.
\]
Assume also that $\chi$ is continuous on $(0,\infty)$
for the exponential moment assertion only.

Then
\[
 \mathbb E\big|X_m/m-\nu\big|\longrightarrow0,\qquad
 \lim_{m\to\infty}\frac1m\log\mathbb E\e^{aX_m}=\chi(a)
                                                   \quad(a>0).
\]
This continuity holds for the weighted tensor ranks. In particular the strip identity for the original
list is equivalent to
\[
 \deg A_{2m}=2r^m\deg A_m\qquad(m=1,2,4,8,\ldots).
\]
\end{theorem}
\begin{proof}
By \eqref{prodtag} the ordinary rank at scale $a$ is
$N_a^m$. On differentiating at zero by
Theorem~\ref{thininterval} the mean for the shrinking
quotients on this list is $m\nu$. Their ranks are bounded
above by the original ranks, so $\mathbb E X_m\ge m\nu$.

For $a>0$ the image defining $N_a^m$ contains the whole
level $t$ at height $at$ by \eqref{cuttag}. Thus
\[
 \Pr(X_m\ge t)\le\min(1,\e^{m\chi(a)-at}).
\]
With $d_a=\chi(a)/a$, integration first on $t\ge m d_a$
gives
\[
 \mathbb E|X_m/m-\nu|
 \le 2\mathbb E(X_m/m-\nu)_+
 \le 2(d_a-\nu)_++\frac{2}{ma}.
\]
Take $m\to\infty$ and then $a\downarrow0$.

For $0<a<b$ one has
\[
 \e^{m\chi(a)}\le\mathbb E\e^{aX_m}
       \le\frac b{b-a}\exp\big(am\chi(b)/b\big).
\]
For the first bound use the finite sums in the proof of
\eqref{tagexp}. The preceding sum contains the new level
at the preceding height. This gives an upper bound for
each increment by the corresponding exponential increment times
the original rank. The sums approximate every column by
the separate ray calculation, and hence their joint image.

For the second bound integrate the tail estimate at $b$
against $a\e^{at}\dd t$, splitting at $m d_b$. Take
logarithms, divide by $m$, and let $b\downarrow a$ after
taking limits in $m$. For the weighted ranks the needed
continuity follows by convexity. On $a>0$ use fixed
letters for each partition filtration, dilating its positions and its
internal weights together with the shift.

Each type
gives a convex function of $a$ by convexity in the
positions. The supremum and the finite pointwise ultralimit
remain convex. Finiteness of the logarithm follows from
the separate columns and any basis of them.

Finally, on $r^m$ by $r^m$ arrays impose $A_m$ on the
columns and its disjoint copy $A'_m$ on the output coordinates. Denote
the resulting two flags by $P,Q$. Then
\[
 A_{2m}(t)\le(P\boxplus Q)(t),\qquad
 \delta_m:=\frac{\deg(P\boxplus Q)-\deg A_{2m}}{2m r^{2m}}
   =\frac{\mathbb E X_m}{m}-\frac{\mathbb E X_{2m}}{2m}
   \ge0 .
\]
Indeed apply the rule for an individual pair to each
Kronecker column. Each resulting intersection maps into
the corresponding intersection of the two output steps.
Only this inclusion is automatic. The two-flag grid
calculation following \eqref{indweights} gives the degree
of $P\boxplus Q$ by adding the marginal means. For unbounded
weights use truncations and then the integrable marginal
tails. This use of the grid requires no factorization of
its joint masses.

Taking the telescoping sum on successive doublings gives
\[
           \frac1r\int_\R(f-g)\dd t
               =\sum_{j=0}^\infty\delta_{2^j}.
\]
Thus Theorem~\ref{thininterval} proves the equivalence.
Each zero loss also gives equality of the two flags at
all levels by inclusion and left continuity.
\end{proof}

For the ordinary tensors the required rule on one pair
follows from the concatenation of its two Euclidean
letter lists in the first paragraph of the proof of
Theorem~\ref{outputmgf}. That paragraph uses only the
ordinary box comparison and the simultaneous cuts on
those lists. The vanishing of the losses for general
lists requires an additional argument. The construction
using \eqref{specialstrip} supplies this through
\eqref{cutstrip}.

\proofstep{An obstruction to reversing the flag inclusion}
In $\Q^4$ give the two columns on one side weights
$1$ on the respective planes
\[
 \langle e_1,e_2\rangle,\qquad\langle e_1,e_3\rangle
\]
and $0$ on the respective quotients. On the other side
use the planes
\[
 \langle e_1,e_2+e_3\rangle,\qquad
 \langle e_1,e_2+2e_3\rangle .
\]
For every cross pair the intersection is $\Q e_1$.
Thus each pair has the independent binary law in
normalized dimension. Assign to each paired column
the sum of the two individual flags. With matrix
$(1,1)$ on each side, both output flags have upper
step $\langle e_1,e_2,e_3\rangle$. Adding the outputs
gives dimensions $3,3$ at levels $1,2$.

Taking the
output of the four paired columns gives $3,1$ instead,
since all four intersections coincide. Hence the
degree loss in normalized dimension is $1/2$.
This tests only the inference from the individual
pair rules, without assuming the ordinary tensor product
formula for arbitrary matrices.

\section{Comparison rules for the prime tests}\label{pstruct}
\sectionopening{In this section, we verify the remaining hypotheses of
Proposition~\ref{addprimes} on nonnegative binary partition filtrations.}

Fix the box
and a common list of breakpoints throughout the comparison.
Write
\[
 V_p(a)=\sup_{n,U}\frac{F_p(U)+w(U)}n,\quad
 w(U)=\sum_i n_i(\beta_i-c_j(x_i)),\quad
 A_p(a)=r(V_p(a)-L(h_j+\log r)).
\]
Thus $q_p(a)$ is the successive limit of $A_p(a)$, first
in $j$ and then in $L$. All nonempty tests have a designated
basis of columns, and empty output lists have value zero.
By \eqref{globaltype} and the prime bound of
Section~\ref{types}, the $A_p$ are bounded along the limit
for each fixed test. Every asymptotic estimate below is for
a fixed finite list of tests, including any extra block.

For the bounded local quantities we use the convention of
\eqref{globaltype}. Fix a free ultrafilter on the positive integers
$L\ge2$ and take the inner $\mathcal U$-limit first, using that
same outer ultrafilter for every prime, test and shift. Values
outside a set belonging to the relevant filter can be assigned
arbitrarily. No ordinary convergence of bounded local sequences
is required.

\subsection{Block estimates}
\sectionopening{In this subsection, we estimate the masses of the two sectors in a block sum and control the loss in the prime inequality \eqref{pblock}.}

Let $a,b$ have $r,s>0$ output coordinates.
Set $g=g(y)=L+O(\sigma)$. For a type in their block sum
the numbers of positions in the two sectors are determined
by the column counts. All legs read the sector, including
the output leg. Ordering positions within each sector gives
a product of two types with a full diagonal of size
$\binom nl$ where $l$ is the first multiplicity. Hence
\begin{align}
 V_p(a+b)&\le g\log(\exp(V_p(a)/g)+\exp(V_p(b)/g)),\label{pblock}\\
 V_p(a+a)&=V_p(a)+g\log2.\notag
\end{align}
Indeed use subadditivity on products and exact addition
on diagonal factors.

For the reverse bound in the second
line take equal multiplicities with identical types,
using the power rule and repetition. With
$A=A_p(a),B=A_p(b)$ the right side of \eqref{pblock}
minus $Lh_j$ is
\[
 g\log\big(r^{L/g}\e^{A/(rg)}+s^{L/g}\e^{B/(sg)}\big)
    =L\log(r+s)+\frac{A+B}{r+s}+O(\sigma+L^{-1}).
\]
This proves subadditivity and doubling after normalization.
For a block upper triangular matrix restrict to counts
with matching output and column multiplicity in the first
block. The off-diagonal entries disappear, so the triangular
test dominates the block sum. An empty output block in a
diagonal sum contributes only unused columns.

For a change of all shifts in the first block by $c$,
the change in the type objective is $cl/n$. Near the
supremum $l/n\to r/(r+s)$. Indeed the estimate before
maximization in \eqref{pblock}, with $u=l/n$, loses
\[
 L\left(u\log\frac{u(r+s)}r+(1-u)\log\frac{(1-u)(r+s)}s\right)
       +O(1+\sigma)
\]
relative to $L(h_j+\log(r+s))$. The divergence vanishes
only at the indicated fraction. Using near optimizers for
both shifts proves the change $rc$ in $q_p(a+b)$, also
when the second block is absent.

\proofstep{The loss under simultaneous changes of the block shifts}
There is an exact comparison even before taking the word
limit. This will also give a rate for the change of common
partition filtration at a prime.

\begin{proposition}[Effect of block shifts on the local loss]\label{sectorenvelope}
At fixed $j,L$ use $d$ nonempty diagonal blocks $a_i$
with a common box, breakpoint list and positions. Use
$V_\infty$ for the analogue of $V_p$ with $F$ in
place of $F_p$. Write $V_\nu[c]$ for the value of the
whole test with $c_i$ added to every shift in $a_i$,
and put $b_i=\exp(V_\infty(a_i)/g)$. Then for each $p$
there is a nonempty compact set
$D_p\subset\prod_i[0,\exp(V_p(a_i)/g)]$ such that
\begin{equation}\label{sectorexp}
 \e^{V_\infty[c]/g}=\sum_i b_i\e^{c_i/g},\qquad
 \e^{V_p[c]/g}=\max_{z\in D_p}\sum_i z_i\e^{c_i/g}.
\end{equation}
Put $r=\sum_i r_i$ for the total number of output coordinates,
$\ell_p[c]=r(V_\infty[c]-V_p[c])$ and
$\omega=(\max_i c_i-\min_i c_i)/g$.

Then
\begin{equation}\label{sectorloss}
 \e^{-\omega}\ell_p[0]\le\ell_p[c]\le\e^\omega\ell_p[0].
\end{equation}
If $u_p$ is any limit of the sector fractions along a
maximizing sequence at $c=0$ and $u_\infty=b/\sum_i b_i$,
then
\begin{equation}\label{sectormass}
 \tfrac12\|u_p-u_\infty\|_1
      \le 1-\exp(-\ell_p[0]/(rg)).
\end{equation}
\end{proposition}
\begin{proof}
Here all matrices are integral and each diagonal block
is admissible. In \eqref{testtensor} every horizontal
letter includes its column index, even for a trivial
partition. Thus on the block diagonal support the sector
is already readable at every leg, without the copying
estimate used for \eqref{tagtensor}. Sorting and imposing
the individual counts use only permutations and coordinate
projections over $\Z$.

Fix a nonempty subset $I$ of the blocks and a nonzero
type $T_i$ of degree $n_i$ in each $i\in I$, with total
weight $w_i$.

For rational $t_i\ge0$, $\sum_{i\in I}t_i=1$,
choose $N$ with $m_i=Nt_i/n_i$ integral. Set
\[
 h(t)=\frac1N\left(
 F_p\Big(\bigotimes_{i\in I}T_i^{\otimes m_i}\Big)
                   +\sum_{i\in I}m_i w_i\right).
\]
The power rule makes this independent of $N$.
Subadditivity on products gives convexity over the rationals.
This function is bounded above by $\sum_i t_i V_p(a_i)$
and below by $\sum_i t_i(w_i-v_p(T_i))/n_i$, by
Proposition~\ref{pvalconseq}.

Thus it extends continuously
on the relative interior, by the slope bounds on each
smaller simplex. At any rational relative interior point $u$,
the supporting hyperplane theorem for convex functions
\cite[Theorem~23.4]{rock} gives an affine minorant touching $h$ at $u$.
Since $\sum_i t_i=1$, we may write it as
\[
 \theta\cdot t\le h(t),\qquad \theta\cdot u=h(u).
\]
The bound extends to rational boundary points by approaching
from $u$ and using convexity with the given boundary value.
In particular $\theta_i\le V_p(a_i)$. For a singleton use
the value itself.

For each rational $t$, the type with counts multiplied
by $m_i$ on block $i$ restricts to the product in $h(t)$
times the full diagonal on interleavings of the sectors.
Indeed all legs read the sector word. Sort within it,
then impose the original output and column counts separately
on each consecutive group of $n_i$ positions of sector $i$.
These are integral restrictions. Repeating with $kN$
and letting $k$ increase gives
\[
 V_p[c]\ge h(t)+c\cdot t+g\mathcal H(t),
 \qquad
 \lim_{k\to\infty}\frac1{kN}
 \log\frac{(kN)!}{\prod_i(kNt_i)!}=\mathcal H(t).
\]
Here the diagonal contributes exactly its global value
by Proposition~\ref{pvalconseq}. Maximizing with the
affine support in place of $h$ gives
\[
 V_p[c]\ge g\log\sum_{i\in I}\e^{(\theta_i+c_i)/g}
\]
by the entropy formula and density.

Conversely, each type of the full test has some occupied
sectors $I$, fractions $u_i=n_i/\sum_{j\in I}n_j$ and
corresponding types $T_i$. Sorting gives the unrestricted
product of these types times the interleaving diagonal.
The logarithm of its size divided by the degree is at most
$\mathcal H(u)$. Thus the objective is at most
\[
 h(u)+c\cdot u+g\mathcal H(u)
    \le g\log\sum_{i\in I}\e^{(\theta_i+c_i)/g}
\]
for a support at $u$. Take the closure of the vectors
$z_i=\exp(\theta_i/g)$ on $I$, zero elsewhere. This proves
the second formula in \eqref{sectorexp}. For $F$ the
function $h$ is affine, with coefficients the individual
type objectives. All blocks may be optimized independently,
which proves the first formula.

Each $z$ satisfies $0\le z\le b$ entrywise. In particular
\[
 \exp\!\left(\frac{\ell_p[c]}{rg}\right)-1
   =\min_{z\in D_p,\ z\ne0}
         \frac{\sum_i(b_i-z_i)\e^{c_i/g}}{\sum_i z_i\e^{c_i/g}} .
\]
The quotient changes by factors between $\e^{-\omega}$
and $\e^\omega$. The same holds after applying
$x\mapsto\log(1+x)$ by concavity and its value at zero.
This gives \eqref{sectorloss}, including zero loss.

Along the maximizing sequence take a subsequence on
which the supporting vectors converge to $z\in D_p$.
Write $a_n$ for the objective of the chosen type at zero,
$u_n$ for its proportions and $z_n$ for its supporting
vector. The same vector works for every $c$, since
\[
 a_n+u_n\cdot c
 \le g\log\sum_i z_{n,i}\e^{c_i/g}\le V_p[c].
\]
At $c=0$ both outer terms tend to $V_p[0]$.
Along the convergent subsequence the middle expression
therefore tends to a smooth function touching
$V_p[0]+u_p\cdot c$ from above at zero.
Thus
\[
 g\log\sum_i z_i\e^{c_i/g}\ge V_p[0]+u_p\cdot c
\]
with equality at zero. Differentiating at zero gives
$u_p=z/\sum_i z_i$. Since $0\le z\le b$ coordinatewise,
\[
 \min(u_{p,i},u_{\infty,i})\ge\frac{z_i}{\sum_j b_j},
 \qquad
 1-\tfrac12\|u_p-u_\infty\|_1
 \ge\frac{\sum_i z_i}{\sum_i b_i}=\e^{-\ell_p[0]/(rg)}.
\]
This proves \eqref{sectormass}.
\end{proof}

In particular \eqref{finiteprimeall} at the unshifted
test alone yields, on the same set of indices,
\begin{align}
 \sum_p(\log p)\|u_p-u_\infty\|_1
    &\le \frac{2}{rg}\sum_p(\log p)\ell_p[0]\ll L^{-1},
       \notag\\
 \sum_p(\log p)|\ell_p[c]-\ell_p[0]|
    &\le(\e^\omega-1)\sum_p(\log p)\ell_p[0].
 \label{sectorshift}
\end{align}
For bounded $c$ the latter bound is $O(L^{-1})$.
Also $u_{\infty,i}=r_i/r+O(L^{-1}+\sigma/L)$ by
$\log b_i=(L(h_j+\log r_i)+A_F(a_i)/r_i)/g$ and
\eqref{uniformglobaltype} on a common set for the
blocks. Thus the limiting sector fractions at fixed
$j,L$ differ from the output proportions by $O(1/L)$
uniformly in $p$ there. This proves the shift rule
in every appended context with an error estimate
summable over primes for the difference of losses.

\subsection{Integral maps on the source and changes of basis on the target}
\sectionopening{In this subsection, we prove Lemma~\ref{integralcolumncomparison}
at fixed positions and then pass to the comparison in \eqref{primecontext}~(\S\ref{primeadd}).}

\additionalresult
\begin{lemma}[Integral changes at fixed positions]\label{integralcolumncomparison}
Let $a,a'$ be admissible tests with $r>0$ output coordinates
and $k,k'$ columns, respectively. Suppose
\[
 \begin{gathered}
 V'=PVQ,\qquad P\in{\rm GL}_r(\Z),\qquad Q\in\Z^{k\times k'},\\
 Q_{ii'}\ne0\quad\Longrightarrow\quad
 x_i=x'_{i'},\qquad \beta_i\ge\beta'_{i'} .
 \end{gathered}
\]
Take a common box and breakpoint list $E$. Put
$Y=\sigma\max(E\cup\{0\})$. At these same finite parameters,
\begin{equation}\label{finitecolumnmap}
                     V_p(a')\le V_p(a)+Y\log k'.
\end{equation}
In particular the estimate is independent of the sizes of
the integer entries of $P,Q$.
\end{lemma}
\begin{proof}
For a fixed nonzero target type $U'$ of degree $n$, use
$(U')^{\otimes m}$ with the prescribed counts imposed
separately on every consecutive block of length $n$.
Write $N=mn$. At every horizontal position use a common
alphabet of observed words, for instance words of subsets
of the underlying box. Temporarily omit the column index
from each such letter.

It remains at the origin, so deletion
is an integral map and a term is determined without ambiguity.
To restore the copies, attach a diagonal of size $(k')^N$
across the origin and all horizontal positions, enforcing
agreement at the origin. Its value is $NY\log k'$ by the
segment formula. This construction also works for $E$
empty, with value zero.

In the encoding without the extra copies the maps at
the two endpoints in one position are
\[
 {\bf e}_{(a,\omega)}\longmapsto
       \sum_{a'}P_{a'a}{\bf e}_{(a',\omega)},\qquad
 {\bf e}_{(i,\omega)}\longmapsto
       \sum_{i'}Q_{ii'}{\bf e}_{(i',\omega)}.
\]
The horizontal words are unchanged because the partition filtrations
agree wherever $Q_{ii'}\ne0$. Apply these maps in all $N$
positions and project the two endpoints onto the specified
block counts. This gives exactly the target with copies
omitted. In particular no intermediate rectangular matrix
has to contain a chosen basis.

Decompose the source by its \emph{total} output and column
counts, in at most $(N+1)^{r+k}$ ways. Each contributing
type $U$ satisfies
\[
 w(U)\ge m w(U')
\]
by comparing the shifts and equal centerings position by
position in any contributing word. By integral restriction,
the sum bound and the power rule,
\[
 m(F_p(U')+w(U'))\le
 N V_p(a)+g(r+k)\log(N+1)+NY\log k'.
\]
Divide by $N$, let $m$ increase with $n$ fixed and take
the supremum over $U'$. This proves \eqref{finitecolumnmap}.
\end{proof}\endgroup

The normalizations agree, and $rY\log k'$ vanishes in
the inner limit. Applying this proof to $P\oplus I$ and
$Q\oplus I$ proves the comparison after appending any
fixed test, as required by \eqref{primecontext}. In
particular the identity comparison follows by selecting
one designated basis column for each coordinate.

Multiplying column $i$ by $p$ multiplies a type by
$p^{n_i}$, exactly compensated by raising $\beta_i$ by
one whenever the tests are admissible. Simultaneously
renaming the binary coordinates in a single block is
a permutation of the balanced words and the parts of
each observation. With the sector recorded at each leg
the permutation acts only there and preserves every
value, including in arbitrary block sums.
\subsection{A common independent partition filtration at a prime}
\sectionopening{In this subsection, we use the product comparison of Section~\ref{boxprod} to compute the first-order change \eqref{primefirstorder} on adjoining an independent factor.}

For the last comparison write the
box as the union of two disjoint boxes.

The first block
uses partition filtrations $x_i$ on the first box. Compare adjoining
a common partition filtration $y$ on the second box with adjoining
the zero partition filtration there. An arbitrary second block may use
the entire box. For a fixed type of degree $n$ let $l$
positions belong to the first block. We record why the
second block can be retained in this argument.

Replace the jointly balanced words by separate balanced
words only in those $l$ positions. For $A,B,D$ as in
Section~\ref{boxprod}, the increase in the unweighted
prime value is
\begin{equation}\label{pcover}
                 lL\log D+O(l\sigma\log D).
\end{equation}
Write $v_A,v_B$ for the respective unweighted prime
values on the separate and joint alphabets. Fix the
word length and type, with $l>0$. In the $k$th power
every leg reads the sector word. Use the $kl$ positions
of the first block in order, leaving the others fixed.
Take $N=\lceil k^2D^{kl}\rceil$ independent uniform
translates of $B^{kl}$ in $A^{kl}$ by the product action
of Section~\ref{boxprod}. The multiplicity $M_z$ at
each point is binomial of mean $\mu=ND^{-kl}$. Thus
\[
 \Pr(M_z=0)\le\e^{-\mu},\qquad
 \Pr(M_z>4k^2)\le 2^{-4k^2}\mathbb E 2^{M_z}
                      \le 2^{-4k^2}\e^\mu .
\]
Since $k^2\le\mu\le k^2+1$, a union bound over
$|A|^{kl}$ points gives a cover of multiplicity at
most $4k^2$ for large $k$. Assign each point to one
translate containing it. The projection onto the
assigned part at one endpoint is integral. Summing
these restrictions gives $kv_A\le kv_B+g\log N$.

Conversely attach a diagonal of size $4k^2$ between
the endpoints of the separate tensor power. At each
point enumerate the translates containing it, discard
unused indices and replace each retained index at
both endpoints by the corresponding translate number.
Send this number to the horizontal legs by a diagonal
from the origin with value at most $Y\log N$, where
$Y=\sigma\max(E\cup\{0\})$.

For translate $i$ undo
its permutation on every leg. This is an integral
relabeling, since the letters in the selected positions
transform by local permutations. The retained pairs
$(z,i)$ with $z\in\tau_i B^{kl}$ correspond bijectively
to $(\tau_i^{-1}z,i)\in B^{kl}\times\{1,\ldots,N\}$.
Keeping $i$ on every leg therefore gives the joint
tensor power times a full diagonal. Exact addition
for diagonals gives
\[
 kv_B+g\log N\le kv_A+L\log(4k^2)+Y\log N .
\]
Divide both inequalities by $k$ and let $k\to\infty$.
Since $g=L+O(\sigma)$ and $Y=O(\sigma)$ this gives
\eqref{pcover}. For $l=0$ the values coincide.
This finite argument precedes passage to the additive prime functions.

On separate alphabets remove the second-box letters of
the first block into an independent factor. Every leg
knows the occupied positions and the second-box partition filtration
there is independent of the column index. Thus the
factor is $l$ copies of a single chain with both endpoints
reading the entire word.

By the fibre bijections in
Section~\ref{eumodel} this is a product of diagonals.
For each letter the supporting legs are the endpoints
and a horizontal initial segment ending at $\sigma s_d(y)$, where
$d$ indexes the letter. Its value per log alphabet size is
\[
 \tfrac12\big(L+\sigma s_d(y)+\sqrt{L^2+\sigma^2 s_d(y)^2}\big).
\]

This includes a letter with $s_d=0$. Summing over the
letters gives, per copy,
\[
       Lh_{j,2}+c_{j,2}(y)+O(1/L)
\]
where subscript $2$ denotes the second box. This contribution
adds exactly to the value of the remaining tensor.
On the original joint box the difference of centerings
between $x_i\boxplus y$ and $x_i\boxplus0$ is
$c_{j,2}(y)+O(\sigma\log M)$. The leading term of
\eqref{pcover} is the same for the two choices. Thus
the difference of weighted values divided by $n$ is
$O(1/L+\sigma\log M)$ uniformly in the type. Taking
suprema and limits proves the common-factor identity
in every block context.

We can determine the leading correction before taking
the last limit. Let $r>0$ be the number of output coordinates of the
first block and $s\ge0$ that of the other block. Denote
the two normalized objectives for the whole matrix
by $A_p^{(y)}$ and $A_p^{(0)}$. With $y$ fixed we have
\begin{equation}\label{primefirstorder}
 \lim_{L\to\infty}\lim_{j\to\mathcal U}
 L\big(A_p^{(y)}-A_p^{(0)}\big)
      =\frac r2\int\lambda_y^2\,\dd h .
\end{equation}

The convergence after the inner limit is uniform in $p$.
Indeed apply \eqref{uniformglobaltype} to each of the
two full tests and their separate blocks. For each
sufficiently large $L$ there is a common set of $j$
in $\mathcal U$ on which their global values are bounded
above and below independently of $L$.

On this set
\eqref{finiteprimeall} bounds the loss for any $p$
by a fixed constant divided by $\log p$, since $E_V$
is bounded on the probability simplex. Thus the local
values also lie in a fixed bounded interval, and their
inner limits exist. The constants in the block estimates
are uniform on this interval.

Indeed write $n_d$ for the alphabet sizes of the
second-box letters in Section~\ref{eumodel}. After subtracting
the linear centering the correction per copy is
\[
 D_{j,L}=\frac12\sum_d\log n_d\,
       \frac{\sigma^2 s_d(y)^2}
            {\sqrt{L^2+\sigma^2s_d(y)^2}+L}.
\]
For fixed $L$, $\sigma^2\log n_d\to2\Delta H_d$ where
$\Delta H_d$ denotes the entropy increment of letter $d$.
Hence $L D_{j,L}\to\frac12\sum_d \Delta H_d\,s_d(y)^2$.

The same type counts can be used for the two problems
since the supports of admissible output and column tag
counts depend only on the support of the scalar matrix.
At that type the difference of the objectives before
multiplication by $r+s$ is
\[
             (l/n)D_{j,L}+O(\sigma\log M)
\]
by \eqref{pcover}. Choose types within $L^{-2}$ of
the unnormalized supremum for each of the two problems.
Evaluating the other objective on each choice sandwiches
the difference of suprema between these expressions
with additional errors $\pm L^{-2}$.

The divergence
estimate following \eqref{pblock} gives
$l/n=r/(r+s)+O(L^{-1/2})$ for both choices. Indeed
the second derivative of the displayed divergence in
$u$ is $1/u+1/(1-u)\ge4$ for $s>0$, and the fraction
is identically one when $s=0$. Since
$L\sigma\log M\to0$ in the inner limit, this proves
\eqref{primefirstorder}. In particular the normalization
applies the correction only to the affected output coordinates.

\begin{corollary}[An independent factor on one block]\label{profileshift}
For the two tests in \eqref{primefirstorder} let
$B_{p,L}^{(i)}=\lim_{j\to\mathcal U}(A_F^{(i)}-A_p^{(i)})$
for $i=y,0$. Put $D=\frac12\int\lambda_y^2\,\dd h$.
Then
\begin{align}
 \e^{-D/L^2}B_{p,L}^{(0)}
   &\le B_{p,L}^{(y)}\le \e^{D/L^2}B_{p,L}^{(0)},\notag\\
 \sum_p(\log p)|B_{p,L}^{(y)}-B_{p,L}^{(0)}|
   &\ll L^{-2}.\label{profileloss}
\end{align}
Furthermore for $s>0$, writing $J_1,J_2$ for the two
individual global rank integrals at zero added partition filtration,
\[
 \lim_{j\to\mathcal U}(A_p^{(y)}-A_p^{(0)})
 =\frac{rD}{L}+
 \frac{rsD}{(r+s)L^2}\left(\frac{J_1}r-\frac{J_2}s\right)
 +O\left(L^{-3}+\frac1{L^2\log p}\right).
\]

For $s=0$ the difference after the inner limit is exactly $rD/L$.
\end{corollary}
\begin{proof}
At fixed $L$, $D_{j,L}\to D/L$.
By the uniform type comparison following \eqref{pcover},
adjoining $y$ therefore has the same effect in the inner
limit as adding the constant $D/L$ to the first block,
for both $F$ and $F_p$. Apply \eqref{sectorloss} with
$g\to L$, taking the oscillation to be zero for a single
block. Apply \eqref{finiteprimeall} at zero added partition filtration
on each finite set of primes before taking its supremum.

This proves \eqref{profileloss} and gives an individual
error $O(L^{-2}/\log p)$ in replacing the local increment
by the global one. For $s>0$, \eqref{sectorexp} gives the
latter increment after the inner limit as
\[
 (r+s)L\log(1+u(\e^{D/L^2}-1)),\qquad
 u=\frac{r\e^{J_{1,L}/(rL)}}
         {r\e^{J_{1,L}/(rL)}+s\e^{J_{2,L}/(sL)}} ,
\]
where $J_{i,L}=J_i+O(1/L)$ by \eqref{uniformglobaltype}.
Expansion gives the stated formula. For $s=0$ the shift
acts on every column with the same constant.
\end{proof}

This completes the preliminary comparison rules. In
particular \eqref{rawprime} and Proposition~\ref{addprimes}
give simultaneous additive $J_p$ satisfying
\eqref{entropyheight} and the preceding comparisons on
these partition filtrations. It remains to realize these functionals
as lattice volumes.
\subsection{Simultaneous choice by repeating the blocks}
\sectionopening{In this subsection, we give a second construction of the additive values in
this setting. It reads them from the coefficients of
\eqref{sectorexp} on a finite list. In particular one may
enforce additivity and all comparisons on the list exactly
while approximating just the entropy bounds. The repetitions
below are repetitions of whole matrix blocks. The word and
power limits defining their objectives are still required.}

\begin{theorem}[Additive selection by repeated blocks]\label{sectorchoice}
Fix a finite box, a breakpoint list and nonempty tests
$a_1,\ldots,a_d$ with $r_i$ output coordinates for $a_i$. Set
\[
 R_i=R(a_i),\quad H_p(a)=J(a)-q_p(a),\quad
 A(m)=\sum_i m_i a_i\quad(m\in\N_{>0}^d)
\]
as in Section~\ref{primeadd}. For each $p,m$, the maximizers
in \eqref{sectorexp} yield a vector $x_p(m)\in\R_{\ge0}^d$ with
\begin{equation}\label{sectorcontact}
 H_p(A(n))\le n\cdot x_p(m)\quad(n\in\N_{>0}^d),
 \qquad H_p(A(m))=m\cdot x_p(m).
\end{equation}
For each integer $M\ge1$ there is a probability measure $\mu$,
independent of $p$, with
\[
 \operatorname{supp}\mu\subseteq\{1,\ldots,M\}^d,\qquad
 |\operatorname{supp}\mu|\le d+1,
\]
such that the values
\[
 \widehat J_p(a_i)=J(a_i)-\mathbb E_\mu x_{p,i}(m)\le q_p(a_i)
\]
preserve \eqref{primecontext} and all block sum identities
within the list, and satisfy
\begin{equation}\label{sectorbudget}
 \sum_p(\log p)\big(J(a_i)-\widehat J_p(a_i)\big)
 \le R_i+\frac{\sum_k R_k}{M}\qquad(1\le i\le d).
\end{equation}
An identity test has its exact global value.

In particular
the conclusions of Proposition~\ref{addprimes} hold
simultaneously for every finite prime set on this box.
\end{theorem}
\begin{proof}
\emph{Reading repetitions.} At fixed $j,L$ the objectives
of the repeated test satisfy
\begin{equation}\label{sectorrepeat}
 \exp(V_p(A(m))/g)=\max_{z\in D_p}m\cdot z,\qquad
 \exp(V_\infty(A(m))/g)=m\cdot b .
\end{equation}
Indeed repeating block $i$ has the effect of the shift
$c_i=g\log m_i$.

To verify this before using
\eqref{sectorexp}, fix a type of degree $N$ in the original
test, with $N_i$ positions in block $i$. Adjoin the full
diagonal of size $\prod_i m_i^{N_i}$. In the occupied
positions of block $i$, in order, record the chosen copy
number on every leg.

This is an invertible relabelling,
since every leg reads the original sector word. The result
is the repeated test with counts imposed after forgetting
the copy numbers. Its value increases by exactly
$g\sum_i N_i\log m_i$, with unchanged total weight.
Each refined type is a restriction of such a tensor.

Conversely take its $k$th power, retaining the original
counts in each group of $N$ positions. Resolve the power
by the total refined counts. Each summand is a restriction
of a type of degree $kN$ in the repeated test with the
same weight. The number of summands is polynomial in $k$
for fixed data. Apply the sum and power rules, divide by
$kN$ and let $k$ increase. This proves \eqref{sectorrepeat}
without any uniform shift estimate for $g\log m_i$.

\emph{The supporting vector.} For each $m,p$ maximize
$m\cdot z$ in \eqref{sectorrepeat} and put
\[
 w_{p,i}=r_i g(1-z_i/b_i),\qquad r(n)=\sum_i n_i r_i .
\]
Use the same iterated filter as in \eqref{globaltype}.
Along it
\[
 g\longrightarrow\infty,\qquad
 b_i\exp(-Lh_j/g)=
 \exp\left(\frac{L\log r_i+A_F(a_i)/r_i}{g}\right)
 \longrightarrow r_i .
\]
The finite loss for $A(m)$ is
$r(m)g\log((m\cdot b)/(m\cdot z))$ and tends to
$H_p(A(m))$. More explicitly, if this loss is at most
$C_m/\log p$ by \eqref{finiteprimeall}, then
\[
  0\le w_{p,i}\le
    \frac{r_i(m\cdot b)}{m_i b_i r(m)}
          \frac{C_m}{\log p}.
\]
Indeed $m_i(b_i-z_i)\le m\cdot(b-z)$ and
$1-x\le-\log x$ for $0<x\le1$. For fixed $m$ the
prefactor tends to $1/m_i$. The estimate is simultaneous
in $p$ and requires no bound uniform in the repetitions.

Thus $1-(m\cdot z)/(m\cdot b)=O(1/g)$.
All $m_i$ are positive and all $b_i$ have comparable
sizes, so the nonnegative $w_{p,i}$ are bounded along the
filter. Put $x_p(m)=\lim w_p$. For any fixed positive $n$,
\[
 \begin{aligned}
 H_p(A(n))&\le
   \lim r(n)g\log\frac{n\cdot b}{n\cdot z}\\
 &=\lim r(n)\frac{\sum_i n_i b_i w_{p,i}/r_i}{n\cdot b}
   =n\cdot x_p(m).
 \end{aligned}
\]
Here the first inequality tests the same $z$ at $n$,
and is an equality at $m$. This proves \eqref{sectorcontact}.

\emph{Exact identities.} Fix $p,m$ and let
$y_i=J(a_i)-x_{p,i}(m)$. We have
\[
 n\cdot y\le q_p(A(n)),\qquad
 (4m)\cdot y=q_p(A(4m))
\]
by doubling twice in \eqref{pblock} after normalization.
For $n=4m+e_i$ subadditivity gives $y_i\le q_p(a_i)$.
For $n=4m+e_i-e_k$ use \eqref{primecontext} with
$u=A(4m-e_k)$ to get $y_i-y_k\le c$ whenever the
preliminary comparison holds. In particular repeated
entries agree. If $a_i=a_k+a_l$, take
$n=4m\pm(e_i-e_k-e_l)$. Both remain positive even for
$k=l$, and both sums are unchanged, giving
$y_i=y_k+y_l$.

More generally, suppose $b,c\in\N^d$ and
$\sum_i b_i a_i=\sum_i c_i a_i$ up to permutations of the
input and output coordinates. Choose $h$ so large that
$2^h m\pm(b-c)$ have strictly positive entries. Repeated
doubling gives $(2^hm)\cdot y=q_p(A(2^hm))$.
Both perturbed lists have the same block sum as $A(2^h m)$
up to those permutations, since $2^hm$ may be taken to
dominate both $b$ and $c$. Applying the upper bound for
$n\cdot y$ to the two lists gives $(b-c)\cdot y=0$.

For an identity test $a_i$ one has in addition
\[
            q_p(b+a_i)=q_p(b)+J(a_i)
\]
for every appended block $b$. Decompose the identity matrix,
retaining its column tags and shifts, into one by one tests.
For each such test use the balanced words of \eqref{testtensor}
on the common list of breakpoints. The output and column
counts are forced, although the individual word counts need
not be. Order the distinct observations from coarse to fine,
adjoining the constant observation first and the full word
last. Write $W_0,\ldots,W_h$ for their image sets. Each map
$W_j\to W_{j-1}$ is onto with constant fibre size $m_j$,
since permutations of the $M$ positions act transitively on
$W_{j-1}$ and commute with the map. Numbering the fibres
identifies $W_j$ with $\prod_{i\le j}\{1,\ldots,m_i\}$
compatibly with projection. Thus the tensor is, up to local
bijections, $\bigotimes_{i=1}^h D_{S_i}(m_i)$, where $S_i$
contains both endpoints and the observations retaining
the $i$th letter. These bijections and their inverses are
integral. The argument following \eqref{valsup} allows the
coarse counts, and Proposition~\ref{pvalconseq} gives exact
addition of these diagonal factors to the local value.
Consequently in \eqref{pblock} with this summand the
product bound is an equality.

To see equality after
maximization, repeat any type of $b$ and interleave
copies of the diagonal test in a proportion tending
to the maximizing fraction. The product and interleaving
values add exactly by Proposition~\ref{pvalconseq}.
Optimize over types of $b$ and use the expansion after
\eqref{pblock}. The one by one value equals its global
value, also after normalization. This proves the displayed
identity by successively adjoining the tests. Taking
$n=4m-e_i$ now gives $y_i\ge J(a_i)$.

\emph{The common law.} For each positive integer vector
$m$ set $X_i(m)=\sum_p(\log p)x_{p,i}(m)$. By
\eqref{sectorcontact}, \eqref{rawprime} and additivity
of $R$,
\[
       0\le m\cdot X(m)\le m\cdot R .
\]
The sum here is the supremum over finite prime sets, so
all coordinates are finite. For $t_i\ge0$, $\sum_i t_i=1$,
take $m_i=\max(1,\lceil Mt_i\rceil)$. Then
\[
 t\cdot X(m)\le M^{-1}m\cdot X(m)
      \le t\cdot R+M^{-1}\sum_i R_i .
\]

Put $B_i=R_i+M^{-1}\sum_k R_k$. Then
\[
 \operatorname{conv}\{X(m):m\in\{1,\ldots,M\}^d\}
 \cap\prod_i(-\infty,B_i]\ne\varnothing .
\]
Otherwise strict separation~\cite[\S2.5.1]{boyd} gives a nonzero
normal $t$ with $\min_m t\cdot X(m)>\sup_{v\le B}t\cdot v$.
Finiteness of the supremum forces $t\ge0$. Normalizing
$\sum_i t_i=1$ contradicts the preceding bound.

By Carath\'eodory's theorem~\cite[Theorem~17.1]{rock}, a point of the
intersection has the form
\[
 \sum_{j=1}^{d+1}\lambda_j X(m^{(j)})\le B,\qquad
 \lambda_j\ge0,\quad \sum_j\lambda_j=1.
\]
Thus $\mu=\sum_j\lambda_j\delta_{m^{(j)}}$ gives \eqref{sectorbudget}.
All the exact identities and comparisons above are
linear and survive the common average.

Direct the lists by inclusion and let $(1+\sum R_i)/M$
tend to zero. The intervals furnished by
\eqref{sectorbudget} give a common limit along an
ultrafilter. For each fixed finite set of primes pass
to the limit on just those primes. This gives the exact
joint bound, equality on identity tests since $R_i=0$
there, and additivity with the empty test assigned zero.
\end{proof}

\proofstep{Choosing additive values before both limits}
The logarithm in \eqref{pblock} need not be expanded
to make the additive choice. We give the argument
because an estimate for each block separately does
not control the loss on their product. In particular
$F_p$ is only subadditive on such products.

Fix $j,L$, the binary box and the common breakpoint
list. Put
\[
 \mathsf b_\nu(a)=\exp\big((V_\nu(a)-Lh_j)/g\big),\qquad
 \mathsf b(a)=\mathsf b_\infty(a),\qquad \mathsf b_\nu(0)=0
\]
for $\nu=\infty$ or a prime. Write $a[c]$ for
adding $c\in\R$ to all shifts of $a$. For a nonempty
test $a$ with $r$ output coordinates and $k$ columns choose one
limiting probability matrix $\pi$ of the maximizing
sequence in \eqref{finiteprimeall}, with margins
$\alpha,\gamma$. Use the same choice at all primes.
For every test choose this sequence and its convergent
subsequence once, independently of the list in which the
test occurs and of all primes. At fixed $j,L$ compactness
of the probability simplex suffices. The uniform lower
bound on $A_F$ in Proposition~\ref{uniformprimematrix}
is needed only for estimates uniform in the two indices.
The allowance below is attached to each individual test,
including a test which itself is a block sum.

With $Y=\sigma\max(E\cup\{0\})$ put
\[
 \begin{aligned}
 d(a)&=\big(\max_i\beta_i-A_F(a)/r\big)_+
       +(2+Y/2)\log k+2Y^2(h_j+\log k),\\
 H(a)&=E_V(\pi)-\mathcal H(\alpha)+4d(a)/L.
 \end{aligned}
\]
Here $A_F$ includes the factor $r$. Both terms
of $H$ are nonnegative since the nonzero entries
of $V$ have absolute value at least one.

\begin{theorem}[Additive selection at fixed positions]\label{finiteprimechoice}
Fix $L\ge2$ and the minimal $F$ of Input~\ref{chainprime}.
Assume the hypotheses of Proposition~\ref{chainsufficient}
for every $G\in\mathcal K$, including $F$, and
Input~\ref{congbound} for $F$. For the assertions about
limits assume also \eqref{globaltype}. There
are additive functions $B_p$ on all the tests in
this box at these fixed parameters with
\[
 \begin{gathered}
 0\le B_p(a)\le \mathsf b_p(a)\le \mathsf b(a),\qquad
 B_p(a[c])=\e^{c/g}B_p(a),\\
 \sum_p(\log p)\,g\big(\mathsf b(a)-B_p(a)\big)
                              \le \mathsf b(a)H(a).
 \end{gathered}
\]
In the notation of \eqref{finitecolumnmap},
$B_p(a')\le(k')^{Y/g}B_p(a)$.

The triangular
comparison, renaming and the compensated multiplication
of a column by $p$ hold exactly. With the notation of
Corollary~\ref{profileshift} one has
\[
 \lim_{j\to\mathcal U} B_p(a^{(y)})
   =\e^{D/L^2}\lim_{j\to\mathcal U} B_p(a^{(0)})
\]
for each sufficiently large fixed $L$.
In Corollary~\ref{profileshift} let $a^{(y)}$ denote
only the block receiving the common independent factor,
and $a^{(0)}$ the same block with the zero factor.
Writing $\overline B_{p,L}=\lim_{j\to\mathcal U}B_p$,
we have for each fixed appended block $u$ and all
sufficiently large $L$
\[
 \overline B_{p,L}(a^{(y)}+u)
 =\e^{D/L^2}\overline B_{p,L}(a^{(0)})
      +\overline B_{p,L}(u).
\]

The successive limits of $g(B_p(a)-r)$ give
additive prime functionals satisfying
\eqref{entropyheight} and the comparisons of this
section.
\end{theorem}
\begin{proof}
\emph{One product estimate.}
Take any finite list of nonempty tests $a_i$.
Use subscripts $i$ on the data above and take
types $U_i$ of degrees $n_i$ with deficits at most
$\epsilon$ in $V_\infty(a_i)$ along the chosen
sequences.

Write $\pi_i'$ for the probability
matrix at this type and $\alpha'_i$ for its coordinate
margin. Put
\[
 \delta_i=n_i\log k_i,\qquad Q_i=n_iY^2(h_j+\log k_i),
 \qquad D_i(G)=Lh_{*,i}+C_{U_i}-G(U_i).
\]
By \eqref{typeest}, $r_i\le k_i$ and \eqref{chainmajor},
\[
 D_i(G)\ge-\delta_i-Q_i/4 .
\]
The defining objective and \eqref{typeest} give
\[
 \frac{D_i(F)}{n_i}\le
 \max_l\beta_{i,l}-\frac{A_F(a_i)}{r_i}
                   +\tfrac12Y\log k_i+\epsilon .
\]
Indeed the term $\sum_l n_{i,l}c_j(x_{i,l})$ cancels,
and $h_{*,i}\le n_i(h_j+\log r_i)$.

For integers $m_i\ge0$ let
\[
 T=\bigotimes_i U_i^{\otimes m_i},\qquad N=\sum_i m_i n_i>0.
\]
Whenever $G(T)\ge F(T)-1$,
additivity of the global valuations gives
\[
 \begin{aligned}
 \sum_i m_i\big(D_i(G)_++\delta_i+Q_i\big)
 &\le 1+\sum_i m_i\big(D_i(F)+2\delta_i+2Q_i\big)\\
 &\le 1+\sum_i m_i n_i(d(a_i)+\epsilon).
 \end{aligned}
\]
The first inequality bounds the contribution of discarding
the negative parts before summing. Applying \eqref{chainminor}
separately with $D=D_i(G)_+$ and then multiplying
the copied tensors gives \eqref{copyheight} for $T$
with coefficient at least
\[
 \sum_i m_i h_{*,i}
       -\frac4L\left(1+\sum_i m_i n_i(d(a_i)+\epsilon)\right).
\]

Here near equality is required only on $T$. Indeed
\[
 D_i(G)_++\delta_i+Q_i
 \le D_i(G)+2\delta_i+\tfrac54Q_i,
 \qquad
 \sum_i m_i(D_i(G)-D_i(F))=F(T)-G(T).
\]
For each choice of the copying positions, copying a tuple of
indices and then grouping the copies by factor gives the same
tensor, up to local permutations, as multiplying the copied
factors. The preceding lower bound therefore holds for every
$G\in\mathcal K$ with $G(T)\ge F(T)-1$ and for every choice of
the copying positions.

The first term is the unrestricted log size at the
vertical leg of $T$. Its maximum absolute fibre sum
is the product of the individual maxima, with their
multiplicities. Apply the argument of
Proposition~\ref{pvalconseq} to this single $T$,
using \eqref{fibreentropy} in each component.
Indeed, take the full vertical tuple first in \eqref{causalheight}.
For each fixed vertical tuple use the product of the conditional
probabilities of the individual fibres, with the other legs
in the same order for every factor. Thus we may take
\[
 B=\sum_i m_i h_{*,i},\qquad
 h=\sum_i m_i n_i\big(E_{V_i}(\pi'_i)-\mathcal H(\alpha'_i)\big),
 \qquad u=\frac4L\Big(1+\sum_i m_i n_i(d(a_i)+\epsilon)\Big).
\]
The copy inequality holds with $c=B-u$ and $\epsilon_0=1$.
The common auxiliary diagonal product in the proof of
Proposition~\ref{pvalconseq} increases $B$ and $c$ equally
and leaves $h$ unchanged.
For
every finite prime set $P$ this gives
\[
 \begin{aligned}
 \sum_{p\in P}(\log p)(F(T)-F_p(T))
 &\le 4/L+\sum_i m_i n_i H'_i,\\
 H'_i&=E_{V_i}(\pi'_i)-\mathcal H(\alpha'_i)
                       +4(d(a_i)+\epsilon)/L .
 \end{aligned}
\]
Here $V_i$ in the entropy denotes the integer matrix.
The auxiliary diagonals in that proof are adjoined to
the whole product. No lower bound for $F_p(T)$ by the
sum of its individual values has been used.

\emph{Interleaving.}
Write $a=\sum_i a_i$. Choose rational $t_i\ge0$
of sum one and take arbitrarily large $N$ with
$m_i n_i=Nt_i$. Use the restriction to $T$ times
the interleaving diagonal in the proof of
\eqref{sectorexp}. At each prime this gives
\[
 V_p(a)\ge
 \sum_i t_i\big(V_\infty(a_i)-\epsilon\big)
 +\frac gN\log\frac{N!}{\prod_i(m_i n_i)!}
 -\frac{F(T)-F_p(T)}{N}.
\]
Write $W_P=\sum_{p\in P}\log p$. Keeping $P$, the types
and the rational fractions fixed, subtract the last
inequality from $V_\infty(a)$ and sum. The product
estimate gives
\[
 \begin{aligned}
 \sum_{p\in P}(\log p)(V_\infty(a)-V_p(a))
 &\le \sum_i t_i H'_i+\frac4{LN}\\
 &\quad+W_P\left(V_\infty(a)-\sum_i t_i V_\infty(a_i)
       -\frac gN\log\frac{N!}{\prod_i(m_i n_i)!}
       +\epsilon\right).
 \end{aligned}
\]
Indeed we may take $N$ through multiples of the product
of the $n_i$ and a common denominator of the $t_i$.
Stirling's formula gives the limit $g\mathcal H(t)$
for the logarithmic term with its positive coefficient.

Now pass by
continuity in $t$ to $t_i=\mathsf b(a_i)/\mathsf b(a)$. By
\eqref{sectorexp} these fractions satisfy
\[
 V_\infty(a)=\sum_i t_i V_\infty(a_i)+g\mathcal H(t),
 \qquad \mathsf b(a)=\sum_i \mathsf b(a_i).
\]
At these fractions the parenthesis tends to $\epsilon$.
Thus the error from the choice of the types is
$W_P\epsilon$ in addition to the terms already in $H'_i$.
In particular $P$ must stay fixed while this error is removed.

Let $\epsilon$ decrease to zero along the selected
sequences with $P$ still fixed. Since
$1-\e^{-x}\le x$, we obtain
\[
 \begin{aligned}
 \sum_{p\in P}(\log p)\,g\big(\mathsf b(a)-\mathsf b_p(a)\big)
 &\le \mathsf b(a)\sum_{p\in P}(\log p)(V_\infty(a)-V_p(a))\\
 &\le\sum_i \mathsf b(a_i)H(a_i).
 \end{aligned}
\]
The right side allows arbitrary repetitions. Each
$H(a_i)$ uses only that test and its own sequence.

\emph{Separation and shifts.}
Work first on the free commutative monoid of lists of
tests, mapping a list to its block sum $a$. Apply
Theorem~\ref{jointselection} with global
value $g\mathsf b(a)$, preliminary values $g\mathsf b_p(a)$ and
allowance $\sum_i \mathsf b(a_i)H(a_i)$. These are respectively
additive, subadditive by \eqref{pblock}, and additive
on lists. The preceding bound is precisely the
joint hypothesis with $\lambda_p=\log p$.

Thus one
choice preserves comparisons in every appended
context for all primes at once.
Lists with the same block sum give the same value
by comparison in both directions. Divide by $g$ to
obtain $B_p$. Restricting to the appended block alone
shows $\mathsf b_p(u)\le \mathsf b_p(a+u)$, giving nonnegativity.
The bound for all primes follows on single-entry lists.

By \eqref{sectorrepeat}, $m$ copies of $a[c]$ in
any context give the same $\mathsf b_p$ as $a[c+g\log m]$.
Hence for positive integers $m,n$,
\[
 m B_p(a[c])\le n B_p(a)
             \quad\text{if}\quad m\e^{c/g}\le n ,
\]
and the reverse comparison holds for the reverse
inequality. Approximate $\e^{c/g}$ from both sides
by rationals. This proves the exact shift rule.

\emph{Keeping the other columns.}
For \eqref{finitecolumnmap} append an arbitrary
block $u$. In degree $N$ let $\ell$ positions use
$a'$. Keep the sector bit on every leg, omitting
the horizontal column tags only in those $\ell$
positions. To restore them use a diagonal of size
$(k')^\ell$ on the origin and horizontal legs, in
the order read from the sector word. In the source
decomposition only terms with the same $\ell$
contribute since the two endpoint maps are block
diagonal.

Thus the contribution $\ell Y\log k'$ is covered
by a shift $Y\log k'$ on $a$ alone. Taking powers
and removing the polynomial count as in
\eqref{finitecolumnmap} gives
\[
 \mathsf b_p(a'+u)\le \mathsf b_p(a[Y\log k']+u).
\]
Separation and the shift rule prove the stated
comparison. The triangular restriction, the renaming
and the cancellation of $p^{n_i}$ by the shift
were exact on types with any appended block, hence
pass to $B_p$ as well.

For the common independent partition filtration the error in the
comparison following \eqref{pcover} is at most
$C\ell\sigma\log M$ before division by the degree.
Indeed both covers act on just those $\ell$ positions,
and only their centerings change. The constant is
independent of the appended block.

Thus in every
context we can sandwich the test with $y$ between
the two tests with zero added partition filtration and shifts
$D_{j,L}\pm C\sigma\log M$ on that block. Apply
the shift rule and use $g\to L$, $D_{j,L}\to D/L$
in the inner limit. The values are bounded there
by the global ones for sufficiently large $L$.

\emph{Returning to the rank integral.}
For fixed $a$,
\[
 \mathsf b(a)=r\exp\left(
    \frac{A_F(a)/r+(L-g)\log r}{g}\right).
\]
Thus $\mathsf b(a)\to r$ and $g(\mathsf b(a)-r)\to J(a)$ by
\eqref{globaltype} with the indicated order
of limits. Since $Y^2h_j$ stays bounded, $d(a)$
is bounded along the filter. This and the prime
inequality give finite limits for $g(B_p(a)-r)$
along the same filters. All comparisons pass to
the limit since $g(\e^{c/g}-1)\to c$ for fixed $c$,
$Y\log k'\to0$ and $L(\e^{D/L^2}-1)\to0$.
In particular simultaneous translation of the shifts
by $c$ now adds $rc$.

Finally $\alpha$ tends to the uniform coordinate law, and
$w=\lim r\pi$ satisfies $\sum_i w_{ai}=1$ at every output
coordinate $a$. The vector $(\sum_a w_{ai})_i$ supports
$J$ by the shift inequality of
\eqref{finiteprimeall}. We have
$\mathsf b(a)H(a)\to E_V(w)$, including at zero entries.
Pass to the limit on any finite set of primes with
this same $w$ before taking the supremum. This gives
\eqref{entropyheight}. For an identity matrix its
right side is zero, so all the limiting values there
are the global ones.
\end{proof}

\section{The local space from the prime functional}\label{localmodel}
\sectionopening{In this section, we realize the prime functional on integral tests
by the equations of Section~\ref{tagsystems}. We compare the
quotients at different precisions and show that the shift by
one, also denoted by $p$, agrees with multiplication by the integer $p$.
We use the matrix rules
and the upper bound by the global functional.}

\subsection{Precision of each coordinate}
\sectionopening{In this subsection, we append identity columns to the prime test in \eqref{precision} to realize the coordinate equations of Section~\ref{tagsystems} at prescribed precisions.}

Index the variables by $l_i=(x_i,h_i)$, ordered by
increasing $h$ at fixed partition filtration. For an integral matrix
$V$ with $r$ output coordinates and arbitrary real precisions $d_k$, set
\begin{equation}\label{precision}
 R(d,l,V)=J_p([V,I_r],(x,0),(h,-d))+\sum_k d_k .
\end{equation}
The appended columns ensure admissibility even when
$V$ has no basis. Write $O_t$ for the variable with tag
$(0,-t)$.

The intended meaning of a test at precision
$d_k$ is reduction modulo $O_{d_k}$.
The rank is nonnegative by retaining just the identity
columns. It is zero on the zero matrix by deletion of
zero columns, additive on blocks and bounded below by
the sum of the diagonal ranks on triangular matrices.
It decreases under the permitted variable substitutions.
For linear combinations $P$ with output precisions $d'_j$
require $P_{jk}\ne0\Rightarrow d'_j\le d_k$.
Use the single comparison
\[
 \begin{pmatrix} I_r&0\\ P&I_{r'}\end{pmatrix}
 \begin{pmatrix} I_r&V&0\\ 0&0&I_{r'}\end{pmatrix}
 \begin{pmatrix} I_r&0&0\\0&I&0\\-P&0&I_{r'}\end{pmatrix}
 =\begin{pmatrix} I_r & V & 0\\0&PV&I_{r'}\end{pmatrix}.
\]
Both tests contain the standard basis. The substitution
from the last group to the first uses only zero partition
filtrations and $-d'_j\ge-d_k$ when $P_{jk}\ne0$.
Thus \eqref{primecontext} applies by \eqref{finitecolumnmap},
without testing the intermediate product.
The first diagonal block has value $-\sum_k d_k$. Thus the
triangular lower bound gives
\[
 J_p([V,I_r],(x,0),(h,-d))-\sum_j d'_j
 \ge -\sum_k d_k+J_p([PV,I_{r'}],(x,0),(h,-d')) ,
\]
which is $R(d',l,PV)\le R(d,l,V)$.
Finally translating $h$ by $c$ and $d$ by $-c$ leaves
\eqref{precision} unchanged by the shift rule for $J_p$.

Use the formal images of Section~\ref{tagsystems} over
$\Z$. All operations in that construction use integral
maps when the given matrices and comparison maps are
integral. The order of test tags is now reversed in
$d$. Denote the resulting images and kernels by
$U_x(h)$ and $K_d$. They satisfy
\[
 [\textstyle\sum_i v_i U_{x_i}(h_i):\prod_k K_{d_k}]
                   =R(d,l,V),\qquad K_e\le K_d\quad(e\ge d).
\]
In applying Section~\ref{tagsystems} here use matrices over
$\Z$ throughout. The two substitutions for comparing
formal images are $(u,v)\mapsto(u,u+v)$ and
$(u,v)\mapsto(u+Jv,v)$ with integral $J$, whose inverses
use subtraction. Products, equality of two outputs and
projection are expressed by stacking, taking differences
and selecting coordinates. In the ambient image a coordinate
matrix acts separately at each test type. Thus
\eqref{presdimension} applies without division, and with
the corresponding tests in the indicated order. In particular,
for equations at $c$ and outputs at $d$ the length is
\[
 R\left((c,d),l,\binom A X\right)-R(c,l,A).
\]
All matrices used to compute either rank have their own
appended identity columns.

Every finite bounded interval below will be restricted
to the closure of the objects formed by finite equations
and their images. This convention allows identities on
presentations to be carried to completions without
asserting generation of an entire ultraproduct.

Here an equation on a quotient denotes its kernel in the
interval of finite length. For example, write $S=(A,X)$
for the image at precision $d$ subject to the equations
at $c$. If $L$ is permitted from $d$ to $d'$, then
\[
 LS=(A,LX),\qquad
 S\cap\ker L=\left(\binom A{LX},X\right),\qquad
 \dim S-\dim(S\cap\ker L)=\dim LS .
\]
Indeed adjoining $LX$ to the outputs $X$ does not change
the rank of the stacked test. Subtract the two instances
of \eqref{presdimension}. In particular, the rank identity
for a projection concerns the image of the whole system,
including its equations. Intersections and projections
of such systems pass to the generated closure by contraction
of the dimension distance.

\subsection{The standard intervals}
\sectionopening{In this subsection, we use \eqref{precision} to construct the intervals between standard lattices and describe the change of precision in \eqref{prectower}.}

\additionalresult
\begin{lemma}[Change of precision]\label{standardprecision}
Let $e\ge d$ and let $X$ be the image of a list of variables
under an integral matrix with $r$ outputs. Then
\begin{equation}\label{prectower}
 [X+O_d^r:K_e^r]=[X:K_d^r]+r(e-d).
\end{equation}
The kernel of projection to precision $d$ on
$(X+O_d^r+K_e^r)/K_e^r$ is $(O_d^r+K_e^r)/K_e^r$.
\end{lemma}
\begin{proof}
We have $O_t=U_0(-t)\le K_t$ in the sense of tests since
$R(t,(0,-t),1)=0$. In \eqref{precision} delete the identity
columns at $-e$ using those at $-d$. The change of the
normalizing sum is $r(e-d)$, proving \eqref{prectower}.
For $X=0$ this gives $[O_d^r:K_e^r]=r(e-d)$.
Thus the indicated subobject lies in the kernel and has its
full dimension. 
Write $\pi_{ed}$ for this projection and
$D=(O_d^r+K_e^r)/K_e^r$. If $Y$ is the output of a
system of equations on the variables at precision $e$, then
\[
 \ker(\pi_{ed}|_Y)=Y\cap D,\qquad
 \pi_{ed}^{-1}(\pi_{ed}Y)=Y+D
\]
inside the displayed domain. Indeed the first identity follows
by restriction and the second by adding the kernel.
Consequently it is the full inverse image $Y+D$ whose
dimension exceeds $\dim\pi_{ed}Y$ by $r(e-d)$.
\end{proof}\endgroup

Write $O_d/O_e$ for the indicated image of $O_d$.
In particular in the interval $O_a/O_e$, $a\le d\le e$,
a test at $d$ means quotient by $O_d/O_e$.

By Lemma~\ref{standardprecision} an equation with $r$ outputs at precision $d$
can be read at any precision $e\ge d$ by introducing an
independent error variable in each output,
\[
 Au\equiv0\pmod{O_d}\quad\Longleftrightarrow\quad
 \exists v\in O_d^r,\qquad Au-v\equiv0\pmod{O_e}.
\]
This equivalence holds
on the unrestricted outputs. To lift a subobject
of $O_a/O_d$ take the full preimage by adding $O_d$
to its output at precision $e$, restricting the output
to $O_a$ by an equation if necessary.

The preimage
preserves sums and intersections and adds $r(e-d)$
to dimensions in $r$ coordinates. Both assertions follow
from the kernel calculation and modularity. All these
identifications compose and extend by isometry in the
dimension metric. Translating the tags identifies the
whole construction on $[a,e]$ with that on $[a+t,e+t]$,
sending $U_x(h)$ to $U_x(h-t)$. Write this operation
as $p^t$.
\subsection{Shifts and multiplication}
\sectionopening{In this subsection, we use \eqref{prectower} to compare integral shifts with multiplication by powers of $p$ and extend the scalar action to $\Z_p$.}

In one finite presentation use variables $u_i\in U_{x_i}(h_i)$,
equations $(Au)_k=0$ at precisions $d_k$, and output
$Xu$ at common precision $e$. An output required to lie
in $O_a$ can be given its own variables of that tag and
an equation at $e$. Finite intersections, sums and images
have this form by the operations on systems. When $t\ge0$
translation by $t$ decreases each variable tag and raises
each precision. After projection back to $e$ the translated
image is contained in the old image.

In lattice notation
\[
                 p^t S\le S,\qquad t\ge0 .
\]
Here $S$ denotes the full lift with floor $O_e^r$, so
the translated floor is also smaller. This property holds
for limits by closedness of the order.

For integer multiplication by $p$ the prime comparison
applies to every variable column in \eqref{precision},
since the appended identities can be kept. In particular
$pU_x(h)$ and $U_x(h-1)$ have identical images at each
precision. To see inclusion as well as equality of size,
test the two columns together.

Replacing the first by
the second leaves duplicate columns of the same tag.
For a finite list of variables the possible tuples of
their multiples at any common precision are therefore
exactly the tuples of the lowered variables. Also
\[
                  pu\in K_{d+1}\ \Longleftrightarrow\
                  u\in K_d
\]
on any finite image $X$ of the variables.
To see the forward factorization, first read $X+O_d^r$
at depth $d+1$. Multiplication by the integer $p$ is
defined there by the integral coordinate map $pI_r$.
By Lemma~\ref{standardprecision} the kernel of reduction
to $d$ on this domain is the image of $O_d^r$. Its
multiple is the image of $O_{d+1}^r$, hence zero.
Consequently multiplication on the depth-$(d+1)$ image
of $X$ factors through its depth-$d$ image and maps
the latter onto the depth-$(d+1)$ image of $pX$.

Indeed for $X$ presented as the unrestricted image of
the list $l=(x,h)$ under $V$, with $d$ repeated at each output,
\[
 R(d+1,l,pV)=R(d+1,(x,h-1),V)=R(d,l,V).
\]
The first equality compensates multiplication by $p$ in
the variable columns alone. The second translates both
the variables and the appended identities. Hence the
induced surjection from the image of $X$ at $d$ onto
that of $pX$ at $d+1$ has kernel of length zero.
This is an isomorphism in the finite interval and
restricts to every constrained subobject.

For clarity let $H$ dominate the precisions $d_k$ of all
equations and the precision $e$ of the output. Write
$C_H(l)$ for the product of the variable images at $H$
and $l^-=(x_i,h_i-1)_i$. Multiplication induces
\[
 C_H(l)\xrightarrow{\ \sim\ }C_{H+1}(l^-).
\]
Indeed the comparison of the two columns gives surjectivity
on each factor, and the preceding rank identity applied to
the identity matrix gives injectivity. For each equation
$A_k$ the square
\[
 \begin{array}{ccc}
 C_H(l)&\xrightarrow{A_k}&
           (A_k U+K_{d_k})/K_{d_k}\\
 \downarrow p&&\downarrow p\\
 C_{H+1}(l^-)&\xrightarrow{A_k}&
           (pA_k U+K_{d_k+1})/K_{d_k+1}
 \end{array}
 \qquad U=\prod_i U_{x_i}(h_i)
\]
commutes by integrality. The right vertical map is
injective by the same rank identity for $V=A_k$.
Thus the left map carries the intersection of all
the kernels onto the corresponding intersection below.
Applying the output matrix at $e,e+1$ and using
$pO_e=O_{e+1}$ gives equality with translation by one
on the constrained image with its floor.

An integer prime to $p$ acts invertibly on
$O_a/O_e$ by B\'ezout with $p^k$, $k\ge e-a$ integral.
Thus integral matrices over $\Z_{(p)}$ act at finite
precision, and the action extends to $\Z_p$ by reduction
modulo $p^k$.

\subsection{The finite-volume component}
\sectionopening{In this subsection, we complete the bounded lattices in the volume metric and recover the prime functional by \eqref{localvol}~(\S\ref{volchain}).}

Take all lattices between $O_e^r$ and $O_a^r$ for some
$a\le e$, using full lifts as above. Put
\[
 \nu(S)=\dim(S/O_e^r)-re,\quad
 [S:T]=\nu(S+T)-\nu(T),\quad
 d_1(S,T)=[S:T]+[T:S].
\]
By \eqref{prectower} these definitions are independent
of the interval and $\nu(p^tS)=\nu(S)-rt$. Complete
in $d_1$. Sum, intersection and shifts extend by the
dimension inequalities. The directed triangle inequality,
strict order, modularity, the volume formula and
$d_1(S,p^tS)=r|t|$ persist. For maps between different
arities use images with a fixed output floor. Namely
$X\mapsto VX+O_e^s$ for integral $V$ with $s$ output coordinates is
nonexpanding by the image inequality at a common precision
on bounded lattices, hence extends to the completion.
In particular direct sums and unimodular transformations
are defined there.

For an integral matrix $T$ from $k$ to $r$ coordinates put
\[
 \Phi_T(A,B)=TA+B,\qquad
 \Psi_T(A,B)=A\cap T^{-1}B .
\]
On bounded lattices choose a common interval between
$O_e$ and $O_a$ in each coordinate. Both expressions
belong to the corresponding interval by integrality.
For $F=\Phi_T,\Psi_T$ we have
\[
 [F(A,B):F(A',B')]\le [A:A']+[B:B'] .
\]
Indeed, modulo $O_e$ the first expression is the image
of $A\oplus B$ under $(T,I_r)$. The second is the first
projection of the intersection of $A\oplus B$ with
the graph of $T$ in this same interval. Apply the
intersection and image inequalities. If $TS=I_r$ with
$S$ integral, then $TA$ contains $O_e^r$ and $S^{-1}A$
is contained in $O_a^r$. The same argument gives
\[
 [TA:TA']\le[A:A'],\qquad
 [S^{-1}A:S^{-1}A']\le[A:A'] .
\]
For the latter inequality restrict the graph of $S$
to the common interval. These operations therefore
extend to the completion and commute with simultaneous
translation, by the identities on bounded intervals.
In particular, if $B$ has finite volume then
\[
 \Phi_T(A,B+O_e^r)\longrightarrow\Phi_T(A,B)
\]
since $B+O_e^r\to B$, first on bounded lattices and then
by approximation. Throughout a finite diagram the error
at each operation is bounded by the sum of the errors
at its arguments.

Let $X_l$ be the image of the single variable $l=(x,h)$.
For each fixed $e$ take $X_l$ modulo $O_e$, first
intersecting its image there with $O_a/O_e$, $a\le e$.
The loss is
\[
 R(a,l,1)\le\mathbb E(G_x+h+a)_+\longrightarrow0
                  \quad(a\to-\infty),
\]
by the global bound and the marginal law. Thus its full
lift $X_l+O_e$ is defined in the completion. By the
kernel formula these lifts are nested in $e$, and
\begin{align*}
 \nu(X_l+O_e)&=J_p((1,1),(x,0),(h,-e)),\\
 h&\le \nu(X_l+O_e)
      \le h+\mathbb E(-e-h-G_x)_+ .
\end{align*}
Consequently they converge in $d_1$ as $e\to\infty$ to
a lattice of volume $h$, denoted $p^{-h}N_p(x)$.
For $x=0$ this is $O_{-h}$.

To check the translation in this notation, let $B_{a,e}(x,h)$
be the full lift after intersecting with $O_a/O_e$, and
$B_e(x,h)$ its limit as $a\to-\infty$. Translation of the
finite presentations gives
\[
 p^t B_{a,e}(x,h)=B_{a+t,e+t}(x,h-t).
\]
Shifts are isometries. Pass first to the limit in $a$ and
then in $e$, taking $t=h$ to identify the result with
$N_p(x)=\lim_e B_e(x,0)$. More precisely,
\[
 \begin{aligned}
 d_1(B_{a,e}(x,h),p^{-h}N_p(x))
 &\le d_1(B_{a,e}(x,h),B_e(x,h))\\
 &\quad+d_1(B_e(x,h),p^{-h}N_p(x))\\
 &\le\mathbb E(G_x+h+a)_++\mathbb E(-e-h-G_x)_+ .
 \end{aligned}
\]
The first difference is the loss on intersecting with
$O_a/O_e$, the second the excess of the volume above $h$.
These bounds are independent of $p$. On a finite list
sum them before applying the integral matrix with fixed
output floor.

For an admissible matrix $V$ the image of the product
of these lattices, with output floor $O_e^r$, has volume
\[
 J_p([V,I_r],(x,0),(h,-e)).
\]
Indeed projection at precision $e$ is unchanged on
further increasing the precision of each input, and
upper truncation errors are bounded by the sum of the
individual losses. To remove the output floor, retain
the designated basis variables. The increment from adjoining
$O_e^r$ to the image at any deeper precision is at most
\[
 \sum_{i\ {\rm designated}}
             \mathbb E(-e-h_i-G_{x_i})_+ .
\]

This follows by comparison with just the basis columns
and the one-variable formula. To compare with the original
value without any floor, use the same submodularity on
admissible tests. Explicitly for a common basis list $D$
and two extra lists $A,B$,
\[
 J_p([D,A,B])+J_p(D)
       \le J_p([D,A])+J_p([D,B]).
\]
In the direct sum on the right add the second output coordinate block
to the first, then subtract the first copy of each basis
column from its second copy.

In a single comparison, reordering columns at the end,
\[
 \begin{pmatrix}D&A&0&0\\0&0&D&B\end{pmatrix}
 \longmapsto
 \begin{pmatrix}D&A&B&0\\0&0&B&D\end{pmatrix}.
\]
Here $D$ consists of one standard basis column per
coordinate. Both endpoints contain all $2r$ standard
columns, furnished by the first and last copies of $D$
in the transformed matrix. Apply the two shears together in \eqref{finitecolumnmap} and \eqref{primecontext}.
The reverse comparison is allowed since the
copies of $D$ have identical partition filtrations and
shifts. Permute the output blocks and put the last
column block first. The resulting matrix is
\[
 \begin{pmatrix}D&0&0&B\\0&D&A&B\end{pmatrix},
\]
with admissible diagonal blocks $D$ and $[D,A,B]$.
The triangular inequality gives the asserted bound.

Write $B_e$ for the identity columns at shifts $-e$.
By the preceding inequality and block additivity on
$[D,B_e]$,
\[
 \begin{aligned}
 0&\le J_p([D,A,B_e])-J_p([D,A])\\
 &\le J_p([D,B_e])-J_p(D)
 \le \sum_{i\in D}\mathbb E(-e-h_i-G_{x_i})_+ .
 \end{aligned}
\]
For $f\ge e$ deletion of columns and the order on tags
place $J_p([D,A,B_f])$ between the two values on the
first line. The two images with floors are nested, so
their distance equals the difference of those volumes.
Put $V=[D,A]$ and write $Y_e$ for the image with floor $O_e^r$.
For $f\ge e$ we have
\[
 d_1(Y_e,Y_f)=\nu(Y_e)-\nu(Y_f)
 \le\sum_{i\in D}\mathbb E(-e-h_i-G_{x_i})_+
 \longrightarrow0
\]
uniformly in $p$, since the finitely many $G_{x_i}$ are integrable.
Thus the following sum is defined by completion, and continuity
of volume gives
\[
 \sum_i v_i p^{-h_i}N_p(x_i):=\lim_{e\to\infty}Y_e,\qquad
 \nu\left(\sum_i v_i p^{-h_i}N_p(x_i)\right)
 =\lim_{e\to\infty}\nu(Y_e)=J_p(V,x,h).
\]
The limit is independent of the designated basis, since $Y_e$
uses all columns of $V$.

\subsection{Closed integral subobjects and saturation}\label{satproof}
\sectionopening{In this subsection, we use the length increments in \eqref{incsat} to compute the rank of a closed integral subobject and construct its least pure upper bound.}

Write $\Lambda=O_0^r$. An integral subobject is a
compatible family $A_m\le\Lambda/p^m\Lambda$ for $m>0$,
where projection of $A_n$ to precision $m\le n$ equals
$A_m$.

Write $\ell_m(A)=\dim A_m$, $\ell_0=0$.
It suffices to give the family at cofinal precisions.
Integral lattices in the completion give such families
by adding the floor. They are determined by them since
$S+p^m\Lambda\to S$ in $d_1$, first for bounded lattices
and then by approximation. A closed integral subobject
can be tested for inclusion in a general lattice $S$
by using $S\cap\Lambda$. In particular zero loss at every
precision implies inclusion. For $S$ of finite volume
its truncations $(S\cap p^{-m}\Lambda)+p^m\Lambda$
converge by the same approximation.

Sums and integral images commute with projection. For
an intersection take the intersection at precision $n$,
project to $m$, and take the decreasing limit as $n$
increases. The result is compatible since projections
are nonexpanding. It is the greatest lower bound because
every common lower bound passes each of the tests.
More generally any decreasing family of compatible
subobjects has as infimum its componentwise limit, since
projection commutes with such limits.

Increasing joins
are treated in the same way. In particular images of
decreasing families converge at each fixed precision.
These facts justify solving finitely many equations
on integral variables at all precisions by imposing them
first at $n$ and taking the decreasing limit of possible
outputs at $m$. Intersecting with a fixed precision
condition commutes with this limit by continuity in the
finite interval.

For integral lattices $S,T$ of finite volume the closed
intersection agrees with the lattice intersection. Indeed
put $S[n]=S+p^n\Lambda$, $T[n]=T+p^n\Lambda$. At fixed
$m\le n$ the full lift of the projection of $S_n\cap T_n$
to $m$ is
\[
 (S[n]\cap T[n])+p^m\Lambda
      \longrightarrow (S\cap T)+p^m\Lambda .
\]
The distance to the limit is at most
$[p^n\Lambda:S]+[p^n\Lambda:T]$. In particular the
intersection with a standard bound has the same meaning
in either construction.

The lattice of closed integral objects is modular.
Indeed, for $X\le Z$ the finite interval at depth $n$
gives
\[
 (X_n+Y_n)\cap Z_n=X_n+(Y_n\cap Z_n).
\]
Project the entire equality to depth $m\le n$.
The right member becomes
$X_m+\pi_{nm}(Y_n\cap Z_n)$. Letting $n\to\infty$
at fixed $m$ yields
\[
 ((X+Y)\cap Z)_m=X_m+(Y\cap Z)_m
\]
by the definition of intersection and continuity of
addition at $m$. The assertion follows by separation
at every depth. In particular this argument does not
require $(Y\cap Z)_m=Y_m\cap Z_m$.

For $s\ge0$ put $A^{(s)}=p^{-s}(A\cap p^s\Lambda)$.
This family increases since $p^t A\le A$ for $t\ge0$,
by the translated presentation rule at finite precision.
For $n\ge s+m$ let $\pi_{n,u}$ denote reduction to depth
$u\le n$. The condition of belonging to $p^s\Lambda$
is already imposed at depth $s$. Hence
\[
 \pi_{n,s+m}(A_n\cap\ker\pi_{n,s})
   =A_{s+m}\cap\ker\pi_{s+m,s}.
\]
Indeed the second kernel pulls back to the first and
$\pi_{n,s+m}A_n=A_{s+m}$. Thus the decreasing limit for
this intersection is constant at depth $s+m$.
Translating the kernel interval back by $s$ gives
the following identity.
\begin{equation}\label{incsat}
       \ell_m(A^{(s)})=\ell_{s+m}(A)-\ell_s(A).
\end{equation}
Thus $\ell_s$ is convex with slopes in $[0,r]$.
Set $g_s(m)=\ell_{s+m}(A)-\ell_s(A)$. The functions
$g_s(m)$ increase with $s$ and are bounded by $rm$.
As $g_s(m+n)=g_s(m)+g_{s+m}(n)$, their limit $g$ is
additive and increasing, so $g(m)=mg(1)$. Also
$\ell_N(A)/N=N^{-1}\sum_{j=0}^{N-1}g_j(1)\to g(1)$.
Monotonicity between consecutive integers gives the
same limit for real depths.
Setting $\widehat A=\bigvee_{s\ge0}A^{(s)}$ and using
continuity of length from below at each depth, we get
\[
 \ell_m(\widehat A)=m\,r(A),\qquad
 r(A)=\lim_{s\to\infty}\ell_s(A)/s .
\]

This proves \eqref{satlimit}. If $\ell_m(A)=m r(A)$
for all $m$, then $A=\widehat A$ by strictness at every
precision. In this case $A^{(s)}=A$, or
$A\cap p^s\Lambda=p^sA$. Conversely this condition gives
linearity by \eqref{incsat}. These are precisely the pure
subobjects. The saturation is the smallest pure upper
bound, and $[A:p^m A]=m r(A)$ for pure $A$, computed
inside its own finite quotients.

\subsection{Closed objects and lattices of finite volume}
\sectionopening{In this subsection, we extend the construction of Section~\ref{satproof} to translated lattices and prove the addition rule of Lemma~\ref{mixedadd}.}

For fixed arity abbreviate $O_a^r$ by $L_a$. A closed
object in $L_a$ is defined by translation of the integral
construction above. For $e\ge a$ write $A[e]$ for its
full lift from $L_a/L_e$ to $L_a$, so
$A[f]+L_e=A[e]$ for $f\ge e$.

These objects may also
be viewed in a larger box $L_c$, $c\le a$, by the
interval identifications of \eqref{prectower}.
A general closed upper bound $H$ can be specified by
closed objects $H_a$ in $L_a$ with
$H_c\cap L_a=H_a$ for $c\le a$. Containment is tested
in each box. For a finite-volume lattice $B$ use
$H_a=B\cap L_a$. These tests separate such lattices
since $B\cap L_a\to B$ as $a\to-\infty$, by approximation
by bounded lattices.

\Needspace{9\baselineskip}

\begin{lemma}[Addition of a closed subobject to a lattice]\label{mixedadd}
For $A$ closed in $L_a$ and $B$ a finite-volume lattice,
there is a least finite-volume lattice $B+A$ containing
both. It satisfies
\begin{align*}
 B+A&=\lim_{e\to\infty}(B+A[e]),\\
 \nu(B+A)-\nu(B)
 &=\sup_{e\ge a}
 \left[\frac{A[e]}{L_e}:
       \frac{(B\cap L_a)+L_e}{L_e}\right].
\end{align*}
The brackets on the right are directed losses in the
finite interval. In particular $A\le B$ exactly when
$A[e]\le B+L_e$ for all $e\ge a$.

For fixed $A$ this
condition is closed in $B$.
\end{lemma}
\begin{proof}
Put $C_e=B+A[e]$. These lattices decrease, and
$C_f+L_e=C_e$ for $f\ge e$. In particular
\[
 0\le\nu(C_e)-\nu(C_f)=[L_e:C_f]
          \le[L_e:B]=\nu(B+L_e)-\nu(B)\longrightarrow0.
\]
Their limit $C$ contains $B$ and satisfies $C+L_e=C_e$.
In the finite-volume lattice calculus modularity gives
\[
             (B+L_e)\cap L_a=(B\cap L_a)+L_e .
\]

Thus $A[e]\le B+L_e$ for every $e$ is exactly containment
in the compatible family for $B$. Apply this first to $C$,
then to any other upper bound $D$, for which
$C_e\le D+L_e\to D$. This proves minimality and the
closedness assertion follows at each fixed $e$.

The displayed loss of the two images is
$[A[e]:B+L_e]$, by the same modular identity and
$A[e]\le L_a$. This equals $\nu(C_e)-\nu(B+L_e)$.
It increases under refinement since projection contracts
directed loss. Taking the limit proves the formula.
For a closed upper bound in a box one likewise tests
containment at every precision. In particular the
condition $B\cap L_a\le H_a$ is closed in $B$ since
one tests $(B\cap L_a)+L_e\le H_a[e]$ for each $e$.
\end{proof}

\subsection{Rank exactness}
\sectionopening{In this subsection, we use the length formula \eqref{incsat} to prove additivity of rank for the kernel and image of an integral matrix.}

For an integral matrix $V$, put $B=VA$ and
$D=A\cap\ker V$. At precision $s$ the kernel of the
map $A_s\to B_s$ contains $D_s$. Fix $n\ge s$ and put
\[
 R_n=\ker(V|_{A_n}),\qquad E_n=A_n\cap\ker\pi_{n,s}.
\]
The condition defining $E_n$ is imposed at $s$, so
$E_n=(A\cap p^s\Lambda)_n$. Rank subtraction for the
projection and then for $V$ gives
\[
 \begin{aligned}
 \ell_s(A)-\dim\pi_{n,s}R_n
 &=\dim A_n-\dim(E_n+R_n)\\
 &=\ell_n(B)-\dim VE_n\\
 &\le\ell_n(B)-\ell_{n-s}(B).
 \end{aligned}
\]
Indeed $VE_n$ contains the translate of $B_{n-s}$ since
$p^s A\le A\cap p^s\Lambda$. For fixed $s$ the projected
kernels decrease to $D_s$, and the last difference tends
to $s r(B)$ by \eqref{incsat}. We get
\[
 \ell_s(A)-s r(B)\le \ell_s(D)\le\ell_s(A)-\ell_s(B).
\]
Division by $s$ and passage to infinity prove
$r(D)+r(B)=r(A)$. Applied to the difference map on a
product this gives the dimension identity for sums and
intersections. Intersections of pure objects are pure
by the shift condition. For arbitrary $A,B$ in the
same integral space,
\[
       \widehat{A\cap B}=\widehat A\cap\widehat B .
\]
Indeed at each fixed precision the increasing families
$A^{(s)},B^{(s)}$ approximate their suprema, but an
intersection at fixed precision need not lift. Instead
use the dimension identity.

The saturation of $A+B$
is the least pure upper bound of both saturations, so
$r(A+B)=r(\widehat A+\widehat B)$. The displayed
inclusion from left to right is therefore an equality
of pure objects of equal rank. Likewise
$\widehat{V\widehat A}=\widehat{VA}$ since
$V A^{(s)}\le(VA)^{(s)}$. Clearing a nonzero scalar
does not affect saturated images, by the shift rule and
invertibility of units. Thus the rational calculus used
in \eqref{rowpresentation} has the required exactness.

The metric on pure objects is complete. For pure $P,Q$
the distance at precision $m$ is at most
$m(r(P)+r(Q)-2r(P\cap Q))$. A Cauchy sequence therefore
has a componentwise limit, pure by linearity of lengths.
To see convergence in rank, take a subsequence with
summable successive distances. 
Write $P$ for the componentwise limit and $P_j$ for
the chosen subsequence. Put
$D_j=\bigcap_{i\ge j}P_i$ and
$\epsilon_j=\sum_{i\ge j}\delta(P_i,P_{i+1})$.
For the finite intersections the rank lost on adjoining
$P_{i+1}$ is at most
$r(P_i)-r(P_i\cap P_{i+1})$. They are pure, and their
decreasing limit is pure by linearity of length at
each precision. Thus $r(D_j)\ge r(P_j)-\epsilon_j$.
Since $D_j\le P_j\cap P$ and
$r(P_j)=\ell_1(P_j)\to\ell_1(P)=r(P)$,
\[
 0\le\delta(P_j,P)
 \le |r(P_j)-r(P)|+2\epsilon_j\longrightarrow0.
\]

This proves convergence of the subsequence and
hence of the sequence.
\subsection{Lengths of closed quotients}
\sectionopening{In this subsection, we pass from finite precisions to closed quotients and establish the length identity \eqref{closedexact} even when the total length is infinite.}

\begin{lemma}[Length of a closed quotient]\label{closedlength}
For closed integral objects $B\le A$ put
\[
 [A:B]=\sup_{m>0}\{\ell_m(A)-\ell_m(B)\}.
\]
For arbitrary $D$ write $[D:B]=[D+B:B]$.
If $T$ is an integral coordinate matrix, then
\begin{equation}\label{closedexact}
 [A:B]=[TA:TB]+[A\cap\ker T:B\cap\ker T].
\end{equation}
In particular additivity here is valid with infinite
lengths, before any finiteness estimate for the global
sum.
\end{lemma}
\begin{proof}
The differences in the supremum increase, by the
image inequality for projection.

This gives separation,
the triangle inequality and additivity on nested triples
by the corresponding formulas at precision $m$.
On integral lattices of finite volume the definition
agrees with the volume difference by convergence after
adding the floor. For $D$ arbitrary,
\[
 [D+B:B]=[D:D\cap B].
\]
For the inequality $\le$ use
$(D\cap B)_m\le D_m\cap B_m$. For the reverse, project
the pair $D_n,D_n\cap B_n$ to $m$ and let $n\to\infty$.
The first projection is $D_m$ and the second decreases
to $(D\cap B)_m$. Now take the supremum over $m$.

Put $K=A\cap\ker T$ and $C=B+K$. At precision $n$ set
\[
 K(n)=A_n\cap\ker T_n,\qquad C(n)=B_n+K(n),
\]
where $T_n$ acts on the ambient quotients. Then
\[
 C_n\le C(n),\qquad
 \dim A_n-\dim C(n)=\ell_n(TA)-\ell_n(TB).
\]
The inclusion gives $[A:C]\ge[TA:TB]$. Conversely
for $m\le n$ the projection $\pi_{nm}$ gives
\[
 \ell_m(A)-\dim\pi_{nm}C(n)
         \le\ell_n(TA)-\ell_n(TB).
\]
Since $\pi_{nm}K(n)$ decreases to $K_m$, continuity
of sum in the finite interval gives
$\pi_{nm}C(n)\downarrow C_m$. Take $n\to\infty$
first and then the supremum over $m$. This proves
$[A:C]=[TA:TB]$. Add $[C:B]=[K:K\cap B]$.
\end{proof}

For example, for closed integral $D,B$ and $s\ge0$
we have
\[
 [p^sD:p^sB]=[D:B].
\]
At precision $s+m$ the pair on the left is the
translate of the pair at $m$, and the shorter
precisions give zero. For a pure $D$ the same
calculation gives $[D:p^sD]=s r(D)$. Thus both the
scalar term in \eqref{matrixcut} and passage to the
supremum in \eqref{coldefect} use this one length.

\begin{lemma}[A bound from multiplication by a prime power]\label{torsionbound}
For closed integral objects $A\le B\le P$ and a nonnegative
integer $a$ one has
\[
 [B:A]\le [P:A+p^aP]+[A+p^a B:A].
\]
In particular, if $p^a B\le A$, the length of $B/A$ is at
most the length of the quotient of $P/A$ by its $p^a$ multiples.
\end{lemma}
\begin{proof}
At precision $m$ take $V=P_m/A_m$ and $W=B_m/A_m$.
Multiplication by $p^a$ induces an endomorphism $f$ of $V$.
All lengths at this precision are finite. Consequently
\[
 \begin{aligned}
 \dim W&=\dim(W\cap\ker f)+\dim fW\\
       &\le\dim V-\dim fV+\dim fW\\
       &=\dim P_m-\dim(A_m+p^aP_m)
         +\dim(A_m+p^aB_m)-\dim A_m .
 \end{aligned}
\]
The last two differences are the projected lengths on the
right of the assertion, since projection preserves sums
and multiplication by $p^a$.

Take the supremum over $m$.
This proof does not identify the finite kernel with the
projection of an infinite kernel. On a component over a
prime ideal apply the same calculation after the idempotent
projection and divide by the residue degree, as in
\eqref{fieldweights}.
\end{proof}

For example take $P=\Z_p^2$, $A=p^b\Z_p\oplus0$,
$B=p^{(b-a)_+}\Z_p\oplus0$, with $b\ge1$. Then
\[
     [B:A]=\min(a,b),\qquad [P:A+p^aP]=\min(a,b)+a .
\]
Here $[P:A]=\infty$. The second coordinate contributes $a$
to the bound and zero to the kernel in the full quotient.

\begin{theorem}[Relative lengths under shifts]\label{closedshift}
Let $A\le P$ be closed integral objects. For a real
$t\ge0$ define $C_t$ by translation of the intersection
\[
              p^t C_t=A\cap p^t P .
\]
Then $A\le C_t\le P$ and
\[
 [P:A+p^tP]=t(r(P)-r(A))+[C_t:A],
 \qquad \bigvee_{t\ge0} C_t=P\cap\widehat A .
\]
In particular, for $A\le B\le P$,
\[
 \begin{aligned}
 [B:A]&=[B\cap C_t:A]+[A+p^tB:A],\\
 [B:A]+t(r(P)-r(A))
       &\le[P:A+p^tP]+[A+p^tB:A].
 \end{aligned}
\]
This includes infinite total lengths. No endomorphism
for a nonintegral power of $p$ is required.
\end{theorem}
\begin{proof}
For every closed integral $D$ the shift satisfies
\[
 [D:p^tD]=\lim_{n\to\infty}
     \big(\ell_{n+t}(D)-\ell_n(D)\big)=t r(D)
\]
by \eqref{incsat}.

In particular this uses no purity of
$D$. Translation acts as an order isomorphism onto the
closed objects in the translated box. Since $p^tA\le A$,
the inclusions follow. By modularity of length,
\[
 \begin{aligned}
 [C_t:A]
 &=[A\cap p^tP:p^tA]\\
 &=t r(A)-[A+p^tP:p^tP]
  =[P:A+p^tP]-t(r(P)-r(A)).
 \end{aligned}
\]
Only finite lengths were subtracted. Insert $B\cap C_t$
between $A$ and $B$. Translating the upper quotient and
using $p^t(B\cap C_t)=p^tB\cap A$ proves the second
display of the theorem.

To verify the join, put $S=P\cap\widehat A$.
The $C_t$ increase and are contained in $S$ by
\eqref{incsat} and the definition of saturation.
Replacing $P$ by $S$ leaves $C_t$ unchanged, and
$r(S)=r(A)$. Define
\[
 f(t)=[S:A+p^t S]=[C_t:A].
\]
Since $C_t\le A^{(t)}$ and $p^t A^{(t)}=A\cap p^t\Lambda$,
\[
                0\le f(t)\le t r(A)-\ell_t(A)=o(t)
                \quad(t\to\infty).
\]
Here $[A:A\cap p^t\Lambda]=\ell_t(A)$ by projection
at $t$.

For $m>0$ we have
\[
 f(t+m)-f(t)=[A+p^t S:A+p^{t+m} S]=[S:C_t+p^m S].
\]
Since $p^{t+m}S\le p^tS$, modularity of closed objects gives
\[
 (A+p^{t+m}S)\cap p^tS
  =(A\cap p^tS)+p^{t+m}S
  =p^t(C_t+p^mS).
\]
Apply the length identity $[D+B:B]=[D:D\cap B]$
with $D=p^tS$ and $B=A+p^{t+m}S$, then translate back. Thus the increments decrease in $t$.
The function is concave by midpoint concavity and
local boundedness. For $t>0$ this proves the quantitative
estimate at precision $m$
\[
 [S_m:(C_t)_m]\le [S:C_t+p^m S]
     \le \frac{m}t f(t)
     \le m\left(r(A)-\frac{\ell_t(A)}t\right).
\]
The right side tends to zero. Take the increasing
join at every fixed precision. This proves the assertion
even when $[\widehat A:A]$ is infinite.
\end{proof}

In the preceding example the subtracted rank term
is exactly $a$, giving equality in the improved bound.

In particular, suppose $K\le D\le Z$ are in one finite
precision interval. Use full lifts containing its floor
and interpret $p^m D$ in that interval by adding the floor
after translation. Then
\[
                 [D:K+p^mD]\le [Z:K+p^mZ]\qquad(m\ge0).
\]
Indeed all three lifts have full rank and the two
lengths equal the lengths over $K$ of the corresponding
intersections with $p^{-m}K$. Adding the floor has
no effect in these sums with $K$.

\section{The quadratic inequality in the local space}\label{locquad}
\sectionopening{In this section, we prove the metric assertion needed in
Input~\ref{pairrules} directly from finite flags.}

Write
$X_t=p^{-t}X$ for a moving argument $X$. In this
section retain $O_t=p^tO$ for a fixed precision
bound, so the moving translate of the unit lattice
at parameter $t$ is $O_{-t}$. Use
\begin{equation}\label{energydef}
 D(X,Y)^2=2\int_0^\infty
           \big([X:Y_t]+[Y:X_t]\big)\dd t .
\end{equation}
For $X=N_p(x)$ and $Y=N_p(y)$, the volume representation
proved by removal of the floor in Section~\ref{localmodel} gives
\[
 [X:Y_t]=\nu(X+Y_t)-\nu(Y_t)=J_p(x,y;t)-t.
\]
Adding the reverse identity gives $H_p(x,y;t)$.
By $J_p\le J$ and the centered two-flag law this is at most
\[
 \mathbb E\big((G_x-G_y-t)_++(G_y-G_x-t)_+\big)
 =\mathbb E(|G_x-G_y|-t)_+ .
\]
Its integral over $t\ge0$ equals
$\tfrac12\mathbb E[(G_x-G_y)^2]$ by Tonelli's theorem.

\subsection{A midpoint inequality for finite flags}
\sectionopening{In this subsection, we derive the quadrilateral inequality of Proposition~\ref{finiteflagquad} from a midpoint estimate for three finite flags.}

In any finite dimension interval take increasing flags
$A_i,B_j,C_k$ from bottom to top and real nondecreasing
weights $a_i,b_j,c_k$ on their increments. Write
$d(A,B)^2=\sum_{ij}m_{ij}(a_i-b_j)^2$ for the double
differences of intersection dimensions. Define a flag
$M$ at weight $u$ by
\[
               M_u=\bigvee_{a_i+b_j\le2u}(A_i\cap B_j).
\]
The lower-set calculation following \eqref{indweights}
gives its weight distribution by pushing $m_{ij}$
forward under $(a_i+b_j)/2$.

In particular the second moment of $M$ is
$\sum_{ij}m_{ij}(a_i+b_j)^2/4$. We shall prove
\begin{equation}\label{flagmid}
 d(M,C)^2\le \tfrac12 d(A,C)^2+\tfrac12 d(B,C)^2
                              -\tfrac14 d(A,B)^2.
\end{equation}
Take the three successive differences $\mu_{ijk}$ of
$\dim(A_i\cap B_j\cap C_k)$, with zero boundary values.
This signed array has the three prescribed two-index
marginals. For fixed $k$ apply the lower-set calculation
to $A_i\cap C_k,B_j\cap C_k$ inside $C_k$.

The resulting
sum is contained in $M_u\cap C_k$, so
\[
 \dim(M_u\cap C_k)\ge
              \sum_{a_i+b_j\le2u,\ l\le k}\mu_{ijl}.
\]
Thus the actual joint distribution of $M,C$ and that
induced by the signed array have equal marginals, with
larger lower rectangle masses for the actual pair.
Double summation by parts shows its mixed moment is
at least the signed mixed moment. Indeed the coefficients
of the lower rectangle masses in the difference are the
products of successive nonnegative weight gaps. Subtract
twice this moment from the sum of the second moments
and use
\[
 ((a+b)/2-c)^2=((a-c)^2+(b-c)^2)/2-(a-b)^2/4.
\]
This proves \eqref{flagmid} without a simultaneous splitting
of three flags.

For a fourth flag $D'$ apply \eqref{flagmid} with endpoints
$C,D'$ and third flag $M$. Dropping the nonnegative left
side gives
\[
 d(C,D')^2\le 2d(C,M)^2+2d(D',M)^2 .
\]
Apply \eqref{flagmid} to the two terms on the right with
endpoints $A,B$. We obtain
\[
 d(A,B)^2+d(C,D')^2\le d(A,C)^2+d(B,C)^2+
                             d(A,D')^2+d(B,D')^2.
\]
The argument extends to continuous bounded flags by
rounding weights on meshes. Marginal masses are finite
and the contribution is uniformly continuous on bounded intervals.

\begin{proposition}[The local quadrilateral inequality]\label{finiteflagquad}
Assume the matrix comparisons and normalization of
Proposition~\ref{directcolumns}, with centered
square-integrable global pair laws and the zero
partition filtration. For any $s_1<\cdots<s_n$ and $w_i\ge0$ the
symmetric function
\[
 Q(x,y)=\sum_{i,j=1}^n w_iw_j H_p(x,y;|s_i-s_j|)
\]
satisfies the quadrilateral inequality
\[
 Q(x,y)+Q(z,v)\le Q(x,z)+Q(y,z)+Q(x,v)+Q(y,v).
\]
Consequently the same is true of
$2\int_0^\infty H_p(x,y;t)\dd t$.
Only finite images at a single precision at a time
are needed.

In particular the identification of
multiplication by $p$ and translation is unnecessary.
\end{proposition}
\begin{proof}
For a list of columns all equal to $1$, abbreviate
$J_p$ by $j$, indicating just the tagged variables.
If $B$ is a single column, then
\[
 0\le j(A,B,C)-j(A,B)\le j(B,C)-j(B).
\]
Indeed in the direct sum of $(A,B)$ and $(B,C)$
add the second output to the first and subtract the
first copy of $B$ from the second. Use the triangular
bound with diagonal lists $(A,B,C)$ and $(B)$.
The left inequality is column selection.

Fix $e>0$. Use \eqref{precision} with every coordinate
precision equal to $e$. In the finite construction
of Section~\ref{tagsystems} take just this one output tag
and the variable tags $(x,s_i)$ for the four
arguments. Write $A_i^x$ for the image of that
variable. These images increase with $i$ and
\[
 \dim A_i^x=j((x,s_i),C)+e,\qquad C=(0,-e).
\]
The same formula for a join uses the concatenated
list and a single $C$. Thus for $i\le l$, putting
$A=(x,s_i)$, $B=(y,s_l)$ and $t=s_l-s_i$, we get
\[
 \begin{aligned}
  [A_i^x:A_l^y]&=j(A,B,C)-j(B,C),\\
  0\le J_p(x,y;t)-t-[A_i^x:A_l^y]
   &\le j(B,C)-j(B)\le\mathbb E(-e-s_l-G_y)_+ .
 \end{aligned}
\]
Here $j(A,B)-j(B)=J_p(x,y;t)-t$ by translation
and $j(B)=s_l$. The last bound uses the global
pair with zero. It tends to zero for fixed tags.

Give $A_i^x$ the weight $a_i=\sum_{j<i}w_j$.
Start each flag at zero and append the common top
at weight $a_{n+1}$. Denote these flags by $D_x$.
For a pair of increments with indices $k<m$ one has
\[
 (a_m-a_k)^2
 =\sum_{k\le i<m}w_i^2+
       2\sum_{k\le i<l<m} w_iw_l .
\]
In the two-flag law the mass with $k\le i\le l<m$
is $[A_i^x:A_l^y]$. Hence with
$L_{il}=[A_i^x:A_l^y]+[A_i^y:A_l^x]$,
\[
 d(D_x,D_y)^2=\sum_i w_i^2 L_{ii}
              +2\sum_{i<l}w_iw_l L_{il}
     \ \longrightarrow\ Q(x,y)\qquad(e\to\infty).
\]
This accounts also for the last jump and for tied
weights. Apply the finite quadrilateral inequality
above before taking this limit. The top may depend
on $e$.

Finally take $s_i=iT/n$ and $w_i=\sqrt T/n$.
Each directed excess is nonnegative, nonincreasing
and $1$-Lipschitz in $t\ge0$ by column selection,
tag monotonicity and simultaneous translation.
The limit as $n\to\infty$ is
\[
 \frac1T\int_0^T\int_0^T H_p(x,y;|s-u|)\dd s\dd u
 =2\int_0^T(1-t/T)H_p(x,y;t)\dd t .
\]
Let $T\to\infty$ by monotone convergence. The global
bound $\mathbb E(|G_x-G_y|-t)_+$ has finite integral.
\end{proof}

In particular the argument of
Proposition~\ref{allprimecube} applies directly to
the matrix values once the product distance law,
common-factor rule and one-output entropy estimate
hold. The only other uses of local volumes there
are nonnegativity and continuity of the directed
excesses, both just proved. Thus two-column equality
can precede the construction of the completed local
spaces, even for pairs whose joint normality is unknown.

\proofstep{A finite test for the loss at a prescribed shift}
We give a direct proof of the equality needed below.
Use the finite matrix rules of Proposition~\ref{finiteflagquad},
the product distance and common-factor rules on disjoint
copies, and centered Gaussian marginals. For $k$ disjoint
copies let $x_s$ choose $x$ or $y$ in each copy according
to $s\in\{0,1\}^k$. Write $\bar s$ for the complement and
$s^{(i)}$ for the result of changing bit $i$. The marginal
law at each vertex is the convolution of the chosen
marginals by the independent product formula, and squared
distances between vertices add over the factors.
For the coefficient vector $(1,1)$ use only
\[
                0\le J-J_p\le\log 2/\log p\le1
\]
from \eqref{entropyheight}. In particular we need no
supporting slope for this step. Put
$M=\max(\|X\|_2,\|Y\|_2)$, $d^2=\mathbb E(X-Y)^2$,
$H(t)=\mathbb E(|X-Y|-t)_+$ and
$L_p(t)=H(t)-H_p(x,y;t)$ for $t\ge0$.
For any integer $n\ge2$ take
\[
   k=n^8,\qquad e=n^8,\qquad h=1/n,\qquad r=n^7,\qquad T=rh .
\]
We shall prove, with $k$ copies and precision $e$,
\begin{equation}\label{discretetwocol}
 0\le L_p(jh)\le
 \frac{1/4+20M^3+2+M^2/2}{n}
 \qquad(0\le 2j\le r,\ j\in\Z).
\end{equation}

For a function $f$ on the nonnegative shifts write
\[
 \mathcal T f=h f(0)+2h\sum_{i=1}^{r-1}(1-i/r) f(ih).
\]
The coefficients sum to $T$. For $z\ge0$,
\begin{equation}\label{discretetent}
 z^2-z^3/T\le\mathcal T((z-\cdot)_+)\le z^2+h^2/4 .
\end{equation}
Indeed the sum without the factors $1-i/r$ and
extended to all $i\ge1$ equals $z^2+a(h-a)$, where
$a=z-h\lfloor z/h\rfloor$. For $z\le T$ the nonzero
terms have factors at least $1-z/T$, and for $z>T$
the lower bound is nonpositive.

For two cube vertices $u,v$ write $Q_p(u,v)=
\mathcal T H_p(u,v;\cdot)$. In the finite construction
above take $s_i=ih$, $0\le i<r$, and
$w_i=\sqrt{h/r}$. Let $Q_{p,e}$ be the squared distance
of the resulting flags at precision $e$. Every marginal
$G$ on the cube has second moment at most $kM^2$.
Since $s_i\ge0$ and
$\mathbb E(-e-G)_+\le\mathbb E G^2/(4e)$, the
two directed comparisons above give
\[
       0\le Q_p(u,v)-Q_{p,e}(u,v)\le TkM^2/(2e).
\]
This estimate uses the same floor for all vertices.

Every edge has $Q_{p,e}\le Q_p(x,y)$ by the common-factor
rule. For $2j\le r$ the coefficient of $f(jh)$
in $\mathcal T f$ is at least $h$, also at $j=0$.
Hence by \eqref{discretetent} each edge has
\[
 Q_{p,e}\le d^2+h^2/4-hL_p(jh).
\]
On a complementary pair the weight difference $D_s$
has second moment $kd^2$ and fourth moment at most
$48 k^2 M^4$. Indeed the two marginals are centered normal
of variance at most $kM^2$, so each fourth moment is at
most $3k^2M^4$. Use $|a-b|^4\le8(|a|^4+|b|^4)$.
Thus
$\mathbb E|D_s|^3\le 20k^{3/2}M^3$. Each directional
loss is at most one, so every such pair has
\[
 Q_{p,e}\ge kd^2-20k^{3/2}M^3/T-2T-TkM^2/(2e).
\]
For the squared flag distances at this fixed precision,
\[
 \sum_s Q_{p,e}(x_s,x_{\bar s})
 \le \sum_s\sum_{i=1}^k Q_{p,e}(x_s,x_{s^{(i)}}).
\]
For $k=1$ this is equality. In dimension $k$ take
the two extensions of a complementary pair of words
of length $k-1$. The quadrilateral inequality bounds
the sum for the two long diagonals by the two diagonals
in the parallel faces and the two last-coordinate edges.
Sum over ordered complementary pairs and apply induction
in each face. The last lower bound is therefore at most $k$ times
the edge bound. Cancel $kd^2$ and divide by $kh$ to get
\[
 L_p(jh)\le h/4+\frac{20\sqrt{k}M^3}{Th}
                 +\frac{2T}{kh}+\frac{TM^2}{2eh}.
\]
This is \eqref{discretetwocol}.

For $0\le t\le T/2$ round down to $jh$.
The loss increases by at most $2h$ since $H$ decreases
and $H_p$ is $2$-Lipschitz. For $t>T/2$ use
$H(t)\le d^2/(4t)\le2M^2/T$. This proves convergence
to zero uniformly in the shifts and primes for the given
pair as the supply of copies increases. Each of the
two directional losses is nonnegative. Translation of
the shifts therefore gives $J_p=J$ also at negative
shifts. In particular this proves the two-column equality
against zero before any saturation or completion.

\begin{theorem}[Graph ranks at finite precision]\label{finiteraygraph}
Assume the finite precision rules through
\eqref{prectower}, the global rank integral with the
common-chain laws, $J_p\le J$ and two-column equality
against zero. The pure step images and the graph
comparison can be obtained entirely in the finite
intervals. More precisely, let $m>0$, $0\le H_a\le m$
for $1\le a\le r$, and let $V$ be an integral $r$ by
$k$ matrix. Put
\[
 D_i=G_i-b_i,\quad G_i=\|x_i\|Z,\qquad
 U=\prod_i F_{x_i}(b_i),\qquad I(t)=\{a:H_a>-t\}.
\]

Here $G_i=\|x_i\|Z$, with $Z$ standard normal, specifies
only the marginal in the $i$th summand. The image ranks
in the graph calculation are those of the original steps
on their common rational system.

For a constant marginal move a cut at zero to $-1$.
For $c=0,m$ use the graph test $W_c$ of
Proposition~\ref{graphatdepth} with input shifts
$-\xi b_i-c$, graph shifts zero and output identity
shifts $-H_a$, where $\xi>0$. Define
\[
 \epsilon_c=\sum_i\int_{-m}^0
 \left|\Pr(\xi D_i\ge t+c)-\Pr(D_i\ge0)\right|\dd t.
\]
There are compatible step images $P_{i,m}$ of dimension
$m\Pr(D_i\ge0)$ in $O_0/O_m$. Write $P_m=\prod_i P_{i,m}$
and $\ell_H(VP_m)$ for the dimension of the output
reduced to the indicated precisions.

Then
\[
 \begin{aligned}
 B_p(H)&=\int_{-m}^0 r(\operatorname{pr}_{I(t)}VU)\dd t
                      -\ell_H(VP_m),\\
 |J(W_c)-J_p(W_c)-B_p(H)|&\le\epsilon_c .
 \end{aligned}
\]
In particular $B_p(H)\ge0$. If $\xi|b_i|\ge m$ on
the constant marginals, then
\[
 \epsilon_c\le\frac{m^2}{2\xi\sqrt{2\pi}}
                      \sum_{i:\|x_i\|>0}\|x_i\|^{-1}.
\]
\end{theorem}
\begin{proof}
Work first with one input at precision $m$, omitting
$i$. Put $E=O_0/O_m$ and let $A_{\xi,c}$ be the image
of the variable $(\xi x,-\xi b-c)$ at this precision.

Write $P_{\xi,c}=E\cap A_{\xi,c}$. By two-column
equality and deletion of the dominated floor,
\[
 \begin{aligned}
 \dim A_{\xi,c}&=\mathbb E(\xi D-c+m)_+,\\
 \dim(E+A_{\xi,c})&=m+\mathbb E(\xi D-c)_+,\\
 \dim P_{\xi,c}&=\int_{-m}^0\Pr(\xi D\ge t+c)\dd t .
 \end{aligned}
\]
On the ray all global steps are cuts of the same flag.
Thus for any two such variables of weights $a,b'$
on that flag the dimension of the sum of their
images at $m$ is at most
$\mathbb E\max(0,m+a,m+b')$. This uses only the global
upper bound on the three columns, including the floor.

For $\eta\ge\xi$ this bound gives
$A_{\xi,m}\le A_{\eta,m}$, since
$(\xi D)_+\le(\eta D)_+$. For the other direction
write $X=A_{\xi,0},Y=A_{\eta,0}$. We have
\[
 \begin{aligned}
 [E:Y]&=\mathbb E\min(m,(-\eta D)_+),\\
 [X:Y]&\le\mathbb E\big((\xi D+m)_+-(\eta D+m)_+\big)_+
                 =[E:Y]-[E:X].
 \end{aligned}
\]
Hence equality holds in the directed triangle
inequality. Indeed
\[
 [E:Y]\le [E:E\cap X\cap Y]\le [E:X]+[X:Y],
\]
so $E\cap Y\le E\cap X$.

We have proved
\[
 P_{\xi,m}\le P_{\eta,m}\le P_{\eta,0}\le P_{\xi,0}.
\]
Both outside dimensions tend to $m\Pr(D\ge0)$ since
$\Pr(D=0)=0$. Take their common limit in the dimension
metric. For $d\le m$ the projection of $P_{\xi,0}$
to precision $d$ is exactly the corresponding upper
image there. On $E+A_{\xi,0}$ the kernel is
$O_d/O_m\le E$ by \eqref{prectower}, so the assertion
follows by modularity. This proves compatibility by
passing to the limit.

One can check purity before passing to the completed model.
Denote the upper limit at depth $m$ by $P_m$ and put
$u=\Pr(D\ge0)$. For $s\ge0$ identify $O_s/O_{s+m}$
with $O_0/O_m$ by increasing every variable shift by $s$
and decreasing every precision by $s$. This is an isometry
by \eqref{precision} and \eqref{presdimension}.
Under this identification the intersection of the upper
approximation at depth $s+m$ with $O_s/O_{s+m}$ becomes
\[
 (O_0/O_m)\cap\operatorname{im}_m(\xi x,-\xi b+s).
\]
It contains the upper approximation at $m$ by monotonicity
of the shift. Passing to the limit gives an object containing
$P_m$ of dimension $(s+m)u-su=mu$, by compatibility at
depth $s$. Thus it equals $P_m$.

For products of these families let $B_m=VP_m$, with the
product understood in the notation $P_m$. Write $H_s(m)$
for the image of $B_{s+m}\cap(O_s^r/O_{s+m}^r)$ under the
same translation. Then
\[
 \begin{gathered} B_m\le H_s(m),\qquad H_s(m)\le H_{s+t}(m)\quad(t\ge0),
 \\ \dim H_s(m)=\dim B_{s+m}-\dim B_s .\end{gathered}
\]
Indeed the first inclusion follows by applying $V$ to
the translated intersections on the inputs. Apply this
inclusion at depth $s+m$ with translation $t$, intersect
with $O_s^r/O_{s+m}^r$ and translate by $s$ for the second.
The dimension formula is rank subtraction for reduction
to depth $s$. These families are compatible under reduction
since the condition at depth $s$ pulls back from every
greater depth. Their increasing limit has length additive
in $m$ by telescoping and bounded by $rm$, hence linear
with coefficient $\lim_{n\to\infty}\dim B_n/n$ by averaging
the increments of length one. It is pure by the same
inclusion and equality of lengths. Every pure upper bound
contains each translated intersection, so this is the
saturation in the finite quotients.

In the completed model the same
upper images are the projections of
$O\cap p^{\xi b}N_p(\xi x)$, since the added floor
lies in $O$. Thus the family agrees with the one
before \eqref{rayrep}.

Now use the products of the $k$ images, writing
$P_{\xi,c}$ also for their product, and set
$C_c=\sum_i\mathbb E(\xi D_i-c)_+$. At precision $m$
the graph image has dimension $J_p(W_c)+(k+r)m$.
Indeed the appended output floors are redundant.
For an appended input floor use its graph column and
cancel the residual entries with the output identities,
permitted since $H_a\le m$.
Projection to the first $k$ coordinates has image
of dimension $km+C_c$.

The kernel in the last $r$
coordinates is
\[
           VP_{\xi,c}+\prod_a (O_{H_a}/O_m).
\]
The first equations identify the graph variable with
the negative of the input at precision $m$. Any error
at that precision is still zero after applying $V$.
Consequently
\[
 \begin{aligned}
 J_p(W_c)-C_c+\sum_a H_a&=\ell_H(VP_{\xi,c}),\\
 J(W_c)-C_c+\sum_a H_a
  &=\int_{-m}^0 r\left(\operatorname{pr}_{I(t)}V
         \prod_i F_{x_i}(b_i+(t+c)/\xi)\right)\dd t .
 \end{aligned}
\]
For the second identity eliminate the graph on
$(-m,0]$ and discard the output coordinates with available identities.
Above zero the contribution is $C_c$.

For $c=0$ both right sides exceed or equal their
limits. For $c=m$ both are at most their limits.
In each case the absolute errors are at most
$\epsilon_c$, by contraction of directed dimension
loss on the input products. Thus the error of the
difference is at most $\epsilon_c$ as well.
The constant marginals contribute zero once
$\xi|b_i|\ge m$. For a nonconstant marginal
use the density bound $1/(\|x_i\|\sqrt{2\pi})$
and $\int_{-m}^0|t+c|\dd t=m^2/2$.
Finally let $\xi$ tend to infinity in $J_p\le J$.
\end{proof}

For $H_a=m$ and $c=0$, the two identities just proved
give \eqref{graphcancellation} and hence the proof of
\eqref{preindex} directly from \eqref{entropyheight}.
Keep the prime set fixed when using the error estimate.
Its independence of $p$ supplies no summable majorant.

\begin{theorem}[Ordered column losses at finite precision]\label{finiteorder}
Assume the finite precision hypotheses of
Theorem~\ref{finiteraygraph}, \eqref{entropyheight}
and the rank and pure lift rules on words of
Section~\ref{ranklift}. In the notation of
Proposition~\ref{orderedcols} let $n\ge1$, $m>0$,
$H=(n+1)m$, $P_i=S_i^\circ$, $V_i=v_iO$. Work in
$E=\Lambda/p^H\Lambda$ and write bars for images there.
Put
\[
 D=\overline{P_0}+\sum_{i=1}^n\overline{p^{im}P_i},
 \qquad
 L=\overline{P_0}+\sum_{i=1}^n\overline{p^{im}V_i}.
\]

For each prime put
\[
 T_{p,i}(h)=[P_i:P_{i-1}+V_i+p^h\Lambda]_p,\qquad
 T_p(h)=\sum_{i=1}^n T_{p,i}(h)\quad(h>0).
\]
Then
\begin{equation}\label{orderedsqueeze}
 T_p(m)\le [D:L]_p\le
 \sum_{i=1}^n T_{p,i}(H-im)\le T_p(nm).
\end{equation}
Moreover $\sum_p(\log p)[D:L]_p$ is bounded by the
maximum in \eqref{coldefect}. Hence \eqref{coldefect}
holds, and these weighted sums converge to its left
side as $m\to\infty$. This argument needs no volume
formula for lattices without a floor.
\end{theorem}
\begin{proof}
Starting at $L$ adjoin $\overline{p^{im}P_i}$ in
increasing order. Just before step $i$ the sum contains
$\overline{p^{im}(P_{i-1}+V_i)}$ and lies in
$\overline{P_{i-1}+p^{im}V_i+p^{(i+1)m}\Lambda}$.
Here the inverse shift is taken in the finite interval even
for nonintegral $im$. Let $C_{i-1}$ be the sum immediately before adjoining
$\overline{p^{im}P_i}$. Intersect $C_{i-1}$ with
$p^{im}\Lambda/p^H\Lambda$ and transport that subobject
back by the interval isomorphism to
$\Lambda/p^{H-im}\Lambda$. Let $R_i$ be its full inverse
image in $\Lambda$. Then
\[
 P_{i-1}+V_i+p^{H-im}\Lambda\le R_i
 \le P_{i-1}+V_i+p^m\Lambda .
\]
Indeed the full inverse image of $C_{i-1}$ under reduction
modulo $p^H$ contains $p^{im}(P_{i-1}+V_i)+p^H\Lambda$
and is contained in $P_{i-1}+p^{im}V_i+p^{(i+1)m}\Lambda$.
Intersect the latter with $p^{im}\Lambda$ and use modularity
and $P_{i-1}\cap p^{im}\Lambda=p^{im}P_{i-1}$.
Thus, writing $C_i=C_{i-1}+\overline{p^{im}P_i}$, we have
\[
 T_{p,i}(m)\le
 |C_i|-|C_{i-1}|=[P_i:R_i]_p
 \le T_{p,i}(H-im).
\]
The equality follows by taking the kernel $P_i\cap R_i$
on $P_i$. It does not require $R_i\le P_i$.
The final sum is $D$ since $V_i\le P_i$. Summation
and $m\le H-im\le nm$ give \eqref{orderedsqueeze}.

For the entropy comparison take the matrix $V$ of
Proposition~\ref{orderedcols} and append $I_r$ at
shift $-H$ with zero partition filtrations. Use the original shifts
$-\xi b_j$ on the initial steps with partition filtrations $\xi x_j$,
and $-im$ on $v_i$ with zero partition filtration. Denote the values
of the enlarged test by $J',J'_p$. Put
\[
 U(t)=\prod_j F_{x_j}(b_j+t/\xi),\qquad
 C=\sum_j\mathbb E(\xi(G_j-b_j))_+,\qquad
 Z_i=\sum_{a\le i}v_a\mathbf1 .
\]
Splitting the integral below zero gives
\[
 J'+rH-C
 =rm+\sum_{i=0}^{n-1}\int_{-(i+1)m}^{-im}
                    r(U(t)+Z_i)\dd t
 \ \longrightarrow\ rm+m\sum_{i=0}^{n-1} r(S_i)=\dim D .
\]
Indeed $U(t)$ contains the initial steps for $t\le0$
and the rank is full below $-nm$.

For the last equality
start at $\overline{p^{nm}\Lambda}$ and adjoin
$\overline{p^{im}P_i}$ in decreasing order of $i$.
The old terms contain $\overline{p^{(i+1)m}P_i}$ and
lie in $\overline{p^{(i+1)m}\Lambda}$, so purity
gives the increment $m\,r(S_i)$.

Let $A$ be the product of the images of the first
$r$ variables at precision $H$, in the ambient space
containing $E$. In \eqref{precision} the last identity
block already supplies the floor. By the two-column
equality against zero, $\dim(A+E)=rH+C$. Thus
\[
 \begin{aligned}
 J'_p+rH-C
 &=\dim\left(A+\sum_i\overline{p^{im}V_i}\right)-C\\
 &=\dim\left((A\cap E)+\sum_i\overline{p^{im}V_i}\right)
 \ \longrightarrow\ \dim L .
 \end{aligned}
\]
The second line uses modularity.

In fact put
\[
 e_\xi(h)=\int_{-h}^0\big(r(U(t))-r(S_0)\big)\dd t .
\]
On the $i$th interval the excess over $r(S_i)$ is
between zero and $r(U(t))-r(S_0)$ by submodularity.
Locally $\overline{P_0}\le A\cap E$ and the excess of
its upper approximation in dimension is $e_\xi(H)$
by Theorem~\ref{finiteraygraph} with $c=0$. 
Only the upper image ($c=0$) is used here. For a constant
marginal with $b_j=0$ we may keep the original threshold
in the ordered test. Indeed its upper image has dimension
\[
 \int_{-H}^{0}\Pr(0\ge t)\dd t=H
\]
and hence is the entire interval, as is the image of the
pure step. This proves the assertion at the atom without
changing the test. No assertion about the lower image at
that threshold is needed.
Adding the same columns contracts this difference.

Hence
\[
 \begin{aligned}
 0&\le J'+rH-C-\dim D\le e_\xi(nm),\\
 0&\le J'_p+rH-C-\dim L\le e_\xi(H).
 \end{aligned}
\]
Subtracting gives, for every $p$,
\begin{equation}\label{layererror}
       |J'-J'_p-[D:L]_p|\le e_\xi(H)
                    \longrightarrow 0\qquad(\xi\to\infty).
\end{equation}
Here $H$ is fixed and the limit follows from left
continuity. On summing over a finite prime set $P$ the
error is at most $e_\xi(H)\sum_{p\in P}\log p$.

Increase the shift of one column of the final $I_r$
by $0<h<m$. The change is confined to
$-H<t\le-H+h<-nm$, where the other columns already
have full rank. Thus the supporting masses of the
final $I_r$ are zero.
The remaining slopes have the limits computed in
Proposition~\ref{orderedcols}, since the rank is full
below $-nm$ even without the appended identities.
For fixed $m,P$ apply \eqref{entropyheight} and let
$\xi\to\infty$ with the tolerance tending to zero.
Pass to a limit of the allocations on the probability simplices with prescribed supports.

The column upper bounds sum to $r$,
so all are equalities. By \eqref{orderedsqueeze}
and \eqref{layererror} the compact set of allocations
with the prescribed sums contains a $w$ satisfying
\[
             \sum_{p\in P}(\log p)T_p(m)\le E_V(w).
\]
These closed conditions have the finite intersection
property. Take the union of the prime sets and the
largest of the depths. Thus one $w$ works for every
$m,P$. In particular $T_p(m)\le E_V(w)/\log p$.

Now $T_p(m)$ increases to
$\sum_i[P_i:P_{i-1}+V_i]_p$ by the definition of length.
Taking first this limit and then the supremum over
$P$ gives \eqref{coldefect}. Both outside sums in
\eqref{orderedsqueeze}, weighted by $\log p$ and
summed over $p$, increase to this same finite total.
This proves convergence of the middle sum without
any monotonicity assertion for it.
\end{proof}

\begin{theorem}[Kernels at two precisions]\label{intervalkernels}
Use the finite precision and pure lift rules of
Theorem~\ref{finiteorder}. Fix a prime, an integral
$r$ by $k$ matrix $V$ and variable tags $(x_i,h_i)$.
Write
\[
 U(t)=\prod_i F_{x_i}(t-h_i),\qquad
 K(t)=U(t)\cap\ker V,\qquad S(t)=VU(t).
\]
For $s\in\R$ let $A_s$ be the product of the variable
images at precision $s$, $Z_s$ the kernel of $V$ on
$A_s$, and $\Delta_s$ the loss $J-J_p$ for $[V,I_r]$
with identity tags $(0,-s)$.

For $a<b$ let $\pi$ be
projection from precision $b$ to precision $a$ and put
$A_{b,a}=A_b\cap\ker\pi$. Then
\[
 \begin{aligned}
 0\le\Delta_a&\le\Delta_b,\\
 \int_{-b}^{-a}r(S(t))\dd t-\dim VA_{b,a}
   &=\Delta_b-\Delta_a+[Z_a:\pi Z_b]_p,\\
 0\le [Z_a:\pi Z_b]_p&\le\Delta_a .
 \end{aligned}
\]
For admissible $V$ the right side of the second line
is at most the loss of the original test without
the identity block. In particular, at zero loss every
solution at precision $a$ lifts to precision $b$.
\end{theorem}
\begin{proof}
For each of the three decreasing families $T=U,K,S$ form
in the appropriate arity
\[
 B_s(T)=\bigvee_{t>-s}
       \left(p^{-t}T(t)^\circ\bmod p^s\right).
\]

Here a term means translating the projection at depth
$s+t$ into the interval from $-t$ to $s$. For a finite
list $-s=t_0<t_1<\cdots<t_l$ adjoin the terms in
increasing order. At $t_j$ the old sum lies in the
box with lower endpoint $-t_{j-1}$ and contains the
image of $p^{-t_{j-1}}T(t_j)^\circ$. By purity the
increment is $(t_j-t_{j-1})r(T(t_j))$. Hence
\[
 \dim B_s(T)=\int_{-s}^\infty r(T(t))\dd t,\qquad
 \pi B_b(T)=B_a(T).
\]
These joins can be taken as limits of finite sums.

More explicitly, take full lifts with floor $O_s$ in the
output power and use the volume completion defined above. For $R>-s$ first retain $-s<t\le R$.
On adjoining the endpoint $R$, any further increase from
terms with $t>R$ has length at most
\[
 \int_R^\infty r(U(t))\,\dd t
 =\sum_i\mathbb E(G_{x_i}+h_i-R)_+ .
\]
Indeed the finite increments are lower sums for this
integral. On $[-s,R]$ the right endpoint sums converge by
monotonicity. Thus one may exhaust the interval by increasing
finite lists in the volume metric, without a common lower
endpoint for all the summands. Reduction to precision $a<s$
adds $O_a$ to the full lift and is nonexpanding.
A nested sequence approaching the supremum is Cauchy.
Adjoining any one further term therefore gives zero
additional dimension in the limit. The terms with
$t\le-a$ project to zero.

All calculations can thus
be made on finite lists followed by completion in
the dimension metric. For any extra finite list of
variable tags use the same ambient sum of their images
and the indicated boxes before taking limits.

We have $B_s(U)=A_s$. Indeed the pure step on the
$i$th coordinate at $t-h_i$ lies, at depth $s+t$,
in the upper ray image at dilation one by
Theorem~\ref{finiteraygraph}. Translation by $-t$
puts this image inside the variable with tag $(x_i,h_i)$.
At the constant atom the same inclusion follows from
two-column equality with zero. The individual variable
dimension is $\mathbb E(G_i+h_i+s)_+$, which gives
equality on summing. Thus
\[
 B_s(K)\le Z_s,\qquad VA_s\le B_s(S),\qquad
 \dim Z_s-\dim B_s(K)=\dim B_s(S)-\dim VA_s=\Delta_s .
\]
The inclusions use the pure kernel and image rules.
For the last equality apply \eqref{precision} and
split the global integral at $-s$. Projecting the
second inclusion proves monotonicity of the loss.
Projecting the first gives $B_a(K)\le\pi Z_b\le Z_a$.

Finally $\dim A_{b,a}=\dim A_b-\dim A_a$, and the
kernel of $V$ on $A_{b,a}$ has dimension
$\dim Z_b-\dim\pi Z_b$. Subtraction proves the formula.
For admissible $V$ the global value with appended
identities tends to the original global value as
$s\to\infty$, by the negative tails of a basis.
The prime value with appended identities is at least
the original one by column selection. Thus $\Delta_b$
is at most the original loss.
\end{proof}

For example, let $d\ge1$ be an integer. Use
$V=(p^d,1)$ with zero partition filtrations and shifts $0,-2d$.
At $a=d$ and $b=2d$ the second variable has zero image.
The first is the whole unit interval at each depth.
Hence $\Delta_a=\Delta_b=d$. Every input at $a$
solves the equation, whereas at $b$ a solution must
be divisible by $p^d$. Thus $\pi Z_b=0$ and
$[Z_a:\pi Z_b]_p=d$. This accounts for the entire
loss on the interval between the two depths.

\subsection{Long intervals of the shift parameter}
\sectionopening{In this subsection, we average the finite flag inequality over expanding intervals of shifts to obtain the quadratic inequality for the integral in \eqref{energydef}.}

Suppose first that the four lattices lie between
$O_R^r$ and $O_{-R}^r$, $R>0$. In the interval
$[O_T^r,O_{-T}^r]$, $T>4R$, use the flags
\[
          A_X(u)=(X_u\cap O_{-T}^r)+O_T^r ,
                 \qquad -T-R\le u\le T+R.
\]
The height parameter $u$ is the increasing flag weight.
Continuity follows from $d_1(X_u,X_v)=r|u-v|$.
For the pair of flags, the exact formula is
\[
 d(A_X,A_Y)^2=
 2\int_{\R}\int_0^{2R}
 \big([A_X(u):A_Y(u+t)]+[A_Y(u):A_X(u+t)]\big)
                                      \dd t\dd u .
\]
Extend the flags constantly at both ends. For one pair
of weights $a,b$ the first indicator is
$\mathbf1_{\{a\le u,\ b>u+t\}}$. Integration over
$u$ gives $(b-a-t)_+$. Both directed terms vanish for
$t\ge2R$ by the lattice bounds. This proves the formula
by the two-flag law, or first on meshes and then by
limits.

For $-T+R\le u\le T-3R$ there is no clipping and the
inner integral with its factor two equals $D(X,Y)^2$
by translation. Outside that interval the remaining
nonzero range has length $O(R)$, and the terms are at
most $2rR$ since common clipping contracts directed
lengths. Consequently
\[
               \lim_{T\to\infty}\frac{d(A_X,A_Y)^2}{2T}
                              =D(X,Y)^2.
\]
The finite flag inequality proves the desired quadrilateral
inequality for bounded lattices. For general lattices of
finite pair energies clip all four at $R$ and let
$R\to\infty$. At each $t\ge0$ the translated clipping
of $Y$ contains the common clipping of $Y_t$, since
both clip endpoints increase upon translation. Thus
each directed term is bounded by the unclipped term,
and it converges by $d_1$ approximation. Dominated
convergence finishes the proof.
\section{From binary boxes to finite uniform spaces}\label{binarylift}
\sectionopening{In this section, we pass from binary boxes to arbitrary
finite uniform spaces by coupling the observations at successive
precisions.
Lemma~\ref{decodinguniform} controls the error in this passage.}

Use countably many independent coordinates of each size $m\ge2$.
For now all partition filtrations are nonnegative. For a coordinate
of size $m$ and an independent binary string $(b_i)$ put
\[
 U_k=\sum_{i=1}^k b_i2^{-i},\qquad X_k=\lfloor m U_k\rfloor .
\]
The law of $X_k$ tends to the uniform law. For $l\ge k$,
$X_l\ne X_k$ requires a partition boundary in the dyadic
interval of length $2^{-k}$ starting at $U_k$. On a finite
box of sizes $m_j$ the union bound gives
\[
 \Pr\big((X_k^{(j)})_j\ne (X_l^{(j)})_j\big)
 \le 2^{-k}\sum_j m_j .
\]
Pull back the positive observations, retaining
equality at nonpositive levels. Denote these binary
partition filtrations by $x_k$.

\subsection{A continuity estimate}
\sectionopening{In this subsection, we use Proposition~\ref{directcolumns} to control the change of a filtration when two readings disagree on a small set.}

Two readings of the same finite list of observations on
a common binary box, agreeing except on probability
$\delta$, give close filtrations. Indeed, for an observation
$X$ and a second reading $X'$ with at most $m$ possible
outputs, for $\delta\le1/2$,
\[
 H(X,X')-H(X)\le
 -\delta\log\delta-(1-\delta)\log(1-\delta)+\delta\log m.
\]
Condition first on the error bit. Replace the observed
partitions of the first partition filtration one by one by their
joint readings, starting at the finest positive level.
After each replacement the old and new chains together
are comparable. Earlier joint readings refine both
partitions and later unchanged readings are coarser.

For an interval of length $a$ the squared distance for
that replacement is exactly
$a^2(H(X,X')-H(X))$, by the difference of the two
inverse entropy functions. Repeat from the other partition filtration.
The triangle inequality gives a bound tending to zero
for fixed lists as $\delta\to0$.

It follows that the global filtrations of $x_k$ are
Cauchy in quadratic distance. Equivalently for the limit
of steps use their rank distance. For two flags in their
pair law and arbitrary $\eta>0$,
\[
 \delta_{\rm rk}(F(t),F'(t))
 \le \Pr(|G-t|\le\eta)+\eta^{-2}\operatorname{dist}(F,F')^2.
\]
This is the union bound for the symmetric difference
of the threshold events. For positive limiting variance
the first term is uniformly small for small $\eta$ and
large $k$, by the Gaussian marginals.

For variance zero
all positive observations are trivial on the original
finite uniform space, hence on the pullbacks. The limit
steps therefore exist at all thresholds in the completed
rank space, form a decreasing filtration and are left
continuous by their marginal ranks.

On a common chain
the joint Gaussian law passes to the limit since each
entropy converges by continuity on the finite simplex.
All finite presentations in steps pass to the limit
by rank continuity. In particular independence on
disjoint supports persists by \eqref{indarray}, and
\eqref{indweights} persists by finite meshes and the
Gaussian tails.

For $J$ one may integrate the step ranks using the
uniform Gaussian tails at the two ends, using the
basis columns at the negative end. At a prime, changing
one argument $x_k$ to $x_l$ changes $J_p$ by at most
\[
 J_p((1,1),(x_k,x_l),(0,0))
 \le J((1,1),(x_k,x_l),(0,0))
 =\tfrac12\mathbb E|G_k-G_l|
 \le\tfrac12\operatorname{dist}(F_k,F_l).
\]
This follows directly from the matrix proof in
Proposition~\ref{directcolumns}, with $c=0$ and
only one partition filtration changed. Thus the prime values
converge as well. The entropy inequalities pass
by compactness of the supporting weights at a fixed test
and finite prime set.

\subsection{Uniform error for the whole matrix}
\sectionopening{In this subsection, we prove \eqref{decodeerror} uniformly in all the column shifts by coupling two binary approximations.}

On a finite box of coordinate sizes $m_j$ put
\[
 D=\prod_j m_j,\qquad
 \delta_k=2^{-k}\sum_j m_j,\qquad
 \epsilon_k=\sqrt{b(\delta_k)+\delta_k\log D}
                    \qquad(\delta_k\le1/2).
\]
\begin{lemma}[Uniformity in the shifts and the prime]\label{decodinguniform}
On the fixed box let $a_i$ bound the total length of the positive
levels of $x_i$ with nontrivial observation. Let $f_k$ be $J$
or $J_p$ on the decoded list at depth $k$.
For every admissible matrix with this list of columns,
\begin{equation}\label{decodeerror}
 \sup_{\beta\in\R^{\#\{i\}}}|f_k(\beta)-f_l(\beta)|
       \le \epsilon_k\sum_i a_i,\qquad l\ge k .
\end{equation}
The same estimate holds with $f_l$ replaced by the limit
and simultaneously for all primes. In particular for a
fixed box the error is $O(\sqrt{k+1}\,2^{-k/2}\sum_i a_i)$.

\end{lemma}
\begin{proof}
The intervals in one column have total length at
most $a_i$, and the common refinement argument gives
distance at most $2a_i\epsilon_k$ by adding the distances
of the replacements in both directions. In a global
rank sum, replacing one step $U$ by $U'$ changes the
rank upwards by at most $r(U')-r(U'\cap U)$.

Integrate
this directed loss over the level, translating by
$\beta_i$. Its integral is $\mathbb E(G'-G)_+$ in
the pair law, equal to $\frac12\mathbb E|G'-G|$ by
centering. The reverse direction gives the same number.
At a prime use Proposition~\ref{directcolumns} at
$c=0$ on the whole matrix. This gives the same
upper bound $a_i\epsilon_k$ per column in either
direction, uniformly in the shifts.
\end{proof}

The supporting weights can now be chosen for the limit
without selecting exceptional shifts. At a fixed $\beta$
choose the weights of \eqref{entropyheight} on the $k$th
list for all primes up to $k$, with error at most $1/k$.
Take one convergent subsequence in the product over $a$
of the probability simplices on $\{i:V_{ai}\ne0\}$. The same subsequence gives the supporting
inequality for every $\beta'$ by Lemma~\ref{decodinguniform}.

For any fixed prime cutoff discard the nonnegative losses
above it before taking the limit. Continuity of the
entropy at zero entries gives the inequality for that
cutoff and the limiting weights. Increase the cutoff by
monotone convergence. This does not multiply the error
in \eqref{decodeerror} by a divergent sum of prime weights.

\subsection{Permutations of a uniform box}
\sectionopening{In this subsection, we match fibres on the binary box and use \eqref{decodeerror} to prove invariance under permutations of a uniform box.}

For a permutation of a finite uniform box, the decoded
law and its permuted law approach the same distribution.
On the binary box match the fibres of the two maps up
to their smaller cardinalities and pair the remaining
words arbitrarily. The resulting permutation realizes a maximal
coupling~\cite[Proposition~4.7]{levin}. Its error is the
total variation distance of the two laws,
which tends to zero. The binary model is invariant under
these permutations by relabeling the original alphabet
in the balanced words. Apply the continuity estimate
to each partition filtration after that relabeling. This proves
invariance simultaneously for all variables in a finite
test. A change between equally large uniform product
alphabets is treated by adjoining unused bits so that
the decoding domains have the same cardinality before
matching. This is sufficient for the finite changes of
coordinates here.

For the comparison with a common independent partition filtration,
decode the two disjoint sets of coordinates on disjoint
strings, using the same depth for every occurrence of a
coordinate. For $t>0$ the pullback of the pair of partitions
at $t$ is the pair of their pullbacks. For $t\le0$ both
sides are equality on the combined binary box.

The binary common-factor identity therefore applies to the entire
test on the first set of strings. By additivity one may also retain
an unchanged direct summand using both sets. For further columns in
the same output space, the added factor must be independent of all
columns and must be added to every column.
Identical partition filtrations also have identical pullbacks, so the
nonzero entries of a legal column transformation remain
legal. The elementary operations, triangular comparison, shift
identities and multiplication by $p$ act on unchanged
matrix entries and parameters. All these comparisons
pass to the same limits by \eqref{decodeerror}. This proves
the comparisons for finite alphabets.
\section{Removing a common positive translation}\label{signed}
\sectionopening{We treat signed partition filtrations by taking a limit of matrix
integrals. We give details of the
realization using successive quotients. For a box $I$
let $E_I$ be the filtration for its full observation of
weight one. It has mean zero and variance $\log|\Omega_I|$.
For $x$ supported on $I$, write $x^{[a]}$ for translation
of its levels by $a$ on that box, completing by equality
on the left. On the entropy interval this adds $a$ to
$\lambda_x$. In particular $0^{[a]}$ on $I$ is the
full observation with weight $a$ when $a\ge0$.
The comparison with the integral model of Section~\ref{localmodel} uses the same translation on every component.}

Use $F\boxplus G$ for the sum of weights of two flags,
formed by joining the intersections at weights with sum
at least the given level and taking left limits. This
uses the two-flag rule proved after \eqref{indweights}.
In particular its degree (the integral of the weights)
is the sum of the two degrees. For nonnegative partition filtrations
on $I$ and $a\ge0$ we have
\begin{equation}\label{signedpositive}
          \mathcal F(x^{[a]})=\mathcal F x\boxplus a E_I .
\end{equation}
Indeed all the partitions belong to a common chain.

The simultaneous cuts in Section~\ref{gausstags} give
the equality since their Euclidean vectors add, and the
finite sums and meets transfer by the positive-ray agreement.
For general finite alphabets first use the binary pullbacks.

The full observation of the original box pulls back to
its decoded observation, so the three pulled-back positive
partition filtrations are still on one chain and their vectors add.
The two-flag calculation passes to limits on meshes.
One can equivalently check inclusion of each intersection
at strict sum of weights and use equality of dimensions
from the joint law.

For flags $Y_i$ on a mass-one space write $J_V(Y)$ for
the degree of the decreasing output flag
\[
               Z(t)=\sum_i v_iY_i(t).
\]
Take left limits if needed. Include the shifts in $Y_i$.
The designated basis columns make this an exhaustive
flag of mass $r$. For bounded weights the degree is the
integral of $\dim Z(t)-r\mathbf1_{t<0}$. The same formula
holds for integrable weights by the two tail bounds
using all columns above and a basis below.

For a common
flag $H$ we have
\begin{equation}\label{addcommon}
       J_V((Y_i\boxplus H)_i)\le J_V(Y)+r\deg H .
\end{equation}
At each level the output on the left lies in
$Z\boxplus H^{\oplus r}$, by applying each column map
to the defining intersections. Taking degrees gives
\eqref{addcommon}.
For fixed $H$, replacing $Y_i$ by a monotone rounding
of its weights changes the left side by at most the
sum of the mean absolute rounding errors.

Indeed for
a one-sided rounding the shifted flags are nested and
their degree difference equals the original change.
The output change is bounded by the sum of these changes
by the dimension inequality at each level. For two-sided
errors insert the smaller weights first.

\additionalresult
\begin{lemma}[Common translation at a prime]\label{translatedprime}
Fix a prime $p$, an admissible integral matrix $V$ of size $r$ by $k$,
shifts $\beta_i$ and signed partition filtrations $x_i$ on
a common finite box $I$. Write $y_i(a)=x_i^{[a]}$. On the half-line on which all these
partition filtrations are nonnegative put
\[
                  f_p(a)=J_p(V,y(a),\beta).
\]
Then $f_p$ is bounded below and nonincreasing, and
\begin{equation}\label{primeconvex}
       2 f_p((a+b)/2)\le f_p(a)+f_p(b).
\end{equation}
\end{lemma}
\begin{proof}
We first check the global identity for independent factors on
the nonnegative binary system. We use \eqref{indarray}
only for nonnegative flags.
For clarity, let $Z(t)=\sum_i v_iY_i(t)$, with the
shifts absorbed into $Y_i$, and let $T$ be a step of
an independent nonnegative flag $H$. Put
$U=\prod_i Y_i(t)$. By \eqref{indarray},
\[
 \dim V(U\odot T)
  =\big(\dim U-\dim(U\cap\ker V)\big)\dim T
  =\dim(Z(t)\odot T).
\]
Indeed the kernel on the left is
$(U\cap\ker V)\odot T$. Inclusion thus gives equality
of the two images. For finite flags, summing this
identity over steps $T=H(b)$ with $t$ replaced by
$t-b$ gives the output $Z\boxplus H^{\oplus r}$.
Here \eqref{indweights} identifies each input after
adjoining the independent factor with $Y_i\boxplus H$.
For clipped roundings with mean absolute errors
$\epsilon_i,\epsilon_H$, the two degrees change by at most
$\sum_i\epsilon_i+k\epsilon_H$ and
$\sum_i\epsilon_i+r\epsilon_H$, respectively.
Indeed one first inserts the lesser weights, so that
each comparison is ordered, and uses additivity of the
two-flag degree and the dimension inequality at each level.

Truncation and rounding give the same degree identity
for integrable flags, since the change is bounded by
the sum of the mean absolute errors on the inputs.
Thus the change in degree is $r\deg H=0$.
Now apply Theorem~\ref{freshfactors} in the form of
Theorem~\ref{primesequence}, which requires preliminary
prime comparisons only on dyadic grids. Keep one additive
family for all finite tests, shifts and primes. Section~\ref{binarylift}
then supplies the nonnegative finite-alphabet system.
The finite cube argument
uses no signed degrees or pure lifts.

Apply the argument of \eqref{discretetwocol} to the
nonnegative system. At each $n$ take all the cube vertices
in one finite system at precision $n^8$, with common top
the join of all their step images. Letting $n$ tend to
infinity gives equality at every shift. We integrate this
pointwise identity using
$0\le H_p(x,y;t)\le\mathbb E(|X-Y|-t)_+$.
Only the marginals need be Gaussian for the cube estimate.

The two-column equality for partition filtrations on one
chain holds before taking signed limits by
Proposition~\ref{finiteflagquad} and the argument following
it. Indeed the entropy estimate, common independent factors
and renamings are already available on the nonnegative
boxes. For disjoint copies of these pairs the squared
distances add by \eqref{indweights} and the independent
array rule. In particular for each fixed $i$,
\[
 2\int_0^\infty H_p(y_i(a),y_i(b);t)\dd t
    =(a-b)^2\log|\Omega_I|
\]
by the common-chain law. The assertion includes the case
of a box of size one.

Use the one-output images of Proposition~\ref{finiteflagquad}
at precision $T>0$. For $u=a,b,c=(a+b)/2$ let $A_i^u(t)$
be the image of $(y_i(u),\beta_i+t)$ for $0\le t<T$.
For each $i$ take as common top the join of the three
images at $T$ and put it at weight $T$. Begin at zero,
allowing a jump at weight zero.

The mass of each flag is
$O(T)$ as $T\to\infty$ by the one-column estimate. One
may first use a uniform mesh in $[0,T]$, keeping the
value at the left endpoint of each interval. All estimates
below are taken as the mesh tends to zero at fixed $T$.

More precisely let $h=T/N$, $t_j=jh$. At precision $T$
use one finite system of Section~\ref{tagsystems} with the
variables $(y_i(u),\beta_i+t_j)$ for all $i$, $u=a,b,c$
and $0\le j\le N$. All their one-coordinate images have the
same output tag. Use this tag in each of the $r$ output
coordinates as well. Thus for $j<N$,
\[
 \dim\sum_i v_i A_i^u(t_j)
 =rT+J_p([V,I_r],(y(u),0),(\beta+t_j,-T)).
\]
The join used at weight $T$ is common to all three flags for
a given $i$. For the two flags of parameters $a,b$ put
\[
 L_{jl}=[A_i^a(t_j):A_i^b(t_l)]+[A_i^b(t_j):A_i^a(t_l)]
 \qquad(0\le j\le l<N).
\]
The squared distance divided by $T$ equals
\[
 \frac{h^2}{T}\sum_{j\le l<N}(2-\mathbf1_{j=l})L_{jl}.
\]
Indeed a pair of jumps at mesh indices $s<s'$ contributes
one for each ordered pair of indices in $[s,s')$, including
the case $s'=N$. The sum of the coefficients is $T$.
All midpoint and image inequalities below are applied to the
finite flags before passing to the mesh limit.

With the distance of \eqref{flagmid} one has
\begin{equation}\label{raydistance}
 \frac{d(A_i^a,A_i^b)^2}{T}
   =2\int_0^T(1-t/T)H_p(y_i(a),y_i(b);t)\dd t+o(1).
\end{equation}
Indeed use the sum over pairs of mesh points in the
proof of Proposition~\ref{finiteflagquad}, with each
weight equal to the mesh size divided by $\sqrt T$.
The coefficients in the double sum have total mass $T$.
In the directed error estimate of Proposition~\ref{finiteflagquad}
the later height is at least $\beta_i$, so the total error
at precision $T$ is bounded by
\[
 T\sum_{u=a,b}\mathbb E(-T-\beta_i-G_{y_i(u)})_+=o(1).
\]
Indeed with $W=(-\beta_i-G_{y_i(u)})_+$ we have
$T(W-T)_+\le W^2\mathbf1_{\{W>T\}}$.
The bound is independent of the mesh and the prime.
First pass to the mesh limit at fixed $T$, then let $T$
increase, keeping $a,b,\beta_i$ fixed. The same formula holds
for the two pairs involving $c$.

Write $M_i$ for the midpoint flag of $A_i^a,A_i^b$.
The three limits in \eqref{raydistance} are proportional
to $(a-b)^2,(a-c)^2,(b-c)^2$. Thus \eqref{flagmid}
gives $d(M_i,A_i^c)^2=o(T)$. In the two-flag law the
integral of the dimension of the part in one step and
outside the other, in both directions together, is
the first absolute moment of the weight difference.
Consequently
\[
 \int_0^T\!\left([A_i^c(t):M_i(t)]+[M_i(t):A_i^c(t)]\right)\dd t
 \le \sqrt{\dim A_i^c(T)}\,d(M_i,A_i^c)=o(T).
\]

Put $Z^u(t)=\sum_i v_i A_i^u(t)$ and let $M$ be the
midpoint of $Z^a,Z^b$. Each intersection defining $M_i$
maps into the corresponding intersection for $M$. Hence
$\sum_i v_i M_i(t)\le M(t)$. Applying the image inequality
to the preceding estimate, then using the mean weight
of the midpoint, gives
\[
 \int_0^T\dim Z^c(t)\dd t
 \le\int_0^T\dim M(t)\dd t+o(T)
 =\frac12\int_0^T\!\big(\dim Z^a(t)+\dim Z^b(t)\big)\dd t+o(T).
\]
Here the tops agree, and the integral of the dimension
of an increasing flag is $T$ times its mass minus the
integral of its weights. Only the inclusion of images
was used. Taking images need not preserve intersections.

By \eqref{precision} we have, for $0\le t<T$,
\[
 0\le\dim Z^u(t)-rT-rt-f_p(u)
    \le\sum_{i\ {\rm designated}}
              \mathbb E(-T-\beta_i-t-G_{y_i(u)})_+ .
\]
Indeed append the floor to the designated basis columns
first and use the common basis inequality of
Section~\ref{localmodel}. The upper bound tends to zero
uniformly in $t$. Subtract the common terms in the
integrals, divide by $T$ and let $T$ tend to infinity.
This proves \eqref{primeconvex}.

For $b>a$ apply \eqref{primeconvex} on the progression
$a+j(b-a)$. Each increment is at least $f_p(b)-f_p(a)$.
But the global value at $a$ bounds this whole progression
from above by \eqref{addcommon} and $J_p\le J$.
Choose $B$ by selecting one copy of each standard basis
column of $V$. By column selection in \eqref{primecontext}
and the value on the identity, for every integer $j\ge1$,
\[
 \sum_{i\in B}\beta_i\le f_p(a),\qquad
 j(f_p(b)-f_p(a))
 \le f_p(a+j(b-a))-f_p(a)\le J(V,y(a),\beta)-f_p(a).
\]
Divide by $j$ and let $j\to\infty$.
\end{proof}\endgroup

For an admissible signed test set
\begin{equation}\label{signedlimit}
 J(V,x,\beta)=\lim_{a\to\infty}
       J(V,(x_i^{[a]})_i,\beta),\qquad
 J_p(V,x,\beta)=\lim_{a\to\infty}
       J_p(V,(x_i^{[a]})_i,\beta).
\end{equation}
On the right use the nonnegative construction, on any
common box $I$ supporting the test. By \eqref{signedpositive},
\eqref{addcommon} and centering, the first limit decreases
eventually. Lemma~\ref{translatedprime} gives the second limit.
The sum of the shifts on the selected standard basis
columns bounds both values below.
Enlarging the box introduces a common independent factor.
For the selected $J_p$ its addition preserves the value by
Theorem~\ref{freshfactors}
on the binary boxes, followed by passage to the limit
in the common decoding.

It also
preserves $J$ by \eqref{indarray} applied to the output
and the independent flag, as detailed below. Thus these
definitions are consistent. For shifts on independent
subboxes use the product formula \eqref{indweights}:
appending a common signed partition filtration on a disjoint box
appends its positive translate at every sufficiently
large $a$. All the comparison and entropy inequalities
pass to these ordinary limits.

For the entropy bound fix the matrix, partition filtrations
and shifts. At integer $a$ use supporting weights $w_a$
for all primes up to $a$, allowing error $1/a$. Pass to
one subsequence with $w_a\to w$ in the product of the
probability simplices. Write $J_a,J_{p,a}$ for the
translated values. For every fixed shift vector $\beta'$
and finite prime set $P$ this gives
\[
 \begin{aligned}
 J(\beta')-J(\beta)
   &=\lim_a\big(J_a(\beta')-J_a(\beta)\big)
     \ge\sum_{j,i}w_{ji}(\beta'_i-\beta_i),\\
 \sum_{p\in P}(\log p)(J-J_p)
   &=\lim_a\sum_{p\in P}(\log p)(J_a-J_{p,a})\le E_V(w).
 \end{aligned}
\]
Indeed $P$ is eventually included and every omitted loss
is nonnegative. The same $w$ works for all $\beta'$ and $P$,
so we may now take the supremum over $P$. The matrix
values themselves have ordinary limits.
The global functional is homogeneous by rescaling $a$.
For comparable partition filtrations the difference of their entropy
functions is unchanged by the translation, proving
\eqref{gaussmax} on signed partition filtrations.

To verify the assertion about the common independent
factor, round all flags to finite flags. For every level
of the independent flag with step $T$,
\[
     \sum_i v_i(Y_i(t)\cap T)=Z(t)\cap T^r .
\]
Inclusion is immediate, and equality follows by applying
\eqref{indarray} to the variables and to the kernel of
the output map on them. Summing at the appropriate
thresholds identifies the output after adding that
factor with $Z\boxplus H^{\oplus r}$. Approximate in
mean absolute weight to pass to integrable flags.

The
common independent flag has degree zero.
\subsection{Computing the limit on successive quotients}\label{gradedlimit}
\sectionopening{In this subsection, we compute the limit in \eqref{signedlimit} by passing to the successive quotients of a common flag.}

We give a direct calculation of the limiting functional.
Let $H$ be a centered flag of finite second moment.
For a mesh partition $\pi$ of the real line use the
successive intervals
$H(u)/H(v)$ for $[u,v)\in\pi$.
The induced flag of $Y$ in such an interval is
\[
       Y^\pi_{[u,v)}(t)=
       ((Y(t)\cap H(u))+H(v))/H(v).
\]
A direct sum of the intervals means the product of the
corresponding rank calculi, with dimensions added.

For countably many factors truncate to finite subfamilies
and take limits, since the total mass is one. Denote
the induced family by $\operatorname{gr}_\pi Y$.
All marginal laws are preserved by the two-flag formula.

\additionalresult
\begin{proposition}[Limit on successive quotients]\label{commonquotientlimit}
Let $H$ be a centered flag of finite second moment on a
space of mass one. For an admissible matrix $V$ and
integrable input flags $Y_i$ on this space one has
\begin{equation}\label{gradedidentity}
 \lim_{n\to\infty}J_V((Y_i\boxplus nH)_i)
             =\inf_\pi J_V(\operatorname{gr}_\pi Y).
\end{equation}
It suffices to use a refining sequence of uniform dyadic
meshes on the entire line on the right.
\end{proposition}
\begin{proof}
Projection to the intervals cannot increase $J_V$.
Indeed the output of the projected variables is contained
in the projection of the output at each level. The same
argument applies between a mesh and a refinement, since
projection of a single subobject in stages gives its
projection on the finer intervals by modularity.

On $[u,v)$ the induced flag of $Y_i\boxplus nH$ is
between the induced flags of $Y_i$ shifted by $nu,nv$.
This follows in the two-flag grid for $Y_i,H$ by
intersecting with $H(u)$ and passing modulo $H(v)$.
Hence for fixed $n$ the projected output degrees with
and without $nH$ differ by at most $rn|\pi|$, since
$\deg H=0$ and $|\pi|$ denotes mesh width. In particular, writing $G_\pi=J_V(\operatorname{gr}_\pi Y)$
and $J_n=J_V((Y_i\boxplus nH)_i)$, we have
\[
 J_n\ge G_\pi-rn|\pi|,\qquad
 J_n\ge\lim_{j\to\infty}G_{\pi_j}\ge\inf_\pi G_\pi ,
 \quad \pi_j=2^{-j}\Z .
\]
Here $\pi_j$ denotes the partition with these endpoints.
The second inequality uses refinement at fixed $n$.

For the upper bound first suppose the input weights are
bounded in absolute value by $K$. Then for $n>0$ the
output $Z_n$ satisfies
\[
 H((t+K)/n)^{\oplus r}\le Z_n(t)
                  \le H((t-K)/n)^{\oplus r}.
\]
In a fixed mesh interval $[u,v)$, at $nu+K<t<nv-K$
all summands are contained in $H(u)^r$ and the output
contains $H(v)^r$. There the projection of the output
equals the output of the projections, by the quotient
sum rule.

For $t<nu-K$ both fill the interval and for
$t>nv+K$ both vanish. Hence discrepancies occur only
within $K$ of a scaled boundary. At such $t$ their
total size over the mesh is bounded by
\[
 r\big(\dim H((t-K)/n)-\dim H((t+K)/n)\big).
\]
Indeed the same two bounds hold for the projected
variable output, using the basis for the lower one.
Integrating first in $t$ gives total error at most
\[
 2rK\,\Pr\{\operatorname{dist}(H,\partial\pi)\le2K/n\},
\]
where $H$ in the probability denotes a weight with its
marginal law.
Within each interval the induced shifted inputs are
the sums of the induced $Y_i$ and the restricted $nH$,
by the two-flag grid. Apply \eqref{addcommon} separately
there and sum. The added degrees cancel. This gives
the upper bound by $J_V(\operatorname{gr}_\pi Y)$
plus the displayed error.

Here is a one-sided estimate that also handles atoms at
the prescribed boundaries. Write $\mu$ for the law of $H$,
$k$ for the number of columns and $h>0$ for the spacing
of a fixed uniform mesh $\pi$. For $K>0$ and $nh>6K$ put
\[
 B_n=\bigcup_{b\in\partial\pi}[b-5K/n,b).
\]
We claim
\begin{equation}\label{gradedboundary}
 J_V((Y_i\boxplus nH)_i)
 \le J_V(\operatorname{gr}_\pi Y)+2K(k+r)\mu(B_n).
\end{equation}
Apply the preceding estimate on the mesh obtained by
moving every boundary down by $3K/n$.

The closed
$2K/n$ neighbourhood of these new boundaries lies in
$B_n$. To compare the two projected degrees write
$u'=u-3K/n$, $v'=v-3K/n$ for the ends corresponding
to $[u,v)$. Compare both intervals to $[u,v')$.
For a fixed level $t$ denote the output on $[a,b)$
by $Z_{a,b}$, suppressing $t$. The relevant maps are
\[
 H(u')/H(v')\ \longleftarrow\
 H(u)/H(v')\ \longleftarrow\ H(u)/H(v).
\]
The first is inclusion and the second is quotient,
since $H(v)\le H(v')$.

For the first map each input
increases in rank by at most $\mu([u',u))$, by intersecting with
$H(u)$ before projecting. For the second map the
image of each input is precisely the input on
$[u,v')$, since both use $Y_i(t)\cap H(u)$.
Taking the $r$ copies of these maps on outputs gives
\[
 \dim Z_{u',v'}-\dim Z_{u,v}
 \le\dim Z_{u',v'}-\dim Z_{u,v'}
 \le k\mu([u',u)).
\]
In particular the discarded upper strip contributes nothing
in this direction. Sum over intervals and integrate
over $[-K,K]$.

This contributes at most $2Kk\mu(B_n)$ in
addition to the preceding $2Kr\mu(B_n)$.
Outside this range the total ranks agree, and the
subtracted means of the reference step agree as well.
This proves \eqref{gradedboundary}. Each boundary
itself is excluded from $B_n$ and $B_n$ decreases to
the empty set. Hence the error tends to zero even for
an atom on that boundary. The same proof applies to
a mesh with spacing bounded below by $h$.

For a countable partition into intervals of positive length and
$\delta>0$, retain finitely many intervals of total mass at least
$1-\delta$. Keep their endpoints and their half-open convention.
Subdivide the finitely many nonempty bounded gaps and the two tails
into intervals of positive length with a common positive lower
bound on their lengths. The retained quotient systems are unchanged.
Each of the two discarded collections has mass at most $\delta$,
so their output degrees differ by at most $2Kr\delta$.
Apply the preceding estimate to the new partition, then let
$\delta\downarrow0$. Finally clip
unbounded $Y_i$ and use the mean absolute error bound
uniformly in $n$ and in the mesh. Indeed the sum of the
clipping errors on all intervals is at most
$\sum_i\mathbb E(|Y_i|-K)_+$ by preservation of the
marginals. Thus
\[
 \limsup_{n\to\infty}J_n\le\inf_\pi G_\pi
 \le\lim_{j\to\infty}G_{\pi_j}\le\liminf_{n\to\infty}J_n .
\]
This proves \eqref{gradedidentity} without requiring that a
dyadic partition refine an arbitrary prescribed partition.
\end{proof}\endgroup

\subsection{Realizing all signed steps}
\sectionopening{In this subsection, we use Proposition~\ref{commonquotientlimit} to realize the steps of a finite list of signed filtrations in one space.}

Fix a box $I$ and a finite list of signed partition filtrations.

Choose $a\ge0$ making every $x_i^{[a]}$ nonnegative and
put $Y_i=\mathcal F(x_i^{[a]})$, $H=E_I$.
Use $\operatorname{gr}_\pi Y_i$ with the weight
$a u$ subtracted on each interval $[u,v)$. The law
of this flag is the law of $Y_i-a\lfloor H\rfloor_\pi$
in the pair distribution, with $\lfloor H\rfloor_\pi$
the left mesh endpoint. In particular it differs in
weights by at most $a|\pi|$ from a centered Gaussian
with variance $\int\lambda_{x_i}^2$.

For a list on one chain include the full observation in
the simultaneous cuts of Section~\ref{gausstags}. At
binary depth the decoded full observation is included
on that chain. For a finite box the same calculation
passes through Section~\ref{binarylift}: finite meets
and sums converge in rank, and the Gaussian cell masses
converge by convergence of the entropy increments. A
coordinate of zero variance is identically zero also
on the pullbacks, so its cut at zero is retained.

Write the resulting joint weights as $G_i,G_H$.
Write $A=\bigcap_iY_i(t_i)$ and let $q$ denote the
quotient of $H(u)$ by $H(v)$. On a common chain,
\[
 \begin{aligned}
 \bigcap_i q\big(Y_i(t_i)\cap H(u)\big)
    &=q\big(A\cap H(u)\big),\\
 \dim q\big(A\cap H(u)\big)
    &=\dim(A\cap H(u))-\dim(A\cap H(v))\\
    &=\Pr\{G_i\ge t_i\ (\forall i),\ u\le G_H<v\}.
 \end{aligned}
\]
For regular thresholds in the Euclidean model all the
steps are sums of cells in the simultaneous decomposition
of Section~\ref{gausstags}. The quotient deletes the cells
in $H(v)$, proving the first identity there. Approximation
of each threshold from below gives the same identity for
closed upper cuts.

In fact, after taking inverse images
under $q$, both sides use only finite meets and joins of
the steps. Their rank distance is therefore preserved by
Lemma~\ref{presentationisometry} and tends to zero under
the passage from binary boxes to the limiting box.

More generally let $P$ be any finite expression in joins and
meets of cuts $A_i=Y_i(t_i)$. Put $U=H(u)$, $V=H(v)$ and
$D(A)=(A\wedge U)\vee V$. In the interval $[V,U]$,
\[
 P(D(A_i))=D(P(A_i)).
\]
Indeed the two expressions define the same event, since
$\{G_H\ge v\}\subseteq\{G_H\ge u\}$. Applying the finite
expression formula to each side and to their join shows
that their rank distance is zero. Hence
\[
 r\big(P(D(A_i)/V)\big)
 =\Pr\big(P(\{G_i\ge t_i\})\cap\{u\le G_H<v\}\big).
\]
This proves the formula on each interval without requiring
projection to preserve arbitrary intersections. For the
subtracted flags replace $t_i$ by $t_i+au$ on this interval
and sum over the mesh. The omitted intervals in any finite
truncation contribute at most their total mass.

Consequently the weights after subtraction
are coupled to $G_i-aG_H$ with errors at most
$a|\pi|$ simultaneously. Their limiting covariances are
\[
 \mathbb E\big((G_i-aG_H)(G_j-aG_H)\big)
 =\int(\lambda_{x_i^{[a]}}-a)(\lambda_{x_j^{[a]}}-a)\dd h
 =\int\lambda_{x_i}\lambda_{x_j}\dd h .
\]
Both entropy integrals are over the interval of the
common box.
The zero partition filtration can be represented by the genuine zero
flag, since the weight error is at most $a|\pi|$.
The subtraction changes each matrix integral by
$-ra\,\mathbb E\lfloor H\rfloor_\pi$, which tends to
zero. By \eqref{signedpositive} and \eqref{gradedidentity}
the limits are exactly \eqref{signedlimit}.

\additionalresult
\begin{lemma}[Recovery of a rank at a discontinuity]\label{cutderivative}
Let $Q\colon\R\to[0,r]$ be decreasing and left continuous,
with $\int_c^\infty Q(t)\dd t<\infty$ for every $c$. Set
\begin{equation}\label{recoverstep}
 L(c)=rc+\int_c^\infty Q(t)\dd t .
\end{equation}
If $h>0$ and $|L_*(u)-L(u)|\le\epsilon$ for $u=c-h,c$, then
\[
 \left|r-\frac{L_*(c)-L_*(c-h)}h-Q(c)\right|
 \le \frac{2\epsilon}h+Q(c-h)-Q(c).
\]
In particular $Q(c)=r-L'_-(c)$.
\end{lemma}
\begin{proof}
The identity
\[
 r-\frac{L(c)-L(c-h)}h
 =\frac1h\int_{c-h}^c Q(t)\dd t\in[Q(c),Q(c-h)]
\]
gives the bound by the triangle inequality. Take $L_*=L$,
$\epsilon=0$ and let $h\downarrow0$.
\end{proof}\endgroup

For columns $v_i$ of shifts $-b_i$, set
$Q(t)=\dim\sum_i v_i F_i(b_i+t)$. Adjoining the identity
columns with common shift $c$ gives \eqref{recoverstep}.
By Lemma~\ref{cutderivative} the integrals determine every
rank on steps. Taking the difference in \eqref{rowpresentation}
then gives the dimension of every finite expression.

For existence
on a fixed list take a metric ultraproduct on a sequence
of meshes tending to zero. At positive limiting variance
the Gaussian law gives continuity, so one can take the
steps at their stated levels. For variance zero take
the zero flag, changing the integrals by a quantity
tending to zero. To pass to the integral in \eqref{recoverstep}, fix $a$
and the test. For $|\pi|\le1$, the upper tail beyond
$R>\max(c,0)$ is bounded by
\[
 \sum_i\mathbb E(G_i-aG_H+a-b_i-R)_+ .
\]
This uses only the separate pair laws with $H$.
The bound tends to zero independently of the mesh.
On $[c,R]$ the decreasing ranks are between zero
and $r$, so a partition of width $\eta$ gives upper
and lower sums differing by at most $r\eta$. Pass to
the ultralimit in these finite sums before decreasing
$\eta$ and increasing $R$.

Now take an admissible test with shifts $\beta_i=-b_i$.
Choose one standard basis column for each output and denote the
set of their indices by $B$. Write $Q_\pi(t)$ for the output rank
of this test on the mesh. For arbitrary matrices the preceding
argument with the identity adjoined suffices for \eqref{recoverstep}.
On a fixed box with fixed initial translate $a$,
write $W_i=G_i-aG_H+\beta_i$ in the individual Gaussian
pair law with the full observation. For $R>0$ and $|\pi|\le1$,
\[
 \begin{aligned}
 \int_R^\infty Q_\pi(t)\,\dd t
   &\le\sum_i\mathbb E(W_i+a-R)_+,\\
 \int_{-\infty}^{-R}(r-Q_\pi(t))\,\dd t
   &\le\sum_{i\in B}\mathbb E(-W_i+a-R)_+ .
 \end{aligned}
\]
These inequalities use the column bound and the basis bound,
respectively. Both right hand sides tend to zero. Finite
Riemann sums on $[-R,R]$ therefore identify the degree of
the mesh limit with the signed integral. First complete this
limit separately for each finite list and box. In the resulting
systems $W_i$ has the exact marginal law
$\mathcal N(\beta_i,\|\lambda_{x_i}\|_2^2)$ for the shifted
weight, independent of the enlargement. The same estimates
now hold with the error term $a$ omitted, uniformly over
larger boxes containing the list. Thus one may pass to the
directed limit without any bound on the initial translation
over varying boxes.

Use directed
finite lists and boxes for the full ultraproduct as
in Section~\ref{replica}. Every finite presentation
has its prescribed dimension by \eqref{recoverstep},
independent of the supporting box. Retain the closed
system generated by these steps in each arity.
In particular a permutation preserving all test values
acts isometrically on this system by relabeling each
presentation.

\subsection{Independence after translation}
\sectionopening{In this subsection, we prove that the dimension formula \eqref{indarray} for disjoint boxes survives removal of the common translation.}

We give the argument for two disjoint boxes $I,I'$. For the purpose
of \eqref{indarray} only lists in which each partition filtration
belongs to one box are needed. Translate initially by
$a\ge0$ on the union, making all entries nonnegative. Each
entry is now a sum of flags $Y_i,Y'_i$ from the separate
boxes, one of which is $aH$ or $aH'$ for
$H=E_I,H'=E_{I'}$. Further translate by $n,m$ respectively
on the two boxes.

The resulting flags are
\[
       (Y_i\boxplus nH)\boxplus(Y'_i\boxplus mH').
\]
Regrouping to add the common $nH$ or $mH'$ last is valid.
Indeed the two-flag grid on one side and the grid on the
other have product increments and the lower-set intersection
rule of Section~\ref{boxprod}. Hence either order gives
the same sums on finite meshes and then in the limit.
By \eqref{addcommon} the output degree decreases separately
in $n,m$. Its diagonal limit therefore equals either
iterated limit.

Apply \eqref{gradedidentity} first to $H$ with $m$
fixed. On its intervals the independent second-box
flags restrict unchanged in the following precise sense.
For $U_1\le U_0$ in the first box and any $T$ in the
second, the induced subobject is
\[
                 (U_0\odot T)/(U_1\odot T)
\]
with the scalar interval repeated in each coordinate.
Its dimension is $(\dim U_0-\dim U_1)\dim T$.
The same description holds for finite systems in $T$:
a rational image is onto the corresponding restriction
by the surjectivity argument following \eqref{indarray}, and a
kernel has the required dimension by subtraction.

For a first-box object $S$ with
$U_1^r\le S\le U_0^r$ the intersection with the
second-box restriction in the quotient is
$(S\odot T)/(U_1\odot T)$, by modularity, with the
obvious coordinate repetitions. Therefore independence
persists in the quotient with the first-box dimension
computed there. The same calculation with a second
interval $V_1\le V_0$ gives mass
$(\dim U_0-\dim U_1)(\dim V_0-\dim V_1)$ and
intersection dimension equal to the product of the
two quotient dimensions.

Here is the calculation for both denominators at once.
In $r$ by $s$ arrays abbreviate
$U_i^{\oplus r},V_j^{\oplus s}$ to $U_i,V_j$ in
the following display and take $U_1\le S\le U_0$,
$V_1\le T\le V_0$. Use the section
\begin{equation}\label{doublesection}
 \frac{U_0\odot V_0}{B},\qquad
 B=(U_1\odot V_0)+(U_0\odot V_1).
\end{equation}
This is the section obtained in either order. Indeed
after quotienting by $U_1$ the two second-box bounds
are represented by $U_0\odot V_j$ modulo $U_1\odot V_j$.
Inside the upper representative the full preimage of
the lower bound is exactly $B$, by modularity.

The two conditions on the section have representatives
\[
  (S\odot V_0)+B,\qquad (U_0\odot T)+B.
\]
Their intersection is $(S\odot T)+B$. To see this,
use the chains $0,U_1,S,U_0$ and $0,V_1,T,V_0$.
Their coordinate extensions to the array space have
intersection ranks given by \eqref{indarray}, so each
grid increment is the product of the corresponding
rank differences. All three representatives are sums
over lower sets. Intersect their lower sets by the
two-chain calculation of \eqref{gridflag}. After removing
the strips belonging to $B$ the sole remaining increment
in the intersection is
\[
       (\dim S-\dim U_1)(\dim T-\dim V_1).
\]
In particular there is no unaccounted intersection of
the two discarded strips.

Coordinate maps on the first index commute with these
identifications. Before quotienting, surjectivity
onto $(LS)\odot V_j$ follows by subtracting the
dimension of $(S\cap\ker L)\odot V_j$ from that of
$S\odot V_j$. After quotienting, add the target
denominator. The same statement for inverse images
follows by applying the intersection formula to the
graph of $L$ and the constraint on its output, then
projecting to the input.

For clarity, write $U_j^d$ for the $d$ coordinate copies of
the first interval bound $U_j$. A subobject in the first
section of arity $d$ is represented by $S$ between $U_1^d$
and $U_0^d$. For a rational map $L$ from $d$ to $e$
coordinates the image of $S/U_1^d$ and the inverse image
of $R/U_1^e$ have representatives
\[
       LS+U_1^e,\qquad U_0^d\cap L^{-1}R .
\]
These formulas follow from $L(U_j^d)\le U_j^e$.
Sums and intersections have the sums and intersections of
the representatives. Hence every finite expression in
induced steps has a representative in the original system
of that box. For $d$ first coordinates and $s$ second coordinates return
to the scalar bounds $U_i,V_j$ and set
\[
 \begin{aligned}
 B_d&=(U_1^d\odot V_0^s)+(U_0^d\odot V_1^s),\\
 E(S)&=((S\odot V_0^s)+B_d)/B_d,\qquad
 c=s(\dim V_0-\dim V_1).
 \end{aligned}
\]
In the next calculation write $V_0$ for $V_0^s$.
For $S,R$ between the same first bounds one has
\[
 (S\odot V_0)\cap(R\odot V_0)=(S\cap R)\odot V_0
\]
by the defining coordinate conditions. By \eqref{indarray}
the sum of the two subobjects on the left has dimension
\[
 (\dim S+\dim R-\dim(S\cap R))\dim V_0.
\]
It is contained in $(S+R)\odot V_0$, which has this same
dimension. Hence $E(S)+E(R)=E(S+R)$. By the computation
with both denominators,
\[
 \dim E(S)=c(\dim S-\dim U_1^d).
\]
Subtracting the dimension of the sum now gives
$\dim(E(S)\cap E(R))=\dim E(S\cap R)$. The inclusion
$E(S\cap R)\le E(S)\cap E(R)$ is therefore equality.
Images are preserved by the preceding surjectivity
calculation. Applying these identities to graphs and
projecting gives the assertion for inverse images as well.

The corresponding argument
on the second index uses the transpose array. This
proves the formula for words formed after grading
as well as for induced individual steps. On summing
over a pair of partitions the component ranks multiply
and sum to the product of the separate rank sums.
For countable partitions take increasing finite
subsets, using the product of the interval masses
times $rs$ as a summable majorant.

We verify that the two projections preserve the addition
of weights of separate flags. This requires intersecting
a sum with the interval defining the projection.

In the first system let $A_1\ge\cdots\ge A_l$, and in
the second let $0=T_0\le T_1\le\cdots\le T_l=\top$.
For any first-system object $U$ write $\bar U=U\odot\top$
and set $D=\sum_{j=1}^l A_j\odot T_j$. Then
\begin{equation}\label{chainboxmeet}
 \begin{aligned}
 \dim D&=\sum_{j=1}^l\dim A_j\,(\dim T_j-\dim T_{j-1}),\\
 D\cap\bar U&=\sum_{j=1}^l(A_j\cap U)\odot T_j .
 \end{aligned}
\end{equation}
Indeed the preceding partial sum lies in
$\top\odot T_{j-1}$ and contains $A_j\odot T_{j-1}$.

Thus its intersection with the next term is exactly
$A_j\odot T_{j-1}$. This proves the dimension formula.
For fixed $T_j$ the operation $A\mapsto A\odot T_j$
preserves meets by definition and preserves sums by
the dimension formula and \eqref{indarray}. Since
$T_l=\top$, we obtain
\[
 D+\bar U=\sum_j(A_j+U)\odot T_j .
\]
Compute $\dim(D\cap\bar U)$ by subtraction, using the
first line of \eqref{chainboxmeet} for both sums. The
result is exactly the dimension of the included sum on
the second line. This proves equality without distributing
an arbitrary meet over a join.

For a level $t$ of a sum of two finite flags take $T_j$
to be the increasing steps of the second flag, with
decreasing weights $b_j$, and $A_j$ the first flag at
$t-b_j$. The second line of \eqref{chainboxmeet}, followed
by passage modulo $\bar U_1$, replaces each $A_j$ by
$((A_j\cap U_0)+U_1)/U_1$ and leaves the second flag
unchanged in the sense above.

Apply the same argument
in this quotient with the roles interchanged for the
second interval. This gives precisely the sum of the
two induced flags. For finite flags the equality includes ties. To pass
to the limit write
\[
 \rho(A,B)=\int_{\R}
 \big(\dim(A(t)+B(t))-\dim(A(t)\cap B(t))\big)\dd t.
\]
For ordered flags this is the difference of the degrees.
Adding a fixed flag preserves order and this difference
by the two-flag formula. Projection onto all the grades
also preserves order and the total degree by telescoping.
For each weight $w$ and its monotone clipped rounding
$q(w)$ insert first $\min(w,q(w))$. The two ordered
differences thus have sum $\int |w-q(w)|$ against
the weight law, both before and after either operation.
Apply this argument to each of the two flags in turn.
The errors tend to zero by integrability. The two sides
agree almost everywhere in the level and hence at every
level by left continuity.

Thus the first infimum is over the meshes for $H$.
For each such mesh the degrees still decrease in $m$,
by the same regrouping in the quotient intervals.
Interchange the two infima and apply \eqref{gradedidentity}
to $H'$ there. For the dyadic meshes of spacings $2^{-j},2^{-k}$ let
$D_{j,k}$ be the resulting degree before subtracting
the initial translation.

The two applications of
\eqref{gradedidentity} give $\inf_j\inf_k D_{j,k}$.
Indeed at fixed $m$ the first application gives an
infimum over $j$, and $\inf_m\inf_j=\inf_j\inf_m$.
The second application is at fixed $j$ in the product
of the first quotient systems, where $H'$ still has
its original centered law. Since both refinements
decrease the degree, $D_{l,l}\le D_{j,k}$ for
$l\ge\max(j,k)$. Thus $\lim_l D_{l,l}=\inf_{j,k}D_{j,k}$.
Subtract $a(u+v)$ on each pair of intervals with left
endpoints $u,v$.

If $G,G'$ have the laws of $H,H'$, then
\[
 0\le -ra\,\mathbb E
   (\lfloor G\rfloor_\pi+\lfloor G'\rfloor_{\pi'})
 \le ra(|\pi|+|\pi'|)
\]
by centering. The middle expression is the change
in output degree from the common subtraction alone.

This changes the total degree by $o(1)$ for fixed $a$.
On a pair of intervals with left endpoints $u,v$
the unwanted second weight in a first-box column belongs to
$[0,a|\pi'|]$. Deleting it decreases the input flag in the
step order, and the degree decreases by at most $a|\pi'|$
times the mass of the interval pair. The analogous bound on
the other side is $a|\pi|$. Summing, the change of any fixed
matrix integral with $k$ columns is at most
$ka(|\pi|+|\pi'|)$. Include here the appended identity columns
used in \eqref{recoverstep}. A zero-variance signed generator
on either side is represented by the genuine zero flag before
taking limits, with the same estimate for its own residual weight.

For each pair of meshes the resulting steps are now taken from
the two separate quotient systems, so \eqref{doublesection}
gives the product formula for every pair of presentations.
Take their common metric ultraproduct along the dyadic diagonal.
The tail and finite-sum argument following \eqref{recoverstep}
identifies its integrated degrees with \eqref{signedlimit}.
For a rational matrix clear denominators separately
in each column, which preserves its image on a product
of steps. For a stacked matrix use the same multiplier
on the whole column. Adjoin the identity columns
with the genuine zero-weight flag and common shift $c$
to each matrix whose step rank is to be recovered.
These augmented tests are admissible. A matrix with
no outputs has rank zero.

Apply \eqref{recoverstep} to the two presentations and to
their array of simultaneous equations. In each case only matrix
ranks are needed. For $U$ a product of steps, rank-nullity gives
\[
 r(B(U\cap\ker C))=r\left(\binom C B U\right)-r(CU).
\]
Their ranks therefore agree with those in the signed realization,
so the product formula holds there as well.
For the simultaneous array take independent auxiliary
variables for each presentation in either direction and equate the two outputs at every entry.
Projecting to their common output gives $S\odot T$.
For the passage to rank closures, if $S,S'$ have
arity $r$ and $T,T'$ have arity $s$, then
\[
 \delta(S\odot T,S'\odot T')
 \le s\,\delta(S,S')+r\,\delta(T,T').
\]
Indeed the two array conditions are intersections of
$s$ copies of the first constraint and $r$ copies of
the second. Intersection with a fixed subobject is
nonexpanding by the dimension formula. Approximation
in the respective boxes therefore gives the same
product identity on their closures.

\subsection{The flag identities in the signed realization}
\sectionopening{In this subsection, we derive the metric identity \eqref{signedmetric} from the two-column functional and examine the action of changes of coordinates.}

For any two centered flags $X,Y$ write
$R_t(X,Y)=\mathbb E(G_X-G_Y-t)_+$ using their pair law.

This is the two-column integral with shifts $0,t$ less $t$,
and
\[
 R_{s+t}(X,Y)\le R_s(X,Z)+R_t(Z,Y).
\]
Indeed integrate the directed dimension inequality for
the three steps at levels $u,u-s,u-s-t$.
For $x,y$ translated by $a$ on a common box insert
$Z=aE_I$ and use $s=t=u/2$ with $u\ge0$. Each pair
with $Z$ is comparable, so the two bounds are Gaussian
positive-part means with standard deviations
$\|\lambda_x\|_2,\|\lambda_y\|_2$ independent of $a$.

More explicitly, for $z=x,y$ take a centered Gaussian
$G_z$ of variance $\|\lambda_z\|_2^2$. Each directed
excess is bounded by
\[
 B(u)=\sum_{z=x,y}\mathbb E(G_z-u/2)_+,\qquad
 \int_0^\infty B(u)\dd u
   =\tfrac12\sum_{z=x,y}\|\lambda_z\|_2^2.
\]
Indeed $\int_0^\infty(g-u/2)_+\,\dd u=(g_+)^2$.
The bound uses only the marginal laws, independently of
the translating parameter. The two-column integrals
converge pointwise by \eqref{signedlimit}. Hence dominated
convergence in
\[
 d(X,Y)^2=2\int_0^\infty(R_u(X,Y)+R_u(Y,X))\dd u
\]
shows that squared distances of the positive translates
converge to the signed squared distance. Translating
both arguments first by a fixed amount on their common
box preserves the limit. For two disjoint boxes positive
translated squared distances add by the convolution
calculation. Thus
\begin{equation}\label{signedmetric}
 d(F_{x\boxplus y},F_{x'\boxplus y'})^2
              =d(F_x,F_{x'})^2+d(F_y,F_{y'})^2 .
\end{equation}
Here $F_x$ denotes the new realization of $x$.

The finite flag inequality \eqref{flagmid} applies also
to square-integrable flags, by clipping and mesh
approximation. For the midpoint use the two-flag grid
to see that the rounded midpoint converges in quadratic
distance, with error at most half the sum of the two
rounding errors. With $X=F_x,Y=F_y$ on disjoint boxes,
$W=F_{x\boxplus y}$, we have by \eqref{signedmetric}
\[
 d(W,X)^2=\|Y\|^2,\quad d(W,Y)^2=\|X\|^2,\qquad
 d(X,Y)^2=\|W\|^2=\|X\|^2+\|Y\|^2 .
\]
Polarization of each pair gives
$d(W/2,X)^2+d(W/2,Y)^2=d(X,Y)^2/2$.
Therefore \eqref{flagmid} forces $W/2$ to be the
midpoint and $W=X\boxplus Y$.

This proves the signed product identity. To check
\eqref{signedpositive} on signed flags, proceed as follows.
For the translation on $I$ put $U=F_x$, $V=aE_I$ and
$Z=F_{x^{[a]}}$, with $a\ge0$. Write
$(A,B)=(\|A\|^2+\|B\|^2-d(A,B)^2)/2$.
On the common chain the three functions are $u,v,u+v$,
where $u=\lambda_x$ and $v=a\mathbf1_{(0,\log|\Omega_I|]}$.
Consequently
\[
 \|Z\|^2=\|u+v\|_2^2,\qquad
 (Z,U)+(Z,V)=\|u+v\|_2^2,\qquad
 d(U,V)^2=\|u-v\|_2^2 .
\]
Since $(Z/2,U)=(Z,U)/2$ and likewise for $V$,
\[
 d(Z/2,U)^2+d(Z/2,V)^2
 =\|u\|_2^2+\|v\|_2^2-\tfrac12\|u+v\|_2^2
 =\tfrac12 d(U,V)^2 .
\]
Apply \eqref{flagmid} to obtain $Z=U\boxplus V$.
For $\xi>0$ the common-chain pair for $x,\xi x$ has
weights $G,\xi G$ almost surely, whence
$d(F_{\xi x},\xi F_x)=0$.

Together with the signed limits of the matrix inequalities,
the independent presentation ranks and the common factor
identities, this proves Input~\ref{prelimreal}.
In particular, compare $(x_i,y_i)$ with $(x_i,0)$ in
\eqref{signedmetric}. For the disjoint factors in
\eqref{removeblocks} this gives
$d(F_{x_i\boxplus y_i},F_{x_i})=\|y_i\|$.
At equal shifts the two scalar weights have centered
difference, so its positive part has mean half its
mean absolute value. Proposition~\ref{directcolumns}
at $c=0$ in both directions gives \eqref{removeblocks}
before replication. After replication in
Section~\ref{replica} apply Section~\ref{localmodel}
to the limiting functionals.
All the finite rank identities used in \eqref{indarray}
pass by the common ultraproduct. The local saturation
and quadratic inequalities of Sections~\ref{satproof}
and~\ref{locquad} now supply the corresponding hypotheses
of Section~\ref{ranklift}. These deductions still depend
on the initial planar valuation and its arithmetic
comparison properties.

\begin{proposition}[Equivariance of binary decoding]\label{uniformaction}
Fix a box $\Omega$ with coordinate sizes $m_j$ and
$D=|\Omega|$. For each depth $k$ there is an action
of $\operatorname{Sym}(\Omega)$ on the binary decoding
space of Section~\ref{binarylift}, with one invariant set of
mass at least $1-\delta_k$ on which decoding is
equivariant. If an observation $f\colon\Omega\to A$ satisfies $f\circ g=f$,
its pullback by the decoding map is invariant under the lift of
$g$ on the whole binary box.

Take a tuple of signed partition filtrations on this box with all
breakpoints of column $i$ in $[-b_i,b_i]$, $b_i\ge0$,
extending each by the zero partition filtration on missing coordinates.
Form $s$ independent copies with nonnegative weights
$w_d$, $\sum_{d=1}^s w_d^2=1$. Translate on the full
product by $a\ge\max_{i,d}w_db_i$. Let $f_k(x)$ be
the value of a fixed matrix test on these nonnegative
partition filtrations after binary decoding, for $f=J$ or any $J_p$.
Use the same shifts for $x$ and $gx$.

If $\delta_k\le1/2$,
then simultaneously for all $g$ and all shifts,
\[
 \begin{aligned}
 |f_k(gx)-f_k(x)|
 &\le \epsilon_k\sum_i
          \Big(\sum_{d=1}^s(a+w_db_i)^2\Big)^{1/2}\\
 &\le \epsilon_k\sum_i(a\sqrt s+b_i),
 \end{aligned}
\]
where $\epsilon_k,\delta_k$ are those of \eqref{decodeerror}
on \emph{one} box. In particular the signed tests and
their simultaneous replications are invariant under
a common change of coordinates.
\end{proposition}
\begin{proof}
Set $N=2^k$, $c_j=\lfloor N/m_j\rfloor$.

For coordinate
$j$ retain the first $c_j$ binary names of each letter
in numerical order. Every fibre has this many names,
since an interval of length $N/m_j$ contains at least
$c_j$ integers when one end is included. Identify the
product of the retained sets with
\[
      \Omega\times\prod_j\{1,\ldots,c_j\}.
\]
Let $g$ act on the first factor and fix the complement
pointwise. This gives the group law exactly, including
on the complement, whose mass is
\[
       1-\prod_j(m_jc_j/N)
           \le\sum_j(1-m_jc_j/N)\le\delta_k .
\]
Indeed on the retained set the two readings agree by
$f\circ g=f$, and on the complement the lift is the identity.
Here the values of the observation are fixed individually.

At binary depth use this permutation on every copy.
For $J$ relabel the alphabet letter by letter in the
balanced words, transporting the parts of each partition.
All counts and centerings are preserved. For $J_p$ use
the simultaneous binary choice of Theorem~\ref{freshfactors}.
Its first average is over the entire permutation group
of the enlarged alphabet, and a permutation on the
original box extends by the identity on the added factors.
Thus the second average and its limit preserve this
invariance as well.

Compare the relabeled original list with the decoded
transported list. In copy $d$ all positive readings
agree up to names of parts on the retained set.
Their positive levels have length at most $a+w_db_i$.
The refinement argument of Section~\ref{binarylift} bounds
the distance of the two flags there, measured on the
whole binary space of that copy, by
$2(a+w_db_i)\epsilon_k$. The same argument applies
to the full observation in the translated interval.

On the product, translating after scaling the separate
partition filtrations adds $a$ on each factor. Pullback commutes
with this product of partitions at positive levels,
and both partition filtrations use equality at nonpositive levels.
The squared distances therefore add by
\eqref{indweights}, since the differences on distinct
copies are independent and centered. Apply
Proposition~\ref{directcolumns} at equal shifts and
then the Euclidean triangle inequality.

First let $k$ tend to infinity at fixed $s,a$. Now
take \eqref{signedlimit}, and only then use
\eqref{divweights} and the limit of Section~\ref{replica}.
No convergence uniform in an unbounded translation
is needed. Setting $s=1$ gives the assertion before
replication.
\end{proof}

\begin{theorem}[Prime degrees invariant under adjoining independent factors]\label{freshfactors}
On nonnegative binary partition filtrations suppose the global
degree $J$ is invariant under permutations of each
finite box and under addition of the same independent
partition filtration to every column. Suppose on every finite box and breakpoint list,
for every finite set of primes, one has the hypotheses
of Proposition~\ref{addprimes}, with the following
comparisons available in every appended block.
\begin{itemize}
\item the integral comparison of \eqref{finitecolumnmap}
after passage to the limits, and the comparison of an
admissible block diagonal test with an admissible upper
triangular test having the same diagonal blocks,
\item multiplication of a column by $p$ with a unit
increase in its shift whenever both tests are admissible,
and translation of all shifts on the indicated summand.
\end{itemize}
Then there are simultaneous additive $J_p$ on the
union, satisfying these comparisons, $J_p\le J$,
\eqref{entropyheight}, permutation invariance and
\[
             J_p(a^{(y)})=J_p(a)
\]
whenever $a^{(y)}$ adds the same partition filtration
$y$ to every column of $a$, on coordinates disjoint
from the whole test. Neither a renaming
comparison nor an independent partition filtration comparison
for $q_p$ is required.

The construction gives no assertion
that the new values are bounded by the original $q_p$.
\end{theorem}
\begin{proof}
By hypothesis, for every choice of shifts,
\[
 J(a^{(y)})=J(a),\qquad
 \mathcal W(a^{(y)})=\mathcal W(a),\qquad
 R(a^{(y)})=R(a).
\]
For the first equality we use only the assumed invariance
of the global integral. The last two equalities
follow because the matrix is unchanged and the first
equality holds on the entire shift space. The same
conclusions hold for permutations.

Fix a finite box, breakpoints and prime set $P$.
Prescribe a finite list $y_1,\ldots,y_d$ of independent
extensions to be tested, with supports in the box and
breakpoints in the list. For each comparison the supporting coordinates of $y_j$
are disjoint from the union of the supports of the columns
to which it is added. The original supporting sets of two
different $y_j$ may intersect. Take an integer $N\ge1$.
For each $j$ adjoin $N$ fresh copies of the supporting
coordinates of $y_j$, all disjoint.

On this enlarged
box apply Proposition~\ref{addprimes} to obtain $b_p$.
First average $b_p$ over the entire permutation group
of the enlarged alphabet, acting simultaneously on the
columns. Denote the average by $b'_p$. This respects
additivity and the displayed matrix rules, since they
hold on each permuted tuple. In particular columns
required to have equal partition filtrations still do. The upper
bound by $J$ and the joint loss bound by $R$ are
unchanged.

For $m\in\{0,\ldots,N\}^d$ let $Y_m$ be the product
of the first $m_j$ fresh copies of $y_j$ over all $j$,
taking the empty product to be zero. On the initial
box put
\[
 B_p(a)=N^{-d}\sum_{0\le m_j<N} b'_p(a^{(Y_m)}).
\]
Each summand uses one common $Y_m$ on every column
of every block. Hence the extension respects block
sum, the triangular comparison, equality of partition filtrations,
and every change of shifts and coefficients in the
hypotheses. The average is invariant under permutations
of the initial box by extending them trivially. Put
\[
 d_p(a,m)=(\log p)\big(J(a)-b'_p(a^{(Y_m)})\big).
\]
For every $m$ these numbers are nonnegative with
$\sum_{p\in P}d_p(a,m)\le R(a)$. This bound passes
to the average and gives \eqref{entropyheight} by
taking any maximizer on $\mathcal W(a)$.

If $y_j$ is independent of $a$, exchanging its
original support with the next unused copy gives
\[
 b'_p((a^{(y_j)})^{(Y_m)})
              = b'_p(a^{(Y_{m+{\bf e}_j})})
                    \qquad(m_j<N).
\]
The exchange fixes the first $m_j$ fresh copies of $y_j$
and every fresh copy of every other factor. The original
supports of the different $y_i$ may overlap.
Sum the difference along coordinate $j$. Only the
two end values at $0,N$ remain, so
\[
 \sum_{p\in P}(\log p)\,|B_p(a^{(y_j)})-B_p(a)|
                    \le 2R(a)/N .
\]
This estimate uses the two bounds on the weighted sums, with no factor
for the number of primes or other partition filtrations.

Take a cofinal ultralimit over the initial boxes,
breakpoints, prime sets, lists of extensions and $N$,
all ordered by enlargement. Each fixed value is
eventually in $[J(a)-R(a)/\log p,J(a)]$.
For each prescribed matrix comparison, its two arguments
under the same permutation and the same extension still
satisfy the hypotheses of that comparison on the enlarged
box. This is why the comparison survives both averages.
The common factor identity follows by the last bound.
Take each finite sum of losses before
passing to the supremum. A single maximizing matrix
in $\mathcal W(a)$ therefore works for all primes.
\end{proof}

\begin{theorem}[Simultaneous convergence of the prime deficits]\label{primesequence}
Use a countable supply of binary coordinates. Assume the
global hypotheses of Theorem~\ref{freshfactors}, consistency
on enlarging the box, the pair
rule \eqref{normalrank} on comparable chains and the global
rank integral. For the preliminary prime functions and
their comparisons in that theorem it suffices to treat
finite lists of \emph{dyadic} breakpoints, still allowing
all shifts.

In fact the finite averages in its proof can be taken along
one ordinary subsequence. Let $a=(V,x,\beta)$ and let
$a_m$ keep $V,\beta$ and round the levels of $x$ down
to multiples of $2^{-m}$, capped at $m$. Write
$B_{p,m}$ for the finite averages on this grid, setting
$B_{p,m}=J$ outside the finite prime set. Put
\[
 d_{p,m}(a)=J(a_m)-B_{p,m}(a_m),\qquad
 d_p(a)=J(a)-J_p(a).
\]
For every fixed matrix and finite box, uniformly on bounded
sets of levels and shifts, the subsequence satisfies
\[
 \lim_{m\to\infty}\ \sup_a\sum_p \theta_p
                   |d_{p,m}(a)-d_p(a)|=0
 \qquad(0\le\theta_p,\ \theta_p/\log p\longrightarrow0).
\]

The supremum is over the indicated bounded set. The
resulting $J_p$ have all the conclusions of
Theorem~\ref{freshfactors}, including the bound for the
full weights $\log p$.
For bounded levels the convergence above holds in fact
with the supremum over \emph{all} shifts. In particular
the same subsequence gives convergence in \eqref{precision}
uniformly in the coordinate precisions, the variable heights
and the prime, for each fixed matrix.
\end{theorem}
\begin{proof}
At stage $m$ take the first $m$ coordinates and primes,
the whole indicated grid in $[0,m]$, $N=m$ and all the
partition filtrations on subsets of those coordinates with levels in
this grid as the finite list of extensions. Include the
support in the name of each extension.

The extra copies
use fresh coordinates outside this box. Only dyadic
levels occur, also in the products, since the relation
at each height is formed coordinatewise. The functions
on this stage need not agree with those of the next.
For every test in the original box on this grid we have
\[
 0\le d_{p,m}(a),\qquad
 \sum_p(\log p)d_{p,m}(a)\le R(a_m)\le
 C_V:=\sum_b\log\sum_i|V_{bi}|.
\]
The last inequality is the coordinate entropy bound. These
inequalities also hold on rounding an arbitrary input.

There are countably many tests at dyadic levels and
rational shifts. By the displayed bounds choose one
subsequence on which each of their losses converges
at every prime. To extend the convergence, compare two
lists with the same partition chain in each column,
allowing repeated levels and hence collapsed parts of
the chain. For the two lists $x,y$ denote the rounded
filtrations by $x_m,y_m$. If corresponding levels differ
by at most $\delta$, then for every column $i$,
\[
 \|\lambda_{x_i}-\lambda_{y_i}\|_\infty\le\delta,\qquad
 \|\lambda_{(x_m)_i}-\lambda_{(y_m)_i}\|_\infty
       \le \delta+2^{-m}.
\]
Indeed the successive entropy intervals are common to
the two readings of the chain. On each interval the
inverse entropy function equals the corresponding level.
Capping is nonexpanding and rounding down adds at most
one mesh width to the difference.

On the common box
$\Omega$ we therefore have, for $f=J,B_{p,m}$,
\[
 |f(V,x_m,\beta)-f(V,y_m,\gamma)|
 \le r\|\beta-\gamma\|_\infty+
     \tfrac{k}{2}\sqrt{\log|\Omega|}\,(\delta+2^{-m}),
\]
where $r,k$ are the output and column counts.
Indeed the comparison in the proof of
Proposition~\ref{directcolumns} uses only integral changes
on equal tags, the triangular inequality for the two blocks,
additivity, the identity values and domination by $J$.
These hold on the grid. At equal shifts the comparison
with $c=0$ in both directions gives
\[
 |f(V,x_m,\beta)-f(V,y_m,\beta)|
 \le \tfrac12\sum_i\mathbb E|G_{x_{i,m}}-G_{y_{i,m}}|
 \le \tfrac12\sum_i\|\lambda_{x_{i,m}}-\lambda_{y_{i,m}}\|_2
\]
by centering and \eqref{normalrank}. Each difference
uses the law of that pair alone. Monotonicity in the
shifts and common translation give the term
$r\|\beta-\gamma\|_\infty$. Exact invariance under
adjoining an independent factor is not needed here.

Each box has just finitely many chains. Finite nets
of ordered dyadic levels and rational shifts thus give
uniform Cauchy convergence for every fixed $p$, as well
as uniform convergence of $J(a_m)$ to $J(a)$.

Pass to the limit first on each finite prime set. This
gives $\sum_p(\log p)d_p(a)\le C_V$. Consequently the
tail of the weighted absolute differences beyond $P$ is bounded by
\[
                    2C_V\sup_{p>P}\theta_p/\log p.
\]
This proves the asserted convergence for every such
weight on the same subsequence. In particular
$B_{p,m}(a_m)\to J_p(a)$ uniformly also in $p$ by
taking $\theta_p=1$.

Rounding preserves equality of partition filtrations, commutes with
permutation and with addition on disjoint boxes, and
does not change any shift. Indeed at a positive level
$t$ the rounded relation is read at
$2^{-m}\lceil2^m t\rceil$ up to the cap, and is trivial
above it.

Thus block addition, the triangular and matrix
comparisons and each compensated multiplication pass to
the limit, the latter once its prime is included. For
an independent $y$ the average estimate in the preceding
proof is at most $2C_V/m$ with the full prime weights
for $a_m$ and $(a^{(y)})_m$. This proves the common
factor identity.

Finally, for a fixed $a$ choose maximizing weights for
$R(a_m)$ and pass to a convergent subsequence of these
matrices. Testing at any other shift and using continuity
gives a supporting matrix for $J$ at $a$. Its entropy
bounds every finite partial sum of the limiting losses
with weights $\log p$, hence also their supremum.
At the full weights this argument gives an upper bound
on the limit losses. It does not establish convergence
of the sums of absolute differences.

\proofstep{Arbitrary coordinate precisions}
We prove the strengthening. Assume $k\ge1$ and order the
columns so that $\beta_1\ge\cdots\ge\beta_k$. Write
\[
 r_i=\operatorname{rank}_{\Q}(v_1,\ldots,v_i),\qquad
 c_V=\max_{\Delta}\log_2|\Delta|,
\]
where $\Delta$ runs through the nonzero minors of $V$,
including the empty minor. For $T>0$ set $C=2T+c_V$,
$\delta_i=\beta_i-\beta_{i+1}$ for $i<k$, and put
\begin{equation}\label{capshifts}
 \widehat\beta_j=\sum_{i=j}^{k-1}\min(\delta_i,C),\qquad
 D_V(\beta)=r\beta_k+\sum_{i<k} r_i(\delta_i-C)_+ .
\end{equation}

For $f=J,J_p$ and also for the finite averages $B_{p,m}$
on their grids we claim
\begin{equation}\label{shiftloss}
 \left| f(V,x,\beta)-f(V,x,\widehat\beta)-D_V(\beta)\right|
 \le\frac{1}{2T}\sum_j\mathbb E G_{x_j}^2 .
\end{equation}
Here $x$ denotes the actual list used in $f$, rounded
in the finite averages. The minor term allows for the
index of the first $i$ columns in their saturation. For
example, for $V=(p,1)$, zero partition filtrations and shifts $(t,0)$
the two values are $t_+$ and $(t-1)_+$ at the global
place and at $p$, respectively.

First clip every centered global weight at $-T,T$.
The change of the column integral is at most
\[
 \sum_j\mathbb E(|G_{x_j}|-T)_+
 \le (4T)^{-1}\sum_j\mathbb E G_{x_j}^2
\]
by integrating the dimensions added or removed column
by column. If $\delta_i\ge2T$, increasing the first $i$
shifts by $s\ge0$ increases this clipped integral by
$r_i s$. Indeed above the separating level only the first
$i$ columns occur, and below it they are full. The new
interval of length $s$ between these two parts has
constant rank $r_i$.

For the clipped global integral start at $\widehat\beta$,
open each capped gap to its original size and translate
all shifts by $\beta_k$. The total change is $D_V(\beta)$.
Removing the two clippings proves \eqref{shiftloss}
for $J$, hence also for $B_{p,m}$ outside the prime set.

At a prime retained on the grid the value $B_{p,m}$ is an
average of additive functions selected after the two raw
limits. In each summand one appends the same independent
filtration to all columns, including the standard columns.
Thus equal column filtrations remain equal, the ordered
shifts are unchanged, and direct sums remain direct sums.
The identity values, the comparison of admissible endpoints,
the block triangular comparison, the shift rule and prime
compensation therefore hold exactly. The bound by $J$ uses
the independent product identity for $J$. We do not use
this identity for $B_{p,m}$, or prime compensation outside
the retained set.

We give a proof at a retained prime using only matrix
comparisons. Write $f$ for the prime value. If the list
already contains $(v,x,h)$, adjoining $(v,y,b)$ increases
its value by at most
\[
             J((1,1),(x,y),(h,b))-h .
\]
Let $V$ be the old matrix and let its $i$th column
be $v$ with tag $(x,h)$. Append the two tags
$(x,h),(y,b)$. Use the single comparison
\[
 \begin{pmatrix}V&0&0\\0&1&1\end{pmatrix}
 \longmapsto
 \begin{pmatrix}V&0&v\\0&1&1\end{pmatrix}.
\]
Add $v$ times the last output to the first block and
subtract column $i$ from the penultimate column.
Both directions are permitted, since the two columns
used in the subtraction have identical tags and both
endpoints contain the standard columns. Put the last
output and the penultimate column first. The diagonal
blocks are then $1$ and $[V,v]$, both admissible.
Thus, writing $a$ for the initial test,
\[
 h+f(a\text{ with }(v,y,b)\text{ appended})
 \le f(a)+f((1,1),(x,y),(h,b))
 \le f(a)+J((1,1),(x,y),(h,b)).
\]
The two cases $y=0$ and $x=0$ will suffice.

Cut the ordered list at every gap $\delta_i\ge C$.
Write $i_0=0<i_1<\dots<i_b=k$ for the resulting
endpoints, $d_j=r_{i_j}$ and $d_0=0$. Choose integral
output coordinates adapted to all the saturated prefix
spans at these endpoints. This is possible successively,
since the quotient of one saturated span by the preceding
one is torsion free, hence free over $\Z$ by
\cite[Tag~0AUW(3)]{stacks}. Each such quotient map splits, so
a basis at one stage extends to a basis at the next. In block $j$ the columns now have
coordinates only in the first $d_j$ positions. Denote
their components in positions $d_{j-1}+1,\dots,d_j$
by $v_i^\circ$, extended by zero elsewhere.

First adjoin the columns $(v_i,0,\beta_i-T)$ to the
original list. Their total increment is at most
\[
                   L_-=\sum_i\mathbb E(-T-G_{x_i})_+ .
\]
Also adjoin a plain standard basis at a common shift
$-e$ below all the shifts $\beta_i-T-c_V$. It is redundant
by the plain columns on the designated original basis.
Now perform the chosen output change and its inverse
on the extra basis columns simultaneously. Thus both
endpoints are admissible and the value is unchanged.

At each endpoint $i_j$ we can adjoin the first $d_j$
standard columns at shift $h_j=\beta_{i_j}-T-c_V$
without changing the value. Indeed we have all plain
prefix columns at shift $\beta_{i_j}-T$ by copying them at lower
shifts. Their span contains $D$ times each of the first
$d_j$ standard vectors for a nonzero $d_j$-minor $D$
of the original prefix, by the adjugate formula applied
to the corresponding independent columns. 
Indeed let $W$ consist of the independent original columns
and let $P$ select rows with $\det(PW)=D\ne0$. For each
integral $w$ in their rational span,
\[
 W\operatorname{adj}(PW)Pw=Dw,
\]
since $P$ is injective on that span. Apply this before the
coordinate change to the inverse images of the indicated
basis vectors.
For $d_j=0$
there is nothing to adjoin. Write $D=p^a u$ with
$p\nmid u$. Then $a\le c_V$. By compensation, an added
copy of $D e_l$ at shift $\beta_{i_j}-T$ can be replaced
by $u e_l$ at shift $\beta_{i_j}-T-a\ge h_j$.
Also $p^K e_l$ at $h_j$ is available from the common
basis at $-e$ once $h_j-K\le-e$. Copy it at $h_j-K$
and multiply by $p$ with a unit increase of shift at each
of the $K$ steps. B\'ezout's identity
gives $e_l$ at $h_j$.
Keep the common basis at $-e$ during the entire change of
output coordinates. Keep the transformed original columns, their plain copies
from the first adjunction and the common basis at $-e$.
After adjoining the bases for the successive spans, delete
only the auxiliary columns used to construct those bases.
The remaining list lies between the list just before their
construction and the full augmented list, which have equal value. For $d_{j-1}<l\le d_j$ retain $e_l$ at $h_j$.
Every discarded basis column in that direction has the same
plain filtration and a shift at most $h_j$, including the
column at $-e$. It may therefore be copied back by
\eqref{finitecolumnmap} in the limit. This gives equality
in both directions upon deletion.
Let $H$ be the resulting value, and $H^\circ$ the value
obtained by replacing the original
columns and their plain copies by their components
$v_i^\circ$, leaving these new basis columns unchanged.
Each diagonal block contains its own standard basis.
Iterating the block triangular comparison gives $H^\circ\le H$.
Conversely, for $i$ in block $j>1$, the earlier
coordinates support $v_i-v_i^\circ$ with plain tag
at shift $\beta_i+T$, since
\[
             \beta_i+T\le \beta_{i_{j-1}}-T-c_V=h_{j-1}.
\]
Hence from the diagonal list we may adjoin this plain
column freely. Adjoining the same vector with tag $x_i$
at $\beta_i$ increases the value by at most
$\mathbb E(G_{x_i}-T)_+$. Integral column additions
now recover both full columns for each $i$. Thus
\[
  H^\circ\le H\le H^\circ+L_+,\qquad
  L_+=\sum_i\mathbb E(G_{x_i}-T)_+,\qquad
  0\le H-f(V,x,\beta)\le L_-.
\]
These comparisons allow zero-dimensional diagonal
blocks, in which every diagonal column is zero.

The same cuts and coordinates apply to $\widehat\beta$.
Within each diagonal block every shift, including $h_j$,
changes by the same constant when passing from
$\widehat\beta$ to $\beta$. Consequently
\[
 H^\circ(\beta)-H^\circ(\widehat\beta)
 =\sum_j(d_j-d_{j-1})(\beta_{i_j}-\widehat\beta_{i_j})
 =D_V(\beta).
\]
At either argument $f-H^\circ$ lies in $[-L_-,L_+]$.
The error in the difference is therefore at most
\[
 L_-+L_+=\sum_i \mathbb E(|G_{x_i}|-T)_+
 \le \frac1{4T}\sum_i\mathbb E G_{x_i}^2,
\]
which suffices for \eqref{shiftloss}.

Write $M$ for a common bound on $\sum_i\mathbb E G_{x_i}^2$
before and after rounding. For fixed $P,T$ put
\[
 R_T=(k-1)(2T+c_V),\qquad
 e_{p,m}(T)=\sup_{x,\,\|\gamma\|_\infty\le R_T}
       |d_{p,m}(V,x,\gamma)-d_p(V,x,\gamma)|.
\]
The compact convergence just proved gives
$e_{p,m}(T)\to0$ for each $p$. The four occurrences of
$D_V(\beta)$ cancel. By \eqref{shiftloss} and the prime
tail bound,
\[
 \sup_{x,\beta}\sum_p\theta_p|d_{p,m}-d_p|
 \le\sum_{p\le P}\theta_p\big(e_{p,m}(T)+2M/T\big)
     +2C_V\sup_{p>P}\frac{\theta_p}{\log p}.
\]
Take the upper limit in $m$, then let $T\to\infty$
and finally $P\to\infty$. The ordering of the columns
may vary, since $R_T$ is the same for every ordering.

For bounded levels and all sufficiently large $m$ there is no
capping. The equal-shift estimate above gives
\[
 \sup_\beta |J(V,x_m,\beta)-J(V,x,\beta)|
 \le \tfrac{k}{2}\sqrt{\log|\Omega|}\,2^{-m}.
\]
Add this estimate to the preceding bound with $\theta_p=1$.
Since the supremum over $p$ is at most the sum of the absolute
differences, this gives convergence of the prime values uniformly
in $p,\beta$. Apply this to $[V,I_r]$ and $(h,-d)$. The extra
term $\sum_j d_j$ in \eqref{precision} cancels identically.
\end{proof}

\subsection{Constrained images relative to a full observation}
\sectionopening{In this subsection, we give a separate proof that \eqref{indarray}~(\S\ref{boxprod}) passes
to the signed realization. It uses the single grading
for existence of that realization. In place of the
two quotient intervals of \eqref{doublesection} we use
a pair of ordinary flags in each box before grading.}

Let $x_1,\ldots,x_k$ be signed partition filtrations on a finite box
$I$, and let $b_i$ be real. For rational matrices $C,B$
on the same $k$ inputs, with $r\ge1$ output coordinates in $B$, put
\[
 U(t)=\prod_{i=1}^k F_{x_i}(t-b_i),\qquad
 S(t)=B(U(t)\cap\ker C).
\]
Use $U_a,S_a$ for the corresponding expressions with
the nonnegative partition filtrations $x_i^{[a]}$ in the original
system, for sufficiently large $a$.

Write $H_a=aE_I$
in that system. We regard the decreasing family $S_a$
as a flag of mass $r$ by assigning weight $-\infty$
to the missing mass at the lower end. This means
adjoining the full space below all finite steps in
the two-flag calculation. The steps are left continuous
by the rank distance bounds for the finite presentation.
Here is a construction of the joint law for $r>0$.
For $n\ge1$ replace $S_a(t)$ by the full space for
$t\le -n$ and by zero for $t>n$, leaving it unchanged
on $(-n,n]$. Take its ordinary joint law with
$H_a^{\oplus r}$, normalized by $r$. The restrictions
to $(-n,n)\times\R$ agree for all larger truncations,
since on this strip the masses of
$[u,u')\times[v,\infty)$ are the same differences
of two intersection ranks divided by $r$.
These restrictions define a measure on $\R^2$.
Its second marginal is dominated by the probability
law of $H_a$, by increasing the strips to $\R^2$.
Place the difference of the two marginal measures at
first coordinate $-\infty$. There is no loss at
$+\infty$, since
\[
 \dim S_a(t)\le\sum_i\dim F_{x_i^{[a]}}(t-b_i)
       \longrightarrow0\qquad(t\to+\infty).
\]
This gives a probability law with the stated finite
intersection ranks and the full reference marginal.

For $[X:Y]=\dim((X+Y)/Y)$ put
\[
 \begin{aligned}
 L_a(S,v)&=\int_{\R}[S_a(t):H_a(t-v)^r]\dd t,\\
 L(S,v)&=\int_v^\infty\dim S(t)\dd t .
 \end{aligned}
\]

\begin{proposition}[Relative degrees and the limiting rank distribution]\label{relativewords}
Use the nonnegative and signed realizations with their
one-chain Gaussian laws and the global matrix limit
in \eqref{signedlimit}. For every such presentation and
$v\in\R$,
\[
                    \lim_{a\to\infty}L_a(S,v)=L(S,v).
\]
In the pair distribution of $S_a,H_a^{\oplus r}$,
normalized by $r$, let $D_a$ be the first weight minus
the second, with $-\infty$ retained. At every continuity
point $v$ of $\dim S(t)$ we have
\[
       r\Pr(D_a\ge v)\longrightarrow\dim S(v).
\]
\end{proposition}
\begin{proof}
Delete redundant equations of $C$ and clear denominators
by scaling each input column of the stacked matrix.
These changes leave the output subobjects unchanged,
since scalar multiplication by any nonzero rational
preserves each input step.

Write $c$ for the remaining
number of equations. For $d>\max(0,-v)$ use the two
integer matrices
\[
        M=\begin{pmatrix}C&I_c&0\\B&0&I_r\end{pmatrix},
        \qquad M_0=(C,I_c)
\]
with shifts $b_i$ on the original columns, $-d$ on
the first identity and $v$ on the last. On the identity
columns take the zero partition filtration, hence the partition filtration for
$H_a$ after translation. Both tests have their basis
columns. The empty test has value zero.

At level $t$ write $P=H_a(t+d)$ and $Q=H_a(t-v)$,
so $P\le Q$. Project the image for $M$ onto its first
$c$ output coordinates. Its image there is the one for $M_0$ and
its kernel in the remaining coordinates is
\[
              B(U_a(t)\cap C^{-1}P^c)+Q^r .
\]
Consequently $J_a(M)-J_a(M_0)-rv$, with $J_a$ the
nonnegative translated degree, is the integral of
\[
              [B(U_a(t)\cap C^{-1}P^c):Q^r].
\]
Here $rv$ is the degree of the last identity block.
The integrand dominates that for $L_a(S,v)$.

The excess is at most
\[
 \begin{aligned}
  [P^c:C(U_a(t)\cap P^k)]&
   \le [P^k:U_a(t)\cap P^k]\\
   &=\sum_i[P:(U_a(t))_i].
 \end{aligned}
\]
Indeed, in the variables satisfying $Cu\in P^c$,
if $Cu=Cw$ for $w\in U_a(t)\cap P^k$ then
$u-w$ satisfies the exact equations and $Bw\in Q^r$.
Thus the loss is at most the dimension of the remaining
quotient of equation values. For the first displayed
inequality use $C P^k=P^c$ since its columns span the target.
These assertions can equivalently be computed by
taking ranks of images and subtracting ranks of kernels.

Integrating the last sum gives
\[
               \sum_i\mathbb E(-Z_i-d-b_i)_+,
\]
where $Z_i$ is centered normal with variance
$\int\lambda_{x_i}^2\dd h$. Indeed the pair of the
translated partition filtration and the translated zero partition filtration
is on one chain. Their inverse entropy functions
differ by $\lambda_{x_i}$ independently of $a$.
The same proof in the signed space, with the genuine
zero flag in place of $H_a$, gives the identical bound
for the excess over $L(S,v)$.

Both integrals are finite,
also directly by bounding the relative output rank
by the sum of the relative input ranks against $Q$.
For fixed $d$ take the limits of the two matrix degrees
by \eqref{signedlimit}. Then let $d\to\infty$. The
displayed Gaussian errors tend to zero, proving the
first assertion.

By integration in the pair law,
$L_a(S,v)=r\mathbb E(D_a-v)_+$, taking the positive
part to be zero at $-\infty$. For $h>0$,
\[
 \frac{L_a(S,v)-L_a(S,v+h)}h
 \le r\Pr(D_a\ge v)\le
 \frac{L_a(S,v-h)-L_a(S,v)}h .
\]
Let $a\to\infty$ and then $h\downarrow0$.
\end{proof}

\begin{theorem}[Independence of constrained images]\label{relativeindependent}
In addition to the hypotheses of
Proposition~\ref{relativewords}, use the nonnegative
independence and addition rules \eqref{indarray},
\eqref{indweights}. For two presentations $S,T$ as above
on disjoint boxes $I,I'$ with $r,s$ outputs, respectively,
\[
        \dim(S(v)\odot T(w))=\dim S(v)\dim T(w)
                   \qquad(v,w\in\R).
\]
\end{theorem}
\begin{proof}
Make a new presentation on $r$ by $s$ arrays by
taking the sum of the following two subobjects:
\[
              A(t)=\overline{S(t)}+\overline{T(t)} .
\]

Here the first term imposes $S(t)$ independently in
each column and the second imposes $T(t)$ independently
on $(z_{ij})_{j=1}^s$ for each fixed $i$. The variables for the two terms are
disjoint, the equation matrix is block diagonal and
the outputs are added. Thus Proposition~\ref{relativewords}
applies to $A$ on the union of the boxes.

We compute the distribution in that proposition for
$A_a$. Denote by $H'_a$ the translated zero flag of
the second box. In the nonnegative system use the pair
of flags $S_a,H_a^{\oplus r}$ and the pair
$T_a,(H'_a)^{\oplus s}$ with weights $(X,Y)$ and
$(X',Y')$ respectively. Take their probability laws
independently. For the two summands of $A_a$ and for
the translated zero flag on the array, the three
weights on this product grid are
\[
                 X+Y',\qquad Y+X',\qquad Y+Y'.
\]

To justify the first weight, a translated input of
the first presentation on the union adds $H'_a$
to its translation on $I$ by \eqref{indweights}.
At a threshold strictly below the desired one, form
finite sums of products of input steps at $p$ and
second-box steps at $q$, with $p+q$ at least that
threshold. For a finite choice of $q$ use $p$ equal
to the threshold minus $q$.

With $q$ decreasing these
are the opposite chains of \eqref{chainboxmeet}.
A final zero summand with full second step can be
added if necessary. Intersecting with the first
equations therefore imposes them on each term. Applying
$B$ gives the full product with $S_a(p)$ in that term:
the kernel is the corresponding product with the
additional equations $Bu=0$, so \eqref{indarray}
gives surjectivity by subtraction.

Take increasing
finite sums and then left limits in the threshold.
All these operations are continuous for monotone
rank limits. This proves the first weight formula.
Interchange the boxes for the second. The third is
the addition formula for full observations.

The two grids have product increments by the argument
following \eqref{indweights}, applied to the two
coordinate powers with these two sets of conditions.
In detail, every first-box subobject in that calculation
meets every second-box subobject with dimension the
product by nonnegative \eqref{indarray}. This includes
the finite sums of earlier grid terms.

For $r,s>0$ fix $a$. The two pair laws are determined by their
finite upper rectangles together with the reference marginals.
For the first pair one has
\[
 \begin{aligned}
 \Pr(X\ge u,Y\ge v)
  &=r^{-1}\dim\big(S_a(u)\cap H_a(v)^{\oplus r}\big),\\
 \Pr(X=-\infty,Y\ge v)
  &=\dim H_a(v)-\lim_{u\to-\infty}\Pr(X\ge u,Y\ge v).
 \end{aligned}
\]
The second identity follows by continuity from below on the
finite part of the first coordinate. Use the analogous formulas
on the other box and take the product of these same laws for
all thresholds and meshes.
If either output arity is zero, the dimension identity is immediate.
Indeed on a common refinement the normalized increments
of the array are the products of the two normalized
increments, and coarsening sums the corresponding
increments. This also gives consistency when several
levels of the reference flag occur in the same calculation.

For precision in the limiting argument take
$G_n=2^{-n}\Z\cap[-n,n]$ and write $H'_a(q)$ for the
second reference step. For fixed $a,t$ form
\[
 D_n(t)=\sum_{p,q\in G_n,\ p+q>t} S_a(p)\odot H'_a(q).
\]
Let $D_n(t)$ act separately on each of the $s$ columns
of the array, and put
\[
 D'_n(t)=\sum_{\substack{p,q\in G_n\\p+q>t}}
       H_a(p)\odot T_a(q).
\]
Let $D'_n(t)$ act separately on each of the $r$ rows.
With the identifications of the two array spaces by
transposition, set
\[
 A_n(t)=D_n(t)^{\oplus s}+(D'_n(t))^{\oplus r}.
\]
For the reference use $rs$ copies of the corresponding
sum with $H_a(p),H'_a(q)$.
Denote this reference approximation by $R_n(t)$ and let
$R(t)$ be the exact
reference at level $t$. Then
\[
 A_a(t+)\le\bigvee_n A_n(t)\le A_a(t),\qquad
 R(t+)\le\bigvee_n R_n(t)\le R(t).
\]
Indeed for fixed $q$ only the smallest eligible $p$ is
needed. As $q$ decreases these $p$ increase, so
\eqref{chainboxmeet} applies before taking the image.
At any level $t+\epsilon$, $\epsilon>0$, each pair of
finite levels in the input sum can be rounded down to
dyadics with sum still greater than $t$. Increasing
joins commute with the fixed equations and images by
continuity in the finite rank metric. This proves the
lower inclusions. The upper inclusions follow from
the defining inequalities on the levels.

Outside a countable set of $t$ the two bounds in
each comparison agree, also with $t-v$ in the
reference comparison. At finite $n$ compute the rank
of $A_n(t)+R_n(t-v)$ and subtract the rank of $R_n(t-v)$
by the product increments. Passing separately to the
two limits gives, for almost every $t$,
\[
 \frac{[A_a(t):R(t-v)]}{rs}
  =\Pr\big(\max(X+Y',Y+X')>t,\ Y+Y'\le t-v\big).
\]
Indeed the dyadic tests exhaust the strict half planes,
and a missing weight $-\infty$ passes no first test.
Integrating in $t$ by Tonelli gives
\[
 L_a(A,v)=rs\,\mathbb E(\max(X-Y,X'-Y')-v)_+ .
\]
The negatives of the left derivatives in $v$, divided by $rs$, recover the closed upper
tails at every finite threshold. The mass at $-\infty$
is the remaining mass.

For any common continuity point $t$ of the three signed
rank functions, Proposition~\ref{relativewords} and
independence give
\[
 \frac{\dim A(t)}{rs}
   =1-\left(1-\frac{\dim S(t)}r\right)
        \left(1-\frac{\dim T(t)}s\right).
\]
Take common continuity points increasing strictly
to any prescribed level. Left continuity gives the
formula there even at an atom. The dimension formula
for the sum defining $A$ now gives the assertion at
equal levels. Independent translations of the shifts
in the two lists give arbitrary $v,w$. In particular
one may take any fixed levels for the separate input
steps. Rank continuity gives the identity on the closure.
\end{proof}

\paperpart{The four-variable tensor estimate}\label{part:four}

\section{The quantitative four-point alternative}\label{cross1}
\sectionopening{In this section, we use the notation of Section~\ref{ambient}
to study \eqref{crossingineq}. We derive two simultaneous
approximation statements and prove their incompatibility in
Section~\ref{balance}.}

\subsection{A cubic threshold}
\sectionopening{In this subsection, we impose a cubic bound on the threshold in \eqref{ordercriterion}~(\S\ref{duality}). Proposition~\ref{oneprecision} computes the two resulting exponents from finite counts.}

Write $\preceq_3$ for the order $\preceq_{\rm a}$ with
the additional uniformity that for fixed tensors and count
exponent $\eta>0$ the threshold at accuracy $\exp(-Cn)$
is at most $K_\eta C^3$, $C\ge1$. Call the corresponding
valuations cubic. Since fewer comparisons are required,
every admissible valuation is cubic. The separation proof
in Section~\ref{duality} works for $\preceq_3$ as well.

We check the uniformity in the threshold.
\begin{itemize}
\item In all binary conversions the additional factor in the count is a
fixed polynomial in $n$ and $C$, since the number of
legs is fixed. When $n\ge K C^3$, such factors fit any
fixed positive margin in the count exponent by increasing $K$.
\item Composition and tensoring replace $C$ by $aC+b$
with fixed positive constants. For a power $j\ge\alpha n$
in Lemma~\ref{ordertwosums} the sufficient condition
$j\ge K((aC+b)/\alpha)^3$ holds by increasing the
constant for $n$.

The branch $j<\alpha n$ only uses
binary conversion and the fixed margin in the count exponent.
\item In \eqref{ordercriterion} the block length is
chosen from the count exponent alone. Hence the condition
on $\lfloor n/m\rfloor$ also has a cubic threshold.

Indeed, for $n\ge2m$ one has $\lfloor n/m\rfloor\ge n/(2m)$.
If the comparison for $S^m,\Delta_J T^m$ has threshold
$K C^3$ at the chosen count exponent, then
\[
 n\ge 2m\max\{1,K(8m)^3\}C^3
 \quad\Longrightarrow\quad
 \lfloor n/m\rfloor\ge K\big(4m(C+1)\big)^3 .
\]
The remaining suffix has bounded length for this fixed $m$.
The remaining separation argument concerns the resulting
order and uses no further increase of the threshold.
\end{itemize}
There is one further quantitative point in the extension
of the position set.

In \eqref{oldcompare} the tensor $D$
depends on $L$, so the threshold constant may depend on
$L$. With $L$ fixed, the initial comparison is requested
at power $Ln$, exponent $\eta/(3L)$ and accuracy
$C+2+\eta$. Hence it suffices to have
\[
   n\ge L^{-1}K_{\eta/(3L)}(3+\eta)^3 C^3 .
\]
The number of conversions is at most $(Ln+1)^h$
per initial contraction. The converted signed contractions
of $D^n$ have entries bounded by $\exp(c_D n)$, so at
most $1+\lceil(C+2+\eta+c_D)n/\log2\rceil$ binary
places suffice for each multiplier.

For example take $c_D=\log\sum_x|D(x)|$ and put
\[
 A=(L+1)^h\big(2+(3+\eta+c_D)/\log2\big).
\]
Since $D$ is nonzero and integral, $c_D\ge0$. The
absolute value of an entry of a signed contraction is
at most the sum of the absolute entries of $D^n$.
The extra factor in the count is at most $An^{h+2}$
when $n\ge C^3\ge1$. Indeed $Cn\le n^2$.
Using $\log n\le\sqrt n$, we have
\[
 An^{h+2}\le\exp(\eta n/3)
 \quad\text{for}\quad
 n\ge\big(3(\log A+h+2)/\eta\big)^2 .
\]
There were at most $\exp(\eta n/3)$ initial contractions,
so the total count is at most $\exp(2\eta n/3)$.
Before conversion the scalar on each group of fixed
counts is cancelled exactly. The remaining error is at most
\[
 \exp(-(C+2+\eta)Ln)
 +\exp(2\eta n/3)\exp(-(C+2+\eta)n)
 \le\exp(-Cn).
\]
Thus the maximum of $1$, the displayed count threshold
and $L^{-1}K_{\eta/(3L)}(3+\eta)^3$ is a valid coefficient
of $C^3$ in \eqref{oldcompare}.

Only after applying
monotonicity to this comparison is $L$ sent to infinity
in \eqref{oldbound}. There is no uniformity in $L$
to establish. The proof of \eqref{extendedcost} now
uses only transitivity, tensor stability and
Lemma~\ref{ordertwosums}, already checked above.

In the subsequent position extensions, metric limits and
rescalings of Sections~\ref{segments}--\ref{flatplane}
each required comparison is preserved separately, since
it is an inequality of values on a fixed pair of tensors. Thus a strict violation of \eqref{treefour} for a cubic valuation
gives a cubic valuation on the Euclidean plane by
Proposition~\ref{gapplanarvaluation}. The hypothesis of that
proposition is the given violation itself.

For Section~\ref{crossconclusion} we now pass from a
failure of approximation along one sequence of powers
to an inequality for a single valuation.

\additionalresult
\begin{proposition}[Separation at a sequence of powers]\label{failedpowers}
Fix $b>1$ and nonzero integral tensors $S,T$ on a nonempty
finite set of positions. For positive integers $m_i$ and real $R_i$ assume
\[
 m_i\longrightarrow\infty,\qquad R_i\ge1,\qquad
 m_i/R_i^3\longrightarrow\infty .
\]
For each $i$ suppose there is a $\theta_i\in\R$ such that
every sum $U$ of at most $b^{m_i}$ signed dyadic contractions
of $T^{m_i}$ satisfies
\[
 \max_x\|\theta_i S^{m_i}(x)-U(x)\|_{\R/\Z}>\exp(-R_i m_i),
\]
where $x$ ranges over tensor entries. Then some cubic valuation
on these positions satisfies
\begin{equation}\label{powerseparate}
             F(\Delta_2)\le\log 2,\qquad F(S)-F(T)\ge\log b .
\end{equation}
Here the positions are assigned by the identity.
\end{proposition}
\begin{proof}
Use $\nu$ of Section~\ref{duality} for the cubic
order. We claim $\nu_{T^a}(S^a)\ge b^a$ for every
integer $a\ge1$. Otherwise, for some fixed $a,J\ge1$,
\begin{equation}\label{powercount}
 S^a\preceq_3\Delta_J T^a,\qquad \log J<a\log b .
\end{equation}
Put $\epsilon=(a\log b-\log J)/2$ and write
$m_i=a l_i+r_i$, $0\le r_i<a$. Since $R_i\ge1$,
\[
 \frac{l_i}{(4a(R_i+1))^3}\longrightarrow\infty .
\]
Thus the comparison in \eqref{powercount} at power $l_i$ is available with
count exponent $\epsilon$ and accuracy exponent
$4a(R_i+1)$, simultaneously for all multipliers.

Choose a nonzero entry $c_i$ of $T^{r_i}$, taking
$c_i=1$ if $r_i=0$. For each output coordinate $x$ of
$S^{r_i}$ use the multiplier $\theta_i S^{r_i}(x)/c_i$.
Write $c_i=T^{r_i}(y^*)$. For each
$\tau\in[J]^{l_i}$ take the matrices
\[
 \widehat A_v((u_v,u'_v),(y_v,y'_v))
 =A_v(u_v,(\tau,y_v))\,
       1_{u'_v=x_v}1_{y'_v=y_v^*}.
\]
Use the original dyadic coefficient for each $\tau$.
All nonzero source entries have a common diagonal
word $\tau$. Thus summing these contractions gives
the original contraction times $c_i1_{u'=x}$.
The sum over the residual $x$ leaves just one
approximation error at each output, multiplied by
the integer $c_i$. No additional error occurs on
opening the diagonal.
The total count and maximum error are bounded respectively by
\begin{equation}\label{powerrules}
 \begin{aligned}
 D(S)^a\exp((\log J+\epsilon)l_i)&<b^{m_i},\\
 \max(1,\|T\|_\infty)^a\exp(-4a(R_i+1)l_i)
        &\le\exp(-R_i m_i)
 \end{aligned}
\end{equation}
for all large $i$, where $D(S)$ is the number of entries of
$S$. Indeed $a\log D(S)<\epsilon l_i$ and
$m_i\le 2al_i$ eventually. This contradicts
the hypothesis and proves the claim.

To obtain a valuation at this endpoint put
\[
 p_j(W)=b^{-j}\nu_{T^j}(S^jW),\qquad
 f_N(W)=\frac{\sum_{j=0}^N p_j(W)}
                   {\sum_{j=0}^N p_j(\mathbf1)}.
\]
The denominator is at least $N+1$. The functions $f_N$
are normalized, increasing for the cubic order and
subadditive by Lemma~\ref{ordertwosums}. Hence
$1\le f_N(W)\le D(W)$ for every nonzero $W$, by entrywise
decomposition and restriction to a nonzero entry.
By \eqref{ordertensor} for this order,
\[
 b p_{j+1}(TW)\le p_j(SW),\qquad
 b f_N(TW)\le f_N(SW)+\frac{b p_0(TW)}{N+1}.
\]
Any coordinatewise limit point therefore satisfies
$f(SW)\ge b f(TW)$ for all $W$.

The normalized subadditive functions increasing for the
order and satisfying these inequalities form a nonempty
compact convex set in the product of the indicated intervals,
with value zero prescribed at zero. For $U\ne0$ the map
$f(W)\mapsto f(UW)/f(U)$ preserves the set by tensor
stability and substitution of $UW$ for $W$.
Impose subadditivity on arrays of the same shape.
The functions are invariant under legwise reindexing
by mutual restriction, so their restrictions to nonzero
arrays descend to the commutative monoid of such
arrays modulo reindexing. The value at zero remains
fixed separately. We may take $U=\mathbf1$ as the
initial element in Lemma~\ref{ordertilt}.
That lemma gives a multiplicative $\phi$.
Its logarithm after grouping at the assigned positions
gives $F$, with zero assigned to the zero tensor. Rational
coefficients are allowed by clearing denominators, since
nonzero scalar multiples are mutual restrictions.

For an assignment of legs to positions, group the legs in each
fibre and insert singleton indices at the unused positions.
Multiplying the signed matrices within a fibre gives a signed
matrix on it, with the same count and error. Hence the grouped
comparison holds at the original threshold. Successive groupings
differ from their composite only by reindexing. A nonzero tensor
with all legs at one position is mutually restrictive with
$\mathbf1$.

For the addition rule, group the words in $(A+A')^m$
by the number $j$ of occurrences of $A$. At fixed $j$
their sum is a restriction of $\Delta_{2^m} A^j(A')^{m-j}$
by assigning distinct diagonal indices to the words and
permuting locally. The diagonal is on the original legs
before grouping. Thus for nonzero summands
\[
 \phi(A+A')^m\le(m+1)\phi(\Delta_2)^m
                       \max(\phi(A),\phi(A'))^m .
\]
Taking $m$th roots and passing to the limit gives the
required rule. Since $\phi(\Delta_2)\le2$ and
$\phi(S)\ge b\phi(T)$, this proves \eqref{powerseparate}.
\end{proof}\endgroup

If the $R_i$ are bounded, the same conclusion holds for
an admissible valuation. Use the unrestricted order throughout
and the fixed accuracy exponent $4a(1+\sup_i R_i)$.

Now let $S,T$ be arbitrary nonzero integral tensors on the
same nonempty finite set of positions, with the identity
assignment. For positive integers $q,n$ let $N(q,n)$ be the least
\emph{positive} number of signed dyadic contractions of
$T^n$ needed to approximate $2^{-qn}S^n$ modulo integers
to within $2^{-2qn}$. Allow zero contractions for padding.
Set $A(q,n)=n^{-1}\log N(q,n)$ and
\begin{equation}\label{twocounts}
 \lambda_{\rm a}=\sup_{q\ge1}\limsup_{n\to\infty} A(q,n),
 \qquad
 \lambda_3=\lim_{K\to\infty}\ \sup_{q\ge1,\ n\ge Kq^3} A(q,n).
\end{equation}

For fixed $q,n$ the minimum can be found with a finite
denominator bound. Fix a nonzero entry $c$ of $T$.
At each output $x$ truncate the fractional part of
$2^{-qn}S^n(x)/c^n$ to $\lceil2qn+n\log_2|c|\rceil$
binary places. For each digit equal to one, select $c^n$
in the input and impose the coordinate indicator of $x$
in the output. The integer part times $c^n$ is integral
and the error is at most $2^{-2qn}$. Thus we need at most
\[
 K=D(S)^n\left\lceil 2qn+n\log_2|c|\right\rceil
\]
terms, where $D(S)$ counts entries. Put
$g_0=\max\{1,\lceil\log_2(K\|T\|_1^n)\rceil\}$.
In any list of at most $K$ terms one of the $K+1$ disjoint
intervals
\[
 (H,H+g_0],\qquad H=2qn+jg_0,\quad 0\le j\le K,
\]
contains no denominator exponent. After multiplication by
$2^H$, the discarded terms above $H$ have absolute sum at
most $K\|T\|_1^n2^{-g_0-1}\le1/2$ at every entry.
The residual after retaining the other terms and the original
integer correction is integral, with absolute value at most
$2^{H-2qn}+1/2$. Thus its absolute value is at most
$2^{H-2qn}$. Padding by zero terms if necessary, we may
therefore restrict all denominator exponents to
$[0,2qn+Kg_0]$ without changing the minimum.

The second supremum is nonincreasing in $K$.
Both numbers are finite by the preceding bound on
the count, since $q\le n$ eventually in either range.

\additionalresult
\begin{proposition}[A single multiplier for each precision]\label{oneprecision}
For $\star={\rm a},3$ we have
\begin{equation}\label{countdual}
 \lambda_\star=\max_{h_F\le1}\big(F(S)-F(T)\big),
 \qquad
 S^a\preceq_\star\Delta_J T^a
     \quad\Longleftrightarrow\quad \log J\ge a\lambda_\star
 \qquad(a,J\ge1),
\end{equation}
where $F$ has the indicated order and $h_F=F(\Delta_2)/\log2$.

\end{proposition}
\begin{proof}
First fix $0<\eta<\lambda_\star$. For the unrestricted
order choose one $q$ with $\limsup_n A(q,n)>\eta$
and take arbitrarily large $m_i$ with $A(q,m_i)>\eta$.
For the cubic order choose $q_i,m_i$ with
$m_i\ge i q_i^3$ and $A(q_i,m_i)>\eta$.
With $q_i=q$ in the first case, put
\[
 R_i=2q_i\log2,\qquad \theta_i=2^{-q_i m_i},\qquad b=\e^\eta.
\]
Then $m_i/R_i^3\to\infty$. Apply \eqref{powerseparate},
using the bounded case just proved for the first order.

The normalized family is compact for either order.
Prescribe the value zero on zero tensors. After grouping
at the fixed positions, each nonzero array with $D$ entries
is a restriction of $\Delta_D$, whence its value lies
in $[0,\log D]$.
All valuation identities
and inequalities are closed in the product of these
intervals, including monotonicity for every fixed
comparison. Thus the maximum is at least $\lambda_\star$.
For $\lambda_\star=0$ use the zero
valuation. Hence any comparison on the left in
\eqref{countdual} gives $\log J\ge a\lambda_\star$,
by the value of the diagonal.

Conversely suppose $\log J\ge a\lambda_\star$. Write
$n=am$ and fix a count exponent $\epsilon>0$ and
accuracy exponent $R\ge1$ for the comparison at power $m$.
Choose an integer $b_0\ge1$ with
$\|S\|_\infty,\sum_x|T(x)|\le2^{b_0}$. Put
\[
 q=b_0+3+\lceil R/\log2\rceil,\quad M=2^{qn},\qquad
 u=\lfloor M\{\theta\}\rfloor .
\]
For the sum $P$ defining $N(q,n)$ choose an integral
array $Z$ with $\|M^{-1}S^n-P-Z\|_\infty\le M^{-2}$.

Then
\begin{equation}\label{multipliertransfer}
 \|\{\theta\}S^n-u(P+Z)\|_\infty
 \le M^{-1}(2^{b_0 n}+1)\le\tfrac14\e^{-Rm}.
\end{equation}
Expand $u$ in binary, dropping integral terms. This gives
at most $N'=qn N(q,n)$ terms, with
\[
 N(q,n)\le\exp((\lambda_\star+\epsilon/(3a))n)
             \le J^m\exp(\epsilon m/3).
\]
For the first order the threshold may depend on $q$.
For the second it suffices that $m\ge K q^3$ with $K$
independent of $q$, by \eqref{twocounts}.

Each signed contraction is bounded by $2^{b_0 n}$.
Discard terms with denominator $2^h$ for
\[
 h>H=\left\lceil b_0 n+\log_2 N'+(Rm+\log4)/\log2\right\rceil .
\]
They contribute at most $\e^{-Rm}/4$ in absolute value.
At each remaining $h$ group at most $J^m$ terms at a time.
Use one distinct common index of $\Delta_J^m$ per term
of the group. On that index use its local matrices at
every leg, setting unused sectors to zero.

This realizes
the whole group by one signed contraction of
$(\Delta_J T^a)^m$ with denominator $2^h$.
The total count is at most
\[
 H(1+N'/J^m)\le H(1+qn\exp(\epsilon m/3))
                 \le\exp(\epsilon m).
\]
Indeed $q=O_{b_0}(R)$, and $q\le n$ eventually in both
ranges, so $H=O_{a,b_0,J,\epsilon}(n^2)$. In the cubic
case all bounds hold for $m\ge K'_\epsilon R^3$. Thus
the comparison holds, including at equality.

Finally
take $J=\lceil\exp(a\lambda_\star)\rceil$ and let
$a\to\infty$ to obtain the upper bound for the maximum.
This proves \eqref{countdual} directly from the finite
counts and Proposition~\ref{failedpowers}.
\end{proof}\endgroup

\subsection{A local approximation under failure of the bound}
\sectionopening{In this subsection, we deduce the local decomposition \eqref{threecolors} from the negation of \eqref{crossingineq}~(\S\ref{ambient}).}

Assume the negation of \eqref{crossingineq} with its
quantifiers in Input~\ref{crossing}. For all sufficiently
large $u$ there is a decomposition on $D_u^4$
\begin{equation}\label{threecolors}
 X_u=L_0+L_1+L_2,\qquad L_2\in2\Z,\quad
 \|L_1\|_1\le 2^{-1100u},\quad
 \max(\|L_0\|_1,\|L_2\|_1)\le2^{8u},
\end{equation}
where $L_0$ is a sum of $J\le2^{u/100}$ rational
contractions of the four-cycle, each with edge log sizes
in base two $p,p,u-p,u-p$ in the order $i,j,k,b$
of \eqref{cycletensor}, so equal sizes occur on opposite
edges.

Here $\|\cdot\|_1$ sums
absolute entries. Indeed take $C=1106$ in the failed
bound and multiply the approximation by $2^{Cu-1}$.
Terms with nonnegative resulting exponent of two are
integers and disappear modulo one. The result approximates
$X_u/2$ modulo one to within $2^{-Cu-1}$. Double it
and separate the even correction. Each remaining
contraction has absolute entries at most $2^{2u}$
after doubling. Summing over the $2^{4u}$ inputs gives
the bounds for large $u$. All entries are rational.

\subsection{Placing the grid in a fixed set of positions}
\sectionopening{In this subsection, we place the side midpoints in a fixed finite set while controlling the weighted sum of lengths in \eqref{gridplace}.}

Take $\kappa=100$. For an integer $h\ge1$ put
$g=\kappa h$ and consider a square grid of $g^2$ cells
of side $1/h$. Put a four-leg tensor in each cell,
with its legs at the side midpoints in cyclic order.
Contract equal letters on shared sides.

If every cell
is $X_u$ the output connects opposite boundary letters
on each horizontal line and each column by equality, with unique
internal filling. Group each $h$ successive letters on
a side at the midpoint of their unit interval. Denote
the resulting $4\kappa$ boundary positions by $\lambda$.
The lengths of opposite connections are $\kappa$.

There is a fixed finite set $\Lambda$ of planar points,
containing these positions and of diameter at most
$4\kappa+8$, with the following property. Given arbitrary
nonnegative loads on the four cycle edges in each cell,
one can send the side midpoints to $\Lambda$ so that
\begin{equation}\label{gridplace}
 \sum_e w_e\,\operatorname{length}(e)
                \le\frac1{\sqrt2 h}\sum_e w_e ,
\end{equation}
and the boundary images are within distance $3$ of their
assigned positions.

To see this use coordinates along the
two unit diagonals of the square. Every cycle edge is
parallel to one of these axes and has length $1/(\sqrt2 h)$.
Round each coordinate $t$ to $\lfloor t+U\rfloor$ with
a common uniform $U$ for that axis.

On each such segment
the expected distance equals its length by monotonicity
and unbiasedness. Take a choice at most the expected
total load. Rounding moves a point by at most $\sqrt2$.
All rounded points lie in a fixed bounded part of the
rotated integer lattice, proving the claim.
\subsection{Suppressing the errors and grouping the surviving terms}
\sectionopening{In this subsection, we combine \eqref{threecolors} with the placement bound \eqref{gridplace} to control the error in the boundary tensor.}

For this construction it suffices to fix one $u\ge500$
admitting a sum with $J\le2^{u/100}$ and error at most
$2^{-2212u}$ for the multiplier $2^{-1106u}$.
Fix such a sum throughout. In \eqref{threecolors} at least
one term remains in $L_0$, since $X_u$ takes the value
one and $L_2$ is even. The constants in the following
comparison may depend on this decomposition. Write $C\ge1$
for the accuracy exponent of the cubic order, independently
of the fixed multiplier.

To achieve accuracy
$\exp(-Cn)$ for the $n$th power of the boundary tensor
with one letter per unit interval, take
\[
 h=\lceil C\rceil,\qquad k=\lceil n/h\rceil,\qquad
 N=k(\kappa h)^2,\qquad d=\lfloor N/100\rfloor .
\]
Use $k$ copies in every cell and retain $n$ of the $hk$
boundary letters in each group, setting the unused letters
to zero at both ends. The target is the power of
$2\kappa$ independent opposite equalities. For the
arbitrary real multiplier keep its fractional part
rounded down to $d$ binary places, incurring error at most
$2^{-d}$ since the target is zero or one. Write the rounded
multiplier as $b/2^d$.

Regard the contraction as a multilinear expression in
$N$ slots. Expand first using $X_u=(L_0+L_1)+L_2$.
The sum of terms with at least $d$ copies of $L_2$
is divisible by $2^d$ entrywise. Indeed replace the
remaining factors $L_0+L_1$ by $X_u-L_2$, which is
integral. Thus these terms disappear after multiplication
by $b/2^d$ modulo integers. Only now expand the remaining
factors separately. Terms with at least $d$ copies of
$L_1$ have total absolute contribution bounded by
\[
              3^N\,2^{8uN-1100ud}.
\]
For each term the product of the entrywise $1$-norms
bounds each contracted entry, by dropping all matching
conditions in the absolute sum. Since $N\ge10^4 Cn$,
the two errors together are $<\tfrac12\e^{-Cn}$ for
all sufficiently large $n$. This order of expansion
avoids multiplying an integer error by an uncontrolled
rational coefficient.

To group the remaining terms, record the three counts in each cell. For the local
sum over words with those counts, record also $P$, the
sum of the $p$ parameters of the $L_0$ terms in that
cell. There are at most
\[
             \big((k+1)^3(uk+1)\big)^{(\kappa h)^2}
\]
lists of these data. Within one local list let $l$ be
the number of $L_0$ occurrences. For either other tensor
one can use a cycle with an average of $u$ bits per edge. Here only the total edge bit count matters. Use a path
of three edges with bit counts $u,2u,u$ and zero on the
fourth. The endpoints send their letters to their
neighbours. One middle vertex sends both its letters
to the other, which evaluates the array. This uses
$4u$ bits in total.

Permute internal factors separately on each edge.
For fixed $P,l$ the sizes of the four edge alphabets
are fixed, since the good factors use $P,P,ul-P,ul-P$
bits. Sum the at most $3^kJ^l$ local choices by adding
a common choice to three edges forming a spanning tree,
requiring equality of incident choices. The local
contraction is then one contraction with sum of log
sizes in base two at most
\[
          2uk+2u(k-l)+3k\log_2 3+3k\log_2 J .
\]
For $u$ sufficiently large the last two terms together
are at most $0.04uk$. Fewer than $2d$ slots in all cells
are exceptional. Hence the total contribution before placement
is at most $2.08uN$ bits.

Apply \eqref{gridplace} with the log sizes as loads.
At each shared side the two local maps can be contracted
at the same position. Transport the boundary letters to
the prescribed positions with contribution at most $12\kappa hku$
in bit units times length. The total in natural logarithms
times length is bounded by
\[
       (\tfrac32\kappa^2+12\kappa)hk u\log 2 .
\]
The remaining network is obtained from pair diagonals
between positions by local rational maps. Factors at equal
positions can be absorbed locally.

The matrices may be taken
with a common denominator at each position and with absolute
numerators and denominators at most $\exp(O_u(N))$.
Indeed there is a finite list of local arrays for fixed
$u$. Clear a common denominator per slot, tensor the
maps, and use the sum of the log sizes to bound the
number of contracted entries. The tree choice uses only
zero and one outside the selected maps.
\subsection{Excluding a cubic plane}
\sectionopening{In this subsection, we exclude the planar configuration that would violate the four-point inequality \eqref{treefour}.}

On $\Lambda$ take a tensor $B$ which is the direct sum
over ordered pairs $e=(v,w)$ of distinct positions of
\[
           D_{\{v,w\}}\big(\lceil\exp(u/d_e)\rceil\big),
              \qquad d_e=|v-w|.
\]

Write $A$ for the opposite equalities on the prescribed
boundary positions with alphabet $D_u$, and singleton legs
elsewhere. We claim
\begin{equation}\label{cubefail}
                        A\preceq_3 B^{12000}.
\end{equation}
For each fixed list in the preceding construction group
all the edges having the same ordered endpoints into
one alphabet of size $m_e$. It takes at most
$\lceil d_e\log(m_e)/u\rceil$ copies of $B$ to supply
it by sector projection and restriction.

The total
number is bounded by
\[
 |\Lambda|^2+(\tfrac32\kappa^2+12\kappa)hk\log 2
                  \le12000n
\]
for $n\ge K C^3$ with sufficiently large $K$, since
$hk\le n+h$, $h\le2C$ and $\kappa=100$. Unused copies
can be contracted to one.

To verify the threshold, the log of the number of lists
is $O_u(C^2\log(2n))$. Given $\eta>0$ this is at most
$\eta n/3$ for $n\ge K_\eta C^3$ by increasing $K_\eta$,
using $C^2\le(n/K_\eta)^{2/3}$. The rational contractions
from each list can be converted to signed contractions
with coefficients $2^{-j}$ modulo integers by binary
expansion. More precisely clear the denominators into
one external scalar and expand the integer matrices
in signed binary digits.

The resulting count per list
is polynomial in $N$ since $\Lambda$ is fixed. Each
signed contraction of $B^{12000n}$ has integral entries
of size at most $\exp(O_u(n))$. Reduce every external
scalar, including the rounded multiplier, modulo one.
For each external scalar use
\[
 t=\left\lceil
 \frac{(C+2\eta/3+12000\log\|B\|_1)n+\log 2}{\log 2}
 \right\rceil
\]
binary places of its fractional part. The total rounding
error is at most
$\exp(2\eta n/3)\|B\|_1^{12000n}2^{-t}
 \le \tfrac12\exp(-Cn)$.
Here $t=O_{u,\eta}((C+1)n)$ for sufficiently large $K_\eta$.
This last polynomial factor fits the remaining margin,
as $N=O(Cn)$. This proves \eqref{cubefail}.

If a cubic plane valuation existed, restrict it to this
fixed set of positions. Let $g_\Lambda$ be its value on
the full binary diagonal divided by $\log2$. The pair
formula and the sum inequality give
\[
 F(A)=2\kappa^2u\log2,\qquad
 F(B)\le u+(4\kappa+8)\log2+g_\Lambda\log|\Lambda|^2 .
\]
For the latter bound expand a high power as a sum of
sector words and use binary addition in a balanced tree,
then divide by the power.

By \eqref{cubefail} we would
have $F(A)\le12000F(B)$ for arbitrarily large $u$.
This contradicts $20000\log2>12000$. Thus failure
of Input~\ref{crossing} implies that every cubic valuation
on any finite position set has a metric satisfying
\begin{equation}\label{treefour}
 d(a,c)+d(b,d)\le
       \max\{d(a,b)+d(c,d),d(a,d)+d(b,c)\}.
\end{equation}
Indeed otherwise restriction to those four positions and
the metric construction would give the excluded plane.
\subsection{Two consequences of the tree inequality}\label{routing}
\sectionopening{In this subsection, we use \eqref{treefour} to construct the signed contractions of Proposition~\ref{tworoutes} for a cycle and for translations.}

For a directed multigraph $\Gamma$ with $l_e$ bits on
each edge define a signed contraction to be
\[
       T(x)=\sum_{y\in\prod_e D_{l_e}}
                 \prod_v A_v(x_v,(y_e)_{e\ni v}),
                \qquad A_v\in\{-1,0,1\}.
\]

It is a signed restriction of the product of the
corresponding pair diagonals, with the natural convention
of using a single summed index at a loop. Write
$\mathcal D(f,\mathcal T;J,L,H,s,z)$ for a representation
\begin{equation}\label{dyadicexp}
 f=\sum_{j=1}^J 2^{h_j}T_j+2^{-L}E+2^H Z,\qquad
 -L\le h_j<H,\quad T_j\in\mathcal T ,
 \qquad |E|\le2^{L-s},\quad |Z|\le2^z ,
\end{equation}
where $h_j,E,Z$ are integral, the last two entrywise.
All lengths below are integers. Take $n,C,C'$ positive
integral and $\nu,k_0$ nonnegative integral.

\begin{proposition}[Dyadic expansions for a cycle and a permutation]\label{tworoutes}
If \eqref{treefour} holds for all cubic valuations then
the following statements hold.
\begin{enumerate}
\item For every integer $\rho\ge1$ there is $n_0$ such
that for $C,C'\ge1$ and $n\ge n_0(C+C')^3$,
\[
 \mathcal D(X_n,\mathcal T_{\rm cyc};
      2^{\lfloor n/\rho\rfloor},(C+5)n,C'n,Cn,5n)
\]
holds. The class is the four-cycle with lengths
$l,l,n-l,n-l$ as in \eqref{cycletensor}, before division,
allowing $l$ to vary with the term.
\item Given $\nu,k_0$ there are $k\ge k_0$ and a spanning
list $g_1,\ldots,g_D$ of $\mathbb F_2^k$ with
$D^\nu\le2^k$. One may take $\beta=D$ and edge length
$5n$ on each directed edge $(v,v+g_i)$.

For some $n_0,b$,
all $C,C'\ge1$, $n\ge n_0(C+C')^3$, and every permutation
$\pi$ of the vertices, one has
\[
 \mathcal D(f_\pi,\mathcal T_{\rm graph};
             (C+C'+b)n,(C+b)n,C'n,Cn,bn).
\]
Here
\[
 x_v=(u_v,w_v)\in D_{\beta n}^2,\qquad f_\pi(x)=\prod_v\mathbf1_{w_v=u_{\pi(v)}}.
\]
\end{enumerate}
\end{proposition}
\begin{proof}
Put $L_0=8\rho$ and take the tensors of
Lemma~\ref{cycleopening} with $L=L_0$. For every cubic valuation,
\[
 F(S)=L_0\log 2\,(d(0,2)+d(1,3))
 \le \max\{F(T_{01,23}(2^{L_0})),F(T_{03,12}(2^{L_0}))\}
 \le F(T).
\]
The first inequality follows from \eqref{treefour} and the second
by projection onto either summand. Thus $S\preceq_3T$ by cubic
separation. Write $n=L_0m+r$ with $0\le r<L_0$.
Use count exponent
$\log 2$, multiplier $2^{-C'n}$ and accuracy exponent
$3L_0(C+C')$ at power $m$. For $n\ge 8\rho L_0$,
\[
 2m+2r\le n/(2\rho),\qquad
 3L_0(C+C')m\ge ((C+C')n+1)\log 2 .
\]
Opening sectors and treating residual bits therefore contribute
at most $2^{n/(2\rho)}$ terms with error at most
$2^{-(C+C')n-1}$. Since $m\ge n/(2L_0)$, the required
threshold on $m$ follows from $n\ge n_0(C+C')^3$ for
a fixed $n_0$ depending only on $\rho$.

For the second assertion take $k=a^2,D=4^a$ for a
sufficiently large integer $a$. Choose $D$ independent
uniform generators $g_1,\ldots,g_D$. For a fixed nontrivial binary
character $\chi$, the $\chi(g_j)$ are independent uniform signs.
The exponential moment bound $\cosh t\le\e^{t^2/2}$ gives
the following special case of Hoeffding's inequality~\cite{hoeffding},
\[
 \Pr\left(\sum_{j=1}^D\chi(g_j)>D/2\right)
 \le \e^{-D/4}(\cosh(1/2))^D\le\e^{-D/8}.
\]
Excluding also zeros and
repetitions, the total failure probability is at most
\[
 (2^k-1)\exp(-D/8)+\frac{D(D+1)}{2^{k+1}}=o(1)
 \quad(a\to\infty).
\]
Also $\log_2(D^\nu)=2a\nu\le k$ eventually. The list spans,
since otherwise a nontrivial character is identically
one there. For every set $S$ of density $p$ write $P$ for the normalized
averaging operator and $\lambda_\chi=D^{-1}\sum_j\chi(g_j)$.
In the character basis for normalized counting measure,
\[
 \langle1_S,(1-P)1_S\rangle
 =\sum_{\chi\ne1}(1-\lambda_\chi)|\widehat{1_S}(\chi)|^2
 \ge\tfrac12(p-p^2).
\]
Thus the number of directed edges crossing the cut in
either direction together is at least
$D\min(|S|,|S^c|)/2$.
The permutation crosses it at most $2\min(|S|,|S^c|)$
times.

We give also an explicit choice, to be used twice in
Section~\ref{netdegree}. Write $q=2^a$, $a\ge2$, and take
\[
 H=\mathbb F_2^{a\times a},\qquad
 G=\{xy^t:0\ne x,y\in\mathbb F_2^a\},\qquad D=(q-1)^2.
\]
The column space of $xy^t$ has $x$ as its unique nonzero
vector, and that of its transpose has $y$ as its unique
nonzero vector. Moreover $G$ contains the matrix units. Thus $k=a^2$ and $D^\nu\le2^k$
for $a\ge2\nu$. For $M\in H$ put
$\chi_M(v)=(-1)^{\operatorname{tr}(M^tv)}$. If
$r=\operatorname{rank} M>0$, then
\begin{equation}\label{rankonegraph}
 \sum_{g\in G}\chi_M(g)
 =\sum_{x,y}(-1)^{x^t M y}-2q+1
 =q\,|\ker M|-2q+1=q^2 2^{-r}-2q+1.
\end{equation}

For $My\ne0$ translation of $x$ by a suitable unit vector
negates every summand. The same cancellation on $H$ shows
that the $|H|$ characters are orthonormal for normalized
counting measure. As $1\le r\le a$, the last expression
in \eqref{rankonegraph} belongs to $[1-q,D/2]$.
Consequently for $Pf(v)=D^{-1}\sum_{g\in G}f(v+g)$ and
$\sum_v f(v)=0$,
\[
 \|Pf\|_2^2=\sum_{M\ne0}
  |\langle f,\chi_M\rangle|^2
  \left|D^{-1}\sum_{g\in G}\chi_M(g)\right|^2
 \le\tfrac14\|f\|_2^2.
\]
For $p=|S|/|H|$, put $f=1_S-p$. With the normalized inner
product and with both orientations counted, we obtain
\[
 \begin{aligned}
 \sum_{x\in H,\ g\in G}|1_S(x)-1_S(x+g)|
 &=2D|H|\langle f,(1-P)f\rangle\\
 &\ge D|H|\,p(1-p)\ge\tfrac D2\min(|S|,|H\setminus S|).
 \end{aligned}
\]
Indeed the absolute difference of two indicators equals
its square, and $\|f\|_2^2=p(1-p)$.

Every finite pseudometric satisfying \eqref{treefour}
is a nonnegative sum of cut distances. For a basepoint
$o$ put $b_{ij}=(d(i,o)+d(j,o)-d(i,j))/2$. Then
$b_{ij}\ge\min(b_{ik},b_{kj})$ by \eqref{treefour}.
At height $t>0$ partition the points with $d(i,o)\ge t$
by $b_{ij}\ge t$. Sum the cut metrics of the individual
classes and integrate in $t$. The result at $(i,j)$ is
$d(i,o)+d(j,o)-2b_{ij}=d(i,j)$, proving the claim.
Consequently for every cubic valuation,
\[
       \beta\sum_v d(v,\pi v)
                   \le4\sum_{v,i}d(v,v+g_i).
\]

By the pair formula and grouping, this compares the
permutation tensor of $\beta$ bits to the graph tensor
of four bits per edge. A fixed point of the permutation only gives a local equality of value zero.
For this comparison put $L_0=1$, $m=n$. Use count exponent
$\log2$, multiplier $2^{-C'n}$ and accuracy exponent
$3(C+C')$ for the cubic order. Thus the count is at most
$2^n$ and the error is at most
\[
 \exp(-3(C+C')n)\le 2^{-(C+C')n-1}.
\]
Let $K_\pi$ denote the threshold coefficient for this
pair at count exponent $\log 2$. The graph is fixed,
so we may take $n_0\ge1$ with $n_0\ge27K_\pi$ for
every permutation $\pi$.

For both assertions convert the approximation to
\eqref{dyadicexp}. Write $f$ for the target, $T_i$ for
the signed contractions and $2^{h_i}$ for their denominators.
Assume $|T_i|\le2^{an}$ and at most $2^n$ indices. Put
\[
 b=a+3,\qquad L=(C+b)n,\qquad H=C'n,\qquad
 I_j=\{i:h_i=j\}.
\]
Choose the integer $z(x)$ with
\[
 \left|2^{-H}f(x)-\sum_i2^{-h_i}T_i(x)-z(x)\right|
           \le 2^{-Cn-H-1}.
\]
Set $Z=z+\sum_{i\in I_0}T_i$ and define the integral $E$ by
\begin{equation}\label{packedslots}
 2^L f=\sum_{j=1}^{L+H}2^{L+H-j}\sum_{i\in I_j}T_i
                    +E+2^{L+H}Z .
\end{equation}

In \eqref{packedslots} the index $j$ denotes the old
denominator exponent. After division by $2^L$ the new
exponent is $H-j$, so $1\le j\le L+H$ gives precisely
the integer interval $[-L,H)$. The omitted tail occurs
only in the estimate of the integer remainder
\[
 E=2^L f-2^{L+H}Z-
           \sum_{j=1}^{L+H}2^{L+H-j}\sum_{i\in I_j}T_i .
\] Terms with $h_i>L+H$ contribute at
most $2^{(a+1)n-1}$ after clearing denominators. Hence
\[
 |E|\le2^{bn-1}+2^{(a+1)n-1}\le2^{bn},\qquad
 |Z|\le 2^{-H}(1+2^{-Cn})+2^{(a+1)n-1}\le2^{bn}.
\]
Indeed dividing \eqref{packedslots} by $2^{L+H}$
gives the second estimate since $|f|\le1$,
$2^{-L}|E|\le2^{-Cn}$ and $2^{-j}\le1/2$ for $j\ge1$.
In the first assertion there are $2^{2n}$ internal
assignments per contraction. Take $a=2$ and keep the
terms separately, padding with zero contractions to the
prescribed count.

In the second assertion $a=4D\,2^k$. Assign distinct
letters of $D_n$ to the indices, independently of $x$,
and identify each $I_j$ with its set of letters.
For the term of exponent $H-j$ put a letter $c_e\in D_n$
on each edge in addition to its original $4n$ bits $y_e$.
At $v$ use the factor
\[
 B_{j,v}(x_v,y|_v,c|_v)=
 \begin{cases}
 A_{i,v}(x_v,y|_v)&\text{if all incident letters equal }
                           i\in I_j,\\
 0&\text{otherwise},
 \end{cases}
\]
where $A_{i,v}$ is the original signed factor.
The two orientations of an edge have separate variables.
Since the generators span, the underlying graph is
connected and every vertex has an incident edge. The
accepted assignments are exactly the constant assignments
with value in $I_j$. Thus
\[
 \sum_{y,c}\prod_v B_{j,v}(x_v,y|_v,c|_v)
     =\sum_{i\in I_j}\sum_y\prod_v A_{i,v}(x_v,y|_v)
     =\sum_{i\in I_j}T_i(x).
\]
This includes empty classes and gives $L+H=(C+C'+b)n$
contractions on edges of length $5n$.
Thus in the second
assertion the length per copy $l_d=5$ satisfies
$l_dD\le K\beta$ with the single choice $K=5$ before
$\nu,k_0$ are specified. The constants $b,n_0$ may be
chosen after the graph. In either assertion zero terms
can be given exponent zero, so the pointwise dyadic
representation has exactly the stated number of terms.
\end{proof}
\section{Ranks and truncated dyadic evaluation}\label{crossalgebra}
\sectionopening{In this section, we study the rational matrix ranks used in
the final contradiction. The substitutions take place in an integer
Laurent polynomial ring. We separate the rank test, the
evaluation and the error estimates.
Lemma~\ref{terminalmatrixrank} gives the lower bound in \eqref{terminalrank}.}

\subsection{The terminal matrix inequality}
\sectionopening{In this subsection, we prove the rank lower bound \eqref{terminalrank} for a rational matrix approximating a dyadic multiple of the identity modulo one.}

Write $a\equiv_\epsilon b$ if $\|a-b\|_{\R/\Z}\le\epsilon$,
entrywise for matrices.

\begin{lemma}[Rank of a dyadic approximation]\label{terminalmatrixrank}
Suppose $|X|=N=2^n$ and
$A\in\Q^{X\times X}$ satisfies
\[
 |A_{xy}|\le2^H,\qquad A\equiv_{1/(16N)}\tfrac12 I_N .
\]
Then, for $H\ge0$,
\begin{equation}\label{terminalrank}
               N\le(\operatorname{rank} A)(H+n+8).
\end{equation}
\end{lemma}
\begin{proof}
Choose $Z\in\Z^{X\times X}$ and $E\in\Q^{X\times X}$ with
\[
 A+E=\tfrac12(I_N-2Z),\qquad
 \max_{x,y}|E_{xy}|\le\varepsilon=(16N)^{-1}.
\]
As $\det(I_N-2Z)\equiv1\pmod2$, we have
$|\det(A+E)|\ge2^{-N}$. Put $d=\operatorname{rank}_{\Q} A$.
Expand by multilinearity in the columns. A determinant
with more than $d$ columns of $A$ vanishes. Each remaining
determinant with $j\le d$ such columns has absolute value
at most $N!\,\varepsilon^N(2^H/\varepsilon)^j$.
Consequently
\[
 2^{-N}\le 2^N N!\,\varepsilon^N (2^H/\varepsilon)^d
       \le 8^{-N}(16N2^H)^d .
\]
Taking logarithms gives $2N\le d(H+n+4)$, which implies
\eqref{terminalrank}.
\end{proof}

Suppose a sequence of substitutions compares two
matrices, with total entry error at most $2r/2^s$
modulo one and sum of the rational correction matrices
of rank at most $RN/2^\Delta$ and entries bounded by
$2^{h+1+r}$. If the difference being represented is
$\frac12I_N$ modulo one, the following inequalities
are incompatible:
\begin{equation}\label{termineq}
         64rN\le2^s,\qquad R(h+r+n+9)<2^\Delta .
\end{equation}
This follows by applying Lemma~\ref{terminalmatrixrank} to the
sum of the corrections. The factor $64$ allows a margin
in the accuracy.

\subsection{Partial sum constraints and simultaneous replacement of predicates}
\sectionopening{In this subsection, we impose bounds on successive partial sums of exponents and estimate the truncation error in \eqref{prefixtruncate}.}

Use the ring $\mathcal R=\Z[z_0^{\pm1},z_1^{\pm1},\ldots]$.
Write $\mathcal R_{[a,b)}$ for the subring using just
those indices. For $D>0$ set
\[
 \|P\|_D=\sum_e|P_e|\,2^{\sum_j|e_j|/D},\qquad
 \operatorname{ev}P=\sum_eP_e\,2^{-\sum_j e_j},
                      \qquad P=\sum_eP_e z^e .
\]
The norm is submultiplicative by the triangle inequality
on exponent vectors.

For positive integral height bounds $H_j$
define the linear functional
\begin{equation}\label{prescan}
 T_i(P)=\sum_{\substack{e:\ 0<e_0+\cdots+e_j\le H_j\\
                              \text{for all }0\le j<i}}
                          P_e\,2^{-\sum_j e_j}.
\end{equation}
If $P$ uses only indices below $i$, $i\ge1$, then
$T_i(P)\in 2^{-H_{i-1}}\Z$ and $|T_i(P)|\le\|P\|_D$.
If $Q$ uses only indices $\ge i$, then
$T_i(PQ)=T_i(P)\operatorname{ev}Q$.

For $P$ using only
indices below $i+1$ and $\|P\|_D\le2^c$ we have
\begin{equation}\label{prefixtruncate}
          T_i(P)\equiv_{2^{-s}}T_{i+1}(P)
                   \quad\text{if}\quad c+s\le H_i .
\end{equation}
The newly discarded terms of total exponent $\le0$
are integral and those of exponent $>H_i$ have sum
of absolute evaluations at most $2^{c-H_i}$.

Let $i\ge1$, $H_{i-1}\le h\le H_i$ and take
$h,c,s,e,b,\zeta,m,u,\sigma$ to be nonnegative integers. Let
$L_y\in\mathcal R_{[0,i)}$, $\sum_y\|L_y\|_D\le2^c$.
For each $y$ and each of at most $u$ predicates with indicators
$I_{yj}$ let three polynomials in $z_i$ have evaluations
$G_{yj},E_{yj},Z_{yj}$ with
\begin{align*}
 G_{yj}+E_{yj}+Z_{yj}&=I_{yj},&
 |E_{yj}|&\le2^{-e},&
 E_{yj}&\in2^{-b}\Z,& Z_{yj}&\in2^\zeta\Z .
\end{align*}
Assume each polynomial has norm at most $2^m$.

Let $P_y$ be the expansion of the product of the
three-term sums in $\mathcal R$, retaining at most
$\sigma$ choices of the second kind and at most
$\sigma$ choices of the third. If
\[
 c+u(m+2)+s\le h,\quad h+2u\le e\sigma,\quad
                  h+bu\le\zeta\sigma ,
\]
then
\begin{equation}\label{prefixthree}
 T_i\left(\sum_y L_y\prod_j I_{yj}\right)
       \equiv_{2^{1-s}} T_{i+1}\left(\sum_y L_y P_y\right).
\end{equation}

For fixed $y$ let $J$ index the predicates and omit $y$
on the factors. First collect the terms whose set $A$
of second choices has size greater than $\sigma$. Their
sum $R_y$ after evaluation satisfies
\[
 R_y=\sum_{\substack{A\subseteq J\\ |A|>\sigma}}
       \prod_{j\in A}E_j\prod_{j\notin A}(I_j-E_j),
 \qquad |R_y|\le 2^{2u-e(\sigma+1)} .
\]
Indeed the free complementary factors are $G_j+Z_j=I_j-E_j$
and have absolute value at most two.

Hence
\[
 \left|\sum_y T_i(L_y)R_y\right|
       \le 2^{c+2u-e(\sigma+1)}\le 2^{-s}.
\]
Now keep $|A|\le\sigma$ and fix a disjoint set $B$ of
third choices with $|B|>\sigma$. Since
$G_j=I_j-E_j-Z_j\in2^{-b}\Z$, we have
\begin{equation}\label{prefixintegral}
 T_i(L_y)\prod_{j\in A}E_j\prod_{j\in B}Z_j
      \prod_{j\notin A\cup B}G_j
 \in 2^{(\zeta+b)|B|-b|J|-H_{i-1}}\Z\subseteq\Z .
\end{equation}
Here $(\zeta+b)|B|\ge\zeta\sigma\ge h+bu$.

This accounts for both discarded sums without counting
any term twice. Since $T_i(L_yP_y)=T_i(L_y)\operatorname{ev}P_y$,
only the change of partial sum remains. We have
\[
 \left\|\sum_y L_yP_y\right\|_D
 \le 2^c\,3^u2^{mu}\le 2^{c+u(m+2)}\le 2^{H_i-s}.
\]
Thus \eqref{prefixtruncate} contributes a further $2^{-s}$,
proving \eqref{prefixthree}.
\subsection{Corrections under contraction}\label{corralg}
\sectionopening{In this subsection, we use Lemma~\ref{supportinterpolation} to bound the rational rank of a correction in terms of its factor rank before evaluation.}

For a matrix over $\mathcal R$ use factor rank, the
least number of outer products over that ring summing
to the matrix.

\additionalresult
\begin{lemma}[Interpolation on the support]\label{supportinterpolation}
Let $A$ be a matrix over $\mathcal R$. If its entries use
indices below $i$ and have norm at most $2^h$, then
\begin{equation}\label{rankinterp}
 \operatorname{rank}_{\Q}T_i(A)
 \le (2Dh+1)^i\,\operatorname{rank}_{\rm fac} A .
\end{equation}
More generally let $S$ be any finite set containing
the supports of the entries of $A$, and put $l=|S|$.

For any rational weights $t_e$ we have
\begin{equation}\label{commoncharacters}
 \operatorname{rank}_{\Q}\Big(\sum_{e\in S}t_e [z^e]A\Big)
       \le l\,\operatorname{rank}_{\rm fac} A .
\end{equation}
\end{lemma}
\begin{proof}
The assertion is immediate for $l=0$. Choose an integer $b$
for which the integers $w(e)=\sum_j e_j b^j$, $e\in S$,
are distinct. Each pair excludes only the roots of one
nonzero polynomial. Put $u_e=2^{w(e)}$. The Vandermonde
determinant gives $c_0,\ldots,c_{l-1}\in\Q$ with
\[
   t_e=\sum_{d=0}^{l-1}c_du_e^d\quad(e\in S),\qquad
   \sum_{e\in S}t_e[z^e]A
       =\sum_{d=0}^{l-1}c_d A\big|_{z_j=2^{d b^j}} .
\]
Each substitution is a ring homomorphism on all of
$\mathcal R$. It therefore preserves a sum of outer
products even if the factors have exponents outside $S$.
This proves \eqref{commoncharacters}.

For \eqref{rankinterp} take $S=[-Dh,Dh]^i\cap\Z^i$
and $t_e=T_i(z^e)$. Every nonzero coefficient is an
integer, so the norm bound puts the support in this box. The same substitutions and coefficients
then work for every tested entry satisfying the norm and
support bounds. For $i\ge1$ the separate estimate
$|T_i(A_{xy})|\le 2^h$ follows directly from \eqref{prescan}.
\end{proof}\endgroup

In the circuits below $D$ is a positive integer and we compare tests at $i\ge1$.

Fix positive integers $D,H_j$ and nonnegative integers
$h,s,\Delta$. Put $\rho_i=2(2Dh+1)^i$.
For an array $\Phi(z,a,b)$, $a,b\in T$, consider tests
\[
 (L\Phi)_{xy}=\sum_{z,a,b}L(x,y,z,a,b)\Phi(z,a,b).
\]
A test of parameters $i,c,q$ uses indices below $i$,
has sum of norms over $z,a,b$ at most $2^c$ for each
$x,y$, and has factor ranks at most $q$ in the two
arrangements
\[
         (x,a)\mid(y,z,b),\qquad(x,z,a)\mid(y,b).
\]
In \eqref{corrtest} quantify over both finite external index
sets, every $q\ge0$ and every test of parameters $i,c,q$.
The matrix $B$ may depend on the whole test. In a composition
we keep $D,h,s,\Delta$ and the sequence $(H_j)$ fixed.

Write $\Phi\leadsto_{i,k,c}\Psi$ at height $h$ when
for every such test there is a rational matrix $B$ with
\begin{align}
 T_i(L\Phi)&\equiv_{2k/2^s}T_{i+k}(L\Psi)+B,\notag\\
 \operatorname{rank}B&\le k\rho_{i+k}q|T|\,2^{-\Delta},
       & |B_{xy}|&\le k\,2^{h+1}.\label{corrtest}
\end{align}
Consecutive replacements
compose with added lengths $k$, using the smaller test
bound $c$. A test at $i$ is still permitted at a later
index.

The following operations will be used.
\begin{enumerate}
\item Let $i\ge1$. If $H_{i-1}\le H_i$, then
$T_{i+1}(P)=T_i(P)$ for $P\in\mathcal R_{[0,i)}$,
since the last two partial sums coincide.
For substitution suppose, entrywise, that
\[
 \Phi\in\mathcal R_{[0,i)},\qquad
 \Psi\in\mathcal R_{[0,i+1)},\qquad
 \left.\Psi\right|_{z_i=1/2}=\Phi
       \quad\text{in }\Q[z_0^{\pm1},\ldots,z_{i-1}^{\pm1}].
\]
For every permitted $L$, the constraints defining $T_i$
depend only on the exponents below $i$. Thus
\[
 T_i(L\Phi)=T_i(L\Psi)
 \equiv_{2^{-s}}T_{i+1}(L\Psi)
       \quad\text{if}\quad
 \max_{x,y}\|(L\Psi)_{xy}\|_D\le 2^{H_i-s},
\]
by \eqref{prefixtruncate}. This substitution requires no
comparison between $H_{i-1}$ and $H_i$. In both cases the
correction matrix is zero. The same holds for
\eqref{prefixthree}, with error $2^{1-s}$, when its
hypotheses hold with the test included.
\item Suppose $H_{i-1}\le H_i=h$ and
$\Phi=\Psi+P+Q$, all using indices below $i$.
Assume $P,Q$ have entry norms at most $2^m$,
$c+m\le h$, and their factor ranks are at most
$|T|2^{-\Delta}$ across $a\mid(z,b)$ and
$(z,a)\mid b$, respectively.

Then
$\Phi\leadsto_{i,1,c}\Psi$. For $P$, expand the first
factorization of $L$ and the indicated one of $P$.
The sum over $a$ gives the left factor in $x$, and
the sum over $z,b$ the right factor in $y$.
The rank before evaluation is at most $q|T|2^{-\Delta}$.
Use the other factorization for $Q$ and apply
\eqref{rankinterp} to both. Their sum is the correction.
\item Reindexing $z$ depending on a new external parameter,
or summing over such reindexings with polynomial coefficients
using earlier variables, is allowed by transferring the
sum to $L$.

In detail, replace $\Phi(z,a,b)$ by
$\sum_j M(z',a',b',j)\Phi(f(z',a',b',j),a,b)$ with
$a',b'\in T'$ and $\sum_j\|M\|_D\le2^m$.
Replace $\Psi$ likewise. Group the new test by $f=z$.
For the first factorization fix $a'$ and put the
coefficient and the condition $f=z$ into the right
factor. Sum over $b',j,z'$ there. For the second
factorization fix $b'$ and use the left factor.
Thus the old test needs $q|T'|$ and $c+m$ in place
of $q,c$, exactly the required adjustment for the new
face set $T'\times T$ with test allowance $c$.
\end{enumerate}

\subsection{A product of successive matrices}
\sectionopening{In this subsection, we apply the correction estimates of Section~\ref{corralg} to the successive state matrices in \eqref{statechain}.}

Let $S$ be a state set with bijections $e_j:S\simeq O\times T$
for $0\le j<B$. Use side conditions $L_\gamma(x,s_0)$,
$R_\gamma(y,s_B)$ and factors
$\Phi_j(\gamma,o_j,o'_j,a_j,b_j)$ with
$(o_j,a_j)=e_j(s_j)$ and $(o'_j,b_j)=e_j(s_{j+1})$.
Form the matrix
\begin{equation}\label{statechain}
 \sum_{\gamma\in\Gamma}\ \sum_{s_0,\ldots,s_B\in S}
     L_\gamma(x,s_0)R_\gamma(y,s_B)
        \prod_{j=0}^{B-1}\Phi_j(\gamma,o_j,o'_j,a_j,b_j).
\end{equation}

If $|\Gamma|,|S|\le2^g$ and each remaining factor,
including the two side conditions, has norm at most
$2^m$ and uses only earlier indices, the test on one
factor has $c=(B+2)(g+m)$ and $q=|\Gamma||O|$.
Indeed summing everything to the left and right of
that factor leaves a product
$L'_\gamma(x,e_j^{-1}(o,a))R'_\gamma(y,e_j^{-1}(o',b))$.
Use $(\gamma,o)$ and $(\gamma,o')$ as the two
factorization indices respectively. Counting all
$B+1$ states and $\gamma$ gives the norm bound.

Suppose at each step $j$ the replacement is available for the
test just constructed in the current product, with the stated
bounds on all other factors. Let $i_j$ be its starting index and
$k_j$ its length, where $i_0=i$, $i_{j+1}=i_j+k_j$ and
$\sum_j k_j=k$. Then the total rank is at most
\begin{equation}\label{statecost}
 \sum_j k_j\rho_{i_j+k_j}|\Gamma||O|\,|T|\,2^{-\Delta}
 \le k\rho_{i+k}|\Gamma||S|\,2^{-\Delta}.
\end{equation}
Here $|O|\,|T|=|S|$.
This is why the two different arrangements in the test
are required.
\proofstep{A single interpolation after contraction}
One can combine both cuts and all the reindexings before
interpolating.

Here $T$ denotes the original face and $U$ the
product of the additional face
sets. Use $u\in U$ on the isolated side, $a\in T$ on the
same side, and let $b$ collect the other two faces, all
external arguments of the array and all summation indices
of the reindexings. In the first cut the contribution is
\[
 \begin{aligned}
 M(x,y)
 &=\sum_{u,a,b}
   \left(\sum_{\nu=1}^q l_\nu(x,u,a)r_\nu(y,b)\right)
   \left(\sum_{\lambda=1}^p f_\lambda(a)g_\lambda(u,b)\right)
                           w(u,b)\\
 &=\sum_{u,\nu,\lambda}
      \left(\sum_a l_\nu(x,u,a)f_\lambda(a)\right)
      \left(\sum_b r_\nu(y,b)g_\lambda(u,b)w(u,b)\right).
 \end{aligned}
\]
Here $p$ bounds the two discarded ranks, padding by zero.

The coefficient $w$ includes all earlier multipliers, and
$g_\lambda$ includes the composite change of argument. Neither
may inspect $a$. This follows inductively from Section~\ref{corralg}(3), since the
original two faces are carried unchanged at each application.
For the second cut write $N(y,x)$ in the same way, isolating
the other face and using the other test factorization.
Thus $M+N^{\mathsf t}$ has factor rank at most $2|U|qp$,
with no term for the number of assignments. In \eqref{statechain}
this gives
\[
   2|U|qp\le 2|U|\,|\Gamma|\,|O|\,|T|\,2^{-\Delta}
                 =2|\Gamma|\,|S|\,2^{-\Delta}
\]
when the full face is $U\times T$ and $p\le |T|2^{-\Delta}$.

The completed entries of both matrices belong to
$\mathcal R_{[0,i)}$. Indeed the original test, the
coefficients of every reindexing and the two discarded
arrays use only these variables. This statement concerns
the contraction before expanding either factorization.
Individual factors in a rank decomposition can contain
later variables, which cancel in the completed entries.

Let $\mathcal E$ be the union of the Laurent supports of the
entries of $M+N^{\mathsf t}$ after these sums, $d=|\mathcal E|$.
For $d>0$ choose distinct primes $p_j$ for $0\le j<i$.
The rational numbers $v_e=\prod_{j<i}p_j^{e_j}$ are distinct
for $e\in\mathcal E$ by unique factorization. Take the polynomial
$\sum_{k<d}c_k X^k$ of degree below $d$ with values $T_i(z^e)$
at $v_e$. For every entry $A$ we then have
\[
 T_i(A)=\sum_{k<d}c_k A(p_0^k,\ldots,p_{i-1}^k),\qquad
 \operatorname{rank}T_i(M+N^{\mathsf t})\le 2d|U|qp .
\]
Variables of index $\ge i$ in any factor may be set to one.

For $d=0$ the matrix vanishes. If each of $M,N$ has entry
norm at most $2^h$, then
\[
 d\le \#\{e\in\Z^i:\textstyle\sum_j |e_j|\le Dh\}
      =\sum_{j=0}^i 2^j\binom ij\binom{\lfloor Dh\rfloor}{j}
      \le(2Dh+1)^i.
\]
Indeed choose the nonzero coordinates, their signs and the
successive partial sums of their positive magnitudes. Thus
the preceding estimate recovers \eqref{corrtest} using only
the supports of the completed entries.

\section{The diagonal argument for circuits}\label{diagonalarg}
\sectionopening{In this section, we construct the diagonal test for the
circuit argument. We first specify the words and their addresses.
Section~\ref{balance} uses one circuit for all codes and, for each
code, one advice string for all matrix entries.}

\subsection{Words and addresses}
\sectionopening{In this subsection, we specify the word addresses and circuit inputs used to construct the matrix product \eqref{statechain}~(\S\ref{crossalgebra}).}

Here and below put $D_t=\mathbb F_2^t$, $[u]=\{0,\ldots,u-1\}$.
A plain circuit on $G=D_t$ has input bits and auxiliary
bits at every site. Its value is
\[
      U(z)=\sum_u\prod_{g\in G}\prod_{\lambda}
           f_\lambda\big((z,u)_{g+d_{\lambda,i},a_{\lambda,i}}
                            \mathrel{:}1\le i\le3\big),
              \qquad f_\lambda:\{0,1\}^3\to\{0,1,-1\}.
\]
The size bounds both the number of auxiliary bits and
the number of factors per site. Repeated arguments are
allowed.

Thus a Boolean gate of fan-in two is imposed
by its graph with a unique output, and a negative sign
can be imposed by a unary factor. In an augmented circuit
we also allow a fixed collection of tables on $a$ bits,
each returning a signed monomial $\epsilon z_i^d$,
$|d|\le D$, $0\le i<r$, $\epsilon\in\{0,\pm1\}$,
with $i$ fixed by the table.

Each argument may undergo
a unary Boolean map. A unary Boolean function of one
further bit selects the table value or $1$. Count each
occurrence as one factor, even when switched to $1$.
Advice consists of extra input bits fixed throughout the
computation.

A Boolean function of two bits is imposed by the ternary
indicator of its graph. Negations of arguments may also be
incorporated into this indicator. For constants one may use
two additional bits per site constrained by the two unary
indicators of zero and one. All constant arguments in a
circuit can read these same two bits. A fixed shift is a
choice of argument in a factor and introduces no summed bit.

An ordinary circuit has the same signed factors and summation
convention, with arbitrary wiring. Its size bounds separately the
total numbers of factors and summed bits. In a plain circuit these
bounds are per site, and each argument has a fixed translation and
a fixed channel. Advice may vary with the site. We fix the bits in
absent address and owner fields to zero.

Write $M=2^t$, $W=2^{l+1}$. Take $t\ge l+1$ and identify
$G=D_{t-l-1}\times D_{l+1}$ by a fixed linear isomorphism.
For each input channel take $W$ bits per site, read
as words by transposing the two $D_{l+1}$ indices:
\[
           w_{(g',i),p}(j)=z_{(g',j),p,i}.
\]
There are $B\pi$ primary channels, indexed by
$[B]\times[\pi]$, and $A$ further channels. Split each
primary word by the first bit of $j$ into two halves.
Thus the input is equivalently $(\delta,x,y)$, with
$\delta$ the $A$ further words at each site and
\[
    x,y\in S=\{0,1\}^{G\times[B]\times[\pi]\times D_l},
           \qquad n=\log_2|S|=MB\pi 2^l.
\]
A cell $j\in[B]$ exposes the $\pi$ half words per site
indexed by $j$. The other $(B-1)\pi$ half words per
site give the face in \eqref{statechain}.

Use a common tensor $E$ with $d_0$ code bits and
$d_1$ word slots. For each of $J$ copies at each site
of each cell specify its code and, in each slot, zero
or an address. Available addresses are
\[
   G\times\big( ([B]\times[\pi])\sqcup[A]
                              \sqcup([U_*]\times\{0,1\})\big).
\]
Take $B\ge1$ and $B\pi+2U_*+A\le M$. Fix an injection of
the disjoint union of channel sets into $D_t$, so that
each address has $2t$ bits.
The last two addresses for any one internal index carry
the same summed word. Nonempty addresses assigned to
slots are distinct.

Each primary and further address is
used once, and the two addresses for an internal index
are used together or both omitted. Pin each omitted
internal word to zero. The value $V_p(E)$ of this
specification $p$ is the product of the $MBJ$ entries
summed over all allowed internal words.
An address belongs to the cell using it. Require at most
$M(\pi+1)$ primary addresses per cell.

A code $P$ associates to each string $\kappa$ of $K$
bits per site a validity bit and a specification, required
to obey the preceding conditions for valid strings only.
The bits describing the codes, slots with presence flags,
and owners with presence flags, multiplied by the validity
bit, together with one copy of that bit at each site,
form a record $D_P(\kappa)$.

Fix the size bound $XM$
for the class of codes. For each $P$, one ordinary
circuit of this size must compute
$1_{d=D_P(\kappa)}$ for all $\kappa,d$, including invalid
controls. Its wiring may depend on $P$ alone once the
layout is fixed. Define
\[
                      V_P(E)=\sum_{\kappa\ {\rm valid}}
                                      V_{p(\kappa)}(E).
\]
\subsection{An exact expression by successive matrices}
\sectionopening{In this subsection, we derive \eqref{cellfactor} by recording the word constraints at consecutive states of \eqref{statechain}~(\S\ref{crossalgebra}).}

Suppose $\psi$ is an injection of primary addresses into
$G\times(([B]\times[\pi])\sqcup[R_*])$, computed from
the list of owners.

The ordinary destinations must be
in the owner's cell. The last $R_*$ destinations per
site allow overflow. Put
\[
          d=R_*+U_*+A,\qquad
          \log_2|\Gamma|=M(K+dW)=:\gamma_0 .
\]
In addition to $\kappa$, the shared parameter records
all overflow, internal and further words.
The left side condition requires validity, pins omitted
internal words to zero, copies $\delta$ and routes $x$
by $\psi$ to the initial state and the first half of
the overflow. The right condition routes $y$ to the
final state and the second half of the overflow.
Unoccupied destinations are filled with zeros.

Here is a single function $F$ of local data, the same
for every specification. At each site list
\[
              Jd_1+\pi+R_*+2U_*+A
\]
records, for slots, ordinary destinations of the cell,
overflow, the two internal occurrences and further
words, respectively. Each record has an active bit,
a bit distinguishing a slot from a supplied word,
and a $2t$-bit address (site and encoded channel).
Include also the $Jd_0$ code bits. Supply the $d$
shared words per site and concatenate the two exposed
half words of the consecutive states for each ordinary
destination. Sum over words for the slots with the
following constraints:
\begin{enumerate}
\item Inactive slots have value zero.
\item Across all sites, each active address occurs
exactly twice, once of each kind, and the two words
are equal.
\end{enumerate}
Multiply by the product of the $MJ$ entries of $E$
on these codes and slots.
A norm bound valid even on
arbitrary record data is
\begin{equation}\label{Fcellnorm}
 \sup\|F\|_D\le2^{MJ(d_1W+e)},\qquad
                         \sup\|E\|_D\le 2^e .
\end{equation}

Use the specification to fill the records. Give each
occupied destination its original address, active in its
owner cell only. Mark internal occurrences and further
words active precisely in their assigned cells.
Writing $\mathcal C_P$ for \eqref{statechain} with
these records and the indicated side conditions, we get
\begin{equation}\label{cellfactor}
             V_P(E)=\mathcal C_P\big((F I_T)_{j<B}\big),
\end{equation}
where $I_T(a,b)=1_{a=b}$ on the unexposed words.
Indeed each channel stays at its initial half word up
to its own cell and at its final half word thereafter.

Hence the whole path is unique given the endpoints.
The word supplied at a used destination is exactly
the original word by injectivity, and the active pairs
determine a unique slot assignment. Conversely each
summand on the left fixes the overflow and both endpoints.

All choices except $\kappa$ and the used internal words
have now been fixed uniquely. In particular no factor
for an unoccupied destination occurs.
More explicitly, fix a valid $\kappa$, the two
external half-word lists and the internal assignments.

Let $D$ be the ordinary destinations, $O$ the overflow
destinations and $c:D\to[B]$ the cell coordinate.
Write $(l_a,r_a)$ for the two halves routed to
$a\in D\sqcup O$, both zero outside the image of
$\psi$. In the sum \eqref{statechain} the side
conditions already fix the entire overflow to
$((l_a,r_a))_{a\in O}$. For $a\in D$ the equations
on the states are
\[
 s_0(a)=l_a,\qquad s_B(a)=r_a,\qquad
 s_{j+1}(a)=s_j(a)\quad(j\ne c(a)).
\]
Propagating from the two ends gives
\[
 s_j(a)=
 \begin{cases}
 l_a& j\le c(a),\\
 r_a& j>c(a).
 \end{cases}
\]
There is no requirement $l_a=r_a$ at the exposed
cell.

In particular if $p$ is a primary address
owned by $j$ and $\psi(p)=a\in D$, then
$c(a)=j$ and $(s_j(a),s_{j+1}(a))=(x_p,y_p)$.
If $\psi(p)\in O$ the same pair is read directly.
These identities hold for arbitrary cell weights
on the supplied records. Taking the weights to be
the local slot sums and restoring the sum over
used internal words therefore gives the identity
for each valid control separately, even when two
controls specify the same wiring. It is only at
this stage that we sum over $\kappa$.

\subsection{The order of quantifiers}
\sectionopening{In this subsection, we show how the order of the circuit choices forces a contradiction with the rank bound \eqref{terminalrank}~(\S\ref{crossalgebra}).}

We derive the contradiction
independently of the construction of the circuits.
\begin{proposition}[Incompatibility of the three circuit comparisons]\label{diagonalcontradiction}
Take
\[
 i_0=1+k_0,\quad i_*=i_0+Bk_1,\quad
 r=i_*+1+Bk_2,\qquad H_0=H_{i_*}=H_{r-1}=h .
\]
Use integers with
\begin{align*}
 g&\ge\gamma_0+n,& c_1&\ge\lfloor h/D\rfloor+1,\\
 m_3&\ge M(m+m')+\lfloor h/D\rfloor+1,&
 m_1&\ge MJ(d_1W+e)+m_3,\\
 c&\ge(B+2)(g+m_1),&
 h&\ge (B+3)(g+m_3)+s.
\end{align*}
Assume \eqref{termineq} with
$R=4r(2Dh+1)^r2^{\gamma_0}$.
Here \(N=|S|=2^n\) in \eqref{termineq}, and all comparisons
\(\leadsto\) are taken at height \(h\), for arbitrary finite
first and second test index sets, including singletons.
The indices and lengths are nonnegative integers, with
\(D,h,H_j\ge1\). All cell functions and their advice are fixed
independently of \(U\) and of the code \(P\).

For each valid owner list fix an injection $\psi$ as in
\eqref{cellfactor}, common to the two boundary conditions
and to all entries.

The following three properties are incompatible.
\begin{enumerate}
\item There is a fixed $E$ as in \eqref{Fcellnorm}
using indices below $i_0$. For every plain circuit $U$
of size $\le Y$ there is a code $P$ such that
\begin{equation}\label{firstcode}
 T_1\left(\sum_z L_z U(z)\right)
    \equiv_{2k_0/2^s}
 T_{i_0}\left(\sum_z L_z V_P(E)(z)\right)
\end{equation}
for every $L$ in $z_0^{\pm1}$ of summed norm $\le2^{c_1}$.

Here $z$ in the sum denotes the binary input.
The table entries and the interpretation of the $d_0$ code
bits of $E$ must be fixed before $U$. Only the code
may describe the wiring of $U$.
\item For cell $j$ put $i=i_0+jk_1$, $i'=i_*+1+jk_2$.
There are $F_j$ and augmented circuit values $B_j$ with
\begin{equation}\label{cellpair}
 F\leadsto_{i,k_1,c} F_j,\qquad
 F_j I_T\leadsto_{i',k_2,(B+2)(g+m_3)} B_j .
\end{equation}

The first comparison has singleton faces. The outputs
use indices below $i+k_1$ and $i'+k_2$ respectively,
and have norms at most $2^{Mm}$ and $2^{Mm'}$.
A construction requiring fewer face bits than available
is extended by equality on the remaining bits, by
the last operation of Section~\ref{corralg}.
\item For these $B_j$ there exists one plain circuit
$U$ of size $\le Y$ such that for every code $P$
there exists a choice of $\delta$ with
\begin{equation}\label{diagcode}
 2^{-h} U(\delta,x,y)=
 \tfrac12 1_{x=y}+T_r\big(z_0^h
               \mathcal C_P((B_j)_j)(\delta,x,y)\big)
                       \quad (x,y\in S).
\end{equation}
\end{enumerate}

\end{proposition}
\begin{proof}
Choose the cell circuits first, then $U$ by
\eqref{diagcode}, then $P$ by \eqref{firstcode},
and finally $\delta$ by \eqref{diagcode}. For each
$x,y$ test \eqref{firstcode} by $z_0^h$ at this
single input, zero elsewhere. The left side equals
$2^{-h}U$ since $H_0=h$. On the right apply
\eqref{cellfactor}, putting $z_0^h$ into the left
side condition. In increasing cell order use the
first substitution of \eqref{cellpair} tensored
with equality on the faces. All other factors have
norm $\le2^{m_1}$ and use indices below the current
index.

In fact the first substitutions have zero
correction. To see this, fix $x,y$ \emph{before}
testing $F$. Sum the coefficients of the test over
the common unexposed face, using $I_T$. The resulting
test $L(z)$ still has summed norm at most $2^c$ by
the triangle inequality. Both factorizations have
length one, $1\cdot L(z)$ and $L(z)\cdot1$.
The original face of $F$ is a singleton. Thus for
each of these substitutions \eqref{corrtest} gives
\[
  2^\Delta\operatorname{rank} C(x,y)
       \le k_1\rho_{i+k_1}\le 2r(2Dh+1)^r
       \le R<2^\Delta .
\]
Here $C(x,y)$ is a $1\times1$ matrix. Hence
$C(x,y)=0$ for every $x,y$. We have spent
$2Bk_1/2^s$ in error, with no factor $|S|^2$.

At index $i_*$ every factor now has norm $\le2^{m_3}$.
The sum has norm at most $2^{(B+2)(g+m_3)}$.
Pass to $i_*+1$ by \eqref{prefixtruncate} with error
$2^{-s}$. Apply the second substitutions in increasing
cell order with $m_3$ in place of $m_1$. The result
is precisely the last term of \eqref{diagcode}.
Let $C_j$ be the correction in \eqref{corrtest} at
$i_*+1+jk_2$ and put $A=\sum_{j<B} C_j$. Denote by
$W_j$ the value of $T_{i_*+1+jk_2}$ on the product after
the first $j$ cells have been replaced, retaining the
boundary monomial. For an integer matrix $Z_j$ we have
\[
 \max_{x,y}|(W_j-W_{j+1}-C_j-Z_j)_{xy}|
                  \le 2k_2\,2^{-s}.
\]
Sum over $j$ and add the first comparisons and the
intervening truncation. The term $W_B$ cancels by
\eqref{diagcode}. The integer corrections are added
entrywise with no restriction on their ranks. Thus
\[
 A\equiv_{\epsilon}\tfrac12 I_{2^n},\qquad
 \epsilon=\frac{2k_0+2Bk_1+1+2Bk_2}{2^s}\le\frac{2r}{2^s}.
\]
By \eqref{statecost} and $Bk_2\le r$,
\[
 \operatorname{rank} A\le Bk_2\rho_r2^{\gamma_0+n-\Delta}
 \le R2^{n-\Delta},\qquad
 \max_{x,y}|A_{xy}|\le r2^{h+1}\le2^{h+1+r}.
\]
Thus \eqref{termineq} and Lemma~\ref{terminalmatrixrank}
with $H=h+1+r$ give
$2^n\le R2^{n-\Delta}(h+r+n+9)<2^n$.
\end{proof}
\proofstep{Both replacements with the advice held fixed}
We give the matrix calculation retaining the corrections
in both replacements.

This also proves
the contradiction if the first comparison is given only
on the full faces, in the form
\[
      F I_T\leadsto_{i,k_1,c} F_j I_T .
\]
In the stated case this follows by operation (3) of
Section~\ref{corralg}, with a single coefficient $1_{a=b}$
and no increase of the norm allowance.

Fix $P$ and the resulting $\delta$. Let $u_\kappa$ be
the number of used internal words and $v_\kappa$ the
number of occupied overflow destinations over all sites.
Validity, the pins and the two endpoint conditions allow
us to restrict the common sum throughout to a set
$\Gamma_\delta$ of size
\begin{equation}\label{fixedadvicecount}
 G_\delta=\sum_{\kappa\ {\rm valid}}2^{W(u_\kappa+v_\kappa)}
      \le 2^{M(K+(U_*+R_*)W)}=2^{\gamma_0-MAW}.
\end{equation}
Indeed keep all choices of words at the indicated
addresses, fill omitted addresses with zero and use
$\delta$ for the further words. The two halves of an
unoccupied overflow destination are pinned at opposite
ends. We have used no restriction on $x,y$ in forming
this set. In particular we have kept the occupied
overflow words in the sum even though they too would
be fixed at an individual entry.

At cell $j$ sum the preceding factors into
$l_\gamma(x,o,a)$ and the subsequent ones into
$r_\gamma(y,o',b)$, including the respective boundary
conditions and the monomial $z_0^h$ on the left.
The record $f_\gamma(o,o')$ is now determined. In fact
the owners, codes, active bits and addresses are
functions of $\kappa$ for this code. The supplied words
are read from $\gamma$ or from $(o,o')$ at this cell.
No unexposed half word is read.

For a factor $P_j(z,a,b)$
the test is exactly
\begin{equation}\label{recordtest}
 L(x,y,z,a,b)=
 \sum_{\gamma\in\Gamma_\delta}\sum_{o,o'\in O}
   l_\gamma(x,o,a)r_\gamma(y,o',b)1_{f_\gamma(o,o')=z}.
\end{equation}
Multiplication by $P_j$ and summation over $z,a,b$
recovers \eqref{statechain}, also for intermediate products
which need not impose equality on the faces.
For the first cut take $l_\gamma(x,o,a)$ against
$\sum_{o'}r_\gamma(y,o',b)1_{f_\gamma(o,o')=z}$.

For the second take $\sum_o l_\gamma(x,o,a)1_{f_\gamma(o,o')=z}$
against $r_\gamma(y,o',b)$. These are simultaneous
factorizations with $q=G_\delta |O|$ for the whole test.
If $G_\delta=0$, both endpoint sums vanish and no
corrections are needed.

At a fixed entry and $\gamma$ each boundary fixes at
most one state. Write $m_*=m_1$ in the first replacement
and $m_*=m_3$ in the second. Propagation across one more
factor multiplies the sum of norms by at most
$|S|2^{m_*}$, by summing over the next state. Thus
\begin{align*}
 \sum_{z,a,b}\|L(x,y,z,a,b)\|_D
 &\le\sum_{\gamma\in\Gamma_\delta}
    \left(\sum_{o,a}\|l_\gamma(x,o,a)\|_D\right)
    \left(\sum_{o',b}\|r_\gamma(y,o',b)\|_D\right)\\
 &\le G_\delta\,2^{h/D}(|S|2^{m_*})^{B-1}
 \le 2^{(B+2)(g+m_*)} .
\end{align*}

The exponent $B-1$ is $j+(B-1-j)$. In the first
inequality each pair $o,o'$ contributes to just one
record, even if many pairs give that record. The same
calculation allows a sum of records with coefficients
of total norm at most one for each $\gamma,o,o'$.

In either pass the earlier cells are the new ones and
the later cells the old ones. Hence all factors in the
test use indices strictly below $i$ or $i'$, respectively.
The intervening truncation still applies to the entire
product by the bound at $i_*$.

Let $D_1,D_2$ be the matrices obtained by adding the
corrections in the two passes separately. Since
$|O||T|=|S|=N$, \eqref{corrtest} gives
\begin{equation}\label{jointcellrank}
 2^\Delta\operatorname{rank}(D_1+D_2)
 \le B(k_1\rho_{i_*}+k_2\rho_r)G_\delta N
 \le r\rho_r\,2^{\gamma_0-MAW}N .
\end{equation}
The sum has entries bounded by $B(k_1+k_2)2^{h+1}$.
By \eqref{firstcode} and \eqref{diagcode} its difference
from $\tfrac12I_N$ modulo one is at most
$(2k_0+2Bk_1+1+2Bk_2)/2^s$. Thus \eqref{termineq}
already suffices with $R=r\rho_r2^{\gamma_0-MAW}$.
In particular the contradiction does not depend on
vanishing of the first correction.

\subsection{Programming the common circuit}
\sectionopening{In this subsection, we fix the cell circuits and construct a single circuit satisfying \eqref{diagcode} for every admissible code.}

We detail the uniformity in \eqref{diagcode}. Let $b_0$
bits encode a cell, $B\le2^{b_0}$, $b_0\le t$.
Fix a rule assigning the injection $\psi$ to each valid
list of owners. For both $v=1+2t+b_0$ and $v=W$ suppose
the graph of routing arbitrary $v$-bit data by this
same injection, including zero fill, is computed on
valid owner lists by a plain circuit of size
\begin{equation}\label{routingcircuit}
              C_\psi B\pi\big(v+(t+1)^4\big).
\end{equation}
A graph here is its indicator as a signed sum, so
internal cancellations are allowed.
We use the circuits of Section~\ref{psiproof}, with the
maps and ordered pairs fixed in their wiring. They use
no additional site advice. At the first use the data are
the source addresses, occupancies and owners, and at the
second use they are the words. In both circuits every
decision about a destination is computed from the owners
alone.
Put
\[
  D_* = Jd_0+(2t+2)(Jd_1+\pi+R_*+2U_*+A).
\]

Let the ordinary graph of the code bits have size $XM$,
i.e., use at most $XM$ summed bits and $XM$ ternary
sign factors altogether, with arbitrary wiring.
Assume
\begin{equation}\label{metasize}
 t\ge10^8,\quad
 \big(K+B(D_*+1)+(C_\psi+1)(B\pi+1)\big)t^5
                           \le X\le M .
\end{equation}
We explain a direct implementation of the required
graph on $G$.

First any such ordinary graph with at most $X$ external
bits at \emph{each} site in the given layout can be
programmed by advice.
Allocate one position per variable, one per occurrence
in a factor, and pad to $M2^u$ positions with
$8X\le2^u<16X$.

Put the variables into designated
positions, with the external ones at their original sites,
and the factors in groups of three at fixed positions,
$X$ groups per site. More explicitly allocate $X$ positions
at each site for the external bits, $X$ for summed
variables and $3X$ for occurrences.

The summed variables
and the factors can be distributed separately, since
their wires in the ordinary graph are unrestricted.
For the unused factor groups take the constant $+1$.
Sum the occurrence bits and impose
equality around a cycle linking each variable to its
occurrences. Unused variables have a one-element cycle.
Dummy bits are pinned to zero by a programmable unary
constraint.

In particular a genuine unused summed bit
stays free and a padding bit does not. These constraints admit
a unique extension of each variable assignment.
The signs of the factors are programmable by their
eight entries, using a binary selection tree for each
of two bits distinguishing the three possible values.

The cycles form one permutation on the $t+u$ index bits.
The binary Bene\v{s} network~\cite{benes} realizes
any such permutation by switching pairs
differing in one bit, in layers
$1,2,\ldots,t+u,\ldots,2,1$. In fact, collapsing the
first bit on each side gives a bipartite graph of degree
two, counting multiple edges. Alternately color each
even cycle.

Route the two colors to different first
bits, recurse on the remaining bits and undo the
first-bit grouping at the destinations. Every layer
uses local or fixed translated arguments, with switch
choices supplied as advice. A selection uses two
conjunctions and a disjunction with unary changes of
arguments.

Thus even allowing $10^3$ gates and advice
bits per position per layer, each size is at most
$10^5X(t+1)$ per site, including the local checks.
The padded layout and all arguments are fixed
independently of the code. Explicitly, writing $\sigma$
for the cycle permutation and $b$ for the bit vector
at the positions, the output of the switches is
$b\circ\sigma^{-1}$.

Compare this to $b$ coordinatewise.
Each switch has a unique output at fixed advice and
input. Hence summing over the wires introduces exactly
the factor $1_{b=b\circ\sigma^{-1}}$, including when
a factor uses a variable several times. The equality
checks may be made at the same site as their two bits.

Here is the count with the order of choices explicit.
Write $m=t+u$ and $\mathcal I=D_m$ for the positions.
Writing $a_m$ for the number of independent switch
settings in bits, the two outer layers and the parallel
subcircuits give
\[
 a_1=1,\qquad a_{m+1}=2^{m+1}+2a_m,\qquad
                         a_m=(2m-1)2^{m-1}.
\]
One can duplicate the setting at both ends of every
switch in the advice. At a site-coordinate layer the
other endpoint is then read at the corresponding fixed
translate, and at an internal layer it is another
position at the same site. This requires one advice bit
per position per layer. Since $u\le t+3$, even the
allowance above gives
\[
          10^3\,2^u(2m-1)<16000X(4t+5)<10^5X(t+1).
\]

Let $q:\mathcal I\to\mathcal F$ name the variables,
using a separate name for each dummy position, and
let $r$ select a representative of each name. Start
with the identity permutation. For each remaining
position $i$, interchange the successors of $i$ and
$r(q(i))$. This inserts $i$ into the cycle for its
name and leaves the other cycles unchanged. Thus the
single program for the resulting permutation $\sigma$
gives, for \emph{every} polynomial weight $P$,
\[
 \sum_{b:\mathcal I\to\{0,1\}}
   \left(\prod_{i\in\mathcal I}1_{b_i=b_{\sigma(i)}}\right)P(b)
       =\sum_{x:\mathcal F\to\{0,1\}}P(x\circ q).
\]

The inverse on surviving assignments is $x=b\circ r$.
Take $P$ to include the external values imposed at
their representatives, all dummy pins, and the signed
factors at the occurrence positions. Imposing an
external value in this sum is equivalent to reading
the bit directly. No pin is imposed on an unused
genuine summed variable. In particular neither the
cycles nor the advice encoding them depends on
any external value or on the signs of the products.

In \eqref{metasize} the external bits $\kappa$ and raw
code output fit this layout. Indeed the output has at
most
\[
 1+BJ(d_0+(2t+1)d_1)+(B\pi+2U_*+A)(b_0+1)
\]
bits per site. Including $K$ inputs, this is at most
$K+1+2BD_*\le X$ by $\smash{b_0\le t}$ and
\eqref{metasize}. Impose validity and route each primary
address, with an occupancy bit and owner, by
\eqref{routingcircuit}. The resulting destination data
give exactly the records of \eqref{cellfactor}, by
comparing owner bits to cell numbers. All other records
use direct copies of slots or comparisons of owners
for internal and further words. Even allowing
$100(t+1)$ operations per record bit, the total size
including routing with $v=1+2t+b_0$ is at most
$10Xt^4$, and advice at most $2Xt^2$, by
\eqref{metasize}.

The initial $1$ in the number of output coordinates
allows a copy of the validity bit at every site.
After summation over the graph variables these copies
agree. If $V_g$ is the copy at $g$ and $c_{g,i}$ are
the $t$ coordinate bits of $g$ supplied as advice, use
\[
       \prod_{g\in G}\left(1-(1-V_g)\prod_{i=1}^t(1-c_{g,i})\right)
             = V_0 .
\]
as the validity factor. It is computed by local
conjunctions and the same final binary test at every site.
The coordinate bits also give the site part of the
source addresses. They fit in the above bounds since
$10^5 X(t+1)+t\le 2Xt^2$.

Let $D_P(\kappa)$ be the full output
record of the code graph, $d$ a variable representing it, and
$G_P(\kappa,d,u)$ the signed integrand of the graph.
Write $V(d)$ for the validity bit of $d$ at site zero. For any
remaining factor $R$ independent of the private
wires $u$,
\[
 \sum_{d,u}G_P(\kappa,d,u)V(d)R(d)
              =V(D_P(\kappa))R(D_P(\kappa)).
\]
This holds with polynomial values for $R$, before
any partial sum test. Thus no specification of the
routing on invalid codes is needed. For valid controls write $k$ for the primary owner list,
$u_o=(1,o,k(o))$ for the address record and $v_o$ for the
primary word at $o$. For either list set
\[
 (R_k v)_b=\begin{cases}
 v_o,&b=\psi_k(o),\\
 0,&b\notin\operatorname{im}\psi_k .
 \end{cases}
\]
Let $G_1,G_2$ be the signed products for the two routing
graphs, with private variables $a_1,a_2$. By
\eqref{routingcircuit},
\[
 \sum_{a_1,a_2}G_1(k,u,u',a_1)G_2(k,v,v',a_2)
       =1_{u'=R_k u}\,1_{v'=R_k v}.
\]
The first bit of $(R_k u)_b$ therefore distinguishes an
unused destination from a routed word equal to zero.
Both halves of $v_o$ reach the destination of $u_o$. The program for the code graph, including the
cycle switches and signs, is fixed by $P$ before
$\kappa$ or any primary input is read.

For a fixed program the graph identity is required for
every $\kappa,d$, including $D_P(\kappa)=0$ when $\kappa$
is invalid. For arbitrary values of the program bits we
still need a plain circuit. Implement each switch by two
selectors, each reading its own copy of the setting.
Inconsistent copies still specify two Boolean outputs.
Decode any unused sign symbol as zero. Each layer is
therefore defined on the whole Boolean cube. Only for
the settings assigned to $P$ do we use the permutation
identity, the agreement of the site numbers with the
coordinates of $G$, and the two routing identities.

Suppose each $B_j$ including face padding has augmented
size $s_B$ and advice $\alpha_B$. Then
$\Phi_P=\mathcal C_P((B_j)_j)$, as a function of the
original binary input, admits a common augmented circuit
of size $s_0$ and advice $\alpha_0$ where
\begin{align}
 s_0&=20Xt^4+B s_B
   +10^4\,2^l\big((C_\psi+l+B+1)B\pi+(l+2)d\big),
      \label{metatotal}\\
 \alpha_0&=3Xt^2+B\alpha_B .\notag
\end{align}
Indeed the transposition on $D_{l+1}\times D_{l+1}$
is the product of the three shears adding the column
to the site, the site to the column and the column to
the site.

The first and last are fixed shifts. The
middle one uses $l+1$ conditional swaps per bit, with
the site coordinates supplied as advice. Apply
\eqref{routingcircuit} once more with $v=W$ to the
primary words. Compare with the two endpoint states
and overflow and impose the remaining side conditions.

Use disjoint auxiliaries for all graphs, sum over the
shared bits and states and multiply the cell circuits.
The extra bits and checks besides the graphs are bounded
by $100W((l+B+1)B\pi+(l+2)d)+K+10B(D_*+1)$ per site,
by counting the $B+1$ states, transposition wires,
shared words, records and endpoint checks. This count includes \(W(B\pi+R_*)\) bits for the outputs of the
word routing graph. Its private bits and factors are already
counted in \eqref{routingcircuit}. By \eqref{metasize},
\[
 C_\psi B\pi(t+1)^4+K+10B(D_*+1)
 \le 16X/t+11X/t^5\le10Xt^4 .
\]
The remaining \(C_\psi B\pi W\) and the displayed word counts
fit the last summand of \eqref{metatotal}. The coordinate bits
used for the transposition may be reused at every layer.

To see which assignments occur in \eqref{metatotal},
fix the advice for $P$ and the input $(\delta,x,y)$.
After summing the private bits of the three plain
graphs, write the entry of the $j$-th cell as
\[
 B_j(\gamma,s,t)
  =\sum_{w\in\mathcal W_j}
       \epsilon_j(\gamma,s,t,w)\,z^{\nu_j(\gamma,s,t,w)}.
\]
Here the record and the two faces are read from
$\gamma,s,t$ as in \eqref{statechain}. The set
$\mathcal W_j$ consists of all assignments of the
private bits of this cell, with signs zero on failed
tests.

For $a=(\gamma,s_0,\ldots,s_B,w_0,\ldots,w_{B-1})$
put $a_j=(\gamma,s_j,s_{j+1},w_j)$. Then
\begin{equation}\label{pathterms}
 \begin{aligned}
 \Phi_P
  &=\sum_{a\in\Gamma\times S^{B+1}\times\prod_j\mathcal W_j}
        \epsilon_a z^{e(a)},\\
 \epsilon_a
  &=L_\gamma(x,s_0)R_\gamma(y,s_B)\prod_{j<B}\epsilon_j(a_j),
 \qquad e(a)=\sum_{j<B} \nu_j(a_j).
 \end{aligned}
\end{equation}
Indeed, for fixed $\gamma,s_j$, expand the sum over
$s_{j+1}$ and $w_j$ against the product to its right,
starting with $R_\gamma(y,s_B)$. Each step adds
one state and one private assignment. The unique
path in \eqref{cellfactor} used $I_T$ on every
unexposed face. With $B_j$ in its place the sum
over paths must be retained. The cutoff applies to
$e(a)$ only after the addition in \eqref{pathterms}.

After the private graph sums, for each control with validity
bit zero extend the remaining summand by zero for every assignment
of the other wires. In this case choose any fixed value
for the deterministic outputs, since both sides of \eqref{forcedpath} vanish.
For a valid control the routing outputs are already
fixed by the two graph identities.

Here is the effect of the remaining wires on this
expansion. Keep the private variables of each cell
in $a$. The extra outputs of the transposition,
the deterministic checks and any pinned padding
form a list $v$ with one prescribed value $v(a)$.

Indeed each wire in order reads only the fixed
inputs, $a$ and earlier outputs. A failed endpoint
test sets the sign to zero even at $v(a)$. If
$\sigma(a,v)$ and $\nu(a,v)$ denote the sign and
exponent before eliminating these wires, then
for every $f$ into an abelian group with $f(e,0)=0$,
\begin{equation}\label{forcedpath}
    \sum_v f\big(\nu(a,v),\sigma(a,v)\big)
         = f\big(e(a),\epsilon_a\big).
\end{equation}

For $v\ne v(a)$ the first wrong wire gives a zero
factor. At $v(a)$ the sign is $\epsilon_a$, and
the exponent is required only if this sign is
nonzero. This applies both to $f(e,c)=cz^e$ and
to the signed evaluation below. The private bits
of the three plain graphs have already been summed
by their graph identities.

\subsection{Computing a truncated value as a signed sum}
\sectionopening{In this subsection, we express the truncated functional \eqref{prescan}~(\S\ref{crossalgebra}) as a signed sum and bound the size of the resulting circuit.}

Retain $r\ge1$ and $H_0=H_{r-1}=h$ from
Proposition~\ref{diagonalcontradiction}. Take $h_0\ge0$
integral. Let the table set $\mathcal A$ satisfy
$|\mathcal A|2^a\le2^b$ and $2D<2^b$. Put
\[
 S_0=10^5(s_0+2^b)(b+1)^3,\quad
 h=h_0 M+1,\quad
 \max_{j<r}H_j<2^w,\quad
                (S_0+1)2^{b+t}+D<2^w .
\]
For the circuit just obtained the integer
\begin{equation}\label{integereval}
         2^h T_r(z_0^h\Phi_P)
\end{equation}
is computed by one plain circuit with advice
$\alpha_0+t$ and size
\begin{equation}\label{evalsize}
        10^5\big(S_0(b+1)+r(t+r+1)(w+r+1)+h_0\big).
\end{equation}
Here all sign factors can be retained as factors in
the signed sum.

At each site evaluate the table at most $2^b$ times per batch.
There is nothing to evaluate if $\mathcal A=\varnothing$.
Otherwise $a\le b$. The index $k$ consists of the $(b-a)$-digit
table number followed by the $a$ binary arguments.
Let $A(k)$ consist of the sign and the unsigned value of $d+D$,
using $b+2$ binary digits and a fixed convention for zero.

Extend \(A\) to all \(b\)-bit indices by the code for zero on
unused indices. Adjoin one constant pair \((k,A(k))\) per index.
For each query, active or not, introduce a trial answer \(y_i\).
Order the records first by the padding bit, then by the index,
then by the bit distinguishing a constant from a query, constants
first. Pin all digits of padding records. Let \(C(y)\) require
equal answers at adjacent nonpadding records of equal index.
For every weight \(F\),
\begin{equation}\label{sortedanswers}
 \sum_y C(y)F(y)=F\big((A(k_i))_i\big).
\end{equation}
Indeed the positions of each index form an interval
containing its table entry. Equality along the
interval forces $y_i=A(k_i)$ for every occurrence.
Conversely these values satisfy every equality. The
comparisons and exchanges have unique outputs, taking
no exchange on a tie of the ordering fields. Hence
there is no multiplicity even for repeated queries.

Batcher's bitonic sorting network~\cite{batcher} on $2^v$ positions has $v(v+1)/2$ layers.
To see this, sort the halves recursively and reverse
the second by a fixed reindexing. At any threshold
the resulting binary string has a single cyclic
interval of ones. For $2m$ positions compare each
pair $i,i+m$, sending the smaller record to $i$.
Thresholding commutes with minimum and maximum.
If the interval has length $L$, the two new halves
have cyclic intervals of lengths
\[
             (L-m)_+,\qquad \min(m,L).
\]
Indeed projection modulo $m$ covers $\min(m,L)$
positions and covers the first $(L-m)_+$ of these
twice, in cyclic order from the initial point.
Either the first half is zero or the second is all
ones. Repeating the comparison in each half therefore
sorts at every threshold in $v$ layers for the merge.
This proves the assertion by induction.

The ordering fields have at most $b+2$ bits.
Compare the initial segments from the most significant bit,
keeping flags for equality and strict inequality.
Each next bit uses at most six binary
gates for these two states. Selecting both records
uses at most six more gates per pair of corresponding
bits, since one selection is two conjunctions and
a disjunction with a possible input negation. Thus
each comparison with exchange requires at most
\[
         6(b+2)+6(2b+4)\le100(b+1)
\]
binary operations.
There are at most $2^{b+1}$ positions per batch and
$\lceil s_0/2^b\rceil$ batches.

Hence the number
of comparisons per site is at most
\[
 (s_0+2^b)(b+1)(b+2)/2 .
\]
Including the adjacent tests, assignments, unary changes,
activation bits and sign factors adds at most
$10^3(s_0+2^b)(b+1)$ gates or bits outside the
comparisons and the original circuit. Indeed a padded
record uses at most $2b+4$ bits, comparisons with its
neighbor and the check of its activation use only a
bounded number of gates per bit, and there are at
most $2(s_0+2^b)$ records.

Pin the padding. The
result fits $S_0$ with no new advice. At the
original position, with its fixed variable index,
use the verified value if active and the code for
exponent zero and positive sign otherwise.

Fix all original summed bits. Write $e_j$ for the
total exponent at $j$ and $E_j=h+\sum_{i\le j} e_i$.
For each index sum the unsigned codes locally and
subtract the constant offset. The local summation
size over all indices is $O(S_0(b+1)+rw)$:
replace three bits of equal weight by the sum and
carry bits until at most two remain in each column.
Each replacement reduces the bit count by one.
Add the last two lines by carrying once.

For bits $x,y,z$ set
\[
 d=x\mathbin{\mathrm{xor}}y,\qquad
 p=d\mathbin{\mathrm{xor}}z,\qquad
 q=(x\wedge y)\vee(d\wedge z).
\]
Then $x+y+z=p+2q$. These five binary gates suffice
for a reduction in one column and also for one position
of a carry addition. In a word of fixed width, adding
the complemented subtrahend with incoming carry one
performs subtraction modulo the power of two of that
width. We read signed results in two's complement.
The bounds below ensure that the required signed results
are represented without overflow.

Let
$u_{g,\lambda}$ be the unsigned code at site $g$
for table occurrence $\lambda$ with index $j_\lambda$.
An inactive occurrence has $u_{g,\lambda}=D$.
Write $\eta_1,\ldots,\eta_t$ for the coordinate
vectors of $G$, $G_i=\langle\eta_1,\ldots,\eta_i\rangle$.
The local outputs and the translated additions are
\[
 A_0(g,j)=\sum_{\lambda:\,j_\lambda=j}(u_{g,\lambda}-D),
 \qquad A_{i+1}(g,j)=A_i(g,j)+A_i(g+\eta_{i+1},j).
\]

Since $G_{i+1}=G_i\sqcup(\eta_{i+1}+G_i)$, for
every set $B'$ of indices we have
\begin{equation}\label{siteprefixsum}
 \sum_{j\in B'} A_i(g,j)=
 \sum_{g'\in g+G_i}\ \sum_{\lambda:\,j_\lambda\in B'}
                  (u_{g',\lambda}-D).
\end{equation}
In particular $A_t(g,j)=e_j$ at every site.
The two unsigned sums on the right, of the codes
and of the offsets, are separately bounded by
$s_0 M2^b<2^w$. Thus $|A_i(g,j)|<2^w$ and, taking
$B'=[j+1]$ at $i=t$ and using $h,H_j<2^w$, we get
\[
       -2^w<E_j<2^{w+1},\qquad |E_j-H_j|<2^{w+1}.
\]
Width $w+3$ including sign therefore suffices
throughout. The tests $0<E_j\le H_j$ reject precisely
the discarded monomials of \eqref{prescan}.

All Boolean operations are defined also on trial
replies that fail an adjacent equality. Interpret a
spare sign symbol as zero and read the unsigned field
as a $b$-bit integer, whatever the sign. For an inactive
occurrence use the positive sign and the offset $D$.
The preceding bounds therefore hold even on incorrect
replies. Compute $h-E_{r-1}$ in width $w+3$, and use
its unsigned bit pattern for the shift, remainder and
comparison gates, retaining the indicated output bits.
If a partial sum test fails, its zero factor makes the
result of those comparisons immaterial. This convention
requires no separate choice of wires on rejected inputs.

For an accepted assignment put $N=h_0M=h-1$ and
$L=h-E_{r-1}$. Since $H_{r-1}=h$, $0\le L\le N$.
Number the $h_0$ bits at site $i\in[M]$ by
$k\in[h_0]$ and put
\[
 L_i=\lfloor L/M\rfloor+1_{i<L\bmod M},\qquad
 k<L_i\ \Longleftrightarrow\ kM+i<L .
\]
In particular $L_i\le h_0$ even when $L=N$.
Division by $M$ is a shift, and the comparison
uses the $t$ site bits in the advice. Pin to zero
all the bits with $k\ge L_i$. For $h_0>0$ put
$m=\lceil\log_2 h_0\rceil$. If $L_i\ge 2^m$, all
$k<h_0$ pass the strict comparison, including when
$h_0=L_i=1$. Otherwise compare the low $m$ bits with
the binary initial strings of all $k<h_0$ in one tree.

From the equality
and less-than bits at an initial string one needs at most
six gates for those at either extension by one bit. There are fewer
than $4(h_0+1)$ nodes using $\lceil\log_2 h_0\rceil$
levels, and for $h_0=0$ no bits are needed.

For an explicit count, the local three-to-two
replacements number at most $S_0(b+1)$. For each
index allow $t+10$ passes of width $w+3$ for the
last two lines, offset, neighbor sums, addition of partial sums
and both tests. The last subtraction, quotient,
remainder and increment use at most ten more passes.
At $20$ gates per bit this requires at most
\[
 20 S_0(b+1)+20(r(t+10)+10)(w+3)+100(h_0+1)
\]
including the tree and pins. Together with $S_0$
and the $h_0$ raw bits this fits \eqref{evalsize}
for each of the numbers of factors and summed bits.

In the next calculation $a$ denotes a full assignment
of the augmented circuit, including the private wires of
the three plain graphs before summation. Write $\epsilon_a$
for its signed product and $E_j(a)$ for its shifted
partial sums. Record the ones among the
$N$ further bits by $J\subseteq[N]$ in the order
$kM+i$.

Write $u$ for all auxiliary table values and
$v$ for the outputs of the new Boolean gates. Order
these gates by layer, in any order within a layer.
In the summation over neighboring sites every addition
reads the preceding layer.

Thus with $a,u,J$ fixed
the product of the gate constraints is
\[
      \prod_\lambda
      1_{v_\lambda=g_\lambda(a,u,J,v_{<\lambda})}.
\]
It is one at just the recursively determined $v$,
even when some later test fails. Let $F_{a,J}(u,v)$
be the product of all factors of this branch, including
these constraints and the adjacent tests. Summing
first over $v$, then applying \eqref{sortedanswers}
in every batch at every site, gives
\begin{equation}\label{fixedbitweight}
 \sum_{u,v}F_{a,J}(u,v)=
 \begin{cases}
  \epsilon_a 1_{J\subseteq[h-E_{r-1}(a)]},
    &0<E_j(a)\le H_j\quad(0\le j<r),\\
  0,&\text{otherwise}.
 \end{cases}
\end{equation}
Indeed the partial sum tests and the pins on $J$ are
now evaluated at the tabulated values.

Thus the
signed sum in this branch is
\[
 \sum_{a\ \mathrm{accepted}}\ \sum_{J\subseteq[N]}
   \epsilon_a 1_{J\subseteq[h-E_{r-1}(a)]}
   =\sum_{a\ \mathrm{accepted}}\epsilon_a\,2^{h-E_{r-1}(a)}
   =2^h T_r(z_0^h\Phi_P).
\]
This proves \eqref{integereval}. In particular the
signed graph identity of the preceding subsection can
be used inside this calculation. At fixed assignments for
the code and the two routing outputs, the exponents
are independent of the private wires of these three
plain graphs. Indeed the right side of
\eqref{fixedbitweight} is linear in $\epsilon_a$ at fixed
exponents and $J$. Thus we can sum over those wires
first and then use \eqref{forcedpath} on the remaining
assignments.

The graph
for the code removes incorrect assignments, then the
validity test removes invalid codes. Only on the
remaining data are the two routing identities needed.
No factor is introduced for an assignment whose value
was obtained by cancellation.

If $\alpha_0+t\le WA$, fix an injection of the advice
positions into the $WA$ further input positions per
site before transposition. Set these bits to the advice
for $P$ and the others to zero. Their transposed words
give the same $\delta$ used as data in $\Phi_P$.
More precisely, let $a(P)$ consist of the program, the
cell data and the site coordinates, let $\iota$ denote
this injection with zero padding, and write $\tau$ for
the transposition. On the original further input $z$,
the evaluator reads the prescribed positions of $z$
and supplies $\tau(z)$ to the cells. At
\[
 z=\iota(a(P)),\qquad \delta_P=\tau(\iota(a(P))),
\]
these two operations recover $a(P)$ and $\delta_P$
respectively. Both maps are fixed before choosing $P$.

Thus the circuit is defined for every original further
input $z$. The multiplicity $2^{h-E_{r-1}}$ is asserted
only with the correct coordinate bits in the program.
Indeed, the count uses the bijection
$(i,k)\mapsto kM+i$ onto $[h_0M]$. On an arbitrary
input two sites might read the same coordinate.
For \eqref{diagcode} we use only $z=\iota(a(P))$,
whereas \eqref{firstcode} is tested on the entire
input space of this same circuit.

Add one branch bit equal along all coordinate
edges.

In one branch perform the preceding computation.
In the other impose equality of primary inputs at
sites differing by the first coordinate of the
$D_{l+1}$ factor, exactly $x=y$, and leave $h_0$ bits
per site free. Indeed, writing $\eta$ for that coordinate
vector, the tests on the primary channels are
\[
       z_{(g',j),p,i}=z_{(g',j+\eta),p,i}
                 \quad\text{for all }g',j,p,i .
\]
Pin all private summed bits of each branch to zero
when disabled, including its assignments and gate outputs.

For a ternary
sign $f$ and enable bit $e$, compute
\[
      p=1_{f=0},\qquad n=1_{f=-1},
      \qquad (1-ep)(-1)^{en}.
\]
Use the last expression as the signed factor,
with $ep,en$ supplied by two Boolean gates.
It is $f$ for $e=1$ and $1$ for $e=0$, including
for a table constantly equal to $-1$. The helper
wires of this calculation are forced in both cases
and are excluded from the pins. Thus each disabled
branch contributes exactly $1$ after summation.
The coordinate edges connect all sites, so the
branch bit has exactly two global choices.

The
resulting signed sum is
\[
     2^h T_r(z_0^h\Phi_P)+2^{Mh_0}1_{x=y}.
\]
Thus \eqref{diagcode} follows from $2^{Mh_0-h}=1/2$.
For instance the following size allowance
suffices:
\begin{equation}\label{diagbudget}
 Y\ge10^7\big(S_0(b+1)+r(t+r+1)(w+r+1)+h_0+
                             W(B\pi+A)+t\big).
\end{equation}
For each of the two indicators of a ternary sign, fix the
first two arguments in each of the four possible ways.
The resulting four unary functions of the third argument
use at most four gates, including constants. Three binary
selections of three gates each then recover the indicator.
Thus the two indicators use at most $26$ gates in all.
Including indicator factors, unary signs and the pin on each
original private bit requires less than $50$ times
the bound in \eqref{evalsize} for factors and for
summed bits separately. The equality branch and
the shared bit use at most $10(WB\pi+h_0+t+1)$
further positions per site. The advice for both
the code and the site numbering occupies the
same fixed input positions for every entry.

\proofstep{The test that fails for a given code}
We spell out the consequence for \eqref{firstcode}.
Fix the layout, the cell circuits and the heights.
For the code $P$ choose the switch settings, signs
and pins just constructed. Include the site numbers
and the cell advice in the same string $\delta_P$.
All remaining advice positions may be set to zero.
In particular the further words used as data in
$V_P(E)$ are the words of this very string.

For a fixed control $\kappa$ and an auxiliary record $d$,
sum first over the bits of the switch network. With
the ordinary variables denoted by $v$, the result is
\[
 \sum_{b=b\circ\sigma^{-1}}\!
     \prod_{\lambda} f_{\lambda}(b)
   =\sum_v G_P(\kappa,d,v)
   =1_{d=D_P(\kappa)} .
\]
The product includes the external pins. The first
equality uses one free bit per unpinned cycle, including
a cycle for an unused summed variable.

The other
summations can be left unevaluated since they use
only $\kappa,d$ and their own private bits.
Multiplication by $V(d)$ now removes the invalid
controls. For each surviving term sum the two routing
graphs in the same way. Thus the monomials left for
the partial sum calculation, with their signs, sum to
$z_0^h\mathcal C_P((B_j)_j)(\delta_P,x,y)$.
The calculation is additive, so this order of
summation is allowed even when different choices of
private bits cancel.

Put $z_{xy}=(\delta_P,x,y)$. Under \eqref{cellpair}
and the numerical hypotheses of the diagonal argument
we have, for this one plain circuit $U$,
\[
 \forall P\quad \exists x,y\in S,\qquad
 \left\|2^{-h}U(z_{xy})-
     T_{i_0}\big(z_0^h V_P(E)(z_{xy})\big)\right\|_{\R/\Z}
       >2k_0/2^s .
\]
Indeed the reverse weak inequality for every pair
would give the first step of the preceding rank
argument at $\delta_P$. All subsequent steps are
at this same string by \eqref{diagcode}.

In particular
\eqref{fixedbitweight} is used only with the site
numbers supplied by $\delta_P$. No correctness of
the site numbers in any other string is required.
For a failing pair $(x,y)$ take the multiplier
\[
    L_z=1_{z=z_{xy}}z_0^h,\qquad
    \sum_z\|L_z\|_D=2^{h/D}\le2^{c_1}.
\]
Since $H_0=h$, this one input
already contradicts \eqref{firstcode}.
\subsection{Routing with little overflow}\label{psiproof}
\sectionopening{In this subsection, we construct the routing circuit of \eqref{routingcircuit} and bound the number of addresses that exceed the prescribed limit for a cell.}

We prove \eqref{routingcircuit} with $C_\psi=Cq^2$
for an absolute $C$.

Write $N_0=B\pi$ and suppose that $q$ is a positive integer with
\begin{align}
 1\le q,\quad 1\le B\le2^{b_0}\le M,\quad
 q\,2^{\lfloor t/2\rfloor+3}&\le\pi,\qquad N_0\le M,\notag\\
 C(1+\lfloor\log_2 q\rfloor)B N_0&\le qR_*,
                \qquad R_*\le N_0 .\label{routecond}
\end{align}
All the networks below are fixed before the data are
given. Decisions about destinations depend only on
the owner list.

\proofstep{Compressing a sparse subset}
For $1\le a\le N_0\le 2^i a$, there are $i+4$ maps
from $[N_0]$ into $[256a]$ such that on every subset
of size $u\le a$ at least one map leaves at most $u/2$
points in nonsingleton fibers. Indeed, for one random
map, failure implies that more than $u/4$ points
repeat earlier values in a fixed enumeration. The
probability is at most $2^u(u/(256a))^{u/4}$ by
specifying the repeat positions.

For independent maps
the union bound over nonempty subsets gives at most
\[
 \sum_{u=1}^a
   \left[\frac{\e N_0}{u}
          \left(\frac12(u/a)^{1/4}\right)^{i+4}\right]^u
             \le\sum_{u\ge1}(\e/16)^u<1 .
\]
Cycle through the maps $t+1$ times. Remove every
singleton of the remaining set, routing it to its
pair (map, value). Each pass at least halves the size
since singletons persist until removed. A used pair
cannot recur, as the fiber is now empty.

This proves
injectivity into $256a(i+4)$ positions.
Singleton flags are computed by
adding occupancy bits capped at two within each fixed
fiber. Accumulate for each input the map of its removal
by one flag per map. Route the $v$ data bits only once
at the end by masked disjunction in each fiber. The
size is $O((i+4)N_0(t+1+v))$, including zero fill.
In particular the number of passes does not multiply
the number of gates used to copy the data.

\proofstep{Matching target colors at one site}
Take $N_0$ sources and $N_0$ targets with $B$ possible
colors and inactive records allowed. Suppose for each
color its active source count exceeds its active target
count by at most $N_0/q$. There are $3q^2$ permutations
between the lists meeting every pair of subsets of
sizes $>N_0/q$. Indeed a random permutation misses
such a pair with probability at most
$\exp(-N_0/q^2)$, and $4^{N_0}\exp(-3N_0)<1$.

Apply the permutations in order, matching all remaining
active pairs of equal color and retiring both endpoints.
For each color at least one remaining count is
$\le N_0/q$. The remaining source count for that
color is thus at most $2N_0/q$. Use the preceding
compression with
\[
    a=\min(N_0,\lfloor2BN_0/q\rfloor+1),\qquad
                       i=1+\lfloor\log_2 q\rfloor .
\]
We obtain $O((1+\log q)BN_0/q)$ overflow places
and size $O(q^2N_0(v+t+1))$ for this step, including
the color comparisons and occupancy bits.

\proofstep{Balancing across sites}
At each site sort just the active flags and colors,
taking inactive positions last. Use these sorted keys
as targets for the preceding matching. This requires
$O(N_0(t+1)^3)$ for sorting by the network above.
The counts agree exactly. Keep the overflow separately.
In the ordinary positions each color now occupies a
subset of an interval of length equal to its old count.
Translate the site of position $p$ by the vector of
index $p\bmod m_1$ in the first coordinate subspace
of order $m_1=2^{\lfloor t/2\rfloor}$.

The new count
for a color at $g$ is at most
\[
     \frac1{m_1}\sum_{u\in G_1} n(g-u)+m_1
\]
if $n$ was its old count, by counting one residue class
in each interval. At the receiving sites sort the current keys again and match to
these sorted keys, putting the second overflow aside. This gives
fresh intervals before the next translation. Write \(n'(g)\) for
the number of arrivals of the given color before this matching.
Translate position \(p\) by the element of \(G_2\) of index
\(p\bmod m_2\), where \(G=G_1\oplus G_2\) and \(m_2=M/m_1\).
Counting each residue class in the fresh intervals gives
\[
 n''(g)\le m_2^{-1}\sum_{v\in G_2} n'(g-v)+m_2
 \le M^{-1}\sum_{u\in G}n(u)+m_1+m_2
 \le \pi+1+m_1+m_2 .
\] Here
$1+m_1+m_2\le4m_1\le\pi/q\le N_0/q$.

Finally match to the fixed list of $\pi$ targets per
cell. Each of the three matchings has its own overflow,
so \eqref{routecond} suffices after enlarging $C$.

The translations used only fixed offsets. Unoccupied
ordinary and overflow positions contain zeros, and
each used ordinary position has the prescribed color.
Summing the sizes gives \eqref{routingcircuit}.
The sorting of keys alone is essential to this estimate
when $v$ is large.

To see explicitly that routing can be reused on
different data, take each list of maps and permutations
once for the given sizes. Set a source flag at its
first successful match and a target flag at the
same step. When compressing the leftover sources
use the removal flags in place of the match flags.

For each target $b$, including an overflow target,
its output in position $h$ is
\[
       \bigvee_{(a,j)\,:\,\pi_j(a)=b}
         \big(\mathrm{flag}_{a,j}\wedge x_{a,h}\big),
\]
where $\pi_j$ denotes the corresponding fixed map.
For overflow the map number is part of $b$.
The flags are disjoint at every target and their
sum is one at every active source, counting all
ordinary and overflow outputs. Inactive inputs
never contribute.

The two translations only permute
ordinary positions, and overflow is set aside as
soon as it occurs. Thus the full map is an injection.
The sum of the fan-ins in this display per bit is
at most $(3q^2+i+4)N_0$ at one matching step.

Each removal flag is accumulated during the passes,
so this bound does not include a factor $t+1$.
Use this circuit with a leading occupancy bit on
the metadata and the very same choices on the two
word halves. No part of a vector participates in
the construction of the flags.

The matching part of $\psi$ can use the same edges
for every assignment of the colors. Lemma~\ref{edgehits}
below permits the choice in \eqref{routingcircuit}
\[
             C_\psi=C q(1+\lfloor\log_2 q\rfloor)
\]
with the same overflow hypothesis \eqref{routecond}.
Write $N=N_0$.

\additionalresult
\begin{lemma}[One list of edges for all colors]\label{edgehits}
For integers $N,q\ge1$ put
\[
 m=\lfloor N/q\rfloor+1,\qquad h=1+\lfloor\log_2 q\rfloor,
 \qquad L=4Nqh .
\]
Given two lists of $N$ positions there are $L$ ordered
pairs $(a_j,b_j)$, repetitions allowed, such that
\begin{equation}\label{fixedrouteedges}
 |A|,|C|\ge m\quad\Longrightarrow\quad
 (a_j,b_j)\in A\times C\quad\text{for some }j\le L .
\end{equation}

Here $A$ is in the first list and $C$ in the second.
\end{lemma}
\begin{proof}
For $q=1$ the condition is empty. Otherwise the number
of lists missing some such product is bounded by
\[
 \binom Nm^2(N^2-m^2)^L<(N^2)^L .
\]
Indeed it suffices to count products with both sizes
$m$. After division by $(N^2)^L$ the bound is at most
\[
 \exp\left(2m\log(\e N/m)-Lm^2/N^2\right)
 \le\exp\left(2m(1+\log q)-4hm\right)<1 .
\]
Here $\binom Nm\le(\e N/m)^m$ follows by taking the
term of degree $m$ in $(1+m/N)^N\le\e^m$.
Equivalently start with all these products and take
at each step the first pair in a fixed ordering
meeting the largest number of remaining products.
The mean over pairs is $m^2/N^2$ times the remaining
count. Removing the products met gives the same bound
on the final count, hence zero.
\end{proof}\endgroup

Retain $m,h,L$ from Lemma~\ref{edgehits}. Only the resulting list enters the circuit.

Let $u_a,v_b$ be the current activity bits, and
$c_a,c'_b$ the colors. In order of the chosen edges
compute
\[
 \eta_j=u_{a_j}v_{b_j}1_{c_{a_j}=c'_{b_j}},\qquad
 u_{a_j}\gets u_{a_j}(1-\eta_j),\qquad
 v_{b_j}\gets v_{b_j}(1-\eta_j).
\]
These are successive wires, with each activity bit
read at its latest occurrence. For a given color
let $A,C$ now be the two sets left at the end.
No edge joins them, since its endpoints would both
have been active when it was tested.

Thus
$\min(|A|,|C|)<m$ by \eqref{fixedrouteedges}. Their
difference is unchanged, so $|A|-|C|\le m-1$ gives
$|A|\le2(m-1)$. This is the same bound used in the
compression. It holds simultaneously for all colors.
The bit at target $b$ in position $i$ is
\[
           \bigvee_{j:b_j=b}(\eta_j\wedge x_{a_j,i}).
\]
At most one term is enabled, and a source is used
at most once. Empty disjunctions give the required
zero fill.

The color tests and updates take
$O(L(t+1))$ gates, and the total number of inputs
to the disjunctions per bit is $L$. Thus the size
for $v$ bits is $O(Nqh(v+t+1))$ at each matching.
Compression, sorting the keys and the two translations
are as before. Every wire of the scan is forced
by the two colored lists.

In particular the three
scans and their overflow decisions can be used on
the metadata and on the two word halves with exactly
the same destinations. Including the occupancy bit
locates a used word even when both halves are zero.

\section{From signed contractions to word operations}
\sectionopening{In this section, we convert the signed contractions of Proposition~\ref{tworoutes} into operations on words. The integer
$n$ again denotes the length of a small block. Put
$\Lambda(w)=(1+\lfloor\log_2 w\rfloor)^3$.
A triple at index $i$ with parameters $(e,b,\zeta,m)$
means three polynomials $G,E,Z$ in $z_i^{\pm1}$ of
norm at most $2^m$ satisfying the hypotheses on the
evaluations in \eqref{prefixthree} for one predicate.
The letter $E$ here denotes the small error.}

All local circuits in this section are ordinary augmented
circuits, namely circuits on one site in the convention of
Section~\ref{diagonalarg}. We count the auxiliary bits and the
factors separately. A table is specified by its sign and
integer exponent functions, with its indeterminate fixed by
the name of the table. In a logarithmic norm bound $b$ we
mean $\|P\|_D\le2^b$, also for $P=0$.

All lengths, counts and the parameters $C,C'$ in the two
constructions are integral. In each construction we assume
only the corresponding expansion \eqref{dyadicexp} at the
specified $n,C,C'$. In the translation case we retain the
decomposition of each coefficient in \eqref{packedslots}
into at most $2^n$ signed contractions with $4n$ bits per
directed edge, before adding the fifth word.

Under \eqref{treefour} the proof of Proposition~\ref{tworoutes}
gives these expansions at every sufficiently large block length.
In Section~\ref{crossconclusion} we derive them at a finite
list of lengths from simultaneous approximations. Neither
construction compares expansions at different block lengths.
The choice of a table specifies a function on its bit arguments.
It is made before the external words or the control bits are chosen.

\subsection{Amplification by blocks}\label{amplifyword}
\sectionopening{In this subsection, we group the terms of the dyadic expansion \eqref{dyadicexp}~(\S\ref{cross1}) into blocks to obtain the approximation \eqref{amptriple}.}

For an indicator $I$ use \eqref{dyadicexp} with
\[
          L=(C+b_*)n,\quad H=C'n,\quad
                    s=Cn,\quad z=b_*n.
\]
Write a power $2^a$ as the monomial $z_i^{-a}$.
Expand the integers of the two errors into signed
binary digits. For the low error $2^{-L}E_{\rm int}$
use the powers $2^{k-L}$, and for the high error
$2^H Z_{\rm int}$ the powers $2^{H+k}$, $0\le k\le z$.
Denote the new polynomials by $E_0,Z_0$ and the sum
of the principal contractions with their powers by
$G_0$. Each power has exponent bounded in absolute
value by $(C+C'+b_*)n$. Assume $D$ at least this large,
so each monomial has norm at most two.

For $N$ blocks and cutoff $\kappa$ use the following
three sums of products, with local choices independent
up to the indicated counts.
\begin{center}
\begin{tabular}{lll}
\toprule
sum&allowed factors&condition\\
\midrule
$G$&$G_0,E_0,Z_0$&$\#E_0,\#Z_0\le\kappa$\\
$Z$&$G_0,E_0,Z_0$&$\#E_0\le\kappa<\#Z_0$\\
$E$&$E_0,I,-E_0$&$\#E_0>\kappa$ (positive choice only)\\
\bottomrule
\end{tabular}
\end{center}
Indeed, on evaluating, the complementary choice
$G_0+Z_0$ equals $I-E_0$. Thus the evaluations sum
to the product of the indicators, with
\begin{equation}\label{amptriple}
 |\operatorname{ev} E|\le2^{2N-Cn\kappa},\quad
 \operatorname{ev} E\in2^{-LN}\Z,\qquad
 \operatorname{ev} Z\in2^{H\kappa-LN}\Z .
\end{equation}
For the first bound sum over sets of positive choices
and use $|I-\operatorname{ev}E_0|\le2$. The last bound
uses the divisibility of each high digit separately.

The two cutoffs can also be chosen independently, as
needed for the estimate in \eqref{prefixthree}. For $N$ blocks
write $g_j,e_j,z_j$ for the three evaluated entries,
so that for $j\in S=[N]$
\[
 I_j=g_j+e_j+z_j,\quad I_j\in\{0,1\},\quad
 |e_j|\le\epsilon\le1,\qquad
 e_j\in2^{-L}\Z,\qquad z_j\in2^H\Z
\]
with $H,L\ge0$ integral. For a letter $f$ write
$f(A)=\prod_{j\in A} f_j$, including $f(\varnothing)=1$.
Put
\[
       U(A,B)=e(A)z(B)g(S\setminus(A\cup B)).
\]

For $k,l\ge0$ integral the three values are
\[
 \begin{aligned}
 G_{k,l}&=\sum_{\substack{A\subseteq S\\|A|\le k}}
             \sum_{\substack{B\subseteq S\setminus A\\|B|\le l}}
                      U(A,B),\\
 Z_{k,l}&=\sum_{\substack{A\subseteq S\\|A|\le k}}
             \sum_{\substack{B\subseteq S\setminus A\\|B|>l}}
                      U(A,B),\\
 E_k&=\sum_{\substack{A\subseteq S\\|A|>k}}
                  e(A)\prod_{j\notin A}(I_j-e_j).
 \end{aligned}
\]
\additionalresult
\begin{lemma}[Independent cutoffs]\label{twocutoffs}
With the preceding notation,
\[
 \begin{aligned}
 I(S)&=G_{k,l}+Z_{k,l}+E_k,\\
 |E_k|&\le 2^{2N}\epsilon^{k+1},\qquad E_k\in2^{-LN}\Z,\\
 Z_{k,l}&\in2^{(H+L)(l+1)-LN}\Z .
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Expand $I_j=e_j+(I_j-e_j)$ first and then
$I_j-e_j=z_j+g_j$ only for $|A|\le k$. This proves
the identity. The count for $E_k$ is on $A$ alone. In its complement a choice of $-e_j$
does not increase this count, regardless of its sign
after evaluation. Hence
\[
 |E_k|\le \sum_{a=k+1}^{N}\binom Na\epsilon^a2^{N-a}
 \le 2^{2N}\epsilon^{k+1},\qquad E_k\in2^{-LN}\Z.
\]
Since $g_j\in2^{-L}\Z$, for $|B|>l$ we have
\[
 U(A,B)\in2^{H|B|-L(N-|B|)}\Z,\qquad
 Z_{k,l}\in 2^{(H+L)(l+1)-LN}\Z .
\]
\end{proof}\endgroup

In Lemma~\ref{twocutoffs} take $k=l=\kappa$ and
$\epsilon=2^{-Cn}$ to obtain \eqref{amptriple}.
For a list of fewer than $u$ predicates, first complete it to
length $u$ by the triple $(1,0,0)$. All nonprincipal
choices at the added positions have value zero. For \eqref{prefixthree} use
$N=u$, $k=l=\sigma$, $L=b$, $H=\zeta$ and
$\epsilon=2^{-e}$.

The earlier value $T_i(L_y)$
lies in $2^{-H_{i-1}}\Z$. Thus its product with
$Z_{\sigma,\sigma}$ is integral whenever
\[
           (b+\zeta)(\sigma+1)\ge bu+H_{i-1},
\]
which follows from the stated hypotheses. Summing
the absolute low errors requires at most
$2^{c+2u-e(\sigma+1)}$ before the last partial sum test.

We use a simple wiring observation. Given $L_0$
bits with individual activity flags, the list of active
bits in order, zero padded, and its inverse on the active
positions require $O(L_0\Lambda(L_0))$ Boolean gates.
Sort by inactivity and original position with the
network in the proof of \eqref{integereval}, and keep
the swap decisions to run the inverse.

Check the zero
padding to prevent extra multiplicities in sums.
Counts and comparisons of lengths have the same bound.
All these operations, including the computation of
the flags from ordinary binary lengths, may be imposed
by graph factors with unique extensions.

More explicitly, an empty list requires no gates. For
$L_0>0$ give each bit its original position and a bit for
inactivity. Pad to the next power of two with distinct
inactive positions. Each comparison and exchange takes
$O(1+\log L_0)$ binary gates. The number of comparisons is
$O(L_0(1+\log L_0)^2)$. To unpack a string of length $a$,
require the active count to be at most $a$ and the unused
tail to be zero. Supply zeros for all remaining inactive
positions and reverse the exchanges. Every decision is
determined by the activity bits and positions alone.
In our applications the activity bit of a position in a
field is a comparison with a length given in
$O(1+\log L_0)$ bits. Thus the length tests, the counts
and the inverse operation satisfy the same bound.

\subsection{The four-cycle at word length}\label{wordcycle}
\sectionopening{In this subsection, we apply Proposition~\ref{tworoutes} to construct a common table for the four-cycle at several word lengths.}

\begin{lemma}[A common table for the four-cycle]\label{cyclewordtriple}
Fix $x\ge1$ and put $\rho=6(x+1)$. Suppose the expansion
\eqref{dyadicexp} for $X_n$ in Proposition~\ref{tworoutes}(1)
is given at the specified $n,C,C'$. There are constants
$K,n_0$ depending only on $x$ with the following property. Assume
\begin{equation}\label{cycleconditions}
 1\le C,\quad 32(x+1)(C+5)\le C',\quad n\ge n_0(C+C')^3,
 \quad n\mid w,\quad 48n\le w,\quad D\ge(C+C'+5)n .
\end{equation}
One table on $8n+8$ bits suffices for all $0\le x'\le x$
and $w$ as above, at any specified index $i$.

The predicate $X_{x'w}$ admits a triple with
\begin{equation}\label{wordparams}
 \left(\lfloor Cw/32\rfloor,\ (C+5)xw,\
             \lfloor C'w/32\rfloor,\ K w\Lambda(w)\right).
\end{equation}
Each error polynomial is computed by an ordinary
augmented circuit of size at most $K w\Lambda(w)$.
The principal polynomial is
\begin{equation}\label{wordgsum}
 \sum_{c=0}^{x'}\ \sum_{\theta\in D_w}
 \sum_{u_0,u_1,u_2,u_3\in D_{(x'+1)w}}
    \prod_{v=0}^3 A_{cv}(\theta,X_v,u_{a_v},u_{b_v}),
\end{equation}
where $a=(0,0,1,1)$, $b=(2,3,3,2)$.
Each factor has the same circuit size bound and norm
at most $2^{2K w\Lambda(w)}$. On its support $\theta$
determines $c$ independently of $v$ and the other
arguments. Only the first $c$ words of $u_{a_v}$
and the last $x'+1-c$ words of $u_{b_v}$ may be
nonzero.

\end{lemma}
\begin{proof}
Use the expansion of Proposition~\ref{tworoutes}(1) with
$\rho=6(x+1)$, $b_*=5$, $N=x'w/n$,
$\kappa=\lfloor w/(12n)\rfloor$. We have
$64N\le w$ on taking $n_0\ge64x$, and
$16n\kappa\ge4w/3-16n\ge w$. Consequently
\[
 \begin{aligned}
 Cn\kappa-2N&\ge Cw/16-w/32\ge Cw/32,\\
 H\kappa-LN&\ge C'w/16-(C+5)xw\ge C'w/32,\\
 LN&=(C+5)x'w\le(C+5)xw .
 \end{aligned}
\]
These give the first three entries of \eqref{wordparams} by
\eqref{amptriple}. For $x'=0$ the empty product gives
$G=1$ and $E=Z=0$, with $c=0$ and all summed strings
pinned to zero in \eqref{wordgsum}. For each block a selector identifies
a principal term, a digit of either error, a negative
low digit, or the exact indicator. Include the type
and, for a principal term, its length $p$ on the first
two edges.

Use a fixed field for the type, $\lfloor n/\rho\rfloor$
bits for a principal index and fields of $O(\log(n+2))$
bits for the length and digit index, setting unused fields
to zero. For all sufficiently large $n_0$ this takes at
most $2n/\rho$ bits per block. The total length is then
at most $2x'w/\rho\le w/3$. For each principal index
choose its decomposition once, including $p$, even if
several decompositions would give the same tensor.

The table returns zero on an incorrect length. Thus the
wiring may use the stated length without computing it
from the principal index. In $G$ at most $2\kappa$ exceptional
blocks need all four input pieces made public.
Pack these into another $8n\kappa\le2w/3$ bits of
$\theta$ and pin the rest. Require each vertex's
own pieces to agree with the public copy.

For the principal blocks put $P=\sum p$ and
$Q=\sum(n-p)$ over just these blocks. Take
$c=\lceil P/w\rceil$. Then
\[
             P\le cw,\qquad Q\le(x'+1-c)w .
\]
At every vertex require the same type and count conditions,
the unused selector fields to vanish, and the declared
lengths of principal terms to lie in $[0,n]$. For fixed $c$
also test $P=0$ if $c=0$ and $(c-1)w<P\le cw$ otherwise.
A length in $[0,n]$ incorrectly associated to a name is
rejected by the lookup itself. Thus a nonzero local factor
determines $c$ from $\theta$ alone. In each edge string
require all positions outside the actual $P$ or $Q$ occupied
positions to vanish, including those inside a partially
used word.

Put the successive $p$-bit strings at the beginning
of the first pair of edge lists and the $(n-p)$-bit
strings at the end of the other pair. Check all
unused bits are zero. Each endpoint unpacks the same
indices by the wiring observation. At a principal block
use the table to return the prescribed local sign,
including the power at vertex zero only.

At an
exceptional block evaluate the digit on the public
data at vertex zero, using unit factors elsewhere.
The selectors alone determine $c$. Once the external
inputs are fixed, the checks also determine the public
copies and all padding uniquely. The remaining edge sums
contract the specified tensors.

For $E,Z$ the whole input is available. Sum over
selectors satisfying the corresponding count tests
and contract each principal block internally.
In block $b$ use a private string $y_b$ of $2n$ bits.
For a principal selector $j$ split it into consecutive
fields of lengths $p,p,n-p,n-p$. Write $y_b|_v$ for
the two fields incident to vertex $v$, $X_{bv}$ for
the corresponding external input and $a_{jv}$ for the
local factor of $T_j$. With $D_b(\lambda)$ the signed
digit monomial or the exact indicator, the block sum is
\[
 \sum_{y_b}
 \begin{cases}
 z_i^{-h_j}\prod_v a_{jv}(X_{bv},y_b|_v),
                    &\lambda=j\text{ principal},\\
 1_{y_b=0}D_b(\lambda),&\text{otherwise}.
 \end{cases}
\]
The selectors for $E_0$ and $-E_0$ remain distinct even
for a vanishing digit. Only the former counts towards
$\#E_0>\kappa$ in $E$, irrespective of the digit sign.
Thus every unused private string has exactly one allowed
value. The zero tests and switches use $O_x(Nn)$ gates.

For clarity, the permutation of the private bits uses the
separate bound for packing.  In each of four fields of length
$n$ mark respectively the first $p,p,n-p,n-p$ positions. Read $p$ as zero for a nonprincipal index or an invalid
length, retaining the separate rejection of invalid lengths
on principal indices. Sort by activity, active positions
first, breaking ties by the original position.
Their total is $2n$.  Undo the sorting permutation of the
activity bits on the string $(y_b,0^{2n})$.  The four
resulting fields have their unused suffixes zero and their
active entries in the prescribed order.  The same fields
are read at both ends of each edge.  The length checks and
this permutation have at most $O(n\Lambda(n))$ gates per
block, hence $O_x(w\Lambda(w))$ in all.  The declared length
is tested by the table, so no search through the principal
indices enters this bound.

A single table can serve all these purposes by a
mode and vertex index. Even supplying four $n$-bit
external pieces and two padded $n$-bit edge indices
leaves room for the selector and flags in $8n+8$ bits.
The table sends invalid encodings to zero. Its
definition uses just the small-block decomposition.

Let $s_0=K_0w\Lambda(w)$ bound both the number of auxiliary
bits and the number of factors in any of the local circuits
just constructed, with $K_0$ independent of $n,C,C',w$.
For fixed inputs the sum has at most $2^{s_0}$ terms, each
of norm at most $2^{s_0}$. Hence
\[
 \max\{\|E\|_D,\|Z\|_D,\max_{c,v}\|A_{cv}\|_D\}
 \le 2^{2s_0},\qquad
 \|G\|_D\le (x'+1)2^{w+4(x'+1)w+8s_0}.
\]
The latter estimate counts all values of the shared indices,
including those subsequently excluded by the zero tests.
Since $x'\le x$ this proves the asserted bounds on enlarging
the constant.
\end{proof}
\subsection{Two cuts of the square}
\sectionopening{In this subsection, we factor the polynomial \eqref{wordgsum} across two partitions of the square and count the shared words in \eqref{squarecuts}.}

For $x'=4$, write $G=G^{(0)}+G^{(1)}$ by taking
$c=4$ and $c<4$, respectively.

For each of the following
partitions every polynomial is a sum of products of
a left and right function over the indicated number
of shared $w$-bit words:
\begin{equation}\label{squarecuts}
\begin{array}{c|cccc}
  &G^{(0)}&G^{(1)}&E&Z\\ \hline
 01\mid32&3&8&8&8\\
 03\mid12&8&7&8&8 .
\end{array}
\end{equation}
Indeed in the first special entry share $\theta$ and
the last word on each edge of the second pair. In the
second share $\theta$ and the first three words on
each edge of the first pair.

For $c<4$ sum over $c$
at each side independently. Only equal choices survive
since $\theta$ determines $c$ on the support. Sum the
two internal edges on their own sides.

In all other
cases share the eight external words of one side,
enforce equality there and evaluate the polynomial on
the other. To sum a bounded list of circuits, use one valid selector
code per summand. Pin only the original private auxiliary bits of every other
summand to zero. Switch each unselected table factor to one.
For an ordinary ternary factor compute the two bits indicating
a zero value and a negative value by a fixed Boolean circuit.
Use them to impose the zero test and sign only when the
summand is selected. The auxiliary bits computing these
indicators are determined also in the unselected case.
Thus each summand occurs with multiplicity one.
Thus the side functions still have size $O_x(w\Lambda(w))$,
and log norm bounded by twice an enlarged size bound.

\proofstep{The common selector and the two cuts}
Here is a verification with the external arguments
fixed arbitrarily. Write $i,j$ for the two indices
from the first pair of edges, $k,b$ for those from
the second. For a set $C_0$ of values of $c$ the
contribution at fixed $\theta$ is
\[
 \sum_{c\in C_0}\sum_{i,j,k,b}
        A_{c0}(i,k)A_{c1}(i,b)A_{c2}(j,b)A_{c3}(j,k).
\]
The two factorizations of this same polynomial are
\begin{align*}
 &\sum_{k,b}
  \left(\sum_{c\in C_0,i} A_{c0}(i,k)A_{c1}(i,b)\right)
  \left(\sum_{c'\in C_0,j} A_{c'3}(j,k)A_{c'2}(j,b)\right),\\
 &\sum_{i,j}
  \left(\sum_{c\in C_0,k} A_{c0}(i,k)A_{c3}(j,k)\right)
  \left(\sum_{c'\in C_0,b} A_{c'1}(i,b)A_{c'2}(j,b)\right).
\end{align*}

In either expansion $A_{c0}A_{c'2}=0$ for $c\ne c'$
by validation of the same selector at opposite
vertices. This holds even with independently chosen
external arguments at those vertices. For $C_0=\{4\}$
in the first line and $C_0=\{0,1,2,3\}$ in the second,
extension of the shared indices by zeros is a bijection
onto the allowed padded strings, with any further
restrictions enforced by the local factors. Unused
values of $\theta$ give zero. This proves the two
short counts without an additional index for $c$.

There is a second division of the same terms which
uses one fewer word in the first line. Use $P,Q$ from
Section~\ref{wordcycle} and let $b_0$ be $n$ times
the number of exceptional blocks. If $a_0$ bits
specify the selectors, then
\[
        P+Q+b_0=4w,\qquad 3a_0\le w,\qquad 6b_0\le w .
\]
For this alternative replace both pieces simultaneously.
Use the selector test $6P\ge19w$ for the first and
$6P<19w$ for the second, in both placements. The second
piece can now contain terms with $c=4$. Its short
representation uses the actual $P$ bits on each edge
of the first pair, before rounding to whole words. In either cut take the side containing
vertex zero to evaluate all exceptional digits.
For each exceptional block send it just the two
$n$-bit arguments from the other side.

Indeed the two
public copies belonging to the evaluating side have
a unique value there by the local equality checks.
Sum them out first. On the other side the exceptional
factors only check their own copies and the selectors.
The sign and monomial are computed once, on all four
arguments, at vertex zero.

On each cut edge concatenate its principal indices
and one of the two transmitted arguments per exceptional
block, in block order. Share the selector string first,
then the two lists, with zero padding to the stated
total. The lengths obey
\begin{align}
 6P\ge19w&\ \Longrightarrow\
       a_0+2(b_0+Q)=a_0+8w-2P\le2w,\notag\\
 6P<19w&\ \Longrightarrow\
       a_0+2(b_0+P)\le7w .\label{shortcuts}
\end{align}
Both sides decode the same lengths and recompute
$c$ from the selectors. Padding and unpacking use
the wiring of Section~\ref{amplifyword}. Each tuple
of summation indices therefore has precisely one
encoding, also when a length is zero.

In the two
other principal entries send the eight external
words and evaluate the corresponding piece with its
new test on $P$. This gives the lines $(2,8,8,8)$ and
$(8,7,8,8)$ in place of \eqref{squarecuts}. The
polynomial $G$ is unchanged. The bounds for each
piece follow by the same count of gates and
summation bits, with an enlarged absolute constant.
In particular the division uses no value obtained
by cancellation of monomials.

\subsection{Translations on a fixed binary group}
\sectionopening{In this subsection, we use the second part of Proposition~\ref{tworoutes} to represent translations on a binary group by one table.}

\begin{lemma}[A common table for translations]\label{translationwordtriple}
Suppose the expansions \eqref{dyadicexp} of
Proposition~\ref{tworoutes}(2) are given at the specified
$n,C,C'$ for the translations, with the signed contractions
in each exponent class of \eqref{packedslots} retained.
Take the fixed group
$H_0=D_k$ of order $h_*$, with $d$ generators,
$\beta=d$, $l_d=5$. There exist $K,n_0$ depending
only on this fixed data and $b_*$ from that proposition
such that for
\begin{equation}\label{cayleyconditions}
 C\ge1,\quad C'\ge K(C+b_*),\quad n\ge n_0(C+C')^3,
 \quad n\mid w,\quad Kn\le w,\quad D\ge(C+C'+b_*)n
\end{equation}
one table of arity $Kn$ at index $i$ gives the following
triples for every translation by $q\in H_0$.

The predicate
is $v\mapsto v+q$ matching $\beta$ outgoing words at
$v$ with the incoming words at $v+q$. The parameters are
\begin{equation}\label{cayleyparams}
   \left(\lfloor Cw/K\rfloor,\ (C+b_*)w,\
      \lfloor C'w/K\rfloor,\ Kw\Lambda(w)\right).
\end{equation}
All three polynomials are contractions on the same
directed graph. Each edge carries $l_d+1$ words for
$G$ and $2\beta h_*$ words for either error. Local
factors use circuits of size at most $Kw\Lambda(w)$
with log norm at most twice this bound.

\end{lemma}
\begin{proof}
If $d=\beta=0$, the spanning condition forces $H_0=\{0\}$.
The sole predicate has no arguments and is identically one.
Use $(G,E,Z)=(1,0,0)$, with the corresponding constant
local factors on the sole vertex and a constant table.
We may therefore suppose $d=\beta\ge1$.

Use $N=w/n$ blocks. Set $L_*=32\beta h_*$ and
$\kappa=\lfloor N/L_*\rfloor$, taking $K\ge 8L_*$.
Then $n\kappa\ge w/(2L_*)$. Increase $n_0$ so that
$2N\le w/(4L_*)$ and the selector of every block
including its type fits in $n/4$ bits. This is possible
since the number of principal choices is
$(C+C'+b_*)n$ and the other choices number at most
$3(b_*n+1)+1$. Indeed $C+C'\le(n/n_0)^{1/3}$, so the total number of
choices is bounded by a fixed multiple of $n^{4/3}+n$.
The following bounds give the required accuracy and
divisibility in \eqref{amptriple}.
\[
 \begin{aligned}
 Cn\kappa-2N&\ge (2C-1)w/(4L_*)\ge Cw/K,\\
 H\kappa-LN&\ge C'w/(2L_*)-(C+b_*)w\ge C'w/K,\\
 LN&=(C+b_*)w .
 \end{aligned}
\]

In $G$ place the selectors on every edge, together
with the public input pieces of the at most $2\kappa$
exceptional blocks. Their total length is at most
\[
             w/4+4\beta h_* n\kappa\le w.
\]
Impose agreement of all incident public words, their
zero padding and agreement of each vertex's local
pieces. The underlying graph is connected, so this is
a single shared choice. On the other $l_d$ words
per edge put the original indices in their respective
block positions, pinned to zero for exceptional blocks.
At a distinguished vertex insert the principal power
or evaluate the exceptional digit on the public data.
The other vertices supply the original local signs
or units as appropriate.

For each error share all external data on every edge
and check them at every vertex. At one vertex compute
the corresponding sum in Section~\ref{amplifyword}, summing
also the small-block edge indices for principal choices.
As in the square calculation, use the whole private
index string in each block and require it to vanish for
a nonprincipal selector. Here its length is $5ndh_*$,
with a single $5n$-bit field shared by the endpoints of
each directed edge. The additional tests over $N=w/n$
blocks use $O_{H_0,d}(w)$ gates.

Write $h=h_*$ temporarily. For the translation by $q$ take
$\pi(v)=v+q$ in Proposition~\ref{tworoutes}, with $w_v$
outgoing and $u_v$ incoming. In block $b$ concatenate the
$b$th $n$-bit pieces of all $\beta$ words in each direction.
Write $\epsilon_k,\eta_k$ for the signed digits of
$E_{\rm int},Z_{\rm int}$ of this block. The instructions
for the nonprincipal selectors return respectively
\[
 \epsilon_k z_i^{L-k},\qquad \eta_k z_i^{-H-k},\qquad
 -\epsilon_k z_i^{L-k},\qquad I .
\]
The low-error count uses only the first of these choices, with its positive selector
regardless of the sign of the digit.
For a principal class $I_j$ in \eqref{packedslots} the
vertex instruction returns the local sign times
$z_i^{(j-H)\mathbf1_{v=v_0}}$, with $v_0$ fixed.
Thus each call has exponent of absolute value at most
$(C+C'+b_*)n$. We count the selected type even when its digit is zero.

Let $\ell$ be the number of selector bits per block.
Use $2\beta h n$ argument bits for the external block
and $2d\cdot5n$ for the incident fields, in a fixed order.
An instruction using only the local input fills the other
input positions by zero. Add $\ell$ bits for the selector,
$2k$ for $(q,v)$ and a fixed number of mode bits.
The total is at most
\[
             (2\beta h+10d)n+\ell+2k+O(1).
\]
The public word is decoded before the calls to the table.
Each call receives only the selector of one block and the
indicated data for that block. In a private contraction
the distinguished vertex makes one call per simulated
vertex for a principal block. The simulated vertex argument
selects the unique insertion of the power.

Thus a single table on $K n$ bits suffices, independent of
$N$. For a private contraction read the same five fields
at both ends of each directed edge, reading the field of $(v-g_j,j)$ at $v$ for generator $g_j$.
In a nonprincipal block test that all private fields
vanish. The distinguished vertex evaluates the digit or
indicator once and all other factors in that block are units
apart from the agreement and zero tests.

For fixed inputs a bound for the logarithm to base two
of the norm of any whole contraction is
\[
 dh\,w\max(6,2\beta h)+N(\ell+5ndh+1).
\]
Indeed the first term counts all shared bits, the second
allows even the private selector and edge sums at the
distinguished vertex, and at most one monomial of norm
at most two is used per block. All remaining signs and
tests have norm at most one, and Boolean wiring is
imposed with unique outputs. The same bound applies to
a single local factor. Enlarging $K$ covers this bound
and the packing and unpacking circuits.
\end{proof}

\proofstep{Two selections on the same graph}
For the graph chosen in \eqref{rankonegraph} the
principal contraction can in fact be made with
\emph{five} words on each directed edge. We give
the multiplicity calculation, since two different
sums over selectors enter this construction.

First let $\mathcal T$ be a spanning tree on at least
two vertices, with one orientation chosen per edge.
Write $I_v$ for the incident edges, in either direction.
For an alphabet $A$, a subset $J\subseteq A$ and local
factors $f_v$, put
\[
 L_v(\xi)=
 \begin{cases}
 f_v(c)&\text{if all $\xi_e$, $e\in I_v$, equal $c\in J$},\\
 0&\text{otherwise}.
 \end{cases}
\]
With all other indices fixed we have
\begin{equation}\label{treeselector}
       \sum_{\xi\in A^{\mathcal T}}\prod_v L_v(\xi)
                      =\sum_{c\in J}\prod_v f_v(c) .
\end{equation}
Indeed consecutive edges along a path must agree.
Each surviving assignment is constant and every
$c\in J$ has just one constant assignment.

Thus an
empty class contributes zero, and equal summands
with different names retain their multiplicities.
For two disjoint sets of directed edges giving such
trees, first check a name $c$ on one and then a name
$d$ in a set $J_c$ on the other. This gives
$\sum_{c\in J}\sum_{d\in J_c}\prod_v f_v(c,d)$,
since each vertex can read $c$ in its own test.

In the binary group take a spanning tree rooted at
zero. For \eqref{rankonegraph} one may clear the
first nonzero entry of a matrix to obtain its parent.
The matrix units belong to the list of generators.
Orient the tree away from zero, calling the result
$\mathcal T_+$. The reverse $\mathcal T_-$ uses
different directed edges of the same graph since
each generator is its own negative. Neither tree
depends on the translation or the table entries.

For an exponent class $I_j$ in \eqref{packedslots} retain
the original factors $A_{a,v}$ of the contraction on four words,
$a\in I_j$. In this paragraph $j$ is the old denominator
exponent, so the Laurent monomial is $z_i^{j-H}$.
Let $\mathcal T_+(v)$ denote the forward-tree edges incident
to $v$ in either direction. With $y_e$ the ordinary $4n$
bits and $t_e$ the further $n$ bits, use the local sign
\[
 B^+_{j,v}(X_v,y,t)=
 \sum_{a\in I_j}
    A_{a,v}(X_v,y|_v)
    \prod_{e\in\mathcal T_+(v)}\mathbf1_{t_e=a}.
\]
For each $v$ fix one incident edge $e_v$ of
$\mathcal T_+$. Read $a=t_{e_v}$ and return zero
unless $a\in I_j$ and $t_e=a$ for all
$e\in\mathcal T_+(v)$. Otherwise return $A_{a,v}$.
This is one fixed sign function of the incident fields,
so the sum defining $B^+_{j,v}$ uses just one table call.
In the principal contraction the reverse-tree word is
read directly from an incident edge of $\mathcal T_-$.
There is no second sum over a copy of that word.
Indices of distinct
summands are distinct even when their tensors coincide.
By \eqref{treeselector}, for every fixed $y$,
\[
 \sum_{t\in D_n^{\mathcal T_+}}\prod_v B^+_{j,v}(X_v,y,t)
          =\sum_{a\in I_j}\prod_v A_{a,v}(X_v,y|_v).
\]
Summing over $y$ gives the original exponent class.
Here the equalities of the fifth fields in the class
test run only over $\mathcal T_+(v)$.

Use the fifth word on $\mathcal T_-$ for the common public
string $\theta$ of block selectors and exceptional input
pieces. At each vertex check agreement on the incident
reverse-tree edges, the counts, the padding and its own
public pieces. Fix the fifth word off both trees to zero.
At a principal block use $B^+_{j,v}$ with the corresponding
$n$-bit fields of the forward tree and insert $z_i^{j-H}$
at the distinguished vertex alone. At an exceptional block
pin the ordinary fields and the forward-tree fields and use
the exceptional digit just at that vertex. In both cases
the reverse-tree word remains the full public string.

For fixed external inputs, first use \eqref{treeselector}
on the reverse tree to sum over $\theta$. For each such
choice the forward-tree indices range independently over
the named classes in the principal blocks and a singleton
in each exceptional block. The preceding identity on the
forward tree gives the product of the required contractions.
This proves the Laurent polynomial identity, including the
case of an empty class. For the two errors the preceding construction using $2\beta h_*$ words is unchanged.

In a principal block of the private
contraction for an error, use the all-edge test
$B_{j,v}$ following \eqref{packedslots}. Equivalently,
one can use $B^+_{j,v}$ there and pin the fifth fields
off $\mathcal T_+$ to zero, including those on
$\mathcal T_-$. Indeed, at fixed $y$,
\[
 \sum_{t\in\prod_e D_n}
       \prod_{e\notin\mathcal T_+}1_{t_e=0}
       \prod_v B^+_{j,v}(X_v,y,t)
 =\sum_{a\in I_j}\prod_v A_{a,v}(X_v,y|_v).
\]
The common public string on $\mathcal T_-$ occurs
only in the principal contraction for $G$.
The mode of the table distinguishes these uses.

In particular, for this choice the principal term
in \eqref{grouptranscost} may use
\begin{equation}\label{treetranslate}
 d_2^2h'(5rh')^2=25h'(rh'\beta)^2
                    \qquad(d_2=\beta).
\end{equation}
One can always pin a sixth word to zero and use
the stated allowances unchanged.

Consequently in the case $x=4$, $w=2^l$, both
constructions can be used with the same parameters
\begin{equation}\label{commontriple}
     p=\left(\lfloor Cw/K\rfloor,\ KCw,\
           \lfloor C'w/K\rfloor,\ Kw\Lambda(w)\right)
\end{equation}
for sufficiently large fixed $K,n_0$,
$C\ge1$, $C'\ge KC$, $n\ge n_0(C+C')^3$, $n\mid w$,
$Kn\le w$ and $K(C+C')n\le D$.
Indeed let $K_{\rm tr}$ be fixed first by
Lemma~\ref{translationwordtriple}. Take $K$ at least
$32\cdot5\cdot6$ and $(1+b_*)K_{\rm tr}$ and increase it
to cover both size bounds and table arities.
Then $C+5\le6C$ and $C+b_*\le(1+b_*)C$ give both
requirements on $C'$. The common denominator exponent
$KCw$ dominates both old exponents. Decreasing either
of the accuracy and divisibility exponents preserves its
bound. We take $n_0$ to dominate both thresholds.

For use with \eqref{prefixthree} choose $i_0\ge1$ and
$i_0+m\le r$, with the old polynomials supported at indices
below $i_0$. Each new table uses its assigned index alone.

For $m$ consecutive new indices starting at $i_0$,
adjoin the two tables at each index.
Take $K$ also at least $16+K_{\rm tr}$. Since
$8n+8+K_{\rm tr}n\le Kn$, an old argument list of
length $a$ can be extended to length $a+Kn$ with
disjoint positions for the two new argument lists.
For each $i_0\le i<i_0+m$ use the same two maps
to pairs $(\epsilon,d)$, interpreting the output as
$\epsilon z_i^d$. Reuse the same positions at every index.
The old tables read only the first $a$ arguments.
Ignore spare arguments and supply zeros there in calls.
The number of table names increases by $2m$.
For every compatible width the choice of positions,
the local sign maps and both placements of each square
are now fixed before any external inputs or controls
are chosen. Distinct occurrences use independent private
summation bits, with precisely the explicitly shared
indices identified.

\section{Reducing the number of sites in a word network}
\label{iteratenet}
\sectionopening{The two different lines of \eqref{squarecuts} give a
strict decrease after regrouping the sites. The size of
that operation is an increase in the number of permutations
used for connections. The translation triples allow
a return to the original number of permutations. We
describe the iteration with
constants independent of the number of iterations.}

\subsection{Networks and tests}
\sectionopening{In this subsection, we define the energy \eqref{netenergy} of a word network and estimate the error introduced by replacing several groups of tests at once.}

Use $w=2^l$ bits per word. At each vertex of a finite
set $X$ use registers pinned to zero, assigned to an
external word, or freely summed. Require each external
word to occur exactly once. Multiply local factors
of these registers. Permit also connections indexed by
$a\in[d]$ and $o\in X$. For a permutation $\pi_a$ of
$X$ equate $n_a(o)$ pairs of registers between $o$
and $\pi_a o$. Thus a connection of length $n$ denotes
$n$ word equalities. Set
\begin{equation}\label{netenergy}
          \Psi=\sum_{a,o} n_a(o)^2,\qquad
          \Phi=|X|d\Psi,\qquad
          \sum_{a,o} n_a(o)\le\sqrt{\Phi}.
\end{equation}
Local equalities may be imposed directly as factors.

We count as active all registers other than those
pinned to zero and all local factors other than units.
Pin every unused auxiliary position allocated for a copy
or a connection, including all such positions on an
inactive list. A register of the original sum retains
its status even when no active factor reads it.
In particular, a freely summed word with no occurrences
contributes $2^w$. Passages between
registers and equalities below use
$\sum_y1_{u=y}1_{y=v}=1_{u=v}$.

A string $\omega$ of control bits specifies the network.
Each bit is unmarked or marked by an index $j$ and a
kind $E$ or $Z$. Let $\nu_{jb}(\omega)$ count the
ones of that mark. Write $V_\omega$ for the resulting
value. Fix a network of value $f$ before any substitutions.
For $k$ substitutions starting at $i\ge1$ use the marks
$(j,b)$ with $i\le j<i+k$, $b\in\{E,Z\}$. The same
control positions and the same map $\omega\mapsto V_\omega$
must work for every $q\le Q$ and every allowed test. The
induction assertion is
\begin{align}
 &T_i\left(\sum_x L_x\prod_{\alpha=1}^q f(x_\alpha)\right)
   \equiv_{2k/2^s}
 T_{i+k}\left(\sum_x L_x
     \sum_{\boldsymbol\omega}^{*}
        \prod_{\alpha=1}^q V_{\omega_\alpha}(x_\alpha)\right),
       \label{batchtest}\\
 &\qquad \sum_\alpha\nu_{jb}(\omega_\alpha)\le\sigma
              \quad\text{for every mark }(j,b)
                  \quad\text{in the starred sum}.\notag
\end{align}
Here $x=(x_1,\ldots,x_q)$, the $L_x$ use indices below
$i$, $\sum_x\|L_x\|_D\le2^c$.

Take $i+k\le r$. Initially the factors of $f$ use only
indices below $i$. For $0\le d<k$, at the step with marks
$(i+d,E),(i+d,Z)$ the old factors use only indices below
$i+d$, and the three polynomials of each replacement use
only $z_{i+d}$. The lists and their order depend only on
the old controls and the fixed permutations. The placements
depend only on the old controls and the new choice bits.

We require the activity and
energy bounds for a single string only under
$\nu_{jb}(\omega)\le\sigma_1$ for every mark.
The algebraic representation and the estimates needed
for testing use all strings. This distinction allows a
cutoff $\sigma$ across a large batch.

Suppose the local factor norms are at most
$2^{2s_0}$, with $s_0\ge w$. Use a flat interval of
heights $h$ (also bounding the preceding partial sum) and
triples with parameters $(e,b,\zeta,m)$.
Let $L_*$ bound separately the number of control bits,
the number of registers, the number of factors and the
number of predicates replaced in a step, per network.
Assume
\begin{align}
 c+QL_*(w+2s_0+m+3)+s&\le h, \notag\\
 h+2QL_*&\le e\sigma,& h+bQL_*&\le\zeta\sigma .
                                      \label{netbudget}
\end{align}
To pass one step, put the old strings, summed registers,
old factors and untouched equalities into the test of
\eqref{prefixthree}. Their summed norm is bounded by
$2^{c+QL_*(1+w+2s_0)}$. Pad unused predicates by
$(1,0,0)$. A choice of an error uses one marked bit
of the corresponding kind.

If the principal polynomial
splits into two pieces as in \eqref{squarecuts}, use
one unmarked bit to distinguish them. Require exactly
one encoding of every choice, using a zero factor for
invalid strings and setting spare bits to zero. Impose
the new count restrictions over all copies together.
For $k=0$ the control string is empty and $V_\varnothing=f$.

At step $k$ the new mark has first coordinate $i+k$.
The old control restrictions and the old factors use no
new index, so \eqref{prefixthree} applies after the old
controls have been included among the summation variables.
It adds $2^{1-s}$ to the error and gives \eqref{batchtest}
with $k+1$ in place of $k$. All the
following exact reindexings preserve this assertion.

\begin{lemma}[Truncation over a full list of predicates]\label{batchprefix}
In this lemma $i$ denotes the fresh index of the current
step. Thus at step $j$ of a comparison starting at $i_0$
we have $i=i_0+j$. All earlier restrictions on the controls
are imposed in the sum over $y$, and
$L_y\in\mathcal R_{[0,i)}$. After incorporating all old
control and register assignments, let $y$ index the remaining tests
$L_y$ on the $u$ predicates, and put
\[
      v_y=T_i(L_y),\qquad A=\sum_y |v_y|.
\]
Use the triples of \eqref{prefixthree} with parameters
$(e,b,\zeta,m)$, $e,b,\zeta\ge0$ integral. For $k_E,k_Z\in\Z_{\ge0}$ retain
at most $k_E$ small and $k_Z$ large errors on the
\emph{whole} list of $u$ occurrences.

Write $P_y$
for the retained polynomial. In the monomial expansion
of $\sum_y L_y P_y$ discard terms failing a partial sum
test at an index $<i$. Let $C$ be the sum of the
absolute integer coefficients of the remaining terms,
counting occurrences before or after collecting like
terms. If
\[
     H_{i-1}+bu\le (b+\zeta)(k_Z+1),
\]
then
\[
 \left\|
  T_i\left(\sum_y L_y\prod_j I_{yj}\right)
       -T_{i+1}\left(\sum_y L_y P_y\right)
 \right\|_{\R/\Z}
 \le A\,2^{2u-e(k_E+1)}+C\,2^{-H_i}.
\]
\end{lemma}
\begin{proof}
For fixed $y$ use the calculation following
\eqref{amptriple} with $L=b$, $H=\zeta$ and
$\epsilon=2^{-e}$. Each large discarded sum multiplied
by $v_y\in2^{-H_{i-1}}\Z$ is an integer.

For the other discarded sums $R_y$ we have
\[
 \left|\sum_y v_y R_y\right|
 \le \sum_y |v_y|\,2^{2u-e(k_E+1)}
 = A\,2^{2u-e(k_E+1)} .
\]
The retained value before imposing the last test is
\[
 \sum_y v_y\operatorname{ev} P_y
  = T_i\left(\sum_y L_y P_y\right)
  = \sum_a c_a 2^{-d_a},
\]
where $d_a$ is the total exponent through $i$ and
$c_a\in\Z$. Indeed $P_y$ uses only $z_i$, so no
earlier partial sum depends on a new monomial. In particular
one does not replace the old coefficients by the
evaluated rationals $v_y$ in the last test.
The summands with $d_a\le0$ are integral even when
$v_y$ has a denominator. The sum for $d_a>H_i$
has absolute value at most $2^{-H_i}\sum_a|c_a|$.
Exactly the terms with $0<d_a\le H_i$ survive.
\end{proof}

For \eqref{netbudget} let $u\le QL_*$, padding
inactive positions by the exact triple. Use
$k_E=k_Z=\sigma$. With $c_0=c+QL_*(1+w+2s_0)$
we may take
\[
              A\le2^{c_0},\qquad C\le2^{c_0+u(m+2)}.
\]
For the second estimate count the monomials of each
old factor before evaluating, collecting inside each
factor first. An individual predicate contributes
at most $3\cdot2^m$ to the coefficient sum. No
multiplicity for the auxiliary gates implementing a
factor occurs after forming its polynomial.
The new and old partial sum heights obey $H_{i-1}\le h=H_i$.

Thus the two errors are each at most $2^{-s}$.
In particular the comparison uses no estimate of
the activity restricted to admissible controls.
The code for an inadmissible component in the batch
still has to give the correct value if the joint
count permits that component.

\proofstep{Lists depending on the preceding choices}
We give the iteration without adding absent predicates.
Let $P_j$ be the sum on the right of \eqref{batchtest}
before applying $T_{i+j}$, after $j$ steps. Put $p=i+j$.
For each old assignment $y$ let $S_y$ be the disjoint
union of the lists to be replaced in all the copies,
$u_y=|S_y|$. Include in $y$ the old controls, the inputs,
the assignments of the registers and the exact copies
used to present these lists.

Thus
\[
 P_j=\sum_y L_y\prod_{\lambda\in S_y}I_{y\lambda},
 \qquad v_y=T_p(L_y),\qquad L_y\in\mathcal R_{[0,p)}.
\]
Here the old count restrictions apply in the sum over $y$.
At a potential square use bits $(b_E,b_Z,b_1)$.
On an active square the four allowed strings
$000,001,100,010$ select $G^{(0)},G^{(1)},E,Z$,
respectively. At a translation omit $001$ and on an
absent predicate require $000$. Only the first two bits
are marked. A failed check gives a zero factor. In forming
the remaining lists use the first principal choice at
a failed active position and no choice at an absent one.

In $y$ we include the arguments of the predicates before
replacing them. Their old equalities are imposed only by
the indicators $I_{y\lambda}$. The shared indices of the
new contractions and the private bits of the local
functions are summed inside their respective polynomials.
In particular, with $U=QL_*$,
\[
 \sum_y\|L_y\|_D
 \le 2^{U}2^{wU}2^{2s_0U}\sum_x\|L_x\|_D
 \le 2^{c+U(1+w+2s_0)}.
\]

Write $\mathcal B_y$ for the disjoint pairs $A,B\subset S_y$
with $|A|,|B|\le\sigma$. Denote the three polynomials by
$G_\lambda,E_\lambda,Z_\lambda$, suppressing $y$. Then
\begin{equation}\label{adaptiveproduct}
 P_{j+1}=\sum_y L_y\sum_{(A,B)\in\mathcal B_y}
 \prod_{\lambda\in A}E_\lambda
 \prod_{\lambda\in B}Z_\lambda
 \prod_{\lambda\in S_y\setminus(A\cup B)}G_\lambda .
\end{equation}
Indeed mark precisely $A$ and $B$. At a square expand
each remaining $G_\lambda$ into its two summands.

For each choice of summands the placements and the
order of the lists are determined, taking the first
placement on a tie. Sum the new copies and shared
indices at these fixed choices. The two cuts give
the indicated summand, and the translation contractions
give the indicated polynomial at a return step.

The old registers can be read in their chosen positions,
with the unchosen positions pinned. This recovers $y$.
No condition on the new shared indices enters the
choice of placement. The unused control positions have
the single value zero on a contributing assignment.
Thus the equality is in $\mathcal R$, even when the
next lists depend on the current marks.

Expand \eqref{adaptiveproduct} after the tests below $p$,
and denote the surviving coefficients and total exponents
by $c_t,d_t$, counting occurrences. The two successive
values before and after the last test are
\[
 \sum_y v_y\operatorname{ev}\!\left(
       \sum_{(A,B)\in\mathcal B_y}\prod E\prod Z\prod G\right)
 =\sum_t c_t2^{-d_t},
 \qquad T_{p+1}(P_{j+1})=\sum_{0<d_t\le H_p}c_t2^{-d_t}.
\]
The divisibility test of Lemma~\ref{batchprefix} holds
for each $u_y\le QL_*$.

Apply it before adding the
errors, and apply the last partial sum test just once. Hence
\begin{align}
 \|T_p(P_j)-T_{p+1}(P_{j+1})\|_{\R/\Z}
 &\le \sum_y |v_y|\,2^{2u_y-e(\sigma+1)}
                 +2^{-H_p}\sum_t|c_t|, \label{adaptivecharge}\\
 \sum_t|c_t|&\le
       \sum_y\|L_y\|_D(3\cdot 2^m)^{u_y} .\notag
\end{align}
For the second line collect within $G_\lambda$ after
adding the two cuts, before expanding the product.

Since $\sum_y\|L_y\|_D\le2^{c_0}$, each of the two
terms in \eqref{adaptivecharge} is at most $2^{-s}$.
Summing over $0\le j<k$ cancels each intermediate
$T_{i+j}(P_j)$ exactly. In particular a change of the
lists entails no factor counting the possible placements.

\subsection{Symmetry and grouping}
\sectionopening{In this subsection, we use the translation symmetry in \eqref{unfoldnet} to group vertices and compare the energies before and after grouping.}

The permutations have a common translation symmetry
of dimension $s'$ if $X=Y\times D_{s'}$ and
\[
              \pi_a(y,v)=(\tau_a y,v+b_a(y)).
\]
Only the permutations have to possess this symmetry.
For $F$ a fixed binary vector space of dimension $f$
one can write $X=X'\times F$,
\begin{equation}\label{unfoldnet}
 \pi_a(o,u)=(\pi'_a o,u+v_a(o)),\qquad
          \pi'_a o=o\ \Longrightarrow\ v_a(o)=0,
\end{equation}
provided $d|Y|<2^{s'-f}$. Indeed split off $F$ and
apply the shear $(z,u)\mapsto(z+A u,u)$ with a random
linear $A:F\to D_{s'-f}$. For any translation with
nonzero second component the probability of zero
first component is $2^{-(s'-f)}$. Exclude the union of
these events. This gives the required
symmetry dimension $s'-f$ on $X'$.

One may choose the shear successively. Write the
displacements at the pairs $(a,y)$ with $\tau_a y=y$
as $(v_p,u_p)$, and fix a basis of $F$. In choosing
the $i$th column of $A$ exclude the set
\begin{equation}\label{shearcolumns}
 \left\{v_p+\sum_{j<i}(u_p)_j A e_j:
       (u_p)_i=1,\quad (u_p)_j=0\ (j>i)\right\}.
\end{equation}
There are at most $d|Y|$ exclusions. For $u_p\ne0$
the last nonzero coordinate gives $v_p+A u_p\ne0$,
independently of all subsequent choices. For $u_p=0$
the implication in \eqref{unfoldnet} already holds.
Thus the columns depend only on the permutations.

Take an alphabet of $L$ letters, $L$ a power of two,
and use $F=(D_{\log_2 L})^{2d+1}$. Color the quotient
vertices with $2d+1$ colors so that distinct neighbors
differ, by greedy coloring. At $o$ divide the fiber
into $L$ groups by the coordinate of its color.
Each nonloop quotient edge has exactly $|F|/L^2$
old edges between each prescribed pair of groups,
because it tests two distinct coordinates, one shifted.
A quotient loop stays in a single group by
\eqref{unfoldnet}.

Make these equalities local.
Concatenate the connections from group $u$ of $o$
to group $v$ of $\pi'_a o$ into one of length
$n_{auv}(o)$. Set $n_{auv}(o)=0$ for every $u,v$
when $\pi'_a o=o$, since the equalities on such a loop
have already been imposed. For every other list its
squared length is at most $|F|/L^2$ times the sum of
the old squared lengths in the list. Thus
$|X|=|X'||F|$ and Cauchy--Schwarz give
\begin{equation}\label{groupenergy}
 |X'|d L^2\sum_{a,u,v,o} n_{auv}(o)^2
                            \le |X|d\Psi .
\end{equation}

For a fixed number of old lists, all reindexings may
use extra registers tied to the original ones by local
equalities. The number active is bounded by a constant
times the old total length.
\subsection{Energy decrease from the two cuts}\label{strictnet}
\sectionopening{In this subsection, we combine the two factorizations in \eqref{squarecuts} to obtain the strict decrease of energy in \eqref{netdrop}.}

In the preceding grouping take $4d^2\le L<8d^2$.
Write the alphabet as the letters $(b,a,c)$,
$b\in\{0,1\}$, $a,c\in[d]$, and a set $S_*$ of
$L-2d^2$ other letters. Suppress the prime on the
quotient permutations. From each origin $o$ pair
the following two lists for each $g=(a,b,c,s)$
in $[d]^3\times S_*$:
\[
 (o,(0,a,c))\longrightarrow(\pi_b o,s),\qquad
 (o,(1,b,c))\longrightarrow(\pi_a o,s).
\]

This exhausts, once each, the lists going from the
first alphabet part to the second. Write their lengths
as $4u+p,4u+q$, where $u$ is the integer part of a
quarter of the smaller length, so $\min(p,q)\le3$.
Apply the square triple to $u$ successive quadruples
of paired words. The vertex order in \eqref{squarecuts}
is the two sources followed by their respective targets.
The remaining $p,q$ equalities are unchanged.
Use \eqref{batchtest} once for all squares simultaneously.

Fix the control string. Let $J$ of the $u$ squares
use $G^{(1)}$ and $f$ use either error. We can place
whole groups at the new sites $X'$ in two ways. At
each origin the choice is common to all $g$, but may
depend on the control string. Always leave the second
alphabet part at its quotient site.
\begin{enumerate}
\item Send $(\epsilon,a,c)$ to $\pi_a o$. This places
$0,3$ together and $1,2$ together. The shared indices
in the second line of \eqref{squarecuts} and the tails
use in total
\[
                      A_g=8u-J+p+q
\]
connections in words between $\pi_a o$ and $\pi_b o$.
\item Send $(\epsilon,a,c)$ to $\pi_c o$.

This puts
$0,1$ together. Bring the $4u$ words at vertex 3
from $\pi_a o$ to $\pi_b o$, so $3,2$ can use the
other side of the first line. That line requires
$3u+5J+5f$ between $\pi_c o$ and $\pi_b o$.
The tails require $p$ between $\pi_c o$ and $\pi_b o$
and $q$ between $\pi_c o$ and $\pi_a o$.
\end{enumerate}
All data sent to a new site carry their original
group codes. Thus no identifications occur between
different groups. Use one list per $g$ with endpoints
$\pi_a o,\pi_b o$.

In the second placement the four
contributions go to the lists indexed respectively by
\[
         (a,b,c,s),\ (c,b,a,s),\ (c,b,a,s),\ (a,c,b,s).
\]
Each reindexing is a permutation of the list set.
At a fixed $g$ the new list starts at $x=\pi_a o$
and ends at $\pi_b\pi_a^{-1}x$. More explicitly, denote
by $\tau$ the interchange of $a,c$ and by $\rho$ the
interchange of $b,c$ in $g$. In the second placement
the length at this index is
\[
 4u_g+(3u+5J+5f)_{\tau g}+p_{\tau g}+q_{\rho g}.
\]
All four terms refer to the same origin $o$. Thus even
when some destination sites or indices coincide, we keep
the four contributions separate until concatenation. Orient the last
contribution by reversing the equality on the $q$ words.
For each of the four contributions one recovers its old
index by the inverse permutation at the same origin $o$.
Concatenate in the indicated order even when indices
coincide.

\proofstep{The unpaired lists}
Write $s_o$ for the permutation of the alphabet which fixes
$S_*$ and sends $(\epsilon,a,c)$ to itself or to
$(\epsilon,c,a)$ according to the placement at $o$.
Put $m_t=1$ for $t\in S_*$ and $m_{(\epsilon,a,c)}=\pi_a$.
Thus the old group $(o,u)$ is now at $m_{s_o u}o$.
For a fixed old permutation $\pi$ write
\begin{equation}\label{listslots}
 r=s_o u,\quad t=s_{\pi o}v,\quad x=m_r o,\qquad
 (o,u,v)\longmapsto(x,r,t).
\end{equation}
This is a bijection on the unpaired indices. Indeed the
two alphabet parts are preserved and the inverse is
\[
 o=m_r^{-1}x,\qquad u=s_o^{-1}r,\qquad v=s_{\pi o}^{-1}t .
\]
The new list goes from $x$ to $m_t\pi m_r^{-1}x$.
Hence the permutation at $(\pi,r,t)$ is independent of
the controls, and the sum of the squared lengths is
unchanged. The two letters use the choices at their
respective old sites, which need not agree.

Keep separate slots for all codes until after estimating
the lengths. A loop may then be imposed locally. For
fixed old registers and fixed shared indices in the
chosen lines of \eqref{squarecuts}, every copied word
has a prescribed value, including the words moved from
vertex 3. Indeed if $B$ is the set of copies, $w_i$
their prescribed values and $F$ the remaining product,
\[
 \sum_{y\in D_w^B} F(y)\prod_{i\in B}1_{y_i=w_i}=F((w_i)_{i\in B}).
\]
This identity also applies to zero padding. Summing over
the shared indices now gives the chosen polynomial at
each square. This proves the assertion for each fixed
string of valid choices. With the default choices of
Section~\ref{worditeration} the same reindexing applies
before multiplication by the zero factor on failure.

Write $S_0=\sum_g A_g^2$ and $S_1$ for the sum of
squared new lengths at this origin in the second case.
Keep all errors in the comparison. Since each of
the four contributions is separately permuted,
weighted Cauchy--Schwarz with $1+1+1/16+1/16=17/8$ gives
\[
     4S_1\le \frac{17}2\sum_g
         \left((4u)^2+(3u+5J+5f)^2+16(p^2+q^2)\right).
\]
For each $g$ one has
\begin{align*}
 &316(8u-J+p+q)^2+
     \frac{17}2\big((4u)^2+(3u+5J+5f)^2+16(p^2+q^2)\big)\\
 &\hspace{10mm}\le
     \frac{1279}2\big((4u+p)^2+(4u+q)^2\big)+10240+1024 f^2 .
\end{align*}
Indeed the right side minus the left is
\begin{align*}
 &\tfrac{55}2u^2-255uf+\tfrac{1623}2 f^2+
       J(4801u-\tfrac{1057}2J-425f)\\
 &\qquad +(60u+632J)(p+q)+\tfrac{375}2(p^2+q^2)-632pq+10240 .
\end{align*}

The first three terms dominate $(10u-51f)^2/4$.
Use $J+f\le u$ and, say, $p\le4$, then
$\tfrac{375}2 q^2-2528q+10240\ge0$.
Divide the bound for $316S_0+4S_1$ by $320\cdot1279$.
Choosing the placement with smaller sum for the entire origin gives
\begin{equation}\label{gain1279}
 \frac{\min(S_0,S_1)}{1279}
    \le\frac1{640}\sum_g\big((4u+p)^2+(4u+q)^2\big)
         +\frac{32d^3|S_*|+\frac{16}5\sum_g f^2}{1279}.
\end{equation}
If each old length after grouping is bounded by
$z$, then $\sum_{o,g} f^2\le z\sum_{o,g} f\le2z\sigma_1$
on the strings being estimated. This proves the estimate
with the error estimated separately.

Finally divide every unpaired list into $640$ nearly
equal lists and every paired list into $1279$. Dividing
length $n=rk+t$, $0\le t<r$, requires
\[
 (r-t)k^2+t(k+1)^2=n^2/r+t(r-t)/r\le n^2/r+r/4 .
\]
With $d'$ the new number of permutations, we obtain
\begin{align*}
 d'&=640dL^2-d^3|S_*|
       \le (1-6/40960)640dL^2,\\
 40960d'&\le(40960d)^5 .
\end{align*}
Indeed $|S_*|=L-2d^2$ and
$(8d^2-L)(3L-8d^2)\ge0$ imply $32d^2|S_*|\ge3L^2$.
Writing $\Psi_{\rm gr}=\sum_{a,u,v,o}n_{auv}(o)^2$
for the grouped sum in \eqref{groupenergy}, we have
\[
 \Psi'\le \frac{\Psi_{\rm gr}}{640}
    +\frac{d'|X'|}{4}
    +\frac{32d^3|S_*||X'|+\frac{32}5z\sigma_1}{1279}.
\]
Multiply by $|X'|d'$ and use \eqref{groupenergy} to obtain
\begin{equation}\label{netdrop}
 \Phi'\le (1-6/40960)\Phi+O_d(|X|^2+|X|z\sigma_1),
                         \qquad |X'|\le|X|/2 .
\end{equation}

We shall only use a decrease of $1/40960$.
All new lengths are bounded by a fixed multiple of the
old maximum plus one. Extra active registers and factors
are $O_d(\sqrt\Phi+|X|)$ by \eqref{netenergy}, since
each square, each copied word and each local equality
requires a bounded number. The parameter $z$ need only
bound the intermediate lengths.

\proofstep{A smaller number of lists}
For a second estimate use the division in
\eqref{shortcuts} throughout this step. Count in $J$
the choices of the second piece. The first placement
still requires $A_g$ words. The second now uses
$2u+6J+6f$ words in addition to $4u$ and the tails.
The same four permutations and Cauchy--Schwarz
with weights $1,1,1/12,1/12$ give
\[
 S_1\le\frac{13}6\sum_g
    \big((4u)^2+(2u+6J+6f)^2+12(p^2+q^2)\big).
\]

For each $g$ we have
\begin{align*}
 &31A_g^2+\tfrac{13}6
    \big((4u)^2+(2u+6J+6f)^2+12(p^2+q^2)\big)\\
 &\qquad\le\tfrac{127}2\big((4u+p)^2+(4u+q)^2\big)
                        +1536+256f^2 .
\end{align*}
Indeed the difference of the right and left sides is
\begin{align*}
 &(2u-13f)^2+\tfrac23u^2+9f^2
          +J(444u-109J-156f)\\
 &\quad +(12u+62J)(p+q)+\tfrac{13}2(p^2+q^2)-62pq+1536 .
\end{align*}
Use $J+f\le u$ and, by symmetry, $p\le3$, so
$62pq\le186q\le13q^2/2+1536$.

Thus a single choice at the origin satisfies
\begin{equation}\label{gain127}
 \frac{\min(S_0,S_1)}{127}
 \le\frac1{64}\sum_g\big((4u+p)^2+(4u+q)^2\big)
     +\frac{48d^3|S_*|+8\sum_g f^2}{127}.
\end{equation}
Use $64$ and $127$ for the two numbers of subdivisions.
Now $d'=64dL^2-d^3|S_*|\le(1-60/40960)64dL^2$ and
\[
 \Psi'\le \frac{\Psi_{\rm gr}}{64}
      +\frac{d'|X'|}4
      +\frac{48d^3|S_*||X'|+16z\sigma_1}{127}.
\]

This proves \eqref{netdrop} with $60$ in place of
$6$ in its numerator. The choice of placement is
still common to all lists at the origin. In either
version its computation uses only the counts, not
the vectors. We keep the weaker constants for the
iteration.

\subsection{Reduction to a bounded number of permutations}
\label{netdegree}
\sectionopening{In this subsection, we use the translation table of Lemma~\ref{translationwordtriple} to bound the error introduced by reducing the number of permutations.}

We prove the estimate by a diffusion argument.
Constants in the leading
energy bound below are absolute, while additive
constants may depend on the entire fixed group and
its generating list. This distinction is needed when
choosing the group.

Write $H=D_k$, $h'=|H|$, let $d_2$ be the number of
generators in Lemma~\ref{translationwordtriple}, and suppose
$d_2(l_d+1)\le C_0\beta$ for an absolute $C_0$.
Use a list of $d_1\ge1$ translations on $H$ whose
averaging operator $P$ has norm at most $1/2$ on
the orthogonal complement of constants. Throughout this
subsection the squared norm is the sum over $H$.
Only the spectral bound is required. In particular
Section~\ref{worditeration} can take the same list as
for the translation table, with separate indices.
For an alternative list one may take $d_1=8(k+2)$
independent uniform translations.

For
any nontrivial character the eigenvalue is an average
of independent signs. The bound
$\cosh t\le\exp(t^2/2)$ and the exponential moment
inequality give failure probability $\le2\exp(-d_1/8)$.
Sum over the fewer than $2^k$ characters. Repetitions
are allowed. Only the norm bound
is used below. The size of the list enters again in
Section~\ref{worditeration}.

Suppose $b(v)$ objects start at $v\in H$.
They can be moved along these $d_1$ translations
to final counts bounded by $M_*$, with total directed
edge loads $m(v,j)$ satisfying
\begin{equation}\label{diffusionbound}
 d_1\sum_{v,j} m(v,j)^2+h'M_*^2
                \ll \sum_v b(v)^2+O_H(1).
\end{equation}
For fractional objects keep at most twice the initial
mean $\bar b$ at each vertex, sending the excess
$e=(b-2\bar b)_+$ equally along the list.

The new
excess is at most $Pe$. Since the support of $e$ has
at most $h'/2$ elements,
\[
 \|Pe\|_2^2\le \tfrac14\|e\|_2^2+
          \tfrac34 h'^{-1}\big(\textstyle\sum e\big)^2
                                  \le\tfrac58\|e\|_2^2 .
\]
The mean stays fixed. Hence the sum of the norms of
the successive directed flows is
$\ll d_1^{-1/2}\|b\|_2$. Stop after a fixed number
depending on $h'$ when the excess norm is
$\le\|b\|_2/\sqrt{h'}$.

The final maximum is at most
$3\|b\|_2/\sqrt{h'}$. Decompose the time-dependent
flow into paths including stays. Round the mass on
each path down and keep the remaining objects at
their respective starting points. Only a bounded
number depending on $H$ and the list is left over.
More explicitly, with $\lambda=\sqrt{5/8}$ take
$t_0=\lceil\log(\sqrt{h'})/\log(1/\lambda)\rceil$.

Keep the names of the edges on paths, including a separate
stay symbol. There are at most $R=h'(d_1+1)^{t_0}$ paths.
At a source $v$ the difference between $b(v)$ and the sum
of the rounded path masses starting there is a nonnegative
integer bounded by the number of such paths. Keeping it
stationary never increases a directed load.

Thus
\[
 d_1\sum_{v,j}m(v,j)^2
 \le\Big(\sum_{i<t_0}\lambda^i\Big)^2\|b\|_2^2
 \le25\|b\|_2^2,\qquad
 M_*\le 3\|b\|_2/\sqrt{h'}+R .
\]
Here one may use the actual maximum as $M_*$. This proves
\eqref{diffusionbound} with the dependence on $H$ confined
to the additive error.

The following refinement of \eqref{diffusionbound}
controls the final count at every vertex.

\additionalresult
\begin{lemma}[Integral paths with balanced destinations]\label{balancedpaths}
Start with $b(v)\in\Z_{\ge0}$ objects at each vertex $v$
and set $\bar b=h'^{-1}\sum_v b(v)$. For the translations
above one can assign each object a path from its vertex of length
at most $h'-1$ with final counts
$b'(v)\in\{\lfloor\bar b\rfloor,\lceil\bar b\rceil\}$
and directed loads satisfying
\begin{equation}\label{pathenergy}
 d_1\sum_{v,j}m(v,j)^2
 \le 2\sum_v(b(v)-\bar b)^2+\tfrac14 h'd_1^2 .
\end{equation}
\end{lemma}
\begin{proof}
Keep repeated generators distinct. Write $g_j$ for
the $j$th translation and solve
\[
 (1-P)u=b-\bar b,\qquad\sum_v u(v)=0.
\]

The norm bound for $P$ gives the inverse on this
subspace and $\|u\|_2\le2\|b-\bar b\|_2$.
Put $f(v,j)=(u(v)-u(v+g_j))_+/d_1$. Since
$g_j=-g_j$,
\begin{align*}
 \sum_j(f(v,j)-f(v+g_j,j))&=b(v)-\bar b,\\
 d_1\sum_{v,j}f(v,j)^2
 &=\sum_{v,j}(u(v)-u(v+g_j))f(v,j)\\
 &=\sum_v u(v)(b(v)-\bar b)
 \le2\sum_v(b(v)-\bar b)^2 .
\end{align*}
Adjoin an edge from each $v$ to a common sink with
flow $\bar b$. Every divergence is now integral.

On each edge keep the flow in the interval between
its original floor and ceiling. On a translation
edge of original flow $f$ and floor $a$ use the affine function
\[
             (2a+1)x-a(a+1)
\]
at flow $x$, and use zero on the sink edges.
This function equals $x^2$ at either endpoint. At $f$
it is $f^2+(f-a)(a+1-f)\le f^2+1/4$.
If any fractional edges remain, they contain an
undirected cycle. Indeed no vertex is incident to
exactly one such edge, by integrality of divergence.
Two parallel edges may form the cycle.

Vary the
flow around it, using opposite signs along and against
the traversal. Choose the sign for which the sum of
these affine functions does not increase. Stop at the
first endpoint reached and keep integral edges fixed.
This terminates in at most $h'(d_1+1)$ steps and proves
\eqref{pathenergy} by summing their initial values.

Every used translation still strictly decreases $u$.
In decreasing order of $u$ assign the integral outgoing
loads from the initial objects at a vertex and the
ones already received. Divergence gives exactly the
required number, counting the objects that stop there
on the sink edge. Thus no directed cycles have to be
removed and each object takes at most $h'-1$ translations.
All choices can be fixed for each vector of initial
counts before any of the words are read.
\end{proof}\endgroup

For a list of word equalities within $H$, move both
endpoints, taking their combined counts as $b(v)$.
Copy the words along the paths. Assign a meeting point
to each pair of final positions so that no position
sends more than $M_*/h'+O_H(1)$ objects to any given
meeting point. For each ordered pair of positions
distribute its pairs cyclically over $H$, using the
same meeting point for the two objects.
Thus we can use $r$ copies of each translation
$q\in H$, each carrying $\beta$ words at every vertex,
where
\[
                  h'r\beta\le M_*+O_{H,\beta}(1).
\]
Let $e$ run over the individual ends of the
equalities. Write $v_e$ for its final position after the
paths and $c_e$ for its meeting point, common to the two
ends of a pair. Set $q_e=c_e-v_e$. For each fixed $(v,q)$
assign the ends with $(v_e,q_e)=(v,q)$ injectively to
$[r]\times[\beta]$ in a fixed order. The preceding bound
permits this. On all slots the map
\[
 (v,q,j,t)\longmapsto(v+q,q,j,t)
 \qquad(j\in[r],\ t\in[\beta])
\]
is bijective. In particular two ends sent to the same
point from different sources have different translation
indices. An end with $v_e=c_e$ still uses an ordinary
slot of the zero translation.

Copy each occupied source word along its path, pin the
unused source slots to zero, and at each meeting point
test equality of the two assigned incoming words of each
pair. For fixed original words the path equalities and
the exact translation predicates determine every intermediate
copy and every incoming slot uniquely.

The meeting tests
then give exactly the original equalities, also for repeated
words or coincident endpoints. Thus summing the new variables
introduces no multiplicity.
Write $x_{v,q,j,t}$ and $y_{v,q,j,t}$ for the outgoing
and incoming positions, respectively. For fixed old words
$u$ let $R(u,x,y,\xi)$ be the product of the path and
source equalities, the pins and the meeting tests,
with $\xi$ the intermediate copies. The exact identity
for the list $\mathcal L$ within the fibre is
\[
 \prod_{(a,b)\in\mathcal L}1_{u_a=u_b}
 =\sum_{x,y,\xi}R(u,x,y,\xi)
       \prod_{q\in H,\ j\in[r]} I_{qj}(x,y),
 \qquad
 I_{qj}(x,y)=\prod_{v\in H,\ t\in[\beta]}
       1_{x_{v,q,j,t}=y_{v+q,q,j,t}} .
\]
For each $(q,j)$ make a single choice among $G,E,Z$
on this entire predicate. The old summation over
$x,y,\xi$ and the factor $R$ remain in the expression.
In particular an incoming position determined only by
$I_{qj}$ is still summed when $I_{qj}$ is replaced.
For an unoccupied outgoing bit $x$ with matching incoming bit $y$,
fix all remaining arguments $\xi$ and write
$I_{qj}=1_{x=y}I_{\rm rest}(\xi)$. The pin on $x$ gives
\[
 \sum_{x,y}1_{x=0}I_{qj}F(y)
   =I_{\rm rest}(\xi)F(0),\qquad
 \sum_{x,y}1_{x=0}P(x,y,\xi)F(y)
   =\sum_y P(0,y,\xi)F(y).
\]
The replacement acts on the entire predicate. No pin is
added on $y$, even if no meeting test reads it. Only
positions outside the allocated predicates may be omitted
in this way.

The new directed edge indices for distinct $(q,j)$
are disjoint, even when their translations or their
endpoints coincide. The chosen length for $(q,j)$ is
the same at every vertex. Consequently each endpoint
computes its interval in the concatenated list by the
same preceding sum of lengths.
The path and source equalities, pins and meeting tests are
unchanged. Replacing each translation by the triple
of \eqref{cayleyparams}, the length per generator
edge in the principal choices is $r h'(l_d+1)$.

Thus
\begin{equation}\label{grouptranscost}
 d_1\sum m^2+d_2^2h'\big(r h'(l_d+1)\big)^2
            \le C_1\sum b(v)^2+O_{H,\beta,d_2}(1),
\end{equation}
where one may take $C_1=25+18C_0^2$. Indeed for an
ordered pair $(v,v')$ of final positions, each meeting
point receives at most the pair count divided by $h'$
plus one from this class. Counting both ends, including
both contributions when $v=v'$, gives at most
$M_*/h'+2h'$ words from any one position to a prescribed
meeting point.

Take $r=\lceil(M_*/h'+2h')/\beta\rceil$.
Then
\[
 d_2^2 h'\big(rh'(l_d+1)\big)^2
 \le C_0^2 h'\big(3\|b\|_2/\sqrt{h'}+R+2h'^2+\beta h'\big)^2
 \le 18C_0^2\|b\|_2^2+O_{\rm fixed}(1).
\]
By Lemma~\ref{balancedpaths} and \eqref{pathenergy} we may take
$C_1=2\max(1,C_0^2)$ in \eqref{grouptranscost}.
Indeed $rh'\beta\le\bar b+1+2h'^2+\beta h'$,
so the second term contributes at most
$2C_0^2 h'\bar b^2+O_{\rm fixed}(1)$.
Use $\sum_v(b(v)-\bar b)^2+h'\bar b^2=\sum_v b(v)^2$.
Either choice of $C_1$ suffices below.

The error choices use at most $2\beta h'$ words
per edge per replacement. If there are $f_o$ such
choices in a fiber $o$, add $O_{H,\beta,d_2}(f_o)$
to the length in that fiber. Squaring with
$(a+b)^2\le2a^2+2b^2$ keeps the leading constant
independent of the group. Hereafter a subscript
$\mathrm{fixed}$ allows dependence on all these data.

\proofstep{Applying the estimate to the network}
Suppose the current degree $d$ satisfies
$h'/4\le d\le h'/2$. Use \eqref{unfoldnet} to
expose the $H$ coordinate, keeping the full site set.
Assign distinct ports in $H$ to $(a,0),(a,1)$ for
each permutation $a$. For each old connection between
$(o,v)$ and $(\pi'_a o,v+v_a(o))$ route its two ends
within their respective fibers to these ports.
For an old equality between words $u$ and $v$ introduce distinct
summed words $s,t$ at its sending and receiving ports. Use
\[
  1_{u=v}=\sum_{s,t\in D_w}1_{u=s}\,1_{s=t}\,1_{t=v}.
\]
The first and last comparisons enter the two within-fiber
lists, and the middle one enters the transmission list.
Give each occurrence its own pair $s,t$, even if the old
registers coincide. Include both words in the sum before
applying \eqref{batchtest}.

Concatenate the lists at port $(a,0)$, sending them
to port $(a,1)$ in fiber $\pi'_a o$ in the same order.
Write $p_a^0,p_a^1$ for the two distinct ports of $a$.
The transmission permutation interchanges
\[
       (o,p_a^0)\longleftrightarrow(\pi'_a o,p_a^1)
\]
and fixes every unused port. These transpositions are
disjoint since all $2d$ ports are distinct and each $\pi'_a$
is bijective. At the receiving end enumerate the old
positions by $v=(v+v_a(o))-v_a(o)$ in the order at the
source, keeping the order inside each old connection.
This recovers the same words even when their numbers
depend on the previous controls.

The extra transmissions there
have length zero. The sum of squared transmission
lengths is at most $h'\Psi$. For the within-fiber
routings one has
\[
                    \sum_{o,v} b_o(v)^2\le 8h'\Psi.
\]
Indeed write $A_o(v)$ for the number of original ends
and $B_o(v)$ for the number at the designated ports.
Then $\sum A_o(v)^2\le 4d\Psi$, since at most $2d$ lists
meet a site and each old squared length occurs twice.
A port serves only one side of one permutation, whence
$\sum B_o(v)^2\le 2h'\Psi$. Apply
$(A_o(v)+B_o(v))^2\le2A_o(v)^2+2B_o(v)^2$ and
$2d\le h'$. On the transmission permutation use a
nonempty outgoing list only at a sending port. For
fixed $o,a$ its length is $\sum_v n_a(o,v)$, whose
square is at most $h'\sum_v n_a(o,v)^2$.
This also applies when $\pi'_a o=o$, since the ports
$p_a^0,p_a^1$ remain distinct.

Apply \eqref{grouptranscost} in each fiber, replacing
all translation predicates at a single new index by
\eqref{batchtest}. If $z$ bounds the number of
replacements per fiber then
$\sum_o f_o^2\le2z\sigma_1$. Divide each auxiliary
translation list into $d_2$ nearly equal parts,
each generator list into $d_1$ parts and the port
transmission into $d_1d_2$ parts. Thus
$d_{\rm new}=3d_1d_2$. Multiplying the squared lengths
by this degree and by $|X|$, and using $h'\le4d$,
gives
\begin{equation}\label{returnperm}
 \Phi_{\rm new}\le C_2\Phi+
       O_{\rm fixed}(|X|^2+|X|z\sigma_1),
\end{equation}
with $C_2=12(16C_1+1)$. Indeed write $U,V,P$ for the
sums of squares before division on the auxiliary,
generator and port lists, respectively, summed over
all fibers and vertices.

The generator term in
\eqref{grouptranscost} is $d_2$ times the principal
contribution to $V$. Hence
\begin{align*}
 d_1 U+d_2 V+P
 &\le (16C_1+1)h'\Psi
       +O_{\rm fixed}(|X|+z\sigma_1),\\
 d_{\rm new}\Psi_{\rm new}
 &\le 3(d_1 U+d_2 V+P)+O_{\rm fixed}(|X|).
\end{align*}
Use $h'\le4d$ only in the main term and multiply by
$|X|$. In particular no factor of $k$ enters the
choice of the number of strict decreases.
All path
lengths, fiber sizes and numbers of permutations
are fixed.

Thus the new maximum length is
$O_{\rm fixed}(1+\max n_a(o))$ and extra activity is
$O_{\rm fixed}(|X|+\sqrt\Phi)$. The new permutation
family has the remaining translation symmetry of
\eqref{unfoldnet}, with the base size multiplied by
$h'$. The permutation on ports uses only a fixed
permutation of $H$ and a quotient permutation or its
inverse on each port.
\subsection{Iteration from the initial network}\label{worditeration}
\sectionopening{In this subsection, we iterate \eqref{netdrop} and \eqref{returnperm} while keeping track of the translation symmetry required at each step.}

Use $C_0=6$ and the balanced paths of Lemma~\ref{balancedpaths}.
Thus in \eqref{grouptranscost} and \eqref{returnperm} we take
\[
 C_1=2\max(1,C_0^2)=72,\qquad C_2=12(16C_1+1)=13836 .
\]
Fix $j=20\cdot40960$. Then
\[
 2C_2(1-1/40960)^j\le 2C_2\e^{-20}<1/8 .
\]
Fix a lower bound $k_{\rm min}\ge1$ for the graph dimension
independently of $I$ and $Z$. Put $\nu=2\cdot5^j+1$.
In \eqref{rankonegraph} take an integer
$a_{\rm g}\ge\max(2\nu,\sqrt{k_{\rm min}},12\cdot5^j)$,
$k=a_{\rm g}^2$, $D=(2^{a_{\rm g}}-1)^2$, $h'=2^k$.
Thus $D^\nu\le h'$. Use this same list with separate
indices for the two purposes in Section~\ref{netdegree},
so $d_1=d_2=\beta=D$ and the initial degree is $d=3D^2$.
After $j$ applications of \eqref{netdrop} the degree $d'$
satisfies
\[
 40960d'\le(40960d)^{5^j},\qquad
 \log_2 d'<5^j(17+4a_{\rm g})\le k-2 .
\]
Divide each list into $t=\lceil h'/(4d')\rceil$ nearly
equal parts with separate permutation indices. We have
$h'/4\le td'\le h'/2$. If $\Psi'$ is the sum of squared
lengths before division on $X'$, the new energy is at most
\[
 |X'|td'\left(\frac{\Psi'}t+\frac{td'|X'|}4\right)
 \le |X'|d'\Psi'+\frac{h'^2}{16}|X'|^2.
\]
In particular a factor two in the leading term suffices.
All constants in the additive terms are now fixed.

Apply \eqref{returnperm}.
Thus one round returns to degree $d$ with
\begin{equation}\label{roundnet}
 |X_{\rm new}|\le |X|/2,\qquad
 \Phi_{\rm new}\le \tfrac18\Phi+
                 O_{\rm fixed}(|X|^2+|X|z\sigma_1).
\end{equation}
It uses a fixed number of new indices and a fixed
number of symmetry coordinates. It multiplies the
base size and the maximum length plus one by at most
a fixed constant. All implied constants can now be
chosen before specifying the circuit or the number
$I$ of rounds.

Let the old augmented circuit have table arity $a_0$,
size $y\ge1$, and $P_0\le y$ external bits per site
on $D_{T'}\times D_l$. Assume $a_0+3\le2^I$, $I\ge1$,
and set
\[
                   n_*=(a_0+3)^2 y\,2^{T'} .
\]
Group the $D_l$ coordinates into words. An old factor
acts simultaneously at all bit positions, with fixed
translations on those positions allowed independently
in each argument. Use a vertex for each variable and
one for each argument occurrence at each base site.
Connect all occurrences of a variable to its variable
vertex by a cycle of equalities, in fixed order.

The shifts in $D_{T'}$ on the arguments determine
the translations between consecutive vertices.
Use a second permutation cycling the occurrences of
each factor. Place its evaluation at one of them and
pass the words to it along the cycle, at most $a_0+3$
per edge. In detail, order the arguments linearly,
pass each word along the remaining edges to the last
position and pin the unused return channel. Impose
the shifts in $D_l$ there. Unused variables remain
external or freely summed as originally specified.

This gives an initial network after
padding the permutation family by identities. It has
$O(n_*)$ active registers and factors. For the energy
bound, long connections along each factor cycle have
sum of squares $O((a_0+3)^3)$ per factor, while there
are $O((a_0+3)y2^{T'})$ vertices. Thus $\Phi=O(n_*^2)$.
Initially the symmetry has dimension $T'$ and base size
$\le2(a_0+3)y$.

\proofstep{The initial sum with all argument positions present}
Here is an explicit choice of the two permutations.
It is convenient to send the whole argument list around
each factor cycle. The return edge now carries that list
as well. Put $c=a_0+3$, $G=D_{T'}$ and $H=D_l$.
Let $\mathcal V$ consist of the external and summed
variable names and one further name pinned to zero.
Pad each factor to $c$ positions by ignored arguments
of this last name. Writing $\mathcal F$ for the factors
at one site, take
\[
 Y_0=\mathcal V\sqcup(\mathcal F\times[c]),\qquad
 X=Y_0\times G,\qquad
 |Y_0|\le 2y+1+cy\le2cy .
\]
An occurrence $b=(f,i)$ has name $r(b)\in\mathcal V$
and shift $(a_b,d_b)\in G\times H$.

For a name $b$
set $r(b)=b$, $a_b=0$. Fix a cyclic permutation
$\sigma$ on each fibre of $r$. Let $\tau$ cycle the
$c$ occurrences of each factor and fix the names. Use
\[
 \pi_1(b,g)=(\sigma b,g+a_b-a_{\sigma b}),\qquad
 \pi_2(b,g)=(\tau b,g).
\]
The sum of the shifts on each cycle of $\sigma$ is
zero. In particular, in the coordinates $(b,g+a_b)$
the first permutation simply changes $b$ to $\sigma b$.

Use one register $v_{b,g}$ on the first permutation
and a list $B_{b,g}$ of $c$ registers on the second,
pinning the list to zero at names. At the name vertices
$v$ is the old word $x$ with its original status.
At an occurrence $(f,i)$ impose the local equality
$B_{(f,i),g}(i)=v_{(f,i),g}$. The connection equalities
for the two permutations force precisely
\begin{equation}\label{wordextension}
 v_{b,g}=x_{r(b),g+a_b},\qquad
 B_{(f,i),g}(j)=x_{r(f,j),g+a_{(f,j)}} .
\end{equation}
Indeed the first equality follows around the fibre of
$r$ in the new coordinates.

The second list is constant
around the factor cycle, and its $j$th entry is specified
at $(f,j)$. Conversely these formulas satisfy every
equality. At $(f,0)$ put the single local function
\[
 \prod_{u\in H}
 f\bigl((B_{(f,0),g}(j)(u+d_{(f,j)}))_{j\in[c]}\bigr).
\]
Here the function $f$ includes its unary changes and
its switch. At each fixed assignment of all old words,
the sum over the new registers therefore equals
the old product over all sites, as a Laurent polynomial.
Repeated occurrences with different shifts are covered
by the same formula. A summed name without occurrences
contributes $2^w$ on summing over its word. The extra
name contributes one.

The two lengths are at most $1,c$ and the remaining
permutations have length zero. Thus
\[
 c|X|\le2n_*,\qquad
 \Psi\le |X|(1+c^2),\qquad
 \Phi\le 8d n_*^2 .
\]
There are at most $(1+c)|X|$ registers and at most
two local factors per vertex. In particular this choice
also gives the required activity and local size bounds
when one variable is used at all occurrences.

For the rest of this construction let $D_{\rm g}$ denote the
degree in \eqref{rankonegraph}, reserving $D$ for the norm in
\eqref{prescan}. At each of the $j$ grouping steps use one
fresh index, and at the return use one more. Thus we may
take $e_*=j+1$. Even for an empty list use the exact
triple $(1,0,0)$ if an index is to be advanced.
For every index fix the two tables of \eqref{commontriple},
assuming its size and divisibility hypotheses. This is done
before the old circuit is specified. The permutation family
may depend on that circuit, and the placements may depend
on the controls. Neither choice uses an assignment of words
or a test in \eqref{batchtest}.

With the graph fixed, take a new integer $a$ sufficiently
large and assume
\begin{equation}\label{wordreserve}
 (a_0+3)^2y\,2^{aI}\le2^{T'},\qquad
                2^{aI}\sigma_1\le n_*.
\end{equation}
Choose $z=2^{a_1 I}$ with $a_1$ fixed sufficiently
large for all intermediate lengths and predicate counts
per fiber or per site, using the maximum length bounds
above. Take $a$ large compared with $a_1$.

\proofstep{Symmetry at each division}
Let $B_s$ be the sum in one round of the dimensions
$(2d+1)\log_2 L$ used in grouping and the dimension $k$
used in returning to the initial degree. Here $d,L$
have their values at the respective steps. Bound every
degree before a division by $2^{b_s}$. Both $B_s,b_s$
are fixed independently of $a$. Take $a\ge2B_s+b_s+1$.
If $r$ coordinates have already been exposed and $f$
are needed next, then $r+f\le B_s I$.

The current base
$Y'$ has size at most $2cy\,2^r$. Indeed grouping
leaves the base unchanged, and keeping a whole fibre
in the return step multiplies it by $2^k$. Hence
\begin{equation}\label{symmetryreserve}
 2d|Y'|\,2^{r+f}
 \le c^2y\,2^{1+b_s+2r+f}
 \le c^2y\,2^{aI}\le 2^{T'} .
\end{equation}
This gives $d|Y'|<2^{T'-r-f}$ in \eqref{unfoldnet}.
All the permutations at the next step are fixed by
the list indices, even in \eqref{listslots}. Indeed maps of the form $(y,v)\mapsto(\tau y,v+b(y))$
are closed under composition and inverse. This covers
$\pi_b\pi_a^{-1}$ on the paired lists and $m_t\pi m_r^{-1}$
on the other lists. Subdivision repeats a permutation
with distinct indices. The choices of sites and colors
therefore allow \eqref{shearcolumns} to be used successively
before the controls are assigned.
Increasing $a$ in the description bounds below leaves
$B_s,b_s$ and the graph unchanged.

The second inequality of \eqref{wordreserve} gives
$z\sigma_1\le n_*/2^I$. For $0\le u\le I$ the result
after $u$ rounds therefore satisfies
\[
    |X_u|\ll n_*2^{-u},\qquad
    \Phi_u\ll n_*^2 4^{-u}.
\]
Indeed multiply \eqref{roundnet} by $4^{u+1}$ and
sum the geometric recursion with ratio $1/2$.
The activity added per round is $O(n_*)$, including
all intermediate steps. The number of marked and
unmarked bits added is $O(z n_*)$ per round, whether
or not their values satisfy the bounds on the counts.

\proofstep{Counting errors in a batch}
We give the estimate also without a cutoff on an
individual string. This identifies which part of the
argument uses a bound for the whole batch. Number the
rounds $0\le u<I$, and let $f_u(\omega)$ be the sum
of all the marked counts in round $u$ on that string.
There are at most $e_*$ indices per round, each with
two marks. Put
\begin{equation}\label{roundweight}
   B(\omega)=\sum_{u<I}2^u f_u(\omega),\qquad
   E(\omega)=\frac{z B(\omega)}{n_*}.
\end{equation}
For a tuple in the starred sum, with no restriction
on any one component, we have
\[
             \sum_\alpha B(\omega_\alpha)
                   \le 2e_*(2^I-1)\sigma .
\]
This uses the same mark in all copies. No factor
equal to the number of copies occurs.

At round $u$ one may replace $z\sigma_1$ in
\eqref{roundnet} by $z f_u(\omega)$, increasing the
fixed additive constant if necessary. Indeed in
\eqref{gain1279} and \eqref{grouptranscost} one sums
the squares of counts bounded by $z$ whose sum is
at most $f_u(\omega)$. The default on an invalid
encoding uses no new error. All intermediate
permutation sets have size $O(|X_u|)$ and there
are a fixed number of steps. Consequently, with $N_u=n_*2^{-u}$ and
$\mathcal P_u=\Phi_u/N_u^2$, we have
\begin{equation}\label{roundenergy}
 \begin{gathered}
 |X_u|\le 2N_u,\qquad z f_u(\omega)\le N_u E(\omega),\\
 \mathcal P_{u+1}\le\tfrac12\mathcal P_u+C(1+E(\omega)).
 \end{gathered}
\end{equation}
Here $C$ is fixed before $I$ and the circuit.
Since $\mathcal P_0\le8d$, we may take $C\ge4d$ and obtain
$\mathcal P_u\le 2C(1+E(\omega))$ by induction. The intermediate
energies in the round are likewise
$O(N_u^2(1+E(\omega)))$ by \eqref{netdrop}, the division
of lists and \eqref{returnperm}.

At each such step the extra activity is bounded
by a fixed multiple of the number of vertices plus
the sum of the lengths entering and leaving the step.
Indeed the local copies and predicates use boundedly
many positions per word, with a bounded allowance per
vertex for rounding and failure. The paths and the
number of groups in a fibre are fixed. Inactive
positions are pinned or contribute the unit.
By \eqref{netenergy} the increase in the whole round
is $O(N_u\sqrt{1+E(\omega)})$. Thus
\[
 \begin{aligned}
   \text{total activity}&\ll n_*\sqrt{1+E(\omega)},\\
   \text{number of last ports}&\ll 2^{-I}n_*\sqrt{1+E(\omega)} .
 \end{aligned}
\]
For the first inequality use $\sum_{u<I}N_u\le2n_*$
and include the initial registers. For the second
count both ends of every last connection.

In particular the bounds used for packing below
hold whenever $E(\omega)\le1$. This includes every
string satisfying the individual cutoff. In fact,
increase $a$ once so that
$2e_*2^I z\le 2^{aI}$ for all $I\ge1$.
Then $B(\omega)\le 2e_*(2^I-1)\sigma_1$ and
\eqref{wordreserve} give the assertion on those strings.
All constants used to increase $a$ are independent of
the number $2^{aI}n_*$ of available positions.

\proofstep{The last equalities}
Open the remaining lists into pairs of numbered ports,
one port at each end, linked by a single summed word.
Use a local equality to the former register. When
the list is short leave the unused pairs absent and
pin their summed words to zero.

On admissible strings
there are $O(n_*/2^I)$ used ports by \eqref{netenergy}.
All external words still have a unique position.
Thus after enlarging $a$ the number of vertices and the
number of used ports are each at most $a n_*/2^I$,
and total activity is at most $a I n_*$.

\proofstep{Control descriptions}
For completeness, the bounds for the inactive part are
also needed. At each vertex store potential factors
and registers, each in its own position, allowing a
factor to be replaced by the unit. We compute the
descriptions of all positions at a vertex together.
A description is an index into a fixed list for this
position, so the number of bits needed to name an arbitrary external
site does not enter.

We justify both the number of
possible names and the size of the circuit. Constants
in this argument may depend on the fixed round.
\begin{enumerate}
\item Data about a connection consist of a bounded
number of lengths $\le z$ and choices of placements.
Compute the counts in Section~\ref{strictnet} and the
partial counts before any specified square by adding
the corresponding control bits up to the prescribed
length. In Section~\ref{netdegree} the vector of old lengths
within and incident to a fiber has fixed dimension.

Choose paths, slots and meeting points once for every
possible vector. Positions of translation indices of
variable length use the partial counts of errors.
All these data for a specified end have $O(\log z)$
bits. Any fixed function of such data requires
$z^{O(1)}$ by truth tables.
\item Set aside consecutive registers for the new lists.
Use local equalities to the old registers, also when
concatenating and splitting.

Thus the end register
of list position $j$ is a fixed slot. A new local
factor or register needs only a bounded number of the
above data and the flags for its particular predicate.
For an inactive predicate check all its flags are zero,
using a unit when the check succeeds. For relocation
of old positions allocate separate copies for the
bounded number of possible destinations and pin or
disable all but the selected one.
\item On an invalid local encoding use the principal
choice in place of that predicate, or no choice for
an absent predicate. At each vertex take the disjunction
of all local failures including nonzero unused bits.
Insert one factor, zero on failure and the unit otherwise.

This requires at most one extra active position per
vertex in the step even if all the spare unmarked
bits are set. The default uses no error, so the number
of actual error choices of either kind is still at
most the corresponding marked count. The description
of the network remains defined, including both ends
of every internal pair and the unique position of each
external word. Its value on a failed encoding is zero.
\end{enumerate}

Here is a bound on the dependence between steps.
There are constants $D_0,d_0$ such that at each of
$T\le d_0 I$ elementary steps a new vertex needs
the old descriptions of at most $D_0$ prescribed vertices.
In grouping, take the whole fixed fibre.

For a placement
at $o$ include all possible origins $\pi_a^{-1}o$ and
$o$, and for the two ends of any incident list include
their neighbours. In particular even the minimum of the
two sizes in \eqref{gain1279} is a computation at one
origin on a fixed number of lists.

In the return step
include the full fibres at the ends of all incident
quotient permutations in both directions. Paths inside
a fibre and the port ordering use just these data.
Every such set has bounded size since all degrees,
fibre sizes and the number of placements in a round
were fixed before $I$. Controls for a common choice
are read from the same wires at all its occurrences.

Here is a uniform choice of the required old vertices in a
placement step. In the quotient graph join every site to
its images and inverse images under the old permutations.
A group arriving at $x$ originated at $x$ or at a neighbour.
The other end of an old list at such an origin is at
distance at most two from $x$. Both placements are
determined by the lengths and square choices at the two
origins, for which it suffices to include their neighbours.
For a paired list at $x$ the common origin is obtained by
one inverse permutation, and the two lengths and all
reindexed contributions are read at this origin and its
neighbours.  Thus the union of the old fibres over the
ball of radius three suffices, and has at most
$|F|(1+2d)^3$ vertices.  The control bits assigned to all
these potential squares may be read irrespective of which
ones occur. In a return step take the fibre at $x$ and the
fibres at its neighbours in both directions. The flow
construction and meeting tests within a fibre are fixed
functions of its incident lengths.

For example let $r_j$ be the number of words in the
$j$th segment and set $s_j=\sum_{h<j}r_h$.
At a position $b$ test
$s_j\le b<s_j+r_j$ for every $j$. At most one test
holds. Use its index and offset $b-s_j$, or declare
the position absent if there is no such index.
The two ends use the same order, including the reversal
of the last contribution in the second placement.
For a translation the lengths are computed on the
whole fibre with the same bits at each end.
The $O(z)$ tests and additions on $O(\log(z+1))$ bits
per list position have size polynomial in $z$.

Write $p_j$ for the maximum number of possible positions
at one vertex after step $j$, including the positions
used for incident lists. Copies of previous positions
are kept in disjoint blocks, one per possible origin
and placement. The indices in a block are carried to
that block by a fixed relabeling. The remaining registers
are for new list positions, predicates and local
equalities. Each list has length $O(z)$ and there are
boundedly many lists.

Thus for a fixed $D_2\ge2$,
\[
 p_0\le D_2(1+a_0)^{D_2},\qquad
 p_{j+1}\le D_2p_j+D_2(1+z)^{D_2},\qquad
 \max_{j\le T}p_j=2^{O(I)} .
\]
The first bound uses the variable and occurrence
vertices separately, even for a variable of high
multiplicity. For the last use $a_0+3\le2^I$,
$z=2^{a_1 I}$. An initial factor, with all its
argument shifts, travels intact in a block or is
disabled. More precisely, fix a position at step $j$.
Trace the blocks containing it back to the step $i$
at which the position was created. With at most $D_3$
choices of origin and placement at any step, there are
at most $\sum_{i=0}^jD_3^{j-i}$ such histories, for
a fixed $D_3$.

For $i=0$ the history specifies the
old position and the successive relabelings of
\emph{all} its arguments. Thus neither the shifts nor
the $a_0$ argument indices are chosen independently.
For $i>0$ the new factor has bounded arity.

Its type,
list positions and argument indices at creation have
$2^{O(I)}$ possibilities in all, and subsequent
relabelings are again fixed by the history. A port
requires only its incident list, position and end.
This gives a fixed decoding table of length $2^{O(I)}$
per position, including the disabled case. We compute
only its $O(I)$-bit output index. The entries may contain
long external names and shifts.

We make precise the relabeling of a block. At a new
vertex $v$ let $\mathcal B_v$ be the list of possible
incoming blocks, distinguishing the placements even
when their origins coincide. In a fixed order assign disjoint
intervals for these blocks, with injections
\[
 \iota_{v,b}(r)=r+\sum_{b'<b}p_j,\qquad 0\le r<p_j .
\]
Use separate intervals of the same form for factors.
For a retained block and an old factor with arguments
$(r_\nu,d_\nu)_{\nu=1}^m$, the new arguments are
\[
     (\iota_{v,b}(r_\nu),d_\nu)_{\nu=1}^m .
\]
Keep the assignments of the registers in this block. In each
unselected block use unit factors and zero registers.
When a word is required outside its block, attach
a new register by a local equality and use the list
at that register. This operation leaves the old
argument list unchanged. Each old block has one
selected destination, by the placement rule or the
identity in a step without relocation.

Consequently a retained factor is specified by
its creation record and one sequence of block choices,
even if $m=a_0+1$. A failure of retention ends the
record. For some fixed $c_0,c_1$ the number of records
for one position after $j$ steps is at most
\[
    1+\sum_{\nu=0}^j (1+z+a_0)^{c_0} c_1^{j-\nu}
           =2^{O(I)}.
\]
At creation an old factor is fixed, and a new factor
uses boundedly many list indices. In particular the
power $c_0$ is independent of the old arity. The
selection of a block requires only its placement bit
and the old record number. The full shifted argument
list is recovered after the last step.

With the old description bits supplied, computing
the new ones at any vertex takes $2^{O(I)}$ gates.
Indeed the partial counts involve $O(z)$ flags per
list. A lookup involving a bounded number of lengths,
counts and slot indices uses the tables of part~1.
To read an old register description at a computed
index one may test all $p_j$ indices and take a masked
disjunction of the supplied bits. The default test
is a disjunction over at most $2^{O(I)}$ positions.
These computations have deterministic output wires.

For a set $S$ of final vertices let $P_i(v)$ be the
prescribed predecessors of $v$ at step $i$. Put
\[
 S_0=S,\qquad S_{j+1}=\bigcup_{v\in S_j}P_{T-j}(v),
 \qquad |S_j|\le |S|D_0^j .
\]
At each retained vertex compute the entire vector of
indices once. Reading many slots of one predecessor
requires just one copy of that vector. Including the
output wires, the size on the original controls is
at most $2^{O(I)}|S|\sum_{j=0}^T D_0^j=2^{O(I)}|S|$.

To see the identity for these graphs, fix the controls
and the preceding vectors. Write $d_v$ for the required
vector at $v$ and $g_v(w_v,h_v)$ for its graph with
private summation variables $h_v$. For any function
$F$ of the whole layer with values in the coefficient
ring,
\begin{equation}\label{historygraph}
 \begin{aligned}
  \sum_h g_v(w_v,h)&=1_{w_v=d_v},\\
  \sum_{w,h} F(w)\prod_{v\in S_j}g_v(w_v,h_v)
   &=\sum_w F(w)\prod_{v\in S_j}1_{w_v=d_v}
     = F((d_v)_{v\in S_j}).
 \end{aligned}
\end{equation}
Take $F$ to include all later factors and sum out the
layers in forward order, starting with $S_T$. This
allows repeated reads and signed sums over private
variables. Only the output vector has to be unique.
Taking $S$ a singleton and summing out the unwanted
fields gives the graph for one position.

In particular the total number of controls, potential
internal pairs, registers and factors is separately
$\le L_*=2^{aI}n_*$ after increasing $a$. The local
register and factor counts at one vertex are each at
most $2^{aI}$ and each description uses at most $aI$
bits with graph size at most $2^{aI}$.

The local functions come from a common list. Include
the old factor types acting bitwise, equality, constants
and the two side functions for each choice in
\eqref{squarecuts} and the vertex functions of the
translation triples at each new index. This adds at
most $aI$ functions to the old types, with arities at
most $a_0+a$. Arguments may be registers with binary
position shifts or zero. These base functions have
ordinary augmented size at most $s_0=Kw\Lambda(w)$
and log norm at most $2s_0$, using \eqref{commontriple}
and enlarging $K$.

In the initial circuit all advice, if present, is counted
among the $P_0$ input bits. A table with $a_0$ arguments and
its switch has $a_0+1$ incident variables. At an occurrence
of this table the $w$ factors are the original table calls
on their specified bit positions. Its $a_0+1$ unary maps
are fixed by its type. Only the register indices and shifts
vary with the wiring. Thus its size as a local function
is at most $w$ table calls, regardless of $a_0$.
The moving factor carries all these arguments in the
same block in \eqref{wordextension}.

If the old tables use only indices
below $i$, the induction gives \eqref{batchtest} in
$e_* I$ steps for fixed $e_*$, subject to
\eqref{netbudget}. Apply the bounds before each step
to the old network with exact intermediate equalities
installed, including all variables used to present
the translation predicates. These extra positions
are covered by the same $L_*$ by increasing $a$.

For example, consider one free word $a$ incident to a
connection and a new word $b$ allocated for that connection.
If the only remaining dependence on $a$ is $f(a)$, the
two local sums, with and without the connection to a
word $c$, are
\[
 \sum_{a,b} f(a)1_{a=b}1_{b=c}=f(c),\qquad
 \sum_{a,b} f(a)1_{b=0}=\sum_a f(a).
\]
In particular $f=1$ gives $1$ and $2^w$. Pinning the
original free word in the second expression would lose
its multiplicity. A copy in an unselected destination
plays the role of $b$ in that expression.

This distinction
also applies to the last packing.
\subsection{A single tensor for the remaining vertices}
\label{packnet}
\sectionopening{In this subsection, we represent the remaining vertices by one tensor and count the bits and word slots in \eqref{packlayout}.}

Let $J=aI+1$, $M_0\ge J$,
$1\le\gamma\le2^I$, $a'=a_0+a+1$. Encode the base
functions by distinct nonzero $b_*$-bit strings, which
is possible if
\[
          6561+4^{a_0+1}|\mathcal A_0|+aI<2^{b_*}
\]
for the old table set $\mathcal A_0$. Here $6561=3^8$
and $4$ counts unary Boolean maps. The last of the
$a_0+1$ unary maps acts on the switch, so its two
constant choices also allow a permanent setting.

The shift in each argument is supplied separately.
A bitwise copy of such a table uses $w$ table factors
even for large $a_0$, since the size convention counts
factors and hidden bits. To disable a whole operation
with enable bit $e$, replace each switch $s$ (in
the convention that one enables) by $e\wedge s$.

For a ternary signed factor $f$ use
$1-e+ef$, implemented by a fixed Boolean circuit
for its zero and sign bits followed by unary factors.
Pin the hidden variables of the original circuit
to zero when disabled.

The new gate outputs are forced
in both cases, so disabling has weight exactly one.
Define a tensor
$\mathcal E$ by taking, for each $0\le j\le J$,
$2^{M_0-j}$ independent groups of the following form.
\begin{itemize}
\item There are $2^j$ word slots and $2^j\gamma$
operations. Each operation has a code and $a'$ argument
words with individual $l$-bit shifts. An unrecognized
code contributes one. Set aside the last argument as
an unused argument of every operation.
\item Give each slot and argument a $J$-bit register
number. Require all words with a common number to
agree, and all words numbered zero to be zero.
Sum over the argument words and multiply the coded
operations on their shifted arguments.
\end{itemize}
The tensor is the product over the groups.

For the
precise padded code layout use two arrays per group
each of $2^J\gamma+1$ records of
$b_*+a'(l+J)$ bits. One contains the operation data,
the other the slot numbers in the first argument field.
Ignore unused fields. With $N_g=\sum_{j=0}^J2^{M_0-j}$,
the numbers of code bits and word slots are
\begin{equation}\label{packlayout}
    d_0=2N_g(2^J\gamma+1)(b_*+a'(l+J)),\qquad
    d_1=(J+1)2^{M_0}.
\end{equation}

\proofstep{Evaluation for every code}
Fix the collection $\mathcal T$ of base functions
and the injection $c$ of $\mathcal T$ into the
nonzero codes. For $t\in\mathcal T$ pad the list of
arguments to $a'$ by ignoring the remaining words.
Write $F_t(u)=\sum_h G_t(u,h)$ for its circuit,
where $u$ denotes the shifted arguments and $h$
the private bits. For a single operation of code $b$
use disjoint $h_t$ and put
\begin{equation}\label{operationvalue}
 \begin{aligned}
 G_{t,b}(u,h)&=
 \begin{cases}
   G_t(u,h)& b=c(t),\\
   1_{h=0}& b\ne c(t),
 \end{cases}\\
 \sum_{(h_t)_t}\prod_t G_{t,b}(u,h_t)
 &=\prod_t\left(\sum_h G_{t,b}(u,h)\right)
 =\begin{cases}
     F_t(u)&b=c(t),\\
     1& b\notin c(\mathcal T).
   \end{cases}
 \end{aligned}
\end{equation}
For the first line use the disabling rule above with
$e=1_{b=c(t)}$, applied after the unary change of the
switch. The gates computing the switches, zero tests
and signs have unique outputs for either value of $e$.
Thus the pin $h=0$ is on the original private bits.
It imposes no condition on $u$.

Apply \eqref{operationvalue} at every operation
\emph{before} summing the argument words. The
equalities of register numbers and the pins on
number zero involve none of the $h_t$. This proves
the formula for arbitrary code and slot bits,
including inconsistent assignments of the slots,
for which the sum is empty. At the zero input
all argument words are forced to zero and every
code is unrecognized. Hence $\mathcal E(0)=1$ and
\begin{equation}\label{packnorm}
      \log_2\sup\|\mathcal E\|_D\le
       (J+1)2^{M_0}\gamma(a'w+2s_0).
\end{equation}
Indeed the operation count is $(J+1)2^{M_0}\gamma$.
Only the indicated base functions and the summed
argument words contribute to this bound.

In the application to $I$ iterations starting at index $i$,
all values also satisfy
\[
       \mathcal E(b,x)\in\mathcal R_{[0,i+e_*I)}
              \qquad\text{for every }(b,x).
\]
Indeed each old table uses an index below $i$ and each
new table uses one of the $e_*I$ reserved indices.
The code tests, pins, permutations of bits and equality
tests use only integer coefficients. The indicated
subring is closed under the remaining finite sums and
products. Unrecognized codes and incompatible slot
values obey the same assertion. A blank operation used
to sum a free register has code zero and that register
number in its last argument, with every other field zero.

If $2^J\gamma\le w$, the ordinary augmented size is
at most
\begin{equation}\label{packsize}
               (J+1)2^{M_0}\gamma s_0 q^{50}
\end{equation}
for $q\ge\max(1000+a'-1,l,b_*+\#\{\text{base functions}\})$.
To check agreement sort records by number, include
one zero record and compare adjacent equal keys.
There are at most $(a'+2)2^j\gamma$ records of
$w+J$ bits in a group, so the number of comparison
layers is at most $(2q+3)^2$. Use $l$ stages of
conditional binary shifts on the arguments.

For each
operation test the code and condition the circuits of
all base functions as in \eqref{operationvalue}, with
inactive hidden bits pinned. More explicitly, in
a group with $m=2^j\gamma$ operations the sorting
and agreement tests require at most
$10^3(a'+2)m(w+J+1)(2q+3)^2$ gates. Pad to the
next power of two with a separate flag and exchange
data by the same comparison bit as the key. The
shifts require at most $10a'mwl$ gates.

For each
operation and base function use at most $10b_*$
gates to test the code and $10^3s_0$ factors and
bits for the switched circuit, including the private
pins. Each switched ternary factor uses a Boolean
table on at most four bits, and an old monomial
table needs just its new switch. Since
$a'\le q$, $J\le l\le q$, $w\le s_0$ and
$|\mathcal T|+b_*\le q$, these sizes, including
the $a'mw$ auxiliary bits, are bounded by
$10^6m(q+1)^6s_0$. Summing in $j$ with multiplicity
$2^{M_0-j}$ gives \eqref{packsize}.

\proofstep{Assigning the groups}
At a vertex write $t$ for the number of external and
internal port registers, and $m$ for the number of
nonunit factors plus freely summed registers. Include
one operation with unused last argument for every
free register, to ensure it is summed even if never
read. Set
\[
                   b_v=\max(1,t,\lceil m/\gamma\rceil).
\]
Use the smallest $j$ with $b_v\le2^j$. Such $j$
exists by the local position bounds. Assign distinct
nonzero numbers to the active registers, referring
to all pinned registers by zero. Put the $t$ prescribed
words in the slots and the $m$ operations into the
group. Make all unused fields and words zero.
Given the freely summed words the argument assignment
is unique, and conversely those words can be read
back from the unused arguments. Thus the group has
exactly the value of the local sum.

We may use the position of a register, numbered from one,
as its positive number, since $2^{aI}<2^J$. Pinned
positions have number zero at every occurrence. A free
register has no slot carrying its positive number. It
has instead one argument of a blank operation with that
number.  In counting assignments below, the equalities
come from the numbers and the internal pairs.  Any
equality that was a local factor of the network remains
an operation in the product of weights.

For $L$ copies of $\mathcal E$ a sufficient condition
for packing is $2\sum_v b_v\le L2^{M_0}$. Indeed for
the vertices $\mathcal V_j$ assigned to scale $j$,
\[
 2^j|\mathcal V_j|\le 2\sum_{v\in\mathcal V_j}b_v
       \le L2^{M_0}.
\]
There are $L2^{M_0-j}$ groups at this scale, disjoint
from those at every other scale. On admissible
strings there are at most $a n_*/2^I$ vertices and
as many internal ports. Write $p_0=P_0\,2^{T'}$ for
the number of external words. Since
$b_v\le1+t+m/\gamma$ and $\gamma\le2^I$, it suffices
that
\begin{equation}\label{packordinary}
          2\big(a(I+2)n_*+\gamma p_0\big)
                              \le L2^{M_0}\gamma.
\end{equation}
For arbitrary strings $b_v\le 2^J$ and it suffices
that
\begin{equation}\label{packall}
                16a\,2^{aI}n_*\le L2^{M_0}.
\end{equation}
The number of slots addressed to internal ports on
admissible strings is at most $a n_*/2^I$ in either
case. Here and through the end of this subsection
$V_p(\mathcal E)$ denotes the product over the prescribed
copies summed over their internal pairs, with omitted
pairs pinned to zero. The assignment of primary addresses
to cells and the bound per cell will be imposed separately
in the application.

\proofstep{The multiplicity of a packed assignment}
We detail the count including the internal word pairs.
Fix the controls and all external words. Include the
argument words before their shifts, the slot words and
one summation variable for each internal pair. External
and zero slots may equivalently be summed with their
specified values imposed.

Draw edges between equal
register numbers \emph{within one group}, and from the
two slots of a used internal pair to its summation
variable. Include the pin on every unused pair.
A number zero always carries the zero word.

Let $\mathcal I$ be the set of these positions and
$\mathcal F$ the set of free registers and used
internal pairs. Each position has a name in
$\mathcal F\sqcup D_w$ specifying either a variable
or a constant. Equal constants at different groups
need not be connected. In contrast, each variable
has a distinguished position, the last argument
used for a free register or the summation variable
of a used pair.

Equalities have identical names at
their ends. Every occurrence with a variable name
is connected to its distinguished position. Every
occurrence with a constant name has a path to a pin
of that value, using the external slot for an
external word.

Thus for any weight $P$ on the list
of words, with $\widetilde z$ extending $z$ by the
identity on constants,
\[
 \sum_{y\in D_w^{\mathcal I}}
    1_{\{\text{edges and pins hold}\}}P(y)
       =\sum_{z\in D_w^{\mathcal F}}
                    P\big((\widetilde z(\operatorname{name}(i)))_i\big).
\]
Indeed one inverse reads the distinguished positions
and the other copies along paths. Take for $P$ the
product of the operations with all shifts applied.

The identity holds for signed coefficients, also
if a failure factor makes the product zero. Without
the distinguished argument of an unread free register
the right sum would still contain a factor $2^w$
which could be missing on the left.

\proofstep{One fixed scale for exceptional strings}
In the second use of the packing we may give all
vertices of the unrestricted version groups of scale
$J=aI+1$. In fact the sufficient inequality here is
\[
                 2a\,2^{aI} n_*\le L2^{M_0}2^I .
\]
The vertex set is fixed by the quotients and splittings
of the permutation family, independently of the controls.
In particular its size bound $|X_I|2^I\le a n_*$
holds for all strings. One can also read this bound
on the string with all marks zero. Thus
$|X_I|\le L2^{M_0-J}$, the number of groups at the
last scale. Use their fixed order before reading any
bits. The stronger allowance \eqref{packall} suffices.

Number the potential register positions from one
to at most $2^{aI}$, leaving zero for a pin. Give
each such position one slot, exposed just for a port
or external word. Set aside one operation for each
potential factor and one for each potential register,
using the latter's last argument just when it is
free. These fit since
$2\cdot2^{aI}=2^J\le2^J\gamma$.

For a potential register $r$ with assigned positive
number $n(r)$ write the following two numbers in its
slot field and its blank operation's last argument, respectively. We use
\[
 (s_r,b_r)=
 \begin{cases}
 (n(r),0)&\text{for an external word or a port},\\
 (0,n(r))&\text{for a freely summed word},\\
 (0,0)&\text{for a pinned or unused position}.
 \end{cases}
\]
The slot is absent, with word zero, whenever $s_r=0$.
Ordinary arguments referring to a free register still
use $n(r)$. Thus even an unread free register has one
summation variable and no pin.

For a pinned register write zero at every reference
to it. Disable an unused operation by code zero and
clear its fields except for an intended free argument.
The argument above proves the exact count without
a bound on the number of errors in this string.
The smaller packing for admissible strings still
uses the separate scales in \eqref{packordinary}.

\proofstep{The graph of the assignment}
Encode optional external and internal indices by
$u_0,u_1$ bits respectively with zero for absence,
and one more bit to distinguish the ends of a pair.
Set
\[
        q_0=10^5+4\cdot2^J\gamma+b_*+a'(l+J).
\]
For $N\ge L2^{M_0}$, $2N,q_0\le2^\lambda$ and
$q\ge q_0+u_0+u_1+\lambda$, the codes and slot
assignments have a common ordinary graph of size
at most $Nq^{1020}$. Indeed the number of vertices
is at most $N$ by either packing inequality. Their
position descriptions are individually computed by
graphs of size at most $2^{aI}\le q$. Decode each
by a table on at most $aI$ bits, using at most $q$
lines, all fixed independently of the controls.

For each possible history compute the indicator of
its index once. Each output bit is the disjunction of
those indicators for which the stored bit is one, with
value zero for an unused index. A record with optional
addresses, argument numbers and shifts has $O(q^2)$
bits, so $O(q^3)$ gates suffice per position. Absolute
addresses occur as constants in these disjunctions.
Only the history index is supplied by \eqref{historygraph}.

Assign register numbers by position, compute counts
by addition and pack the local records by sorting.
A position reading a pinned register uses zero,
which can be determined by checking the at most $q$
possible positions. All local arrays including the
padded group description have length at most $q^5$
in bits.

Sort the vertices by scale and index.
Subtract the first position in each scale, propagated
by computing cumulative counts, to obtain the index in the prescribed
array of groups. More precisely, at sorted position $r$ put $h_r=r$
if this is the first position of its scale, and $h_r=0$
otherwise, numbering from zero. The required index is
$r-\max_{s\le r} h_s$. Compute the maxima by doubling
the interval length in each successive comparison.
This needs at most $\lambda+2$ layers on the padded list.
For the version using only the last scale one may
instead assign scale $J$ and retain the original order
of the positions within each vertex. Include one destination record for
every group. At scale $j$ discard vertex records of
index at least $L2^{M_0-j}$ by giving them an inactive
flag. Sort by scale and index, with a vertex immediately
before its destination in case of equality. Copy its
fields to that destination, writing zeros at unmatched
destinations. The vertex indices at each scale are
distinct, so no destination is written twice. Sort
the destination records back to their fixed order.
This is a deterministic extension to every string.
On the asserted domain of either packing no vertex
record is discarded. Before padding there are at most
\[
   N+L\sum_{j=0}^J 2^{M_0-j}<3N
\]
records. Padding by inactive records to a power of two
uses fewer than $6N$ positions, with indices of at
most $\lambda+2$ bits since $2N\le2^\lambda$.
Even allowing $q^{20}$ gates per
record per layer and $10(q+2)^2$ layers gives the
announced bound, including local decoding. Apply
\eqref{historygraph} first to the output indices and
then to the decoded records. The lengths of the
decoded fields are included in $q_0,u_0,u_1$
and $\lambda$.

Both assignments use the same tensor $\mathcal E$,
the same control string and the same names of
potential pairs. Write $p^{[b]}(\omega)$ for the resulting
specification with $L_b$ copies, $b=0,1$,
chosen by \eqref{packordinary} and \eqref{packall}, respectively. Then
\[
 \begin{aligned}
 V_{p^{[1]}(\omega)}(\mathcal E)&=V_\omega
                    &&\text{for every }\omega,\\
 V_{p^{[0]}(\omega)}(\mathcal E)&=V_{p^{[1]}(\omega)}(\mathcal E)
                    &&\text{if all }\nu_{jb}(\omega)\le\sigma_1 .
 \end{aligned}
\]
Here the first identity assumes \eqref{packall} and
the second also assumes \eqref{packordinary}.
The codes themselves can differ. When every component
in \eqref{batchtest} satisfies the individual bound,
\eqref{packordinary} alone gives
$V_{p^{[0]}(\omega)}(\mathcal E)=V_\omega$ on that sum.

Fix the old table family, the block expansions
and the parameters of \eqref{commontriple} and
\eqref{packlayout}.  Use the entire list of old types and
all roles of both new tables at every reserved index.
This fixes $\mathcal E$ at every input, with no reference to
the circuit to be represented. For any circuit satisfying
the input, size and symmetry bounds, \eqref{wordreserve}
and \eqref{netbudget}, the construction gives one set of
control positions and one labelling of them. For every
$q\le Q$ and every test as in \eqref{batchtest} the same
sum there is obtained with $V_{p^{[1]}(\omega)}(\mathcal E)$
in each component under \eqref{packall}. At any component
satisfying the individual count bounds we may use
$V_{p^{[0]}(\omega)}(\mathcal E)$ under \eqref{packordinary}.
In particular if $Q=1$ and $\sigma_1=\sigma$, the latter
inequality alone suffices. This assertion compares the
values after summation over the internal pairs.

\section{Two applications of the network reduction}
\label{twonets}
\sectionopening{In this section, we apply the reduction of
Section~\ref{iteratenet} twice. We keep track of the exceptional
copies in the second application, before estimating the ranks
of the paired records in Section~\ref{rankrecords}.}

\subsection{The first approximation by a common table}
\sectionopening{In this subsection, we apply the iteration of Section~\ref{worditeration} to the first circuit comparison \eqref{firstcode}.}

Return to the notation of Section~\ref{diagonalarg}. Apply
Section~\ref{worditeration} with $a_0=0$, $y=Y$, $w=W$,
$T'=t-l-1$, $P_0=W(B\pi+A)$, $i=1$ and $Q=1$.
Use $c_1$ for the test allowance, $\sigma_1=\sigma$,
$k_0=e_*I$ and the flat heights required there.
The exponent of the word length in Section~\ref{worditeration}
is here $l+1$. In particular
\[
  P_0\,2^{T'}=W(B\pi+A)2^{t-l-1}=M(B\pi+A).
\]
We require $P_0\le Y$ and $3\le2^I$ as in that section.
With the choices of Section~\ref{balance} these follow from
$P_0\le2^{\Omega+10Z+1}\le2^{\Omega+G}=Y$
and $I=I_1=G+2Z$.

Take $E=\mathcal E$, using $L=MBJ$ copies in
\eqref{packordinary}. In this paragraph $J$ again
denotes the number of tensor copies per site per cell.
\begin{lemma}[A common table for every code]\label{firstcodeuniform}
Suppose the preceding network and packing bounds hold
and
\begin{equation}\label{codebudget}
 2^{aI}n_*\le KM,\qquad a n_*\le2^I U_* M,
              \qquad d_1\le M .
\end{equation}

The first $K$ here is the number of control bits per
site. Then \eqref{batchtest} gives \eqref{firstcode}
with code size $XM$ provided
\begin{align}
 A_*&=K+k_0+U_*+A+
          B\big(\pi+J(2^{M_0}+d_0+d_1)+1\big),\notag\\
                A_*(q_0+10t)^{1030}&\le X\le M .
                                           \label{codemeta}
\end{align}
Here and below optional indices are assigned fixed
binary encodings.

\end{lemma}
\begin{proof}
Take as initial functions the full set
\[
 \mathcal A=\{f:\{0,1\}^3\longrightarrow\{-1,0,1\}\},
 \qquad |\mathcal A|=3^8,
\]
independently of $U$.
The new functions are the fixed local functions
of \eqref{commontriple} at the prescribed indices,
with all their finitely many roles included.
Choose the codes once in this list. In particular
\eqref{operationvalue} fixes the entire table of
$E$, even at codes that no packing will use.
Neither the base sites of the initial network nor
its permutations are needed for this choice.

Fix $U$ and number its controls before assigning them
values. Let $\mathcal W$ be the strings admitted by
\eqref{batchtest} for $Q=1$. Pad them with zeros to
obtain an injection $f:\mathcal W\to D_{KM}$. Validity
is membership in this image, tested by the padding and
the marked counts. For $\omega\in\mathcal W$ write
$P_\omega$ for the used internal pairs after opening
the last lists. By \eqref{codebudget},
\[
 |P_\omega|\le a n_*/2^I\le U_*M .
\]
Number the potential pairs first by their permutation,
initial vertex and position in the final list. The terminal
vertex recovers the initial one by the inverse permutation.
A separate bit distinguishes the two ends, even on a loop.

Since \eqref{codemeta} gives $K<M$, there are at most
$2^{aI}n_*\le KM\le M^2-1$ provisional names.
Assign them distinct nonzero $2t$-bit numbers, use
zero for absence and append one end bit. For $Q=1$ and
$\sigma_1=\sigma$, every string in the starred sum of
\eqref{batchtest} satisfies the individual cutoff, so only
\eqref{packordinary} is needed. Outside the valid set we
may suppress all out-of-range records before masking the
outputs by validity.

Sort the present ends by provisional name and then by end. Number
the pairs consecutively from zero, obtaining an injection
$g_\omega:P_\omega\to[U_*M]$. The two ends of a pair
use the same number and opposite end bits. For the
external words use the transposition of
Section~\ref{diagonalarg}, including the further words.

For this $\omega$ sort the $MBJ$ copies by decreasing
number $d(i)$ of primary addresses, breaking ties by
the original index. Send copy $Br+j$ to place $r$
in cell $j$, $0\le r<MJ$. With $d(MBJ)=0$ put
$b_j=\sum_{r<MJ}d(Br+j)$. For all $i,j<B$,
\[
 b_i-b_j\le\sum_{r<MJ}(d(Br)-d(B(r+1)))
       =d(0)\le d_1,\qquad
 \sum_{j<B}b_j=MB\pi .
\]
Summing the inequality in $j$ gives
$b_i\le M\pi+d_1\le M(\pi+1)$.
Sort the addresses with these cell numbers to determine
the owner of each end, recording absence for unused
internal addresses. Neither this permutation of the
copies nor the two injections inspect any word value.

To check multiplicities, let $z$ denote the whole
external input and let $A_\omega(z,y)$ be the product
of the packed entries at fixed internal words
$y\in D_W^{P_\omega}$. Define
\[
 \widehat y_{g_\omega(p)}=y_p,\qquad
 \widehat y_j=0\quad(j\notin g_\omega(P_\omega)).
\]
The map $(\omega,y)\mapsto(f(\omega),\widehat y)$
is bijective onto the valid controls with their allowed
internal assignments. Indeed read $\omega$ first and
then restrict to its numbered pairs.

This also applies
to $P_\omega=\varnothing$. The packed assignment identity
of Section~\ref{packnet} and the path calculation in
\eqref{cellfactor} give, in the Laurent polynomial ring,
\begin{equation}\label{addressidentity}
 \sum_{\omega\in\mathcal W} V_\omega(z)
   =\sum_{\omega\in\mathcal W}\sum_y A_\omega(z,y)
   =V_P(E)(z)=\mathcal C_P((F I_T)_{j<B})(z).
\end{equation}
In the last sum the initial and final states and the
overflow are forced once the control and $z$ are fixed.
Two strings giving identical specifications still have
different first coordinates $f(\omega)$. Thus we may
multiply \eqref{addressidentity} by arbitrary $L_z$,
sum over $z$, and apply $T_{1+k_0}$. This gives
\eqref{firstcode} from \eqref{batchtest} for every
allowed test with the same $P$.

For the size bound take $N=MA_*$, $\lambda=3t$
and $q=q_0+10t$ in the assignment graph. Both optional
address sets fit in $2t+1$ bits each by
\eqref{codebudget} and \eqref{codemeta}. The additional
sorts need only length $O(N)$ with records of $O(t)$
bits. In fact $MBJd_0,MBJd_1,KM,U_*M\le N$.
After sorting just the counts and copy indices, join
the resulting destination list to the individual bits
of the codes and to the slot records by copy index.
Propagate the destination from the head of each run,
then sort by destination and position.

In particular
no comparison has to exchange two whole codes.
To compute the counts use binary sums and to number
pairs use cumulative addition on the flags for new keys.
In both scans one may double the length of the
preceding interval at each layer, retaining the last
head if present for the first scan and the sum for
the second.

Fix a list of the $U_*M$ possible
internal pairs with both physical addresses of each
pair, in order of pair number. Merge it by that
number with the numbered ends, retaining the end bit.
For external words the physical addresses are constants
in their decoding lists. For each physical address
include one further record in the fixed output order.
Sort the present slots with these records by address,
putting a slot immediately before the corresponding
record. Write the cell of this slot and presence one
there, and zeros at an unmatched record. Restore the
output order. The two fixed lists have lengths $U_*M$
and $M(B\pi+2U_*+A)$, both $O(N)$. Thus even an
arbitrary fixed injection of the channels requires
only a bounded number of additional sorts on
$O(t)$-bit records.

The two scans take $O(t)$ doubling stages. Each sort uses
$O(t^2)$ layers of comparisons. More explicitly, one may use
at most $64$ sorts on lists of padded length at most $64N$.
These suffice for numbering ends, joining the physical addresses,
ordering the copies, distributing their positions to the code
bits and slots, and recovering the owners in output order.
In each join use one list of the records and one of the
destinations, sort their union, propagate the prescribed fields
and restore the order. The individual lists have lengths
at most $2N$ by the preceding counts. A record needs at most
$128t$ bits, since we may keep each bit of a code separately
with its copy number and position. Each of the copy, slot,
address, pair, count and destination indices uses at most
$2t+7$ bits. A comparison and exchange takes at most
$100\cdot128t$ binary gates, and each sort has at most
$(2t+7)^2$ comparison layers. Mark totals can be formed
by adding the bits of each class separately, in at most
$100(2t+1)(KM+2k_0)$ gates including comparison with the
cutoffs, truncated to the possible range.
Including the scans, pins and final validity test, these
operations take fewer than $10^{13}N(t+1)^4<Nq^{50}$ gates.
Together with the assignment graph the size is at most
\[
 N(q^{1020}+q^{50})\le Nq^{1030}\le MX.
\]

For clarity, let $a$ be the intermediate assignment and
$G(\kappa,a,H)$ its graph, with private variables $H$.
Write $J(\kappa,a,d,V)$ for the graph of the subsequent
Boolean computation, with outputs $d$ and private variables
$V$. Its gate equations determine $V$ successively and
its output is $b(\kappa,a)$, identically zero for invalid
controls. By \eqref{historygraph},
\[
 \sum_{a,H,V}G(\kappa,a,H)J(\kappa,a,d,V)
   =\sum_a 1_{a=a(\kappa)}1_{d=b(\kappa,a)}
   =1_{d=D_P(\kappa)} .
\]
Thus a single assignment computation suffices for all
outputs, even if the first graph is specified only by
its signed sum.

In particular the choice of
$E$ is independent of the circuit being approximated.
\end{proof}

\subsection{Substitution with an auxiliary sum}
\sectionopening{In this subsection, we introduce the auxiliary sum \eqref{presum} to replace the record constraints in \eqref{cellfactor}~(\S\ref{diagonalarg}) under contraction.}

Write $\mathcal P_{t,N,\tau,v}$ for the predicate on
$N$ records per site, with $\tau$ address bits and
$v$ data bits, requiring the active pairs and word
agreement of \eqref{cellfactor} across the entire group.
Write $\mathcal U_{t,W,N,b}$ for $W$ separate lists per
site of $N$ records each, with key and value lengths
summing to $b$, requiring equal values for equal keys
within each list. Include all records for $\mathcal U$.
The precise key and value lengths will be given when
needed.

The following notation records the auxiliary size.
A substitution of $f$ by $g$ with parameters
$(k,m,s',\alpha,S)$ at $i,c$ gives the singleton-face
comparison of \eqref{corrtest} from $f$ to
\begin{equation}\label{presum}
            \sum_u L(z,u)\,g(R(z,u)).
\end{equation}
Here $u$ has at most $S$ bits per site, $L$ has
augmented size $s'$ and advice $\alpha$, log norm
at most $mM$, and uses indices below $i+k$. Each bit
of $R$ is a unary function of a local bit. In the
applications here the comparison has zero correction
matrix. Choose $L,R$, including the advice of $L$,
before specifying the test. For any singleton-face test
$P(x,y,z)$ put
\[
 P'(x,y,w)=\sum_{z,u:\,R(z,u)=w} P(x,y,z)L(z,u).
\]
This gives the identity
$\sum_w P'(x,y,w)g(w)=\sum_{z,u}P(x,y,z)L(z,u)g(R(z,u))$
in $\mathcal R$. The indices in $P'$ are below $i+k$ and
\[
 \sum_w\|P'(x,y,w)\|_D
 \le\sum_z\|P(x,y,z)\|_D\sum_u\|L(z,u)\|_D
 \le 2^{c+(S+m)M}.
\]
In either factorization apply this linear map to the
factor containing $z$, leaving the other factor unchanged.
Thus both ranks remain at most $q$. The estimates still
hold with an indicator depending on $z,u$ inserted in
the sum.

Apply the next substitution once to $P'$ with this
increased allowance. If its data are $L',R'$ and its
length is $k'$, the composite has data
\[
 L(z,u)L'(R(z,u),v),\qquad R'(R(z,u),v).
\]
Take disjoint private bits and concatenate the advice.
Composition preserves the unary dependence, so the size
and norm exponents add. The two errors add to
$2(k+k')/2^s$. Every free coefficient enters the test
before taking the congruence.

A replacement with faces has the same five parameters.
Here $S$
bounds the number of face bits per site. For a fixed
choice of faces the comparison is
\begin{equation}\label{facechange}
        g I_T\leadsto_{i,k,c} B_g
                    \qquad(c+mM+s\le h),
\end{equation}
where $B_g$ is one augmented circuit of size $s'$,
advice $\alpha$ and log norm $\le mM$ using indices
below $i+k$. For fixed starting index and replacement
parameters, $T,B_g$ are fixed simultaneously for every
permitted $c$ and every test. The rational correction
in \eqref{corrtest} may depend on the entire test and
must work for all its entries at once.

The face set is the set of all assignments
of the chosen bits at all sites. Such replacements
for indicators multiply with parameters added, at
consecutive indices on a flat interval. Indeed carry
the remaining indicator and its diagonal through
the first step, and the earlier replacement through
the next by the last operation of Section~\ref{corralg}.

If $g$ is an indicator, the sum in \eqref{presum}
has log norm at most $(m+S)M$. Let the subsequent
replacement of $g$ start at $p\ge i+k$, and suppose
that its test allowance includes $c_*+(m+S)M$
for the incoming bound $c_*$. Its test then contains
$L$ with indices strictly below $p$. Summing over
the same $u$ increases its five parameters by
$(0,m+S,s'+S,\alpha,0)$. The $S$ hidden bits are
used once, even when several factors read them.

Here a replacement at $p$ compares the intermediate
polynomial starting at $T_p$. If $p>i+k$, no equality
between $T_{i+k}$ and $T_p$ is asserted. In
\eqref{cellpair} we first perform the first comparisons
for all cells, then apply \eqref{prefixtruncate} once at
$i_*$ to the entire product, and finally perform the
second comparisons in their prescribed order.

\proofstep{The test at an intermediate replacement}
We give the calculation for the second comparison in
\eqref{cellpair}. Suppose the first comparison has
given
\[
 F_j(z)=\sum_{\eta} A(z,\eta)\prod_{\nu=1}^d
                          g_\nu(R_\nu(z,\eta)),\qquad
 \sup_z\sum_\eta\|A(z,\eta)\|_D\le 2^{M m_0}.
\]
Here $g_\nu$ are indicators. All coefficients $A$ use
indices below $i'$. For example, $r$ free bits per site
in $\eta$ and an individual bound $\|A(z,\eta)\|_D\le
2^{M m}$ allow $m_0=m+r$, since there are at most
$2^{Mr}$ assignments.

For the $\nu$-th
replacement let $T_\nu$ be its face set, $\kappa_\nu$ its
length, and $2^{M b_\nu}$ the entry norm bound for
its circuit $B_\nu$. Put
\[
 T=T_0\times\prod_{\nu=1}^d T_\nu,\qquad
 p_\nu=i'+\sum_{\mu<\nu} \kappa_\mu,\qquad
 c_*=(B+2)(g+m_3).
\]
The factor $T_0$ accounts for unused bits. For each
$\nu$ we use \eqref{facechange} at $p_\nu$.
Write $a,b$ for the two $T_\nu$ coordinates and
$u,v$ for the remaining coordinates in
$U_\nu=T_0\times\prod_{\mu\ne\nu}T_\mu$. Suppress
the arguments $R_\mu(z,\eta)$ and put
\[
 C_\nu(z,u,v,\eta)=A(z,\eta)1_{u_0=v_0}
 \prod_{\mu<\nu}B_\mu(u_\mu,v_\mu)
 \prod_{\mu>\nu}(g_\mu 1_{u_\mu=v_\mu}).
\]

For an arbitrary test $L$ of parameters $i',c_*,q$
on $T$, use on $T_\nu$ the test
\begin{align*}
 L_\nu(x,y,w,a,b)
 =\sum_{z,u,v,\eta}
 1_{R_\nu(z,\eta)=w}\,
 L(x,y,z,(u,a),(v,b))\,C_\nu(z,u,v,\eta).
\end{align*}
Contracting with $g_\nu I_{T_\nu}$ and with $B_\nu$
gives precisely the two successive contractions, as
identities over $\mathcal R$. Each summand goes to
just one $w$. Thus $L_\nu$ uses indices below $p_\nu$
and
\[
 \sum_{w,a,b}\|L_\nu(x,y,w,a,b)\|_D
 \le 2^{c_\nu},\qquad
 c_\nu=c_*+M\Big(m_0+\sum_{\mu<\nu}b_\mu\Big).
\]

In the first arrangement, write the original factors
as $\ell_r(x,u,a)$ and $R_r^*(y,z,v,b)$. The new
right factor at $(r,u)$ is
\[
 \sum_{z,v,\eta}1_{R_\nu(z,\eta)=w}
                 R_r^*(y,z,v,b) C_\nu(z,u,v,\eta).
\]
The left factor is unchanged. In the other arrangement
keep the right factor at $(r,v)$ and sum over
$z,u,\eta$ in the left factor. The two ranks therefore
use at most $q|U_\nu|$ terms each.

If $m_0+\sum_\nu b_\nu\le m'$ and $c_*+Mm'+s\le h$,
then $c_\nu+M b_\nu+s\le h$ at every call. Summing
the corrections, for $k_2=\sum_\nu \kappa_\nu$ we obtain
\[
 \sum_\nu \kappa_\nu\rho_{p_\nu+\kappa_\nu}
       q|U_\nu|\,|T_\nu|\,2^{-\Delta}
 \le k_2\rho_{i'+k_2}q|T|\,2^{-\Delta}.
\]
To see explicitly how the errors add, let $V_\nu$ be
the matrix obtained by contracting $L$ with the expression
in which the first $\nu$ factors $g_\mu I_{T_\mu}$ have
been replaced by $B_\mu$, retaining $I_{T_0}$ throughout.
For one rational matrix $D_\nu$ per step we have
\[
 T_{p_\nu}(V_{\nu-1})
 \equiv_{2\kappa_\nu/2^s}
 T_{p_\nu+\kappa_\nu}(V_\nu)+D_\nu.
\]
Since $p_{\nu+1}=p_\nu+\kappa_\nu$ for $\nu<d$, we get
\[
 T_{i'}(V_0)\equiv_{2k_2/2^s}
 T_{i'+k_2}(V_d)+\sum_{\nu=1}^d D_\nu,\qquad
 \left|\sum_\nu (D_\nu)_{xy}\right|\le k_2 2^{h+1}.
\]
The sums over $\eta$ and the complementary face coordinates
are already in $L_\nu$ at each step.
The last contraction uses a single
circuit, with the same $\eta$ supplied to every
argument map. Use disjoint auxiliary bits for the
circuits, concatenate the advice and impose one
equality per unused face bit at each site.

This proves
the second assertion of \eqref{cellpair} under the
indicated bounds, including the norm bound on $B_j$.
\subsection{The second approximation and the exceptional copies}
\label{secondnet}
\sectionopening{In this subsection, we apply the network reduction to the slot words in \eqref{cellfactor}~(\S\ref{diagonalarg}) and bound the contribution of the unpaired copies.}

Let $F$ be as in \eqref{cellfactor}. When we expose its slot
words, we obtain a substitution with parameters
$(0,0,Jd_1W,0,Jd_1W)$ to the product of
\[
 \mathcal P_{t,Jd_1+\pi+R_*+2U_*+A,\,2t,W}
       \quad\text{and}\quad\prod_{g\in G,j<J} E(x_{gj}).
\]

The local graph pins inactive slots. Suppose
$J=W_0\,2^{T_2+l_2}$. At each site divide the product
into $W_0$ copies of the same function
\[
       f(x)=\prod_{g'\in D_{T_2+l_2}}E(x_{g'}),
                  \qquad |x|=b_x=2^{T_2+l_2}(d_0+d_1W)
\]
where $|x|$ counts bits. By \eqref{packsize} this
has the requisite translation-invariant circuit on the
smaller group. Indeed repeat the single circuit for
$E$ at every $g'$, with all translations zero and
disjoint private bits.

By \eqref{operationvalue} the
sum factors as $\prod_{g'}E(x_{g'})$ on the full
input space, with size per site as in \eqref{packsize}.
Here the old tables are the two tables at each of the
$k_0$ first indices, of common padded arity as in
\eqref{commontriple}. All code bits of $E$ belong
to the input at $g'$.
Apply Section~\ref{worditeration} and
Section~\ref{packnet} to $f$ with word length $2^{l_2}$,
starting at $i=i_0+j k_1$ for cell $j$, using the
first table collection as old tables.

Denote the
resulting tensor by $E'$, its input bit count by
$b'$, the step count by $k$, the control bound by
$n_R=2^{aI}n_*$ in this second application, and the
two copy counts in \eqref{packordinary} and
\eqref{packall} by $L_0,L_1$. Use $Q=W_0M$.
All quantities in \eqref{netbudget} are for the second
application, including the increased test allowance
for the slot sum.

Each version of the packing expresses $V_\omega(x)$
as a sum over $L_b$ inputs to $E'$ of their product
times a plain indicator $R_b$. This holds on admissible
strings for $b=0$ and on all strings for $b=1$.
Indeed compare the code fields to their specified
values and the slots to their external words or zero.

Require equality on the two occurrences of any internal
address. Since absent words were pinned, the slot
values alone give the required multiplicities. These
tests can be made by sorting bit records on address
and bit number with their specified sources, using
the assignment graph. More precisely take $\lambda$
such that
\[
    2(L_b(2^{M_0}+b')+b_x+1)\le2^\lambda,\quad
         n_R<2^\lambda,\quad q_0\le2^\lambda .
\]
A sufficient size bound for $R_b$ is
\begin{align}
 s_b={}&2L_b2^{M_0}(q_0+3\lambda)^{1020}+n_R\notag\\
       &+10^6(L_b b'+b_x+1)(\lambda+l_2+1)^3 .
                                             \label{secondgraph}
\end{align}
Indeed take $N=L_b2^{M_0}$ in the assignment graph.
There are at most $b_x$ external words and at most
$n_R$ potential internal pairs. Number them from one,
using zero for absence. Thus $u_0,u_1\le\lambda$,
$2N\le2^\lambda$ and $q_0+3\lambda$ suffices.
Here the first term covers the codes and the last
covers sorting, with keys including a position of
$l_2$ bits.

Use one record per slot bit and per external input bit.
The keys are $(0,i,j)$ for an external word and $(1,i,j)$
for an internal pair, with address $i>0$ and bit position $j$.
Omit the end bit from the key. For each absent slot
impose equality of its actual input bit to zero before
assigning the constant record $((0,0,0),0)$. Use the
same constant record for padding. After sorting,
require equal values on adjacent equal keys.
Each external
group contains its prescribed input bit and each used
internal key occurs twice. There is no summation variable
for an unused address.

For $H=L_b b'+b_x+1$ the padded length is at most $2H\le
2^\lambda$. The sorting network has at most
$\lambda(\lambda+1)/2$ layers. A comparison and exchange
of two records takes at most $100(\lambda+l_2+2)$ binary
gates by successive bit comparison and conditional selection.
Including the adjacent comparisons and pins gives less than
the last term of \eqref{secondgraph}.

We cannot simply use $R_0$ for every copy.
A starred tuple in \eqref{batchtest} has at most
$2k\sigma/\sigma_1$ inadmissible components if
$\sigma_1>0$, by summing the $2k$ counts. Set aside
$W_1$ extra positions per site with
\begin{equation}\label{excessplaces}
  2k\sigma\le\sigma_1 W_1 M,\quad
 W_0 n_R\le M,\quad
          (W_0+W_1+1)t^5\le X_2\le M .
\end{equation}
For $\sigma_1=0$ the same conclusion follows from
$k\sigma=0$.

If the control description uses
$f<n_R$ bits, append $n_R-f$ zeros at each
original position and test these zeros there,
including at exceptional positions. They are
unmarked. Otherwise each original copy would
contribute an unwanted factor $2^{n_R-f}$.
The pinning uses at most $W_0n_R$ factors per site.
Give the exceptional copies their successive
numbers in a fixed order and assign them to the
corresponding extra positions.

In their
original positions use all-zero inputs to $E'$, as
also in unoccupied extra positions. Every operation
code is then zero, outside the image of the coding
injection. Every register number is zero, so the pins
force a unique assignment of all argument words.
By \eqref{operationvalue} each operation
contributes one, so $E'(0)=1$. In each original
admissible position impose $R_0$, and at each occupied
extra position impose $R_1$. To transport the
exceptional data use one more predicate
\begin{equation}\label{secondpaired}
             \mathcal P_{t,W_0+W_1,\,2t,n_R+b_x}.
\end{equation}
To implement the unary argument maps of \eqref{presum},
order the $MW_0$ original positions by site and slot.

Let $e_j$ indicate an exceptional position, put
$a_j=\sum_{i<j}e_i$ and $A=\sum_j e_j$. Number the
$MW_1$ destinations from zero. For each original
position and each destination expose the following
fields in the auxiliary sum:
\[
 \begin{array}{c|ccc}
     &\text{active}&\text{side}&\text{address}\\ \hline
 j & e_j&0&e_j a_j\\
 d & [d<A]&1&[d<A]d .
 \end{array}
\]
Constrain these bits by the graph of the cumulative
computation.

Take $t\ge2$. For every original control tuple,
including those failing a marked count, we have
\[
 0\le a_j\le j<MW_0\le M^2,\qquad
 0\le d<MW_1\le M^2,\qquad A\le MW_0 .
\]
Thus the two addresses always fit in $2t$ bits
and the total in $2t+1$ bits. The exposed fields
apart from the vector use $2t+2\le3t$ bits.
For a starred tuple every exceptional component contributes
at least $\lfloor\sigma_1\rfloor+1$ to the sum of the
$2k$ marked counts. Hence
\[
 A(\lfloor\sigma_1\rfloor+1)\le 2k\sigma
 \le \sigma_1 MW_1 .
\]
In particular $A\le MW_1$, with $A=0$ if $\sigma_1=0$.
Only on these tuples do we need a destination for
every exception.

At $j$ use the existing control and input bits as
the vector, even when inactive. At $d$ expose
$n_R+b_x$ new bits, pinned to zero when inactive.
The pair test equates the vectors at $j$ and $a_j$
whenever $e_j=1$. Since $j\mapsto a_j$ on this set
is a bijection onto $[A]$, the new fields and vectors
have exactly one extension for each starred tuple and
input.

No additional $W_0 b_x$ bits are needed.
The extra positions use the controls of the original
tuple, so the marked counts are tested only once.
The pinning of unused $E'$ inputs and the two local
indicators now give precisely the starred sum.

\proofstep{Contraction before replacing the pair predicate}
We give the identity for an arbitrary test, distinguishing
the two uses of the destination vectors. Write
$\mathcal I$ for the original positions, $\mathcal D$ for
the extra ones and $\mathcal J=\mathcal I\sqcup\mathcal D$.
Fix all inputs $x=(x_j)_{j\in\mathcal I}$.
Let $c$ consist of the original padded controls, the
exposed fields in the table and the destination vectors.
Use $\chi_x(c)$ for the product of the padding, mark,
numbering and inactive vector tests, and $P_x(c)$ for
the exact pair predicate \eqref{secondpaired}. These two
indicators do not inspect any input to $E'$.

For $\boldsymbol\omega$ in the starred sum write
$c_x(\boldsymbol\omega)$ for the assignments just described.
Then
\[
 \chi_x(c)P_x(c)=
 \sum_{\boldsymbol\omega}^{*}1_{c=c_x(\boldsymbol\omega)}.
\]
Indeed the original controls recover $\boldsymbol\omega$.
On the exceptional positions the successive values of
$a_j$ are strictly increasing integers in $[A]$.
There are $A$ of them, so every active vector is
prescribed once. Inactive destinations have the zero
vector. This includes $A=0$ and $A=|\mathcal D|$.

Let $b(p)=0,1$ on $\mathcal I,\mathcal D$ respectively.
Write $u_p$ for the $L_{b(p)}$ inputs to $E'$ at $p$
and $E_p(u_p)$ for their product of values. Let
$A_p(c,x,u_p)$ be the indicated local test $R_{b(p)}$
when occupied, and $1_{u_p=0}$ otherwise.
The occupation indicators in this formula are $1-e_j$
at an original position and $1_{d<A}$ at an extra
position.

With $c,x,(u_p)_p$ fixed, write $G_p(h_p)$ for the
signed product defining this test with private bits $h_p$.
Pin all unused private bits. Disjointness gives
\[
 \sum_{(h_p)_p}\prod_p G_p(h_p)
 =\prod_p\sum_{h_p}G_p(h_p)=\prod_p A_p(c,x,u_p).
\]
The bound $|A_p|\le1$ concerns the signed sum. It holds
even before imposing $P_x(c)$, since the local check
uses the supplied data at the destination. The equality
of those data with the original data is needed in the
following evaluation. At $c=c_x(\boldsymbol\omega)$
send each original position $j$ to
\[
 \iota(j)=
 \begin{cases}
 j\in\mathcal I & e_j=0,\\
 a_j\in\mathcal D & e_j=1 .
 \end{cases}
\]
This is an injection.

Hence
\[
 \sum_{u_p} A_p(c,x,u_p)E_p(u_p)=
 \begin{cases}
 V_{\omega_j}(x_j)&p=\iota(j),\\
 1&p\notin\iota(\mathcal I).
 \end{cases}
\]
The first case uses \eqref{packordinary} only for the
admissible components and \eqref{packall} for the rest.
The second uses $E'(0)=1$. Multiplication gives the
Laurent polynomial identity
\begin{equation}\label{routedbatch}
 \sum_{c,(u_p)}\chi_x(c)P_x(c)
     \prod_{p\in\mathcal J} A_p(c,x,u_p)E_p(u_p)
   =\sum_{\boldsymbol\omega}^{*}
                       \prod_{j\in\mathcal I} V_{\omega_j}(x_j).
\end{equation}

Thus after multiplication by $L_x$ and summation over
$x$ we can use the left side inside $T_{i+k}$ in
\eqref{batchtest}. The only loss here is the one
$2k/2^s$ for the batch. In particular the injection
may depend on the controls without changing the test
at $i$.

\proofstep{The sum of coefficients without the pair predicate}
When $P_x$ itself is to be replaced we must keep
the destination vectors as variables. For example,
put $n_0=MW_0$, $n_1=MW_1$, $f$ equal to the actual
number of control bits per component, and write
\[
 C_x(c,u)=\chi_x(c)\prod_p A_p(c,x,u_p).
\]
Before the replacement we have the following estimate
which does not use $P_x$:
\begin{align}
 \sum_{c,u}\|C_x(c,u)\|_D
 &\le 2^{n_0 f+\max_{0\le a\le\min(n_0,n_1)} d(a)}
 \le 2^{M S_2},\label{unpairedcost}\\
 d(a)&=(n_0-a)L_0 b'+a(n_R+b_x+L_1 b').\notag
\end{align}
In fact for each padded control tuple passing $\chi_x$
the number $a$ of exceptions and all addresses are
fixed.

The $a$ active destination vectors require
$a(n_R+b_x)$ bits. Exactly $n_0-a$ ordinary and $a$
extra positions can have unpinned inputs to $E'$.
All remaining tests have absolute value at most one.
Taking a maximum after fixing the controls avoids any
factor for choosing the exceptional subset. Now use
$f\le n_R$ and the displayed formula for $S_2$ below.

In the application $L_1\ge L_0$ and $W_1\le W_0$.
Thus $d(a)$ is increasing and its maximum occurs at $a=n_1$.
In particular
\[
 MS_2-n_0 f-d(n_1)
 =M\bigl(W_0(n_R-f)+W_1L_0b'+3t(W_0+W_1)\bigr)\ge0 .
\]
The exceptional subset and the addresses are functions of
the original controls. No choice of a subset occurs in
this estimate.

The same bound holds if $C_x$ is collected by any
argument map, by the triangle inequality. In particular
it applies when the other predicates and all digit
assignments have yet to be tested. It would be incorrect
at this stage to keep only $c_x(\boldsymbol\omega)$.

\proofstep{A second choice of the exceptional positions}
One can instead use the following test in every
component, with $B(\omega)$ as in \eqref{roundweight}.
Declare a position exceptional just when
$zB(\omega)>n_*$. The ordinary packing is valid
at every other position by \eqref{roundenergy}.
The assignment graph for $R_0$ uses the actual lengths
and counts to place the records. Its validity for this
larger class needs only the bounds in \eqref{packordinary},
with no rejection of an individual mark.
By the choice $2e_*2^Iz\le 2^{aI}$ made after
\eqref{roundenergy} and by \eqref{wordreserve},
the number $A$ of exceptional
positions satisfies
\begin{equation}\label{exceptionweight}
 A n_*\le z\sum_\alpha B(\omega_\alpha)
 \le 2e_*z(2^I-1)\sigma\le 2^{aI}\sigma,
             \qquad A\sigma_1\le\sigma .
\end{equation}
The first inequality includes the case $A=0$.
Thus the original allowance for extra positions
suffices. If $\sigma=0$ there are none.

This change needs only an ordinary Boolean test on
the original control bits. Put the marked bits from
round $u$ in column $u$. Replace three bits in a
column by their parity there and their majority
in the next column. Each replacement decreases the
number of bits by one and preserves their weighted
sum. The sequence of replacements can be fixed before
reading the bits. After at most $n_R$ replacements
add the two remaining lines and compare with
$\lfloor n_*/z\rfloor$.

The sum of the weights of the wires, counting each wire
regardless of its value, is unchanged since
$3\cdot2^u=2^u+2^{u+1}$. Initially it is less than
$2^I(n_R+1)$. Thus at most
$I+\lceil\log_2(n_R+1)\rceil+1$ columns suffice,
including the final carry. Thus in the application
below, where $I\le t$ and $n_R\le M$, this takes
at most $10^3(n_R+t)$ gates per component, within
the allowance below. The starred restrictions on
the whole tuple are still imposed for each mark.
Either convention fixes the positions before testing
the vectors. Use the first convention in what follows.

For use below, put $L'=W_0L_0+W_1L_1$.
The resulting substitution to \eqref{secondpaired}
times the product of $L'$ copies of $E'$ per site
has parameters $(k,0,s_2,X_2t^2,S_2)$ with
\begin{align*}
 S_2={}&W_0(n_R+L_0b'+3t)+W_1(n_R+b_x+L_1b'+3t),\\
 s_2={}&2X_2t^4+10^6\big[W_0(s_0^{\rm loc}+L_0b'+n_R+
                                     (k+1)t)\\
 &\hspace{28mm}+W_1(s_1^{\rm loc}+L_1b'+n_R+b_x)
                                    +(k+1)t^2\big],
\end{align*}
where $s_b^{\rm loc}$ denotes \eqref{secondgraph}.

The $3t$ bits cover an address and flags. First compute the $2k$
counts in each original component. For a class of $h$
marks replace triples of bits of equal weight by their
parity and carry. Each replacement removes one bit.
At most $h$ replacements leave two binary integers whose
sum is the count. Add them and compare with $\sigma_1$.
A threshold at least $h$ needs no comparison. The mark
classes are disjoint, so all counts, comparisons and their
disjunction require at most
\[
 10^3 W_0\big(n_R+(k+1)t\big)
\]
gates per site, including the sums over the $W_0$ positions
for each of the $2k$ marks. In detail, a full adder
uses two exclusive disjunctions, two conjunctions and one
disjunction. A comparison uses at most ten gates per bit by
retaining the equality and strict order of the preceding
digits. At width $2t+1$ the final additions and comparisons
at the positions, their disjunctions and the additions
forming the site totals therefore use at most
\[
 2kW_0\big(20(2t+1)+1\big)
\]
gates in addition to the at most $5W_0 n_R$ gates for
the initial compressions. This is within the displayed
bound. Retain the site totals for the global tests.
Each local total is at most $W_0 n_R\le M$, each global
total at most $M^2$. Thus $2t+1$ bits suffice. Thresholds
above $M^2$ may be replaced by $M^2$.

Compute the exclusive local partial sums of the $W_0$ exceptional flags in
their given order. Each count uses at most $2t+1$ bits
since $MW_0\le M^2$. Exchange only the local totals.
At stage $j$ each site reads the total of the opposite
half of its aligned block of length $2^{j+1}$ by toggling
bit $j$. Add this total to the running block total, and
also to the count of preceding sites' exceptions exactly
when bit $j$ is set. The latter count starts at zero.
After $t$ stages it counts all exceptions at earlier sites.

Adding this count to each local partial sum gives the global
position of every exceptional copy. Compare the global total
with each of the $W_1$ destination numbers to determine
occupancy. The same block summation computes each of the
$2k$ global mark counts. Ripple addition, comparison and
conditional selection each use at most $100(2t+1)$ gates.
The remaining local operations and the $t$ exchanges thus use at most
\[
 10^4\big((W_0+W_1)t+(k+1)t^2\big)
\]
gates per site, covered by $s_2$ using \eqref{excessplaces}.
The translations used in the exchanges are fixed coordinate
vectors. Supply the $t$ coordinates of the site as advice,
within $X_2t^2$. All $W_0+W_1$ positions at the site use these same bits. On $B$ cells the concatenation requires at most $BX_2t^2$ bits. The exceptional positions themselves are computed from the controls. The test of bit $j$ in the cumulative
computation and the destination number $W_1 g+d$ now
use the same coordinates, with $g$ read as an integer
and $0\le d<W_1$. The latter numbers can be formed
successively by adding one after a single multiplication
by the fixed $W_1$, in $O(t^2+W_1t)$ gates per site.
More explicitly, at most $t$ shifted additions and
$W_1$ increments of $2t+1$ bits suffice.
All reads of a count or control use the same output
bit. The circuit size counts the defining gate once,
independently of its number of uses.

To check the local factors even without the pair
predicate, denote by $D_b(\omega)$ the entire description
of the slots and codes, with the fixed overflow convention
of Section~\ref{packnet}. Let $G_b(\omega,d,h)$ be the
graph of this assignment and $J_b(d,x,u)$ the indicator
of the comparisons after sorting.

On an $n_R$-bit control field let $\omega$ denote its
first $f$ bits. At the original positions impose the
zero padding separately. At an occupied destination
read only these $f$ bits in $D_1(\omega)$, ignoring
the remaining bits in this local computation.
The exact pair predicate will impose their values.
In particular $D_0$ and $D_1$ compute their respective
specifications from the control, with all unused code
fields set to zero. The comparison $J_b$ tests every
one of the $L_b$ entire code strings, including those
unused fields.

For the occupancy bit $\eta$ the local sum is
\[
   \eta\sum_{d,h} G_b(\omega,d,h)J_b(d,x,u)
   +(1-\eta)1_{u=0}
   =\eta J_b(D_b(\omega),x,u)+(1-\eta)1_{u=0}.
\]
This is \eqref{historygraph} with the comparisons
as weight. In the inactive case pin $d,h$ and all
original private bits of the comparisons to zero,
switching off their factors as in the proof of
\eqref{diagcode}. The gates computing the switches
retain their defining equations. Even allowing a factor
$100$ for this operation and $L_b b'$ pins gives
less than the allowance in $s_2$. Thus the local value
belongs to $\{0,1\}$ on arbitrary destination data.
Agreement of the data at the two ends of a pair
is needed only in \eqref{routedbatch}.

After the private summations
the auxiliary factor in \eqref{presum} has norm at most
one for every assignment of its exposed bits.
\subsection{Replacing the second tensor by a table}
\sectionopening{In this subsection, we replace the second tensor by the table in \eqref{signlook} and estimate the error introduced by the substitution.}

Set $p'=i+k$. Since $i=i_0+jk_1$, $0\le j<B$ and
$k_1=k+1$, we have
\[
 p'+1=i_0+(j+1)k_1\le i_*<i_*+1+jk_2=i'.
\]
In particular the cut at $p'$ precedes the change
of height at $i_*$.

By \eqref{packnorm}, for some $D_1,m$
the tensor $E'$ uses indices below $p'$ and has
norm at $D_1$ at most $2^m$. Choose $d,u,W_3$ with
\begin{align}
       D_1m+m<2^d\le D,\qquad
       b'+(p'+1)(d+1)+3&\le u,\notag\\
                           2L'&\le W_3\,2^{2u}.
                                      \label{signspace}
\end{align}
Use at each index $j\le p'$ the table on $d+1$ bits
returning $z_j^{v-2^d}$ where $v$ is the unsigned
input.

Then the last product of $E'$ has a one-step
substitution to
\begin{equation}\label{signlook}
                    \mathcal U_{t,W_3,2^{2u},u}
\end{equation}
with $u-2$ key bits and two value bits. Its parameters
are $(1,L'u,10(L'u+1),0,L'u+1)$, provided the test
allowance $c'$ satisfies
\[
                c'+2(L'u+1)M+s\le H_{p'},\qquad
                               H_{p'-1}\le H_{p'} .
\]

Indeed each coefficient is an integer of absolute
value $\le2^m$, and each exponent satisfies
$|e_j|\le D_1m$. Writing the coefficients in signed
binary gives
\[
   E'(x)=\sum_{e,\nu}\epsilon(x,e,\nu)2^\nu
                     \prod_{j<p'}z_j^{e_j},
            \quad 0\le\nu\le m,\quad
            \epsilon\in\{0,1,-1\}.
\]
Replace $2^\nu$ by $z_{p'}^{-\nu}$. The exponents
including the last fit in $d+1$ bits after the common
offset, by \eqref{signspace}. More precisely the code for
$(e,\nu)$ is
\[
  (2^d+e_0,\ldots,2^d+e_{p'-1},2^d-\nu).
\]
Every nonzero coefficient satisfies
$\sum_{j<p'}|e_j|\le D_1m$ by integrality and the norm
bound. Thus every component of this code lies in
$[0,2^{d+1}-1]$, including the one for $\nu=0$.
Use the auxiliary codes and $x$ as a key, padding with zeros.

For $n=[z^e]E'(x)$ take $\epsilon(x,e,\nu)$ to be
$\operatorname{sgn}(n)$ times the $\nu$-th binary digit
of $|n|$, starting at digit zero. Store
\[
 (a,b)=(1_{\epsilon\ne0},1_{\epsilon=-1}),\qquad
 a(-1)^b=\epsilon.
\]
Assign invalid keys the value $(0,0)$. Insert the full table
of this function into each of the $W_3$ lists. It has
$2^{u-2}$ records, leaving at least half of each list
for queries. Place each query once, padding by copies
of a table entry. The consistency predicate
forces the unique correct two bits. All table
entries are constants in the argument map $R$ of
\eqref{presum}. This accounts for their size through
the size of \eqref{signlook}.

Use one local factor $a(-1)^b$ per query and multiply the
$p'+1$ table outputs. One bit pinned to zero suffices for constants. To supply one,
negate this bit in the unary argument map, or compose the
ternary factor with negation in that argument. The number of summed bits
is at most $L'u+1$ per site and the log norm before
summation at most $L'uM$. Substituting $z_{p'}=1/2$
gives the original polynomial identically in all
earlier variables. Hence \eqref{prefixtruncate} proves
the comparison after testing.

\proofstep{The last partial sum of a table query}
We first retain the exact consistency predicate.

Number the queries
of all sites by $\lambda\in\mathcal Q$, $|\mathcal Q|=ML'$,
with repetitions retained. Fix the arguments $x_\lambda$
before summing over the digits. For a choice of exponent
strings let $q_\lambda$ be the corresponding key and
$r_\lambda$ its list, including the site in the list
number. Let $a_r(q)$ be the two binary digits of the value at the
fixed occurrence of key $q$ in list $r$.

Write $G$
for the indicator of agreement at equal keys in each
list. For any weight $P$ on the auxiliary values,
\begin{equation}\label{dictionaryforced}
      \sum_{\mathbf b} G(\mathbf b)\,P(\mathbf b)
           = P\big((a_{r_\lambda}(q_\lambda))_{\lambda\in\mathcal Q}\big).
\end{equation}
Indeed compare each query with the table entry
in its own list. The assignment so obtained also
passes every comparison of two queries and every
comparison with padding. Repeated queries introduce
no factor. An invalid auxiliary exponent string has
zero coefficient at the prescribed value.

Let $\widehat E$ be the resulting product summed
over all the exponent assignments after \eqref{dictionaryforced}.

\additionalresult
\begin{lemma}[Exact last cut for table evaluations]\label{lastdictionarycut}
Suppose $H_{p'-1}\le H_{p'}$ and retain the exact
consistency predicate in \eqref{dictionaryforced}. For every
$L\in\mathcal R_{[0,p')}$ we have
\begin{equation}\label{dictionaryprefix}
 T_{p'}\left(L\prod_\lambda E'(x_\lambda)\right)
       \equiv_0 T_{p'+1}(L\widehat E).
\end{equation}

\end{lemma}
\begin{proof}
By \eqref{dictionaryforced}, each surviving monomial
has last factor $z_{p'}^{-v}$ with
$v=\sum_\lambda\nu_\lambda\ge0$, and
\[
 \widehat E\big|_{z_{p'}=1/2}=\prod_\lambda E'(x_\lambda).
\]
Thus \eqref{prescan} allows $L\widehat E$ on the left. Take a term of this product with
coefficient $c_0\in\Z$ passing the first $p'$ cuts.
If the preceding exponent total is $a$, the new
one satisfies
\[
  a-v\le a\le H_{p'-1}\le H_{p'},\qquad
  a-v\le0\ \Longrightarrow\ c_0 2^{v-a}\in\Z .
\]
These are all the possibilities for the new cut.
This proves \eqref{dictionaryprefix}.
\end{proof}\endgroup
In particular
the congruence holds after summing over earlier
arguments with their own integer Laurent weights,
with no factor for the number of assignments. The
bound on $c'$ above is sufficient even for the
general truncation estimate. The size and norm
bounds on the unsummed factors are still needed
for the comparison with faces.

\proofstep{The same intermediate polynomial in the two comparisons}
Fix a cell $j$, set $i=i_0+jk_1$, $p'=i+k$ and
$k_1=k+1$. For arbitrary record data $z$ let $\xi$
be the assignments for all the slot words. Denote by
$D_z(\xi)$ the pins on inactive slots and by
$P_z(\xi)$ the original pair predicate. Write
$x=x(z,\xi)$ for the inputs to the $MW_0$ products
$f$ on the smaller group. Put $r=(\kappa,(u_p)_p)$
with $\kappa$ for the fields denoted by $c$ in
\eqref{routedbatch}. Put
\[
 C_x(r)=\chi_x(\kappa)\prod_p A_p(\kappa,x,u_p),\qquad
 Q_x(r)=P_x(\kappa),\qquad E_r=\prod_p E_p(u_p).
\]

Here $Q_x$ is the exceptional pair predicate.
Let $\theta$ comprise all auxiliary exponent and
binary digits of the value and the extra pinned bits in the last
substitution. Write $G_r(\theta)$ for its signed
monomial with the pins, $U_r(\theta)$ for
\eqref{signlook}. In particular $G_r$ does not
test the table. With $\eta=(\xi,r,\theta)$ put
\begin{equation}\label{middlecell}
 \begin{aligned}
 A(z,\eta)&=D_z(\xi)C_x(r)G_r(\theta),\\
 F_j(z)&=\sum_\eta A(z,\eta)
                 P_z(\xi)Q_x(r)U_r(\theta).
 \end{aligned}
\end{equation}
This defines $F_j$ before any test or choice of faces.

For a test $L$ at $i$ of summed norm at most $2^c$,
collect the coefficients
\[
 L'_x=\sum_{z,\xi:\,x(z,\xi)=x}
            L_zD_z(\xi)P_z(\xi),\qquad
 \sum_x\|L'_x\|_D\le 2^{c+MJd_1W}.
\]
The same slot assignments give the identity
$\sum_z L_zF(z)=\sum_x L'_x\prod_\alpha f(x_\alpha)$.
Use \eqref{batchtest} once with weights $L'_x$ and
then \eqref{routedbatch}. We obtain
\begin{equation}\label{middletransfer}
 \begin{aligned}
 T_i\Big(\sum_z L_zF(z)\Big)
 &\equiv_{2k/2^s}
 T_{p'}\Big(\sum_{x,r}L'_x C_x(r)Q_x(r) E_r\Big)\\
 &\equiv_0 T_{p'+1}\Big(\sum_z L_z F_j(z)\Big).
 \end{aligned}
\end{equation}
Indeed the coefficient of $E_r$ in each summand
uses only indices below $p'$. Apply
Lemma~\ref{lastdictionarycut} with that coefficient and
expand $L'_x$. This proves the first comparison
of \eqref{cellpair} entry by entry, with zero
correction and the same $F_j$ throughout.

For the second comparison we need the size of $A$
\emph{before} imposing any of the three predicates.
Even on an incorrect choice of digits each exponent table
has norm at most $2$ since $2^d\le D$. Hence
\[
 \#\{\theta\}\le 2^{M(L'u+1)},\qquad
 \|G_r(\theta)\|_D\le 2^{ML'u}.
\]
Use \eqref{unpairedcost} for each $x(z,\xi)$
without $Q_x$. Summing over all slots gives
\begin{equation}\label{middlemass}
 \sup_z\sum_\eta\|A(z,\eta)\|_D\le 2^{Mm_0},
 \qquad m_0=Jd_1W+S_2+2L'u+1 .
\end{equation}
The nonconstant monomials of $A$ use indices at
most $p'$, and $p'+1\le i_*$. All three argument
lists are local unary functions of $(z,\eta)$,
since the addresses and flags computed by graphs
are among the exposed bits tested by $A$.

Keep in $\eta$ every output used in any of the three
argument lists. For fixed $(z,\eta)$ write $H$ for
the remaining private variables of the coefficient
graphs and $a(z,\eta,H)$ for the corresponding
integrand. For any values $R_1,R_2,R_3$ on these lists
we have
\[
 \sum_H a(z,\eta,H)\prod_{\nu=1}^3R_\nu
   = A(z,\eta)\prod_{\nu=1}^3R_\nu .
\]
Indeed none of the lists reads $H$. Take absolute values after the private summation.
The bound \eqref{middlemass} concerns $A$ alone and
requires none of the three predicates. For fixed
complementary faces the coefficient $C_\nu$ of the
$\nu$-th comparison therefore satisfies
\[
 \sum_\eta\|C_\nu(z,u,v,\eta)\|_D
 \le 2^{M\sum_{\mu<\nu}b_\mu}
       \sum_\eta\|A(z,\eta)\|_D
 \le 2^{M(m_0+\sum_{\mu<\nu}b_\mu)} .
\]
Thus each preceding circuit enters with its own
entry norm bound, even on assignments that would fail
the original predicates.

Thus for the later comparison at $i_*+1+jk_2$
use \eqref{facechange} on $P,Q,U$ in that order.
The circuit at its end sums the same $A(z,\eta)$
times the three circuit values on their respective
arguments and the diagonal of the unused face.
The calculation following \eqref{facechange}
applies with \eqref{middlemass} at every step.
In particular the coefficient has been bounded
on all assignments, although in \eqref{middletransfer}
only the forced replies survive.

\proofstep{A single rank allowance before the choice of the code}
We record a weakening of the tests sufficient for
the contradiction. Take any integer $\gamma\le\gamma_0$
with $G_\delta\le 2^\gamma$ for all codes and advice,
for example $\gamma=\gamma_0-MAW$ by \eqref{fixedadvicecount}.
Put $\mathcal M=2^{\gamma+n}$.
In the two cell comparisons, including the individual
replacements of $P,Q,U$, it suffices to test on
$S\times S$ and to use
\begin{equation}\label{singlecutbudget}
 q|T'|\le\mathcal M,\qquad
 2^\Delta\operatorname{rank}D'\le k'\rho_r\mathcal M ,
\end{equation}
where $q$ bounds both factor ranks of the test,
$T'$ is the current face, $k'$ is the length of
the replacement and $D'$ is its correction.

The
entry and error bounds in \eqref{corrtest} are unchanged.
We can also dispense with the separate norm estimate
for $F_j$ provided
\[
 M\big(m_0+\textstyle\sum_\nu b_\nu\big)\le m_3\le m_1
\]
in the notation following \eqref{facechange}.

We retain the remaining inequalities of
Proposition~\ref{diagonalcontradiction}, in particular
$h/D\le m_3$, $MJ(d_1W+e)\le m_1$ and
$(B+3)(g+m_3)+s\le h$.

Indeed use \eqref{middlecell} on the full space of assignments,
writing $v$ for the tuple denoted there by $r$.
In taking absolute values first sum over $\theta$ for
fixed $v$, then over $v$ for fixed $\xi$. Thus
\[
 \begin{aligned}
 \sum_\eta\|A(z,\eta)\|_D
 &\le\sum_\xi\|D_z(\xi)\|_D
    \sum_v\|C_{x(z,\xi)}(v)\|_D\sum_\theta\|G_v(\theta)\|_D\\
 &\le 2^{MJd_1W}\,2^{MS_2}\,2^{M(2L'u+1)} .
 \end{aligned}
\]
No bound on the number of possible values of $v$
alone is required here. In particular
$\|F_j(z)\|_D\le 2^{Mm_0}$ and the last table has
entry norms at most $2^{M(m_0+\sum_\nu b_\nu)}$.
The middle table is exactly $F_j I_T$ in both passes,
including equality on the unused coordinates.
For the constructed first comparison use \eqref{middletransfer}
with the sum over the equal faces in its test.
In particular its correction vanishes without using
a rank estimate on a singleton.

At the full face $T$ the product of the two size
parameters in \eqref{singlecutbudget} is at most
$G_\delta|O||T|=G_\delta|S|\le\mathcal M$
by \eqref{recordtest}. In passing to any factor
$T_\nu$ it is at most $q|U_\nu||T_\nu|=q|T|$.
Successive transfers to factors therefore preserve
the same upper bound. The two cuts here concern the
same test. A separate choice of correction for each
matrix entry would not suffice.

For the first comparison put
$L^0(x,y,z)=\sum_{a\in T} L(x,y,z,a,a)$.
Its sum of norms is at most the corresponding sum for
$L$. In each factorization fix $a$ on both sides
and sum over $(r,a)$, where $r$ is the old factor
index. Both ranks are at most $q|T|$. Thus the
singleton test satisfies \eqref{singlecutbudget} as
well. The same zero correction works in every entry
by \eqref{middletransfer}.

Take $m_*=m_1$ for the first
and $m_*=m_3$ for the second.
Even for the whole product, the sum of norms at a
fixed entry is at most
\[
 2^\gamma 2^{m_3}(|S|2^{m_*})^B
                 \le 2^{(B+2)(g+m_*)}.
\]
This includes the boundary monomial since
$h/D\le m_3$. At $i_*$ the second bound permits
\eqref{prefixtruncate} with $H_{i_*}=h$. Keeping
the correction allowance even for the first pass
and allowing one step for this truncation gives,
with $l=k_0+Bk_1+1+Bk_2\le r$, total bounds
\begin{equation}\label{singlepasscost}
 \frac{2l}{2^s},\qquad l2^{h+1},\qquad
                  l\rho_r\mathcal M\,2^{-\Delta}
\end{equation}
for the error, absolute correction entries and rank.

Since $l\le 2^r$, the middle bound is at most
$2^{h+1+r}$. The last is at most
$2r(2Dh+1)^r2^\gamma |S|2^{-\Delta}$.
These are sufficient in \eqref{termineq} with the
original $R$. All local tests have the same bound
$\mathcal M$ before the advice selects the actual
set $\Gamma_\delta$.

\section{A rank bound for paired records}\label{rankrecords}
\sectionopening{In this section, we bound the rank required to compare the
paired records at one site of the network in Section~\ref{twonets}.
We retain the dependence on the address length and the number
of records for the choice of parameters in Section~\ref{balance}.}

We work at one site with a list of $N$ records.
Each key occurring among the active records must occur
exactly twice among them, once on either side, with equal
vectors. The keys and vectors of inactive records are immaterial.
All padding added to the input is fixed, including its vectors.
There are $\tau$ address bits,
$N\le2^k$, $2k\le\tau$. Take $w\ge C_x(\tau+1)$,
divisible by $n$ and $\ge48n$. Use Section~\ref{wordcycle}
at widths $0,\ldots,x+1$ and two successive indices.
Throughout this section $C_x$ may be increased by
a constant depending only on $x$.

The size of each
word operation is $s_*=K w\Lambda(w)$.
Ranks are factor ranks over $\mathcal R$. We measure
them by bounds $2^b$, calling $b$ a rank exponent.
Two elementary rules used below are multiplication
of rank bounds for products, and contraction over
summed variables lying on one side of a partition.
Both follow by expanding outer products and performing
each sum on its own side. In particular a cut through
$r$ shared words contributes at most $rw$ in the exponent.

\subsection{Two factorizations of the word square}
\sectionopening{Here we use the full range of lengths in
\eqref{wordgsum}, before the coarser division in
\eqref{squarecuts}.}

\proofstep{The first factorization}
For every input record attach two face strings
$t_0,t_1$ of $x$ words each, initially constrained
to agree. In a pair let $y_0,y_1$ be the vectors.
Use the crossing on the four arguments
\[
             (y_0,t_0,y_1,t_1)
\]
where both face strings belong to the record carrying
$y_0$. Leave the other record's face equality in
place, and keep both the face equality and the free
vector at an inactive record.

In the principal
choice put vertices $0,1,3$ at the first record,
vertex $2$ at the second. In addition to $\theta$
we must match two lists $\sigma_0,\sigma_1$ of
respective lengths
\[
                 r_0=x+1-c,\qquad r_1=c .
\]
These are the edges $12,32$. Fix the type and $c$,
and for the moment leave the $\sigma$ copies
independent at the two records. After contracting
$\theta$, the rank exponent separating $t_h$ and
the first copy of $\sigma_h$ from everything else
is at most
\begin{equation}\label{firstcut}
                       (x-r_h+2)w .
\end{equation}
Indeed isolate vertex $1$ or $3$, cutting $\theta$
and respectively $c$ or $x+1-c$ words. For an error
send $y_1$ to the first record by $x$ shared words
and evaluate the error there. Both $r_h$ are zero
and cutting the face alone suffices.

The choices and lengths are recorded by a bounded
number of flags, sent across the original pair in
one word, with a separate word for $\theta$ or
each of the $x$ error words when used. Specify
activity by the flags, with zeros in unused words.
The original pairing of keys is itself checked by
the flag record.

Invalid pairings thus give zero.
Use separate codes for the different lists, padding
addresses by $O_x(1)$ bits. Summing one set of
independent data at each endpoint and imposing these
new pair tests is exactly the sum over shared data
in the triple. The equalities still required for
$\sigma_h$ are handled at the next index, separately
for every $(h,r)$ with $0\le r\le x+1$.

\proofstep{The second factorization}
A swap of two $r$-word strings has inputs $a,b$
and outputs $a',b'$ with $a=b'$, $b=a'$.
Apply the crossing to $(a,a',b',b)$. Group by
positions, i.e., $01$ and $32$. In the principal
case use $m=1+2(r+1-c)$ shared words. The rank
exponent between inputs and outputs, after summing
these words with $c$ fixed, is at most
$(1+2c)w=(2r+4-m)w$ by the other cut. Encode $c$
by the activity pattern itself, for instance by
using the first $m$ positions of a fixed list.

For an error send all arguments of the second
position to the first and mark one additional word
for the kind of error. Use just $2r+1$ words in
this case, including the marker. More precisely, number
the available positions from $1$ to $2r+3$. The active
sets for a principal choice and the two errors are
respectively
\[
 \{1,\ldots,2r+3-2c\},\qquad
 \{1,\ldots,2r\}\cup\{2r+2\},\qquad
 \{1,\ldots,2r\}\cup\{2r+3\}.
\]

The latter two omit $2r+1$ and carry a fixed zero
in their last active word. This distinguishes the
three cases even for $r=0$, and separates both errors
from $c=1$ when their cardinalities agree.
The trivial rank
bound $2rw$ suffices. Thus with $\epsilon$ the
error indicator the exponent in every case is
\begin{equation}\label{swaprank}
              \le(2r+4-m+(2x+4)\epsilon)w .
\end{equation}
A fixed position requires no shared word and contributes
$rw$. All unused variables are pinned. This proves
the swap estimate with the
outer width parameter $x+1$.

\subsection{Two layers of swaps}
\sectionopening{In this subsection, we transfer the paired words by two layers of swaps and apply \eqref{swaprank} to the resulting factors.}

Fix a valid pairing for a list of $r$-word strings,
with $A$ active records. We detail the transfer
since finding the partners
by sorting the full data would increase the size by a factor
depending on $\log N$ per binary coordinate.

Form compound positions each with a source and a
target record, without requiring their keys to agree.
Use the permutation matching argument of
Section~\ref{psiproof} with one color and $q_*=2(x+2)(x+4)$
to group opposite sides. At most $N/q_*$ of each
side remain. Put unmatched records in separate positions
with dummy partners whose data are zero. Pair dummy
sources to dummy targets by their respective ordinal
numbers using a separate key.

Thus there are
\[
                        P\le A/2+N/q_*
\]
positions, each with an incoming and outgoing key.
They specify a permutation $\pi$ by key matching.
Use positions from the original list, locating a
matched pair at its target, and each unmatched record
at itself. This uses $O_x(Nw)$ gates including cumulative
counts for the unmatched records, since only a fixed
number of permutations move any data. For the counts
one may carry a running $k+1$ bit counter along the list.

On each cycle of $\pi$ number the positions
$0,\ldots,L-1$ starting at the smallest original
position. Then
\[
                  j\mapsto -j,\qquad j\mapsto 1-j
                      \pmod L
\]
are involutions whose composition gives the cycle.
Their descriptions can be enforced uniquely by a
bounded number of additional pair records per position.
Send along the permutation edges a
certificate containing the minimum, cycle length,
and position number, encoded in $O(k+1)$ bits.
Require constant minimum and length, numbers below
the length advancing by one modulo that length, the
minimum no larger than the current index and equality
precisely at number zero.

In detail, let $g_0,\ldots,
g_{L-1}$ be the actual cycle starting at its least
index. Set $g_L=g_0$. Write $m,d$ for the common
claimed minimum and length, and $n_i$ for the number
at $g_i$. The edge test reads
\[
 0\le n_i<d,\qquad n_{i+1}=
 \begin{cases}
  0 & n_i+1=d,\\
  n_i+1 & n_i+1<d,
 \end{cases}
 \qquad n_L=n_0.
\]
It is a single pair test on each directed edge.
The source sends $(m,d,n_{i+1})$ computed by this
rule, and the target supplies its own triple. Use $k$
bits each for $m,n_i$ and $k+1$ for $d$, so even
$L=2^k$ fits. Pin the rest of the word to zero.

If there were no zero, $n_L=n_0+L$. At a zero $j$
we have $m=g_j\ge g_0\ge m$. Hence $j=0$ among
$0,\ldots,L-1$. Induction gives $n_i=i$ for $i<L$,
and the last edge forces $d=L$. These codes also
satisfy all the tests, including when $L=1$.

For either involution the two endpoints
know the common key consisting of the minimum and
the smaller of the two numbers, with side determined
by their order. This requires $2k$ bits using the
original position indices from zero. The constant
number of extra key types separates the layers and
word indices. Indeed for an involution $\iota$ the
fibre of $i\mapsto\min(i,\iota(i))$ at an attained
value $a$ is exactly $\{a,\iota(a)\}$. Different
cycles have distinct minima. Fixed points are checked locally.
This gives the required cycle certificate.

Sum over the intermediate $r$-word values. With the
exact swap equalities this implements the permutation
with unique intermediate values. Only the input at a dummy source and the output at a dummy
target are prescribed to be zero.  For a compound position
$z$ the intermediate value is summed over the entire space
$D_{rw}$, even if one of its boundary values is prescribed.
Thus the two layer matrices are multiplied before restricting
to the prescribed source and target coordinates. Replace the swaps
of both layers simultaneously by their triples. For
a fixed activity pattern let $A'$ be the number of
active new records, $F$ the number of error swaps.
The exponent for the rank across sources and targets
is at most the smaller of the two layer bounds, since
the two matrices are multiplied.

By their average
and \eqref{swaprank} it is at most
\begin{equation}\label{swaptransfer}
 \left[A(r/2+2)+\frac{N}{2(x+2)}
                     -A'/4+(x+2)F\right]w .
\end{equation}
Indeed let $m_i,F_i$ count shared words and error
swaps in layer $i=0,1$. For its rank exponent $b_iw$,
\[
 b_i+m_i\le P(r+2)+(2x+4)F_i,\qquad
 A'=2(m_0+m_1+P).
\]
Here the last $P$ counts certificate pairs. Hence
\[
 \min_i b_i\le P(r+5/2)-A'/4+(x+2)F.
\]

For $U$ unmatched records of each side we have
$2P=A+2U$ and $2(x+2)(x+4)U\le N$. Thus
\[
 (2r+5)(x+2)P\le(r+4)(x+2)A+N
\]
since $r\le x+1$. Division by $2(x+2)$ gives
\eqref{swaptransfer}. Dummy values give
restrictions of the matrices and do not increase rank.
Only the $m$ shared words of a swap, including
any error marker, are sent by pair tests. All
other local choices, including the intermediate
values, are summed inside the circuit.

The certificate
and the active patterns specify each swap type
uniquely on nonzero terms. In particular the rank
argument has no multiplicative factor for choosing
permutation descriptions.
\subsection{Rank bounds for the two corrections}
\label{recorddrop}
\sectionopening{In this subsection, we compare the rank bounds of the two corrections at the precision specified in \eqref{recordprecision}.}

Use $W$ lists per site and write $P=MWN$.
The face variables have $xwP$ bits on each side.
We can pad shorter lists by inactive records, adding
the corresponding face equalities. Use the same
cutoff
\[
                   \sigma=\lfloor P/(8(x+2))\rfloor
\]
for each kind of error in each of the two applications
of \eqref{prefixthree}.

For the moment fix all keys,
side bits, activity flags and choices of the first
factorization, and fix the activity pattern of the
new lists. On nonzero terms the number of errors
in the swap layer is then determined, since a separate
marker position is used for either error kind.

The original flags and keys determine the pairing
and the cycle descriptions. All these fixed data,
including the new activity patterns, use at most
$C_x P(\tau+1)$ bits. They do not include the
face strings, vectors, intermediate words or shared
words of the triples.

For one list write $N_h(r)$ for the number of active
endpoints in the transmission of $\sigma_h$ of
length $r$ and $A'_h(r), F_h(r)$ for the corresponding
new activity and error count. At most one length
per $h$ occurs at each endpoint. To isolate face
$h$, first group with it the first copies of all
$\sigma_h$. For each matched pair apply
\eqref{firstcut} to one face and use the diagonal
for the face on the other record. Over the list
the resulting exponent is bounded by
\[
                   Nxw+Nw-\tfrac12 w\sum_r rN_h(r).
\]

Here each length occurs twice per pair. The lists
for the opposite face are entirely on the other
side. For face $h$ apply \eqref{swaptransfer} and
contract the $\sigma_h$ variables on their assigned
sides. The length terms cancel and the exponent
is at most
\[
         Nxw+\tfrac72 Nw-\tfrac14 w\sum_r A'_h(r)
                                  +(x+2)w\sum_r F_h(r).
\]
We may take the exponents before averaging to be
integers. In \eqref{swaptransfer} choose the smaller
of the two actual layer counts, then use their
average only to bound this integer. In particular
no ceiling is needed for any of the $x+2$ lengths.

The first flag and shared-word tests use at most
$2N+2(x+2)F_1$ active records, where $F_1$ counts
first-stage errors on the list. Indeed away from
errors there is one flag and at most one $\theta$
record per endpoint. Therefore, if $A'$ is the
total new activity across all lists, and $b_0,b_1$
are the two rank exponents for the product at fixed
data, then
\begin{equation}\label{totalactive}
 b_0+b_1\le 2Pxw+9Pw-A'w/4+
                2(x+2)w(F_{\rm first}+F_{\rm second}).
\end{equation}

Here is the count with the terms from the two
substitutions kept separate. Write $A'=A_1+A_2$,
where $A_1$ counts the first flags and shared words.
Summing the two face bounds over all lists gives
\[
 4(b_0+b_1)+w A_2
 \le 8Pxw+28Pw+4(x+2)wF_{\rm second}.
\]
Since $A_1\le2P+2(x+2)F_{\rm first}$, we obtain
\begin{equation}\label{integercuts}
 \begin{aligned}
 4(b_0+b_1)+w A'
 &\le 8Pxw+30Pw
       +2(x+2)w(F_{\rm first}+2F_{\rm second})\\
 &\le 8Pxw+32Pw .
 \end{aligned}
\end{equation}
The first line implies \eqref{totalactive}. For the
second use $F_{\rm first}+F_{\rm second}\le4\sigma$
and $8(x+2)\sigma\le P$.

To make
the order of the rank operations explicit, fix the
discrete data above and one cut $h$. Denote its face
by $a$, all other external arguments by $b$, and the
two copies of the transmitted strings for this cut by
$\xi,\eta$. After summing the opposite transmission on
the $b$ side, the contribution has the form
\[
 \sum_{\xi,\eta}
 \left(\sum_{\alpha=1}^{R} U_\alpha(a,\xi)
                         V_\alpha(b,\eta)\right)
 \left(\sum_{\beta=1}^{S} Y_\beta(\xi) Z_\beta(\eta)\right).
\]

Here $R$ is bounded by the product of the first cut
bounds including the untouched diagonals, and $S$ by
the product of the two-layer bounds for this cut.
The second parenthesis is the transmission matrix
after summing its intermediate words. It is independent
of $a,b$ because the pairing, activity and swap types
are fixed. In particular the two error cutoffs impose
no further constraint on $\xi,\eta$. Vector and key
conditions on the original inputs belong to $V_\alpha$.

The displayed sum equals
\[
 \sum_{\alpha,\beta}
  \Big(\sum_\xi U_\alpha(a,\xi)Y_\beta(\xi)\Big)
  \Big(\sum_\eta V_\alpha(b,\eta)Z_\beta(\eta)\Big).
\]
This gives rank at most $RS$ over $\mathcal R$ without
an extra factor for the number of transmitted strings.
Invalid discrete data contribute zero.

If $A'>64P$, \eqref{integercuts} gives
$\min(b_0,b_1)\le Pxw-4Pw$.
If the right side is negative there is no nonzero
contribution of this pattern. Otherwise use the
weaker bound $Pxw-3Pw$ and assign the summand
to the cut giving the smaller rank bound. Summing
over the fixed data loses at most $C_x P(\tau+1)$
in the exponent.

Taking $w\ge C_x(\tau+1)$ with
the constant sufficiently large and $\Delta\le Pw$
gives a sum of two matrices each of the required
factor rank $\le 2^{Pxw-\Delta}$. In fact we may
delete any collection of patterns of activity $>64P$,
since membership can be decided from the fixed data.
This freedom is useful in packing the surviving lists.

To see the uniformity in the external arguments, write
$d$ for the discrete data and $z$ for the original
input. Put $\chi_d(z)=1$ if the keys, sides and activity
of $z$ match $d$, and $0$ otherwise. Break ties between
the two exponent bounds in favour of face $0$.
For either $h$ let $\mathcal D_h$ consist of the discarded
patterns assigned to that face, using only $d$ in both
decisions. With $a$ the isolated face and $a'$ the other,
the corresponding correction has the single factorization
\[
 \sum_{d\in\mathcal D_h}\sum_{\nu=1}^{R_dS_d}
        L_{d,\nu}(a)\,\bigl(\chi_d(z)B_{d,\nu}(z,a')\bigr),
 \qquad
 \sum_{d\in\mathcal D_h}R_dS_d
       \le 2^{C_xP(\tau+1)+Pxw-3Pw}.
\]

Here $\nu$ indexes the two factors' indices $(\alpha,\beta)$
in the preceding contraction. Use $C_xP(\tau+1)\le 2Pw$
for the count of bits. Thus even when different $z$ select
different pairings, no enumeration of vectors enters the
rank. The restriction on the deletion rule matters. On
two equal face sets an arbitrary entrywise restriction
of the all-ones matrix can give the identity matrix.

\proofstep{Order of the two substitutions}
We verify that the second test is legitimate even though the
permutation on which it acts is chosen in the first sum.
Keep one flag record with the \emph{original} key, side and
activity at every input position. The flag vector specifies
the first choice, including $c$ in a principal term. Require
a legal choice locally, the same choice at both endpoints by
this record, and one prescribed null code when inactive.

For an inactive record the original vector is still arbitrary.
The two new face strings there must agree. Pad every shorter
key injectively and use disjoint initial segments for the different
uses. In particular a dummy key uses its own initial bit string and its
ordinal. No other record can complete a missing flag pair.

Fix the original arguments. A valid flag assignment determines
the lists for every $(h,r)$, including the two sides, before
inspecting a single transmitted word. Group these positions
by the fixed matching procedure. The certificate records on
the resulting permutation edges are active at both ends of
\emph{every} edge, also at a loop. They impose the advancement
test of the preceding subsection even when a swap factor
vanishes or an error factor is used. Consequently there is
one certificate on each valid permutation.

It determines the
fixed points and the oriented pairs in each layer. At a
nonfixed pair require one of the displayed nonempty activity
sets locally at either end. Since the key of a word includes
its index in $\{1,\ldots,2r+3\}$, distinct sets leave an unmatched key.

Thus
the two choices agree, even when they have the same size.
Prescribe zero only at a dummy source or a dummy target
and on unused auxiliary fields.  At a fixed point of a
layer impose equality of the words entering and leaving
that layer.  In the product of the two layers, at every
compound position sum the intermediate word over all
of $D_{rw}$, even when one or both outer words are
prescribed.  No condition is imposed on the vector
of an inactive original record.
All these checks use flags or the pair predicate on new
records. None tests the truth of a swap that is to be replaced.

For the first comparison let $d(z)$ denote validity of the
active keys and sides alone.  On $d(z)=1$ let $J(z)$ consist
of the pairs oriented from side zero to side one, and let
$D(z,a,b)$ be the product of the face diagonals at the
inactive and side-one records.  For one entry of an incoming
test $L$ the initial sum is
\[
 \sum_{\substack{z,a,b\\d(z)=1}}
 L(z,a,b)D(z,a,b)
 \prod_{(p,q)\in J(z)}
 X_{xw}(y_p,a_p,y_q,b_p).
\]
Here $a_p,b_p$ are the face strings at $p$.  The sum of norms
of the coefficients is at most the incoming test bound.
Apply \eqref{prefixthree} once to this sum at $i$, padding
missing factors by $(1,0,0)$.  In the resulting polynomial
expand each principal term by \eqref{wordgsum} and then
separate the two copies of each transmitted string.
The exact transmissions are now supplied by the two layers.
In this calculation $d(z)$ is a restriction of a finite sum.
In the circuit it is enforced by the mandatory flag pairs.

In detail, let $\lambda$ range over the old arguments in
one test entry, the first choices and their internal variables,
the two copies of each transmitted string, and the intermediate
values of the two layers.

Incorporate the original test into
$L_\lambda$ along with the first local factors, all first
cutoffs and all exact checks just described that precede the
swap choices. Insert the uniquely determined certificates,
or give weight zero on invalid data. With $J_\lambda$ the
set of nonfixed swaps in both layers, the two expressions
at the second substitution are
\[
 \sum_\lambda L_\lambda\prod_{j\in J_\lambda} I_{\lambda j},
 \qquad
 \sum_\lambda L_\lambda
 \sum_{\substack{\gamma:J_\lambda\to\{G,E,Z\}\\
       |\gamma^{-1}(E)|,\,|\gamma^{-1}(Z)|\le\sigma}}
     \prod_{j\in J_\lambda} P_{\lambda j}^{\gamma(j)} .
\]

Here $I$ is the exact swap and $P^G,P^E,P^Z$ are its
three polynomials. Summing the intermediate words in
the first expression recovers the exact transmissions.
In the second, summing the matched active words gives
the indicated factors, with one choice of padding per
summand.

This is precisely \eqref{prefixthree}, padding
$J_\lambda$ to a common size by $(1,0,0)$. The coefficients
use only earlier indices. The cutoff is across all swaps,
including both layers and all lists. Only after this
comparison do we restrict or discard activity patterns
for the rank estimate.

Here are the test and circuit sizes for this
calculation. Put $v=WNw$ and assume $C_x WN\le M$.
There are $\le C_x P$ predicates in either application,
and at most
\[
 \left(x+2+2\sum_{r=0}^{x+1}(2+2(2r+3))\right)N
       =(x+2)(4x+21)N\le100(x+2)^2N
\]
new record positions per list. For each $(h,r)$ we need one pair of certificate
records per compound position and, for each of two
layers, at most $2r+3$ word positions per endpoint,
besides the first flags and shared words. Distinguish
all these types by $O_x(1)$ key bits.

All activity,
error and side flags, marker and word variables can
be supplied by $O_x(Nw)$ auxiliary bits per list.
Zero padding, matching by the fixed permutations,
comparisons and checking the cycle certificates require
$O_x(Nw)$ gates, and the local triple factors require
$O_x(Ns_*)$. Local sums and products may therefore
be written as \eqref{presum} with the new pair test
as $g$.

For a local choice with indicator $\delta$ give its summation
bits a private set of positions, requiring each to be zero
when $\delta=0$.  For an ordinary signed factor $f$ compute
$[f\ne0]$ and $[f=-1]$ by fixed Boolean circuits on its
three arguments.  Require
\[
 (1-\delta)\lor [f\ne0]=1
 \qquad\text{and insert the sign}\qquad
 (-1)^{\delta [f=-1]} .
\]
For a table with selection bit $\lambda$ use the bit
$\delta\lambda$.  All newly computed Boolean bits are
imposed by their graphs even when $\delta=0$.  Thus a
disabled term contributes exactly $1$ after summation,
and an enabled term contributes the original polynomial.
This takes bounded additional size per factor and private
bit.  Expose every computed argument of a new record by
its graph, so that the input map in \eqref{presum} reads
only individual local bits or constants.

Write $y$ for the exposed records, $a,b$ for the
two faces and $H_0(z,a,b,\omega)$ for the coefficient
after summing the private variables of the local factors.
Here $\omega$ includes $y$ and every variable used to
compute it. We claim
\[
 \sup_{z,a,b}\sum_\omega\|H_0(z,a,b,\omega)\|_D
       \le 2^{O_x(P(w+s_*+m+2))}.
\]
To see this, expand the local sums before applying the
triangle inequality. Write $\eta$ for the remaining private
bits, disjoint from $\omega$, and $A_{\omega,\eta}$ for
the resulting summand at fixed $z,a,b$. Then
\[
 \sum_\omega\Big\|\sum_\eta A_{\omega,\eta}\Big\|_D
 \le\sum_{\omega,\eta}\|A_{\omega,\eta}\|_D .
\]
There are $MW$ lists. The exposed strings, flags and
intermediate words require $O_x(MWNw)$ bits, and the
local circuits require $O_x(MWN(w+s_*))$ bits and factors,
including private arguments and graph variables. A Boolean
check or sign has norm at most one. Each elementary table
factor has norm at most two at the prescribed radius, and
the $O_x(P)$ error factors contribute at most
$O_x(P(m+2))$ to the logarithm of the bound. Thus both
the logarithm of the number of assignments and the
logarithm of the maximum of $1$ and the summand norms
are $O_x(P(w+s_*+m+2))$. This also bounds the first
layer with the two copies of the transmitted strings and
the intermediate values before the swaps. Global count
tests are Boolean restrictions, with uniquely determined
auxiliary bits. We may enlarge $C_x$ to include the
term $u(m+2)$ in the first hypothesis of \eqref{prefixthree},
where $u$ counts the predicates. The unique cycle
description and the two rank cuts were used with the
exact pair predicate. The displayed estimate holds
without that predicate.

The four error counts are imposed globally,
summing local flags by carry reduction and then over
the $t$ coordinate directions. This requires
$O_x(WN+(t+1)^2)$ gates per site. No site advice
is needed. Count each error once by designating
one of its endpoints.

Use triple parameters $(e,b,\zeta,m)$ satisfying
\begin{equation}\label{recordprecision}
            h+2C_x P\le e\sigma,\qquad
            h+b C_x P\le\zeta\sigma .
\end{equation}
The log of the sum of norms entering either
substitution, including local auxiliary sums, is
bounded by $C_xP(s_*+w+m+2)$ plus the test allowance,
by counting the bits summed and the factors used.
The same bound without the test holds for each
discarded part by the triangle inequality, using
the expansion with its disjoint pattern restrictions.
When the total including the test and $s$ is at most
$h$, \eqref{prefixthree} gives the first two steps
with zero rank loss.

For a test with free output and
column variables this argument applies entrywise,
summing also over both faces in the test. The third
step removes the discarded part by Section~\ref{corralg}(2).
All heights in these three steps are flat.
Thus, if $t\le Nw$, $W\ge2^{t/2}$ and $m\le s_*$,
the three steps add at most
\begin{equation}\label{recordcost}
       (3,\ C_xK v\Lambda(w),\ C_xK v\Lambda(w),
                                              \ 0,\ xv)
\end{equation}
to the parameters of a replacement for the remaining
pair test restricted by the retained activity patterns.
Indeed the face count is $WNxw$ per site, and
$(t+1)^2\ll WNw$. Increase $C_x$ to include the
auxiliary sum in the final circuit and its norm.
\subsection{Packing the retained lists}\label{packrecords}
\sectionopening{In this subsection, we pack the retained lists into the shorter records of \eqref{smallrecord} and bound the increase in their number.}

An important point is that the factor multiplying
the number of records in the next step must grow
much more slowly than $x$.
Use $a=64N$, and take $j$
least with $2^j a\ge100(x+2)^2 N$.

Suppose
\[
      2^{\lfloor t/2\rfloor+1+j}\le W\le M,\qquad
      t\le aw .
\]
We start with at most $W$ lists per site of length
$\le2^j a$, and require success on every activity
pattern of total weight at most $aWM$. We may
also succeed on heavier patterns. We will use
\[
 O((j+1)^4 W/2^j)\quad\text{lists per site of length}\quad
                       O((j+1)2^j a)
\]
with $j$ extra key bits, and an auxiliary circuit
of size $O_x(WNw)$ per site. Constants in the two
list bounds are absolute.

Separate the lists according to the least $0\le p\le j$
such that the active count is $\le2^p a$. For each
class compress the active records of each list into
$O((j+1)2^p a)$ positions by the singleton procedure
of Section~\ref{psiproof} with input size $2^j a$ and
activity bound $2^p a$, allowing up to
$256(j-p+4)2^p a$ output positions. The number of passes needed is
$1+\lceil\log_2(2^j a)\rceil$. The active records
carry their original data, and all other positions
are zero. Write $b_p(g)$ for the number of lists of
class $p$ at site $g$. On the promised activity set
we have
\[
 \sum_g b_0(g)\le WM,\qquad
 2^{p-1}a\sum_g b_p(g)\le aWM \quad(1\le p\le j),
\]
since a list in class $p>0$ has more than $2^{p-1}a$
active records. The following maps are defined on all
inputs. We use these bounds only to show that the last
count test accepts every promised pattern. We distribute
whole lists by fixed translations.

Here is the distribution in detail. Given $W$ or fewer
possible inputs, a threshold $A\le W$ with
$W\le2^j A$ and $m\le A$ output colors, one can
send the $b$ selected inputs to distinct positions
in an array of size $O((j+1)2^j A)$ so that each
color gets at most
\[
                   O((j+1)(b+A)/m)
\]
of them. Run the singleton compression for thresholds
$A,2A,\ldots,2^j A$, using the first sufficient
threshold as determined by counting. Give the
positions at each scale cyclic colors. The selected
threshold is at most $2b+A$, proving the claim.
The operations for each scale on $L$ possible
inputs padded to $2^j A$ require
$O((j+1)2^j A(\log_2(2^j A)+1+v))$ for $v$-bit
data. Only the final output selections move data.

At threshold $2^i A$, $0\le i\le j$, use the
$j-i+4$ maps on the padded universe of $2^jA$
positions.  The singleton argument halves the remaining
count in each pass at every sufficient threshold.
Thus $1+\lceil\log_2(2^jA)\rceil$ passes suffice.
The number of reserved positions over all thresholds is
\[
 256 A\sum_{i=0}^j(j-i+4)2^i
 \le 2560\,2^j A,
\]
since $\sum_{r\ge0}(r+4)2^{-r}=10$.  At the selected
threshold alone the number of positions of any one
color is at most
$\lceil256(j+4)(2b+A)/m\rceil$.
Set all the other thresholds to zero.

Use $A=\lceil W/2^p\rceil$ and $p$ in place of $j$,
first with $m=2^{\lfloor t/2\rfloor}$ and then
with $m'=M/m$. Translate positions of each color
along its corresponding coordinate subspace as in
Section~\ref{psiproof}. For the second application there
are $O((j+1)W)$ possible inputs, so increase $A$
and the padded size by a common $O(j+1)$ factor.
Since $A\ge m,m'$, after two translations the number
at any site is
\[
 O\left((j+1)^2\left(A+M^{-1}\sum_g b(g)\right)\right)
                           =O((j+1)^2 W/2^p)
\]
on the promised patterns. Indeed each translation
replaces the previous counts by their subspace
averages plus the threshold, up to a factor $O(j+1)$.
Compress once more by singleton removal at this
last bound, obtaining $O((j+1)^3 W/2^p)$ positions
per site. Impose the last count bound as the success
test. It depends only on activity. Indicators of
selected lists and of active records are carried
along to distinguish unused positions.

Let $H,H'$ denote the complementary coordinate subspaces and
write $E_H$ for averaging over a coset of $H$.  With $b$ the
class count, the first translation brings to $g$ at most
\[
 b_1(g)\le C_*(j+1)(E_H b(g)+A)
\]
lists, since each possible source contributes one color.
The second translation gives
\[
 b_2(g)\le C_*(j+1)(E_{H'} b_1(g)+C_*(j+1)A)
 \le 2C_*^2(j+1)^2
 \left(A+M^{-1}\sum_z b(z)\right)
\]
after increasing the absolute constant $C_*$.  Here
$E_{H'}E_H b=M^{-1}\sum_z b(z)$.  Take the last threshold
to be the ceiling of this upper bound with $2W/2^p$
in place of the average, or the number of possible
positions if smaller.  The ratio of the number of possible
positions to the threshold is $O(2^p)$, since the second
array has $O((j+1)^2W)$ positions.  This accounts for
the final $O(j+1)$ maps.  Multiply the threshold indicators
over all sites and classes.  Their product is the required
success indicator and depends only on the original activity.

Combine $2^{j-p}$ lists of this class into one,
padding by empty lists. Use $j$ bits to distinguish
their constituent indices and keep different classes
in different output lists. Summing over $p$ gives
the two stated bounds, including ceilings by the
lower bound on $W$.

The passes over list positions
require $O_x(W(t+1))$ for flags per site and
$O_x(W N w)$ for the data, since each compressed
list carries $O_x(Nw)$ bits. The initial compression
within lists requires $O_x(W N(w+k+1))$ with
$k\le\tau/2$. This proves the claimed size. All
circuits are deterministic with unique output wires.
Expose those wires as the new inputs and sum over
them as in \eqref{presum}, with no advice.

Write $\mathcal L(W,N,\tau,u)$ for the product of
the local pair tests with these bounds on list count,
length, key length and vector length at each site.
We obtain constants $c,c_2,C$ so that a face
replacement for
\begin{equation}\label{smallrecord}
      \mathcal L(W',c_2N,\tau+C,w),
                     \qquad cW\le c_2 W',
\end{equation}
after three steps supplies one for
$\mathcal L(W,N,\tau,xw)$, adding
\[
          (3, CKv\Lambda(w), CKv\Lambda(w),0,xv),
                  \qquad v=WNw .
\]
Indeed take $c_2$ an integer of order
$(j+1)2^j$ and $c$ of order $(j+1)^5$ with sufficiently
large absolute multipliers, and enlarge $C$ for all
local sizes. Failure of the success test is among
the permitted deletions of Section~\ref{recorddrop}.
Together with \eqref{recordprecision} and the earlier
size restrictions this completes the packing argument.

We give the contraction with both sets of faces present.
Write $A$ for the first face set, $|A|=2^{Mxv}$, and
$U$ for the face set of the shorter replacement at $i+3$,
of length $k'$ and log norm allowance $Mm'$.
If $Q$ denotes the shorter predicate, the retained
polynomial is
\[
 R(z,a,b)=\sum_{\omega}H(z,a,b,\omega)
                       Q(f(z,a,b,\omega)),\qquad a,b\in A .
\]
Here $\omega$ includes the exposed records, intermediate
words and outputs of the packing circuit. The coefficient
$H$ imposes the local factors, the counts, the graph of
that circuit and its success bit. The pair conditions
remain in $Q$.

On success each active record is sent
once and the initial bits distinguish the lists combined
at the destination. Hence $Q$ checks precisely the
remaining pairs. Extra inactive records may be supplied
by constant bits in $f$. On failure $H=0$.
The graph imposes one output for each input, even if
the records fail the pair conditions.

All variables of $H$ have indices below $i+3$.
The estimates preceding \eqref{recordcost}, with
$O_x(Pw)$ extra bits and gates for packing, give
\[
 \sup_{z,a,b}\sum_\omega\|H(z,a,b,\omega)\|_D
 \le 2^{M\mu},\qquad \mu=CKv\Lambda(w).
\]
Indeed even counting every assignment before imposing
$Q$ gives a logarithm at most $O_x(P(s_*+w+m+2))$.
Increase $C$ to include the exposed bits as hidden
bits in the composite circuit and to cover each of
the first three comparisons.

Let $L$ be a test at $i$ on $A\times U$ of factor ranks
at most $q$ and log norm allowance $c_{\rm in}$, where
$c_{\rm in}+M(\mu+m')+s\le h$.
In the first three comparisons use
\[
 L_0(p,p',z,a,b)=
 \sum_{u\in U}L(p,p',z,(a,u),(b,u)).
\]
This restricts the sum of norms to a diagonal. For fixed
$u$ both factor ranks are at most $q$, hence after
summation both are at most $q|U|$.
At $i+3$ use
\[
 L_1(p,p',y,u,u')=
 \sum_{\substack{z,a,b,\omega\\ f(z,a,b,\omega)=y}}
 L(p,p',z,(a,u),(b,u')) H(z,a,b,\omega).
\]
Only indices below $i+3$ occur. For each $p,p'$,
\[
 \begin{aligned}
 \sum_{y,u,u'}\|L_1(p,p',y,u,u')\|_D
 &\le 2^{M\mu}\sum_{z,a,b,u,u'}
       \|L(p,p',z,(a,u),(b,u'))\|_D\\
 &\le 2^{c_{\rm in}+M\mu}.
 \end{aligned}
\]
Indeed each fixed $z,a,b,\omega$ contributes at just one
$y$. For the first cut fix $a$ and sum over $z,b,\omega$
in the right factor, including $H$ and the restriction
$f=y$. For the second fix $b$ and sum over $z,a,\omega$
in the left factor. Both ranks are at most $q|A|$.
Thus the two tests meet at the identical contraction
of $R I_U$ and yield the circuit
$\sum_\omega H B_Q(f,u,u')$. Its log norm is at most
$M(\mu+m')$. The correction has rank at most
\[
 (3\rho_{i+3}+k'\rho_{i+3+k'})q|A||U|2^{-\Delta}
 \le (3+k')\rho_{i+3+k'}q|A||U|2^{-\Delta}.
\]
The entry bounds and errors add as in \eqref{corrtest}.
This argument requires no uniqueness of accepting
assignments after $Q$ is replaced.

For every prescribed $e_0$
we can choose $x$ so large that
\begin{equation}\label{littlec}
            2\le c,\qquad c^{e_0}\le x,
               \qquad c_2^2\le2^C,\qquad x\le C ,
\end{equation}
since $j=O(\log(x+2))$. The choice of $C$ follows
that of $x$.
\subsection{Routing a long list through shorter lists}
\label{shortlists}
\sectionopening{In this subsection, we divide a long list into shorter lists and derive the routing bound \eqref{shortcost} including the data constraints.}

For a local list of at most
$2^{2\eta}$ records of vector length $u$, first sort
the keys, activity bits, sides and original positions.
Check the pairing of the active keys and obtain the
permutation interchanging the partners and fixing all
unused positions. Require the vector to be
unchanged by this permutation.

In the sorted active part, require each run of equal
keys to consist of two records with opposite sides.
Return the partner addresses to their original positions.
On failure use the identity permutation and multiply by
the zero validity indicator.

Pad to a square of
side $2^\eta$. A permutation of the square can be
applied by permutations within horizontal lines, then columns,
then horizontal lines. Namely the bipartite multigraph from
source horizontal lines to destination horizontal lines is $2^\eta$-regular.
Counting edges with multiplicity gives
$2^\eta|U|\le 2^\eta|N(U)|$ for each set $U$ of source vertices
with neighbor set $N(U)$. Hall's theorem~\cite{hall} gives a
perfect matching. Removing it lowers every degree by one.
Iteration partitions the edges into $2^\eta$ perfect matchings,
one for each color.

The intermediate column is the
color. Each of the three stages is verified by pair
tests: the source records have destination as key
and the targets have their own index as key, with
opposite sides. Thus at most $3\cdot2^\eta$ lists
of length $2\cdot2^\eta$ suffice with keys of
$\eta$ bits. All vector copies are uniquely forced.
Equivalently two of the stages may share lists by
splitting the intermediate transmissions. We use the
three stages and absorb the fixed factor below.

Here are details ensuring a unique choice of colors
and a small circuit on the keys alone. Repeatedly
halve the degree. At each endpoint pair the incident
edges in order of original edge number, producing
fixed-point-free involutions $A,B$ on the edges for
the two sides. The union of these pairs consists
of alternating even cycles, including double edges.
On each cycle color alternately, giving color zero
to the least edge.

On an alternating cycle of length $2d$ the product $AB$
has two orbits of length $d$, corresponding to the two
parities. Both $A$ and $B$ interchange them. This also
holds when $d=1$. For $P=AB$ let
\[
 P_0=P,\qquad m_0(e)=e,\qquad
 P_{s+1}=P_s^2,\qquad
 m_{s+1}(e)=\min\{m_s(e),m_s(P_s(e))\}.
\]
The last quantity is the least of the first $2^{s+1}$
successive edges beginning with $e$. Since the number of edges is at most $2^{2\eta}$, at $s=2\eta$
the two orbit minima are distinct. Give the edge $e$
the zero bit exactly when $m_s(e)<m_s(Ae)$.
Each incident pair has opposite bits, so both new
degrees are half the old degree on both sides.
To compute one update put the request for $P_s(e)$
next to the entry with that index by sorting, and
sort back by the original index. Since $P_s$ is
a permutation there is one request per entry.
The color prefix distinguishes the simultaneous
subproblems at the next division. At degree one no
new bit is needed.
There are
$\eta$ halvings. Each sort on $O(2^{2\eta})$ indices
of $O(\eta+1)$ bits requires $O(2^{2\eta}(\eta+1)^3)$.

The initial sort also reads the $\tau$ key bits.
Thus the size, including the data constraints, is
\begin{equation}\label{shortcost}
          O\big(2^{2\eta}(u+(\tau+\eta+1)^5)\big)
\end{equation}
with $O(2^{2\eta}(u+\tau+\eta+1))$ exposed bits
for the intermediate words and addresses. Sorting
and coloring wires are internal to the plain
indicator. All the tests may depend on the auxiliary
intermediate words, but every accepting assignment
is unique.

\subsection{Iterating the reduction of word length}
\sectionopening{In this subsection, we iterate the reduction of word length and use \eqref{shortcost} to sum the contributions of the three routing stages.}

Fix $e_0\ge8$. In the choice of \eqref{littlec} include
the absolute multiplier for the three routing stages
before choosing $x$, and take $c,c_2,C$ integral,
$c_2\ge2$. This is possible since
$c=O((1+\log(x+2))^5)$ with that multiplier fixed.
In particular $64c\le c^8\le x$. Keep these constants
fixed. Use a flat interval with $t\ge10^8$,
$\Delta\le M v_0$, $1\le n\le t$, and the square
table for widths up to $x+1$, at each index. Use
$C_0,C'_0$ in place of $C,C'$ in Lemma~\ref{cyclewordtriple},
with $n\ge n_0(C_0+C'_0)^3$ for its constant $n_0$
at width $x+1$. Suppose, for a sufficiently large fixed $C$,
\begin{equation}\label{boxenv}
 \begin{split}
 256Ch&\le C_0 v_0 M,\qquad C_0\ge512C^2,\\
 C'_0&\ge256C^2(x+2)(C_0+5),\qquad
                     (C_0+C'_0+5)n\le D .
 \end{split}
\end{equation}
In a step with $W_1$ lists, $N_1$ records and vector
$xw$, $v_0\le W_1N_1w$ suffices for the rank loss.

It also gives \eqref{recordprecision}: put $P=MW_1N_1$,
so $\sigma\ge P/(16(x+2))$ for sufficiently large
$P$, $e\ge C_0 w/64$, $\zeta\ge C'_0w/64$ and
$b=(C_0+5)(x+1)w$. Indeed $h\le C_0Pw/(256C)$.
Take $C\ge\max(8(x+2),C_x)$, enlarging it for the
earlier size restrictions. Then
\begin{align*}
 h+2C_xP&\le C_0Pw/(128C)
             \le C_0Pw/(1024(x+2))\le e\sigma,\\
 h+bC_xP&\le 2C(C_0+5)(x+1)Pw
             \le C'_0Pw/(1024(x+2))\le\zeta\sigma .
\end{align*}

\additionalresult
\begin{lemma}[Replacement of the local pair test]\label{pairlocalbound}
Retain the flat interval and table hypotheses above,
including \eqref{boxenv}. For initial index $i\ge1$ use
$H_{i-1}=\cdots=H_{i+3L-1}=h$ and the same table of
Lemma~\ref{cyclewordtriple} of outer width $x+1$ at each
of the $3L$ successive indices, chosen before the tests. Suppose $L=1+\lfloor\log_2 k\rfloor$,
$k\ge1$, $N\le2^k$, $n\mid w$ and
\begin{align}
 C'(\tau+k+t)^5&\le w, &
 W2^k x^L w&\le v,\notag\\
 2^{\lfloor t/2\rfloor+C'}2^k x^L w&\le v,&
                 C'v_0\le v,\qquad C'v&\le M ,
                                        \label{locallimits}
\end{align}
for sufficiently large fixed $C'$. Then
$\mathcal L(W,N,\tau,x^L w)$ has a replacement
\eqref{facechange} with parameters bounded by
\begin{equation}\label{localbox}
       (3L,\ C' K L v\Lambda(x^Lw),\
          C' K L v\Lambda(x^Lw),\ 0,\ C' L v).
\end{equation}
\end{lemma}
\begin{proof}
Put $b=\lceil\log_2 c_2\rceil$. At depth $r$ use
$W_r$ lists of length at most $2^{k_r}$, with vector
$u_r=x^{L-r}w$.

We shall maintain
\[
 W_r2^{k_r}u_r\le v,\qquad
 k_r\le\lfloor k/2^r\rfloor+2b+4,\qquad
 W_0=W,\quad k_0=k .
\]
For $r<L$ write
\[
 \eta=\lceil k_r/2\rceil,\qquad N_*=2^{\eta+1},\qquad
 W_*=\lfloor16v/(N_*u_r)\rfloor .
\]
By \eqref{shortcost} we need $3W_r2^\eta$ lists
of length $N_*$ with keys of length $2(\eta+1)$.
They fit, since $2\eta\le k_r+1$ gives
\[
      3W_r2^\eta N_*u_r\le12W_r2^{k_r}u_r\le12v.
\]
Pad with inactive records and lists.

Let $j$ be as
in Section~\ref{packrecords} and put
$T=c_2 2^{\lfloor t/2\rfloor+1+j}$. Taking
$C'$ sufficiently large in \eqref{locallimits} gives
\[
 T N_*u_r\le T2^{k+2b+5}x^Lw\le v,\qquad
 W_*\ge T,\qquad v\le W_*N_*u_r\le16v .
\]
For the lower volume bound we lose less than $N_*u_r$
on taking the floor. Thus
$W_*N_*u_{r+1}\ge v/x\ge v_0$ and
$C_x W_* N_*\le M$, by the last two conditions
of \eqref{locallimits}. The smaller vector $u_{r+1}$
is a multiple of $n$ and at least $w$.

Apply \eqref{smallrecord} with
\[
 W_{r+1}=\lceil cW_*/c_2\rceil,\qquad
 k_{r+1}=\eta+1+b.
\]
Since $W_*\ge c_2$ and $2^b\le2c_2$,
\begin{align*}
 W_{r+1}2^{k_{r+1}}u_{r+1}
 &\le(2cW_*/c_2)(2c_2 N_*)u_r/x\\
 &\le64cv/x\le v
\end{align*}
by \eqref{littlec}. Also
$\lceil k_r/2\rceil+1+b\le
\lfloor k/2^{r+1}\rfloor+2b+4$ by the induction
bound. The new key length is $2(\eta+1)+C$.
Thus all key lengths are at most $\tau+2k+O(C)$.

Choose $C'$ after $C,c_2,j$ and the constants in
\eqref{shortcost} and \eqref{recordcost}.  In particular
we may take
\[
 C'\ge\max\{1+j+3b+5,16C_x,x,48\}.
\]
All uses of \eqref{smallrecord} follow the recoding to
$2(\eta+1)$ key bits.  At such a use,
\[
 u_{r+1}\ge w\ge48n,\quad t\le N_*u_{r+1},
 \quad C_x(2\eta+3)\le u_{r+1}
\]
after a fixed enlargement of $C'$.  If $\tau_r$ denotes
the key length before recoding, then
$(\tau_r+\eta+1)^5=O_C(w)$.  Thus the preliminary circuit
and exposed bits at depth $r$ require
\[
 O_C(W_r2^{k_r}u_r)=O_C(v)
\]
per site.  Also
$\sum_{r<L}W_*N_*u_r\le16Lv$, where $W_*,N_*$
are taken at depth $r$.  This bounds the total number of
face bits and, on multiplying by $O_C(K\Lambda(x^Lw))$,
the remaining size and log norm per site.

Since $k<2^L$, both $k_L$ and the last key length
are bounded in terms of $C$ alone. A direct circuit
checks all pairs with a circuit of size $O_C(v)$.
Summing \eqref{shortcost} and \eqref{recordcost}
with the exposed bits as in \eqref{presum} gives
\eqref{localbox} after increasing $C'$.
\end{proof}\endgroup
\subsection{The global pair test}\label{globalpairs}
\sectionopening{In this subsection, we apply the local estimate \eqref{localbox} to the pair test over all sites and bound the error introduced by exchanging records.}

\begin{lemma}[Replacement of the global pair test]\label{pairglobalbound}
Write $L_t=1+\lfloor\log_2 t\rfloor$.

For a sufficiently large fixed $C_2$ suppose
\begin{equation}\label{globalpairlimits}
 (\tau+t)^{C_2}\le u,\qquad
 Nu,\ 2^{\lfloor3t/4\rfloor+C_2}u,\ C_2v_0
                     \le v,\qquad C_2v\le M .
\end{equation}
Assume \eqref{boxenv} and the preceding flat interval
and table hypotheses. At initial index $i\ge1$ take
$H_{i-1}=\cdots=H_{i+3L_t-1}=h$. Fix the square table
of outer width $x+1$ at all $3L_t$ indices before
specifying the tests. Then the global predicate
$\mathcal P_{t,N,\tau,u}$ has a replacement with
\begin{equation}\label{globalbox}
 (3L_t,\ C_2 K L_t v\Lambda(u),\
 C_2 K L_t v\Lambda(u),\
                  \lfloor v/u\rfloor(\tau+t)^{11},\ C_2 L_t v).
\end{equation}
\end{lemma}
\begin{proof}
Pad each site to $R$ channels, the next power of
two above or equal to $\lfloor v/u\rfloor$. On the
$MR$ records sort the short metadata as before,
checking validity and computing the permutation
$\pi$ exchanging paired records, leaving inactive
ones fixed. Impose invariance of the vectors under
$\pi$. Partition the address bits of the $MR$ wires
into the channel bits and two halves of the $t$
site bits.

The argument using successive permutations along horizontal lines, columns and horizontal lines of
Section~\ref{shortlists} works for a rectangular array
with power-of-two sides as well: the degree equals
the number of columns, and halving gives precisely
that many colors.

First permit arbitrary permutations
of channels at fixed site, then arbitrary permutations
of sites at fixed channel, then of channels at fixed
site. Resolve the middle permutations in the same
way using the two halves of the site bits. We now
have five stages, each permuting one group of bits
with all other bits fixed.

\proofstep{The five permutations}
Write a wire as $(a,x)$ with channel
$a\in[R]$ and site $x\in D_t$. On invalid metadata
set $\pi$ equal to the identity and impose a separate
zero factor. Otherwise the first coloring above gives
permutations $f_x,h_x$ of the channels and $g_a$ of
the sites such that
\begin{equation}\label{sitecolors}
             \pi(f_x(a),x)=(h_{g_a(x)}(a),g_a(x)).
\end{equation}
Indeed $f_x(a)$ is the source channel of the unique
edge of color $a$ leaving horizontal line $x$. At its destination
$y=g_a(x)$ the channel $h_y(a)$ is specified by the
unique edge of this color entering horizontal line $y$.

This proves
the identity even with parallel edges. In the direction
from input to output use $f_x^{-1}$, then $g_a$, then
$h_y$. Apply the same identity within each $g_a$ with
one half of the site bits as temporary channels.
This gives the three middle stages with all choices
specified by the short data alone.

\proofstep{Exchanging the site and channel bits}
Put $r=\log_2 R$. By \eqref{globalpairlimits},
$r\ge\lceil t/2\rceil$. For a middle stage take
$j$ site bits, $j\le\lceil t/2\rceil$, and the
first $j$ channel bits. Suppress all other bits,
which are fixed by this stage. Write $a,x$ for the
two $j$-bit strings, and define
\[
 T(a,x)=(a,x+a),\qquad L(a,x)=(a+x,x),\qquad
                        J=TLT.
\]
Here addition is binary vector addition.

Then
$J(a,x)=(x,a)$. If the desired action is
$(a,x)\mapsto(a,q_a(x))$, put $P(b,y)=(q_y(b),y)$.
Thus
\begin{equation}\label{siteexchange}
   JPJ(a,x)=(a,q_a(x)),\qquad
                  JPJ=TLT\,P\,TLT .
\end{equation}
The translations $T$ use one fixed shift per channel.
Both $P$ and $L$ act within a site. In particular
$L$ will itself be checked as a local permutation,
so its size on the long words has no factor $j$.
Including the two outside stages we have eleven
local permutations and twelve fixed translations.

\proofstep{The sum over intermediate words}
For a local permutation $\lambda_x$ use $2R$ active
records. At input channel $a$ write the key
$\lambda_x(a)$ on side zero, and at output channel
$b$ write $b$ on side one. The keys have $r$ bits.
Each key occurs once on each side. Expose the keys
and the successive words locally, including the
outputs of the translations.

Check a translation by
requiring equality at the indicated fixed shift for
each bit. Thus all arguments to the local lists are
single local bits or constants as in \eqref{presum}.
The translations enter only the checking factor.

In detail let $\sigma_i$ be the resulting twenty-three
permutations of the wires in order of application.
Write $Y$ for the padded input vector, and put
$Y_0=Y_{23}=Y$. With $V$ the indicator of valid
metadata, the required factor is
\[
 V\!\!\sum_{Y_1,\ldots,Y_{22}}
     \prod_{i=1}^{23}\prod_z
      1_{Y_i(\sigma_i z)=Y_{i-1}(z)}
     = V\prod_z 1_{Y(\pi z)=Y(z)} .
\]
Indeed each intermediate vector is uniquely determined
by its predecessor. This keeps arbitrary inactive
vectors unchanged and pins the added padding to zero.
The exposed words require $22Ru$ bits per site, and
the keys and flags require $O(R(r+1))$. The equality
checks for all fixed shifts use $12Ru$ binary equalities.
These sizes are $O(v)$ since $Ru\le2v$ and $r\le t$.

To compute all the permutation descriptions, including
the keys of these local tests, the ordinary circuit
on the short data has size $O(MR(\tau+t)^5)$. To see
this, apply the argument for \eqref{shortcost} directly
to the rectangle. Put $H=MR$, $p=\tau+t$. The first
coloring has $H$ edges. The colorings of the $R$ middle
permutations have $H$ edges in total, with the channel
included in the sorting key. At each halving the endpoints,
current color and original edge number take $O(p)$ bits.
A sort uses $O(Hp^3)$ gates. The doubling calculation
uses $O(p)$ sorts per halving and there are $O(p)$
halvings. Sorting by destination also produces the inverse
permutations and assigns output keys to wires.

Each binary gate needs one output bit and one ternary
indicator, with unique output given its inputs. There are
$O(Rp)$ external bits per site including the output keys.
Apply the programmable permutation construction of
Section~\ref{diagonalarg}, with a power-of-two padded
layout of $O(R(\tau+t)^5)$ positions per site.
The permutation programmed by the advice joins each variable
of the Boolean circuit to its occurrences. It is fixed before
the input is given. The permutation $\pi$ of the records,
is computed by this circuit. Put
$Q=\lfloor v/u\rfloor$ and $p=\tau+t$. For an absolute
constant $A$ the layout and advice per site are bounded by
$ARp^5$ and $ARp^6$, respectively. As $R\le2Q$, we have
\[
 ARp^5\le2Avp^5/u\le M,\qquad
 ARp^6\le 2AQp^6\le Qp^{11}
\]
on taking $C_2\ge\max(12,2A)$. In particular the advice
does not depend on the active addresses.
Indeed $2^{\lfloor3t/4\rfloor+C_2}\le v/u\le2^t$
gives $C_2\le\lceil t/4\rceil$, so $2A\le p^5$.
The wiring construction has $O(Rp^5t)$ factors and
summation bits per site, hence $O(v)$ since $t\le p$
and $u\ge p^{12}$.  Only the short metadata and the
computed keys enter this construction.

The layout thus requires $O(t)$ layers. The vectors
use only the fixed number of local tests.

Apply Section~\ref{shortlists} twice to the local lists.
The resulting lengths are bounded by $2^k$ with
$1\le k\le t/4+O(1)$, key length $O(t)$ and
$W2^k=O(R)$. Indeed each use replaces a length
bound $2^d$ by $2^{\lceil d/2\rceil+1}$ and
multiplies the number of lists by $3\cdot 2^{\lceil d/2\rceil}$.
Start with eleven lists and $d=r+1$, padding the
new keys with zeros to twice the new exponent.

Here $R=2^r\le 2v/u$ and $r\le t$ since $C_2v\le M=2^t$.
At each division, writing $d$ for the old exponent,
the product of the list count and its length increases by
a factor
\[
      3\cdot2^{\lceil d/2\rceil}
        2^{\lceil d/2\rceil+1-d}\le12 .
\]
Hence $W2^k\le11\cdot12^2\cdot2R=3168R$ and
$k\le\lfloor t/4\rfloor+4$. All preceding sizes besides
advice are $O(v)$. Put
\[
 L=1+\lfloor\log_2 k\rfloor,\quad
 w=n\left\lceil\frac{u}{nx^L}\right\rceil,\quad
 v'=16384v .
\]
As $n\le t$, $x^L\le xt^{\log_2 x}$ and $\tau'=2k$
for the padded local keys, a sufficiently large constant
$C_2$ in \eqref{globalpairlimits} ensures
$nx^L\le u$ and $w\ge C'(\tau'+k+t)^5$.
Consequently
\begin{align*}
 u\le x^Lw&\le2u,\\
 W2^k x^Lw&\le6336Ru\le12672v,\\
 2^{\lfloor t/2\rfloor+C'+k} x^Lw
     &\le 2^{\lfloor3t/4\rfloor+C'+5}u\le v .
\end{align*}
Taking $C_2\ge\max(C'+5,16384C')$ also gives
$C'v_0\le v'$ and $C'v'\le M$. Pad the vectors with zeros.
Apply
Lemma~\ref{pairlocalbound} at volume $v'$.
Since $L\le L_t$ and $\Lambda(2u)\le8\Lambda(u)$,
a further fixed enlargement of $C_2$ absorbs the size
and norm bounds, including the earlier exposed bits.
More explicitly, let $D(z,\xi)$ be the indicator of all
the preliminary checks through the two divisions, and let
$R(z,\xi)$ be the resulting local records. The bits of $\xi$
include the intermediate vectors. With $S_0=O(v)$ bits per
site the original predicate is
\[
 \sum_\xi D(z,\xi)\,\mathcal L(R(z,\xi)).
\]
For the exact predicate the vectors are forced in every
accepting assignment. For the replacement we use only
$\sum_\xi |D(z,\xi)|\le 2^{MS_0}$. Indeed the induced test
on the local records is
\[
 L'(x,y,w,a,b)=
 \sum_{z,\xi:\,R(z,\xi)=w} L(x,y,z,a,b)D(z,\xi).
\]
Both factor ranks remain at most $q$, by performing the sum
on the side containing $z$ in each factorization. The norm
allowance increases by at most $MS_0$. Thus one use of
Lemma~\ref{pairlocalbound} suffices for the entire sum.
Its coefficient in the size and norm estimates is at most
$8\cdot16384C'$ in units of $KL_tv\Lambda(u)$. Increase
$C_2$ to include this coefficient and the preliminary checks.

Use the remaining $3(L_t-L)$ indices for the unchanged
polynomial on the flat interval. This proves \eqref{globalbox}.
\end{proof}
\section{Reducing the size of a table}\label{dictionary}
\sectionopening{In this section, we reduce the size of a table by two
operations which can be carried out independently at each site.
Lemma~\ref{dictionaryreplacement} combines the two operations.}

\subsection{Cancellation at a missing side}
\sectionopening{In this subsection, we use cancellation in the auxiliary sum \eqref{presum}~(\S\ref{twonets}) to replace the pair test by the table in \eqref{pairdict}.}

For $N\le2^m$ one may substitute
\begin{equation}\label{pairdict}
 \mathcal L(W,N,\tau,w)
   \quad\longrightarrow\quad
 \mathcal U_{t,W,N,1+\tau+w+2(m+1)} .
\end{equation}
The key is the activity bit followed by the old address.
The value is the associated vector multiplied by the activity
bit, followed by two strings $u_0,u_1$ of length $m+1$.
Introduce a variable for the new value and impose this relation.

Number the positions from $0$ to $N-1$ within each list.
The activity and address bits are read directly. For each
of the $w$ old vector bits $y$ impose $y'=Ay$, with $A$
the activity bit. Each prescribed bit of either string
is checked by a factor of the activity, side and string bit.
Thus the new variables occupy $WN(w+2m+2)$ bits per site.

For an inactive record impose $u_0=u_1=0$. At an active
record $j$ on side $a$ impose $u_a=(0,j)$ using its
$m$-bit position, and multiply by
\[
                 (-1)^{u_0(0)+u_1(0)} .
\]
Consistency of the table excludes two distinct records
on the same side of one active address. If exactly one
record occurs, the free initial bit in the other string
gives $1-1=0$. With both sides present the strings are
unique, the sign is positive, and the only remaining
condition is equality of the vectors. Thus the sum
is exact. Size and auxiliary length are
$O(WN(w+m+1))$ in \eqref{presum}.

More explicitly let $I$ consist of the active positions and
write $k_i,s_i,y_i$ for key, side and vector. The unused
records have just one extension. For $i\in I$ introduce a pair
$u_i=(u_{i,0},u_{i,1})$ of strings at that position.
Write $\epsilon(u)$ for the initial bit of a string.
The admissible assignments satisfy
\[
 u_{i,s_i}=(0,i),\qquad
 k_i=k_j\ \Longrightarrow\ (y_i,u_i)=(y_j,u_j).
\]
Summing over these assignments gives
\[
 \sum_{(u_i)}\prod_{i\in I}
        (-1)^{\epsilon(u_{i,0})+\epsilon(u_{i,1})}
 =\mathbf1_{\{\forall i,j\in I,\ k_i=k_j\Rightarrow y_i=y_j\}}
  \prod_{\substack{i\in I\\a=0,1}}
      \mathbf1_{\{\#\{j\in I:k_j=k_i,\ s_j=a\}=1\}} .
\]
Indeed a repeated side forces the two position codes to
agree.

In its absence choose the first isolated position
if one exists and flip the leading bit in the missing
side there. This involution changes the sign and preserves
all tests. Otherwise the two position codes at every used
key determine every string. This includes $I=\varnothing$,
with the empty assignment contributing one. After this
conversion a repeated copy for padding repeats the complete
table entry by wiring, with no new sign or free bit.

\subsection{Stable sorting with two packet sizes}
\sectionopening{In this subsection, we sort the records in two packet sizes while preserving the order of equal keys as in \eqref{packetorder}.}

\additionalresult
\begin{lemma}[Stable sorting of words and packets]\label{stablepackets}
Take positive integers with
\[
 N\le GB\beta,\qquad b'+1\le Ld,\quad
 Ld+b'+1\le b,\qquad B+L2^d\le n_1,\qquad
 n_1\beta\le2^{\tau_1},\quad Gn_1\le2^{\tau_2}.
\]
For any split of $b'$ into key and value lengths we
have the exact substitution
\begin{align}
 \mathcal U_{t,W,N,b'}\ \longrightarrow\
 &\mathcal L(WLG,2n_1\beta,\tau_1,b)
   \notag\\[-2pt]
 &{}\cdot\mathcal L(WL,2Gn_1,\tau_2,\beta b).
                                             \label{packetsort}
\end{align}
Its size and number of auxiliary bits per site are
\begin{equation}\label{packetsize}
 O\big((L+1)WGn_1(\beta b+\beta\tau_1+\tau_2)\big).
\end{equation}
\end{lemma}
\begin{proof}
A stable sort of $H\le2^\tau$ words by a
$d$-bit digit requires one pair test of length $2H$.
Introduce variables for the output and for the source
index at each output position. Use these assignments as addresses on the
output side and the indices at the start of this
particular sort on the input side.

Pairing checks the permutation and transports the words.
Check successive output pairs for increasing lexicographic
order of (digit, source index). Thus all assignments are
forced. Checking order takes $O(H(d+\tau+1))$ gates
by a first differing bit comparison. Wires for words
at the output contribute their total length. Unused positions
in the test are inactive.

Pad the keys to $Ld$ bits and attach a presence bit
to the data. Put the list in $G$ consecutive blocks
of $B\beta$ words each, filling with absent words.
Process the digits from least to most significant.
At a pass append to each block $\beta$ absent words
of each possible current digit, all remaining bits
fixed.

Stably sort within each block on this digit.
Group consecutive words into packets of $\beta$.
Stably sort all packets together on the current
digit of their last word. Cut again into $G$ equal
blocks without moving wires.

To check this construction, each digit run in a block
ends with at least $\beta$ absent words. If a packet
contains a present word, its last digit must therefore
equal that word's digit. The two stable sorts give
the stable sort of the subsequence of present words
on that digit, preserving the original order across
blocks for ties.

The new block length increases by
$2^d$ packets per pass. After $L$ passes the present
keys are ordered. Compare consecutive present words
for equality of values when the keys coincide, carrying
the last present word through absent positions. This
requires $O(Gn_1\beta b)$ gates per list. At pass $a$, $1\le a\le L$, put $h_a=B+a2^d$.
There are $G$ sorts on $h_a\beta$ words and one sort on
$Gh_a$ packets. The two output lists, including their
source indices, require in all
\[
   Gh_a\beta(b+\tau_1)+Gh_a(\beta b+\tau_2)
\]
bits. The comparisons use
$O(Gh_a(\beta(d+\tau_1+1)+d+\tau_2+1))$ gates.
Each packet has just one source index.
Since $d\le b$ and $h_a\le n_1$, summation over the
$L$ passes and $W$ lists, including the last scan, gives
\eqref{packetsize}. The exposed words and indices are the
variables in \eqref{presum}. All remaining arguments of
the pair tests are copies of individual bits or constants.

\proofstep{The positions used to resolve a tie}
In each of the two sorts expose all source indices,
including those of absent words and of packets with
no present word. More precisely the $H$ input and
$H$ output records of this sort are all active in
the pair test. Absence is a bit of the word being
transported. Only padding \emph{outside} this sort
is inactive in that test. If the digit at position
$i$ is $d_i$, the destination of $i$ is forced to be
\[
             \#\{j:(d_j,j)<(d_i,i)\}.
\]
Indeed the pair test forces a bijection and the
adjacent comparisons put this strict order on its
images. This also determines the permutation when
two transported words agree in every bit.

For a present word $i$ let $p_i,r_i$ be its packet
number and offset after the within-block sorts,
numbering packets consecutively across the blocks.
Write $D_p$ for the digit at the last position of
packet $p$, and $\sigma(p)$ for the destination of
that packet. If $i$ is at position $s$ in its block
after sorting, the position of the last word of its
packet lies in $[s,s+\beta-1]$. The digit at $s+\beta$
is still $d_i$ by the appended absent words.

Thus
$D_{p_i}=d_i$. For two present words we obtain
\begin{equation}\label{packetorder}
   (\sigma(p_i),r_i)<(\sigma(p_j),r_j)
                  \quad\Longleftrightarrow\quad
                         (d_i,i)<(d_j,j).
\end{equation}
For distinct digits this follows from the packet
sort. For equal digits the packet sort preserves
packet order and the offsets are unchanged.
The order of $(p_i,r_i),(p_j,r_j)$ is then the
incoming order, by stability within a block and
the order of the blocks.

In particular, if $K_i$ is the padded key at
\emph{initial} position $i$, the present words
after $a$ passes are ordered by
$(K_i\bmod 2^{ad},i)$. To pass to $a+1$ use
\eqref{packetorder} with the current positions and
\[
 K_i\bmod 2^{(a+1)d}
   =2^{ad}\big(\lfloor K_i/2^{ad}\rfloor\bmod 2^d\big)
                          +(K_i\bmod 2^{ad}).
\]
This proves the assertion by induction from $a=0$.
The complete tuple of auxiliary positions and words
is consequently unique before the final consistency
test. The sum in \eqref{presum} for \eqref{packetsort}
is one on consistent inputs and zero otherwise.
\end{proof}\endgroup

For example take one block, $\beta=1$, $d=1$, and
the three present pairs $(0,0),(1,0),(0,1)$ of
one-bit keys and one-bit values, using four passes
with zero padding of keys. A tie on a higher digit
resolved by the initial positions would restore the
order $0,1,0$ of the keys. Comparing successive
present records would miss the discrepancy at zero.
With the current positions the order is $0,0,1$,
and the last test rejects.

\subsection{Reduction of the table parameter}
\sectionopening{In this subsection, we combine \eqref{packetsort}
with the reduction of word length to replace the length
$2^{2k}$ and total width $b_0k$ by $2^{2d}$ and $b_0d$,
where $d=\lfloor k/\mu\rfloor$. The division between key
and value bits may change.}

Retain the hypotheses on the common table and the
constant heights of Lemma~\ref{pairlocalbound} throughout
the indices used below, including steps at which we
carry an unchanged polynomial. Retain \eqref{boxenv}
and \eqref{littlec}, and let
$b_0=5C+60$. Fix positive integers $r,\mu$, $\mu\ge2$,
with
\begin{equation}\label{dictconstants}
 (4b_0+2)\mu\le x^r,\qquad
 A=32(2b_0+1)c^r\le\mu^{2/e_0}.
\end{equation}
Indeed take $\mu=\lfloor x^r/(4b_0+2)\rfloor$ and
use $c^{e_0}\le x$ as $r$ tends to infinity.
All implied constants below may depend on these
fixed choices. Put
\[
          V(W,k)=W2^{2k}(k+1),\qquad
          l=3+\lfloor\log_2 t\rfloor,\qquad
          \beta=x^l n(C'+1)(7t)^5.
\]

Suppose $k\le t$, $k>C_3(n+l^2)$,
$W\ge 2^{\lfloor t/2\rfloor+C_3}$,
$C_3 v_0\le V=V(W,k)$ and $C_3 V\le M$ for
$C_3$ sufficiently large. Fix a split of the $b_0k$ bits. There are parameters
$W',k'$ and a split of the $b_0k'$ bits, independent of
the test, with the following property. For every
replacement of $\mathcal U_{t,W',2^{2k'},b_0k'}$ of
length $k_{\rm rec}$ at $i+3r$, we obtain a replacement
of $\mathcal U_{t,W,2^{2k},b_0k}$ at $i$, provided
the common flat interval contains the $3r+k_{\rm rec}+3l$
steps beginning at $i$. The new parameters satisfy
\begin{equation}\label{dictgrowth}
 k'=\lfloor k/\mu\rfloor,\quad W'\ge W,\qquad
             V\le V(W',k')\le (A/2)V .
\end{equation}
The total additional size in \eqref{facechange} is
bounded by
\begin{equation}\label{dictadd}
        (3r+3l,\ O(Kl^4 V),\ O(Kl^4 V),\ 0,\ O(l^4 V)).
\end{equation}

Put $d=k'$, $L=2\mu b_0+1$, and set
\[
 \gamma=4\beta c_2^r,\quad
 B=\lfloor 2^{2d}/\gamma\rfloor,\quad
 G_0=8\cdot 2^{2(k-d)},\quad G=c_2^r G_0,\quad n_1=2B .
\]
Then $d\ge n,rC+1$ and $2^d\ge L\gamma$ since
$\log_2\beta=O(l)$. Hence
\[
 B\ge L2^d,\quad \tfrac12 2^{2d}\le\gamma B\le 2^{2d},
 \qquad 2^{2k}\le GB\beta\le 2\cdot2^{2k}.
\]
Choose $w$ the first multiple of $n$ strictly larger
than $(5C+48)d$. Thus
\begin{align*}
 C(4d+rC+1)&\le w,\qquad w\ge48n,\\
 4d+rC+w+4d+3&\le b_0d,\\
 b_0 k+1&\le Ld,\qquad Ld+b_0 k+1\le x^r w .
\end{align*}
The last line uses $\mu d\le k\le2\mu d$ and
\eqref{dictconstants}. Apply Lemma~\ref{stablepackets} with
$b=x^rw$, $\tau_1=4d$ and $\tau_2=\lceil\log_2(Gn_1)\rceil$.
Indeed $n_1\beta=2B\beta\le2^{2d}$ and $B+L2^d\le n_1$.
Here $\tau_2=O(t)$, $\beta\ge t$ and $b+\tau_1=O(d)$,
so \eqref{packetsize} is
\[
 O\big(WGB\beta(b+\tau_1+\tau_2/\beta)\big)
                 =O(W2^{2k}(k+1))=O(V).
\]

For the first factor use \eqref{smallrecord} $r$
times. At stage $j=0,\ldots,r$ the list count, length,
address and vector are
\[
  c^jc_2^{r-j}WLG_0,\qquad c_2^j(4B\beta),
                  \qquad 4d+jC,\qquad x^{r-j}w .
\]
Call these four quantities $W_j,N_j,\tau_j^*,u_j$.
We have $t\le N_j\le\gamma B\le2^{2d}$ and $4d\le\tau_j^*$,
so the position parameter in \eqref{smallrecord} can be $2d$.
For $j<r$,
\[
 cW_j=c_2W_{j+1},\qquad
 W_jN_ju_{j+1}=4c^j L WGB\beta x^{r-j-1}w\asymp V .
\]
Here $w\asymp d\asymp k$ and the implied constants are
independent of $t,k,W$. Thus $v_0\le W_jN_ju_{j+1}$ and
$CW_jN_j\le M$ on increasing $C_3$. Also $W_j\ge W$,
$n\mid u_{j+1}$ and $u_{j+1}\ge\max(48n,C(\tau_j^*+1))$.
Let $j_0$ be the integer of Section~\ref{packrecords};
it depends only on $x$. Increase $C_3$ so that
$C_3\ge1+j_0$. At every reduction,
\[
 2^{\lfloor t/2\rfloor+1+j_0}\le W_j\le M,\qquad
 t\le N_j u_{j+1},\qquad
 \Delta\le Mv_0\le MW_jN_j u_{j+1}.
\]
These are the bounds for packing and for the rank of
the discarded part. At the last stage the sign and the
Boolean constraints in \eqref{pairdict} have absolute
value at most one. Even before imposing the table test the
sum of their absolute values over all auxiliary assignments
is at most
\[
             2^{MW_rN_r(w+4d+2)},\qquad
             W_rN_r(w+4d+2)=O(V).
\]
Thus the signed sum adds $O(V)$ to the log norm per site
and to the size, by the rule following \eqref{facechange}.

At $j=r$ the width in \eqref{pairdict} with $m=2d$ is
$4d+rC+w+4d+3\le b_0d$. Keep the $1+4d+rC$ key bits and add fixed zeros to the
value field to make the total width $b_0d$. This changes
neither equality of keys nor equality of values. Repeat a complete table
record to fill the list, and set $W'=c^rWLG_0$. Then
\[
 \frac{V(W',d)}{V(W,k)}
       =8c^r L\frac{d+1}{k+1}
       \in [8c^r L/\mu,\,16c^r(2b_0+1)] .
\]
Indeed $k+1\le\mu(d+1)$ and $d+1\le2(k+1)/\mu$.
This proves \eqref{dictgrowth}.

For the second factor put $k_2=\lceil\log_2(4GB)\rceil$.
Since $\beta\ge8$,
\[
 4GB\le 8\cdot 2^{2k}/\beta\le 2^{2k},\qquad
 \tau_2=k_2-1,\qquad 1\le k_2\le2k\le2t .
\]
Hence $L_2=1+\lfloor\log_2 k_2\rfloor\le l$ and
$\tau_2+k_2+t\le5t$. With $w_2=\beta b/x^{L_2}$ we have
\[
 w_2=x^{l-L_2}n(C'+1)(7t)^5 b,\qquad
 n\mid w_2,\qquad C'(\tau_2+k_2+t)^5\le w_2 .
\]
Here $\tau_2=k_2-1<2k_2$. Lemma~\ref{pairlocalbound}
applies \eqref{smallrecord} only after the recoding
of Section~\ref{shortlists}, with length $2^{\eta+1}$ and
$2(\eta+1)$ address bits. In the first factor, where we apply
\eqref{smallrecord} directly, the corresponding inequality is
$2(2d)\le 4d+jC$.

Take $v_2=WL2^{k_2}\beta b$. Then
\[
 4WLGB\beta b\le v_2<8WLGB\beta b,\qquad v_2\asymp V.
\]
The other lower bound in \eqref{locallimits} follows from
$WL\ge 2^{\lfloor t/2\rfloor+C'}$. Increase $C_3$ once
so that $C'v_0\le v_2$ and $C'v_2\le M$ as well.
Apply \eqref{localbox} after the recursive
test for the first factor. All widths used have
$\Lambda=O(l^3)$. Adding the sizes in the order
specified in Section~\ref{twonets} proves \eqref{dictadd}.

Here is the order of the comparisons with their norm
allowances. Let $k_{\rm rec}$ be the number of steps
used by the shorter table. Starting at $i$, allocate
the three intervals
\[
 \begin{array}{c|c|l}
 \text{first index}&\text{length}&\text{operation}\\ \hline
 i&3r&\text{reduce the first factor of \eqref{packetsort}}\\
 i+3r&k_{\rm rec}&\text{replace the shorter table}\\
 i+3r+k_{\rm rec}&3L_2&\text{replace the second factor of \eqref{packetsort}} .
 \end{array}
\]
In the first two lines the second factor is still an
indicator, even on inconsistent packet assignments. Carry it
as a multiplier of norm at most one. Denote the resulting
replacement of the first factor, including the signed
sum in \eqref{pairdict}, by $B_1$.

Let $m_1,m_2$ be the
log norm allowances per site for this replacement and
that of the second factor, respectively. If $S_0$ counts
the exposed bits per site in \eqref{packetsort}, the
test with initial log norm bound $c_{\rm in}$ uses at most
\[
 c_{\rm in}+S_0 M,\qquad
 c_{\rm in}+(S_0+m_1)M
\]
on entry to the first and second factor replacements.
In the last line $B_1$ uses only earlier indices. Thus
$c_{\rm in}+(S_0+m_1+m_2)M+s\le h$ suffices by
\eqref{facechange}.

In particular the last line does
not use any cancellation between different packet
assignments. Write $T_1,T_2$ for the face sets and $h_1,h_2$ for the
two replacement lengths. In the first test restrict the
$T_2$ coordinates to the diagonal, multiply by the second
indicator and sum over the packet variables. For each fixed
diagonal coordinate the sum acts on the factor containing
the input to the table in either factorization. Thus both
ranks are at most $q|T_2|$. For the second test multiply
by $B_1$ and sum over the two $T_1$ coordinates and the
packet variables. In the first factorization fix the left
$T_1$ coordinate and perform the sums in the right factor. Then
in the second fix the right coordinate and perform them in
the left factor. Both ranks are at most $q|T_1|$.
The intermediate contractions coincide term by term.
The sum of the two corrections therefore has rank at most
\[
 (h_1\rho_{i+h_1}+h_2\rho_{i+h_1+h_2})
             q|T_1||T_2|2^{-\Delta}
 \le (h_1+h_2)\rho_{i+h_1+h_2}q|T_1||T_2|2^{-\Delta}.
\]
The entry bounds and errors add by \eqref{corrtest}.
This gives the product face set
and additive lengths in \eqref{dictadd}.

\subsection{The table bound}
\sectionopening{In this subsection, we iterate \eqref{dictgrowth} and sum the contributions in \eqref{dictadd} to obtain the table bound \eqref{dictbox}.}

\begin{lemma}[Replacement of a table]\label{dictionaryreplacement}
Retain the flat interval, the square tables at every index
and the numerical hypotheses preceding Lemma~\ref{pairlocalbound},
including \eqref{boxenv} and \eqref{littlec}. Fix the constants
of \eqref{dictconstants}. The following bound holds for every
split of the word into a key and a value.
For a sufficiently large fixed $C_4$ let
\begin{align}
 &k\le t,\quad k^2\le z^{e_0},\quad C_4\le z,\quad
     l^{C_4}\le\lambda,\quad C_4(n+l^2)\le k_0,\notag\\
 &W2^{2k}(k+1),\quad 2^{\lfloor t/2\rfloor+2k+k_0}t^{C_4},
                 \quad C_4v_0\le v,\qquad z^2\lambda v\le M.
                                             \label{dictlimits}
\end{align}
In the second line each of the three quantities is at
most $v$. Given $\lambda$ flat steps, a replacement
for $\mathcal U_{t,W,2^{2k},k}$ has parameters at most
\begin{equation}\label{dictbox}
 (\lambda,\ z^2\lambda Kv,\ z^2\lambda Kv(k_0+1)^2,\
                      0,\ z^2\lambda v).
\end{equation}
\end{lemma}
\begin{proof}
Pad to $\lfloor v/(2^{2k}(k+1))\rfloor$
lists by adding constant lists and extend the words
to $b_0k$ bits.

Write $\widehat W$ for the padded list count. From $k\le t$
and \eqref{dictlimits},
\[
 \frac{v}{2^{2k}(k+1)}
 \ge 2^{\lfloor t/2\rfloor+k_0}\frac{t^{C_4}}{t+1}
 \ge 2^{\lfloor t/2\rfloor+C_3+1}
\]
for $C_4$ sufficiently large. Thus $\widehat W$ meets
the lower bound on $W$ in \eqref{dictgrowth} and the
initial volume lies in $[v/2,v]$.
Iterate until the key parameter is at most $k_0$.
After $j\ge1$ steps, \eqref{dictgrowth} and
\eqref{dictconstants} give
\[
 \mu^{j-1}\le k,\qquad
 A^j v\le A\mu^{2(j-1)/e_0}v\le A k^{2/e_0}v\le Azv .
\]
Both the list count and volume are nondecreasing.
Choose $C_4\ge\max(2C_3,AC_3)$. Then
\[
 C_3v_0\le v/2,\qquad C_3Azv\le z^2\lambda v\le M.
\]
At every nonterminal stage the current parameter is
greater than $k_0\ge C_3(n+l^2)$, as required.

Let $J$ be the number of nonterminal stages, determined
solely by the integer parameters. If $k\le k_0$ then $J=0$.
Otherwise $J\le1+\lfloor\log_2 k\rfloor$ since $\mu\ge2$.
Reserve $E=3r+3l$ steps per stage. Thus $JE=O(l^2)\le\lambda$
on increasing $C_4$. At depth $a$ start at $i+3ra$
and allow $(J-a)E$ steps. Construct the replacements
in decreasing order of $a$, starting with the terminal
circuit. The shorter replacement then occupies at most
$(J-a-1)E$ steps after the first $3r$, leaving at least
$3l$ steps for the second factor. Every use is therefore
inside the given interval.

For $m\le k_0$ use Batcher's sorting
network~\cite{batcher} on each list, with $2m$ in place
of the logarithm of its length. The $m(2m+1)$ layers
use $O(2^{2m}(m+1)^2)$ comparisons. Each comparison
moves the associated value as well, using $O(m+1)$ gates.
Compare adjacent records for agreement at equal keys.
With one record the test is constant. The terminal
circuit is an indicator, with no new face bits and
total size per site $O(Azv(k_0+1)^2)$.

The $O(l)$ applications of \eqref{dictadd} together
use $O(l^2)$ steps, $O(l^5zv)$ face bits per site
and $O(Kl^5zv)$ for each of the size and log norm
bounds. Increasing $C_4$ once more, $l^{C_4}\le\lambda$
absorbs these powers of $l$ and the fixed constants.
Carry the result over the unused flat steps to obtain
\eqref{dictbox}.
\end{proof}

\section{Simultaneous choice of the parameters}\label{balance}
\sectionopening{In this section, we choose the parameters simultaneously in
the preceding inequalities.
Use base two for circuit sizes and bit counts. Write
$[f]=\log_2 f$ for positive quantities. In upper
estimates $[f]\lesssim p$ means $[f]\le p+o(Z)$ as
the positive integer $Z$ tends to infinity. We use
these estimates only with a positive multiple of $Z$
to spare, giving the exact comparisons separately
when needed. In particular any fixed polynomial in
$Z$ contributes $o(Z)$.
The last step passes from Proposition~\ref{onesizecross} to Theorem~\ref{allcross}.}

\subsection{Order of choices}
\sectionopening{In this subsection, we order the choices of constants so that the network iteration of Section~\ref{worditeration} and the bounds for pairs and dictionaries apply simultaneously.}

Fix $a,e_*,K_{\rm net},n_{\rm net}$ from
Section~\ref{worditeration} and \eqref{commontriple}, with
$a\ge1$. Write $K_{\rm net}$ for the constant in the
word construction to distinguish it from the code
length $K$.
In choosing $a$ include the two arity bounds and the bound
$e_*(16+3h_*^2)$ for the number of new functions per round,
as computed below from \eqref{squarecuts} and
Lemma~\ref{translationwordtriple}. These bounds involve only
the fixed graph and the square of width four. In particular
the later choice of $x$ does not require a further change of $a$. Put
\begin{align*}
 G&=464Z,& I_1&=G+2Z,& A_1&=aI_1,\\
 F&=12A_1+11Z,& I_2&=G+2F,& A_2&=aI_2,\\
 l_2&=1021(A_2+I_2),& \tau&=A_2+l_2+Z,& u&=2^\tau .
\end{align*}
Now $e_0=2\tau/Z+8$ is a fixed integer independent of
$Z$. Use this value in \eqref{littlec}.

Fix the resulting
$x,c,c_2,C$ and all constants for the face replacements
through \eqref{dictbox}. Here $c,c_2$ are packing constants and later
denote test allowances. Choose $C_2$ now from \eqref{globalpairlimits},
independently of the earlier constant in \eqref{returnperm}. Put
\begin{align*}
 l&=(1040+2C_2)\tau,\qquad L=l+1,\qquad W=2^L,\\
 \Omega&=10u,\qquad p=\Omega-L,\qquad
 T'=\Omega+G+A_1+Z,\qquad t=T'+L,\qquad M=2^t,\\
 T_2&=A_1+I_2+A_2+L+Z,\qquad
 w_0=p-T_2+Z-l_2-A_1,\quad w_1=w_0-A_2-I_2 .
\end{align*}

Thus $[t]=\tau+O(1)$, while $[\tau]=o(Z)$.
Take the following lengths and counts by specifying
their logarithms.
\[
\begin{array}{c|rrrrrrrr}
 f&B&\pi&q&R_*&U_*&A&K&Y\\ \hline
 [f]&10Z&p&22Z&p-Z&p-Z&p-Z&A_1+G+p+Z&\Omega+G
\end{array}
\]
Also $W_0=2^{w_0}$, $W_1=2^{w_1}$ and
$J=W_0 2^{T_2+l_2}=2^{p+Z-A_1}$. In particular
$[\pi W]=\Omega$. The counts are integral for all
sufficiently large $Z$. To obtain the common injection
of Proposition~\ref{diagonalcontradiction}, apply
Section~\ref{psiproof} with $b_0=10Z$ in \eqref{routecond}.

The overflow inequality follows from
\[
             [BN_0]=20Z+p,\qquad [qR_*]=21Z+p .
\]
The other routing inequalities follow from
$p-t/2\sim\Omega/2$ and $t-p=G+A_1+Z+2L$.
For instance with \eqref{fixedrouteedges} we have
$[C_\psi]\le22Z+O(\log Z)$, so
$[(C_\psi+1)(B\pi+1)]\le p+32Z+O(\log Z)$.
The edges are fixed here, before the cell circuits
and the code in \eqref{diagcode}.
In particular $B\pi+2U_*+A\le M$.

\subsection{Heights and tables}
\sectionopening{In this subsection, we choose the heights and table sizes required by \eqref{commontriple} and the table substitution \eqref{signlook}~(\S\ref{twonets}).}

Write $k_0=e_*I_1,\ k=e_*I_2,\ k_1=k+1$ and
$i_0=1+k_0$, $i_*=i_0+Bk_1$. Use
\begin{align*}
 [D_1]&=25(A_2+I_2),\qquad [D]=2l_2,\qquad
 [\Delta]=\Omega+t,\qquad [s]=\Omega+t+11Z,\\
 [h_0]&=\Omega+22Z,\qquad h=Mh_0+1,\\
 [H^{(1)}]&=\Omega+t+A_1+G+Z,\qquad
 [H^{(2)}]=\Omega+t+A_2+I_2+2Z .
\end{align*}
Take $H_0=h$, heights $H^{(1)}$ on $[1,i_0)$,
$H^{(2)}$ on $[i_0,i_*)$ and $h$ thereafter.
The first two working intervals satisfy
$h\le H^{(1)}\le H^{(2)}$ for large $Z$. At the drop
to $H_{i_*}=h$ we use only \eqref{prefixtruncate},
which does not require $H_{i_*-1}\le H_{i_*}$.
The last interval of replacements starts at $i_*+1$,
where both the preceding and current heights are $h$.
The test allowances are
\[
 [c_1]=\Omega+t+23Z,\quad [c]=\Omega+t+G+13Z,\quad
                       [c_2]=\Omega+t+G+14Z .
\]

For the two network constructions use respectively
the following logarithms in \eqref{commontriple}.
The column $n_b$ denotes its block length.
\[
\begin{array}{c|ccc}
 & [C]&[C']&[n_b]\\ \hline
 1&2A_1+2Z&4A_1+3Z&12A_1+10Z\\
 2&3A_2+2I_2+3Z&6A_2+4I_2+5Z&18A_2+12I_2+16Z
\end{array}
\]
The cubic thresholds hold by the extra $Z$ in the last
column. The word lengths $2^L,2^{l_2}$ are divisible
by the respective $n_b$ and exceed $K_{\rm net}n_b$.
Both products $K_{\rm net}(C+C')n_b$ are below $D_1$
since $24A_2+16I_2+21Z<25(A_2+I_2)$.
Thus we can use the first tables with arity
$\alpha=K_{\rm net}2^{12A_1+10Z}$ and exponent
bound $D_1$. In particular $[\alpha]<F$. In the
second network the old tables have this arity.
The auxiliary new tables of that network are used to
determine the coefficients of $E'$ and will disappear
in \eqref{signlook}.

The two norm parameters play different roles.
Use $D_1$ in \eqref{packnorm} for both tensors. All their
table exponents have absolute value at most $D_1$.
The norm bound for each table factor is therefore $2$,
and the argument applies to every code by
\eqref{operationvalue}. At cell $j$, put $i=i_0+jk_1$.
The old tables use indices in $[1,i_0)$ and the new
ones use $[i,i+k)$. Sums, products and the Boolean
checks introduce no other variables. Thus
\[
 E\in\mathcal R_{[0,i_0)},\qquad
 E'\in\mathcal R_{[0,i+k)}
\]
entrywise, including the entries used for padding.
In \eqref{signlook} only the additional index $i+k$
is needed. For the tested inequalities use $D$ throughout.
Since $D\ge D_1$, we have $\|P\|_D\le\|P\|_{D_1}$ for
each polynomial $P$. No bound at $D_1$ is required
for an arbitrary test of bounded norm at $D$.

\subsection{Size bounds for the two networks}
\sectionopening{In this subsection, we check \eqref{packlayout} and
\eqref{packnorm} in both applications. We use \eqref{packsize}
only in the first. In the second, the number of possible old
types can grow as $4^{\alpha+1}$.}

A position of the assignment
graph has at most $2^{A_2}$ histories, each prescribing a fixed
string of $4\alpha+Z$ bits for the type. The graph writes those
bits by disjunctions of the history indicators. It never
enumerates the old types. The values of $E'$ on arbitrary
arguments enter through the constant records of \eqref{signlook}.

In the first application of \eqref{packlayout} take
$M_0=A_1+1$, $\gamma=2^G$, $b_*=Z$ and use a
sufficiently large linear function of $Z$ for $q$ in
\eqref{packsize}. In the second take $M_0=A_2+1$,
$\gamma=2^{I_2}$ and $b_*=4\alpha+Z$. This encodes
the old types since their number is at most
$6561+2k_0\,4^{\alpha+1}$. Including the new functions
still gives
\[
 6561+2k_0\,4^{\alpha+1}+A_2
 \le (6561+8k_0+A_2)2^{2\alpha}<2^{4\alpha+Z}
\]
for large $Z$, since $k_0,A_2=O(Z)$.

The first
application needs at most $6561+A_1<2^Z$ types.
Put
\[
             P_2=2A_1+2L+I_2+A_2,\quad
             [L_0]=P_2-A_2+2Z,\qquad
             [L_1]=P_2+I_2+2Z .
\]
Here and below $L_0,L_1$ are the copy counts of
Section~\ref{secondnet}. In the first packing,
\eqref{packlayout}--\eqref{packsize} give
\begin{align*}
 [d_0]&\lesssim2A_1+G,\qquad [d_1]\lesssim A_1,\quad
 [d_0+d_1 W]\lesssim A_1+L,\\
 [e],\, [y_2]&\lesssim A_1+G+L .
\end{align*}
Use the right side of \eqref{packsize} as $y_2$, the
size in the second application. More explicitly, write
$J_{\rm pack}=A_1+1$ to distinguish the packing index
from the number $J$ of copies. With the local size
$s_0=K_{\rm net}W(L+1)^3$ and the linear choice
$q=q_{\rm pack}$ just made, take
\begin{align*}
 y_2&=(A_1+2)2^{A_1+1+G}K_{\rm net}W(L+1)^3 q_{\rm pack}^{50},\\
 d_1W&=(A_1+2)2^{A_1+1}W .
\end{align*}

Here $J_{\rm pack}+G\le L$ as required in \eqref{packsize}.
Since $[d_0/(d_1W)]\le A_1+G-L+o(Z)$, we have
$d_0+d_1W\le y_2$. In particular both sides of
\begin{equation}\label{chosencounts}
 [y_2]=A_1+G+L+O(\log Z),\qquad
 [b_x]=T_2+l_2+A_1+L+O(\log Z)
\end{equation}
are controlled independently of how small a circuit
actually computes $E$. In the second packing
\[
 [b']\lesssim A_2+l_2,\qquad
 [m_{\rm coeff}]\lesssim A_2+I_2+l_2+12A_1+10Z,
 \qquad [q_0]\lesssim A_2+I_2 .
\]
Indeed the code bits have logarithm at most
$2A_2+I_2+F+o(Z)$, and $m_{\rm coeff}$ denotes
\eqref{packnorm} for $E'$. These bounds need no
ordinary circuit for $E'$ at the end.

For \eqref{wordreserve} use
$n_1^*=9Y2^{T'}$, $n_2^*=(\alpha+3)^2y_2 2^{T_2}$.
Choose the single-string cutoff in the first application
equal to its batch cutoff $\sigma^{(1)}$. In the second
write $\sigma^{(2)}$ for the batch cutoff and $\sigma_3$
for the single-string cutoff. Set
\begin{align*}
 [\sigma^{(1)}]&=\Omega+G+t-L-A_1,\\
 [\sigma_3]&=2A_1+G+2L+I_2+Z,\\
 [\sigma^{(2)}]&=w_1+2A_1+I_2+2L+t+G
                =\Omega+t+G-2A_2-I_2-l_2 .
\end{align*}
Then $2^{A_1}\sigma^{(1)}=n_1^*/9$, and
\[
 [n_2^*]=P_2+I_2-Z+o(Z),\qquad
 [n_2^*]-A_2-[\sigma_3]=2F-2Z+o(Z).
\]
For the first restriction of \eqref{wordreserve}, the
differences of the logarithms are $Z-O(1)$ and $3Z+o(Z)$,
respectively. Indeed
$[(\alpha+3)^2y_2]+A_2=A_1+I_2+L+A_2-2Z+o(Z)$.
Both initial arity restrictions hold.

To check \eqref{netbudget}, denote $[\!QL_*w\!]$
by $R$ and the logarithms of the two precision
constants $C,C'$ by $P,P'$.
In both applications $L_*=2^{aI}n_*$, and
$s_0,m\le K_{\rm net}w\Lambda(w)$ after fixing
$K_{\rm net}$ sufficiently large. In the second
application \eqref{wordextension} puts each old factor
at one occurrence per site. Its bitwise product uses
$w$ copies of that factor. The number and arity of
the old factors have already entered $n_2^*$.
Consequently for $[w]\in\{L,l_2\}$ we have
\[
 \log_2\frac{w+2s_0+m+3}{w}
 \le \log_2(4+3K_{\rm net}(1+[w])^3)=O(\log Z).
\]
For large $Z$, the floors in \eqref{commontriple}
give $e\ge Cw/(2K_{\rm net})$ and
$\zeta\ge C'w/(2K_{\rm net})$.
In application $j=1,2$ write $H=H^{(j)}$ and
$\sigma=\sigma^{(j)}$. With $Q=1,W_0M$, respectively, we obtain
\[
 R=\begin{cases}
 \Omega+t+G+A_1+O(1),&j=1,\\
 \Omega+t+A_2+I_2-Z+o(Z),&j=2.
 \end{cases}
\]
Since $[c_1]=\Omega+t+23Z$ and $[c_2]=\Omega+t+G+14Z$,
\[
 \max\{R,[c_j],[s]\}\le [H]-Z+o(Z).
\]
Furthermore, up to $o(Z)$,
\[
\begin{array}{c|ccc}
 j & [H]-R & P+[w]+[\sigma]-[H]&
                      P'+[w]+[\sigma]-P-R\\ \hline
 1 & Z& Z&Z\\
 2 & 3Z&G+Z&G+3Z .
\end{array}
\]
As $b=K_{\rm net}Cw$ and $P'\ge P$, it follows that
\[
 \max\left\{
 \frac{c_j+QL_*(w+2s_0+m+3)+s}{H},\,
 \frac{H+2QL_*}{e\sigma},\,
 \frac{H+bQL_*}{\zeta\sigma}
 \right\}\le 2^{-Z+o(Z)}.
\]
This proves \eqref{netbudget} uniformly in the controls
and the entries of the chosen tables.

In the first \eqref{packordinary} the right side with
$MBJ$ copies has logarithm $t+p+G+11Z+1$.
The two terms on the left have logarithms at most
$t+p+G+o(Z)$ and $t+p+G+10Z+o(Z)$.
In the second, the right side with $L_0$ copies has
logarithm $P_2+I_2+2Z+1$. The two terms have logarithms
at most $P_2+I_2-Z+o(Z)$ and $P_2+I_2+Z+o(Z)$,
since $[b_x]\lesssim P_2+l_2+Z$.

For \eqref{packall} the additional $A_2$ in the
left exponent is covered by $[L_1]-[L_0]=A_2+I_2$.
Finally $[\sigma_3 W_1 M]-[\sigma^{(2)}]=Z$.
Thus $2k\sigma^{(2)}\le \sigma_3 W_1 M$ since
$k=e_*I_2=O(Z)$. In particular the first convention
for the exceptional positions works on every starred
tuple. By \eqref{exceptionweight} the second would
use at most $2^{-Z}W_1 M$ such positions. Neither
bound depends on the tested input.

To see the simultaneous allocation, put
$N_u=2^{-u}n_2^*$ and $E_\alpha=z B(\omega_\alpha)/n_2^*$,
using the $z$ of \eqref{roundweight}. For every component,
including an exceptional one, iteration of
\eqref{roundenergy} gives
\[
   \frac{\Phi_u(\omega_\alpha)}{N_u^2}
   \le 2^{-u}8d+2C(1-2^{-u})(1+E_\alpha).
\]
For an ordinary component $E_\alpha\le1$. Indeed, with the weight $z$ of \eqref{roundweight},
\[
 E_\alpha\le
 \frac{2e_*z(2^{I_2}-1)\sigma_3}{n_2^*}
 \le\frac{2^{A_2}\sigma_3}{n_2^*}\le1,
\]
by the choice of $a$ after \eqref{roundenergy}. Write $\mathcal V_j$
for the vertices assigned to scale $j$ in this component.
Since $2^j\le2b_v$ there,
\[
   2^j|\mathcal V_j|
   \le 2\sum_v b_v
   \le 2a(I_2+2)2^{-I_2}n_2^*+2b_x2^{-l_2}
   \le L_0 2^{A_2+1}.
\]
Here $\gamma=2^{I_2}$. Distinct scales use disjoint
groups, so no factor from the number of scales is
needed. At an exceptional component use only the last
scale $A_2+1$, where there are $L_1$ groups and
$|X_{I_2}|\le a n_2^*2^{-I_2}\le L_1$
independently of the lengths. Finally, on the starred
tuple the number of components requiring this allocation
is at most
\[
      2e_* I_2\sigma^{(2)}/\sigma_3
         =2e_* I_2\,2^{-Z} W_1M .
\]
The groups are fixed before the controls. Only the
assignment of components to them uses the marked counts.

\subsection{Bounds for the substitutions}
\sectionopening{In this subsection, we check the control bound \eqref{codebudget}~(\S\ref{twonets}) and add the contributions of the successive substitutions.}

Take $[X]=p+1032\tau$. The control bound of
\eqref{codebudget} holds with a margin $Z-O(1)$, and
$a n_1^*/(2^{I_1}M)=9a2^{p-2Z}\le U_*$. The
quantity $A_*$ in \eqref{codemeta} has logarithm
$\le p+\tau+o(Z)$ by the first packing. The same
bound holds for $K+B(D_*+1)+(C_\psi+1)(B\pi+1)$
with an additional $\tau$ for the explicit address
length. Since $[q_0+10t]\lesssim\tau$ in that
packing, \eqref{codemeta} and \eqref{metasize} follow
from $L>1032\tau$. Lemma~\ref{firstcodeuniform} now gives \eqref{firstcode}.

In the second application choose
\[
 \lambda=P_2+l_2+A_2+I_2+3Z,\qquad
 [X_2]=w_0+5\tau+Z .
\]
Then $\lambda$ meets the bounds before
\eqref{secondgraph}, as $[L_1b']\lesssim\lambda-Z$,
$[n_R]\lesssim P_2+I_2+A_2-Z$. Also
$[W_0n_R]\lesssim\Omega+A_2+I_2-l_2-Z<t$,
proving the remaining conditions of \eqref{excessplaces}.
For the size calculation use the equalities
\begin{align*}
 w_0&=\Omega-P_2-l_2,\qquad
 W_0L_0=W_1L_1=2^{\Omega-A_2-l_2+2Z},\\
 [L'u]&=\Omega+3Z+1 .
\end{align*}

We have $[W_0 b_x]\lesssim\Omega+Z$ and
$[L'b']\lesssim\Omega+2Z$. The first term of
\eqref{secondgraph}, summed over the two blocks,
has logarithm at most
\[
 \Omega-l_2+2Z+1020(A_2+I_2)+o(Z)<\Omega .
\]
Here $\lambda=O(Z)$, while the factor $q_0$ uses the
second packing. The sorting factors in the last term
are polynomial in $Z$. The term $X_2t^4$ has logarithm
$\le\Omega-P_2-l_2+9\tau+Z+O(1)<\Omega$.
Consequently
\[
 [s_2],\, [S_2]\lesssim\Omega+2Z,\qquad
                 [Jd_1W]\lesssim\Omega+Z .
\]
In particular $c+MJd_1W\le c_2$.

Take $d=2l_2$ in \eqref{signspace}.
The coefficient bound gives
$[(D_1+1)m_{\rm coeff}]<2l_2$, while
$[b']\lesssim\tau-Z$ and $[i_*+1]\lesssim10Z$.
Choose $[W_3]=\Omega+4Z-\tau-2u$, so that
$[W_3\,2^{2u}u]=\Omega+4Z$. In particular
\[
 [W_3\,2^{2u}u]-[2L'u]=Z-2,\qquad
 [(i_*+1)(d+1)]\le10Z+o(Z)<\tau-Z .
\]
Together with $2^d=D$ these prove \eqref{signspace}
uniformly for all query indices $p'\le i_*$. The allowance for the last step
is sufficient since
\[
 c+M(Jd_1W+S_2+2(L'u+1))+s\le H^{(2)} .
\]
The fixed entries of the lists are constants in the argument
map of \eqref{presum}.  They enter the length of the lists
in \eqref{dictlimits}.  The local circuit and the sum of the
auxiliary bit count and the log norm per site are bounded,
respectively, by
\[
 Jd_1W+s_2+10(L'u+1),\qquad Jd_1W+S_2+2L'u+1 .
\]
Both are $O(2^{\Omega+3Z})$ since $[L'u]=\Omega+3Z+1$.

Collecting the preliminary substitutions, their size,
auxiliary bits plus log norm per site, and advice
are bounded respectively by
\begin{equation}\label{costcollected}
        2^{\Omega+4Z},\quad 2^{\Omega+4Z},\quad X_2t^2 .
\end{equation}
In particular one may take $m=2^{\Omega+4Z}$ in the
first comparison of \eqref{cellpair}.

For the final interval set
\begin{align*}
 [v_0]&=\Omega,\quad [v]=\Omega+5Z,\quad
 [C_0]=23Z,\quad [C'_0]=24Z,\quad [n_b]=73Z,\\
 [z]&=[\lambda_{\rm dict}]=Z,\qquad
                           [k_{\rm dict}]=74Z .
\end{align*}
Here $n_b$ denotes $n$ in \eqref{boxenv} and
$k_{\rm dict}$ denotes $k_0$ in \eqref{dictlimits}.
The cubic threshold uses $73>3\cdot24$, the height
bound uses $23>22$, and $\Delta=Mv_0$.
This proves \eqref{boxenv}, since
\[
 [256Ch/(C_0v_0M)]=-Z+O(1),\qquad
 [(C_0+C'_0+5)n_b]=97Z+o(1)<2l_2 .
\]
Also $n_b\le t$ and $32(x+2)(C_0+5)\le C'_0$.
In particular, for the fixed $C,x$ we have
\[
 C_0\ge512C^2,\qquad
 \frac{C'_0}{C_0+5}\ge 2^{Z-1}\ge256C^2(x+2)
\]
for all sufficiently large $Z$.

The two length conditions of \eqref{cycleconditions}
are imposed at the individual uses of the common square table.
In Lemma~\ref{pairglobalbound}, writing $L_*$ for the local
number of divisions and $u_{\rm pair}$ for the vector length,
the final block has length
\[
 w=n_b\left\lceil\frac{u_{\rm pair}}{n_bx^{L_*}}\right\rceil,
 \qquad u_{\rm pair}\le x^{L_*}w\le2u_{\rm pair}.
\]
Indeed $x^{L_*}\le x t^{\log_2 x}$ and
$u_{\rm pair}\ge(3t)^{C_2}$ with $C_2$ sufficiently large.
Thus $w\ge t^5\ge48n_b$ and $n_b\mid w$, also for every
larger length obtained by multiplying by a power of $x$.
In \eqref{dictgrowth} the initial $w$ is a multiple of
$n_b$ exceeding $(5C+48)d$, where $d\ge n_b$.
Each subsequent length $u_{j+1}$ is a multiple of $n_b$
and at least $48n_b$ by the same construction.
For the second factor of \eqref{packetsort} use
$w_2=x^{l-L_2}n_b(C'+1)(7t)^5 b$, which also satisfies
both requirements.

The two calls to \eqref{globalpairlimits}
have local address length $2t$ and parameters
\[
\begin{array}{c|cc}
 & N & u_{\rm pair}\\ \hline
 \text{cell} & Jd_1+\pi+R_*+2U_*+A & W\\
 \text{exceptional copies} & W_0+W_1 & n_R+b_x .
\end{array}
\]
In the first line $[Jd_1W]=\Omega+Z+O(\log Z)$ and
the other records contribute $O(2^\Omega)$ bits.
In the second, \eqref{chosencounts} gives
$[W_0b_x]=\Omega+Z+O(\log Z)$, while $W_1\le W_0$
and $[W_0n_R]<\Omega$.

Thus in both lines
\begin{align*}
 C_2[3t]&<L\le [u_{\rm pair}]=O(Z),\\
 [Nu_{\rm pair}]&\le\Omega+Z+O(\log Z),\\
 \lfloor3t/4\rfloor+C_2+[u_{\rm pair}]
    &\le 3\Omega/4+O(Z)<[v].
\end{align*}
The remaining two bounds follow from $v/v_0=2^{5Z}$
and $[M/v]=G+A_1+L-4Z$. The table uses
$k=u$ and $2\tau<e_0 Z$. In \eqref{dictlimits} the
large padding expression has logarithm
\[
       \lfloor t/2\rfloor+2u+2^{74Z}+C_4[t]
                       =7u+o(u)<\Omega .
\]
Put $l_{\rm dict}=3+\lfloor\log_2t\rfloor=O(Z)$.
The remaining bounds in \eqref{dictlimits} follow from
\begin{align*}
 [W_3\,2^{2u}(u+1)]&=\Omega+4Z+\log_2(1+1/u)<[v],\\
 C_4(n_b+l_{\rm dict}^2)&=O(2^{73Z})<k_{\rm dict},\\
 C_4[l_{\rm dict}]&=O(\log Z)<[\lambda_{\rm dict}],\\
 [z^2\lambda_{\rm dict}v]&=\Omega+8Z<t .
\end{align*}
Here $u\le t$, $z\ge C_4$ and $v/v_0=2^{5Z}\ge C_4$
for all sufficiently large $Z$.

Apply Lemma~\ref{pairglobalbound} twice and Lemma~\ref{dictionaryreplacement} once,
using
$k_2=6(1+\lfloor\log_2 t\rfloor)+\lambda_{\rm dict}$.
Together with \eqref{costcollected} the bounds are
\begin{align*}
 [m']&\lesssim\Omega+8Z,&
 [s_B]&\lesssim\Omega+156Z,\\
 [\alpha_B]&\le\Omega-L+12\tau,&
 [\text{face bits per site}]&\lesssim\Omega+8Z .
\end{align*}
In \eqref{globalbox} and \eqref{dictbox} the factor
$K$ is the fixed constant of Lemma~\ref{cyclewordtriple}
for width $x+1$. Denote it here by $K_{\rm sq}$ to
distinguish it from the code length. Thus
\[
 [z^2\lambda_{\rm dict} K_{\rm sq}v(k_{\rm dict}+1)^2]
              =\Omega+(8+2\cdot74)Z+O(1).
\]
Indeed the global vectors have $\Lambda=O(Z^3)$.
The three argument maps use the same auxiliary indices,
so count their preliminary advice in \eqref{costcollected}
once. Since $b_x\ge W$ by \eqref{chosencounts},
\[
 \begin{aligned}
 \alpha_B
 &\le X_2t^2+
 \left(\left\lfloor v/W\right\rfloor+
       \left\lfloor v/(n_R+b_x)\right\rfloor\right)(3t)^{11}\\
 &\le X_2t^2+2(v/W)(3t)^{11}.
 \end{aligned}
\]
Using $w_0=\Omega-2L-2A_1-I_2-A_2-l_2$ gives
\[
 \begin{aligned}
 [X_2t^2]&\le\Omega-2L-l_2+7\tau+Z+O(1),\\
 [2(v/W)(3t)^{11}]&\le\Omega-L+11\tau+5Z+O(1).
 \end{aligned}
\]
Both are below $\Omega-L+12\tau-1$ for large $Z$.
Write $f$ for the number of face bits per site before padding
and $f_*=(B-1)\pi 2^l$. Then
\[
 \log_2(1+f)\le\Omega+8Z+o(Z),\qquad
 \log_2 f_*=\Omega+10Z-1+o(1).
\]
For each of the $f_*-f$ additional positions insert the
factor $\mathbf1_{a_i=b_i}$. This adds at most $O(f_*)$
factors per site, with no advice or summed bits, and does
not increase the norm at fixed faces. In the last operation
of Section~\ref{corralg} use the identity on the old
arguments with this product as coefficient. The factor
$2^{M(f_*-f)}$ in the test ranks is precisely the increase
in the cardinality of the face set. Thus the augmented
size and the required correction estimate hold on the
whole face set.

\subsection{Closing the contradiction}
\sectionopening{In this subsection, we sum the truncation errors in \eqref{endpointprecision} and verify the hypotheses of Proposition~\ref{diagonalcontradiction}.}

For Section~\ref{diagonalarg} set
\[
 [g]=\Omega+t+11Z,\quad [m_3]=\Omega+t+9Z,\quad
                         [m_1]=\Omega+t+G+2Z .
\]
Since $[K]=p+A_1+G+Z<\Omega-Z$ and
$[(R_*+U_*+A)W]=\Omega-Z+\log_2 3$,
\[
       \gamma_0=o(\Delta),\qquad
       n=MB\pi2^l=2^{\Omega+t+10Z-1}.
\]
Here $n$ is the state exponent again. Thus $g$ covers
$\gamma_0+n$. Also $[h/D]=\Omega+t+22Z-2l_2+o(1)$,
and $[J(d_1W+e)]\lesssim\Omega+G+Z$.

It follows that $c_1,m_3,m_1$ cover the stated norms.
For the tests,
\begin{align*}
 [(B+2)(g+m_1)]&\lesssim\Omega+t+G+12Z<[c],\\
 [(B+3)(g+m_3)+s]&\lesssim\Omega+t+21Z<[h] .
\end{align*}
In particular $(B+2)(g+m_3)+Mm'+s\le h$ as required
by \eqref{facechange}. This completes the comparison
\eqref{cellpair}. Indeed, in
the calculation following \eqref{facechange} take
$d=3$, with the original pairs, \eqref{secondpaired}
and \eqref{signlook}, in this order. Use
\[
 \kappa_1=\kappa_2=3(1+\lfloor\log_2t\rfloor),
 \qquad \kappa_3=\lambda_{\rm dict}.
\]

\proofstep{The same cells for all codes}
We spell out how the two tests use these bounds.
First fix all the tables of \eqref{commontriple} at
the first $k_0$ indices after zero. Use all $3^8$
ternary signs, including those absent from a particular
circuit. In \eqref{squarecuts} include both placements,
and in the translation construction include every
translation and vertex of the fixed group.

For each new index take both side
functions of each of the four entries in each of
the two lines of \eqref{squarecuts}, and all three
local functions at every vertex for every translation.
For the group of order $h_*$ and its $d_2$ generators
this uses at most $16+3h_*^2$ functions per index.
A side has at most $8+8$ word arguments. A translation
factor has at most
\[
       2\beta+2d_2\max(6,2\beta h_*)
\]
word arguments, counting the two orientations
separately. A pinned word is supplied by number zero.
The bitwise ternary functions include equality, the
zero function and the unit. Include the old switched
tables with their $4^{a_0+1}$ unary choices whenever
present. Thus we may take $a$ to dominate the two
arity bounds and $e_*(16+3h_*^2)$ before fixing
the scales of Section~\ref{balance}. Every position
shift is in the argument data of the code. None of
these choices uses the old circuit.

The list
of local functions of Section~\ref{worditeration} is now
fixed. The choices of grouping, paths
and permutations for a circuit determine registers,
argument shifts and function numbers in \eqref{packlayout}.
They require no change of a function. Thus even the
values of $E$ on arbitrary code strings are fixed
before the circuit. The tests of \eqref{firstcode}
only use the resulting codes for valid controls.

In a cell let $z$ denote all its input data, before
specifying owners or a routing. Put $i=i_0+jk_1$,
$p'=i+k$ and $i'=i_*+1+jk_2$. The three predicates
left in Section~\ref{twonets} are denoted by $g_1,g_2,g_3$
in their order there. With $G_*=\prod_{\nu=1}^3g_\nu$,
the two expressions required for this cell have the form
\[
 \begin{split}
 F_j(z)&=\sum_\xi D_j(z,\xi)\,G_*(R_j(z,\xi)),\\
 B_j(z,a,b)&=\sum_\xi D_j(z,\xi)\,
                        B_{G_*}(R_j(z,\xi),a,b).
 \end{split}
\]
Here $B_{G_*}$ includes equality on the spare face bits.
The same $\xi$ includes the slot assignments, the controls,
extra records, inputs to $E'$ and digit assignments.
The factor $D_j$ is the product of the local checks,
signs and exponent factors, with indices below
$p'+1=i+k_1$. In particular the table defining each
digit of $E'$ occurs as constant data of $R_j$.
The function giving the digit from the full argument
of $E'$ and the exponent fields is fixed before $P$.
Its replies may vary with the query, including the
code bits in that argument.

For the first test, moving the slot assignments and $g_1$
into the test contributes $MJd_1W$ in the logarithm.
Use \eqref{batchtest} with $MW_0$ components, then
the exact exceptional assignment of \eqref{secondpaired}.
In \eqref{adaptiveproduct} the set $S_y$ here runs over
all $M$ sites and all $W_0$ copies at each site. Thus
the two bounds on $|A|,|B|$ are precisely the ones used
in \eqref{excessplaces}.

At this point move the local checks, their exposed
variables and $g_2$ into the test as well. The
logarithmic allowance at $p'$ is at most
$c+M(Jd_1W+S_2)$. Thus \eqref{signlook} applies,
giving $F_j$ with total error at most $(2k+1)2^{-s}$
and zero correction. This test does not constrain
the sum of the marks on each component separately.

In fact use \eqref{dictionaryprefix} at $p'=i+k$
after the first two predicates and all earlier
weights have entered the test. For fixed arguments
of the queries this test uses no variable at $p'$.
The local weights have integer coefficients. Thus
the last substitution contributes no error, and
the bound for the first comparison is $2k/2^s$.
This argument concerns $F_j$ on its entire record
space, before restricting the arguments by any code.
It does not apply to $B_j$, where the table
test will itself be replaced.

For the second test write $c_*=(B+2)(g+m_3)$. Put
$m_0=\ell=Jd_1W+S_2+2L'u+1$. The three auxiliary
strings require $Jd_1W+S_2+L'u+1$ bits per site and the
sign tables contribute at most $L'uM$ to the logarithm.
Apply \eqref{unpairedcost} before imposing any of the
three predicates. Include the slot assignments and the digit
assignments by their full bit counts. Thus
\[
 \sup_z\sum_\xi\|D_j(z,\xi)\|_D\le 2^{M\ell}.
\]
For a test $L$ on this cell the induced test on $G_*$ is
\[
 \widetilde L(x,y,v,a,b)=
     \sum_{z,\xi:\ R_j(z,\xi)=v}
          L(x,y,z,a,b)D_j(z,\xi).
\]

Write the two factorizations as
\[
 L=\sum_{\nu\le q}l_\nu(x,a)r_\nu(y,z,b)
  =\sum_{\nu\le q}l'_\nu(x,z,a)r'_\nu(y,b).
\]
For $\mathcal I_v=\{(z,\xi):R_j(z,\xi)=v\}$ we have
\[
 \begin{aligned}
 \widetilde L&=\sum_{\nu\le q}l_\nu(x,a)
   \sum_{\mathcal I_v}D_j(z,\xi)r_\nu(y,z,b)\\
 &=\sum_{\nu\le q}\left(\sum_{\mathcal I_v}
      D_j(z,\xi)l'_\nu(x,z,a)\right)r'_\nu(y,b).
 \end{aligned}
\]
Thus both ranks are at most $q$. The sets $\mathcal I_v$
partition all assignments, including those rejected by
the three predicates. Hence
\[
 \sum_{v,a,b}\|\widetilde L(x,y,v,a,b)\|_D
 \le \sum_{z,a,b}\|L(x,y,z,a,b)\|_D
                   \sum_\xi\|D_j(z,\xi)\|_D
 \le 2^{c_*+M\ell}.
\]
Every coefficient uses indices below
$i'$ and the new allowance is $c_*+M\ell$.
If $m_{G_*}$ is the sum of the three replacement norm
bounds, our choice of $m'$ covers $\ell+m_{G_*}$.
Consequently
\[
 c_*+M\ell+Mm_{G_*}+s\le h.
\]
This proves the second comparison with the stated
correction rank, even when the test involves the
earlier cell outputs. All these constructions take
place on the full record spaces. The choice of a
code subsequently fixes the maps into those spaces.

It remains to check that all these circuits can be
used in the same diagonal test. The final tables are
the signed exponent tables of \eqref{signlook} and
the fixed square table of Section~\ref{wordcycle} at the
indices of the last interval. Pad the arguments
disjointly, obtaining arity at most $d_{\rm sign}+1+8n_b+8$,
where $d_{\rm sign}=2l_2$ and $n_b=2^{73Z}$. All exponents have
absolute value at most $D$. For a given $j$ the map $v\mapsto z_j^{v-2^{d_{\rm sign}}}$
is the same at every occurrence in every cell. The digits
of the coefficients of $E'$ occur only as fixed bits of
the lists supplied to \eqref{signlook}. Hence they require
no further exponent functions. At each index of the last
interval the same square table serves all the word lengths
by Lemma~\ref{cyclewordtriple}. Thus at most $2r$ tables
suffice, with $\log_2 r=11Z+o(1)$.

Writing $\mathcal A$ for this family and $a$ for the
padded arity, we obtain
\[
 \log_2|\mathcal A|+a
 \le 11Z+o(Z)+2l_2+9+8\cdot2^{73Z}<2^{74Z},
 \qquad 1+[D]<2^{74Z}.
\]
Hence in \eqref{integereval} take $b=2^{74Z}$ and $w=3t$. By \eqref{metatotal},
\[
 \begin{aligned}
 [\alpha_0+t]&=[3Xt^2+B\alpha_B+t]\\
 &\le\Omega-L+1035\tau<\Omega-Z=[WA],\\
 [s_0]&\lesssim\Omega+166Z .
 \end{aligned}
\]
Indeed $[Xt^4]\le p+1036\tau+O(1)$,
$[Bs_B]\lesssim\Omega+166Z$ and the routing term has
logarithm at most $\Omega+54Z+o(Z)$.
As $b=o(\Omega)$, we get
\[
 [S_0]\lesssim\Omega+388Z,\qquad
 [(S_0+1)2^{b+t}+D]<3t,\qquad
                [S_0(b+1)]\lesssim\Omega+462Z .
\]
All heights are below $2^{3t}$.

To retain the constants in \eqref{diagbudget}, enlarge
$s_0$ to $2^{\Omega+167Z}$.  Since $b\le\Omega/2$
and $b+1\le2b$, we obtain
\[
 S_0(b+1)
 =10^5(s_0+2^b)(b+1)^4
 \le 32\cdot10^5\,2^{\Omega+(167+4\cdot74)Z}.
\]
With this enlarged value the definition of $S_0$ gives
\[
 \log_2 S_0\le\Omega+389Z+O(1),\qquad
 \log_2\big((S_0+1)2^{b+t}+D\big)
 \le\Omega+389Z+b+t+O(1)<3t.
\]
Thus \eqref{integereval} still applies with $w=3t$.

For large $Z$ we have $r\le2^{11Z+1}\le t$, $w=3t$,
and $W(B\pi+A)=2^{\Omega+10Z}+2^{\Omega-Z}$.
Consequently
\[
 r(t+r+1)(w+r+1)+h_0+W(B\pi+A)+t
 \le 15rt^2+2^{\Omega+22Z+2}
 \le 2^{\Omega+23Z}.
\]
The ratio of the required size in \eqref{diagbudget}
to $Y$ is therefore at most
\[
 10^7\bigl(32\cdot10^5\,2^{-Z}+2^{-441Z}\bigr)<1
\]
for sufficiently large $Z$.  This gives \eqref{diagcode}
with the same $Y$ as in \eqref{firstcode}.

\proofstep{The total error}
The error accumulated in Section~\ref{diagonalarg} is at most
\begin{equation}\label{endpointprecision}
 \frac{2k_0+2Bk+1+2Bk_2}{2^s}
       =\frac{2r-2B-3}{2^s}<\frac{2r}{2^s}.
\end{equation}
Indeed \eqref{dictionaryprefix} applies with the
other cells held fixed in the first $B$ tests,
and the passage from $i_*$ to $i_*+1$ still contributes
$2^{-s}$. The last $B$ tests use the full matrices
on the same advice with the same bounds on the corrections.

\proofstep{The rank contradiction}
Since $\Delta=M2^\Omega$ and $p=\Omega-L$, we have
\[
 \frac{\gamma_0}{\Delta}
   =2^{A_1+G+Z-L}+3\cdot2^{-Z}=o(1),\qquad
 \frac{s}{n}=2^{Z+1}.
\]
Moreover $k_0,k_1=O(Z)$, $k_2=2^Z+O(Z)$, whence
$r=2+k_0+B(k_1+k_2)=2^{11Z}(1+o(1))$.
Thus $s-n>6+\log_2 r$ for large $Z$.
Since $[D]=O(Z)$, $[h],[n]=O(t)$ and
$\log_2(rt)=O(Z)$, we obtain
\[
 \log_2\!\big(4r(2Dh+1)^r 2^{\gamma_0}(h+r+n+9)\big)
 =\gamma_0+O(rt+t)=o(2^{\Omega+t})=o(\Delta).
\]
Both inequalities in \eqref{termineq} therefore hold
at the same $Z$.
By Proposition~\ref{diagonalcontradiction} the circuit
comparisons constructed from these tables contradict
\eqref{terminalrank}. For each sufficiently large $Z$
it therefore suffices to test the finite list of
approximations specified in Section~\ref{crossconclusion}.
We deduce \eqref{crossingineq} there.

\proofstep{Margins in the two substitutions}
Here is a way of keeping track of the errors in these
logarithmic comparisons. At the chosen scales put
\[
 u_1=A_1-466Z,\quad u_2=A_2-486Z-24A_1,\quad
 u_3=L-1040\tau,\quad u_4=\Omega-16L .
\]
These are nonnegative for all sufficiently large $Z$.
Indeed $I_2=486Z+24A_1$ and $\Omega/L\to\infty$.
All five quantities $Z,A_1,A_2,L,\Omega$ are linear
forms with nonnegative coefficients in $Z,u_1,\ldots,u_4$,
by successive substitution. A difference with nonnegative
coefficients and coefficient at least one on $Z$ absorbs
an $O(\log(2Z))$ error. This error covers fixed powers
of the linear parameters. For powers of $t$ one must
first include $\tau$ per factor.

For example the two ordinary packing inequalities
have the following leading logarithms, omitting the
common fixed factors. The entries in the last two
columns are the differences of the first column
from the respective terms on the left, in the
order of \eqref{packordinary}.
\[
\begin{array}{c|cc}
 \text{size bound}&\text{margin on vertices}&
                    \text{margin on external words}\\ \hline
 t+p+G+11Z&11Z&Z\\
 P_2+I_2+2Z&3Z&Z
\end{array}
\]
Here the external counts are $W(B\pi+A)2^{T'}$
and $b_x2^{-l_2}$, respectively. In the second
packing the number of available positions for arbitrary strings has
leading logarithm $[L_1]+A_2$ and the demand has
$A_2+P_2+I_2-Z$, again leaving $3Z$.
In contrast the first single-string restriction
involving $\sigma^{(1)}$ has no linear margin.
Retaining the multiplier in $n_1^*$ gives the exact
ratio $2^{A_1}\sigma^{(1)}/n_1^*=1/9$.

For the second assignment graph and the paired
records the following differences suffice:
\begin{align*}
 \Omega-\big(w_0+[L_0]+A_2+1020(A_2+I_2)\big)
    &=A_2+I_2-2Z,\\
 4[v]-3t-4(P_2+l_2+Z)
    &=\Omega-11L-3G-11A_1\\
    &\quad -4(I_2+A_2+l_2)+13Z .
\end{align*}
In the first line one may replace $w_0+[L_0]$ by
$w_1+[L_1]$. For the second, $P_2+l_2+Z$ bounds
the leading logarithms of $W,b_x,n_R$ and the
right side is at least $Z$ by the preceding
substitution. The factors $2^{b}$ in the final
evaluation and $2^{k_{\rm dict}}$ in the table
are accounted for separately. For example, eventually
\[
 b\le\Omega/2,\qquad
k_{\rm dict}+C_4[t]\le\Omega/10.
\]
With the enlarged allowance $s_0=2^{\Omega+167Z}$ we have
$[S_0]\le\Omega+389Z+O(1)$.  Thus
\[
 [(S_0+1)2^{b+t}+D]\le
 \Omega+389Z+\Omega/2+t+O(1)<3t-Z ,
\]
whereas the logarithm in the table estimate is at most
$t/2+3\Omega/10<[v]-Z$ for large $Z$.

\subsection{The four-variable bound at a single size}
\sectionopening{In this subsection, we count the possible positions of the exceptional slots to derive \eqref{crossbudget} at a single size.}

We can retain a single size throughout the local calculation.
The key is to count the positions of the exceptional
slots according to their actual number. Write
$H_2(s)=-s\log_2 s-(1-s)\log_2(1-s)$.

We first improve the three-edge construction of
Section~\ref{cross1}.

\additionalresult
\begin{lemma}[The diagonal tensor on a cycle]\label{diagonalcyclechoices}
For $R\ge1$ choices one can realize
the four-leg diagonal $D_{\{0,1,2,3\}}(R)$ on a cycle
by zero-one maps, with edge alphabet sizes $m_i$ satisfying
\begin{equation}\label{cyclechoice}
 2\log_2 R\le\sum_{i=0}^3\log_2 m_i
             \le 2\log_2 R+O\big(\sqrt{\log_2(2R)}\big).
\end{equation}
The lower bound holds even for rational maps.
\end{lemma}
\begin{proof}
At vertex $i$ the flattening has rank $R$. With the
edge indices taken modulo four, we obtain
\[
 R\le m_{i-1}m_i\quad(0\le i<4)
 \quad\Longrightarrow\quad R^4\le\prod_{i=0}^3m_i^2.
\]
This proves the lower bound for the diagonal itself.

We adapt Behrend's sphere construction~\cite{behrend} to the
equation $a_0+a_1+a_2=3a_3$. Put
\[
 d=\left\lceil\sqrt{\tfrac12\log_2 R}\right\rceil+3,
 \qquad b=2^d,\quad B=3b,\quad M=B^d .
\]
Among vectors in $\{0,\ldots,b-1\}^d$ some squared
Euclidean norm occurs at least $b^d/(1+db^2)$ times.
Regard those vectors as base $B$ integers and call the
resulting set $S$. Then
\[
     a_0+a_1+a_2=3a_3,\quad a_i\in S
        \quad\Longrightarrow\quad a_0=a_1=a_2=a_3 .
\]
There are no carries.

For the digit vectors $v_i$,
\[
 \sum_{i<3}|v_i-v_3|^2=\sum_{i<3}|v_i|^2-3|v_3|^2=0.
\]
Also $M|S|\ge 2^{2d^2-2d}/(d+1)\ge R$, since
$\log_2(d+1)\le d$ and $2(d-3)^2\ge\log_2 R$.
Select $R$ distinct pairs $(x,a)$ in
$\{0,\ldots,M-1\}\times S$. For each selected pair
place on the successive edges the four letters
\[
                   x,\quad x+a,\quad x+2a,\quad x+3a .
\]
At a vertex accept the ordered pair of incident letters
precisely if it occurs in this list, and output the
corresponding choice. Two consecutive letters determine
the pair, including at the last vertex where the
decrease is $3a$.

In a consistent circuit the three
increases sum to the final decrease, so all four
slopes agree. The starting values then agree as well.
Every constant choice has just one filling. This proves
the diagonal identity and \eqref{cyclechoice}, since
$m_i=4M$ suffices and $4\log_2(4M)=4d^2+O(d)$.
Tensoring the letters with the old edge indices now
allows the maps at all vertices to be selected jointly.

More explicitly let $i$ index the chosen pairs $(x_i,a_i)$.
If the four local choices are $i,j,k,l$, the tests on
the shared letters are
\[
 x_i+a_i=x_j+a_j,\quad x_j+2a_j=x_k+2a_k,\quad
 x_k+3a_k=x_l+3a_l,\quad x_l=x_i .
\]
Write $\chi(i,j,k,l)$ for their indicator. Adding the
equations gives $a_i+a_j+a_k=3a_l$, whence
$a_i=a_j=a_k=a_l$ and $x_i=x_j=x_k=x_l$.
For any array $F$ we therefore have
\begin{equation}\label{cellselector}
 \sum_{i,j,k,l}\chi(i,j,k,l) F(i,j,k,l)
       =\sum_i F(i,i,i,i).
\end{equation}
In particular the four maps can be tested with the
ordinary edge indices and all exterior letters fixed.
\end{proof}\endgroup

\begin{proposition}[The crossing inequality at a fixed size]\label{onesizecross}
Suppose there exists a cubic valuation on the Euclidean plane
with pair distances equal to Euclidean distances. Then
\eqref{crossingineq} holds with $\delta=2/5$, $C=1106$
for every integer $n\ge1$. For any
$0<\delta<\sqrt2-1$ the same conclusion holds with
an integer $C=C(\delta)$.
More generally let $u\ge1$ be one size, $C>4$ an integer
and $1\le J\le2^{u/2}$. If an approximation at size $u$
violates \eqref{crossingineq}, then for $0<s<1/2$ one has
\begin{equation}\label{crossbudget}
 (C+2)s>4+u^{-1}\log_2(J+2)
 \quad\Longrightarrow\quad
 2u+2\log_2 J+2us+2(H_2(s)+s)\ge2\sqrt2\,u .
\end{equation}
\end{proposition}
\begin{proof}
\proofstep{One denominator bound for all entries}
Fix such an approximation and write $r=Cu$.

For each
summand let $c_j$ be the integer array before division
by $2^{h_j}$. Its four edge sizes have product
$2^{2l_j+2(u-l_j)}=2^{2u}$, so $|c_j|\le 2^{2u}$
entrywise. We may take
\begin{equation}\label{crosscutoff}
 h_j\le H\le 2r+Jg_0,\qquad
           g_0=2u+\lceil\log_2 J\rceil .
\end{equation}
Indeed among the $J+1$ disjoint intervals
$(H,H+g_0]$ with $H=2r+ig_0$, $0\le i\le J$,
one contains no $h_j$. Use this $H$ on the whole
tensor.

Fix an entry $x$, and let $m_0(x)$ be an
integer in the assumed approximation. Put
\[
 R_H(x)=2^{H-r}X_u(x)-2^H m_0(x)
           -\sum_{h_j\le H}2^{H-h_j}c_j(x).
\]
Then
\[
 |R_H(x)|\le 2^{H-2r}
          +2^{-g_0-1}\sum_{h_j>H}|c_j(x)|
       \le 2^{H-2r}+\tfrac12 .
\]
Both $R_H(x)$ and $2^{H-2r}$ are integers. Therefore
$|R_H(x)|\le 2^{H-2r}$ even at the boundary of the
allowed error. Replace each summand above the cutoff
by a zero map with $h_j=H$, keeping $J$ fixed. The retained summands use
their original edge sizes and maps. In particular no
choice was made separately on different bits of $x$.

\proofstep{Rescaling all the summands}
Choose an integral array $m_0$ so that
\[
 \left|2^{-r}X_u-\sum_j2^{-h_j}c_j-m_0\right|\le2^{-2r}.
\]
For the decomposition $X_u=L_0+L_1+L_2$ take
\begin{align*}
 L_0&=\sum_{h_j\ge r}2^{r-h_j}c_j,\qquad
 L_2=2^r m_0+\sum_{h_j<r}2^{r-h_j}c_j,\\
 L_1&=X_u-L_0-L_2 .
\end{align*}
Thus $L_2$ is even, including when a summand has
$h_j=r-1$. A term with $h_j=r$ stays in $L_0$.
The split is the same at every entry. We have
\[
 \|L_1\|_\infty\le 2^{-Cu},\qquad
 \|L_0\|_\infty\le 2^{2u}J,\qquad
 \|L_2\|_\infty\le 2^{2u}J+2\le 2^{3u}.
\]
For the last inequality use $J=1$ at $u=1$ and
$J\le2^{u/2}$ at $u\ge2$.

\proofstep{The two truncations at a fixed boundary}
Choose $\alpha,\beta>0$ with $\alpha+\beta=s$ and
\[
        \nu=(C+2)u\alpha-4u-\log_2(J+2)-u\beta>0 .
\]
This is possible by taking $\beta$ sufficiently small.
Repeat the grid construction of Section~\ref{cross1} with an
arbitrary fixed integer side $\kappa\ge100$. The rounding
proof of \eqref{gridplace} applies unchanged for this side.
Take $k$ copies of the grid of side $g=\kappa h$ cells,
with $h,k\ge1$ integral. In every copy orient the four
legs in the order north, east, south, west.

For each
pair of opposite unit intervals index the two sets of
boundary letters in the same order by
$\{1,\ldots,h\}\times\{1,\ldots,k\}$, using the transverse
coordinate and the copy number. Retain the same initial
segment of length $m\le hk$ at both ends and pin both
letters of each discarded pair to zero.

With $A$ as in
Section~\ref{cross1}, the contraction of the $X_u$ is
then $A^m$. Indeed each horizontal or vertical line in a copy
propagates its letter unchanged. Hence an assignment
exists precisely for matching ends, and then is unique.

With $N=kg^2$ slots put
\[
 a=\lfloor\alpha N\rfloor,\qquad d=\lfloor\beta N\rfloor.
\]
Round the fractional part
of the multiplier down to $b/2^d$.

Fix the boundary letters and one assignment of the
internal letters. At slot $i$ write
$x_i=y_i+e_i+2z_i$ for the corresponding entries of
$X_u=L_0+L_1+L_2$. Both $x_i$ and $z_i$ are integers.
For the whole list let
\[
 I_d=\sum_{|B|<d}
       \prod_{i\in B}2z_i\prod_{i\notin B}(x_i-2z_i).
\]
Then $\prod_i x_i-I_d\in 2^d\Z$. In $I_d$ expand
$x_i-2z_i=y_i+e_i$ and retain only the terms with
fewer than $a$ occurrences of $e_i$, obtaining $P_{a,d}$.
For $t,w\ge1$,
\[
 t^a|I_d-P_{a,d}|
 \le w^d\prod_i\left(|y_i|+t|e_i|+w^{-1}|2z_i|\right).
\]
Indeed, if $A$ is the set of slots at which $e_i$
is selected, a discarded term has weight
$t^{|A|}w^{-|B|}\ge t^a w^{-d}$ in the product.
Take $t=2^{(C+2)u}$ and $w=2^u$. Each factor is at
most $2^{2u}(J+2)$.

For the multiplier $\theta$ write $\theta=\lfloor\theta\rfloor+2^{-d}b+\eta$,
where $b=\lfloor2^d(\theta-\lfloor\theta\rfloor)\rfloor$
and $0\le\eta<2^{-d}$. For a fixed boundary let
$X=\sum_{\rm internal}\prod_i x_i\in\{0,1\}$.
Then
\[
 \theta X-2^{-d}b\sum_{\rm internal}P_{a,d}
 \equiv \eta X+2^{-d}b\sum_{\rm internal}(I_d-P_{a,d})
 \pmod{\Z},
\]
since $\prod_i x_i-I_d\in2^d\Z$ on each assignment.
Only the second term requires the count of internal assignments.
For $d=0$ one has $b=0$, and for $a=0$ the retained sum is empty.

There are $g(g-1)$ shared sides in each direction per
copy, where $g=\kappa h$. Thus the sum over internal
assignments has $2^{2ukg(g-1)}\le 2^{2uN}$ terms.
The integer removed after multiplication by $b/2^d$
may depend on the boundary. The retained expression
uses the same two cutoffs for every boundary. Since
the contracted target has entries zero or one, the
total error modulo integers, including rounding, is
at most
\[
 2^{-d}+2^{2uN} w^d t^{-a}\big(2^{2u}(J+2)\big)^N
 \le 2^{1-\beta N}+2^{(C+2)u-\nu N}.
\]
In every retained product the sets of the two kinds of
exceptions are disjoint, of sizes $<a$ and $<d$.
Their union therefore has size at most $sN$.
This restriction is on the entire product before the
slots are grouped by cell.

\proofstep{The contribution of the retained terms}
Index the cells by $j$. At each ordinary slot $\tau$
choose a summand $i(\tau)$ of $L_0$ with $h_{i(\tau)}\ge r$,
counting equal terms with distinct indices separately.
Let $l_{i(\tau)}$ be its width on each of $01,23$ in
\eqref{cycletensor}. For each cell $j$ record
\[
 n_{j,i}=\#\{\text{slots of type }L_i\text{ in cell }j\}
 \quad(0\le i\le2),\qquad
 P_j=\sum_{\tau\ \text{ordinary in cell }j}l_{i(\tau)}.
\]
Admit only lists with
\[
 \sum_i n_{j,i}=k,\qquad
 \sum_j n_{j,1}<a,\qquad \sum_j n_{j,2}<d .
\]
After fixing a list, the
choices at the cells form a Cartesian product. Indeed the
two global inequalities depend only on the counts. For
fixed boundary and shared letters the sum of the products
over this Cartesian product is the product of the local
sums. Now sum the shared letters. This order imposes both
cutoffs exactly, with no factor for permuting the slots.

Put $f_j=n_{j,1}+n_{j,2}$. The widths in \eqref{cycletensor}
on the complementary edges sum to $Q_j=u(k-f_j)-P_j$. For both exceptional types use
the path $2,1,0,3$. For external letters $x_0,\ldots,x_3$
the unique admissible internal tuple is
\[
 (y_{01},y_{12},y_{23},y_{30})
       =((x_2,x_1),x_2,\varnothing,x_3).
\]
Vertices $2,3$ impose $y_{12}=x_2$, $y_{30}=x_3$.
Vertex $1$ imposes $y_{01}=(y_{12},x_1)$. Vertex $0$ can
therefore evaluate $L_1$ or $L_2$ using $x_0,y_{01},y_{30}$.
The empty word has length zero.
On the edges $01,12,23,30$ the numbers of bits are
respectively
\[
       P_j+2uf_j,\quad Q_j+uf_j,\quad P_j,\quad Q_j+uf_j .
\]
They are independent of the positions and of the
individual values of $l$.

For each choice concatenate
the words on each edge in slot order. Both incident
maps can undo that concatenation since each knows the
choice. Empty words are allowed. Thus \eqref{cellselector}
applies even when the widths vary from slot to slot.
There are at most
$\binom{k}{f_j}2^{f_j}J^{k-f_j}$ choices there. Indeed
one selects the exceptional positions and their two
possible types and an index for each other position.

The restriction on the edge total can only reduce this count.
For $f=\sum_j f_j$,
\[
 \prod_j\binom{k}{f_j}\le\binom Nf\le2^{NH_2(s)}.
\]
For the last inequality use the term of index $f$ in the
binomial expansion of $(s+1-s)^N$ and $f\le sN$.
Omit a list with no choices in some cell. Apply
Lemma~\ref{diagonalcyclechoices} in each remaining cell. Its number
of choices is at most $(2+J)^k$, so the error per cell
is $O_u(\sqrt k)$. Enlarging each of the four auxiliary
alphabets from $m_i$ to $2^{\lceil\log_2m_i\rceil}$ and
extending the maps by zero adds less than four bits per
cell. The exponent of $J$ remains $k-f_j$.

The total number of bits before placement is at most
\begin{equation}\label{cellcharge}
 \begin{split}
 &2uN+2uf+2\big(NH_2(s)+f+(N-f)\log_2 J\big)
                  +O_u(N/\sqrt k)\\
 &\hspace{12mm}\le N\big(\gamma+O_u(k^{-1/2})\big),\\
 &\gamma=2u+2\log_2 J+2H_2(s)+2s(u+1-\log_2 J).
 \end{split}
\end{equation}
Indeed $u+1-\log_2 J>0$ and $f\le sN$. No bound
$f_j\le sk$ is required.

Suppose $\gamma<2\sqrt2\,u$. Fix
$\gamma<\gamma'<2\sqrt2\,u$. In comparing with the
valuation, a pair of positions at distance $d_e$ carrying
$b$ bits has value $d_e b\ln 2$. In particular a
factor of alphabet size $\lceil\exp(Mu/d_e)\rceil$
can carry $Mu/d_e$ natural logarithmic units.
Choose $\kappa$ large enough and then a real $\xi$ so that
\[
 \left(\frac{\gamma'\kappa^2}{\sqrt2\,u}+12\kappa\right)
           \ln 2 <\xi<2\kappa^2\ln 2 .
\]
Use the same fixed positions $\Lambda$ and tensor $A$ as
in Section~\ref{cross1} for this side length.

For integers $M\ge1$
put
\[
 B_M=\bigoplus_{e=(v,w),\ v\ne w}
       D_{\{v,w\}}\big(\lceil\exp(Mu/d_e)\rceil\big),
 \qquad q_M=\lceil M\xi\rceil .
\]
We claim
\begin{equation}\label{crossdilation}
               A^{M^2}\preceq_3 B_M^{q_M}.
\end{equation}
Fix $M$ first. At accuracy $\exp(-C'n)$ for power $n$
of these two tensors take
\[
 h=\lceil c C'\rceil,\qquad k=\lceil M^2 n/h\rceil,
 \qquad N=k(\kappa h)^2 ,
\]
where $c\ge1$ is fixed so that
$c\kappa^2\min(\beta,\nu)\ln 2\ge2$. Take
$m=M^2n\le hk$ in the boundary construction.
Since $N\ge\kappa^2M^2hn$, the two errors together are
at most
\[
  \big(2+2^{(C+2)u}\big)\exp(-2C'n)
           <\tfrac12\exp(-C'n)
\]
for all sufficiently large $n$, uniformly for $C'\ge1$
and all real multipliers.
For $n\ge K(C')^3$ one has
$k\ge M^2 K(C')^2/(c+1)$, so increasing $K$ makes
the bit count at most $N\gamma'$ uniformly in $C'\ge1$.
For a fixed list let $I_e$ be the product alphabet of all
indices sent along the ordered pair $e$ after rounding.
Orient each connection once and omit coincident endpoints.
By \eqref{gridplace}, the cycle edges contribute at most
$N\gamma'/(\sqrt2 h)$ in bits times distance. At most
$4\kappa hk$ boundary letters of $u$ bits travel distance
at most three. Thus
\[
 \sum_e d_e\ln |I_e|
 \le \left(\frac{N\gamma'}{\sqrt2 h}
                  +12\kappa hku\right)\ln 2 .
\]
Taking $\lceil d_e\ln|I_e|/(Mu)\rceil$ copies of $B_M$
for each $e$ requires at most
\[
 |\Lambda|^2+
 \left(\frac{\gamma'\kappa^2}{\sqrt2\,u}+12\kappa\right)
                 \frac{hk\ln 2}{M}
 \ \le\ q_M n
\]
once $n\ge K(C')^3$ with $K$ sufficiently large.

Here
$hk\le M^2 n+h$ and the inequality defining $\xi$ is strict.
In fact, writing $A_0$ for the coefficient of $hk/M$
in the preceding bound, the excess over $A_0Mn$ is
at most $|\Lambda|^2+A_0h/M$. Dividing by $n$ bounds
this by $(|\Lambda|^2+A_0(c+1)/M)/K$, which can be made
smaller than $M(\xi-A_0)$. At each cell the three counts
and the sum $P_j$ have at most $(k+1)^3(uk+1)$ possible
values together. Hence the logarithm of the number of lists
is $O((C')^2\log(2n))$, and $N=O(C'n)$ in this range. We give the conversion
here explicitly to keep the threshold independent
of the original denominators.

\proofstep{An exact expansion modulo integers}
Put $D=d+N(H-r)$. In each slot use the same vertex
to clear the denominator $2^{H-r}$. For a good term
use it on the map at vertex zero, multiplying that
map by $2^{H-h_j}$. For either exceptional entry
choose the path with vertex zero as the middle
vertex receiving the other three letters.

There use $2^{H-r}L_1$ or $2^{H-r}L_2$, both integral.
The choice tests are zero or one. Consequently, even
after identifying vertices and summing all indices
at the same position, there is just one factor $2^{H-r}$
per slot in the common denominator. Place the numerator
$b$ of the multiplier at one fixed position.

The contribution
of one list, including the multiplier, has the form
\[
 2^{-D}\sum_y T(y)\prod_{\lambda\in\Lambda}
                       A_\lambda(x_\lambda,y_\lambda),
             \qquad T=B_M^{q_M n},
\]
where $A_\lambda$ are integer matrices. Here the
letters $x_\lambda$ include all retained boundary
copies at their indicated position. The projections to
the sectors supplying the edges and the contraction
of unused copies to one use only zero-one matrices.

To verify this representation, first fix a retained
list of cell counts and edge totals. Choose the
rounding in \eqref{gridplace} for these totals. At a
shared side the two incident cells already use one
letter, summed at the position of that side.

On the
boundary add an equality from each retained letter
to its prescribed position and pin each discarded letter
to zero. Collect all indices confined to one position
$v$ into $z_v$, including both ends of a cycle edge
rounded to $v$, with a single summation for its common
index.

Write $a_e\in I_e$ for the concatenated index,
using a singleton if the pair is unused.
The numerator is now
\[
       \sum_{a,z}\prod_{v\in\Lambda}
                G_v(x_v,a|_v,z_v),
\]
where the restriction is to incident pairs. The
integer functions $G_v$ include the factors clearing
the denominators before any local summation.

Set
\[
 l_e=\lceil\exp(Mu/d_e)\rceil,\qquad r_e=\lceil d_e\ln|I_e|/(Mu)\rceil.
\]
Select the
sector $e$ in $r_e$ copies of $B_M$. Since
$l_e^{r_e}\ge |I_e|$, fix an injection
$\iota_e:I_e\to[l_e]^{r_e}$ with a left inverse
$\pi_e$. The bound above gives $\sum_e r_e\le q_M n$.
In each unused copy fix one sector and one common
letter. For a tuple $y$ of the selected letters let
$\pi(y)_e=\pi_e(y_e)$ and use at $v$ the matrix
\begin{equation}\label{gridmatrix}
 A_v(x_v,y|_v)=
 \prod_{e\ni v}1_{y_e\in\iota_e(I_e)}
       \sum_{z_v}G_v(x_v,\pi(y)|_v,z_v).
\end{equation}

Here we have suppressed the projections to the
specified sectors and the pins in the unused copies.
The pair diagonals sum just one $y_e$ per pair.
If a letter is outside the image the product vanishes.
Otherwise $y=\iota(a)$ for a unique $a$, and expanding
the independent sums over $z_v$ recovers the numerator.
In particular a collapsed edge contributes its full
local sum and an unused copy contributes one.
The matrices work for all $x$ at once, although the
rounding and sectors may differ between lists.

For $0\le i<D$ let $A_{\lambda,i}$ be digit $i$
of the least nonnegative residue of $A_\lambda$
modulo $2^D$, entrywise. The displayed expression
is congruent modulo one to
\begin{equation}\label{boundarymasks}
 \sum_{\substack{j\in\{0,\ldots,D-1\}^{\Lambda}\\
                  |j|_1<D}}
  2^{-(D-|j|_1)}
       \sum_y T(y)\prod_{\lambda\in\Lambda}
                   A_{\lambda,j_\lambda}(x_\lambda,y_\lambda).
\end{equation}
Indeed expand the product modulo $2^D$ before
division. The terms omitted are multiples of $2^D$
since $T$ is integral. This works also for negative
entries of the matrices. Thus at most $D^{|\Lambda|}$
zero-one contractions suffice on the whole boundary,
regardless of the sizes of the contracted entries.
For $D=0$ the original expression is integral.

For fixed $u,C,J,\kappa,M$ we have $D=O(C'n)$
by \eqref{crosscutoff}. Including all lists, the
logarithm of the number of contractions is at most
\[
    O((C')^2\log(2n))+|\Lambda|\log(1+D).
\]
Indeed $\kappa h\le\kappa(c+1)C'$ and $k\le(M^2+1)n$.
Each cell has at most $(k+1)^3(uk+1)$ data. Including the
factor $(1+D)^{|\Lambda|}$ gives an upper bound
$A(C')^2\log(2n)$ for the logarithm, with $A$ fixed
when $M$ is fixed and $n\ge(C')^3$. For $n\ge K(C')^3$,
$K\ge1$, we have
\[
 \frac{A(C')^2\log(2n)}n
 \le\frac{A}{K^{2/3}}\frac{\log(2n)}{n^{1/3}}
 \le\frac{3\cdot2^{1/3}A}{\e K^{2/3}} .
\]
To record the quantifiers, fix the original approximation
at $u$ and then $M$. Let $A_1$ denote the constant in
the logarithmic count above. Once the error, edge and
cell bounds hold with $K_0\ge1$, take
\[
 K_\eta=\max\left\{K_0,
   \left(\frac{3\cdot 2^{1/3}A_1}{\e\eta}\right)^{3/2}\right\}.
\]
For $n\ge K_\eta(C')^3$ and $\theta\in\R$ put
$b=\lfloor 2^d(\theta-\lfloor\theta\rfloor)\rfloor$.
Summing \eqref{boundarymasks} over the lists gives
$Q$ with at most $\exp(\eta n)$ terms and
\[
 \max_x\left\|\theta(A^{M^2})^n(x)-Q(x)\right\|_{\R/\Z}
 \le 2^{1-\beta N}+2^{(C+2)u-\nu N}<\e^{-C'n}.
\]
Here $Q$ uses only signed contractions of $(B_M^{q_M})^n$.
Thus $K_\eta$ is independent of $C'$ and $\theta$.
No approximation at a second original size is used. This proves \eqref{crossdilation}.

Restrict the cubic valuation to $\Lambda$. Set
\[
 g_\Lambda=F(D_\Lambda(2))/\ln 2,\qquad E=\{(v,w)\in\Lambda^2:v\ne w\}.
\]
Lemma~\ref{pairdiagonalmetric} and \eqref{sectormax} use
only the ordinary restrictions, grouping, products and the
inequality for sums. They give
\[
 F(A)=2\kappa^2u\ln 2,\qquad
 F(B_M)\le \max_{e\in E}d_e\ln l_e+g_\Lambda\ln|E|.
\]
Indeed $A$ is the product of $2\kappa$ opposite equalities
at distance $\kappa$, and $l_e\le2\exp(Mu/d_e)$.
Hence $M^2 F(A)\le q_M F(B_M)$ by \eqref{crossdilation},
so
\[
 M^2\,2\kappa^2u\ln 2
 \le q_M\big(Mu+(4\kappa+8)\ln 2
                    +g_\Lambda\ln|\Lambda|^2\big).
\]
Divide by $M^2u$ and let $M\to\infty$. This gives
$2\kappa^2\ln 2\le\xi$, a contradiction.
In fact the argument has proved
\[
 2\sqrt2\,u\le\gamma
 =2u(1+s)+2(1-s)\log_2J+2H_2(s)+2s.
\]
Adding $2s\log_2J\ge0$ gives \eqref{crossbudget}.
We retain the stronger inequality for the numerical estimate.

Since $J+2\le3J$, the antecedent of \eqref{crossbudget}
holds in particular when $Cs>4+u^{-1}\log_2(3J)$.
For the asserted range of $\delta$, first take $s>0$
so small that
\[
 2+2\delta+2s+2(H_2(s)+s)<2\sqrt2,\qquad s<1/2 .
\]
Then choose $C$ with $Cs>4+\delta+\log_2 3$.
Since $\sqrt2-1<1/2$, \eqref{crossbudget} rules
out $1\le J\le 2^{\delta u}$ for every $u\ge1$.

For $\delta=2/5$, $C=1106$ use $s=1/197$ for every
$u\ge1$. Since $3^{17}<2^{27}$ and $J=1$ at $u=1$,
\[
 4+\frac{\log_2(J+2)}u
 \le 4+\max\left\{\frac{27}{17},\frac25+\frac{27}{34}\right\}
 <\frac{28}5< Cs .
\]
Here for $u\ge2$ we used $J+2\le3J$. Also
$H_2(s)\le s\log_2(\e/s)<19s/2$ since
$197<256$ and $\log_2\e<3/2$.
For $u=1,2,3,4$ we have $J\le1,1,2,3$ respectively.
Thus
\[
 392\log_2 J+21\le161u .
\]
Indeed for $u=4$ use $392\cdot27/17+21<644$,
and for $u\ge5$ use $392\cdot2/5+21/5=161$.
By \eqref{cellcharge},
\begin{equation}\label{onecellmargin}
 197\gamma<396u+392\log_2 J+21\le557u
          <197\cdot2\sqrt2\,u ,
\end{equation}
since $557^2<8\cdot197^2$. This contradicts the
lower bound for $\gamma$. For $J=0$ simply use
the all-zero input. This proves the assertion for every size.
\end{proof}

\subsection{The crossing inequality and the unrestricted order}\label{crossconclusion}
\sectionopening{In this subsection, we first bound the sum of permutation distances by a sum over edges.
We apply this bound in Theorem~\ref{allcross} and use \eqref{fixedfive} to obtain separation for the unrestricted order.}

\additionalresult
\begin{lemma}[Permutation distances and the four-point inequality]\label{fourcutlemma}
Let $V=\mathbb F_2^k$, $k\ge1$, and let
$P f(x)=D^{-1}\sum_{i=1}^D f(x+g_i)$, where $g_i\in V$, $D\ge1$.
Assume $\langle Pf,f\rangle\le\|f\|_2^2/2$ whenever
$\sum_x f(x)=0$. For a pseudometric $d$ on $V$ and $o\in V$, put
\[
 \epsilon_o=\max_{x,y,z\in V}
 \Big(d(x,z)+d(y,o)-
   \max\{d(x,y)+d(z,o),d(x,o)+d(y,z)\}\Big).
\]
For every permutation $\pi$ of $V$ one has
\begin{equation}\label{rootedcut}
 D\sum_x d(x,\pi x)
 \le 4\sum_{x,i}d(x,x+g_i)+D\,2^k k\epsilon_o .
\end{equation}

\end{lemma}
\begin{proof}
Taking $x=y=z$ gives $\epsilon_o\ge0$.
Write $r_x=d(x,o)$ and $b_{xy}=(r_x+r_y-d(x,y))/2$.
Then
\[
 0\le b_{xy}\le\min(r_x,r_y),\qquad
 b_{xz}\ge\min(b_{xy},b_{yz})-\epsilon_o/2 .
\]
At height $t>0$ take the points with $r_x\ge t$.
Join two of them when $b_{xy}\ge t$, and sum the cut
distances of the connected components. Call this sum
$d_t$. If $x,y$ are in one component, they have a path
of at most $2^k-1$ edges. On a path of at most $2^j$
edges the endpoint value of $b$ is at least
$t-j\epsilon_o/2$. Indeed bisect the path and use
the preceding inequality, allowing a path of length
zero at a repeated endpoint.

Conversely $b_{xy}\ge t$
already puts the two points in the same component.
Consequently, with $a_t=1_{r_x\ge t}+1_{r_y\ge t}$,
\[
 a_t-2\,1_{b_{xy}+k\epsilon_o/2\ge t}
 \le d_t(x,y)\le a_t-2\,1_{b_{xy}\ge t}.
\]
Integrate in $t$. These integrals are finite sums over
consecutive levels, and the cut sum $d'=\int_0^\infty
d_t\,\dd t$ satisfies
\[
                 d-k\epsilon_o\le d'\le d .
\]
For the cut distance $\delta_S$ put
$m_S=\min(|S|,|V\setminus S|)$. The permutation crosses
at most $2m_S$ times. Use counting measure and set $f=1_S-|S|/|V|$. Then
\[
 \sum_{x,i}\delta_S(x,x+g_i)
 =2D\langle (1-P)f,f\rangle
 \ge D\|f\|_2^2
 =D m_S(1-m_S/|V|)\ge Dm_S/2 .
\]
Hence
\[
 D\sum_x\delta_S(x,\pi x)\le 2Dm_S
 \le4\sum_{x,i}\delta_S(x,x+g_i).
\]
Apply this inequality to the nonnegative combination $d'$
of cuts and use $d-k\epsilon_o\le d'\le d$ to obtain
\eqref{rootedcut}. 
\end{proof}\endgroup

\begin{theorem}[The crossing inequality at every size]\label{allcross}
Let $n\ge1$ and $0\le J\le 2^{2n/5}$ be integers.
For any summands $T_1,\ldots,T_J$ of the form \eqref{cycletensor},
\[
 \max_{x\in D_n^4}
 \left\|2^{-1106n}X_n(x)-\sum_{\nu=1}^J T_\nu(x)\right\|_{\R/\Z}
 >2^{-2212n}.
\]
\end{theorem}
\begin{proof}
Write $n_{\rm out}$ for the size in the statement.
Until the last step, the integer $n$ used for the matrix
of order $2^n$ is an auxiliary parameter depending on $Z$.

\proofstep{Choice of the tensor comparisons}
Fix the graph of \eqref{rankonegraph} with $a_{\rm g}$ chosen
as in Section~\ref{worditeration}, before the choice of $a$
in \eqref{symmetryreserve}.

The cut estimate for
Proposition~\ref{tworoutes}(2) and the norm bound for
Section~\ref{netdegree} now hold on the same group.
Use \eqref{treeselector} on the forward tree within each
exponent class. The reverse tree selects the public data.
Thus the outer sum is over the public data and the inner sums
are over the named contractions for those data. The choice in \eqref{treetranslate} fits the edge lengths used in the iteration.
Write $k_{\rm g}=a_{\rm g}^2$, $h'=2^{k_{\rm g}}$ and
$D_{\rm g}=\beta=(2^{a_{\rm g}}-1)^2$ for the graph parameters.
Here $k_{\rm g}$ is independent of the number $k$ of new
indices in Section~\ref{balance}, and $D_{\rm g}$ is
independent of the parameter $D$ of the polynomial norm.
The graph and paths above are independent of any assumption
on valuations. For the translation $v\mapsto v+q$, at block
length $b$ the target tensor power has $\beta$ strings of
$b$ bits in each direction at every vertex. Each summand
for the graph tensor power has $4b$ bits on each ordered
edge, so its absolute value is at most $2^{4D_{\rm g}h'b}$.
Thus, conditional on the requested approximation for this
$q$, the conversion in \eqref{packedslots} uses
$b_*=4D_{\rm g}h'+3$. The translation is an argument of the
table. We make this conversion for the finite set of
translations at the indicated length before choosing
the controls. It requires no comparison at other powers
and does not require a valuation inequality for the graph.

Fix the constants of Section~\ref{balance} in their
stated order. The table lists the parameters of the simultaneous
approximations, with $x$ from \eqref{littlec} and $b$ denoting the
small block length.

The first three columns are base
two logarithms.
\[
\begin{array}{ccc|cc}
 [b]&[C]&[C']&\rho\ \text{for the square}&
             \text{translations}\\ \hline
 12A_1+10Z&2A_1+2Z&4A_1+3Z&30&\text{all}\\
 18A_2+12I_2+16Z&3A_2+2I_2+3Z&6A_2+4I_2+5Z&30&\text{all}\\
 73Z&23Z&24Z&6(x+2)&\text{none}
\end{array}
\]
In every line $[b]-3[C']=Z$ and $[C']-[C]\ge Z$.
For the square take $L_0=8\rho$, $m=\lfloor b/L_0\rfloor$
and $S,T$ of Lemma~\ref{cycleopening} at $L=L_0$.

For a translation take $L_0=1$, $m=b$, with $S$ the
permutation tensor on $\beta$ bits and $T$ the product
of four-bit edge tensors. For each of these finitely many
pairs consider the existence of a signed dyadic sum $Q$ of at most $2^m$
contractions of $T^m$ satisfying
\[
 \max_y\|2^{-C'b} S^m(y)-Q(y)\|_{\R/\Z}
                      \le 2^{-(C+C')b-1}.
\]
For the square write $b=L_0m+r_0$, $0\le r_0<L_0$.
Suppose for the moment that all the requested sums exist.
Let $\mathcal J$ index these $3+2h'$ requests, counting
the two occurrences of each translation separately.
For fixed $Z$ choose one sum $Q_j$ for each $j\in\mathcal J$
before any control values are specified. Each sum satisfies
the asserted bound simultaneously at all tensor entries.
The block lengths $b_1,b_2,b_3$ need not coincide.
All later uses of line $\ell$ at word lengths $w$ employ its
fixed block maps, with $b_\ell\mid w$ and $48b_\ell\le w$.
For translations in the first two lines we use the stronger
bound $K_{\rm net} b_\ell\le w$ from Section~\ref{balance},
with $K_{\rm net}\ge K_{\rm tr}$ as in \eqref{commontriple}.

Only the argument of a map and the indeterminate in its
monomial can change.

By \eqref{sectoropen} each contraction splits into $2^m$
sectors. The residual equalities require $2^{2r_0}$
choices, exactly one on matching residual inputs and
none on the others. Pin the extra coordinates on the
two enlarged edges to zero as in
Lemma~\ref{cycleopening}. The resulting approximation
has the same entrywise error and at most
$2^{2m+2r_0}\le2^{\lfloor b/\rho\rfloor}$ terms for large
$Z$.

In the translation case there are no residual
coordinates and no sector expansion. In either case
apply \eqref{packedslots} with $n=b$, $H=C'b$ and
$L=(C+a+3)b$, taking $a=2$ for the square and
$a=4D_{\rm g}h'$ for the graph. This conversion uses only the displayed
error and count bounds.

We verify explicitly which hypotheses of the word
constructions are needed here. Fix a line of the table
and suppose all its approximations exist at this $b$. With
$b_*=5$ for the square and $b_*=4D_{\rm g}h'+3$ for
translations, \eqref{packedslots} gives \eqref{dyadicexp}
with
\[
 (L,H,s,z)=((C+b_*)b,C'b,Cb,b_*b).
\]
The square has at most $2^{\lfloor b/\rho\rfloor}$
terms. For each translation the exponent classes give
$(C+C'+b_*)b$ terms, including the empty classes.
Fix the maps and the integer remainders of these
expansions. Keep also the named four-word contractions in each
exponent class, so that the two selections of
\eqref{treeselector} use the same expansion.
From this point the proofs of
Lemmas~\ref{cyclewordtriple} and~\ref{translationwordtriple}
use just these expansions at $n=b$.

Indeed the square selector uses at most
$\lfloor b/\rho\rfloor+O(\log(b+2))\le 2b/\rho$ bits
for sufficiently large $b$. For a translation the number
of choices per block is at most
\[
 (C+C'+b_*)b+3(b_*b+1)+1=O_{b_*}(b^{4/3}),
\]
since $C+C'\le 2b^{1/3}$. Hence the selector fits in
$b/4$ bits. These bounds depend only on the fixed widths
and graph. The estimates in \eqref{amptriple} use products
of the chosen block expansions, and the wiring uses the
same maps in every block.

Thus the constants for the
circuit sizes and the lower bounds on $b$ in this use
of the lemmas can be fixed before $Z$. The hypothesis
\eqref{treefour} in Proposition~\ref{tworoutes} was used
to obtain expansions for all sufficiently large block
lengths. At the fixed value of $Z$, the approximations alone imply
the circuit comparisons.

In the first two lines the square in
\eqref{commontriple} uses widths through four. In the last line
the two factorizations in Section~\ref{rankrecords} require
widths through $x+1$. All the subsequent changes of
word length use the same block length in that line.
Repetition at new indices just changes the indeterminate
of a table. The iteration in \eqref{grouptranscost}
uses the translations of the fixed group.

\proofstep{The common threshold}
The pairs $S,T$ and $L_0$ belong to a fixed finite list,
independent of $Z$. Set $R=3L_0(C+C')$. Since
$b=2^Z(C')^3$ and $C+C'\le2C'$, we have
$R^3\le216L_0^3(C')^3$.
For large $Z$,
\[
 m\ge b/(2L_0),\qquad
 \frac m{R^3}\ge\frac{2^Z}{432L_0^4},\qquad
 Rm\ge((C+C')b+1)\log 2.
\]
Put $\lambda=2^Z$. Since $C'/C\ge\lambda$ and $C\ge1$,
\[
 \frac{b}{(C+C')^3}
 =\frac{\lambda}{(1+C/C')^3}\ge\frac{\lambda}{8},
 \qquad
 \frac{C'}{C+b_*}\ge\frac{\lambda}{1+b_*}.
\]
The graph and widths are fixed. Take the maximum of the
finitely many constants in \eqref{cycleconditions} and
\eqref{cayleyconditions} before increasing $Z$. More explicitly,
for any integer $T_0\ge1$ and constants $n_0,K$ bounding the
required coefficients, it suffices for these scale inequalities
to take
\[
 Z\ge 8n_0+K(1+b_*)+2L_0+432T_0L_0^4+L_0^2
\]
for every pair on the list. Indeed $2^Z>Z$ gives
$b\ge n_0(C+C')^3$, $C'\ge K(C+b_*)$, $m\ge T_0 R^3$.
For a square, $L_0=8\rho$ and $b\ge L_0^2$ give
$m\ge L_0>r_0$, whence
$2m+2r_0\le 8m\le\lfloor b/\rho\rfloor$.

In particular, the parameters of any failed approximation satisfy the
growth condition in Proposition~\ref{failedpowers}. We have not
used a four-point inequality to obtain this estimate.

Assume that all these approximations exist at a single
sufficiently large $Z$. The constructions for words use
\eqref{packedslots} at the indicated block length $b$,
including when a word is split into several blocks.
The table for each translation is fixed before the
controls are specified. Neither an approximation at a
different $Z$ nor any valuation is needed for the following
order of choices in Section~\ref{balance}.
\[
 \underbrace{E,\ (F_j,B_j)_{j<B}}_{\text{fixed tables and cells}}
 \ \longrightarrow\ U\ \longrightarrow\ P\ \longrightarrow\ \delta .
\]
Here \eqref{cellpair} holds before $U$ is chosen, and
\eqref{diagcode} supplies one $U$ for every possible code.
In the first substitution use \eqref{dictionaryprefix}
with the exact table on each list. Its replacement
by a circuit with faces enters only in the second
substitution, as counted in \eqref{endpointprecision}.
Use \eqref{firstcode} for this $U$ and take the advice
for the resulting $P$.

In particular the same $\delta$
works for every entry of the matrix on $S$. With
$N=|S|=2^n$ the subtraction in Section~\ref{diagonalarg}
gives a rational matrix $A$ with
\[
 A\equiv_{2r/2^s}\tfrac12 I_N,\qquad
 \max |A_{xy}|\le r2^{h+1},\qquad
 \operatorname{rank}A\le 4r(2Dh+1)^r2^{\gamma_0}\,N2^{-\Delta}.
\]
Put $H=h+1+r$ and $R=4r(2Dh+1)^r2^{\gamma_0}$ as in
Proposition~\ref{diagonalcontradiction}. The two inequalities in
\eqref{termineq}, verified in Section~\ref{balance}, give
\[
 \frac{2r}{2^s}\le\frac1{32N},\qquad
 r2^{h+1}\le 2^H,\qquad
 \operatorname{rank} A\le\frac{RN}{2^\Delta}
                       <\frac{N}{H+n+8}.
\]
The first two bounds allow us to apply Lemma~\ref{terminalmatrixrank}
to this single matrix. The third contradicts \eqref{terminalrank}.

\proofstep{Failure of a fixed comparison}
The rank contradiction is independent of the valuation
and of \eqref{treefour}. For $\mathcal J$ as above, denote the required entrywise
inequality for the $j$th request by $P_j(Z,Q)$, with $Q$
ranging over the sums of its prescribed length or shorter.
The contradiction proves
\[
 \exists Z_0\ \forall Z\ge Z_0\
 \exists j\in\mathcal J\ \forall Q\quad \neg P_j(Z,Q).
\]
Indeed each sum is chosen independently of the others
before its maps are used in any circuit. Since $\mathcal J$
is fixed and finite, one $j$ works for an unbounded set
of integers $Z$. For this $j$ the tensors are fixed, although
the power, the multiplier and the accuracy vary with $Z$.
Pass to this subsequence with the same $S,T,L_0$.
At its successive terms put
\[
 m_i=\lfloor b/L_0\rfloor,\qquad
 R_i=3L_0(C+C'),\qquad \theta_i=2^{-C'b}.
\]
Then $m_i/R_i^3\to\infty$ by the preceding estimates.
For every integer $h\ge0$ and every sum $Q$ of at most $2^{m_i}$
signed dyadic contractions of $T^{m_i}$ with denominators at most $2^h$, failure gives
\[
 \max_y\|\theta_i S^{m_i}(y)-Q(y)\|_{\R/\Z}
 > 2^{-(C+C')b-1}\ge\exp(-R_i m_i).
\]
Here the multiplier $\theta_i$ is fixed before $Q$ and $h$.
Thus \eqref{powerseparate} applies directly with count base $2$.
It gives a cubic valuation $F$ satisfying
\[
 F(\Delta_2)\le\log 2,\qquad F(S)-F(T)\ge\log 2 .
\]
The pair $S,T$ is fixed along the subsequence, whereas $R_i$
may grow. This is the reason for using the cubic order at this step.

In the square case the two
sector restrictions give
\[
 \frac1{L_0}\le \frac{F(S)-F(T)}{L_0\log 2}
 \le d(0,2)+d(1,3)-
 \max\{d(0,1)+d(2,3),d(0,3)+d(1,2)\}.
\]
The four-point gap is therefore at least $1/L_0$.

\proofstep{Four positions from a failed permutation comparison}
In the translation case write $V=\mathbb F_2^k$ and
use $D$ generators as in Proposition~\ref{tworoutes}.
For each $o\in V$ let $\epsilon_o$ be the defect in
Lemma~\ref{fourcutlemma}. The character bound
\eqref{rankonegraph} gives the required spectral inequality,
so \eqref{rootedcut} applies to the pair distances of $F$.

The permutation comparison has $\beta=D$ bits at each
vertex and four bits on each directed graph edge.
By the pair formula its gap divided by $\log 2$ is
exactly
\[
 \frac{F(S)-F(T)}{\log 2}=
 D\sum_x d(x,\pi x)-4\sum_{x,i}d(x,x+g_i)\ge1 .
\]
Thus $\epsilon_o\ge1/(D\,2^k k)$ at every choice of
the fourth position. For a maximizing triple take
$(0,1,2,3)=(x,y,z,o)$. The parameter
$\delta$ of Proposition~\ref{gapcentre} is $\epsilon_o/2$
in this case and at least $1/(2L_0)$ in the square case.
Restrict to the four positions of the violation. They are
distinct even after identifying points at distance zero,
since a repeated point precludes strict inequality by the
triangle inequality. Composition of each assignment with
the inclusion preserves all the valuation rules, in
particular monotonicity for $\preceq_3$.

Start the metric construction in Section~\ref{segments}
with these four positions. For each fixed $L$ the cubic
threshold for \eqref{oldcompare} is proved in
Section~\ref{cross1}. In Section~\ref{curvature}
one can thus use the cubic version of Proposition~\ref{adjoin}
for \eqref{jointconv}. The rank estimates giving
\eqref{fork} and \eqref{eightpoint} use only ordinary
restrictions and the valuation rules for sums and products.

Apply Proposition~\ref{gapplanarvaluation}
for the cubic order. For each fixed comparison the two values
are multiplied by the same positive factor before each limit,
first in the metric rescaling and then in the directional limit
at the center of the ball. The inequality survives both limits.
This constructs a cubic valuation on the plane without the
nonemptiness assertion for the unrestricted order.

At this point we already have Input~\ref{crossing} with $\delta=1/100$, independently
of the improvement to every size. Indeed, if a size $u$ admits
an approximation with $C=1106$ and $J\le 2^{u/100}$ violating
\eqref{crossingineq}, the calculation of \eqref{threecolors}
uses only this size. For all sufficiently large such $u$ the
argument through \eqref{cubefail} applies. The rounding set
$\Lambda$ is fixed independently of $u$. Restrict the cubic plane
just obtained to this set, and put
$g_\Lambda=F(D_\Lambda(2))/\log 2$. We get
\[
 (20000\log 2-12000)u
 \le 12000\bigl(408\log 2+g_\Lambda\log(|\Lambda|^2)\bigr).
\]
Thus the exceptional sizes are bounded. The threshold for
\eqref{cubefail} may depend on $u$, since we apply the valuation
inequality at each fixed $u$ before varying $u$.

For the arithmetic application the preceding estimate
already permits a fresh separation in the unrestricted
order. Take $L=200$, $n=200m$ in Lemma~\ref{cycleopening}.
At most $2^m$ contractions would give at most
$2^{2m}=2^{n/100}$ summands at the same accuracy. Hence,
for the pair of that lemma,
\[
                 N(221200,m)>2^m
                 \qquad(m\ \text{sufficiently large}).
\]
Use the bounded case of Proposition~\ref{failedpowers}
with $b=2$, $\theta_m=2^{-221200m}$ and
$R_m=442400\log 2$. The resulting unrestricted valuation
has $F(S)-F(T)\ge\log 2$, so restriction to the two
sectors gives a four-point gap at least $1/200$.
Proposition~\ref{gapplanarvaluation} now applies for
the unrestricted order.

For the assertion at every size we return to the cubic
valuation on the plane obtained above from the failed
comparison.  The auxiliary argument with $L=200$ is
independent of this application.

Fix $u=n_{\rm out}$. The cubic valuation just obtained
satisfies the hypothesis of Proposition~\ref{onesizecross}.
Its comparison \eqref{crossdilation} is made at each fixed
$M$ after fixing $u$. The threshold in the cubic order may
therefore depend on $u$ and $M$. That proposition gives
\eqref{crossingineq} at $u$ with $C=1106$ and $\delta=2/5$.
Since $u\ge1$ was arbitrary, this proves the theorem and
Input~\ref{crossing}.
\end{proof}

\begin{corollary}[The plane for the unrestricted order]\label{planeunrestricted}
There exists an admissible valuation on $\R^2$ for
$\preceq_{\rm a}$ with Euclidean pair distances, invariant
under translations and positively homogeneous in the positions.
\end{corollary}
\begin{proof}
Start afresh with the unrestricted order. We use only
Theorem~\ref{allcross}, Lemma~\ref{cycleopening} and the
bounded case of Proposition~\ref{failedpowers} to obtain
a new four-point gap. In the notation of \eqref{twocounts}
put
\[
 S_5=T_{02,13}(32),\qquad
 T_5=T_{01,23}(32)\oplus T_{03,12}(32).
\]
For $L=5$, $r=0$ and $n=5m$,
Lemma~\ref{cycleopening} converts $2^m$ contractions at
power $m$ into at most $2^{2m}$ summands at size $n$
with the same accuracy.

Thus for
this pair
\begin{equation}\label{fixedfive}
 N(5530,m)>2^m\quad(m\ge1),\qquad
 \lambda_{\rm a}\ge\log2 .
\end{equation}
Indeed $5530m=1106n$, $2m=2n/5$, and the error
$2^{-11060m}$ is exactly $2^{-2212n}$. In particular the
single integer $q=5530$ works for all $m$. In
\eqref{powerseparate} take
\[
  m_i=i,\qquad \theta_i=2^{-5530i},\qquad
  R_i=11060\log2,\qquad b=2 .
\]
The accuracy exponent is now independent of $i$.
The bounded case of Proposition~\ref{failedpowers},
or equivalently the unrestricted case of \eqref{countdual},
therefore gives a new admissible valuation $F$ with
\[
  h_F\le1,\qquad
  \log2\le F(S_5)-F(T_5)\le 5(\log2)g_F ,
\]
where the last inequality uses restriction to each sector.
Thus $g_F\ge1/5$.
The identity assignment is used to measure the gap only.
For an arbitrary finite set of legs $I$ and assignment
$y:I\to V$, group the indices at $v$ into
$\prod_{i:y(i)=v}X_i$, a singleton for an empty fiber.
At every power the signed matrices of a contraction become
\[
 \widetilde A_v((x_i)_i,(z_i)_i)
       =\prod_{i:y(i)=v}A_i(x_i,z_i).
\]
Regrouping is a bijection on entry tuples, so the multiplier,
integer correction, dyadic exponents and error are unchanged.
For $y=y'\circ h$ the two successive groupings give the same
array up to reindexing. In the sum inequality group the diagonal
on $I$ by the same map $y$, leaving the unused positions
trivial. Thus the separation gives a valuation on every
assignment, as required in Proposition~\ref{gapplanarvaluation}.

Apply Proposition~\ref{gapplanarvaluation} to this $F$.
The extension, the rescaling at the segment and the homogeneous
limit now preserve each unrestricted comparison. Thus the
resulting valuation has all the asserted properties. This second separation is necessary
in the argument since monotonicity for $\preceq_3$
alone only tests a subset of the comparisons for
$\preceq_{\rm a}$.
\end{proof}

\paperpart{Scalar extension and residue filtrations}\label{part:flags}

\section{Restriction of scalars and reduction}\label{fieldextension}
\sectionopening{In this section, we return to the rational and local spaces of
Sections~\ref{ranklift} and~\ref{localmodel}.}

In this
section a word is a finite expression in the designated
one-coordinate steps and zero by products, meets, sums,
images and inverse images of scalar matrices. The whole
one-coordinate object is a step. We use the rank metric
$\delta(S,T)=r(S)+r(T)-2r(S\cap T)$.

The rational
space is the closure of the words. We now construct
the scalar extensions. All subobjects below are in the
rank calculus, so the identities with elements can
equivalently be read as systems of linear equations
with auxiliary variables.

\subsection{The regular representation and the residue field}
\sectionopening{In this subsection, we express scalar multiplication by the regular representation \eqref{regularmodel} and examine its reduction over the residue field.}

For a finite extension $E/K$ of degree $d$ choose a
basis $\omega_1,\ldots,\omega_d$. Write $[a]_\omega$
for the multiplication matrix and $[T]_\omega$ for
the associated block matrix. Take as subobjects in
$E$-coordinates $I$ the subobjects in $K$-coordinates
$I\times[d]$ stable under every $[a]_\omega$,
$a\in E$. Write $eS$ for the underlying object and set
\begin{equation}\label{regularmodel}
 r_E(S)=d^{-1}r_K(eS),\qquad
 e(TS)=[T]_\omega eS,\qquad
 e(T^{-1}U)=[T]_\omega^{-1}(eU).
\end{equation}

The last notation denotes preimage. Commutation with
scalar multiplication proves stability of both outputs.
Meet, sum and product preserve stability. Rank additivity
on kernels and images follows after multiplication by
$d$. The full one-coordinate object has rank one, and
the stability conditions are closed, so completeness is
preserved. Changes of basis conjugate every block by
the same coordinate change and preserve all ranks.

For a $K$-object $U$ use the extension $U_E$ given by
$e(U_E)=U^{\oplus d}$, interlacing the coordinates.
This is an isometry. It preserves all lattice operations,
images and inverse images over $K$. Take the new steps
to be the extensions of the old ones and act on the
$d$ coordinates simultaneously by the old symmetries.

The laws for chains and pairs follow from additivity of rank.
Suppose that for two families $(U_i)$ and $(V_i)$ one has
\[
 r_K(A\prod_j U_{i_j})=r_K(A\prod_j V_{i_j})
\]
for every finite list, with repetitions, and every compatible
matrix $A$ over $K$. The same equality holds for their extensions
and all matrices $T$ over $E$. Indeed, in the interlaced order,
\[
 d\,r_E(T\prod_j (U_{i_j})_E)
 =r_K([T]_\omega\prod_j U_{i_j}^{\oplus d}).
\]
Apply the hypothesis to this repeated list and divide by $d$.
The same argument applies to relations homogeneous under simultaneous
scaling of all ranks, provided the expanded tests satisfy the relation.

Restriction of scalars sends words to words by
\eqref{regularmodel}, and extension does so by the
definition of the steps. If the old words are dense,
so are the new ones. Indeed for
$B((x_{ij}))_i=\sum_j\omega_j x_{ij}$ we have
\begin{equation}\label{recoverregular}
                 B((eS)_E)=S .
\end{equation}
After restriction the image is $\sum_j[\omega_j]_\omega eS$,
equal to $eS$ since the nonzero scalars and their
inverses preserve it. Approximate $eS$ by an old word,
extend and apply $B$, which cannot increase the error.

\Needspace{4\baselineskip}\proofstep{The algebraic closure in the residue construction}
In the integral local object at $p$ use the residue space
$\Lambda/p\Lambda$. This has scalar field $\mathbb F_p$
since multiplication by $p$ has zero image in the
residue space. For a rational subobject $S$ write
\[
 R_p(S)=(S^\circ+p\Lambda)/p\Lambda.
\]
Purity gives $r(R_p(S))=r(S)$. The map preserves
inclusions, products and symmetries and is
nonexpanding, since $R_p(S\cap T)\subseteq R_p(S)\cap R_p(T)$.
For an integral matrix $T$,
\begin{align}
 \bar T R_p(S)&\subseteq R_p(TS),\notag\\
 r(R_p(TS))-r(\bar T R_p(S))
       &\le [(TS)^\circ:T S^\circ].\label{windowloss}
\end{align}
In fact the left side is the length of the quotient
by $T S^\circ+p(TS)^\circ$ in $(TS)^\circ$.
This is the comparison before any scalar extension.

Use the finite fields $E_j=\mathbb F_{p^{j!}}$ inside
$\overline{\mathbb F}_p$. Extend by \eqref{regularmodel}
and use the product basis in each tower. Restriction
in two stages is restriction in the product basis,
so the finite stages form an isometric direct system.
Take the rank completion of the union. Any given
finite matrix occurs at one stage and acts on later
stages with the same bound on distance.

Thus the
identities extend by continuity. Keep this entire
residue space for the reductions $R_p(S)$. For density of the
designated words use the closed system generated by
the reduced steps inside it, as in Section~\ref{commonheight}.
The inclusion in \eqref{windowloss} alone does not
place $R_p(S)$ in that smaller system for an arbitrary
word $S$.

Now $R_p(S)$ is defined over the prime field. For
$T$ over $E_j$ let $P$ be the matrix of $x\mapsto x^p$
in the chosen basis. Then
\[
 [T^{(p)}]_\omega=(1\otimes P)[T]_\omega(1\otimes P^{-1}),
 \qquad (1\otimes P^{-1})R_p(S)^{\oplus j!}
                       =R_p(S)^{\oplus j!}.
\]
Consequently, denoting extension by the same symbol,
\begin{equation}\label{frobregular}
                  r(T^{(p)}R_p(S))=r(T R_p(S)).
\end{equation}
This holds for all finite matrices at once. It is essential here that the input
to the matrix descends to $\mathbb F_p$.

\subsection{Local lengths and additivity}\label{scalarlength}
\sectionopening{In this subsection, we use additivity of local lengths to express the index of scalar multiplication in terms of the field norm in \eqref{scalarindex}.}

Fix the rational word space and its simultaneous pure lifts.
For the index estimates on words use the height $h_\Q$ of
Theorem~\ref{weightedcut} for these lifts. For an injective
integral matrix $B$ with nonzero domain, substitution of
$t=(\max_{i,j}|B_{ij}|)^{-1}$ in \eqref{weightedrowcost}
gives \eqref{injheight}. All indices in zero coordinates vanish.
No height on the completion is assumed. For the Galois average
we take $L/\Q$ finite Galois and $G=\Gal(L/\Q)$.

Take $E=L$, $K=\Q$, $d=[L:\Q]$ with an integral
basis $\omega$ of $\mathcal O=\mathcal O_L$. Put
$P_S=(eS)^\circ$ at $p$. Stability under $[a]_\omega$
for $a\in\mathcal O$ follows from the integral image
inclusion for the pure lift. For $a\ne0$ let
\[
                 j_p(a,S)=[P_S:[a]_\omega P_S] .
\]
\begin{proposition}\label{localscalar}
For $0\ne a\in\mathcal O$ and every $S$, including
limits of words,
\begin{equation}\label{scalarindex}
 j_p(a,S)=r_L(S)\operatorname{ord}_p N_{L/\Q}(a).
\end{equation}
\end{proposition}
\begin{proof}
Write $N=|N_{L/\Q}(a)|$.

Since $N/a\in\mathcal O$,
\[
 NP_S=[a]_\omega[N/a]_\omega P_S
             \subseteq[a]_\omega P_S\subseteq P_S.
\]
An integer prime to $p$
acts invertibly at all precisions, and the length for
multiplication by $p$ is $r_\Q(eS)$. Thus $j_p$ is
finite and
\begin{align*}
 j_p(q,S)&=d\,r_L(S)\operatorname{ord}_p q
                            &&(0\ne q\in\Z),\\
 j_p(ab,S)&=j_p(a,S)+j_p(b,S).
\end{align*}
For the second identity insert $[a]_\omega P_S$ and
transport the second quotient by $[a]_\omega$.
Indeed apply Lemma~\ref{closedlength} to $[a]_\omega$
on $P_S$ with denominator $[b]_\omega P_S$.

The
kernel lies in that of multiplication by $N$ by
the adjoint identity. At precision $n>m+\operatorname{ord}_p N$
every element of this latter kernel projects to zero
at $m$, by the shift rule. Hence the closed kernel
is zero.

First suppose $S$ is a word. Apply \eqref{injheight}
to $eS$ with $B=[b]_\omega$ acting in every coordinate,
$0\ne b\in\mathcal O$. Since $BeS=eS$, the two heights
cancel. Each matrix entry is bounded by a constant times
$\max_{\sigma:L\hookrightarrow\C}|\sigma b|$, by
conjugating the diagonal embedding matrix back to the
fixed basis. Nonnegativity of every local term gives
\begin{equation}\label{houselocal}
 j_p(b,S)\log p\le d\,r_L(S)
       \log\max_\sigma|\sigma b|+O_{S,\omega}(1).
\end{equation}

We compute the character by counting. Put $v=\operatorname{ord}_p N$.
For positive integers $m$ consider
\[
              I_m=a^m\mathcal O+p^{mv}\mathcal O .
\]
Then $[\mathcal O:I_m]=p^{mv}$ by the integral Smith
form of multiplication by $a^m$~\cite{smith}. Indeed its determinant
has $p$-valuation $mv$, hence no invariant factor has
larger valuation. Take all elements with basis
coefficients from $0$ to $\lfloor p^{mv/d}\rfloor$.
There are more than $p^{mv}$, so two have the same
class modulo $I_m$. Their nonzero difference $b_m$
satisfies
\[
    \max_\sigma|\sigma b_m|\ll_\omega p^{mv/d},\qquad
      (N/p^v)^m b_m\in a^m\mathcal O .
\]

The second assertion uses $a^m\mid N^m$. Additivity
and the integer formula now imply
\[
 m j_p(a,S)\log p\le j_p(b_m,S)\log p
            \le m v\,r_L(S)\log p+O_{S,\omega}(1).
\]
Divide by $m$ and pass to the limit. The upper bound
for $N/a$ gives the reverse inequality by adding the
two lengths to obtain $j_p(N,S)$. This proves
\eqref{scalarindex} for words, without any assumption
on the splitting of $p$.

If $S'\subseteq S$, purity gives
\[
 [a]_\omega P_S\cap P_{S'}=[a]_\omega P_{S'}.
\]
Write $N=p^v u$ with $p\nmid u$. Imposing
$[a]_\omega x\in P_{S'}$ at precision $n+v$ gives
$p^v x\in P_{S'}+p^{n+v}\Lambda$ by multiplication
by $[N/a]_\omega$ and inversion of $u$. Purity gives
$x\in P_{S'}+p^n\Lambda$. Passing through all $n$ proves
the intersection identity. Consequently
\[
 j_p(a,S)-j_p(a,S')
 =[P_S:[a]_\omega P_S+P_{S'}]
 \le [P_S:p^vP_S+P_{S'}]
 =vd\big(r_L(S)-r_L(S')\big).
\]

Indeed $p^vP_S\cap P_{S'}=p^vP_{S'}$ by purity.
The image of $P_{S'}$ in $P_S/p^vP_S$ therefore has
length $vd\,r_L(S')$, whereas the ambient quotient has
length $vd\,r_L(S)$.
Passing through the meet gives a Lipschitz bound
$vd\,\delta_L(S,S')$.
Use \eqref{recoverregular} and density.
\end{proof}

In particular the preliminary height on $L$-words
$h_L^{(0)}(S)=d^{-1}h_\Q(eS)$ has total finite loss
\[
 \mathcal L_L(T,S)=
 \frac1d\sum_p\log p\,[(e(TS))^\circ:[T]_\omega P_S].
\]
The sum converges by the rational rule on words.
For a scalar it equals $r_L(S)d^{-1}\log|N_{L/\Q}a|$.
For a general integral matrix, replacing its entries
by multiplication blocks multiplies the ambient size
by $d$ and increases the logarithmic bound on the
largest entry over all embeddings by $O_\omega(1)$.

For $a$ columns and $c$ output coordinates, $n=a+c\ge1$, put
$M=\max(1,\max_{\sigma,i,j}|\sigma T_{ij}|)$,
taking $M=1$ for an empty matrix. Write $\rho=r_L(TS)$.
Choose $C_L\ge1$ bounding the ratio of the expanded
entry bound to $M$. Applying \eqref{matrixcut} on
$dn$ rational coordinates and dividing by $d$ gives
\[
 \begin{aligned}
 &h_L^{(0)}(S\cap\ker T)+h_L^{(0)}(TS)+\mathcal L_L(T,S)\\
 &\qquad\le h_L^{(0)}(S)+\rho\log M+
                 \rho\log C_L+n\log(2+2dn).
 \end{aligned}
\]
Thus the general error here is $O_L(n\log(2dn))$.

If each coefficient vector has at most $s$ nonzero entries, the
graph in the proof of \eqref{matrixcut} has $dc$
coefficient vectors of support at most $ds$ and $da$ singleton coefficient vectors.
The same argument replaces $n\log(2+2dn)$ by
\[
       c\log(1+ds)+a\log2+n\log2 ,
\]
which is linear for bounded $s$.

The distinction matters for this entry bound. Over
$\Q$ take the full source and $H_1=(1)$,
\[
 H_{2k}=\begin{pmatrix}H_k&H_k\\H_k&-H_k\end{pmatrix}.
\]
Then $M=1$ and $H_k^{\mathsf t}H_k=kI_k$. The two
full heights vanish. Transposition here leaves the
matrix unchanged, so multiplicativity of the index
for injections and the scalar formula give
$2\mathcal L(H_k,\top)=k\log k$. Thus a uniform
$O(n)$ error with this $M$ would fail for $n=2k$.
With the archimedean operator norm the main term
already accounts for this index.

For the comparison on conjugate coordinates we use
$h_L(S)=d^{-1}\sum_{\sigma\in G}h_L^{(0)}(\sigma S)$.
Section~\ref{commonheight} checks that the same finite loss
applies after this average. We do not need the preliminary
height itself to be invariant under the integral matrices
representing the Galois action.

\Needspace{4\baselineskip}\proofstep{Additivity over prime ideals}
The preceding normalization specifies a local length
even when $p$ ramifies. At positive integer precision $m$ all objects
$P_S$ and the images $[T]_\omega P_S$ are stable under
\[
       \mathcal O/p^m\mathcal O=
       \prod_{\mathfrak p\mid p}
                 \mathcal O/\mathfrak p^{m e_{\mathfrak p}},
 \qquad e_{\mathfrak p}=\operatorname{ord}_{\mathfrak p}p .
\]

In fact the action is given by the integral multiplication
matrices, and matrices divisible by $p^m$ act by zero.
The idempotents in this product agree upon decreasing
precision. Their images form a direct sum by orthogonality
and the identity decomposition. For a quotient stable under
the action define its $\mathfrak p$-length to be the
length on that component divided by
$f_{\mathfrak p}=[\mathcal O/\mathfrak p:\mathbb F_p]$.

Take limits of truncated lengths for unbounded quotients.
For $A\subseteq P_S$ these truncations are
$P_S/(A+p^mP_S)$, and additivity follows by passing
to limits in the induced exact sequences. More explicitly,
for $A\subseteq B\subseteq P_S$ the kernel at stage $m$
is $B/(A+(B\cap p^mP_S))$, whose length increases to
$[B:A]$ by the induced precision filtration.
Consequently
\begin{equation}\label{fieldweights}
 \frac{\log p}{d}[(e(TS))^\circ:[T]_\omega P_S]
   =\sum_{\mathfrak p\mid p}
       \frac{\log N\mathfrak p}{d}\ell_{\mathfrak p}(T,S).
\end{equation}

Choose $\pi$ of order one at $\mathfrak p$ and zero
at the other primes over $p$ by the Chinese remainder
theorem~\cite[Tag~00DT]{stacks}. Prescribe a nonzero class in
$\mathfrak p/\mathfrak p^2$ and the class of $1$ at each other prime.
It acts invertibly on the other components. Thus by
\eqref{scalarindex} its length on the designated
component before division is $f_{\mathfrak p}r_L(S)$.
A local unit is invertible at all precisions, so
multiplicativity gives the normalized formula
\[
 \ell_{\mathfrak p}(a,S)=
                \operatorname{ord}_{\mathfrak p}(a)r_L(S).
\]
The formula for a pure quotient follows by subtraction,
using the intersection property in the proof of
Proposition~\ref{localscalar}. This gives the convention
of Section~\ref{lifts} at all primes.

The two truncation inequalities in that
section do not require a basis of elementary divisors.
For an image $A\subseteq P$ on the indicated component
put $D_j=\ell(P:A+\pi^jP)$ for integers $j\ge0$.
For positive integers $a,w,j$, multiplication by $\pi$
surjects from
$(A+\pi^{j-1}P)/(A+\pi^jP)$ onto
$(A+\pi^jP)/(A+\pi^{j+1}P)$.
Thus $D_j-D_{j-1}$ is decreasing and
\[
      D_{aw}\le wD_a,\qquad
      \ell(A:A\cap\pi^jP)=jr_L(P)-D_j
                              \ge j(r_L(P)-D_1).
\]
Here $P$ denotes the pure lattice of the target and
$r_L(P)$ its normalized rank. This proves both
inequalities for arbitrary real ranks.

\subsection{Reduction of a fixed presentation}\label{resfield}
\label{reductionwords}
\sectionopening{In this subsection, we use the reduction map \eqref{fieldred} to estimate the loss of rank in a fixed presentation, including at ramified primes.}

For $\iota:\mathcal O\to\overline{\mathbb F}_p$
put $B_\iota=(\iota\omega_j)_j$, acting on each block,
and define
\begin{equation}\label{fieldred}
                  R_\iota(S)=B_\iota R_p(eS).
\end{equation}
For $T$ with entries in $\mathcal O_L$ the multiplication table gives
$B_\iota\overline{[T]_\omega}=\iota(T)B_\iota$.
Thus $\iota(T)R_\iota(S)\subseteq R_\iota(TS)$ by
\eqref{windowloss}. Products and coordinate symmetries
commute with this operation. Also $R_\iota(U_L)=R_p(U)$
since at least one basis vector has nonzero residue.

Suppose now $p$ unramified. Stacking the $d$ coefficient vectors
$B_\iota$ gives an invertible matrix by the discriminant
criterion. In these coordinates the multiplication
matrices act diagonally. Their span over
$\overline{\mathbb F}_p$ contains all the coordinate
projectors, again by invertibility. Thus the stable
object $R_p(eS)$ becomes the product of its
$R_\iota(S)$. Within one prime the ranks coincide by
\eqref{frobregular} applied to $B_\iota$. Their sum
is $f_{\mathfrak p}r_L(S)$ by the preceding calculation,
since $p$ itself has order one.

Hence
\begin{align}
 r(R_\iota(S))&=r_L(S),\notag\\
 r(R_\iota(TS))-r(\iota(T)R_\iota(S))
                 &\le\ell_{\mathfrak p}(T,S).
                                         \label{embedloss}
\end{align}
Indeed apply the same splitting to the image modulo
$p$ of $[T]_\omega P_S$. Its ranks within a prime are
equal by \eqref{frobregular} with matrix
$B_\iota[T]_\omega$. The difference is the normalized
truncated length at depth one. For arbitrary $S,U$ in the same power, order preservation gives
\[
 R_\iota(S\cap U)\le R_\iota(S)\cap R_\iota(U).
\]
Hence the first equality in \eqref{embedloss} gives
\[
 \delta(R_\iota(S),R_\iota(U))
 \le r_L(S)+r_L(U)-2r_L(S\cap U)=\delta_L(S,U).
\]
Only the inclusion is needed here. The intersection after
reduction can have larger rank.

Finally if $\sigma\in\Gal(L/\Q)$, its matrix in the
integral basis is unimodular. The two image inclusions
for it and its inverse give
\[
             R_\iota(\sigma S)=R_{\iota\circ\sigma}(S).
\]
When $\iota\circ\sigma=\iota^p$, ranks of tests on
the right are therefore obtained by inverse Frobenius
on the coefficients of the tests on the left before
applying $\sigma$. Explicitly
$r(T R_\iota(\sigma S))=r(T^{(1/p)}R_\iota(S))$
by \eqref{frobregular}. This specifies the direction
of the action.

The same comparison holds for a whole list of steps.
Put $S=\bigoplus_j S_j$, where $S_j$ may be any
step of a completed flag, and let $B$ be the block
matrix with $B_\iota$ on each coefficient block.
If $\iota\circ\sigma=\iota^p$, then
\[
 \begin{aligned}
 r\left(T\prod_j R_\iota(\sigma S_j)\right)
 &=r\left((T^{(1/p)}B)^{(p)}R_p(eS)\right)\\
 &=r\left(T^{(1/p)}B R_p(eS)\right)
 =r\left(T^{(1/p)}\prod_j R_\iota(S_j)\right).
 \end{aligned}
\]
Indeed the entries and their $p$th roots lie in one
finite field at a sufficiently large stage, and
$R_p(eS)$ descends to $\mathbb F_p$. Apply this
identity to the matrices $A$ and $\binom A C$
on the same product and subtract to obtain the
comparison for $C(\ker A)$ on that product.

\Needspace{4\baselineskip}\proofstep{Taking one layer at a ramified prime}
There is a version of \eqref{embedloss} at every prime.
Fix $\mathfrak p\mid p$, put $f=f_{\mathfrak p}$,
and take $\pi$ as above. Write
$P(S)$ for the $\mathfrak p$-component of $P_S$,
$D$ for the component of its ambient lattice, and
$P_m(S)$ for the image in $D/\pi^mD$.
On component quotients write $r_*$ for the original length
divided by $f$ and $\Delta_*$ for the corresponding distance.

\begin{proposition}\label{ramifiedlayer}
For every positive integer $m$ one has
\begin{equation}\label{uniformizerpure}
 P(S)\cap\pi^mD=\pi^mP(S),\qquad
                  r_*(P_m(S))=m r_L(S).
\end{equation}
After scalar extension to $\overline{\mathbb F}_p$,
the first layer $P_1(S)$ identifies in residue coordinates
with the product of $R_\iota(S)$ over the $f$ embeddings
above $\mathfrak p$. Each factor has rank $r_L(S)$.
For every integral $V$ and each such embedding,
\[
 r(R_\iota(VS))-r(\iota(V)R_\iota(S))
   =r_*\big(P(VS)/(VP(S)+\pi P(VS))\big)
   \le\ell_{\mathfrak p}(V,S).
\]
\end{proposition}
\begin{proof}
Take $q$ with $e_{\mathfrak p}q\ge m$.

On the chosen component write $P=P(S)$ and
$u=p^q/\pi^m$. Since $e_{\mathfrak p}q\ge m$,
$u$ belongs to the local ring. At precision $n$ it acts
by a representative modulo $\mathfrak p^{n e_{\mathfrak p}}$.
These actions commute with projection and preserve $P$.
Applying the component projector to
$P_S\cap p^q\Lambda=p^qP_S$ gives
$P\cap p^qD=p^qP$. Hence
\[
 P\le D\cap(\pi^m)^{-1}P
 \le D\cap(p^q)^{-1}P=P.
\]
For the second inclusion compose with $u$.
For the equality use injectivity of $p^q$ on closed
objects, or project from precision $n+q$ to $n$
before cancelling $p^q$. Taking the image under
$\pi^m$ now gives $P\cap\pi^mD=\pi^mP$.
The scalar length of $\pi^m$ now gives \eqref{uniformizerpure}.

The map to the first layer is induced on the ambient
coefficients by
\[
 \mathcal O/p\mathcal O\longrightarrow
 \mathcal O/\mathfrak p,\qquad
 (\mathcal O/\mathfrak p)\otimes_{\mathbb F_p}
             \overline{\mathbb F}_p
    \xrightarrow{\ \sim\ }\prod_{\iota\mid\mathfrak p}
                              \overline{\mathbb F}_p .
\]
Indeed on the chosen component the first map kills
exactly the multiples of $\pi$, since $pD\subseteq\pi D$.

The second is the splitting of the separable residue
field, obtained by factoring the minimal polynomial of
a generator into distinct linear factors. Thus the
composite after scalar extension has coefficient vectors $B_\iota$,
even for $e_{\mathfrak p}>1$. Its image on $R_p(eS)$ is stable under
all coordinate projectors of the product, since they
are linear combinations of the residue multipliers.
Its rank is $f r_L(S)$ by \eqref{uniformizerpure}.
Frobenius permutes the coefficient vectors transitively and preserves
their ranks by \eqref{frobregular}.

Put $A=VP(S)$ and $B=P(VS)$. The map on first layers is
\[
 P(S)/\pi P(S)\longrightarrow B/\pi B,\qquad
 x\longmapsto Vx\bmod\pi B .
\]
Its image is $(A+\pi B)/\pi B\simeq A/(A\cap\pi B)$.
For $V=\pi I$ on a full coordinate this image is zero,
although $A/\pi A$ has normalized length one.
After scalar extension the image splits into the
images of $\iota(V)$ on $R_\iota(S)$ by the same
projectors as above. The ranks of these $f$ factors
agree by \eqref{frobregular} applied to $B_\iota[V]_\omega$.
Thus
\[
 r_L(VS)-r(\iota(V)R_\iota(S))
 =r_*(B/(A+\pi B))\le r_*(B/A).
\]
\end{proof}

\Needspace{4\baselineskip}\proofstep{Reducing all equations in a fixed presentation}
For a word $T$ distinguish $R_\iota(T)$ from the
expression $T_\iota$ obtained by reducing the steps
and performing the indicated operations in the residue
space. Write the word as in \eqref{rowpresentation}
over $L$, with matrices $B,C$ integral over $\Z$ and
variables in a product $U$ of extended steps.
Here integrality means entries in $\mathcal O$.
When converting an expression to this form, clearing
scalar denominators is valid also after reduction at
all primes away from a fixed finite set. Keep the
presentation fixed. Put $W=\binom{C}{B}$ and
\[
 H(V)=dk\log2+
 \sum_j\log\left(1+\sum_i|([V]_\omega)_{ji}|\right),
\]
where $k$ is the number of input coordinates over $L$
and the sums use all output coordinates and columns of the expanded
matrix.

Let $\mathcal P_0$ be the finite set of rational primes below
the prime ideals excluded in clearing denominators. Then
\begin{equation}\label{wordreductionloss}
 \sum_{p\notin\mathcal P_0}\log p\sum_{\iota:\mathcal O\to\overline{\mathbb F}_p}
      \delta(T_\iota,R_\iota(T))
                  \le H(C)+H(W).
\end{equation}
In fact choose a positive integer $m=m(\mathfrak p)$ separately
at every prime ideal. On its component set
\[
 Q_m=B(P_m(U)\cap\ker C),\qquad
 d_m(V)=m r_L(VU)-r_*(VP_m(U)).
\]
By \eqref{uniformizerpure} the latter defect is
the length of $P(VU)/(VP(U)+\pi^mP(VU))$ divided by
$f$. Projecting the joint image of $W$ onto the
first coordinates gives
\[
 r_*(Q_m)=m r_L(T)+d_m(C)-d_m(W).
\]

The excess in $P_m(U)\cap\ker C$ over
$P_m(U\cap\ker C)$ is $d_m(C)$ by rank subtraction.
Their images under $B$ differ by at most this amount
and the smaller image lies in $P_m(T)$. Put $D=P_m(T)$ and $z=r_*(Q_m)-r_*(Q_m\cap D)$.
The preceding inclusion gives $z\le d_m(C)$. Hence
\[
 \Delta_*(Q_m,D)=2z+r_*(D)-r_*(Q_m)
 =2z-d_m(C)+d_m(W)\le d_m(C)+d_m(W).
\]
Bound each defect by the full component length and
apply \eqref{fieldweights} and \eqref{matrixindexbound}
to the two expanded matrices on $eU$. We obtain
\begin{equation}\label{alllayerloss}
 \sum_{\mathfrak p}\log N\mathfrak p\,
   \Delta_*(Q_{m(\mathfrak p)},P_{m(\mathfrak p)}(T))
                    \le H(C)+H(W).
\end{equation}
At $m=1$ the product in Proposition~\ref{ramifiedlayer}
turns the equations and outputs into the separate
residue systems.

For $p\notin\mathcal P_0$ the factors of $Q_1$ and
$P_1(T)$ after scalar extension are respectively
$T_\iota$ and $R_\iota(T)$. Hence
\[
 \sum_{\iota\mid\mathfrak p}\delta(T_\iota,R_\iota(T))
       = f\Delta_*(Q_1,P_1(T)).
\]
Since $\log N\mathfrak p=f\log p$ this
proves \eqref{wordreductionloss}. For the presentation
itself \eqref{alllayerloss} requires no exclusions.
In particular the estimate for a single embedding is
$(H(C)+H(W))/\log p$, uniformly even if the steps
vary with $p$.

The sum in \eqref{alllayerloss} uses a single product $U$ and
one pair $B,C$ for all primes. Only the truncation depths may
vary in this sum. For a single embedding we may first fix
the steps at that prime and then discard the remaining
nonnegative terms.

For example, take any sequence $p_j\to\infty$ and
one residue embedding $\iota_j$ at each prime. In a
metric ultraproduct along any free ultrafilter the map
\[
             T\longmapsto (R_{\iota_j}(T))_j
\]
on words is an isometry. Indeed the images of $T,S$
and $T\cap S$ can all be evaluated by their reduced
expressions with errors tending to zero, by the
preceding bound. Use \eqref{embedloss} for their ranks
and the dimension formula for distance.

The same
reasoning shows that all finite word operations commute
with the map. A fixed nonzero denominator is invertible
at all but finitely many primes, so coefficients of
$L$ act by their residue sequences. The isometry
extends to the completion by density and agrees there
with the displayed map by nonexpansion.

Its image is
the closed system generated by the fixed reduced steps
using these coefficient sequences. This conclusion
does not bound expressions whose matrices grow with
$j$ unless the displayed contributions are controlled. For
the exact identities at a single prime we need the
next argument.

\subsection{Sums of integral lifts and equations on two chains}\label{twostepjoin}
\label{gridmatrices}
\sectionopening{Proposition~\ref{purestepsum} identifies the integral sum of two designated steps. We use it to compute the ranks of equations on their two chains.}

\additionalresult
\begin{proposition}[The sum of two integral lifts]\label{purestepsum}
For the designated steps $U=F_x(b)$ and $V=F_y(c)$,
the integral lifts satisfy
\begin{equation}\label{stepjoins}
              (U+V)^\circ=U^\circ+V^\circ .
\end{equation}
\end{proposition}
\begin{proof}
It suffices to prove the equality over $\Q$, since
extension takes $d$ copies in the fixed integral basis.
To obtain the integral sum before saturation, we compare
the images at every finite precision.

In Theorem~\ref{intervalkernels}
take the matrix $(1,1)$ with tags $(\xi x,-\xi b)$
and $(\xi y,-\xi c)$. Its loss is zero by the
two-column equality. For the interval from $0$ to
$m>0$ this gives
\[
 \dim\big((A_{x,m}\cap E)+(A_{y,m}\cap E)\big)
   =\int_{-m}^0
      r\big(F_x(b+t/\xi)+F_y(c+t/\xi)\big)\dd t ,
\]
where $A_{x,m},A_{y,m}$ are the two variable images
at precision $m$ and $E=O/p^mO$. Write $P=(U^\circ)_m$, $Q=(V^\circ)_m$ and
$C_x=A_{x,m}\cap E$, $C_y=A_{y,m}\cap E$.
By the upper ray construction $P\le C_x$, $Q\le C_y$.
Put
\[
 \epsilon_x=\int_{-m}^0
    \Pr(b+t/\xi\le G_x<b)\dd t
\]
and define $\epsilon_y$ with threshold $c$.
The one-column formula gives
$\dim C_x-\dim P=\epsilon_x$ and similarly for $y$.
The integral for $\dim(C_x+C_y)$ is at least $m r(U+V)$
by nesting. Hence
\[
 0\le m r(U+V)-\dim(P+Q)
 \le \dim(C_x+C_y)-\dim(P+Q)
 \le \epsilon_x+\epsilon_y .
\]
For $\|x\|>0$ we have
$\epsilon_x\le m^2/(2\xi\sqrt{2\pi}\,\|x\|)$.
For $G_x=0$ the error vanishes when $b\le0$,
and also when $b>0$ and $\xi b>m$. The same holds
for $y$. Thus $P+Q$ has the full dimension of
$((U+V)^\circ)_m$ at every prime and precision.
Inclusion and separation give \eqref{stepjoins}.

\end{proof}\endgroup

\begin{proof}[Proof by volumes]

For an integrable decreasing flag $F$ let
$\mathcal L(F)=\bigvee_t p^{-t}F(t)^\circ$ as in
Lemma~\ref{chainvol}. For $\xi>0$ use the flags
$F(t)=F_x(b+t/\xi)$ and $G(t)=F_y(c+t/\xi)$.
Write $A=\mathcal L(F)$, $B=\mathcal L(G)$, so
$A=p^{\xi b}N_p(\xi x)$ and likewise for $B$.
The inclusion $A+B\subseteq\mathcal L(F+G)$ is an
equality. Indeed the right hand volume is the global
two-column value by \eqref{chainint}, and the left
hand volume is the local one by \eqref{localvol}.
They agree by Lemma~\ref{pairexact}. The reverse
inclusion $\mathcal L(F\cap G)\subseteq A\cap B$
is also an equality by modularity of volume and of
the step ranks.

For any such flag $H$, its join with the zero-weight
flag corresponds under $\mathcal L$ to adjoining $O$.
Indeed below zero all the shifted terms of the join
are supplied by $O$, and above zero they are the
old terms. The convention at zero does not change
the result. By modularity we also have
\[
 \nu(\mathcal L(H)\cap O)
        =\int_{-\infty}^0 (r(H(t))-1)\dd t .
\]
Apply this to $F,G,F\cap G,F+G$. Rank additivity
under the integral gives
\[
            (A\cap O)+(B\cap O)=(A+B)\cap O
\]
by inclusion and equality of volumes. The right side
contains $(U+V)^\circ$ by the term at $t=0$.
At each fixed precision $m$ the two summands on the
left converge in rank to the images of $U^\circ$
and $V^\circ$ by \eqref{liftlimit}. Addition is
continuous in this finite residue space. Passing to the
limit and using separation over all $m$ gives
\eqref{stepjoins}.
\end{proof}

By Proposition~\ref{purestepsum} and \eqref{fieldred},
\[
 R_\iota(U_L+V_L)=R_\iota(U_L)+R_\iota(V_L).
\]
The dimension identity and Proposition~\ref{ramifiedlayer}
then give, at every prime,
\[
 R_\iota(U_L\cap V_L)=R_\iota(U_L)\cap R_\iota(V_L).
\]
Thus the pair law of the generating flags survives in
the residue system. The calculation makes no assertion
of exact reduction for arbitrary sums of words.

\Needspace{4\baselineskip}\proofstep{All finite lattice operations on two chains}
The pair calculation gives more than preservation of
individual intersections. Let $\mathcal D$ be the lattice
generated under finite sums and intersections by the
steps of two fixed original observations $F_x,F_y$,
including $0,\top$. Then
\begin{equation}\label{twogridpure}
 (S+T)^\circ=S^\circ+T^\circ,\qquad
 (S\cap T)^\circ=S^\circ\cap T^\circ
                  \qquad(S,T\in\mathcal D).
\end{equation}
Here the first sum on the right is the integral sum
before saturation. In particular reduction preserves
every expression in $\mathcal D$.

To prove this fix finite subchains $A_i,B_j$ from bottom
to top in increasing order, and precision $m>0$. Write
$[S]_m$ for the image of $S^\circ$ in $O/p^mO$, using
length divided by $m$ as rank in this interval. Purity
gives $r_m([S]_m)=r(S)$. By \eqref{stepjoins}
\[
 [A_i+B_j]_m=[A_i]_m+[B_j]_m,\qquad
 [A_i\cap B_j]_m=[A_i]_m\cap[B_j]_m .
\]
The second identity follows by inclusion and subtraction
of ranks. Thus the grids in the two lattices have identical
increments.

For each lower set $H$, the sum of the reduced
grid terms lies in the reduction of their sum and both have
rank $\sum_{(i,j)\in H}p_{ij}$ by \eqref{gridflag}.
Consequently
\[
 \left[\sum_{(i,j)\in H}(A_i\cap B_j)\right]_m
       =\sum_{(i,j)\in H}([A_i]_m\cap[B_j]_m).
\]
Unions and intersections of lower sets give the lattice
operations on these sums in both intervals. They include
the two chains and hence every expression under consideration
after taking sufficiently large finite subchains. Therefore
$[S+T]_m=[S]_m+[T]_m$ for every $m$. Integral sums commute
with these projections, so separation proves the first
part of \eqref{twogridpure}. The second follows directly
from purity and the meet rule. This argument never identifies
an arbitrary integral intersection with the intersection of
its reductions.

Over $L$ the same conclusion on the extended grid follows
by restriction of scalars, and at an unramified embedding
one may equally run the grid argument directly with
$R_\iota$. For example for $\alpha,\beta\ge0$ we get
\[
 R_\iota(\alpha F_x\boxplus\beta F_y)
      =\alpha R_\iota F_x\boxplus\beta R_\iota F_y .
\]
First use upper level sets of the sum of the two weights
on finite grids, then use clipping, rounding and contraction.
The same proof preserves distances between any two such
sums, since the common grid masses agree. The proof of
\eqref{stepjoins} uses only the first equality in
Lemma~\ref{pairexact}. Thus Proposition~\ref{prepair}
suffices wherever the pure realization has been made
before replication.

\par{For a fixed finite list of expressions formed from
scalar matrices, products, sums and intersections one can strengthen
\eqref{wordreductionloss} to exact agreement outside a
finite set when all variables belong to the lattice
of these two chains. The exceptional set can be chosen
independently of the thresholds and of the chains.}

Use the grid $D_\alpha=A_i\cap B_j$, $\alpha=(i,j)$,
and its masses $p_\alpha$ as in \eqref{gridflag}.
Over a field $K$, for a scalar subspace $L\le K^r$
write $LD$ for the image of $\dim_K L$ copies of $D$
under a basis matrix of $L$. Scalar change of basis
shows that $r(LD)=\dim_K L\cdot r(D)$. For any family
of subspaces with $L_\alpha\supseteq L_\beta$ when
$\alpha\le\beta$, put
\[
                 X(L)=\sum_\alpha L_\alpha D_\alpha .
\]

Then
\begin{equation}\label{gridmatrixrank}
 r(X(L))=\sum_\alpha p_\alpha\dim_K L_\alpha,\qquad
 X(L)\cap X(M)=X((L_\alpha\cap M_\alpha)_\alpha).
\end{equation}
Indeed adjoin the terms in a linear extension of the
grid order. At $\alpha$ let $D^-$ be the sum of the
strict predecessors and $E$ the sum of all preceding
grid objects. By \eqref{gridflag}, $D_\alpha\cap E=D^-$.
The preceding matrix sum lies in $E^r$ and contains
$L_\alpha D^-$. Its intersection with the new term
is therefore exactly $L_\alpha D^-$, by changing
coordinates to make $L_\alpha$ a coordinate subspace.
This proves the rank formula. Sums are computed pointwise
on scalar subspaces, so the meet identity follows from
inclusion and the two dimension formulas.

Images under a scalar matrix $V$ are computed by
$L_\alpha\mapsto V L_\alpha$ directly. Inverse images
are computed by $L_\alpha\mapsto V^{-1}L_\alpha$,
by intersecting with the constant graph of $V$ and
projecting. Products use direct sums. Thus every word
in steps of these two chains has this form. At each
cell its scalar expression is obtained simply by
replacing each input step by $K$ or zero according
to membership of the cell in its lower set.

Take $K=L$ now for the number field. For a fixed
expression with $k$ input steps there are at most
$2^k$ scalar computations. Record basis matrices,
nonzero pivots and denominators in each computation
and exclude their bad primes as well as ramified
primes. Outside this finite set all the scalar
computations reduce with unchanged dimensions.
By \eqref{twogridpure} the same is true of the grid
masses. Thus the evaluated word has its original rank.

It is contained in the pure reduction of the original
word: use its expression as a sum of $L_\alpha D_\alpha$,
clear the recorded denominators and apply the image
inclusion preceding \eqref{embedloss} to each term.
Rank equality proves
\[
                         T_\iota=R_\iota(T).
\]
The argument also applies to variables specified by
arbitrary lower sets of the same grid, with $k$ counting
these variables. In particular it needs no uniform
bound on the number of cells.

\proofstep{Taylor conditions on the grid}
Suppose each step of each $z_i$ in \eqref{polypres}
belongs to the same grid. Write $w_i(\alpha)$ for
the weight at a cell, using nested lower sets for
the steps, and put
\[
 k_i(\alpha)=R_i-w_i(\alpha),\qquad
 D_\alpha(X)=\prod_i(X-a_i)^{k_i(\alpha)},\qquad
 k(\alpha)=\sum_i k_i(\alpha).
\]
Here $D_\alpha(X)$ denotes a polynomial, distinguished
from the grid object $D_\alpha$. Cells of zero mass
can be ignored.

On the cell the scalar equations just
kill Taylor coefficients of orders $0,\ldots,k_i(\alpha)-1$.
Thus, whenever the nodes are distinct in the field,
\begin{equation}\label{gridtaylor}
 \begin{aligned}
 (W_e)_\alpha&=D_\alpha(X)\,K[X]_{<e-k(\alpha)},\\
 r(W_e)&=\sum_\alpha p_\alpha(e-k(\alpha))_+,\\
 Y_x(b)&=\sum_{\alpha:\,\sum_i w_i(\alpha)\ge b}D_\alpha .
 \end{aligned}
\end{equation}
The first space is zero for $e\le k(\alpha)$.

For $x$ off the nodes or at infinity, evaluation
in the first line is onto precisely when $e>k(\alpha)$.
This is the displayed weight condition for
$e=\max(0,R-\lceil b\rceil+1)$. For $e=0$ the family is zero. For $e\ge 2R+1$ the polynomial
$\prod_i(X-a_i)^{2R_i}$ with arbitrary coefficient belongs
to $W_e$. After homogenizing to degree $e-1$ its factors are
linear, including the additional factors at infinity.
Saturation therefore gives the full step. For $1\le e\le 2R$
at $x=a_i$ apply Lemma~\ref{nodeformula}.
On an active cell take $f_{h-k_i(\alpha)}=D_\alpha(X)$
and all other $f_l=0$, with $h=2R_i$. The first $h$
coefficients vanish and the coefficient at order $h$
is $\prod_{j\ne i}(a_i-a_j)^{k_j(\alpha)}\ne0$.

On an inactive cell every input is zero. This proves
the last line also at a prescribed node. In particular
for every unramified reduction keeping the integral
nodes distinct, $\Delta_e=0$ for all $e$, and the
modified evaluation flags commute with reduction by
\eqref{twogridpure}. There is no additional restriction
on the characteristic from factorials since the tests
use Taylor coefficients. For example, weights
$(2,-1,1)$ on a cell with three ranges all equal to
two require the factor $(X-a_2)^3(X-a_3)$.

The cell
first occurs at length five, with weight two.
Ordinary evaluation at $a_2$ kills it, whereas the
modified test uses $f_1$ and recovers it. For inputs
outside a common grid the estimates in
Section~\ref{atnode} are still needed.

\subsection{The index at the exceptional primes}\label{gridindices}
\sectionopening{In this subsection, we extend the calculation in \eqref{gridmatrixrank} to local indices at primes dividing nonzero minors.}

The same grid gives a formula at every prime, including
those dividing nonzero minors. Work first over $\Q$.
For an integral matrix $V$ whose columns span the target put
\[
 \Phi_p(V,w)=\max_I
 \left\{\sum_{i\in I}w_i-\operatorname{ord}_p(\det V_I)\right\},
 \qquad
 \Phi_*(V,w)=\max_I\sum_{i\in I}w_i .
\]
Here $I$ runs over nonsingular sets of $r$ columns for $r$ output coordinates.
Let $V$ contain the identity columns. On the finite
grid let $0\le c_i(\alpha)\le m$ be nondecreasing in
the grid order, and let
\[
 P_\alpha=D_\alpha^\circ,\qquad
 M=\sum_{\alpha,i} v_i p^{c_i(\alpha)}P_\alpha .
\]
We keep $m>0$ real. Columns one wishes to discard at
a particular cell can be given weight $m$ there.

\begin{proposition}\label{gridwindow}
In the closed integral calculus one has
\begin{equation}\label{gridminor}
 \ell_m(M)=\sum_\alpha p_\alpha
             \big(rm+\Phi_p(V,-c(\alpha))\big).
\end{equation}
In particular for any integral matrix $W$ on variables
restricted to steps of this grid, let $W_\alpha$ retain
the columns allowed on cell $\alpha$. Write
$b_{\alpha j}$ for the orders of its nonzero Smith
factors. With $U$ the product of the given steps,
\begin{align}
 m\,r(WU)-\ell_m(WU^\circ)
   &=\sum_\alpha p_\alpha\sum_j\min(m,b_{\alpha j}),
                                      \label{gridsmith}\\
 [(WU)^\circ:WU^\circ]
   &=\sum_\alpha p_\alpha\sum_j b_{\alpha j}.\notag
\end{align}
The same formulas apply with steps given by lower sets.
\end{proposition}
\begin{proof}
For fixed weights $c$ and pure $P$ put
$T_c(P)=\sum_i v_i p^{c_i}P$.

Choose a minimizing basis
$I$ for $\sum_{i\in I}c_i+\operatorname{ord}_p\det V_I$,
and write $B=V_I$. Cramer's rule and replacement of
column $i\in I$ by $v_j$ give
\[
 c_j+\operatorname{ord}_p(B^{-1}v_j)_i\ge c_i,\qquad
 T_c(P)=B\prod_{i\in I}p^{c_i}P .
\]
For the inclusion from left to right, clear the
denominators by a common power of $p$ times a unit
and use the shift inequality, then cancel the common
factor. In particular $p^mP^r\le T_c(P)\le P^r$.

By Smith reduction over the principal ideal domain
$\Z_{(p)}$~\cite[Theorem~2.1(4)]{stanley}, followed by
\eqref{closedexact} for the injective map $B$,
\[
 [P^r:T_c(P)]
   =\operatorname{rk}(P)
       \left(\operatorname{ord}_p\det B+\sum_{i\in I}c_i\right).
\]
Indeed each unit change preserves $P^r$ and the
relative length of the shift by $b\ge0$ on $P$ is
$b\operatorname{rk}(P)$.

For $Q\le P$ pure we also have
\begin{equation}\label{scalarmeet}
 T_c(P)\cap Q^r=T_c(Q).
\end{equation}
The inverse image of $Q^r$ under $B$ in the integral
power is $Q^r$ by the adjugate and purity. In a single
position $p^{c_i}P\cap Q=p^{c_i}Q$, again by purity.
These inverse images can be taken before the closed
image. Indeed at any output precision impose membership
in $Q^r$ at deeper precisions and project, as in
Section~\ref{satproof}.

Alternatively, to enforce it on
the inputs at precision $a$ it suffices to enforce it
on the output at $a+\operatorname{ord}_p\det B$ by
the adjugate. Since $T_c(P)$ contains $p^mP^r$,
\eqref{scalarmeet} holds on the images at precision
$m$ by modularity inside $P^r$. Here the image of
$P^r$ has kernel $p^mP^r$.

Add the terms $T_{c(\alpha)}(P_\alpha)$ in a linear
extension as in \eqref{gridmatrixrank}. In the notation
there the intersection of $[D_\alpha]_m$ with $[E]_m$
is $[D^-]_m$ by \eqref{twogridpure}. Therefore
\eqref{scalarmeet} gives the upper bound
$T_{c(\alpha)}((D^-)^\circ)$ modulo $p^m$ for the
overlap with the preceding sum. The reverse inclusion
holds since the weights on every strict predecessor are
no larger and their integral objects sum to
$(D^-)^\circ$ by \eqref{twogridpure}. This proves
\eqref{gridminor} by subtraction of the two lengths.
The single-cell calculation used here is
\[
 \ell_m(T_c(P))=rm\operatorname{rk}(P)-[P^r:T_c(P)].
\]

For \eqref{gridsmith} append standard columns at weight
$m$ and give the original columns weight zero where
allowed and $m$ elsewhere. The single-cell length per
unit rank is $\sum_j(m-b_{\alpha j})_+$ by Smith
reduction of $W_\alpha$ with the floor retained.
Subtract from $m$ times \eqref{gridmatrixrank} and
let $m$ increase to infinity for the closed length.
\end{proof}

\begin{corollary}\label{twominors}
For an admissible test using at most two partition filtrations $x,y$,
let $G_x,G_y$ have their flag pair law and set
$w_i=G_{x_i}+\beta_i$ using the same sample for all
occurrences. Then
\begin{equation}\label{twomax}
             J=\mathbb E\Phi_*(V,w),\qquad
             J_p=\mathbb E\Phi_p(V,w).
\end{equation}
Thus the global pair law determines all these local
tests. Their loss is supported on primes dividing
nonzero maximal minors, uniformly in the shifts.
\end{corollary}
\begin{proof}
First take bounded finite roundings of both flags.
For $J$ use \eqref{gridmatrixrank} at each level.
On a cell the scalar rank integral is the sum of the
weights of a maximum weight basis. Indeed scanning the
columns in decreasing weight and keeping each new
independent one gives a basis realizing every initial segment
rank. Integrating proves the first formula.

For $J_p$ use the chain lattices of these rounded flags.
Take
\[
 a\ge\max_{i,\alpha} w_i(\alpha),\qquad m>a-\min_{i,\alpha}w_i(\alpha),\qquad m>0.
\]
Translate
the image lattice by $p^a$. Its columns are the
sums in Proposition~\ref{gridwindow} with
$c_i(\alpha)=a-w_i(\alpha)$, by \eqref{twogridpure}
on each lower set. It contains $p^m\Lambda$, so
adding $ra$ back to $\ell_m(M)-rm$ gives the second
formula for the rounded volumes.

For each input use clipping followed by monotone
rounding. By \eqref{rayrep} and Lemma~\ref{chainvol}
the local lattices converge in the length metric.
Indeed for two ordered roundings on one flag the
directed length is bounded by the mean weight
difference, using inclusion and \eqref{chainint}.
Insert the smaller rounding to compare two arbitrary
roundings.

With the output floor fixed use
\eqref{floorimage}. The same bound by the sum of
the input errors holds on removing the floor by the
designated columns, first on the bounded lists and
then by \eqref{localvol}. On the right both maxima
change by at most $\sum_i|w_i-w'_i|$. This proves
\eqref{twomax} in the limit.
\end{proof}

\proofstep{The common supporting matrix in this case}
Choose the first maximizing basis $I$ of $\Phi_*$
in a fixed order. Then pointwise
\[
 \sum_p(\log p)(\Phi_*-\Phi_p)\le\log|\det V_I|.
\]
On bijections $\pi$ from coordinates to $I$ assign
probabilities proportional to $\prod_s|v_{s,\pi(s)}|$.
Write $q_{si}$ for the probabilities of the events
$\pi(s)=i$, zero outside $I$. The column sums are
$1_I$, and, writing $H$ for entropy,
\[
 \log|\det V_I|
 \le\log\sum_\pi\prod_s |v_{s,\pi(s)}|
 =H(\pi)+\sum_{s,i:q_{si}>0}q_{si}\log|v_{si}|
 \le E_V(q)
\]
by subadditivity of entropy~\cite[Theorem~2.6.6]{cover}. Average $q$ over the pair
law. Its column sums support $J$ since the chosen
basis remains a competitor at every other shift.
Concavity of $E_V$ gives \eqref{entropyheight} with
zero error. Thus after the two-chain identities are
available this estimate on the entire class of
matrices with two partition filtrations uses only ordinary determinants.

\section{From extremal systems to a spectral resolution}
\label{orderspectrum}
\sectionopening{In this section, we give the spectral decomposition used in
Section~\ref{spectral}. The original observation need not be
extremal. We express it as a weighted integral of the extremal
systems in \eqref{allnorm}.}

\subsection{Extremal systems and orthogonal increments}
\sectionopening{In this subsection, we use the distance formula \eqref{adjdistance} to study orthogonal increments of extremal systems.}

Work in the residue field $\overline{\mathbb F}_p$.
Use a countable list of independent coordinates over
$\mathbb F_p$ and finite changes of basis. A system
$X$ has flags $F_X(v)$ for
nonzero finite vectors and $H_X(\phi)$ for nonzero
finitely supported covectors, equivariant for the
action and contragredient action, invariant under
nonzero scalar multiples of their index.

In a coordinate system
with vectors $e_i$ and duals $e_i^*$ put $f_i=F_X(e_i)$,
$h_i=H_X(e_i^*)$. We require centering, opposition of
$f_i,h_i$, orthogonality across different indices for
each of the four pairings, and
\[
 F_X(e_i+e_j)\boxplus f_j=f_i\boxplus f_j,\qquad
 H_X(e_i^*+e_j^*)\boxplus h_j=h_i\boxplus h_j
                     \quad(i\ne j).
\]
For the line $s$ of a two-dimensional coordinate space
write $s^\perp$ for its annihilator in the dual plane,
and use the centered directions
\[
 X_s=\tfrac12(F_X(s)\boxplus H_X(s^\perp)),\qquad
 (X,Y)=(F_X(e_0),F_Y(e_0))_0,\qquad |X|^2=(X,X).
\]
Compatibility of $Y$ with $X$ means that in every coordinate system
\[
 (z,f_0^X)_0+(z,h_0^X)_0=0
 \qquad
 (z=f_0^Y,h_0^Y,f_1^Y,h_1^Y).
\]
By permutations these four equalities test both members of every pair of
$Y$ against every opposite coordinate pair of $X$ in
the same coordinate system.

\proofstep{Translations on the common split part}
We derive the rules for compatible systems from the metric.
Suppress the subscript on the
pairing. For an opposite pair $n,n'$ put
\[
 P(n,n')=\{x:(x,n)+(x,n')=0\}.
\]
The left side is always nonpositive by \eqref{super}.
Consequently $P(n,n')$ is a closed convex cone and
both pairings are additive on it. If $m,m'$ are
opposite and both belong to $P(n,n')$, the sums
$(m,n)+(m',n)$ and $(m,n')+(m',n')$ are nonpositive
and add to zero. This proves symmetry of splitting.
For a finite collection of mutually split pairs let
$P$ be the intersection of their split parts. It
contains every member of every pair.

For a member $n$ put $T_n x=x\boxplus n$ on $P$.
Then $T_{n'}T_n x$ has norm $|x|$ by additivity
of the two pairings, and
\[
 (x,T_{n'}T_nx)\ge |x|^2+(x,n)+(x,n')=|x|^2 .
\]
Thus $T_{n'}T_n x=x$. Reversing the pair and using
contraction gives an isometry of $P$ onto itself.

In fact for $w,w'\in P$ one has
\[
 (w,w')=(T_{n'}T_nw,w')
 \ge (T_nw,w')+(n',w')
 \ge (w,w')+(n,w')+(n',w')=(w,w').
\]
Thus $(w\boxplus n,w')=(w,w')+(n,w')$.
For two members $m,n$, allowing repetitions, set
$q=T_nT_m x$ and $b=m\boxplus n$. Then
\begin{align*}
 |q|^2&=|x|^2+|b|^2+2(x,b)=|x\boxplus b|^2,\\
 (q,x\boxplus b)&\ge (q,x)+(q,m)+(q,n)\\
 &\ge |x|^2+(x,m)+(x,n)+(q,m)+(q,n)=|q|^2 .
\end{align*}

For the first line $(x,b)=(x,m)+(x,n)$ follows
by expanding the isometry identity
$d(T_m x,T_m n)=d(x,n)$, using additivity against
$m$ and \eqref{super} for $(T_m x,n)$, which is
also additive since $n$ belongs to a split pair.
Equivalently, the two lower bounds for $(x,b)$
and $(m,b)$ sum to the exact value of $(T_m x,b)$.
Hence
\begin{equation}\label{splittranslations}
       T_nT_m x=T_mT_n x=x\boxplus(m\boxplus n).
\end{equation}
Taking $x=m'\boxplus n'$ shows that $b$ has opposite
$m'\boxplus n'$. Both pairings with this pair are
additive on $P$, which lies in its split part.
The proof also works after multiplying the two
members of each pair by the same nonnegative scalar.
Induction gives the rule for finite sums.

On the common splitting cone, translation by a member $y$ of a split pair,
$T_y(w)=w\boxplus y$, satisfies
\[
 (T_y w)\boxplus w'=T_y(w\boxplus w').
\]
Indeed
$(T_y w,w')_0=(w,w')_0+(y,w')_0$
by superadditivity in both directions, using
$T_{y^-}T_y w=w$ for the upper bound.
Expand both squared norms by this formula and
additivity against $y$. They agree, and the mutual
pairing is at least that number by superadditivity.
Applying this twice and using \eqref{splittranslations} gives
\[
 (T_m w)\boxplus(T_n w')=T_{m\boxplus n}(w\boxplus w').
\]

In a common coordinate system apply this to all coordinate
pairs of the systems in a compatible list. Within
one system distinct pairs split by orthogonality.
For distinct systems use the four splitting equalities
above and their translates.
The sum of two systems satisfies the vector shear
identity by grouping the summands first in the
basis $e_i+e_j,e_j$, applying the two individual
shears and regrouping in the basis $e_i,e_j$.

The dual shear follows by the same two basis changes
on covectors. Thus the sum remains compatible with
the list. If $Y=X+Z$ in this cone, then
$f_i^Z=f_i^Y\boxplus h_i^X$ and
$h_i^Z=h_i^Y\boxplus f_i^X$, proving cancellation.
The vanishing of the mixed pairings at distinct coordinates,
proved immediately below using only the split flags, proves the
remaining orthogonality for the sum. In particular if $Y=X+Z$
and a further system $W$ is compatible with $X,Y$, then $W$
is compatible with $Z$. Indeed in any coordinate system the two
flags of $Z$ at $i$ are $f_i^Y\boxplus h_i^X$ and
$h_i^Y\boxplus f_i^X$. Both lie in the split part of each
coordinate pair of $W$. Thus successive admissible differences
among mutually compatible systems remain mutually compatible.
For example if $X\le Y\le Z$ in a compatible list, then
$Z-X=(Z-Y)+(Y-X)$ is a system. We use vector space differences
in scalar products only, unless existence of the corresponding
system has been proved.

These formulas also give closedness of the order
under convergence of the coordinate flags, since all
identities and splitting equalities pass to limits.

In particular compatibility is
symmetric, and on compatible systems
\begin{equation}\label{centerpair}
 (X_s,Y_t)_0=\tfrac12(X,Y)
              \begin{cases}1&s=t,\\-1&s\ne t.\end{cases}
\end{equation}
To see the pairing calculation, in a common coordinate system
the four pairings on one coordinate have signs
$+,-,-,+$ by the two opposite splittings. The mixed
pairings on different coordinates vanish. Indeed
simultaneous change of basis makes each such pairing
independent of the two distinct indices.

For example,
by additivity on the common split part,
\[
 n(f_0^X,h_1^Y)_0
   =\left(f_0^X,\mathop{\boxplus}_{j=1}^n h_j^Y\right)_0,
 \qquad
 \left\|\mathop{\boxplus}_{j=1}^n h_j^Y\right\|^2=n|Y|^2 .
\]
Divide by $n$ and use Cauchy. Either member of either
pair can be used here. Apply the common
splittings to the two summands of each centered
direction in the basis $s,t$ for $s\ne t$ or in a
basis starting with $s$ for $s=t$.
The two different directions of one system are opposite.

Addition of compatible systems is componentwise
$\boxplus$. Write $X\le Y$ if $Y=X+Z$ for a compatible
system $Z$. In calculations among mutually compatible
systems use the closed order, cancellation and the
extension of the pairing by bilinearity on sums and
differences.

The distance on the first component is
$|X-Y|$, also the distance on the dual component.
In particular on a common compatible cone we may
compute in its real inner product space: the squared
length of a formal difference of two positive sums
is the squared distance of the corresponding flags.

For three distinct directions put
\[
       D(A,B;Y)=-(Y_u,A_s\boxplus B_t)_0 .
\]
This is independent of the ordered triple by the
projective action. The following rules are used
in the argument:
\begin{align}
 D(A+C,B+C;Y)&=D(A,B;Y),\notag\\
 D(A,C;Y)&\le D(A,B;Y)+D(B,C;Y),\notag\\
 D(A,B;Y)&=(A-B,Y)/2\qquad(B\le A),\label{Dtriangle}\\
 2D(A,B;B)&\le(A-B,B)\quad\Longrightarrow\quad B\le A .
                                                     \label{Dorder}
\end{align}
In the basis $s,t$ the summands in the following
identities split along the same coordinate pairs.
Regrouping and cancelling opposite directions gives
\[
 \begin{aligned}
 (A+C)_s\boxplus(B+C)_t&=A_s\boxplus B_t,\\
 (A_s\boxplus B_t)\boxplus(B_s\boxplus C_t)
       &=A_s\boxplus C_t .
 \end{aligned}
\]
Apply the negative pairing with $Y_u$ and use
\eqref{super} in the second identity. If $A=B+E$,
then $A_s\boxplus B_t=E_s$, and \eqref{centerpair}
gives $D(A,B;Y)=(E,Y)/2$.

In particular
$D$ is symmetric, homogeneous in the first pair, and
$D(aA,bA;Y)=|a-b|(A,Y)/2$ for $a,b\ge0$.
Pairings of compatible positive systems are nonnegative,
since pairing $Y_u$ with the sum of the opposite
$A_s,A_t$ gives $0\ge-(A,Y)$. The order criterion
\eqref{Dorder} is proved below using \eqref{diffconst}.
For a larger test system we shall also need
\begin{equation}\label{Dlargertest}
 B\le L,\qquad 2D(A,B;L)\le(A-B,L)
                   \quad\Longrightarrow\quad B\le A .
\end{equation}
Indeed, write $L=B+C$. Compatibility of $A$ with
$B,L$ gives compatibility with their difference $C$.
Then
\[
 2D(A+C,L;L)=2D(A,B;L)\le(A+C-L,L).
\]
By \eqref{Dorder}, $B+C=L\le A+C$. Cancelling $C$
gives the assertion.

\Needspace{4\baselineskip}\proofstep{The extremal comparison}
Let $S(X)$ be the norm of interpolation of the $X_s$
at all $p+1$ points. Write $a=p+1$, $b=p-1$.
Two opposite inputs have zero interpolant, as in the
proof of \eqref{subsetvalue}. Adding the other $p-1$
inputs by Proposition~\ref{intervar} and using
\eqref{centerpair} gives
\[
 S(P)\le (p-1)\|P_s\|=b|P|/\sqrt 2 .
\]
We call $P$ extremal if equality holds, that is,
\[
              S(P)^2=b^2|P|^2/2 .
\]
Define $Q$ to be an adjustment of $Y$ if it is
compatible with $Y$, extremal, and
\begin{equation}\label{adjdistance}
                 S(Y)^2=\tfrac12|aY-2Q|^2 .
\end{equation}
\begin{arithinput}\label{adjustmentinput}
Fix a system $X$ in a complete rank model over
$\overline{\mathbb F}_p$ with the prescribed grading and
interpolation operations. There is a pairwise compatible
collection $\mathcal C$ containing $X$ such that
\[
 \begin{aligned}
 &sY+tZ\in\mathcal C
        &&(Y,Z\in\mathcal C,\ s,t\in\Q_{\ge0}),\\
 &\forall Y\in\mathcal C\quad\exists Q\in\mathcal C
        &&Q\text{ adjusts }Y,\quad Y\le Q\le pY .
 \end{aligned}
\]
We first construct the collection for the minimized image.
We then descend the spectral resolution and construct
the adjustments in the original model.
For extremal $P,R$ and compatible $Y$ assume
\begin{align}
 S(2P/a)&=0,\qquad S(pY)=pS(Y),\label{vanishscale}\\
 b(R,G)/2&\le D(2P,aR;G) \qquad(0\le G\le cR),\label{adjtest}\\
 S(Y)^2&\le S(R)^2-2abD(Y,R;R)+a^2|Y-R|^2 .
                                                     \label{adjsmooth}
\end{align}
In \eqref{adjtest} take any $c\ge0$ and $G$ compatible
with $P$. Use these estimates in the compatible cone,
including admissible differences.
\end{arithinput}
By the interpolation distance inequality,
\begin{equation}\label{adjlip}
 S(Y)\le S(2P/a)+a\,d(Y_\infty,2P_\infty/a)
                  =|aY-2P|/\sqrt 2 .
\end{equation}
Applied to $Y=R$ this gives
\begin{equation}\label{polaradj}
                 a(R,P)\le p|R|^2+|P|^2 .
\end{equation}

\begin{lemma}\label{orderjump}
Under Input~\ref{adjustmentinput}, if $P,R$ are
extremal members of the collection and
$\theta P\le R$ for some $\theta>1/p$, then $P\le R$.
\end{lemma}
\begin{proof}
Suppose $\theta P\le R$, $0<\theta\le\sigma$ and
$\sigma+p\theta\ge2$.
For every compatible $G\le cR$,
\begin{align*}
 \theta b(R,G)/2
 &\le D(2\theta P,a\theta R;G)\\
 &\le D(2\theta P,2R;G)+D(2R,a\theta R;G)\\
 &=(R-\theta P,G)+\tfrac12|2-a\theta|(R,G).
\end{align*}
Thus
\begin{equation}\label{adjsupport}
       \theta(P,G)\le\max(\theta,2-p\theta)(R,G)
                                \le\sigma(R,G).
\end{equation}

For rational $\theta,\sigma$ and small positive
rational $\epsilon$, put
\[
 V=\theta P-\sigma R,\qquad
 Y=R+\epsilon V=\epsilon\theta P+(1-\epsilon\sigma)R .
\]
Choose an adjustment $Q$ of $Y$. Then $G=Q-Y$ is
positive and $G\le pY\le p(1+\epsilon)R$, so
$(V,Q-Y)\le0$ by \eqref{adjsupport}. By
\eqref{adjdistance} and \eqref{adjlip},
\begin{align*}
 S(Y)^2-S(R)^2
 &\ge a\epsilon(aR-2Q,V)+\tfrac12 a^2\epsilon^2|V|^2\\
 &\ge ab\epsilon(R,V)
                 +(\tfrac12a^2-2a)\epsilon^2|V|^2 .
\end{align*}

On the other hand
$D(Y,R;R)=\epsilon D(\theta P,\sigma R;R)$ by
removing the common summand $(1-\epsilon\sigma)R$.
Using \eqref{adjsmooth} and dividing by $a\epsilon$,
\[
 2bD(\theta P,\sigma R;R)
   \le -b(R,V)+(a/2+2)\epsilon|V|^2 .
\]
Let $\epsilon\downarrow0$. Since $b>0$, symmetry gives
\[
 2D(\sigma R,\theta P;R)\le(\sigma R-\theta P,R).
\]
Apply \eqref{Dlargertest} with $B=\theta P\le L=R$
to obtain $\theta P\le\sigma R$.

Now if $1/p<\theta_0<1$ and $\theta_0P\le R$, take
rational $\sigma<1$ greater than
$\max(\theta_0,2-p\theta_0)$, then rational
$\theta<\theta_0$ with $\theta>\sigma\theta_0$ and
$p\theta+\sigma>2$. The preceding argument gives
$(\theta/\sigma)P\le R$ with $\theta/\sigma>\theta_0$.
The supremum of the feasible coefficients in
$[\theta_0,1]$ is attained by closedness and so is one.
For $\theta_0\ge1$ the assertion is immediate.
\end{proof}

\Needspace{4\baselineskip}\proofstep{Increasing orthogonal increments}
Choose for each positive rational $t$ an adjustment
$P_t$ of $tX$. In applying Lemma~\ref{orderjump}
to these systems and their $p$-multiples, the additional
adjustments required in its proof concern only
\[
 \epsilon\theta P+(1-\epsilon\sigma)R,\qquad
 \epsilon,\theta,\sigma\in\mathbb Q_{>0},\quad
 \epsilon\sigma\le1.
\]
These conditions are covered by the rational closure in
Input~\ref{adjustmentinput}. Passage to a real limiting
coefficient uses closedness of the order.
If $s<t<ps$, then
\[
 \frac{t}{ps}P_s\le tX\le P_t,\qquad
 \frac{s}{t}P_t\le psX\le pP_s .
\]
Both coefficients exceed $1/p$. Apply
Lemma~\ref{orderjump} twice, using \eqref{vanishscale}
for $pP_s$, to obtain
\begin{equation}\label{interlaceadj}
                    P_s\le P_t\le pP_s .
\end{equation}

Choose rational $1<l<p$, put $P=P_l$ and use
\[
 Q_t=\begin{cases}
 P&t\le l,\\
 P_t&l<t<pl,\\
 pP&t\ge pl .
 \end{cases}
 \qquad E_t=(Q_t-P)/(p-1)
\]
initially at rational arguments. Then $0\le E_t\le P$
and $E_t$ increases by \eqref{interlaceadj}. Each $Q_t$
is extremal. Put $V=Q_t-P$. By \eqref{polaradj},
\[
 (p-1)(P,V)\le |V|^2,\qquad
                  (V,(p-1)P-V)\ge0 .
\]
Thus $(E_t,P-E_t)=0$. For $s\le t$ the two terms in
$(E_s,E_t-E_s)+(E_s,P-E_t)$ are nonnegative and sum
to zero. Consequently
\begin{equation}\label{stepstieltjes}
 (E_s,E_t)=|E_s|^2,\qquad |E_t-E_s|^2=|E_t|^2-|E_s|^2 .
\end{equation}

Use right limits at every real argument, retaining the
notation $E_t,Q_t$. The limits exist by \eqref{stepstieltjes}
and completeness. We use here the closure of the compatible
system calculus under metric limits. The order inequalities
and the equalities of norms persist by continuity. In
particular $E_t=0$ for $t<l$ and $E_t=P$ for $t\ge pl$.
Here $P$ continues to denote the chosen adjustment of $lX$,
even if the right limit of $Q_t$ at $l$ differs from $P$.
Indeed $t\mapsto |E_t|^2$ on the rationals is increasing
and bounded by $|P|^2$. Its right extension is the infimum
over rational arguments strictly larger than $t$ and is
right continuous. By \eqref{stepstieltjes} the corresponding
flags are Cauchy. For a second independently chosen sequence
one obtains the same limits by interlacing. Convergence of
the first flag gives convergence of its opposite by the
dual distance identity and convergence at every index by
equivariance. Passing to limits in the splitting equalities
also gives compatibility between any two limiting systems.

An atom at $l$ is allowed. Define the Stieltjes measure
$\nu$ by $\nu((-\infty,t])=|E_t|^2$.

Then
\[
 J(1_{(s,t]})=E_t-E_s,\qquad
             (J(f),J(g))=\int fg\,\dd\nu .
\]
Indeed disjoint interval increments are orthogonal.
Refine two interval partitions to their common refinement.
The sum of adjacent increments is the increment of their
union by cancellation, and the squared norm of each increment
is the measure of its interval. This proves the formula
for nonnegative interval step functions, independently of the
partition, including equality modulo null sets. Such functions
are dense in the positive cone of $L^2(\nu)$ by approximation
by simple functions and regularity of the finite Borel measure
on $[l,pl]$. We include intervals starting strictly below $l$.
The isometry for differences gives the extension. Continuity
of addition gives $J(f+g)=J(f)+J(g)$, hence $J(f)\le J(g)$
when $f\le g$ almost everywhere, by using $g-f$.
The measure is finite, supported on $[l,pl]$, and
$J(1)=P$. Put $q_t(x)=1+(p-1)1_{x\le t}$.

The bounds
on the adjustments and the endpoint choices imply
\begin{equation}\label{sandwichspec}
 tX\le J(q_t)\quad(0\le t\le pl),\qquad
                  J(q_t)\le ptX\quad(t\ge l).
\end{equation}
For example at $pl$ the first inequality uses
$pP\ge plX$.

\Needspace{4\baselineskip}\proofstep{Identifying the unit observation}
Let $Y=J(x^{-1})$. We prove $Y=X$.
Take $0<\delta<l/2$, $l\le t\le pl$,
and $G=J(\psi)$ for nonnegative bounded $\psi$ supported
on $(t-\delta,t]$. Put $U=J(q_t/(pt))$. Then
$U\le X,Y$ by \eqref{sandwichspec} and the pointwise
inequality $q_t(x)/(pt)\le1/x$ on $[l,pl]$.
Hence
\begin{align*}
 D(X,Y;G)&\le D(X,U;G)+D(U,Y;G)\\
 &= (X-Y,G)/2+(Y-U,G)\\
 &\le (X-Y,G)/2+\delta l^{-2}\int\psi\,\dd\nu .
\end{align*}
Here $1/x-1/t\le\delta/l^2$ on the support inside
$[l,pl]$. Partition $[l,pl]$ into intervals of this
form of lengths at most $\delta$, extending the first
one slightly below $l$. Take $\psi=x^{-1}$ on each
piece and zero elsewhere. The negative pairing in $D$
is subadditive in the test, so summing and letting
$\delta\downarrow0$ gives $2D(X,Y;Y)\le(X-Y,Y)$.
By \eqref{Dorder}, $Y\le X$.

Conversely $(t-\delta)X\le J(q_{t-\delta})$, so
\[
 (X-Y,G)\le\int\left(\frac1{t-\delta}-\frac1x\right)
                 \psi(x)\dd\nu(x)
         \le 2\delta l^{-2}\int\psi\,\dd\nu .
\]
Partition again, now with test function one, to obtain
$(X-Y,P)\le0$. As $lX\le P$ and $X-Y\ge0$,
\[
        0\ge(X-Y,P)\ge l(X-Y,X)\ge l|X-Y|^2 .
\]
This proves the claimed identification. The construction
gives the measure and isometry required in
Section~\ref{spectral} under Input~\ref{adjustmentinput}.
We pass extremality to measurable pieces below.
Section~\ref{recoverflags} returns to the original
residue system.

\subsection{Jet inequalities and orthogonal recombination}
\sectionopening{We use Lemma~\ref{jetincrementbound} to control a change of test by the defect of equality in a second family. This gives \eqref{vanishscale} and the rule for recombining orthogonal pieces.}

We use the real family calculus of
Section~\ref{realinterp}, in particular \eqref{shiftjet},
superadditivity in the family variable, and
Lemma~\ref{crossfamily}. For a family $W$ use
$\deg_* W=D_W$ for the defect in that lemma.

\additionalresult
\begin{lemma}[A bound for the change of jet test]\label{jetincrementbound}
For families $U,V$ and tests $x,y$ at $s$,
the following refinement of \eqref{fourjet} holds.
\begin{align}
 I_s(V;y)-I_s(V;x)&\ge[U,V]-\|V\|\sqrt{\mathcal E},
                                            \label{jetsharp}\\
 \mathcal E&=d(x,y)^2+\|U\|^2
             -2(I_s(U;y)-I_s(U;x)).\notag
\end{align}
\end{lemma}
\begin{proof}
In the coefficient filtration space the expression
under the root before division by the length is
\[
 d(X,Y)^2+\|A\|^2-2\big((A,Y)_0-(A,X)_0\big)
\]
where $A,B$ represent $U,V$ and $X,Y$ represent the
two long jet tests. The square $d(Y,X\boxplus A)^2$ is bounded by this
expression, by expanding the square and using
$(Y,X\boxplus A)_0\ge(Y,X)_0+(Y,A)_0$. Hence
\[
 (B,Y)_0\ge (B,X\boxplus A)_0-\|B\|d(Y,X\boxplus A)
          \ge (B,X)_0+(B,A)_0-\|B\|d(Y,X\boxplus A).
\]
At an integral level divide the inequalities for the inner
products by the jet length $m$, and the squared distance
estimate by $m$. Indeed
$d(L_m(x),L_m(y))^2=m\,d(x,y)^2$ and the family norms
squared in the jet spaces are $m$ times their generic squares.
The terms at $L_m(0)$ cancel by Lemma~\ref{jetlimit}.
For the normalized rule at level $q=p^j$ apply this result
to $qU,qV$ and the tests $qx,qy$ at $s^{1/q}$.
The expression under the root is $q^2$ times the expression
formed with $I_s^{(j)}$, since
\[
 I_{s^{1/q}}(qU;qy)-I_{s^{1/q}}(qU;qx)
   =q^2\big(I_s^{(j)}(U;y)-I_s^{(j)}(U;x)\big).
\]
Divide the inequality by $q^2$ and pass to common higher
levels and limits using \eqref{fourjet}. In particular
$\mathcal E\ge0$ also in the completion.
\end{proof}\endgroup

Let $P$ be extremal and $W$ its interpolating family
divided by $b=p-1$. Put $n=|P|/\sqrt2$. The equality
calculation giving \eqref{subsetvalue} says
\begin{equation}\label{sharpW}
 \|W\|=n,\quad W_s=P_s,\quad
 I_s(W;P_s)=n^2,\qquad \deg_*W=2n^2.
\end{equation}
Here $s$ ranges over the $a=p+1$ nodes. The last
identity follows by subtracting $bn^2$ from $an^2$.
For $0\le\theta\le1$, let $x=\theta P_s,y=P_s$
and $U=(1-\theta)W$.

Since
$I_s(W;x)\le(W_s,x)_0=\theta n^2$,
we have $\mathcal E\le0$, hence equality. It follows
for every finite-defect $V$ that
\[
 I_s(V;P_s)-I_s(V;\theta P_s)\ge(1-\theta)[W,V].
\]
Subtract the sum of these inequalities from
$\mathcal L_P(V)\le b[W,V]$. We obtain
\[
              \mathcal L_{\theta P}(V)\le(a\theta-2)[W,V].
\]
For $\theta=2/a$ take $V$ to be the corresponding
interpolant. Its squared norm vanishes. The other
identity in \eqref{vanishscale} follows from
\eqref{integralpull}.

If $P,R$ are compatible orthogonal extremal systems,
all pairings $(P_s,R_t)_0$ vanish by \eqref{centerpair}.
Write $W,W'$ for the two normalized families, of
norms $n,n'$ respectively. Evaluation gives
$[W,W']\le0$, and testing the constant family
$\underline{R_t}$ against the interpolant for $P$
gives $0\le b[W,\underline{R_t}]$.
By \eqref{shiftjet},
\[
 \mathcal L_{P+R}(W)\ge bn^2,\qquad
 \mathcal L_{P+R}(W')\ge b(n')^2.
\]
Use superadditivity in the family and test by
$W\boxplus W'$ to get
\[
 b(n^2+(n')^2)\le
     S(P+R)\sqrt{n^2+(n')^2}.
\]
The opposite inequality is the two-point deletion
bound for $P+R$. Thus $P+R$ is extremal.

\Needspace{4\baselineskip}\proofstep{A configuration of three points}
We use the following two consequences of a common
opposite splitting. At two distinct nodes $s,t$ the
interpolant of $z,z'$ is the constant family on
$z\boxplus z'$. At three distinct nodes $s,t,u$ the
interpolant of $n,n',z$, with $n,n'$ opposite and $z$
split along the pair, is the constant family on $z$.
We prove both assertions without choosing complements
to the steps of two arbitrary flags. First take integral
inputs $z_i$ of ranges $R_i$ and put $R=\sum_i R_i$.

For integers $-R_i\le c_i\le R_i$ with $\sum_i c_i\ge b$
and $-R<b\le R$, set $U=\bigcap_i z_i(c_i)$.
In an affine chart containing the nodes,
\begin{equation}\label{frameforms}
       \prod_i(X-a_i)^{R_i-c_i}\,U
                   \ \subseteq\ W_{R-\lceil b\rceil+1}.
\end{equation}
Indeed all Taylor coefficients before order $R_i-c_i$
vanish, and all later ones lie in $z_i(c_i)$.
Saturation gives the constant family on $U$ inside
$\mathcal B(b)$, since the nonzero scalar product
can be divided out. For two flags the join of these
$U$ is exactly $(z_1\boxplus z_2)(b)$ by the
two-flag formula.

For the three flags let $E_c=n(c)\cap n'(-c)$.
The opposite cuts $n(c),n'(1-c)$ are complementary
by the pair law, and successive projections give
the direct sum of the $E_c$. By the projection
criterion of Section~\ref{boxsplitres},
$z(b)=\bigoplus_c(E_c\cap z(b))$. Apply
\eqref{frameforms} with $(c,-c,\lceil b\rceil)$
when $b$ lies in the third range, using the minimum
third weight for lower thresholds and zero space
for higher ones.

Thus the constant flag claimed
in each case lies stepwise in the interpolant.
The means agree by \eqref{hilbert} and addition of
means. The step rank differences are nonnegative,
constant between consecutive integers and have
integral zero. Hence each inclusion has equal
generic ranks and gives equality in the family
metric.

For real opposite inputs choose finite intervals
with endpoints avoiding atoms of the first weight
law. Round to multiples of $p^{-m}$ on each interval
and use the negatives on the reflected intervals
for the second input. Include the two tails, clipping
at bounds tending to infinity.

If the opposite pair is not centered, subtract its respective
means $\mu,-\mu$ before using the projection criterion.
These scalar translations cancel in the splitting equality
and only relabel the cuts. The projections for the original
pair therefore have the same invariance property. At a
continuity cut choose the two complementary steps on opposite
sides of the cut. The projections for nested cuts commute,
and their consecutive differences are the projections on
the rounded grades. They preserve every step of $z$.

At level $q=p^m$, clip $z$ at bounds tending
to infinity and round its weights monotonically to the grid
$q^{-1}\Z$. Every step of the rounded flag is an original
step or a rank limit of such steps. It is therefore preserved
by each of these projections. After scaling all three flags
by $q$ one can apply the integral three-point calculation.
Choose the mesh in each bounded range tending to zero, the
two tails having squared error tending to zero. On level
$q=p^m$ use the integral calculation at the corresponding
$q$th roots of the nodes. Constant families pull back to
constant families, so division by $q$ gives the required
formula in the limit by Proposition~\ref{intervar}.
For two arbitrary inputs use independent monotone roundings.

For a finite-defect family $V$ suppose
\begin{equation}\label{framedata}
 I_s(V;n)+I_t(V;n')=\deg_* V,\qquad
          I_u(V;y)=\|V\|^2=\|y\|^2 .
\end{equation}
Then $V_u=y$. For $z$ split along $n,n'$ one has
\begin{align}
 [V,\underline z]&=(y,z)_0,\notag\\
 I_s(V;z)&=I_s(V;n)+(y,z\boxplus n')_0 .
                                               \label{framejet}
\end{align}
Indeed evaluation gives the upper bound for the first
equality.

For $\epsilon>0$ the three-point calculation
and \eqref{framedata} yield
$I_u(V;\epsilon z)\le\epsilon[V,\underline z]$.
By \eqref{fourjet} with the second family zero,
\[
 I_u(V;\epsilon z)\ge\|y\|^2-\|y\|d(y,\epsilon z)
          \ge\epsilon(y,z)_0-\tfrac12\epsilon^2\|z\|^2 .
\]
The last inequality follows by completing the square.
Divide by $\epsilon$ and take the limit. Next,
the two-point calculation gives
\[
 I_s(V;z)+I_t(V;n')-\deg_* V
       \le[V,\underline{z\boxplus n'}] .
\]
For the reverse bound use \eqref{shiftjet} and
$n\boxplus(z\boxplus n')=z$. Apply the first equality
to the split flag $z\boxplus n'$. This proves
the basis identity \eqref{framejet}.

\Needspace{4\baselineskip}\proofstep{Removing a summand from an extremal system}
Suppose $R=G+B$ is extremal. Write $W$ for its
normalized interpolant as in \eqref{sharpW}, and fix
a node $e$. Set $V_e=W\boxplus\underline{B_e}$.
We show that this family is independent of $e$.
For $s\ne e$ and $u$ distinct from both, use
\eqref{framedata} for $W$ at $s,e,u$ with tests
$R_s,R_e,R_u$. In particular
\[
 [W,\underline{B_e}]=(R_u,B_e)_0=-(R,B)/2,
 \qquad \|V_e\|^2=|G|^2/2.
\]

For $c\ne e$ we have
$G_c=R_c\boxplus B_e$ by cancellation in the
splitting of the opposite pair $B_c,B_e$. Therefore
\[
 I_c(W;G_c)\ge |R|^2/2-(R,B)/2=(R,G)/2 .
\]
Apply superadditivity of $\mathcal L$ with the three
tests $R_s,R_e,G_u$ to $V_e$. The contribution of
$W$ is at least $(R,G)/2$. The constant contributes
\[
       (R_s,B_e)_0+(R_e,B_e)_0+(G_u,B_e)_0=-(G,B)/2 .
\]
Thus the total is at least $|G|^2/2$. The opposite
first two tests contribute at most $\deg_* V_e$
before subtraction, and the last contributes at most
$|G|^2/2$.

Hence \eqref{framedata} holds for $V_e$
with these three tests. By \eqref{framejet}
$[V_e,\underline{B_s}]=-(G,B)/2$. Consequently
\[
 [V_e,V_s]\ge [V_e,W]+[V_e,\underline{B_s}]
       \ge (R,G)/2-(G,B)/2=|G|^2/2 .
\]
Equality of the norms gives $V_e=V_s=:V$.

Write $c_s=I_s(V;R_s)$. We have $c_s+c_t=\deg_*V$
for all distinct $s,t$, and $I_s(V;G_s)=|G|^2/2$.
By \eqref{framejet} and \eqref{Dtriangle},
\[
 |G|^2/2=c_s-D(G,R;G)=c_s-(B,G)/2 .
\]
Thus $c_s=(R,G)/2$, $\deg_* V=(R,G)$ and for any
compatible $Z$,
\begin{equation}\label{partialextreme}
 \|V\|^2=|G|^2/2,\qquad
          \mathcal L_Z(V)=b(R,G)/2-aD(Z,R;G).
\end{equation}
The compatibility used here is precisely splitting
$Z_s$ along $R_s,R_t$, which follows by summing the
two pairings in \eqref{centerpair}.
More generally suppose $G\le cR$, $c\ge0$. Put $d=c+1$
and first apply the construction to $G/d\le R$,
obtaining $V_0$. Take $V=dV_0$. Evaluation and
the defect are homogeneous in the family, as is
$I_s(\,\cdot\,;z)$ for each \emph{fixed} test $z$.
Thus \eqref{partialextreme} holds for $V$, with
$V_u=G_u$ and $\deg_* V=(R,G)$. More precisely,
for distinct $s,t,u$ and $z$ split along $R_s,R_t$,
apply \eqref{framejet} to $V_0$ and multiply by $d$ to get
\[
 I_s(V;z)=\tfrac12(R,G)+(G_u,z\boxplus R_t)_0 .
\]
Only the identity with fixed $z$ has been scaled.
The equality in \eqref{framedata} at the third test
was used for $V_0$ with $y=G_u/d$.

\Needspace{4\baselineskip}\proofstep{Consequences for the spectral pieces}
Taking $Z=2P/a$ in \eqref{partialextreme} gives
$\mathcal L_Z(V)\le0$ by the vanishing already proved.
Homogeneity of $D$ in its first pair gives
\eqref{adjtest}. For $G=R$, the interpolant for $R$
is $bW$. Use Proposition~\ref{intervar} with data
$R,Y$ and \eqref{partialextreme} for $W$ to obtain
\[
 S(Y)^2-S(R)^2\le -2ab D(Y,R;R)+\tfrac12a^2|Y-R|^2.
\]
Here $(\sum_s d(R_s,Y_s))^2=a^2|Y-R|^2/2$ by
\eqref{centerpair}. This implies \eqref{adjsmooth}.

If $(G,B)=0$ with $R=G+B$, take $Z=G$ instead.
The right hand side of \eqref{partialextreme} is
$b|G|^2/2$. Hence $S(G)\ge b|G|/\sqrt2$, with
the zero case immediate. This proves extremality of
each orthogonal summand. Apply this to
$G=J(1_U)$ and $B=J(1_{U^c})$ for any measurable
$U$, since $J(1)=P$ is extremal and the two integrands
have disjoint supports. Scaling one piece by $p^{-1}$
preserves extremality by \eqref{vanishscale}. Thus
the change of variables in Section~\ref{spectral} gives
extremality for every weight function $u1_U(u)$, including
sets meeting both parts of the change of variables.

These deductions supply all three inequalities in
Input~\ref{adjustmentinput} from the indicated family
and splitting rules. The existence of adjustments and
the bounds $Y\le Q\le pY$ are separate requirements.

\subsection{Differences of systems and tests for the order}
\sectionopening{In this subsection, we test differences of systems against compatible flags to derive the order estimates in Input~\ref{adjustmentinput}.}

We derive the bounds on $Q$ in
Input~\ref{adjustmentinput} assuming only the existence
of an adjustment and the calculus used above. Set $x_s=Y_s$.
Use either of the choices
\[
 (R,\beta)=(Q,2/a)\quad\text{or}\quad
             (Q/p,2p/a).
\]
Both $R$ are extremal. Write $y_s=R_s$, $z_s=\beta y_s$,
$n^2=|R|^2/2$, $f=|Y|^2/2$, $t=(R,Y)/2$. In both cases
the interpolant at $z$ vanishes, and the one at $x$
equals $a\Phi$ where
\[
 \|\Phi\|^2=d^2=f+\beta^2n^2-2\beta t,\qquad
                    d=d(x_s,z_s).
\]

Here the equality for $\Phi$ is \eqref{adjdistance}.
We have $\mathcal L_x(\Phi)=ad^2$,
$\mathcal L_z(\Phi)\le0$, and each jet increment
is at most $d^2$ by \eqref{fourjet}. Thus
$\mathcal L_z(\Phi)=0$ and every increment equals
$d^2$. By Lemma~\ref{jetincrementbound} this gives
\begin{equation}\label{equalityadj}
 I_s(V;x_s)-I_s(V;z_s)\ge[\Phi,V].
\end{equation}

Let $z_s(\theta)$ be the point at fraction $\theta$
on the segment from $z_s$ to $x_s$. Equality for the
whole increment at $\Phi$ forces the increments on
the two parts to attain their Lipschitz bounds too.
The interpolant at $z(\theta)$ therefore equals
$a\theta\Phi$. Indeed its norm is at most $a\theta d$
by Proposition~\ref{intervar}, and its pairing with
$\Phi$ is at least $a\theta d^2$ by the variational
rule.

Take the normalized family $W$ for $R$ in
\eqref{sharpW}. Put $\alpha=b/a=|1-\beta|$. The
CAT$(0)$ inequality gives
\[
 d(y_s,z_s(\theta))^2\le (1-\theta)\alpha^2 n^2
 +\theta(n^2+f-2t)-\theta(1-\theta)d^2 .
\]
On the other hand
$I_s(W;z_s(\theta))\ge n^2-n\,d(y_s,z_s(\theta))$.
Put $H=n^2+f-2t$. Using $2\alpha n r\le\alpha^2 n^2+r^2$ gives
\[
 2\alpha I_s(W;z_s(\theta))\ge
 2\alpha(1-\alpha)n^2+
 \theta(\alpha^2n^2+d^2-H)-\theta^2d^2 .
\]
The constant terms sum to $4\alpha n^2=2\alpha\deg_* W$
since $a(1-\alpha)=2$. Subtract them and use
$\mathcal L_{z(\theta)}(W)\le a\theta[W,\Phi]$. Thus
\[
2\alpha[W,\Phi]\ge\alpha^2n^2+d^2-H-\theta d^2
 \qquad(0<\theta\le1).
\]
Letting $\theta\downarrow0$ gives
\[
 2\alpha[W,\Phi]\ge
 \alpha^2n^2+d^2-(n^2+f-2t)
             =2(1-\beta)(t-\beta n^2).
\]

If $\beta>1$, then $[W,\Phi]\ge\beta n^2-t$.
By \eqref{equalityadj} and the Lipschitz bound
$I_s(W;z_s)\ge(2-\beta)n^2$,
$I_s(W;x_s)\ge2n^2-t$. For distinct $s,j,k$,
the two-point comparison gives
\[
 (y_k,x_s\boxplus y_j)_0
        \ge I_s(W;x_s)+I_j(W;y_j)-2n^2\ge n^2-t.
\]
This is $2D(Y,R;R)\le 2(t-n^2)=(Y-R,R)$, giving $R\le Y$
by \eqref{Dorder}. Thus $Q\le pY$.

If $\beta<1$, then $[W,\Phi]\ge t-\beta n^2$.
The reverse follows from \eqref{equalityadj} at $W$,
since $I_s(W;x_s)\le t$ and $I_s(W;z_s)=\beta n^2$.
Put $\Psi=\Phi\boxplus\beta W$. Then
\[
 \|\Psi\|^2=f,\qquad [W,\Psi]\ge t,\qquad
 [\Phi,\Psi]\ge f-\beta t .
\]
By \eqref{jetsharp} applied from zero to $\beta y_s$
with family $\beta W$, $I_s(\Psi;z_s)\ge\beta[W,\Psi]$.
Thus \eqref{equalityadj} forces $I_s(\Psi;x_s)\ge f$,
so $\Psi_s=x_s$ and $I_s(\Psi;x_s)=f$.
Now $I_s(\Psi;z_s)\le\beta t$. Superadditivity in
$\Psi$ gives
$\mathcal L_z(\Psi)\ge\mathcal L_z(\Phi)+
\beta\mathcal L_z(W)=0$ by $a\beta=2$. Consequently
$\deg_*\Psi\le2t$. Using \eqref{jetsharp} again gives
$I_s(\Psi;y_s)\ge[W,\Psi]\ge t$. Hence
\[
 (x_k,y_s\boxplus x_j)_0
      \ge I_s(\Psi;y_s)+I_j(\Psi;x_j)-2t\ge f-t .
\]
This is $2D(R,Y;Y)\le(R-Y,Y)$, giving $Y\le R=Q$.

\Needspace{4\baselineskip}\proofstep{Constructing the difference system}
We verify \eqref{Dorder} using the splitting rule
for a common opposite pair. If
$n,n'$ are opposite, a split flag $z$ has
$(n,z)_0+(n',z)_0=0$, and conversely equality
characterizes splitting. On split flags adding $n$
translates each grade by its weight and adding $n'$
undoes it. Two mutually split opposite pairs have a
common bigrading.

Adding their respective first and
second members gives another opposite pair and flags
split for both remain split for the sum. In a finite
grading these statements follow by intersecting the
two systems of grade projections, which commute when
each grading preserves the two filtrations of the
other. For real flags all the translation identities
needed here follow from \eqref{splittranslations}.

Suppose $Z,X$ are compatible and
$2D(Z,X;X)\le(Z-X,X)$. Put $A_{st}=Z_s\boxplus X_t$
for $s\ne t$. The splitting along $X_t,X_s$ gives
\[
 A_{st}\boxplus X_s=Z_s,\qquad
 (A_{st},X_s)_0=(Z-X,X)/2 .
\]
For $u\ne s,t$ the hypothesis implies
$(A_{st},X_s)_0+(A_{st},X_u)_0\ge0$.
The sum is also at most zero by opposition. Thus
$A_{st}$ splits along $X_s,X_u$, and
\[
 A_{st}=(A_{st}\boxplus X_s)\boxplus X_u=A_{su}.
\]
In particular the choice of complementary direction
is immaterial.

Write $V_Z=f_0^Z\boxplus f_1^Z$,
$V_X'=h_0^X\boxplus h_1^X$ and
$T=\tfrac12 V_Z\boxplus\tfrac12 V_X'$.
These sums are invariant under basis change in the
plane by the shear identities. For distinct $s,t$
use the coordinate system with basis $s,t$ and corresponding
duals. In that coordinate system
\[
 F_Z(s)=Z_s\boxplus\tfrac12 V_Z,\qquad
 H_X(t^\perp)=X_t\boxplus\tfrac12 V_X'.
\]
For instance $Z_s$ has weights one half of the first
coordinate minus one half of the second in this coordinate system.
Adding the two identities along the compatible
opposite gradings yields
\begin{equation}\label{diffconst}
          F_Z(s)\boxplus H_X(t^\perp)=A_{st}\boxplus T.
\end{equation}
The two flags $A_{st},A_{ts}$ are opposite by adding
the mutually split pairs $(Z_s,Z_t),(X_t,X_s)$.
Both split along $T$ and its opposite, so the sum
of the two left sides in \eqref{diffconst} is $2T$.

For a nonzero vector $v$ define
$F_D(v)=F_Z(v)\boxplus H_X(\phi)$ using any finite
covector with $\phi(v)=1$. Indeed for two distinct
choices $\phi,\psi$ take the basis starting with $v$
and a vector $w$ with $\phi(w)=0,\ \psi(w)=-1$,
completing it in the common kernel. In this plane the
two choices annihilate $w$ and $v+w$, respectively.
Thus \eqref{diffconst} and $A_{st}=A_{su}$ prove
independence. Dually define
$H_D(\phi)=H_Z(\phi)\boxplus F_X(v)$.
The dual operation exchanges the roles of vectors
and covectors and permutes the lines in the plane by
annihilation, so the same centered identity applies.

These definitions are equivariant and insensitive to
nonzero rescaling. In the coordinate basis the pairs
are $(f_i^Z\boxplus h_i^X,h_i^Z\boxplus f_i^X)$.
They are centered and opposite by the common splitting,
and their cross pairings at distinct indices vanish
by expanding in the original pairs.

For any two
different lines the sum of their $F_D$ is $2T$, hence
the shear rule holds. Duality gives the second shear
rule. The new pairs split the original coordinate flags
of $X$ since both constituent pairs do. Thus $D$ is
a compatible system and $X+D=Z$ by cancellation at
each basis coordinate. This proves \eqref{Dorder}.

\Needspace{4\baselineskip}\proofstep{An order test using only three scalar products}
For compatible extremal systems $A,B$ put
\[
 \Pi(A,B)=|A|^2+p|B|^2-a(A,B)=(A-B,A-pB).
\]
Here $a=p+1$, $b=p-1$ as before. Nonnegativity
is \eqref{polaradj}. We give a converse to the equality
calculation preceding \eqref{stepstieltjes}.

\begin{proposition}\label{polarinterval}
For compatible extremal systems,
\[
      \Pi(A,B)=0\quad\Longleftrightarrow\quad B\le A\le pB .
\]
In this case $A=B+bE$ where $0\le E\le B$ and
$(E,B-E)=0$. Both $E$ and $B-E$ are extremal.
For any three distinct nodes $s,t,u$ one has
\begin{equation}\label{orderloss}
\begin{aligned}
 d(A_s\boxplus B_t,A_s\boxplus B_u)^2
 &\le 2D(A,B;B)-(A-B,B)\\
 &\le \frac{2p}{ab}\,\Pi(A,B).
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
Each sum on the left has squared norm $|A-B|^2/2$.
Their pairing is at least
\[
 (A_s\boxplus B_t,A_s)_0+(A_s\boxplus B_t,B_u)_0
           =\tfrac12(A-B,A)-D(A,B;B).
\]

This proves the first inequality. Keep the factor
$1/2$ in the estimate proving \eqref{adjsmooth}.
Using extremality of both systems gives
\begin{align*}
 ab\big(2D(A,B;B)-(A-B,B)\big)
 &\le \tfrac12a^2|A-B|^2
       -\tfrac12b^2(|A|^2-|B|^2)-ab(A-B,B)\\
 &=2p\Pi(A,B).
\end{align*}
Thus $\Pi(A,B)=0\implies B\le A$
by \eqref{Dorder}. Use the same argument for
$(pB,A)$ since $pB$ is extremal and
$\Pi(pB,A)=p\Pi(A,B)$.

Conversely the two order
inequalities give $\Pi(A,B)\le0$ by positivity
of the pairing on compatible systems. Now set
$E=(A-B)/b$. The identity
$b^2(E,B-E)=-\Pi(A,B)$ proves orthogonality.
Use the orthogonal summand argument following
\eqref{partialextreme}.
\end{proof}

\subsection{Pairings and interpolation on a projective line}
\sectionopening{In this subsection, we determine how equality in the interpolation bound \eqref{equiline} constrains the sums of flags at distinct points of a projective line.}

Write $N(z)=\|\mathcal B(z)\|$ for the interpolation
norm on the $a=p+1$ nodes. Suppose that
\[
 \|z_i\|^2=m,\qquad (z_i,z_j)_0=t\quad(i\ne j).
\]
The two-point argument gives the bound
\begin{equation}\label{equiline}
                 N(z)^2\le(p^2+1)m+2pt .
\end{equation}
If equality holds, then
\begin{equation}\label{equshear}
        z_i\boxplus z_j=z_i\boxplus z_s
                   \qquad (i,j,s\ \text{distinct}).
\end{equation}

Fix $i\ne j$ and write $V=z_i\boxplus z_j$,
$\xi=\mathcal B(z)$, $b=p-1$. The variational identity
and the two-point bound give
\[
 N(z)^2\le[\underline V,\xi]
                      +\sum_{s\ne i,j}I_s(\xi;z_s).
\]

Indeed \eqref{frameforms} and the equality of means show that
the interpolant on $\{i,j\}$ is $\underline V$. Thus
$\mathcal L_{\{i,j\}}(\xi)\le[\underline V,\xi]$.
Passing to all nodes adds only the remaining jets,
since the defect of $\xi$ has already been subtracted.
For each remaining $s$, evaluate at that node. Then
\begin{align*}
 [\underline V,\xi]+bI_s(\xi;z_s)
 &\le (V,\xi_s)_0+b(z_s,\xi_s)_0\\
 &\le(V\boxplus b z_s,\xi_s)_0
 \le N(z)\|V\boxplus b z_s\|.
\end{align*}

The sum of these $b$ bounds dominates $bN(z)^2$.
In a splitting of $z_i,z_j$ we have
$d(V,z_i)^2=m$ and $\|V\|^2=2m+2t$. Thus
\begin{align*}
 (V,z_s)_0&\le t+d(V,z_i)\|z_s\|=t+m,\\
 \|V\boxplus b z_s\|^2
 &\le 2m+2t+b^2m+2b(t+m)=(p^2+1)m+2pt.
\end{align*}
This gives \eqref{equiline}, including $N(z)=0$
since the right side bounds a squared norm.
We keep track of all the losses in this argument.
Put $C=(p^2+1)m+2pt$, $W_s=V\boxplus b z_s$,
and let sums run over the nodes other than $i,j$.

Write
\begin{align*}
 g_0&=[\underline V,\xi]+\sum_s I_s(\xi;z_s)-N(z)^2,\\
 g_s&=(W_s,\xi_s)_0-[\underline V,\xi]-bI_s(\xi;z_s),\\
 D_s&=2\big(m+t-(V,z_s)_0\big).
\end{align*}
All are nonnegative. Since $\|W_s\|^2=C-bD_s$ and
$\|\xi_s\|=N(z)$, expansion of squares gives
\begin{equation}\label{sheardeficit}
 C-N(z)^2
 =2g_0+\frac2b\sum_s g_s+\sum_s D_s+
                 \frac1b\sum_s d(W_s,\xi_s)^2 .
\end{equation}
Also $(V,z_i)_0=m+t$ and
$(V,z_i\boxplus z_s)_0\ge m+t+(V,z_s)_0$.

Thus
$d(V,z_i\boxplus z_s)^2\le D_s$. This proves
\eqref{equshear} and bounds the sum of these squared
distances by $C-N(z)^2$, for any choice of the first pair.
In particular no division by the interpolation norm is
needed in the equality case.

For a system $X$, apply this calculation to
$z_s=F_X(s)$. Put $V_X=f_0\boxplus f_1$.
Along the common grading of $V_X,h_0\boxplus h_1$
we have $F_X(s)=X_s\boxplus V_X/2$,
$(V_X,X_s)_0=0$. The common shift adds $aV_X/2$
to the interpolation, with zero cross term by
Lemma~\ref{gradedshift} below. Indeed
on each grade the scalar shifts add, and the total
weight on that grade is the sum of its weights at
the nodes, by the determinant. Thus
\begin{equation}\label{uncenteredline}
 U:=N(F_X)^2=S(X)^2+\tfrac12a^2|X|^2
                   \le(p^2+1)|X|^2 .
\end{equation}
Since $2(p^2+1)-a^2=b^2$, equality is equivalent
to extremality. This change of normalization will
allow us to construct the vector flags first.

\par{For opposite directions the error in \eqref{subsetvalue}
admits a bound for all subsets simultaneously. The following
form also applies when the initial list is a proper subset
of the projective line.}

\begin{proposition}\label{subsetdeficit}
Let $L_s$ be pairwise opposite flags of norm $\sigma$
on a list $J$ of $b+2$ distinct nodes, $b\ge1$. Write
$B=B_J$ for the interpolating family and $N=\|B\|$.
For $I\subseteq J$ of size $r+2$, $r\ge1$, put
\[
 \Lambda_I=r^2\sigma^2-\|B_I\|^2,\qquad
 \Lambda_J=b^2\sigma^2-N^2 .
\]
Then
\begin{equation}\label{subsetdeficitbound}
 \Lambda_I+d_*(B_I,(r/b)B)^2+
    \frac{r(b-r)}{b^2}(b\sigma-N)^2
                   \le\frac rb\Lambda_J .
\end{equation}

For every two distinct nodes $i,j\in J$,
\begin{equation}\label{pointdeficit}
 \sum_{s\in J\setminus\{i,j\}}d(B_s,b L_s)^2
                              \le b\Lambda_J .
\end{equation}
In particular $\Lambda_I/r$ increases under inclusion.
\end{proposition}
\begin{proof}
Opposition gives zero interpolation on two nodes,
so both deficits are nonnegative by adding the other
inputs one at a time. Write
\[
 E=[B,B_I]-\mathcal L_I(B)
       +\sum_{s\in J\setminus I}\big(\sigma N-I_s(B;L_s)\big).
\]

The variational inequality and evaluation give $E\ge0$.
The defect of $B$ occurs once in each functional. Hence
\[
           [B,B_I]=N^2-(b-r)\sigma N+E .
\]
Expanding the squared distance in \eqref{subsetdeficitbound}
gives equality after adding $2rE/b$ to the left.
For \eqref{pointdeficit} put $P=\{i,j\}$. By opposition
$\mathcal L_P(B)\le[B,B_P]=0$. Therefore
\[
 \sum_{s\in J\setminus P}(B_s,L_s)_0
 \ge\sum_{s\in J\setminus P} I_s(B;L_s)
 =\mathcal L_J(B)-\mathcal L_P(B)\ge N^2.
\]
Since $\|B_s\|=N$ and $|J\setminus P|=b$, expansion gives
\[
 \sum_{s\in J\setminus P}d(B_s,bL_s)^2
 \le b(N^2+b^2\sigma^2)-2bN^2=b\Lambda_J .
\]
\end{proof}

For example, on $\mathbb P^1(\mathbb F_7)$ give weights
$1,-1$ to a line and its quotient in dimension two, with
rank divided by two. At $0,1,\ldots,6,\infty$ use the
respective high lines of slopes
\[
                 0,\ 4,\ 1,\ 2,\ 5,\ 6,\ \infty,\ 3 .
\]
Take $J$ to be the full list and $I=\{0,2,6,\infty\}$.
The first nonzero polynomial pairs for $J,I$ are
\begin{align*}
 &(1+2X+3X^3+2X^4+5X^5,\quad 2X^2+X^3+6X^4+X^5),\\
 &(6+3X+2X^2+5X^3,\quad 6X^2+X^3).
\end{align*}
Indeed for a pair $(P,Q)$ the conditions are double
zeros of $Q-yP$ at a node of slope $y$, or of $P$
for infinite slope. At infinity reverse the coefficients
before testing. Substitution gives these double zeros.

The Euclidean algorithm gives last nonzero remainders
$3,2$ respectively. The determinant with any other
solution of no larger degree vanishes to order at least
two at each node and hence vanishes identically by
degree. Coprimality shows minimality and uniqueness
up to a scalar. Thus $N=8-5=3$ and $\|B_I\|=4-3=1$
by the section formula and zero mean. Their generic
high lines differ, as is also seen at $X=1$. Therefore
\[
 \Lambda_I=3,\quad d_*(B_I,B/3)^2=4,\quad
 \frac{r(b-r)}{b^2}(b-N)^2=2,\quad
 \frac rb\Lambda_J=9.
\]
Equality in \eqref{subsetdeficitbound} is possible even
when deleting nodes changes the maximizing line.

\Needspace{4\baselineskip}\proofstep{Extremality from overlapping sets of four points}
Fix pairwise opposite directions $L_s$ of the same
norm $\sigma$ at distinct nodes, and retain the notation
$B_I,\Lambda_I$ of Proposition~\ref{subsetdeficit}.
A useful feature of three points is that one can
compare the interpolating families themselves, including
their jets at points not yet used.

\begin{lemma}\label{triplewalk}
For a triple $T$, put $n_T=\|B_T\|$. If $s\in T$, then
\begin{equation}\label{triplecontact}
           n_T^2\le I_s(B_T;L_s)\le\sigma n_T .
\end{equation}
For triples $T,T'$ in a four-point set $Q$ one has
\begin{equation}\label{triplestep}
 d_*(B_T,B_{T'})\le
 \sqrt{\Lambda_Q/2-\Lambda_T}
             +\sqrt{\Lambda_Q/2-\Lambda_{T'}} .
\end{equation}
Let $J$ be a finite list containing a fixed triple $T$.

For each $s\in J\setminus T$ choose a path of triples
from $T$ to a triple $T_s$ containing $s$, each step
changing one point. Denote by $d_s$ the sum of the
right sides of \eqref{triplestep} along that path.
Then
\begin{equation}\label{triplelower}
 n_T\|B_J\|\ \ge\
 n_T^2+\sum_{s\in J\setminus T}(n_{T_s}^2-\sigma d_s).
\end{equation}
\end{lemma}
\begin{proof}
Remove $s$ from $T$. The two-point interpolation is
zero by opposition, and hence
$\mathcal L_{T\setminus\{s\}}(B_T)\le0$. Subtract
from $\mathcal L_T(B_T)=n_T^2$ and use evaluation
for the upper bound. Use \eqref{subsetdeficitbound}
with $b=2,r=1$ twice to compare the two triples with
$B_Q/2$ in the same metric, proving \eqref{triplestep}.

By \eqref{fourjet} with the other test zero,
\[
 I_s(B_T;L_s)\ge I_s(B_{T_s};L_s)
             -\sigma d_*(B_T,B_{T_s})
                  \ge n_{T_s}^2-\sigma d_s .
\]
The defect of $B_T$ is already included in
$\mathcal L_T(B_T)$. Add the remaining terms and
apply Lemma~\ref{crossfamily} to obtain
\eqref{triplelower}.
\end{proof}

\begin{proposition}\label{fourpencil}
Let $p\ge3$ be prime. On $J=\mathbb P^1(\mathbb F_p)$
suppose the opposite directions are equivariant
under projective changes of coordinates by embeddings
preserving linear operations and ranks. Write
\[
 T=\{\infty,0,1\},\quad Q=T\cup\{a\},\quad
 a\notin T,\qquad n=n_T,\quad
 \epsilon=\sqrt{2\Lambda_Q-4\Lambda_T}.
\]
Then
\begin{equation}\label{fournormestimate}
 n\|B_J\|\ge(p-1)n^2-C_{p,a}\sigma\epsilon,
 \qquad
 C_{p,a}=
 \begin{cases}
   (p-1)^2/4 & a=2,\\
   (p^2-1)/2 & a\ne2 .
 \end{cases}
\end{equation}
In particular the following equalities are equivalent.
\[
      \|B_Q\|=2\sigma\qquad\Longleftrightarrow\qquad
                  \|B_J\|=(p-1)\sigma .
\]

The equivalence uses only one chosen value of $a$.
\end{proposition}
\begin{proof}
All triples have the same norm by equivariance and
the invariance of the section conditions under a
projective change of variable. Explicitly, change the
two homogeneous variables in a polynomial of degree
$e-1$ by the same invertible matrix.

The Taylor
conditions transform by a triangular substitution
with invertible diagonal, since a local parameter
changes by a unit factor. At real levels use the
corresponding entrywise roots of this matrix and
pass to the limit. The same argument gives a common
norm on the orbit of $Q$. Thus \eqref{triplestep}
contributes at most $\epsilon$ on each such four-point set.

For $a=2$ use $T_x=\{\infty,x,x+1\}$. Consecutive
triples lie in translates of $Q$. To reach $s$ with
$2\le s\le p-1$ takes at most $\min(s-1,p-s)$
steps in the two cyclic directions. The sum of
these integers is $(p-1)^2/4$.

For general $a$ use the affine transformations
\[
        g(x)=1+(a-1)x,\qquad h(x)=1-x .
\]
In the list of triples $wT$ obtained by right
multiplication of $w$, a factor $h$ leaves the
triple unchanged, and a factor $g$ or $g^{-1}$
uses one translate of $Q$ by a projectivity.
Indeed $T\cup gT=Q$. Now $gh$ and $hg$ have
the same slope and constant terms $a,0$, so
$gh(hg)^{-1}$ is translation by $a$ and requires
at most two steps.

Since $p$ is prime, to cover
the finite points use translations by $ma$ with
$|m|\le(p-1)/2$. Even counting all these points
requires at most $\sum_m2|m|=(p^2-1)/2$ steps.
Apply \eqref{triplelower}. If $\Lambda_Q=0$,
then $\Lambda_T=0$ by \eqref{subsetdeficitbound},
so $\epsilon=0$ and the claim follows from the
upper bound on $\|B_J\|$, including $\sigma=0$.
The converse follows from the same subset inequality.
\end{proof}

\Needspace{4\baselineskip}\proofstep{Extension from a single triple}
The preceding result tests a list of directions
already given. For three directions alone there is
a unique extension under the sharp norm condition.

\begin{proposition}\label{pencilextension}
Work over $k=\overline{\mathbb F}_p$ with the linear
operations of Section~\ref{rankgraphs}. Let $L_0,L_1,L_\infty$
be pairwise opposite of norm $\sigma$ and assume
\[
                 B=\mathcal B(L_0,L_1,L_\infty),
                          \qquad \|B\|=\sigma .
\]
At each $s\in\mathbb P^1(k)$ put $L_s=B_s$. This
retains the original three flags. Any two distinct
members are opposite, and for every finite set $I$
of at least two distinct points of this line one has
\begin{equation}\label{extensionnorm}
       B_I=(|I|-2)B,\qquad
       I_s(B;L_s)=\sigma^2,\qquad D_B=2\sigma^2 .
\end{equation}

Here the first equality is in the generic metric.
This is the unique extension by pairwise opposite
directions for which every set consisting of the
original triple and one further point has norm
$2\sigma$.
\end{proposition}
\begin{proof}
Equation~\eqref{triplecontact} and
$I_s(B;L_s)\le(B_s,L_s)_0$ give equality of the
three evaluations with the original inputs. Thus
the calculation of Section~\ref{tripleflags} applies.
Use only the indices $0,1,\infty$ in the doubled construction.
At mesh $p^{-j}$, for $h>j$ add $p^{-h}D_s$ on the two copies as in the proof
of Proposition~\ref{twocopyties}. To verify the interpolation
identity for these three perturbed inputs at these same three
nodes, the background is the original triple on both copies.
It is invariant under the action on the copy factor.
The standard two-dimensional triple has evaluation $D_s$
at those nodes. Indeed at level $P=p^e$ take the common even
weight $A=2\lfloor P/2\rfloor$ and the line of the identity
map raised to the $P$th power. At the three prime-field
nodes its contact is $P$ and its score is $3A-2P>0$
for large $e$. The saturated positive line splits off by
\eqref{scored}, and $(3A-2P)/P\to1$.
For the factor $p^{-h}$ take instead $P=p^{e-h}$ and
divide by $p^e$. Approximate the background by repeated
integral flags on the two copies and apply
Proposition~\ref{ranktwocalc} with this invariant background.
Here the action on the copy factor is the ordinary two-dimensional
representation. In the realization of Proposition~\ref{exactvectors}
write the doubled space as $M\oplus M$. Restrict to $U\oplus U$
for finite-dimensional $U\subset M$. Each repeated background
step restricts to two copies of its intersection with $U$,
and every projection on the copy factor preserves $U\oplus U$.
Thus the input steps restrict to the corresponding sums on
$U\oplus U$. For a fixed integral threshold the polynomial
equations, including the auxiliary equations at a node in
Lemma~\ref{nodeformula}, involve only finitely many coefficients.
Their components lie in one such $U$. Taking the union over
$U$ therefore recovers both evaluations, with and without
the added direction. This union commutes with intersection
with a fixed weight space and with the finite sum over the
two weights. This proves the formula on the doubled space
before any grading by tied cuts.

Write $L_{v,e}^{(2)}$ for the repetition on the two copies,
where $p^{-e}L_{v,e}\to L_v$. With $P=p^{e-h}$ and
$A=2\lfloor P/2\rfloor$, the preceding calculation gives,
for $s=0,1,\infty$,
\[
 p^{-e}\mathcal Y_s((A D_v\boxplus L_{v,e}^{(2)})_v)
 =\frac{3A-2P}{p^e}D_s
       \boxplus p^{-e}\mathcal Y_s((L_{v,e})_v)^{(2)}.
\]
Indeed these three points are fixed by Frobenius. Both
$A/p^e$ and $(3A-2P)/p^e$ tend to $p^{-h}$ at fixed $h$.
The second summand tends to $L_s^{(2)}$ by
Proposition~\ref{realinterplimit} and the three evaluation
equalities above.

The limit at each of the three nodes is precisely the
perturbed input. No fourth flag is used here.
The two complement identities use only the three opposite
pairs among these flags. The divided difference estimate at
the middle node and passage to the tied cuts now give
\eqref{tiedbinomial}. The ensuing group construction on the
bounded quotient requires just these complements, the two
binomial inclusions and the tail bound.

Fix $q=p^j$. At this mesh the action obtained from
the three directions on the quotient by $O_N$ has
flags $D_z$ for every $z\in\mathbb P^1(k)$, by the
group relations of Section~\ref{slbuild}, with torus weights
$m/2$. In this paragraph $m$ is the torus character
index. Write
\[
                 A_v=q^{-1}D_{v^{1/q}} .
\]
All these flags have the same norm on the quotient
and distinct ones are opposite by conjugating the
pair at zero and infinity.

On this quotient we claim
\begin{equation}\label{extensionbounded}
        P_s((A_v)_{v\in I})=(|I|-2)A_s
                   \qquad (s\in\mathbb P^1(k)).
\end{equation}
For two points this is opposition. For $l=|I|\ge3$
pass to level $Q=p^h$ with $h\ge j$, set
$d=Q/q$ and $a=2\lfloor d/2\rfloor$. Use input
$a D_{v^{1/q}}$ at $v^{1/Q}$. The rational map
$F(X)=X^d$ takes each node to its assigned line
with contact order $d$, also at infinity. Its score
is $la-2d>0$ for sufficiently large $h$.

The rank two calculation with a node
$u$ and an assigned high line $\ell_z$ uses the
order of the transverse coordinate of $F$ to $\ell_z$
at $u$ in \eqref{scored}. The rest of the bundle
argument is unchanged.

Here the saturated line has
positive degree $(la-2d)/2$, so the quotient has
the opposite degree and the extension splits by the
same Laurent polynomial argument. This already gives
the required coordinate system without searching for another
line. Proposition~\ref{finiteorbit} applies in this
coordinate system since its finite-dimensional argument uses arbitrary
constant group elements.

The evaluation at $s^{1/Q}$
is therefore
\[
              (la-2d)D_{F(s^{1/Q})}=(la-2d)D_{s^{1/q}}.
\]
Divide by $Q$ and let $h\to\infty$ with $j,N$ fixed.
The input error after normalization is at most
$\|D_0\|/Q$ per point. This proves
\eqref{extensionbounded} by Section~\ref{realinterp}. Both
roots in the calculation matter when a point is
outside the prime field.

Let $\pi_N$ denote the quotient on doubled flags,
with the old rank units. For the three input points,
$d(\pi_N L_s,A_s)\le 1/(2q)$ by the rounding in
\eqref{tiedcut}. Apply \eqref{extensionbounded} to
the triple and use \eqref{quotienttail} on the
original three inputs. For each $s$ this yields
\[
      \limsup_{N\to\infty} d(\pi_N B_s,A_s)\le 3/(2q).
\]
For fixed flags the distances of their quotient
images tend to the original ones by the section
estimate, since $r(O_N)\to0$ at fixed $q$. As
$d(A_s,A_t)=2\|A_0\|$ for $s\ne t$, letting
$q\to\infty$ gives $d(B_s,B_t)=2\sigma$.

For an arbitrary fixed $I$ of size $l$ apply \eqref{quotienttail}
to the fixed flags $B_v$ there and
\eqref{extensionbounded} to their approximants.
Contraction in each entry gives
\[
 d\big((B_I)_s,(l-2)B_s\big)
   \le \big(l+(l-2)\big)\frac{3}{2q}.
\]
Here the passage in $N$ precedes that in $q$.
Thus equality of the evaluated flags holds for
all $s$ and $\|B_I\|=(l-2)\sigma$. For $l\ge3$
apply \eqref{subsetdeficitbound} to the union of
$I$ and the original triple, then to each as a
subset.

This gives the generic identity in
\eqref{extensionnorm}. For any $s$ take a triple
containing it and apply \eqref{triplecontact};
the jet is unchanged at generic distance zero
by \eqref{fourjet}. Substitution in
$\mathcal L_T(B)=\|B\|^2$ gives the defect.
Finally, for any fourth direction with
sharp norm, \eqref{subsetdeficitbound} identifies
the four-point family with $2B$. Choose $i,j$ to be two
of the original three nodes. The summand at the fourth node
in \eqref{pointdeficit} vanishes, so its direction is $B_s$. This proves uniqueness.
\end{proof}

\subsection{Asymptotic centers, grading and duality}
\sectionopening{In this subsection, we compare the interpolation norms before and after grading and use duality to obtain equality in \eqref{planechain}.}

The assertion that every subsequence has the same unique
asymptotic center is $\Delta$-convergence in the sense of
\cite[Definition~3.1]{kirk}. Here it follows from permutation symmetry.

\additionalresult
\begin{lemma}[Center of a sequence of permuted flags]\label{permutedflagcenter}
Let the finite coordinate permutations act isometrically
and homogeneously on the complete cone and permute the
flags $x_i$ according to their indices. Put
\[
 R(y)=\limsup_{i\to\infty}d(x_i,y)^2 .
\]
The function $R$ has a unique minimizer $B$, common to
all infinite subsequences. With $\rho^2=R(B)$,
\[
 d(x_i,B)=\rho,\qquad (x_i,B)_0=\|B\|^2 .
\]
\end{lemma}
\begin{proof}
Homogeneity fixes the origin, so transitivity gives
$\|x_i\|=\|x_0\|$ and $R(y)\le(\|x_0\|+\|y\|)^2$.
For the point $z_\theta$ at fraction $\theta$ on $[z,y]$,
the CAT(0) inequality gives
\[
 R(z_\theta)\le(1-\theta)R(z)+\theta R(y)
                 -\theta(1-\theta)d(z,y)^2.
\]
At $\theta=1/2$ this makes every minimizing sequence
Cauchy. Continuity on bounded balls gives a minimizer $B$.
Take $z=B$, use $R(z_\theta)\ge R(B)$, divide by
$\theta>0$ and let $\theta\downarrow0$ to obtain
\begin{equation}\label{asymvar}
              R(y)\ge\rho^2+d(B,y)^2 .
\end{equation}

Thus $B$ is unique and fixed by every isometry fixing
all but finitely many $x_i$. In particular all
$d(x_i,B)=\rho$. Minimizing on the ray through $B$
gives $(x_i,B)_0=\|B\|^2$, also true for $B=0$.
Every infinite subsequence has the same center.
Indeed its center is fixed by every finite permutation,
so its distances to the whole sequence are constant,
and comparison of the two minima proves the assertion.
\end{proof}\endgroup

Use a passage $c$ to the associated graded for $B$
with an opposite $B^-$ of $cB$. We specify the
properties needed of this passage. It is homogeneous,
nonexpanding, preserves norms and pairings with $B$,
and all images split along $cB,B^-$. We use
\begin{equation}\label{graddist}
 d(cy,cz)=\lim_{r\to\infty}d(rB\boxplus y,rB\boxplus z).
\end{equation}
In the split part translation by $t cB$ is isometric
with inverse translation by $t B^-$ for $t\ge0$.
Define $q_i=cx_i\boxplus B^-$. Then
\[
 (q_i,cB)_0=0,\qquad \|q_i\|^2=\rho^2=\|x_i\|^2-\|B\|^2.
\]
For each subsequence, renumbered in order, set
$L_0=0$, $L_{n+1}=L_n\boxplus q_n$. We claim
\begin{equation}\label{meanbound}
             (L_n,q_n)_0\le0,\qquad
             \|L_n\|^2\le n\rho^2 .
\end{equation}

First the sequence $u_i=rB\boxplus x_i$ has center
$(r+1)B$ and radius $\rho$. In fact this candidate
has distance $\rho$ to every $u_i$, by computing
within the two-flag splitting. If $C$ is the actual
center, then by symmetry $d(C,u_i)\le\rho$ and
\[
 d(C,(r+1)x_i)\le \rho+r d(B,x_i)=(r+1)\rho .
\]
Uniqueness applied to $C/(r+1)$ proves the assertion.

Fix $n$. Let $K$ consist of flags fixed by the swaps
of $n$ with all sufficiently large $j$. It contains
$B$ and $x_i$ for $i<n$, and is stable under positive
scaling and $\boxplus$. For $y\in K$, apply
\eqref{asymvar} for the $u_i$ at $rB\boxplus y$.
The swaps make the distance on the left eventually
constant, so
\[
 d(rB\boxplus x_n,rB\boxplus y)^2
 \ge \rho^2+d(B,y)^2
 =\|x_n\|^2+\|y\|^2-2(B,y)_0 .
\]
By \eqref{graddist} this gives $(q_n,cy)_0\le0$,
hence $(q_n,cy\boxplus t B^-)_0\le0$ for $t\ge0$.

It remains to check that the closure of the latter
set of tests is stable under $\boxplus$. Put
$Y=rB\boxplus y$, $Z=rB\boxplus z$ for $y,z\in K$.
The midpoint inequality and contraction give
\[
 d(c(Y\boxplus Z),cY\boxplus cZ)^2
          \le d(Y,Z)^2-d(cY,cZ)^2 .
\]
Indeed apply the inequality at the midpoint of
$cY,cZ$ with test $c((Y\boxplus Z)/2)$ and multiply
by four. Preservation of distances on the pair
$rB,y$ implies preservation of its midpoint, so
$cY=rcB\boxplus cy$, and likewise for $Z$.
The upper bound tends to zero by \eqref{graddist}.
Translate both terms by $(2r+t+t')B^-$ to obtain
the required approximation to
$(cy\boxplus tB^-)\boxplus(cz\boxplus t'B^-)$.
This proves closure under the operation by continuity.
It contains $L_n$, proving the first inequality
of \eqref{meanbound}. Expansion of the square proves
the second by induction.

Assume $c$ is equivariant for the permutations and
$B^-$ invariant. If $\xi$ is fixed by all sufficiently
distant swaps with $0$, take a subsequence in that
tail. Superadditivity gives
\begin{equation}\label{escapeq}
 n(q_0,\xi)_0\le(L_n,\xi)_0\le\sqrt n\,\rho\|\xi\|,
                 \qquad (q_0,\xi)_0\le0,
\end{equation}
where $q_0$ on the left denotes the original first
flag. In particular $(q_0,q_1)_0\le0$.

\Needspace{4\baselineskip}\proofstep{Forcing equality by duality}
Fix a member $X$ of a finite compatible list. Set aside
coordinate $0$ and renumber coordinates $1,2,\ldots$
as the tail. Write $m=|X|^2$, $\lambda=a/2$.
We isolate the data used in this step.

Here a minimized list means the image under an equivariant
weak map attaining the minimum of $\Phi$ in the proof of
Proposition~\ref{invariantgrades}. In particular every further
equivariant weak map on the ambient model preserving the listed
first opposite pairs preserves each of the tested ranks.
Indeed no such rank can increase, and a strict decrease of
one would strictly decrease $\Phi$ under composition.

\begin{arithinput}\label{planeinput}
For every minimized finite compatible list and each
chosen member $X$, take the following data in a common
equivariant extension of the ambient model by an embedding.
The primal data are simultaneous for the whole list.
The dual construction requires only the chosen member.
There are centered flags $J(v)$
indexed by nonzero tail vectors, invariant under
rescaling their argument and equivariant for finite
basis changes on the tail. Put $x_i=J(e_i)$ in the
new numbering. The flag $x_0$ splits along each
old pair $f_i^G,h_i^G$ for $0\le i\le2$ and every
member $G$ of the list.

For $G=X$ omit superscripts.
With $U$ as in \eqref{uncenteredline} require
\begin{align}
 \|x_0\|^2&=U,\qquad
 (x_0,f_0)_0+(x_0,f_1)_0=am,\label{planetrace}\\
 N\big((J(s)\boxplus (p/a)h_0)_s\big)^2
 &\ge(p^2+p+1)(U-pm).\label{planebound}
\end{align}
Here $s$ runs through the lines of the first two
tail coordinates. Take the same data for the dual
system with the contragredient action and denote
its quantities by primes.

On that side impose the
three coordinate splittings only for $X'$. With
$B$ the center above,
set
\[
 T=B\boxplus\lambda h_0,\qquad
 \Sigma=x_0\boxplus\lambda(h_0\boxplus h_1).
\]
Use the analogous definitions for the primed data.
For the old transposition $\tau=(0\,1)$ require
\begin{equation}\label{planecouple}
 (T,\tau T')_0\le0,\qquad
          (\Sigma,\tau T')_0\ge(\Sigma',T')_0 .
\end{equation}
\end{arithinput}

The center $B$ is fixed under finite basis changes
in the tail. For every old coordinate pair all but
finitely many $x_i$ split along it, by the conditions
on coordinates $0,2$ and permutation of the tail.
The center belongs to the closed convex hull of
every tail. Indeed, projection onto this hull fixes the tail
and cannot increase the distances to its members
\cite[Proposition~II.2.4]{bridson}. Now use uniqueness in \eqref{asymvar}.
Thus it too splits along each pair. In the split
part the pairing with either member is affine on
segments.

For coordinate $0$ it is constant on the
sequence. For a positive coordinate its value at
$B$ is independent of that coordinate, hence zero
by orthogonality and Cauchy applied to arbitrarily
many coordinates. In particular, putting $D=(x_0,f_0)_0$,
\[
 (B,f_0)_0=D,\qquad (B,f_1)_0=0,\qquad
                 (B,x_0)_0=\|B\|^2 .
\]
The same convex hull argument gives zero scalar mean
for $B$. Expanding along the two old pairs gives
\begin{align*}
 \|\Sigma\|^2&=U+2\lambda^2m-2\lambda am=S(X)^2,\\
 (\Sigma,T)_0&=\|B\|^2-2\lambda D+\lambda^2m=\|T\|^2 .
\end{align*}

The dual centered directions are obtained by the
projective change sending a line to its annihilator
in dual coordinates. Thus $S(X')=S(X)$. By
\eqref{planecouple}, for $A=\|T\|^2+\|T'\|^2$,
\[
 A\le(\Sigma,T\boxplus\tau T')_0
      \le S(X)\|T\boxplus\tau T'\|\le S(X)\sqrt A .
\]

We now prove the reverse bound separately for each
term. Take the equivariant graded passage at $B$
of \eqref{graddist}. Use also the rule that this
passage can only increase interpolation norms.
Write
\[
 Q(v)=cJ(v)\boxplus B^-,\qquad
 M=U-\|B\|^2,\qquad \delta=(Q(e_0),Q(e_1))_0 .
\]
By equivariance all squared norms are $M$ and all
pairings for distinct lines are $\delta\le0$ by
\eqref{escapeq}. For any old opposite pair $f,h$
along which $B,J(v)$ split, their images $cf,ch$
are opposite and split $Q(v)$, with
\begin{equation}\label{qold}
        (Q(v),cf)_0=(J(v),f)_0-(B,f)_0 .
\end{equation}
Indeed both original pairings with $f,h$ can only
increase under contraction. Opposition bounds their
sum by zero, forcing equality. Subtraction of $cB$
now gives the formula in the common grading.
In fact $d(rB\boxplus f,rB\boxplus h)=d(f,h)$.
Both $B$ and $f,h$ belong to the split part of $f,h$,
so this follows by expanding the translated squared norms
and pairing. Equation~\eqref{graddist} therefore preserves
opposition. Both images split along $cB,B^-$, and hence
$cB,B^-$ split along their images by symmetry. If $z$
splits along $f,h$, then
\[
 0\ge(cz,cf)_0+(cz,ch)_0\ge(z,f)_0+(z,h)_0=0 .
\]
Thus each inequality is an equality. In particular the
distance between $z$ and either member of the pair is
preserved. A contraction preserving the distance of two
points preserves their midpoint by the triangle inequality
and uniqueness of geodesics.

Take $t=p/a$. All $J(s)$ split along $f_0,h_0$.
The graded inputs are
\[
 c(J(s)\boxplus t h_0)=Q(s)\boxplus W,\qquad
 W=cB\boxplus t\,ch_0.
\]
Indeed the two summands on the left retain their
distance, hence their midpoint. Both constituents
of $W$ are orthogonal to $Q(s)$ by construction and
\eqref{qold}. The common shift calculation used in
\eqref{uncenteredline} gives
\[
 (p^2+p+1)(U-pm)
 \le N(Q)^2+a^2(\|B\|^2+t^2m-2tD).
\]

Apply Lemma~\ref{gradedshift} first along $cB,B^-$
and then along $ch_0,cf_0$. The first translation
preserves the second splitting since the two opposite
pairs split along one another. The mixed term of the
two shifts is $2a^2t(cB,ch_0)_0=-2a^2tD$, whereas
the pairings of each $Q(s)$ with both shifts vanish.
Thus the total increment of the squared interpolation
norm over $N(Q)^2$ is $a^2\|W\|^2$.
Write $h=p^2+p+1$. Since $a^2-h=p$ and $at=p$,
\[
 \begin{aligned}
 &h(U-pm)-a^2(\|B\|^2+t^2m-2tD)-(p^2+1)M\\
 &\qquad=p(U-2\|B\|^2-a^2m+2aD)
 =p\big(S(X)^2-2\|T\|^2\big).
 \end{aligned}
\]
Using \eqref{equiline} gives
\begin{equation}\label{planechain}
 (p^2+1)M+p(S(X)^2-2\|T\|^2)
 \le N(Q)^2\le(p^2+1)M+2p\delta\le(p^2+1)M .
\end{equation}

In particular $2\|T\|^2\ge S(X)^2$. Apply the same
argument to $T'$ and recall $A\le S(X)^2$. We obtain
\[
 \|T\|^2=\|T'\|^2=S(X)^2/2,\qquad
          \delta=0,\qquad N(Q)^2=(p^2+1)M .
\]
Thus \eqref{equshear} supplies the vector shear
identity. Finally \eqref{qold} at $f_1$ gives
\begin{align}
 d(Q(e_0),\lambda\,cf_1)^2
 &=M+\lambda^2m-2\lambda(am-D)\notag\\
 &=S(X)^2-\|T\|^2=S(X)^2/2.\label{planedistance}
\end{align}

Suppose we can complete these vector flags to a
system $P$ compatible with the transported list,
by a homogeneous norm-preserving contraction which
can only increase interpolation norms. The old
systems are restricted to the tail, so the first
flag of the transported $\widetilde X$ comes from
$cf_1$. Restriction just renames the coordinate system.
By \eqref{uncenteredline} applied to $P$,
\[
 (p^2+1)M\le N(F_P)^2\le(p^2+1)|P|^2=(p^2+1)M.
\]
Hence $P$ is extremal. By \eqref{adjlip} and
\eqref{planedistance},
\[
 S(X)^2\le S(\widetilde X)^2
       \le 2|\lambda\widetilde X-P|^2\le S(X)^2 .
\]
This is exactly the adjustment identity. In particular
the interpolation norm of the chosen system survives
both contractions unchanged.

\Needspace{4\baselineskip}\proofstep{An identity for the two coupled estimates}
We collect the equalities forced in this
argument, including the loss in the plane estimate.
Write $s=S(X)^2$, $h=p^2+p+1$,
$N_*=N((J(v)\boxplus t h_0)_v)$ on the same pencil
and put
\[
 \begin{aligned}
 c&=N_*^2-h(U-pm),&
 d_1&=N(Q)^2+a^2\|W\|^2-N_*^2,\\
 g&=(p^2+1)M+2p\delta-N(Q)^2,&
 e&=-2p\delta.
 \end{aligned}
\]
Here $c$ is the excess in \eqref{planebound}, $d_1$
the increment on grading at $B$, and $g$ the sum in
\eqref{sheardeficit} for the $Q(v)$.

Let $L=c+d_1+g+e$
and form $L'$ on the dual side. Set $Z=T\boxplus\tau T'$,
\[
 \begin{aligned}
 u&=-(T,\tau T')_0,\qquad
 v=(\Sigma,\tau T')_0-(\Sigma',T')_0,\\
 k&=(\Sigma,Z)_0-(\Sigma,T)_0-(\Sigma,\tau T')_0 .
 \end{aligned}
\]
Then
\begin{equation}\label{dualremainder}
 L+L'+2p\,d(\Sigma,Z)^2+4p(u+v+k)=0 .
\end{equation}
Indeed the terms of $L$ telescope to
\[
 (p^2+1)M+a^2\|W\|^2-h(U-pm)
                    =p(2\|T\|^2-s).
\]
Likewise $L'=p(2\|T'\|^2-s)$.

Since
$\|Z\|^2=A-2u$ and $(\Sigma,Z)_0=A+v+k$, one has
$d(\Sigma,Z)^2=s-A-2(u+v+k)$, proving the identity.
Every term is nonnegative by the preceding arguments.
In particular
\[
     \Sigma=T\boxplus\tau T',\qquad (T,\tau T')_0=0,
      \qquad N_*^2=h(U-pm).
\]
Even if only the two plane bounds and the two
couplings are relaxed, the sum of all positive
terms in \eqref{dualremainder}, expanding $L,L'$,
is at most $c_-+c'_-+4p(u_-+v_-)$, with $r_-=\max(0,-r)$.
Here all trace and splitting identities are retained.

\subsection{The covector flags from hyperplanes}
\sectionopening{In this subsection, we prove the completion used after \eqref{planedistance},
subject to the equivariant graded and limit operations
on the flag models.}

For a finite-dimensional subspace $D$ take the sum
$V(D)$ of the $Q(u)$ on an ordered basis, starting
from zero and adjoining one vector at a time.
At present this prescription includes the basis.
Every new vector $v$ outside the span of the current
basis has zero pairing with the partial sum.

The
lower bound follows by superadditivity. For the
upper bound send $v$ to $e_0$ and the current basis
to $e_1,\ldots,e_k$. All swaps of $0$ with $j>k$
fix the partial sum, so \eqref{escapeq} applies.
Consequently every such sum has squared norm
$M\dim D$.

To check independence write $R$ for a partial sum,
and $x,y$ for the next two flags. The sums
\[
       (R\boxplus x)\boxplus y,\quad
       R\boxplus(x\boxplus y),\quad
       (R\boxplus y)\boxplus x
\]
coincide. Indeed the first and third have the same
squared norm $l=\|R\|^2+2M$ and pairing at least
$l$ by expansion from below against $R,x,y$.
For the middle sum we must justify reassociation.
Set $Z=(R\boxplus x)\boxplus y$.

Then
\[
 (Z,R\boxplus(x\boxplus y))_0
 \ge (Z,R)_0+(R\boxplus x,x\boxplus y)_0+(y,x\boxplus y)_0
 \ge l+(R,x\boxplus y)_0 .
\]
The middle sum has squared norm
$l+2(R,x\boxplus y)_0$, so its squared distance to
$Z$ is at most zero. This also proves the required
vanishing. Hence adjacent interchanges are allowed,
and an elementary shear on the last two vectors
preserves the sum by \eqref{equshear}. Moving any
two vectors to the end and using scale invariance
proves basis independence by elimination.

For $C\subset D$ start a basis of $D$ with a basis
of $C$. Each line of $D$ has pairing at least $M$
with $V(D)$ by taking it first. Superadditivity
therefore gives
\[
 M\dim C\le(V(C),V(D))_0
 \le\|V(D)\|^2-M(\dim D-\dim C)=M\dim C .
\]

\additionalresult
\begin{lemma}[Pairings of subspaces]\label{vectorflagpair}
For finite-dimensional subspaces $C,D$ one has
\begin{align}
 V(C\oplus D)&=V(C)\boxplus V(D)
                          &&(C\cap D=0),\label{framegroups}\\
 (V(C),V(D))_0&=M\dim(C\cap D)
                          &&(\text{all } C,D).\label{frameintersection}
\end{align}
\end{lemma}
\begin{proof}
For \eqref{framegroups} induct on $\dim D$, the zero
case being immediate. Write $D=D_0\oplus\langle u\rangle$
and put $R=V(C)$, $x=V(D_0)$, $y=Q(u)$.

By induction $R\boxplus x=V(C\oplus D_0)$, whence
$(R,x)_0=0$ by the norm formula. Also
$(R,y)_0=(x,y)_0=(R\boxplus x,y)_0=0$ by the
new vector calculation. For $Z=(R\boxplus x)\boxplus y$
and $W=R\boxplus(x\boxplus y)$ we thus have
\[
 (Z,W)_0\ge \|R\|^2+(R,x\boxplus y)_0+\|x\|^2+\|y\|^2
             =\tfrac12(\|Z\|^2+\|W\|^2).
\]
Indeed expand first against $R,x\boxplus y$, then
against $R\boxplus x,y$, retaining the indicated
pairing with $R$. This proves $Z=W$ without an
assumption of associativity.

For general $C,D$, extend a basis of $C\cap D$ in
each space. Superadditivity gives the lower bound
in \eqref{frameintersection}. For the upper bound
take $C=C_0\oplus(C\cap D)$ and use
\[
 M\dim C=(V(C),V(C+D))_0
  \ge M\dim C_0+(V(C),V(D))_0
\]
by \eqref{framegroups} and the nested calculation.
In particular
\[
 V(C)\boxplus V(D)=V(C+D)\boxplus V(C\cap D).
\]
The squared norms on the two sides and the lower
bound for their pairing obtained by expansion all
equal $M(\dim C+\dim D+2\dim(C\cap D))$.
\end{proof}\endgroup

Fix a finite coordinate space $E$ of dimension $n$.
Pass to grades $c_E$ at $V(E)$ with opposite $V^-$.
For $D\subset E$ write
\[
 R_D=c_EV(D)\boxplus V^-,\quad
 F_u=c_EQ(u),\qquad H_\phi=R_{E\cap\ker\phi}.
\]
We use $u\in E\setminus\{0\}$ and covectors nonzero
on $E$. For $C,D\subseteq E$ this grading preserves
the pairing in \eqref{frameintersection} of Lemma~\ref{vectorflagpair}. For $E=D\oplus D'$,
the point $V(E)/2$ is the midpoint of $V(D),V(D')$.
Adding $rV(E)$ to both leaves their distance unchanged,
by computing on the common splitting of the two flags.

Thus \eqref{graddist} preserves their distance and
hence their midpoint, so
\[
 c_EV(E)=c_EV(D)\boxplus c_EV(D').
\]
Choose $D'$ containing a complement to $C\cap D$ in
$C$. Use preservation of the pairing with $V(E)$
and contraction to obtain
\begin{align*}
 M\dim C
 &\ge (c_EV(C),c_EV(D))_0+(c_EV(C),c_EV(D'))_0\\
 &\ge M\dim(C\cap D)+M\dim(C\cap D')=M\dim C .
\end{align*}
Both pairings therefore have their original values.
Translation by $V^-$ now gives
\begin{align*}
 \|R_D\|^2&=M(n-\dim D),\\
 (R_C,R_D)_0&=M(n-\dim(C+D)),\\
 (F_u,R_D)_0&=M(1_{\{u\in D\}}-1).
\end{align*}
Indeed translation contributes
$M(n-\dim C-\dim D)$ in the second line and $-M$
in the third.

If $\phi(u)\ne0$, take $D=E\cap\ker\phi$. Then
\[
          (F_u,H_\phi)_0=-M,\qquad
          \|F_u\|^2=\|H_\phi\|^2=M .
\]
They are opposite. Distinct vector lines are orthogonal
by the preserved pairings. Their two-term sums are
preserved by the midpoint calculation, giving the
vector shear.

For independent restrictions $\phi,\psi$ the two
hyperplanes span $E$, giving $(H_\phi,H_\psi)_0=0$.
With
$C=E\cap\ker\phi\cap\ker\psi$, we get
\[
 (R_C,H_\phi\boxplus H_\psi)_0\ge M+M,\qquad
 \|R_C\|^2=\|H_\phi\boxplus H_\psi\|^2=2M .
\]
Thus the sum equals $R_C$, unchanged on replacing
$\phi$ by $\phi+\psi$. This is the dual shear.

Exhaust the coordinates by $E$ and take an ultralimit
of these graded models. Each fixed basis change
eventually preserves $E$ and hence $V(E)$, so the
equivariant gradings for these stabilizers give the
full action in the limit.

The tests defining each
fixed $F_u$ have the original weight distribution,
and those defining $H_\phi$ eventually have its
reflection by opposition to a fixed transverse
vector. Thus their squared tails are uniformly
integrable, even though $\|V(E)\|$ may diverge.
All the identities pass to the limit. Equivariance
of the dual flags follows from the kernel formula,
and opposition also gives their centering.

Finally, along the first opposite pair of any
transported old system all $Q(e_i)$ split, by
\eqref{qold} and the splitting conditions on
coordinates $1,2$ in Input~\ref{planeinput}.
Hence $V(E)$ and $V(E\cap\ker e_i^*)$ split there,
by using coordinate bases. In the grading the
old pair stays opposite and splits $F_{e_i}$,
$V^-$ and the graded hyperplane flag, hence also
$H_{e_i^*}$. This proves compatibility in the limit.

For each old coordinate pair the first grading preserves
opposition because $B$ splits along it. For the second
grading the same conclusion follows for the first old
pair of the tail from the splitting of $V(E)$ just proved.
After taking the limit, equivariance gives the conclusion
at every index. Between old systems the two inequalities
for pairings with any preserved opposite pair sum to an
equality, as in \eqref{qold}. Hence each coordinate
pairing is unchanged. In particular the orthogonality at
distinct coordinates is retained. For two independent
vectors use them as the first two members of a basis,
and for independent covectors use a dual basis. Their
distances are preserved, so their sums are preserved by
the midpoint property. This transports both shear identities.
The same argument with $F_X(s),H_X(s^\perp)$ transports
the centered directions. For the interpolation norm use
\eqref{weakinterpol} on integral approximations followed
by Proposition~\ref{intervar}. Restriction to the tail is
implemented on each finite set by a coordinate permutation.
Thus $S(X)\le S(\widetilde X)$ without requiring equality of
evaluations at interpolation nodes under a weak map.

\section{Interpolation on the finite projective plane}
\label{projplanecount}
\sectionopening{In this section, we turn to \eqref{planebound}~(\S\ref{orderspectrum}). Set
$h=p^2+p+1$, $a=p+1$.}

The incidence sets are defined over \(\mathbb F_p\), while
the coefficient objects already admit scalars in
\(k=\overline{\mathbb F}_p\). For instance, if
\([\mathbb F_p(\alpha):\mathbb F_p]=3\), the line
\(x+\alpha y+\alpha^2z=0\) contains no rational point.
Its intersections with the rational lines are therefore distinct.
On a binary line we may take \([1:\alpha]\) outside the rational
nodes. In the ordinary finite-dimensional examples, scalar extension
in characteristic \(p\) preserves every matrix rank by the criterion
of nonvanishing minors.

First let $R$ be a nonnegative integer, let every weight be
integral and normalize the total rank to one. Write $[A]$ for the
rank of a subspace and use integrals against the
rank distribution of a flag $Z$ to define
\[
 d_R(Z)=\int(R-w),\qquad
 e_R(Z)=\int\binom{R-w}{2}.
\]
The binomial here is the polynomial $u(u-1)/2$.
Take the $h$ rational lines of the plane over
$\mathbb F_p$, extended to the coefficient field.
Give each line $L$ a flag $Z_L$ with integral weights
in $[-R,R]$. Use linear forms as line coordinates.
At each rational point $P$, the pencil of $a$ lines
through $P$ gives binary interpolation with input
$Z_L$ for $L\ni P$. Write $Y_P$ for its evaluated
flag, in any fibre when only weights are used.

\subsection{Counting conditions and cancellation of first moments}
\sectionopening{In this subsection, we compare \eqref{planelower} and \eqref{planeupper} and cancel the first moments to obtain the plane inequality.}

Let $E_n$ consist of coefficient-valued homogeneous
forms of degree $n$ in three variables. Impose on
each line with equation $l=0$ the rule that in
coordinates $l,u,v$ the coefficient of $l^i u^j v^k$
belongs to $Z_L(R-i)$, denoting a descending step
by its threshold. This is independent of the
completion of $l$ to a basis by triangularity.
We use $E_n$ for the space after imposing all the
rules. For large $n$ we claim
\begin{align}
 [E_n]\ \ge\ &\binom{n+2}{2}-(n+1)\sum_L d_R(Z_L)
              -p\sum_L e_R(Z_L)
                  +\sum_P e_{aR}(Y_P).\label{planelower}
\end{align}

First count constraints independently. A weight
$w$ on $L$ imposes vanishing through order
$R-w-1$ in $l$. With $d=R-w$, this contributes
\[
        \sum_{i=0}^{d-1}(n+1-i)=(n+1)d-\binom d2.
\]
For each line form its space of constraint values
by taking coefficient classes modulo the required
steps. The rank lost is the rank of the map into
the direct sum of these spaces. We obtain a lower
bound on its cokernel from each intersection.

Choose local coordinates at $P$ by taking two
independent line forms through $P$ and setting a
third form equal to one. In homogeneous local degree
$k$, the target for the lines through $P$ has rank
\[
      \sum_{L\ni P}\int\min(k+1,R-w).
\]
Indeed at normal exponent $i\le k$ only one tangential
monomial remains. The map from the $k+1$ coefficients
of a common binary form has kernel the constrained
binary space in degree $k$. Its rank as a kernel is
\[
              \int (k+1-(aR-w))_+\,d\mu_{Y_P}(w),
\]
by the rank increments defining integral interpolation.

The determinant identity gives
$d_{aR}(Y_P)=\sum_{L\ni P}d_R(Z_L)$.
Subtracting the rank of the map from that of its
target, the deficiency is therefore
\[
 \int (aR-w-k-1)_+\,d\mu_{Y_P}(w)
          -\sum_{L\ni P}\int(R-w-k-1)_+\,d\mu_{Z_L}(w).
\]
All terms vanish for $k\ge2aR$. Summing over $k\ge0$
gives $e_{aR}(Y_P)-\sum_{L\ni P}e_R(Z_L)$.

These deficiencies can be added. For each line
separately one may prescribe all its local constraint
values of degrees $<2aR$ at its rational points
independently for sufficiently large $n$.

For example,
lift the values at one point to an ordinary Taylor
polynomial, multiply by a product of powers of linear
forms vanishing to order $2aR$ at the other points
and nonzero here, and correct the original Taylor
polynomial by the truncated inverse of that product.
Homogenize with a form equal to one in the chosen
chart.

Summing the resulting lifts proves surjectivity
onto the local targets. The restriction factors
through the line constraint space since a form obeying
the rule has zero local constraint values. Thus the
map from the full target onto the sum of the local
cokernels is onto and kills every global form.

This argument uses scalar linear maps on coefficients
and rank additivity, so it also applies with normalized
ranks. Each line occurs $a$ times. Adding the
deficiencies to the independent count gives
$1-a=-p$ as the coefficient of $\sum_L e_R(Z_L)$,
proving \eqref{planelower}.

\begin{lemma}[Exact count in large degree]\label{planeexact}
For $R\ge1$ put $D=2R$, $K=aD$. Equality holds in
\eqref{planelower} if
\[
              n\ge p^2\lceil K/p\rceil+K-1 .
\]
\end{lemma}
\begin{proof}
It suffices to lift every tuple of line constraint
values which maps to zero in all the local cokernels.
At each $P$ choose a simultaneous local lift through
degree $K-1$, degree by degree in the two affine
variables.

To prescribe all these lifts by one form,
use
\[
      B_P=\prod_{L\not\ni P} l_L^{\lceil K/p\rceil},
\]
where $l_L$ defines $L$. There are $p^2$ factors
before taking powers. At $P$ the product is a unit,
and at every other rational point exactly $p$ of
the factors vanish. Multiply the local lift by
the inverse of $B_P$ modulo terms of degree $K$,
truncate, homogenize to degree $n-\deg B_P$ in
the chosen chart, and multiply by $B_P$. Subtract
the sum of these global lifts from the tuple.

Fix one line $L$ and use coordinates $x=l_L,y,z$.
Write $\bar F_i(y,z)$ for the residual coefficient
of $x^i$ with values in $E/Z_L(R-i)$, where $E$
is the coefficient object. For a rational point
of $L$ let $u$ be its binary linear equation in
$y,z$. Using a second binary coordinate as the
homogenizing variable, the zero residual jets
give $u^{K-i}\mid\bar F_i$. Indeed the local
constraint kernel is unchanged on changing the
chart, by triangularity in $x$ and truncation
by total order.

Thus with $H_i=\prod_u u^{K-i}$
we have
\[
        \bar F_i=H_i\bar G_i,\qquad
        \deg\bar G_i=n-i-a(K-i).
\]
This uses only the scalar identity that the common
kernel of the binary Taylor functionals is the image of
multiplication by $H_i$. Gaussian reduction gives that
identity over every coefficient object, including
the quotient. Lift the coefficients of $\bar G_i$
to $E$ and put $F_i=H_iG_i$, $F=\sum_{i<D}x^iF_i$.

In the language of Section~\ref{rankgraphs} the lifts
are auxiliary variables. The projection of their
relation onto the quotient coefficients is onto
because the quotient map is onto in every finite
power. If the degree is negative the kernel is zero.
Write
\[
 B=\prod_{M\ne L}l_M^D=\sum_{s\ge0}x^s B_s(y,z).
\]
Up to a scalar $B_0=\prod_u u^{pD}$, and
$\operatorname{ord}_u B_s\ge pD-s$ for every $u$,
by counting the $p$ lines other than $L$ through
the point. Recursively put
\[
       Q_i=\left(F_i-\sum_{s=1}^i B_s Q_{i-s}\right)/B_0
                 \qquad(0\le i<D).
\]
Inductively each term in the numerator has order
at least $K-i$ at every $u$, since
$(pD-s)+(D-i+s)=K-i$.

Thus $Q_i$ is polynomial
of order at least $D-i$ there, with a negative
homogeneous degree interpreted as the zero space.
Now $B\sum_{i<D} x^i Q_i$ agrees with $F$ modulo
$x^D$ and contributes zero on all other lines.
Summing over $L$ completes the lift. The initial
simultaneous local lifts likewise use the defining
image relations in each local degree. Eliminating
all auxiliary variables gives surjectivity onto
the kernel of the sum of the cokernel tests,
without a linear section of a coefficient quotient.
This proves equality also for normalized ranks.
\end{proof}

\begin{proposition}[Sharp uniform degree]\label{planesharp}
Work over an infinite coefficient field. Set
\[
       D_L=R-\min\operatorname{supp}\mu_{Z_L},\qquad
       T=\sum_L D_L .
\]
Then \eqref{planelower} is an equality for every
$n\ge\max(0,T-2)$. If $R\ge1$ and $D_L=2R$ on every
line, the threshold $2hR-2$ cannot be decreased uniformly.
\end{proposition}
\begin{proof}
Take a line $l=0$ missing every intersection point.
Restriction of $E_n$ to this line has kernel $l E_{n-1}$
by division in coordinates containing $l$ and the
respective line equation. Its image lies in the binary
space with the same flags at the distinct intersections
with the lines $L$. For $n\ge T-1$, $n\ge0$, the
binary space has rank
\[
                   n+1-\sum_L d_R(Z_L)
\]
by simultaneous interpolation to orders $D_L$.

Restriction is onto in these degrees. Put
$P=\prod_L l_L^{D_L}$. To prescribe the allowed jet
at one intersection of positive order, first divide
it by the unit $P/l_L^{D_L}$ on the test line.
In a chart with local parameter $l_L/u$ this keeps
coefficient $i$ in $Z_L(R-i)$ by nesting. With
$v_i$ the resulting coefficients, use the ternary form
\[
    \frac{P}{l_L^{D_L}}
     \sum_{i=0}^{D_L-1}v_i l_L^i u^{\,n-T+D_L-i}.
\]
All exponents are nonnegative. This belongs to $E_n$
and gives zero jets at the other intersections. After
summing, the remaining binary form is a multiple of
the restriction of $P$, and its quotient lifts freely.
Thus $[E_n]-[E_{n-1}]$ equals the first difference of
the right side of \eqref{planelower}. Descend from
Lemma~\ref{planeexact} to $T-2$, stopping at zero.
For $R=0$ the assertion is immediate.

If all weights are $-R$, $R\ge1$, every form is a
multiple of $P$. The polynomial on the right is then
$\binom{n-T+2}{2}$ by agreement in large degree.
At $n=T-3$ it equals one while $E_n=0$.
\end{proof}

\Needspace{4\baselineskip}\proofstep{Counting along a distinguished line}
Distinguish $L_0$ with equation $x=0$. Write $Z=Z_{L_0}$
and assume a splitting with opposite $Z^-$ is given.
In the application it comes by coarsening the
specified opposite pair on coordinate zero. Let
$C_i$ be the grade of weight $R-i$ of $Z$. Set $C_i=0$ for $i>2R$. For such $i$ the stronger
condition also allows every coefficient, so the corresponding
rank loss is zero. Use the
coordinates $x,y,z$. The other lines have equations
\[
 l_j+t x=0,\qquad
 l_j=y+jz,\quad l_\infty=z,\quad t\in\mathbb F_p.
\]
For each $j$ the point $P_j$ given by $x=l_j=0$
has a binary family on the pencil through it.
In this family evaluate at $x=0$ with the following
modified rule, using the local parameter $x/l_j$.

For a step of the saturated family take all its local
series $\sum_{k\ge0}b_k(x/l_j)^k$. Require
$b_k\in Z(R-k)$ for every $k$ and
$b_k\in Z(R-k+1)$ for $k<i$. Project $b_i$ onto
$C_i$ along the splitting, and sum the resulting
images over $0\le i\le2R$. Denote this evaluated
flag by $J_j$. Only jets up to $2R$ are used. We use
the rank preservation of this evaluation on saturated
steps. Thus
$J_j$ has the weight distribution of $Y_{P_j}$.
Interpolate the $J_j$ on the binary line of the
forms $l_j$ and evaluate in an ordinary fibre to
obtain $A$. Put
\[
                   W=A\boxplus pZ^- .
\]
The construction is graded by $C_i$, so $W$ on
$C_i$ has the weights of $A$ shifted by $p(i-R)$.
For all sufficiently large $n$ we shall prove
\begin{equation}\label{planeupper}
 [E_n]\le\binom{n+2}{2}-(n+1)d_{hR}(W)+e_{hR}(W).
\end{equation}

In $E_n$ impose successively the stronger condition
that the coefficient of $x^k$ have all its entries
in $Z(R-k+1)$, for $k=0,1,\ldots,n$. After all steps
the form is divisible by $x$, since $Z(R+1)=0$.
Dividing by $x$ maps the remaining space injectively
to $E_{n-1}$, with $E_{-1}=0$. At another line use
coordinates containing $x$ and its defining form,
so division leaves the normal exponent unchanged.

Just before step $i$ project the coefficient of $x^i$
to $C_i$. The kernel gives the next space. Write $G$
for the projected binary form of degree $n-i$.
In coordinates $l_j,u$ on the binary line, the
coefficient of $l_j^r u^{n-i-r}$ belongs to
\begin{equation}\label{pencilstep}
                    C_i\cap J_j(aR-i-r).
\end{equation}
Indeed take the coefficient of $u^{n-i-r}$ in the
original ternary form in coordinates $x,l_j,u$.
It is binary of degree $i+r$ and obeys all pencil
conditions, since their linear forms involve only
$x,l_j$. Hence it belongs to the saturated family
at threshold $aR-(i+r)$. Its coefficients of $x^k$
for $k<i$ obey the strengthened condition. Projecting
its $i$th coefficient is precisely one of the tests
in the definition of $J_j$. This proves
\eqref{pencilstep}.

Consequently $G\prod_j l_j^i$ satisfies all the
second binary interpolation conditions with bound
$aR$ at each node and degree $n-i+ai$. To retain
the improvement from the factor $\prod_j l_j^i$,
filter $G$ by order $r$ at a fixed ordinary point
outside the nodes. After dividing by the $r$th
power of its vanishing form, the first surviving
coefficient of the product lies in
\[
 C_i\cap A\big(a^2R-(n-i+ai-r)\big)
   = C_i\cap W(hR-n+r),
\]
since $a^2-p=h$ and $a-1=p$. Multiplication by the
product at that point is invertible on leading
coefficients.

We may evaluate $A$ at this point
throughout. Sum for $0\le r\le n-i$, then enlarge
to $0\le r\le n$ and sum over $i$. This yields
\[
 [E_n]\le[E_{n-1}]+\sum_{k=0}^n[W(hR-k)] .
\]
Iteration gives $\sum_{k=0}^n(n+1-k)[W(hR-k)]$.
For an individual weight $w$ with $0\le hR-w\le n+1$
the contribution is
$\binom{n+2}{2}-(n+1)(hR-w)+\binom{hR-w}{2}$.
For $hR-w<0$ this expression is larger than
$\binom{n+2}{2}$, still an upper bound. The weights
are bounded, proving \eqref{planeupper}.

\Needspace{4\baselineskip}\proofstep{Cancellation of the first moments}
Let $\mu(Z)$ denote the mean weight. The determinant
identities give
\[
 \sum_P\mu(Y_P)=a\sum_L\mu(Z_L),\qquad
 \mu(W)=\sum_j\mu(Y_{P_j})-p\mu(Z)=\sum_L\mu(Z_L).
\]
Thus $d_{hR}(W)=\sum_L d_R(Z_L)$. Comparing
\eqref{planelower} and \eqref{planeupper} gives
\[
             \sum_P e_{aR}(Y_P)-p\sum_L e_R(Z_L)
                          \le e_{hR}(W).
\]
Use $2e_s(D)=\|D\|^2-(2s-1)\mu(D)+s(s-1)$.
The linear terms cancel since
$a(2aR-1)-p(2R-1)=2hR-1$.
The constant terms cancel since
$h(aR)(aR-1)-phR(R-1)=hR(hR-1)$.
This proves the integral inequality
\begin{equation}\label{planeintegral}
         \sum_P\|Y_P\|^2-p\sum_L\|Z_L\|^2
                      \le\|A\boxplus pZ^-\|^2.
\end{equation}

\Needspace{6\baselineskip}
\begin{proposition}[The loss in the plane inequality]\label{planejump}
With $T$ as in Proposition~\ref{planesharp} let
\[
 \xi_n=\sum_{k=0}^n[W(hR-k)]-[E_n]+[E_{n-1}]\qquad(n\ge0).
\]
Then $\xi_n\ge0$, with $\xi_n=0$ for $n\ge T-1$, and
\begin{equation}\label{planeremainder}
 \|W\|^2-\sum_P\|Y_P\|^2+p\sum_L\|Z_L\|^2
                  =2\sum_{n=0}^{T-2}\xi_n .
\end{equation}
An empty sum is zero.
\end{proposition}
\begin{proof}
Nonnegativity was proved on the way to \eqref{planeupper}.

We claim that on a nonzero $C_i$ every weight $w$ of
$W$ satisfies
\[
             i\le hR-w\le i+T-D_{L_0}\le T .
\]
For the pencil at $P_j$ set
$t_j=\sum_{L\ni P_j,\,L\ne L_0}D_L$.
On $C_i$ the weights of $J_j$ lie in
$[aR-i-t_j,aR-i]$. Indeed a form of degree $<i$
obeying the rule at $x=0$ has all coefficients in
$Z(R-i+1)$. This remains true under sums of multiples
and scalar division, so its saturated step gives zero
on projection to $C_i$.

For the other endpoint use
\[
        v x^i\prod_{L\ni P_j,\,L\ne L_0}l_L^{D_L},
                  \qquad v\in C_i .
\]
This obeys the pencil conditions and has modified
projection a nonzero scalar times $v$. The second
interpolation acts separately on each grade. Its
weights lie between the sums of the respective
endpoints, by monotonicity of the constraint spaces
and saturation. Add $p(i-R)$ and use
$\sum_j t_j=T-D_{L_0}$ and $i\le D_{L_0}$.

For $n\ge T-1$ the first term in $\xi_n$ is therefore
$n+1-d_{hR}(W)$, equal to the rank increment by
the restriction argument. Sum $\xi_n$ up to any
sufficiently large degree. The iterated sum of
the first terms equals the polynomial on the right
of \eqref{planeupper}, and the other terms telescope
to minus the polynomial in \eqref{planelower}.
Cancellation of the means and constants gives
\eqref{planeremainder}.
\end{proof}

\Needspace{4\baselineskip}\proofstep{A rank two example over the Fano plane}
Take $p=2$, $R=1$ and assign to each line one of
the three one-dimensional subspaces of $\mathbb F_2^2$.
Give that subspace weight $1$ and its quotient
weight $-1$. Work over an extension if an ordinary
evaluation point is needed. Write $c$ for the number
of pencils with all three assigned subspaces equal.

On such a
pencil the two weights are $3,-3$. Otherwise the
weights are $1,-1$. Indeed the normal conditions
require the value and first derivative to lie in
the assigned subspace. A linear form obeying all three conditions
has both vector coefficients in all three assigned subspaces,
hence vanishes in the nonconstant case.

In degree
two the mixed coefficient must vanish, by taking
the two coordinate nodes with distinct assigned subspaces.
The two pure squares give a solution space of
dimension one, since their coefficient sum must
lie in the third assigned subspace. Thus the first degree is
two, and the determinant identity gives the other
degree four.

At the distinguished node the quadratic generator
has nonzero value except when the other two assigned subspaces
coincide and differ from the distinguished assigned subspace.
In this exception the generator is $x^2 v$, with
$v$ in their common assigned subspace. Its saturation is the
constant line spanned by $v$, and the first
nonzero modified projection is onto $C_2$.
Otherwise the top weight projects to $C_0$.
If $c_0$ counts constant pencils through points of
$L_0$ and $s$ counts the exceptions there, then
\[
 W|_{C_0}=3c_0+(3-c_0-s)-s-2=1+2c_0-2s,
 \qquad W|_{C_2}=-W|_{C_0},
\]
where the restrictions denote weights.

In particular
\eqref{planeintegral} becomes
\[
             8c-7\le (1+2c_0-2s)^2 .
\]
With ordinary dimension, Proposition~\ref{planesharp} gives
$\dim E_n=(n+1)(n-12)+35+8c$ for $n\ge12$.
The individual terms in \eqref{planeremainder} are
\[
 \xi_n=(n-6+w)_++(n-6-w)_+-\dim E_n+\dim E_{n-1},
 \qquad w=1+2c_0-2s ,
\]
using $w$ as above. Their sum from degree zero to
twelve is $7+w^2-8c$.
For example, change just one subspace in a constant
assignment. Then $c=4$. On taking the changed line
as $L_0$ we have $s=3$, $c_0=0$ and get $25=25$.
Assigning the top weight to $C_0$ in the exceptional
case would give the false inequality $25\le1$.

\subsection{Graded evaluation and common shifts}
\sectionopening{In this subsection, we compute the rank of the graded evaluation and prove the translation rule of Lemma~\ref{gradedshift}.}

We give the rank calculation used in the definition
of $J_j$. Let $D$ be a saturated step of generic rank
$d$ and write $D_m$ for its jets of length $m$ in
a local parameter $t$. Here $D_m$ means the directed join of the truncated images
of the coefficient spaces of $D$. Lemma~\ref{saturation}
gives $[D_m]=md$. Truncation onto $D_{m-1}$ is surjective
by rank continuity, since truncation has this image on the
directed joins. Moreover $tD_{m-1}\subset D_m$ by multiplication
by the vanishing form in the chosen chart. This subobject has
rank $(m-1)d$, the rank of the constant-term kernel in $D_m$,
so it equals that kernel. We may therefore perform the calculation
using finite jets only. Put $m=2R+1$ and
\[
 K=\{b\in D_m:b_k\in Z(R-k)\},\qquad
 K^+=\{b\in D_m:b_k\in Z(R-k+1)\}.
\]
Indeed, for the truncation $\pi:D_m\to D_{m-1}$ one has
\[
 \ker\pi\subseteq K,\qquad t\,\pi K=K^+,\qquad
 [\ker\pi]=[D_m]-[D_{m-1}]=d .
\]
The first inclusion uses $Z(-R)=\top$. For the second
identity divide a jet of $K^+$ by $t$ to obtain a jet in $D_{m-1}$ and lift
the resulting jet to $D_m$. The last coefficient of the
lift is unrestricted, so the lift belongs to $K$.
Thus $[K]-[K^+]=d$.
Impose the strengthened conditions in increasing
order of $k$. Each successive loss is the rank
of the indicated projection onto $C_k$. Since the
grades are disjoint the evaluated rank is $d$.

Increasing the common bound $R$ simply introduces
initial zero coefficients and an unrestricted tail.
A change of uniformizer acts triangularly with
nonzero diagonal, and earlier coefficients have
zero projection to the current grade. Thus the
image does not depend on these choices.

For a
constant family the evaluation is the associated
graded of its constant flag in the chosen splitting.
On all families this evaluation preserves inclusion
and rank. Therefore it preserves weight distributions
and contracts distances, by the intersection bound
for pairings.

Under $t\mapsto t^q$, $q=p^k$, use $qZ,qZ^-$ in
the pulled-back family. The nonzero grades have
indices divisible by $q$. On the string of exponents
$0,q,2q,\ldots$ the required conditions are exactly
the original ones, including the earlier strengthened
conditions. The other strings can be taken zero,
by the direct decomposition of local series over
the subring of series in $t^q$.

Consequently the
modified evaluation agrees across the pullbacks. This defines the
evaluation on the completed family space by
contraction. Write $\mathcal J_{j,C}$ for evaluation
at level $p^j$ with integral pair $C,C^-$, so that
level $p^{j+k}$ uses $p^k C,p^k C^-$. The subscript
$j$ here is a level, independent of the pencil index.

\Needspace{4\baselineskip}\proofstep{Shifts common to the grades}
For a finite decomposition with projections $e_\nu$
let $D(t)$ denote the flag with constant weight
$t_\nu$ on block $\nu$, and $\underline{D(t)}$ the
flag of constant families. Ranks on a block retain
their original normalization.

\begin{lemma}\label{gradedshift}
Suppose the steps of all inputs $z_i$ are stable
under every $e_\nu$. For real $t_{i\nu}$ let
$s_\nu=\sum_i t_{i\nu}$. Then
\begin{equation}\label{shiftthrough}
 \mathcal B((z_i\boxplus D(t_i))_i)
     =\mathcal B((z_i)_i)\boxplus\underline{D(s)} .
\end{equation}
The identity holds after ordinary evaluation. It also
holds after $\mathcal J_{j,C}$ whenever the twist
projections commute with every $e_\nu$. Moreover
\[
 [\mathcal B((z_i)_i),\underline{D(s)}]
                     =\sum_i (z_i,D(s))_0 .
\]
These conclusions extend to shifts along a common
split opposite pair, by approximation on its blocks.
\end{lemma}
\begin{proof}
Every equation splits blockwise, including the
equations for maximal representatives by
\eqref{finitepreimage}.

On one block start with
integral data and shifts $t_i$. Take the bounds
$R_i$ so large that $R_i+t_i$ are valid bounds
for the shifted data and all additional or omitted
functionals are unrestricted. With these new bounds the
functional at order $k$ asks for the old step
\[
            z_i(R_i+t_i-k-t_i)=z_i(R_i-k).
\]
Thus $W_e$ is unchanged at every length, and the
threshold $\sum_iR_i-e+1$ increases by $\sum_i t_i$.
Enlarging a bound by $b$ just forces a factor of
order $b$ at that node, canceled by saturation with
the length increased by $b$.

This proves
\eqref{shiftthrough}. The pairing is the determinant
identity for the mean on each block multiplied by
$s_\nu$ and summed. Both evaluations act on the same
steps with the translated thresholds. For the
modified one the jet equations and projections
split on the blocks by the commutation assumption.

For real data round on a common mesh $p^{-k}$,
$k\ge j$, after clipping. Pull the fixed twist to
level $k$ and apply the integral result. Use
Proposition~\ref{intervar} and contraction of
evaluation to remove the approximations. For a
common split pair use Lemma~\ref{spectralblocks}
and approximate its weights in $L^2$ by finite
interval steps, using the opposite for negative
multipliers.

The twist projections must commute
with those blocks when modified evaluation is used.
At a cut carrying mass, the projection for a closed
upper interval is the rank limit of the projections
at continuity points approaching from below, and
for an open upper interval take the limit from above.
Stability and commutation pass to these limits.
\end{proof}

There is a separate invariance in the twist itself.
If the family splits on the blocks and the twist
respects them, adding an integer to all twist weights
on one block leaves its modified evaluation unchanged.
Indeed increase the bound on that block by the
same integer, starting with enough room on both sides.

The conditions $b_k\in Z(R-k)$, their strengthened
versions and the projections at $k$ are identical.
The freedom to enlarge the bound and the splitting
of the jet equations allow separate bounds on the
blocks. This is the invariance used for the offsets
in \eqref{twistalign}.

\subsection{Comparison of pencil evaluations after refinement}
\sectionopening{In this subsection, we refine the grading and average the offsets in \eqref{twistalign} to prove the second inequality of \eqref{planecouple}~(\S\ref{orderspectrum}).}

Fix $q=p^j$, $Z=C/q$, $Z^-=C^-/q$. Approximate
every other line flag by bounded integral flags
divided by $q p^k$, with $k\to\infty$. One may
first clip at $k+1$ and then round to this mesh,
with error at most the clipping distance plus
$(q p^k)^{-1}$. Apply \eqref{planeintegral} to the
integral numerators using $p^kC,p^kC^-$ at the
distinguished line and divide by $(q p^k)^2$.

By \eqref{integralpull} and the preceding compatibility,
both interpolations are the real interpolations
of the approximants after normalization. All nodes
are rational over $\mathbb F_p$. Pass to the limit
by contraction of evaluation and the bound on
interpolation distance by the sum of input distances.
This proves \eqref{planeintegral} for these data,
with $\mathcal J_{j,C}$ on the pencils at $L_0$.

Now assign to a line with coefficient vector $u$
the flag $F_X(u)$, except at $L_0$ where we keep $Z$.
Take $C,C^-$ by clipping and rounding the pair
$f_0,h_0$ along its grading so that
\[
 d(Z,f_0),\ d(Z^-,h_0)\le\eta,\qquad \eta\longrightarrow0 .
\]
For a nonzero vector $v$ in the tail, use its
inclusion $\iota v$ in the old coordinates. Define
\[
 J(v)=\mathcal J_{j,C}\left(
   \mathcal B\big((F_X(e_0+t\,\iota v))_{t\in\mathbb P^1(\mathbb F_p)}\big)
                    \right)
\]
at $t=0$, with the flag at infinity indexed by
$\iota v$. Changes
of parameter give scale invariance, and the tail
action fixes the two rounding flags and gives
equivariance. The distribution of $J(v)$ is that
of the uncentered interpolating family of $X$.
In particular its mean vanishes and its squared
norm is $U$.

The $p^2$ pencils off $L_0$ have squared norm $U$
by change of basis. On $L_0$ the parameter change
$t\mapsto1/t$ identifies each pencil with one of
the families just used, except for the change
$f_0\mapsto Z$. For $s\in\mathbb P^1(\mathbb F_p)$
write $J(s)$ for $J(v)$ at a representative $v$ of $s$
in the tail plane. Write $\mathcal P^{(s)}$ for the
modified pencil. Only one input changes, so the
interpolation distance is at most $d(f_0,Z)\le\eta$.
The triangle inequality and contraction of evaluation give
\[
 \|\mathcal P^{(s)}\|^2\ge U-2\eta\sqrt U,\qquad
 d(\mathcal J_{j,C}\mathcal P^{(s)},J(s))\le\eta.
\] These
modified evaluations split along $Z,Z^-$.
Hence by \eqref{shiftthrough} adding $pZ^-$ after the second interpolation
is equivalent to adding $(p/a)Z^-$ at each node.
With $N_*:=N((J(s)\boxplus(p/a)h_0)_s)$,
the error in the norm is at most
\[
 a\big(\eta+(p/a)\eta\big)=(2p+1)\eta.
\]
By \eqref{planeintegral},
\[
 h(U-pm)-2a\eta\sqrt U-p(2\eta\sqrt m+\eta^2)
           \le (N_*+(2p+1)\eta)^2 .
\]
This gives \eqref{planebound} in a limit preserving
these interpolation norms, or increasing the one
on the right. The error estimate is uniform in
the rounding offset.

\Needspace{4\baselineskip}\proofstep{Preserving the earlier systems}
For an opposite pair $u,u'$ write
\[
       \Delta_u(y)=-(y,u)_0-(y,u')_0\ge0.
\]
Thus $\Delta_u(y)=0$ exactly when $y$ splits along $u,u'$.

\additionalresult
\begin{lemma}[Testing a modified pencil evaluation]\label{splitpenciltest}
For $y=J(e_0)$ before any further modification,
\begin{equation}\label{penciltest}
      \sum_s(F_X(s),z)_0\le (y,z)_0
                \qquad(\Delta_{f_0}(z)=0).
\end{equation}
\end{lemma}
\begin{proof}
Apply the variational inequality with the constant
family on $z$, then apply modified evaluation to both
families. The constant family evaluates to
$z$ because $z$ splits along the coarsening $C,C^-$.
The argument
continues to work after a map preserving the
linear operations on the coefficient spaces, ranks,
finite intersections and sums.

In that case one
uses the image family and image rounding pair, and
may test against any flag in the new space split
along this pair. Integral interpolation commutes
with such a map on generators by the linear
conditions and rank equalities, and the modified
evaluation uses only the corresponding finite jet
operations. Approximation gives the real assertion.
\end{proof}\endgroup

For an old system $G$ put $V_G=f_0^G\boxplus f_1^G$
with opposite $V_G'=h_0^G\boxplus h_1^G$.
Both members of this pair and of $f_2^G,h_2^G$
are admissible tests in Lemma~\ref{splitpenciltest}. All
the inputs $F_X(s)$ split along both pairs, by
using a basis starting with $s$ and its complement
in the plane. Add the inequalities for each pair.
Opposition forces equality, so
\[
 \Delta_{V_G}(y)=\Delta_{f_2^G}(y)=0,\qquad
                (y,V_X)_0=am .
\]
The last identity uses $(F_X(s),V_X)_0=m$.
Since $y$ splits along $Z,Z^-$, also
$\Delta_{f_0}(y)\le2\eta\sqrt U$.
By $f_1=V_X\boxplus h_0$ and splitting along
$V_X,V_X'$,
\[
    (y,f_0)_0+(y,f_1)_0=am-\Delta_{f_0}(y).
\]
This proves the required trace in the limit.

We still have to split along $f_0^G,h_0^G$ for
the other $G$. For each in succession round its
pair in the same fashion, with normalized error
$\epsilon$. Apply the associated graded map of
that finite grading, identified with a map $D$
into the same space by its given splitting, to
every $J(v)$. This map commutes with the tail
action. It fixes every flag split along the pair
of $G$, hence all old coordinate flags and their
plane sums.

For each such fixed opposite pair
$u,u'$ contraction gives
\[
 0\le(Dy,u)_0-(y,u)_0\le\Delta_u(y),\qquad
                \Delta_u(Dy)\le\Delta_u(y).
\]
At the current pair the defect after the operation
is at most $2\epsilon\sqrt U$. Previously attained
bounds persist. Moreover
\[
 \Delta_{f_1^G}(y)\le\Delta_{V_G}(y)+\Delta_{f_0^G}(y)
\]
by superadditivity applied to $V_G\boxplus h_0^G$
and $V_G'\boxplus f_0^G$. This supplies all three
coordinate conditions after finitely many steps.

For the effect on \eqref{planebound}, a homogeneous
norm-preserving contraction satisfies
\[
 d(D(u\boxplus v),Du\boxplus Dv)^2
             \le 2\big((Du,Dv)_0-(u,v)_0\big)
\]
by the midpoint inequality. With $u=J(s)$,
$v=(p/a)h_0$, this is at most
$2(p/a)\Delta_{f_0}(y)$ by tail equivariance.
Using monotonicity of interpolation norm under
the graded map, the loss in $N_*$ is at most
$a\sqrt{2(p/a)\Delta_{f_0}(y)}$. This tends to
zero even after all the operations, since the list
is fixed first. In particular the trace and pencil
estimate persist together. The same midpoint
inequality gives the exact identity
\[
       D\Sigma=Dy\boxplus\lambda V_X'
\]
because $\Delta_{V_X}(y)=0$.

At fixed levels apply Lemma~\ref{splitpenciltest} also
on the dual side to the two tests $f_2^{G'},h_2^{G'}$
for every $G$. The opposite tests give zero splitting
defect there before any correction. For $i\ge1$ a tail
permutation carrying old coordinate $1$ to $i+1$
and old coordinate $2$ to $1$ shows that $x'_i$
splits at old coordinate $1$ for $G'$. Hence so does
$B'$ by closed convexity, and the summand
$\lambda h'_0$ splits there by compatibility.
After the swap, $u=\tau T'$ therefore splits at old
coordinate $0$ for every $G$. No simultaneous dual
corrections at that coordinate are required.
Thus each correction fixes $u$ and can only increase
$(\Sigma,u)_0$. In this argument
the dual construction needs the three coordinate
conditions only for $X'$ itself, since it is used
for the lower bound on $\|T'\|$ in \eqref{planechain}.

\Needspace{4\baselineskip}\proofstep{Refinement of the modified evaluation}
Write $g_b D$ for the
associated graded of a subspace $D$ in a finite
decomposition with integral weights $b$. This takes
the projection of $D\cap\{b\ge t\}$ on $\{b=t\}$
for each $t$. The notation $\{b\ge t\}$ denotes
the sum of the corresponding components. Use the
rank distance
\[
     \partial(D,E)=[D]+[E]-2[D\cap E].
\]
The map $g_b$ is a contraction since it preserves
rank and inclusion. If $b'$ refines the order of
$b$, keeping every strict inequality strict, then
$g_{b'}g_b D=g_{b'}D$. In fact projection first to a
$b$-block retains exactly the possible leading
coefficients in this block. The identity holds also
when refinement is only within blocks already
splitting $D$, provided the two gradings respect
these blocks.

We shall discard small sets of components. If a
comparison holds after restricting to a common
summand of corank $\delta$, intersect $D$ with
that summand. The loss of rank is at most $\delta$
and remains so under any sequence of gradings.

Indeed for a retained summand $U$ of corank $\delta$ put
$D'_n=D_n\cap U^n$ in coefficient length $n$.
These spaces form a saturated family, since the condition
of lying in the constant family on $U$ is preserved under
scalar division. Then
\[
 [D_n]-n\delta\le[D'_n]\le[D_n],\qquad
 \rho(D')\ge\rho(D)-\delta .
\]
The two evaluations of $D'$ agree by the jet equations
on $U$. Each lies in the corresponding evaluation of $D$.
Their common rank is at least $\rho(D)-\delta$, which gives
the claimed bound even if $D$ does not split along $U$.
Thus the rank distance between outputs is at most $2\delta$.

For fixed $b$ in a finite integer interval $I$
put $D_t=D\cap\{b\ge t\}$ and
$P_b(D)=\sum_{t\in I}[D_t]$. For a second grading $w$
in the same decomposition, $g_w D_t\subset(g_wD)_t$.
In particular $P_b$ can only increase. More precisely
\begin{equation}\label{rankcommute}
 \partial(g_b g_w D,g_w g_b D)
        \le 2\big(P_b(g_w D)-P_b(D)\big).
\end{equation}
To see this, project $g_wD_t$ onto $\{b=t\}$.
Its image belongs to the $t$-part of $g_b g_wD$
and is contained in the $w$-graded image of the
projection of $D_t$, since the projection respects
$w$. Its rank is at least $[D_t]-[(g_w D)_{t+1}]$.
Sum over $t$ and use equality at the lowest step
to get \eqref{rankcommute}.

Fix a family step at level $p^f$ and a clipping
bound $\rho\in\mathbb N$. Use the simultaneous
grade description of the real opposite pair
$\alpha,\alpha'$ with weights $A,-A$. Clip $A$
to $[-\rho,\rho]$ and call the result $A_0$.
Put
\[
 R=\rho p^f,\qquad x=\lfloor p^f A_0\rfloor,\qquad
 u=p^f A_0-x,\qquad b=-x .
\]
Use a finite common subdivision whenever finitely
many cuts occur. We also allow a finite extra
grading $e$ commuting with this pair and splitting
the family step. For $P=p^i$ and offsets
$\theta_e\in[0,1)$ constant on the extra grades put
\[
 w=\min(P-1,\lfloor Pu+\theta_e\rfloor).
\]
Except where $1-P^{-1}<u<1$, the twist
$\lfloor Pp^f A_0+\theta_e\rfloor$ equals $Px+w$.
The exceptional rank tends to zero uniformly in
$e,\theta_e$. The integer clipping endpoints
cause no error.

There is a fixed subspace $Y$ for which the evaluation
of the pulled-back step with twist $Px+w$ is
\begin{equation}\label{residualeval}
                         g_b g_w Y .
\end{equation}
To define $Y$, take the length $2R+1$ jets of
the step satisfying $b_k\in\{x\ge R-k\}$, and sum
the projections of $b_k$ on $\{x=R-k\}$, retaining
the resulting vectors as a single image space.
For this definition the coefficients are taken
from the same jet. The space splits along $e$.
Indeed the grade projections preserve all the
jet conditions.

For \eqref{residualeval}, use bound $PR+P-1$
and write each pulled-back series as a sum of
$t^r B_r(t^P)$ for $0\le r<P$. On a component
with weights $x,w$, a term of $B_r$ at index $k$
has excess over the required threshold
\[
                P(k+x-R)+r+w-(P-1).
\]
Negative $k+x-R$ is excluded. At $k+x=R$
one needs $w\ge P-1-r$. Keeping equality on
a string now amounts to taking two successive grades.

Let $d$ be the generic rank of the step. With $K,K^+$ as
in the calculation of the modified evaluation, now for the
twist $x$, we have
\[
 Y=\operatorname{im}\left(K\longrightarrow
      \bigoplus_{k=0}^{2R}\{x=R-k\},\quad
      (b_k)_k\longmapsto
      (\operatorname{pr}_{x=R-k} b_k)_k\right).
\]
The kernel of the displayed map on $K$ is $K^+$, whence $[Y]=d$. In particular the
components used here all come from one jet.

On the string $r$ put $s=P-1-r$. Its jet belongs to $K$
and its image in $Y$ lies in $\{w\ge s\}$, by the excess
calculation. Projection to $w=s$ therefore gives a vector
in the $s$-summand of $g_wY$. At the index $Pk+r$ the
component retained by the modified evaluation has
$x=R-k$ and $w=s$. The strengthened conditions at the
earlier indices $Pk'+r$ with $k'<k$ kill its components
in $b=k'-R<k-R$. Thus the retained component belongs to
the grade $b=k-R$ of $g_b g_wY$. This proves inclusion
for each index and hence for the sum. The modified
evaluation has rank $d$ by the preceding jet calculation
and preservation of generic rank by pullback. Both
gradings preserve $[Y]=d$, proving \eqref{residualeval}.
In particular changing the further level changes only
the residual order $w$ before this last operation.

Let $w_i^0=\lfloor p^i u\rfloor$ and set
$L_i=P_b(g_{w_i^0}Y)$ with $I=[-R,R]\cap\mathbb Z$.
These numbers are increasing and bounded by $2R+1$,
by refinement and monotonicity. Choose $i_0$ so
their remaining increase is $<\epsilon$. For all
sufficiently large $i$, the order of $w$ refines
that of $w_{i_0}^0$ within each extra grade outside
a set of rank $<\epsilon$. Indeed discard the
intervals of width $2/p^i$ immediately to the left
of the finitely many coarse cut points of $u$,
excluding the cut points themselves.

Their total
rank tends to zero by continuity from above, even
with atoms. For the now fixed $i,e,\theta_e$ take
$i'$ large enough that $w'=w_{i'}^0$ likewise
refines $w$ off a set of rank $<\epsilon$. This
second choice uses the finite union of all the
offset cut sets.

Consequently, with constants depending on $R$,
\[
 \begin{split}
 P_b(g_wY)&\ge L_{i_0}-O_R(\epsilon),\\
 \partial(g_{w'}g_wY,g_{w'}Y)&\le 2\epsilon,\qquad
 P_b(g_{w'}g_wY)\le L_{i'}+O_R(\epsilon).
 \end{split}
\]
Here $P_b$ is $(2R+1)$-Lipschitz in rank distance.
Apply \eqref{rankcommute} to $g_wY$ and $w'$.
On an already $b$-graded space, grading by $w'$
agrees with grading by $p^{i'}x+w'$. We obtain
\[
 \partial(g_b g_{w'}Y,\ g_{p^{i'}x+w'}g_b g_wY)
                         \ll_R\epsilon .
\]
Together with the error before \eqref{residualeval}
this compares the fine evaluation with the fine
grading of the coarser evaluation. The order of
choices is essential. The threshold for $i$ is
uniform in the extra grading and its offsets, while
the threshold for $i'$ may depend on both.

For a finite family flag apply the comparison to
all its steps. On flags bounded by $H$, step
distances at most $\delta$ give flag distance at
most $2H\sqrt{\delta}$ by integrating the intersection
formula for the pairing. For a real interpolating
family first approximate by one finite level using
Section~\ref{realinterp}. The approximation respects
each projection preserving every original input
step, since the rounded polynomial constraints
and saturation respect it. Both evaluations and
the last grading contract distances. This proves
the comparison for real data.

\Needspace{4\baselineskip}\proofstep{Matching the two evaluations}
Consider the centered family $\xi=\mathcal B((X_s)_s)$.
Write $A,B_1$ for the weights of $f_0,f_1$ in their
common grading, with opposite weights $-A,-B_1$.
For clarity, the cuts of $A+B_1$ commute with the
coordinate cuts. On finite simultaneous partitions this
holds by addition of the two weights on each common block.
Approximate both coordinates by interval steps in $L^2$.
At a continuity level of their sum the resulting upper cuts
converge in rank, as do the opposite complementary cuts.
Hence the projection graphs converge by \eqref{graphdistance}.
At a level carrying mass take the one-sided rank limits of the
closed and open cuts separately. This proves commutation and
identifies the joint block ranks with the corresponding
probabilities for $(A,B_1,A+B_1)$.

Use the rank distribution of these weights. Every
$X_s$ splits along $V_X,V_X'$ and consequently
along each finite coarsening of $A+B_1$. The
preceding comparison applies with any such extra
grading.

The two quantities to be compared before
correction are
\begin{align*}
 \Sigma_0&=\mathcal J_{j',C'}(\xi),&
              C'&\ \text{obtained from } f_0,\\
 \tau\Sigma'&=\mathcal J_{j,C}(\xi),&
              C&\ \text{obtained from } h_1.
\end{align*}
For the first identity subtract the common shift
$\lambda V_X$ in the evaluated family. Its grading
commutes with the rounding by Lemma~\ref{spectralblocks},
so \eqref{shiftthrough} applies with the shift
$-V_X/2$ at each of the $a$ nodes. For the second, annihilation
followed by the swap sends $[1:t]$ to $[1:-t]$,
fixing the evaluation node.

We show that for any $\epsilon>0$ we can take the
clipping bound $\rho$ and the two levels above
any prescribed lower bounds, with
\begin{equation}\label{twistalign}
           d(\Sigma_0,g_{C'}(\tau\Sigma'))<\epsilon .
\end{equation}
Here $g_{C'}$ is ordinary passage to grades, and
the second evaluation will use an offset. Choose
a positive integer $J$ and put $q=p^j$. Grade by
\[
                m=\lfloor Jq(A+B_1)\rfloor
\]
clipped at $\pm2Jq\rho$.

For $i=0,\ldots,J-1$
use the offset $\{(i-m)/J\}$ on grade $m$ in
rounding $qA$. Adding the integer
$\lfloor(i-m)/J\rfloor$ on this grade does not
affect the result of modified evaluation. Indeed
the family splits there and translating all weights
of a twist by an integer just shifts the local
series indices in the rank calculation. Outside
$|A|>\rho-1$ or $|B_1|>\rho-1$ the resulting
twist and the desired one are
\[
 \left\lfloor qA+\frac{i-m}{J}\right\rfloor,\qquad
 \left\lfloor-qB_1+\frac iJ\right\rfloor .
\]

The two arguments differ by
$\{Jq(A+B_1)\}/J\in[0,1/J)$. A discrepancy
requires an integer $k$ with
\[
            -JqB_1<Jk-i<-JqB_1+1 .
\]
At a given component at most one $i$ can satisfy
this condition. Thus for some $i$ the discarded
rank is at most
\[
 J^{-1}+\Pr\{|A|>\rho-1\}+\Pr\{|B_1|>\rho-1\}.
\]
First clip the output weights of $\xi$ so the
discarded norm is small, uniformly under every
evaluation by preservation of distribution.

Then
take $J,\rho$ large enough that the discarded rank
estimate and the bounded flag comparison give
distance $<\epsilon/2$ for the two evaluations.
Choose $j$ above the uniform threshold of the
refinement argument for this $\rho$, then $i$,
and finally $j'$ large enough for its second
threshold. With $C'$ of offset zero and $C$ of
offset $i/J$, contraction and the triangle inequality
prove \eqref{twistalign}.

As shown above, $u=\tau T'$ splits along $f_0,h_0$,
so $g_{C'}u=u$. Consequently
\[
 (\Sigma,u)_0\ge(\Sigma_0,u)_0
     \ge(g_{C'}(\tau\Sigma'),u)_0-\epsilon\|u\|
     \ge(\Sigma',T')_0-\epsilon\|T'\|.
\]
The last norm is bounded by $\sqrt U+\lambda\sqrt m$
where here $m=|X|^2$, since the center lies in the
closed convex hull. This proves the second inequality
of \eqref{planecouple} in the limit.

\subsection{Invariant flags and the first coupling inequality}
\sectionopening{Proposition~\ref{invariantgrades} supplies a weak map adapted to the invariant flags. We use this map to prove the first inequality of \eqref{planecouple}~(\S\ref{orderspectrum}).}

Call a map weak here if it preserves ranks and
inclusions and satisfies the following one-sided
comparison for every scalar matrix $L$:
\[
            L(dS)\subset d(LS).
\]
For the inclusions $\iota_i$ of disjoint coordinate
blocks, $\iota_i dS_i\subset d(\bigoplus_j S_j)$.
Adding the ranks gives equality
$\bigoplus_i dS_i=d(\bigoplus_i S_i)$.

In particular, a finite invariant chain
$0=C_0<\cdots<C_h=\top$ gives a weak map on the
entire ambient model. On the $k$th power it is
\[
 S\longmapsto\bigoplus_{i=1}^h
 \frac{(S\cap C_i^k)+C_{i-1}^k}{C_{i-1}^k}
 \ \subset\ \bigoplus_{i=1}^h(C_i/C_{i-1})^k .
\]
Use the subquotients of Section~\ref{vectorrealization}
with their original rank differences. The ranks of the
displayed summands telescope to $r(S)$, and the total
rank in arity one is $1$. Each scalar matrix carries
$C_i^k$ into the corresponding power of $C_i$, proving
the weak image inclusion. The construction commutes
with the stabilizer of the chain. For real flags the
passage to grades is justified in Section~\ref{gradelimit}.
We now construct the required model by countable
minimization.

\begin{proposition}\label{invariantgrades}
Given a finite compatible list, there is an equivariant
weak map preserving opposition of its first pairs with
the following property. In the closed system generated
by the transported list, write $C$ for any invariant
subobject in arity one. Then
\begin{equation}\label{invariantdist}
       C^k\cap(S+T)=(C^k\cap S)+(C^k\cap T)
\end{equation}
for all $S,T$ in arity $k$. This generated system admits
a single equivariant embedding preserving the full linear
operations and a simultaneous choice of invariant opposites
$v^-$ for the images of all invariant flags $v$ of the system.
Every transported flag splits along each of the chosen pairs
$(v,v^-)$.
\end{proposition}
\begin{proof}
Take as generators the whole object and the steps at
rational levels of the listed vector and covector flags
in every coordinate system. They suffice by left continuity. Enumerate
all tests $j$ consisting of a finite list $S_{ji}$ of
these generators with repetitions and a matrix $L_j$
with $b_j$ output coordinates.

This is possible since both
the general linear group and $\overline{\mathbb F}_p$ are
countable. Among equivariant weak maps $d$ preserving
opposition of the listed first pairs minimize
\[
       \Phi(d)=\sum_{j\ge1}\frac{2^{-j}}{1+b_j}
            r\left(L_j\big(\bigoplus_i dS_{ji}\big)\right).
\]
The identity is admissible. One may restrict each target
to the closed system generated by the images of all
source subobjects in all powers. These models have a
common cardinal bound, since there are only finite
expressions and their metric limits.

Take the ultraproduct
of a minimizing sequence and the induced map on the
original objects. All tests pass to the limit, with tail
at most $2^{-n}$ after $n$ tests. Opposition persists
because the two distributions are fixed and hence obey
\eqref{uitail}. The map attains the minimum. Under a
further admissible weak map each test rank can only
decrease, so every one must remain unchanged.

Inside this minimal realization take the closed
model generated by the steps of the listed vector
and covector flags. Every invariant subspace of
this model splits along every listed first pair.
Indeed approximate it in rank distance by a finite
expression in the generators.

Choose $n$ beyond all coordinate supports in the expression.
A generator indexed by a vector supported away from $n$
can be made a coordinate in a basis change supported away
from $n$. The corresponding assertion for covectors follows
by the contragredient action. Thus for each generator separately
one can use a basis fixing both $e_n$ and $e_n^*$. All the
resulting stability conditions refer to the same projections
of the $n$th pair.
Hence the generators used split along the $n$th pair, and
so does the expression, since the grade projections
preserve sums, intersections and scalar linear
operations. Swap $n$ with $0$. The target is fixed
and the error unchanged. Closedness gives the required splitting.

For the present argument it suffices to pass to the grades
of a finite chain of invariant subobjects of the generated
model, acting on the whole ambient model. At a continuity
cut of a listed first pair let $P$ be the projection onto
one term along the other. Every member of the chain is
stable under both $P$ and $1-P$, by the preceding argument.
Hence $P$ induces on each successive quotient a projection
with complementary image and kernel equal to the induced
cuts. The marginal laws are unchanged, so the transported
flags are still opposite. This applies to every listed pair.
Minimality therefore preserves all the tested ranks.
We show that on the generated model this passage
preserves the full linear operations.

To see the rank test, write
a finite expression as the projection of a system
of scalar linear equations with variables in the
generators or the whole space. Intersections impose
equality of outputs, sums introduce addition of
outputs, and images introduce the defining scalar
matrix.

The solution rank is the sum of variable
ranks minus the rank of the equation matrix on
their direct sum. Subtract the same formula with
output zero to obtain the projected rank. Thus the
transported expression has exactly the original
rank. More explicitly, let $U=\bigoplus_i U_i$ be
the product of the generator domains, $A$ the
equation matrix, $B$ the output map and $D$ the
passage to grades. Put $K=U\cap\ker A$.

The two
inclusions available without minimality are
\[
 DK\subset DU\cap\ker A,\qquad B(DK)\subset D(BK).
\]
Indeed $A(DK)\subset D(AK)=0$. The equality of
the minimized ranks for $A$ gives
\[
 r(DU\cap\ker A)=r(U)-r(AU)=r(DK).
\]
Thus the first inclusion is equality. Applying
the same argument with $\binom{A}{B}$ gives
\[
 r(B(DK))=
 r\left(\binom{A}{B}DU\right)-r(A\,DU)
 =r(BK)=r(D(BK)).
\]
This gives equality also in the second inclusion.
An inverse image under $L$ is presented by introducing
a free variable $u$ and the equation $Lu=v$ with $v$
in the specified image.

Thus this proof covers inverse
images without reversing the weak image inclusion.
Pass to the closure by rank continuity. Apply this
conclusion to the grading of the indicator flag of
$C$. The component in $C^k$ of the sum identity gives
\eqref{invariantdist}. In particular invariant
one-coordinate subobjects form a distributive lattice.

To obtain the common extension take a countable dense
sequence $C_1,C_2,\ldots$ of these invariant subobjects.
Indeed each generated power is separable by countability
of its matrix presentations. Include zero and the whole
object in each finite lattice generated by $C_1,\ldots,C_n$.
By distributivity this lattice is finite. Order its nonzero
join-irreducibles $P$ by a linear extension of inclusion
and grade along the successive joins.

This is grading
at a single invariant flag and so preserves all linear
operations on the generated model by the preceding
argument. If $A$ is the join of the earlier elements,
the component of a lattice member $C$ in $(A+P)/A$ is
\[
       \frac{((A+P)\cap C)+A}{A}
       =\frac{A+(P\cap C)}{A}
       =\begin{cases}
          (A+P)/A & P\subseteq C,\\
          0 & P\not\subseteq C .
         \end{cases}
\]
Indeed in the second case every join-irreducible of
$P\cap C$ is earlier. Thus each $C_i$, $i\le n$,
becomes a sum of whole blocks.

Take an ultraproduct of these embeddings as $n$ tends
to infinity. Every finite flag using the union of the
finite lattices is constant on the respective blocks
at all sufficiently late stages. Negate its weights
there. These negatives are invariant opposites along
which every graded image splits. Their mutual distances
are those of the original flags, by the common blocks.

Such finite flags are dense among invariant flags.
Indeed clip and round, approximate each of the finitely
many cuts by some $C_i$ and restore nesting by adjoining
the approximations of all higher cuts. The error at
each cut is at most the sum of their rank errors.
The negatives therefore extend isometrically by
completeness. Invariance, opposition and splitting
pass to the limit in the metric. This proves the
simultaneous assertion.
\end{proof}

For invariant $v$ the pairing with $v$ is additive on
$\boxplus$ for flags of the generated system. Indeed their
images split along the chosen pair $(v,v^-)$, and the
embedding preserves sums of flags. In particular
$(v,f_i)_0=(v,h_i)_0=0$ by invariance and
orthogonality over arbitrarily many coordinates.

Indeed for $z=v,v^-$ the numbers $(z,f_i)_0$ are constant
by invariance, and for $N\ge1$,
\[
 N|(z,f_0)_0|
 =\left|\left(z,\mathop{\boxplus}_{i=0}^{N-1} f_i\right)_0\right|
 \le \|z\|\sqrt N\,\|f_0\|.
\]
The same estimate holds for the $h_i$. Every nonzero vector
and every nonzero covector is obtained from a coordinate by a
finite change of basis.
Apply the extended form of \eqref{penciltest} with
both $v$ and $v^-$. The test is allowed by mutual
splitting.

Each input pairs to zero with both, so
$(v,y)_0=(v^-,y)_0=0$ by opposition. Each correction
by a finite grading preserves this pairing. Indeed
in the extension $v,v^-$ split along the correcting
pair by mutual splitting, so the grading fixes both
tests, forcing equality by opposition. Thus
$(v,J(e_i))_0=0$ for all $i$, and by affinity
$(v,B)_0=0$, hence $(v,T)_0=0$.

We specify the order of this argument. Fix the
rounding levels, offsets and all finite corrections
in \eqref{twistalign}. Work in the closed model
generated in the minimal realization, before taking
any limit in these parameters. For a prescribed
integral list the spaces $W_e$ are kernels of
finite equations in this model.

Every saturated
piece generated from them is a directed join in a
fixed power, hence belongs to the closed model by
rank approximation. Its jet at any finite order is
likewise the join of the images of the coefficient
pieces.

Here an endomorphism of a member $U$ of a closed system
is used through its graph $G$ in the corresponding power
of that system. Under an embedding $i$ of the systems,
\[
 \operatorname{pr}_1(iG)=iU,\qquad
 iG\cap(0\oplus iU)=0 .
\]
Thus $iG$ is again a graph. For a matrix of such maps impose
$(x_b,y_{ab})\in G_{ab}$ and $\sum_b y_{ab}=z_a$,
then project onto the required variables. These are finite
linear operations, so their solution spaces and images are
transported exactly. On $U/V$ take the inverse images of
the graphs in $U^2$ and use the interval above $V^2$.
In particular the graph of projection onto $A$ along $B$
is the image of $A\oplus B$ under
$(a,b)\mapsto(a+b,a)$. It belongs to the generated system
whenever $A,B$ do. Rank limits of these graphs are covered
by \eqref{graphdistance}. In \eqref{exactold} this reasoning
applies to the restriction of the subsequent map to the
minimized generated system.

The projection onto either part of a
complementary cut has its graph in the model by
\eqref{graphdistance} and the preceding construction.
Thus all modified evaluations at a finite level
belong to this model. The same holds for the finite
corrections, translations and coordinate changes.
In particular the two sequences giving $B,B'$
lie in this model. Their centers lie there too,
since its flag cone is closed and convex and a
center lies in the closed convex hull of every tail.

At these fixed parameters take the center $v$ of the sequence
$(0\,i)T'$ for $i\ge1$. Every finite basis change
fixes all but finitely many terms since $T'$ is
invariant under the tail group. Thus $v$ is invariant.
All pairings of these terms with $T$ are equal
since $T$ too is tail invariant. The pairing is
concave on segments and $v$ lies in their closed
convex hull. We conclude
\[
                  (T,\tau T')_0\le(T,v)_0=0 .
\]

This is the first inequality of \eqref{planecouple}
already at fixed parameters. Here invariance of $v$
only uses eventual fixation of the sequence by each
individual basis change. For the estimate with $v^-$
the transported tests split along the correcting
pairs and the constant test in \eqref{penciltest}
is taken in the extension of
Proposition~\ref{invariantgrades}. We pass just the scalar
inequality to the limit, using the convergence of
centers proved next. No assertion about invariant
flags outside the generated model in the eventual
ultraproduct is needed.

\proofstep{Choosing both levels in advance}
For the second coupling one can avoid the last choice
of a refinement depending on the offsets. We give
the details because these offsets may vary on a
growing number of blocks.

\begin{proposition}\label{dualmesh}
In \eqref{twistalign} one may prescribe any sequence
of positive integers $j,k,\rho$ all tending to infinity,
and take
\[
                 j'=j+k,\qquad J=p^k .
\]
Use offset zero at $j'$ and choose the offset at $j$
from $\{0,1/J,\ldots,(J-1)/J\}$ by the discrepancy
test above. Then $d(\Sigma_0,g_{C'}(\tau\Sigma'))\to0$.
In particular one can take $k=\rho=j$.
\end{proposition}
\begin{proof}
First fix a clipping bound $\rho_0$ and a finite
approximation of $\xi$ at level $p^f$ respecting all
the projections of $A+B_1$ used in the comparison.

As above this is obtained by approximating the inputs.
For one step use the notation of \eqref{residualeval}
at this fixed bound. Write $i=j-f$, $P=p^i$ and
$w'=w^0_{i+k}$. On an extra grade with offset
$\theta=a/J$, $0\le a<J$, we have exactly
\[
 w=\min\left(P-1,\left\lfloor\frac{w'+a}{J}\right\rfloor\right),
 \qquad w'=\lfloor JP u\rfloor .
\]
Indeed taking the integer part before adding $a$
and dividing by $J$ gives the same floor. Thus
$g_{w'}g_wY=g_{w'}Y$ on the full space since $Y$
splits along the extra grading. No discard at a
moving offset cut is needed here.

For $0\le l<i$ let $\eta$ be the mass of $u$ on
\[
 \bigcup_{a=1}^{p^l}
       [a p^{-l}-p^{-i},a p^{-l}).
\]
Off this set $w$ refines $w_l^0$ within each extra
grade. Indeed just below any old boundary the
offset can move a term into the next interval
only from the last small interval displayed above.
The cut itself stays on the upper side. Hence
\[
 \partial(g_wY,g_w g_{w_l^0}Y)\le2\eta,\qquad
 P_b(g_wY)\ge L_l-2(2R+1)\eta ,
\]
using monotonicity for the second term in the
distance.

Apply \eqref{rankcommute} to $g_wY$
and $w'$. The error for the capped twist is
\[
 \partial(g_b g_{w'}Y,g_{JPx+w'}g_b g_wY)
       \le 2(L_{i+k}-L_l)+4(2R+1)\eta .
\]
Here the final grading on the right acts separately
on the $b$-blocks. Removing the cap contributes at most
$2\eta$ since the last interval ends at $1$.
For fixed $l$ the mass $\eta$ tends to zero,
including for atomic laws. Now let $l\to\infty$
and use $L_{i+k}\le\sup_n L_n$. The resulting
convergence is uniform in $k$, the extra grades
and the allowed offsets. It passes to bounded
finite flags by summing over the finitely many
steps, then to the real family by contraction.

To compare with the prescribed moving clipping bound
take the extra grades $m$ in the proof of
\eqref{twistalign} with the actual $\rho\ge\rho_0$.
Choose the offset there by minimizing the mass of
the integer discrepancy on
$|A|,|B_1|\le\rho-1$. Its mass there is at most
$1/J$.

On $|A|,|B_1|\le\rho_0-1$ outside this
discrepancy, the fine twist agrees with that at
$\rho_0$, and the coarse twist agrees with the
one at $\rho_0$ built from $A$ and the offsets
$\{(a-m)/J\}$, after the integral translations
on the $m$-blocks. Make these translations on
the whole blocks before discarding any components.
The family splits on the $m$-blocks. It need not
split on the set being discarded.

More explicitly the omitted components have rank
at most
\[
        J^{-1}+\Pr(|A|>\rho_0-1)+\Pr(|B_1|>\rho_0-1).
\]
Make this intersection first for each step of a finite
approximation $\xi_f$ obtained by rounding the inputs of
$\xi$ and interpolating at their common level $f$.
It respects all the projections of $A+B_1$, including the
moving partition into $m$-blocks. At every larger level
the restricted step has the same generic rank loss bound,
since the retained summand respects the twist projections.
For a discarded rank $\delta$ each route through evaluation
and grading has step error at most $2\delta$.
After clipping the outputs at $H$, this gives a flag error
at most $2H\sqrt{2\delta}$ for each comparison.
Indeed for the two clipped weights $u,v$ in their joint
rank distribution the disagreement of the cuts has mass
at most $2\delta$ at each level. Thus
\[
 \int |u-v|^2\le 2H\int |u-v|
 \le 2H\int_{-H}^H 2\delta\,\dd t=8H^2\delta .
\]

For any two routes $D_1,D_2$ under consideration,
\[
 d(D_1\xi,D_2\xi)\le
 2d_*(\xi,\xi_f)+d(D_1\xi_f,D_2\xi_f).
\]
The approximation error is uniform in all levels at least
$f$ and in the offsets. The output tails equal those of
the input family by preservation of distribution. We may
therefore carry out the comparison on these finite flags
before removing clipping and passing to $\xi$.
At fixed output bound $H$ and accuracy $\varepsilon$ choose
$f$ with $d_*(\xi,\xi_f)<\varepsilon$. The rounding of the
inputs respects every interval projection of $A+B_1$, so this
one choice works for all $\rho_0$. With
$\tau_{\rho_0}=\Pr(|A|>\rho_0-1)+\Pr(|B_1|>\rho_0-1)$,
the upper limit of the distance of the two clipped outputs
as $j,k,\rho\to\infty$ is at most
\[
          2\varepsilon+4H\sqrt{2\tau_{\rho_0}} .
\]
Indeed the two comparisons at the clipping boundary each
contribute at most $2H\sqrt{2(J^{-1}+\tau_{\rho_0})}$,
and the fixed-bound comparison tends to zero.
Let $\rho_0\to\infty$ and $\varepsilon\downarrow0$.
Finally let $H\to\infty$.
\end{proof}

\subsection{Uniform estimates in the degree and passage to the limit}\label{planelimits}
\sectionopening{Here we collect the continuity arguments needed to
finish the reduction of Input~\ref{adjustmentinput}.
We continue to assume the structural operations on
flag models specified above.}

First, weak maps increase the interpolation norm.
For integral inputs, in degree $k$ the constrained
space is an intersection of linear inverse images
of steps. Its weak image is contained in the new
constrained space by the image rule and monotonicity.
Thus, writing $R_*$ for the sum of the bounds,
\[
 \int(k+1-R_*+w)_+\,d\mu_{\rm old}(w)
 \le\int(k+1-R_*+w)_+\,d\mu_{\rm new}(w).
\]
These inequalities cover every integral breakpoint
on the common bounded weight interval, with equal
first moments by the determinant formula. They imply
the same comparison for $w^2$ by piecewise linear
interpolation of its integral values.

For real
inputs apply this at the common rounded levels and
pass to the limit. For ultraproducts the integral
calculation uses only finitely many ranks at a
fixed bound.

For inputs with uniformly integrable
squared tails we can pass first at this bound and
then remove clipping and refine the mesh by the
interpolation distance inequality. One may use
cuts avoiding atoms of the limiting distribution
when approximating the flags, then round the
resulting finitely many weights on a common mesh.

Second, the center of a permutation-symmetric
sequence admits a uniform approximation. With
notation of Lemma~\ref{permutedflagcenter}, let $b_1=x_0$ and
take $b_{n+1}$ at fraction $1/(n+1)$ from $b_n$
to $x_n$. The distance $d(b_n,x_j)$ is independent
of $j\ge n$. Thus
$d(b_n,x_n)^2\ge \rho^2+d(b_n,B)^2$. Apply the
CAT(0) inequality to the defining segment to get
\[
 (n+1)^2d(b_{n+1},B)^2
 \le n(n+1)d(b_n,B)^2+(n+1)\rho^2
             -n(\rho^2+d(b_n,B)^2)
 \le(n+1)\rho^2
\]
by induction. In particular $B$ commutes with the
ultralimit for sequences of uniformly bounded radii
whose fixed terms have uniformly integrable squared
tails. Indeed each finite average commutes with
the limit by the flag operations, and the errors
are uniform. Thus the sequential averages converge
to the same center.

Indeed for a flag $z$ let $r_H(z)$ denote its distance to
the flags with weights in $[-H,H]$. Clipping realizes this
distance, by minimizing the squared difference pointwise
in the joint weight distribution. Thus $r_H$ is
$1$-Lipschitz and
\[
 r_H(B)\le \rho/\sqrt n+r_H(b_n).
\]
For fixed $n$ the last term tends uniformly to zero as
$H\to\infty$ by the finite flag operations. Now let
$n\to\infty$. This verifies the required squared-tail
condition for the centers themselves.

In Proposition~\ref{dualmesh} take $j=k=\rho$,
$j'=2j$, with offset zero at $2j$ and the selected
offset at $j$, and let $j$ tend to infinity. Write $\eta_j$ for the maximum error in rounding
the finitely many old pairs on both sides. Put
$t=p/a$, $h=p^2+p+1$ and let $r_0$ count the further
gradings on the first side. Denote the pencil norm
after $i$ corrections by $N_i$ and put
$e_j=2\eta_j\sqrt U$. The defect at $f_0$ starts
at most $e_j$ and cannot increase. Thus the midpoint
estimate following \eqref{penciltest} gives
\[
 N_i\le N_{i+1}+a\sqrt{2t e_j},\qquad
 0\le am-(x_0,f_0)_0-(x_0,f_1)_0\le e_j .
\]
Here $x_0$ denotes the corrected flag, since the
pairing with $V_X$ is unchanged. Combining with
\eqref{planeintegral} gives
\[
 \begin{aligned}
 h(U-pm)&\le
 \big(N_{r_0}+(2p+1)\eta_j+r_0a\sqrt{2t e_j}\big)^2\\
 &\quad+2a\eta_j\sqrt U+p(2\eta_j\sqrt m+\eta_j^2).
 \end{aligned}
\]
For each $G$ the defect at $f_2^G$ is zero and those
at $f_0^G,f_1^G$ are at most $e_j$ after its correction,
since the defect at $V_G$ vanishes. Use the primed
estimate with no further corrections for $X'$.

Let $\epsilon_j=d(\Sigma_0,g_{C'}(\tau\Sigma'))$
in \eqref{twistalign}, so $\epsilon_j\to0$.
Each correction fixes $\tau T'$ and takes the old
$\Sigma$ to the next one. Apply the invariant test
to the center of the corrected sequence at this stage.
Thus the two inequalities at the same parameters are
\[
 (T,\tau T')_0\le0,\qquad
 (\Sigma,\tau T')_0\ge(\Sigma',T')_0
       -\epsilon_j(\sqrt{U'}+\lambda\sqrt{m'}).
\]
Only the loss in the norm and the lower bound on
the second pairing enter this passage. The flag
itself may move under a correction.

Fix the minimized list and its designated member before
letting $j$ vary. Take a single nonprincipal ultrapower
of the minimized ambient model, with the old list embedded by
constant sequences. The embedding preserves scalar
images, inverse images, sums, intersections and ranks
in each finite power. Use the same ultrafilter for the
corrected flags and the uncorrected dual flags, with
the original and contragredient actions respectively.
Every fixed finite tail basis change commutes with
the constructions at every level. Thus both systems
are defined in the same extension and the two scalar
coupling inequalities concern the same pair of centers.

All the $J(v)$ have a fixed distribution, and the
same holds on the dual side.

Thus \eqref{uitail} holds for each such sequence.
For $r_H$ as above and $c\ge0$ we have
\[
 r_{(1+c)H}(z\boxplus c w)\le r_H(z)+c\,r_H(w).
\]
Indeed replace both flags by their clippings at $H$ and
use contraction in each argument. The resulting sum has
weights in $[-(1+c)H,(1+c)H]$. Since $|t|^2\le4(|t|-H)_+^2$ for $|t|>2H$, the inputs
$J(s)\boxplus(p/a)h_0$ and their duals also satisfy
\eqref{uitail}, as do the translated centers.
As in
Section~\ref{flagultra}, first take steps at
continuity levels, then recover the steps at
atoms by left continuity. The center calculation and the finite
sum operations therefore pass the two couplings
to the limit. The trace, splitting and interpolation
comparisons prove Input~\ref{planeinput}, with the
dual splitting conditions required only for $X'$.
In fact the finite losses in \eqref{planeremainder}
vanish after normalization in this limit.

To see
this, use integral approximations at a common level
$q=p^N$ on each plane. With the two twists at
stage $j$ fixed, pull them to level $N\ge 2j$.
Choose $N$ sufficiently large that the normalized
approximation errors for this finite list are at
most $1/j$. Only then let $j$ tend to infinity.

The normalized left side of \eqref{planeintegral}
converges to $h(U-pm)$ by the pencil comparison,
where $m=|X|^2$ is fixed.
The normalized right side has upper limit along the
chosen ultrafilter at most $N_*^2$, since the finitely
many corrections lose $o(1)$ in norm and the corrected
norm passes to the limit.

Thus \eqref{dualremainder}
forces $q^{-2}\sum_n\xi_n\to0$ along this filter.
There is no assertion that each finite plane attains
equality.
The operations with the tail use a renaming of
the original coordinate action. To keep a map on
the original system, move every fixed finite set
of indices $i$ to $i+1$ by finite permutations on
successively larger intervals and take their
ultralimit. Every fixed finite basis change then
acts by its shifted copy. This gives equivariant
transport into the tail.

It remains to put all adjustments in one model.
When a weak map preserves an opposite pair, every
flag split along that pair remains split and retains
both pairings, since neither can decrease. Hence
it preserves the two-term sums involving one member
and any such flag by the midpoint inequality.

For a transported list preserving each first pair,
equivariance gives the same statement in every
basis. It preserves the coordinate orthogonality,
shears, compatibility, centered directions and
compatible sums. For a shear use the basis of its
two independent vectors.

For centering use the
opposite pair on one coordinate and the flag on
the other. Thus $S$ can only increase, and the
extremal upper bound forces extremality to persist.
If $P$ adjusts $Y$, their distance formula persists
as well by \eqref{adjlip}, since its right side
cannot increase.

Enumerate the following operations
\[
           (i,j,s,t)\mapsto sX_i+tX_j,\quad
           i\mapsto\text{an adjustment of }X_i,
               \qquad s,t\in\mathbb Q_{\ge0},
\]
repeating each infinitely often. Start with $X_0=X$.
At each stage transport the preceding finite list
and append the result of the next operation when
its indices exist, otherwise append a copy of $X_0$.
The first operation uses the compatible cone and
the second the finite construction just proved.

For a fixed listed opposite pair the two marginal laws
remain unchanged under all subsequent maps, and the joint
law is determined by opposition. In particular its squared
tails are uniformly integrable. To retain all old linear
relations as well, we minimize again after each operation,
as in Proposition~\ref{stableadjustments}. By \eqref{exactold}
the generated systems then form an increasing sequence
under embeddings. Each prescribed operation occurs after
its indices have appeared, and its result persists in the
completion of the union. This gives the collection for
the minimized image of the original system. The return
across the first weak map is separate.
The bounds on the adjustment follow from \eqref{equalityadj}
and the difference construction.

\begin{theorem}\label{planedegrees}
In Proposition~\ref{planejump} put
\[
 \mathcal E=\|W\|^2-\sum_P\|Y_P\|^2+p\sum_L\|Z_L\|^2,
 \qquad a_n=[E_n]-[E_{n-1}]
\]
for $n\ge0$, and $a_n=0$ for $n<0$.
At the $i$th projection in \eqref{pencilstep} use
the space of all projected forms $G$. Write $U_{n,i,r}$
for the image of the coefficient of order $r$ at the
ordinary point used for $A$, after imposing vanishing
of the preceding $r$ coefficients of $G$.

Then
\[
 \begin{aligned}
 U_{n,i,r}&\subset C_i\cap W(hR-n+r),\\
 \sum_{\substack{0\le i\le 2R\\0\le r\le n-i}}
    \big([C_i\cap W(hR-n+r)]-[U_{n,i,r}]\big)&=\xi_n,\\
              \xi_n^2+\xi_n&\le\mathcal E
                        \qquad(n\ge0).
 \end{aligned}
\]
For every normalization $Q>0$ one has
\[
 0\le \int (w/Q-t)_+\,\dd\mu_W(w)
       -\frac{a_{\lfloor hR-Qt\rfloor-1}}Q
                 \le \frac{1+\sqrt{\mathcal E}}{Q}
                       \qquad(t\in\R).
\]
\end{theorem}
\begin{proof}
After all the strengthened conditions the remaining
space is exactly $xE_{n-1}$. Division by $x$ gives
one inclusion as in \eqref{planeupper}, and multiplication
by $x$ increases the distinguished normal order by one
and preserves every other line condition.

Thus the
successive projections account for exactly $a_n$.
Filter each projected space by the indicated vanishing
orders. Its rank is the sum of the ranks of the
$U_{n,i,r}$. The proof of \eqref{planeupper} gives
the displayed inclusion, since multiplication by
$\prod_j l_j^i$ at the ordinary point changes the
leading term only by a nonzero scalar. By the support
bound $hR-w\ge i$ on $C_i$ in Proposition~\ref{planejump},
all omitted terms with $r>n-i$ have zero target rank.
The target ranks therefore sum to
\[
 B_n=\sum_{k=0}^n[W(hR-k)]
      =\int(n+1-hR+w)_+\,\dd\mu_W(w).
\]
This proves the first two assertions.

The increments $a_n$ are nondecreasing. Restrict
$E_n$ to the auxiliary line of Proposition~\ref{planesharp}.
The kernel calculation holds in every degree, so the
restriction image has rank $a_n$. Multiplication by
a linear form nonzero on that line takes this image
injectively into the next one, by scalar polynomial
multiplication on the binary coefficients. As
$B_n-B_{n-1}\le1$ for $B_{-1}=0$, this gives
$\xi_n-\xi_{n-1}\le1$, starting at $\xi_{-1}=0$.
For $z=\xi_n$, $d=\lfloor z\rfloor\le n+1$,
\[
 \mathcal E=2\sum_{j\ge0}\xi_j
 \ge 2\sum_{k=0}^d(z-k)
 = z^2+z+(z-d)(1-z+d).
\]
Finally take $n=\lfloor hR-Qt\rfloor-1$.
For $n\ge0$ the rounding contributes at most $1/Q$
in the integral and can only decrease it.
For $n<0$ the whole integral is at most $1/Q$
by $w\le hR$. This proves the bounds.
\end{proof}

In Section~\ref{planelimits} take $Q$ to be the common
denominator after pulling the twist to the level of
the integral approximants. There $\mathcal E/Q^2\to0$
by \eqref{planeremainder}. Hence the total missing
rank at \emph{any} chosen degree, divided by $Q$,
tends to zero, even for degrees varying with the
approximation. For the same integral inputs, any two
choices of distinguished line and splitting with this
vanishing loss give the same limiting weight law of
$W/Q$ whenever the laws converge with uniformly
integrable first moments.

Indeed the $a_n$ in the
last estimate are identical. The right derivative
of the limiting integral at $t$ is minus the mass
of $(t,\infty)$, determining the law including atoms.
This comparison concerns the ordinary point in the
second interpolation. The distinguished evaluation
in the first interpolation still uses its twist.

\section{Recovering spectral flags from evaluations}
\label{recoverflags}
\sectionopening{In this section, we distinguish two passages. For an embedding preserving
all linear operations, descent follows from a formula
for evaluation at a node. For a weak map the
interpolation norm might increase, so a separate
step is needed.
Lemma~\ref{twoscales} describes the two scales that suffice for generation.}

\subsection{Recovery of bounded weight functions at two scales}
\sectionopening{In this subsection, we recover the signed directions $D_{st}(z)$ from evaluations at the two scales $1$ and $5/4$ in Lemma~\ref{twoscales}.}

Use the normalized variable $u\in[1,p)$ and write
$X_\gamma$ as in Section~\ref{spectral}, with spectral
measure $m$. For bounded measurable $\gamma\ge0$ put
\[
 r_\gamma(u)=u\,p^{\lceil\log_p(\gamma(u)/u)\rceil}
      \quad(\gamma(u)>0),\qquad r_\gamma(u)=0
      \quad(\gamma(u)=0).
\]
Thus $\gamma\le r_\gamma\le p\gamma$.
The system $L=X_{r_\gamma}$ is extremal. Partition
the positive set by the integer exponent. On each
part the assertion follows from extremality of
$X_{u1_A}$ and scaling by integral powers of $p$.
Use orthogonal recombination for finite unions
and $L^2(m)$ convergence for their limit.

\Needspace{7\baselineskip}

\additionalresult
\begin{proposition}[Evaluation and norm of a resolved pencil]\label{resolvedpencilnorm}
For $G=X_\gamma$ let $\mathcal B_G$ interpolate the
centered directions. At every interpolation node
$s\in\mathbb P^1(\mathbb F_p)$ one has
\begin{align}
 (\mathcal B_G)_s&=(X_{|a\gamma-2r_\gamma|})_s,
                                                   \label{absoluteeval}\\
 S(G)^2&=\tfrac12\int(a\gamma-2r_\gamma)^2\,\dd m .
                                                   \label{absolutenorm}
\end{align}
\end{proposition}
\begin{proof}
Separate the two signs by putting
\[
 T=X_{(a\gamma-2r_\gamma)_+},\qquad
 T'=X_{(2r_\gamma-a\gamma)_+}.
\]
Apply \eqref{partialextreme} with $(R,G_{\rm test})$
equal to $(L,T)$ and $(L/p,T')$, respectively.
Both tests are bounded above by constant multiples
of the corresponding extremal systems. The resulting
families $V,V'$ have evaluations $T_s,T'_s$ and
squared norms $|T|^2/2,|T'|^2/2$. By
$L/p\le G\le L$ we obtain
\begin{align*}
 2\mathcal L_G(V)&=b(L,T)-a(L-G,T)
                           =(aG-2L,T)=|T|^2,\\
 2\mathcal L_G(V')&=b(L/p,T')-a(G-L/p,T')
                           =(2L-aG,T')=|T'|^2 .
\end{align*}
Evaluation gives $[V,V']\le(T_s,T'_s)_0=0$.

For $D=V\boxplus V'$, superadditivity and
\eqref{adjlip} imply
\[
 \tfrac12(|T|^2+|T'|^2)\le\mathcal L_G(D)
 \le[\mathcal B_G,D]\le S(G)\|D\|
                  \le\tfrac12(|T|^2+|T'|^2).
\]
Thus $D=\mathcal B_G$ and $[V,V']=0$. Evaluation
preserves the distance of this pair, hence also
its sum. This proves both identities.
\end{proof}\endgroup

\Needspace{4\baselineskip}\proofstep{Generating the bounded weight functions}
For distinct nodes $s,t$ and a signed bounded
weight function $z$ put
\[
       D_{st}(z)=(X_{z_+})_s\boxplus(X_{z_-})_t,
           \qquad z_-=\max(-z,0).
\]
For each such pair this is the linear realization
of signed weight functions in their common splitting.
Indeed positive weight functions on the two nodes are
opposite for equal arguments, and the weight function
addition and cancellation rules give
\[
 D_{st}(z)\boxplus D_{st}(w)=D_{st}(z+w),\qquad
 d(D_{st}(z),D_{st}(w))^2=\tfrac12\int(z-w)^2\,\dd m .
\]
A third node yields the positive part.

If $r,s,t$
are distinct then
\begin{equation}\label{positivenode}
 \tfrac12\big(D_{st}(z)\boxplus D_{sr}(z)\big)
                           =D_{st}(z_+).
\end{equation}
In fact $n=(X_{z_-})_t,n'=(X_{z_-})_r$ are opposite
and $x=(X_{z_+})_s$ splits along this pair, since its
two pairings vanish. In \eqref{splittranslations}
$T_nx,T_{n'}x$ are each at distance $\|n\|$ from $x$,
and their distance is $2\|n\|$ by applying $T_n$ to
both. Thus their midpoint is $x$.

\Needspace{4\baselineskip}\proofstep{The defect and the jet of a resolved pencil}
\additionalresult
\begin{lemma}[Equality under evaluation]\label{evaluationjetcontact}
If evaluation at $s$ preserves the pairing of $U,V$,
so that $[U,V]=(U_s,V_s)_0$, then for every test $z$
\begin{equation}\label{jetsumcontact}
 I_s(U\boxplus V;z)\ge I_s(U;z)+I_s(V;z).
\end{equation}
\end{lemma}
\begin{proof}
For normalized jets of length $t$ as in
\eqref{familytransport} one has
\[
       [U,V]\le (J_{s,t}U,J_{s,t}V)_0\le (U_s,V_s)_0 .
\]

The lower bound is contraction. For the upper bound
filter the intersection of the two jet spaces by
initial zeros. At each order the leading image lies
in the intersection of the two evaluations, by the
division calculation following \eqref{genmod}.
Integrate the resulting rank bound on every pair of
steps and use continuity. Under the stated equality
the jet map therefore takes the midpoint to the
midpoint, by contraction and uniqueness, and
preserves the sum by homogeneity.

For a test $z$ with $qz$ integral, $q=p^j$, choose
$n\ge1$ integral with $(qz)(-n)=\top$ and $(qz)(n+1)=\bot$.
Set $t=2n/q$. Then
\begin{equation}\label{finitejetpairing}
 I_s(U;z)=t\big(J_{s,t}U,1_{W_n(qz)}-\tfrac12\big)_0 .
\end{equation}
In fact the intersection term and subtraction
$n\rho$ give the step formula of Section~\ref{jets};
the full step gives the mean subtraction.
On a finer level the product of prescribed steps is
just interleaved copies of the same product, by
\eqref{integralpull}. This proves the identity also
for limits in the family with the test fixed.
Apply \eqref{super} and then \eqref{fourjet} for
the passage to arbitrary tests.
\end{proof}\endgroup

\begin{proposition}\label{signedpenciljet}
Let $Y=\mathcal B_G$ for $G=X_\gamma$ and put
\[
 r=r_\gamma,\quad h_+=(a\gamma-2r)_+,\quad
 h_-=(2r-a\gamma)_+,\quad h=h_++h_-,\qquad
 c=\begin{cases}
 r& a\gamma\ge2r,\\
 r/p& a\gamma<2r .
 \end{cases}
\]
For any two distinct nodes $s,t$ and bounded signed
weight function $z$ one has
\begin{align}
 D_Y&=\int hc\,\dd m,\label{pencildefect}\\
 I_s(Y;D_{st}(z))
   &=\tfrac12\int h(c-|z-c|)\,\dd m .\label{penciljetformula}
\end{align}
These formulas include all atoms. Where the two
branches meet, $h=0$. At $\gamma=u p^j$ the two
limiting choices for $c$ agree, since the jump from
$r$ to $pr$ is accompanied by the change of branch.
\end{proposition}
\begin{proof}
For a third node $v$ and nonnegative $k$ observe that
\begin{equation}\label{signedthird}
        ((X_k)_v,D_{st}(w))_0=-\tfrac12\int k|w|\,\dd m .
\end{equation}
Indeed $(X_k)_v$ splits along the two pairs with
weight functions $w_+,w_-$ and endpoints $s,v$ and $t,v$,
respectively. The pairs split along each other
by disjoint supports and \eqref{centerpair}.
Apply \eqref{splittranslations} and \eqref{centerpair}.

Use the two families $V,V'$ proving
\eqref{absoluteeval}. For the first,
\[
              D_V=(L,T)=\int r h_+\,\dd m .
\]
The test $D_{st}(z)$
splits along $L_s,L_t$ and adding $L_t$ gives
$D_{st}(z-r)$. The fixed-test identity following
\eqref{partialextreme}, applied with $R=L$, $G=T$,
gives
\[
 I_s(V;D_{st}(z))=\tfrac12(L,T)+(T_v,D_{st}(z-r))_0 .
\]
Thus \eqref{signedthird} gives
\[
 2I_s(V;D_{st}(z))=\int h_+(r-|z-r|)\,\dd m .
\]
For $V'$ replace $h_+,r$ by $h_-,r/p$. As
$[V,V']=(V_s,V'_s)_0=0$, Lemma~\ref{evaluationjetcontact}
gives the lower bound in \eqref{penciljetformula}.
Also $D_Y\le D_V+D_{V'}=\int hc\,\dd m$ by
Lemma~\ref{familyadd} with no tests.

For the converse take the test $D_{st}(z)$ at $s$
and $(X_c)_t$ at $t$. The two-point family is
constant with value $D_{st}(z-c)$. Apply
Lemma~\ref{crossfamily}, then evaluate at $v$ to get
\[
 I_s(Y;D_{st}(z))+I_t(Y;(X_c)_t)-D_Y
   \le [Y,\underline{D_{st}(z-c)}]
   \le -\tfrac12\int h|z-c|\,\dd m .
\]
The second jet is at least $\tfrac12\int hc\,\dd m$
by the lower bound with the two indices exchanged.
Thus all inequalities are equalities, proving both
formulas.
\end{proof}

\begin{lemma}\label{twoscales}
Suppose a closed cone of flags is stable under $\boxplus$
and contains for all nodes $s$ the three flags
\[
          X_s,\qquad (\mathcal B_X)_s,\qquad
                        (\mathcal B_{(5/4)X})_s .
\]
Then it contains $D_{st}(z)$ for all distinct $s,t$
and every bounded signed measurable weight function $z$.
This holds for any finite spectral measure, including
one with atoms.
\end{lemma}
\begin{proof}
The weight functions for which all $D_{st}$ belong to the
cone form a vector lattice closed under bounded
$L^2$ limits. Indeed negation exchanges the nodes
and \eqref{positivenode} takes the positive part.

By Proposition~\ref{resolvedpencilnorm} this lattice contains the
constant weight function $1$ and the functions $g_1,g_{5/4}$,
where
\[
        g_\ell(u)=|a\ell-2r_\ell(u)|,\qquad a=p+1.
\]
These are continuous on the circle
$[1,p]/(1\sim p)$, because at a jump of $r_\ell$
the two choices $\ell,p\ell$ give the same
absolute value.

More precisely, for $1<c<p$ the pair $(g_1,g_c)$
fails to separate points exactly when
\begin{equation}\label{twocollision}
                  \frac{2p}{p+1}<c<\frac{p+1}{2}.
\end{equation}
Indeed take $1\le u<v<p$. Equality at the first
scale requires $u+v=a$. At the second,
$r_c(w)=pw$ for $w<c$ and $r_c(w)=w$ for $w\ge c$.
The two values of $r_c$ are distinct. If $u,v$ lie
on the same branch the equality $r_c(u)+r_c(v)=ac$
would force $c=1$ or $p$. Hence $u<c\le v$ and
\[
        pu+v=ac,\qquad u=\frac{a(c-1)}{p-1},\quad v=a-u .
\]
The range $1<u<a/2$ is necessary since $v<p$.
It is equivalent to \eqref{twocollision}, and there
the displayed solution satisfies $u<c<v$. In particular
$5/4<4/3\le2p/(p+1)$ works for every prime.

To recover an open rectangle in these two coordinates
with center $(x_1,x_2)$ and positive half widths $b_i$,
take
\[
 \min\left(1,N\left(1-\max\left\{
 \frac{|g_1-x_1|}{b_1},\frac{|g_{5/4}-x_2|}{b_2}
                          \right\}\right)_+\right).
\]
As $N\to\infty$ this converges in $L^2(m)$ to the
indicator of the preimage, with value zero also on
its boundary in the rectangle coordinates. The continuous
injection of the compact circle is a homeomorphism onto
its image, so rational rectangles generate the Borel
sets. Indicators in the lattice are closed under
complements, finite unions and increasing limits.
Thus all measurable indicators occur up to null sets.
Approximation by simple functions proves the lemma.
\end{proof}

We give a finite formula which will also identify the
approximants on both sides of the first weak map.

\proofstep{Piecewise affine weight functions}
Put $c=5/4$, $d=a/4$, $r=p-1-d$, $b=a-2c$. In this
calculation $a=p+1$. In the coordinates
$(x,y)=(g_1,g_c)$ set
\[
 \begin{aligned}
 L_0&=a(p-c)-px-y,& L_1&=d+x-y,\\
 L_2&=x+y-d,& L_3&=d-x+y .
 \end{aligned}
\]
At $v_0=1$, $v_1=c$, $v_2=a/2$, $v_3=ac/2$,
$v_4=p\sim v_0$, direct substitution gives
\begin{equation}\label{scalarvertices}
 \begin{array}{c|cc|rrrr}
       &x&y&L_0&L_1&L_2&L_3\\ \hline
 v_0&p-1&r&0&2d&2r&0\\
 v_1&b&b+d&0&0&2b&2d\\
 v_2&0&d&ab&0&0&2d\\
 v_3&d&0&ar&2d&0&0
 \end{array}
\end{equation}
In fact $r,b>0$ already for $p=2$.

The functions
$x,y$ are affine on each edge $[v_i,v_{i+1}]$, since
$2p>ac$ and the two values of $y$ at the change of
representative agree. Number the lines cyclically. Then
\[
 H_i=\min\left\{
 \frac{L_{i+1}}{L_{i+1}(v_i)},
 \frac{L_{i+2}}{L_{i+2}(v_i)}\right\}
\]
is one at $v_i$ and zero on both edges missing $v_i$.
On an incident edge the smaller term is precisely
the affine coordinate of $v_i$, since one term vanishes
at the other endpoint and the second is nonnegative
there.

On edge $i$ write $u=(1-t)v_i+tv_{i+1}$.
For $0<\theta<1$ the function
\[
 \min\left\{\frac{H_i}{1-\theta},
             \frac{H_{i+1}}{\theta}\right\}
 =\min\left\{\frac{1-t}{1-\theta},\frac{t}{\theta}\right\}
\]
on that edge vanishes on every other edge. Its slope
in $t$ jumps by $-1/(\theta(1-\theta))$ at $\theta$.
Thus any continuous piecewise affine weight function with
finitely many pieces is a finite linear combination
of these functions and the $H_i$. First match the
four vertex values, then the slope jumps on each
edge.

The difference is affine with zero endpoint
values on every edge. By \eqref{positivenode} and
$\min(f,g)=f-(f-g)_+$ this is a finite expression
in the three families of Lemma~\ref{twoscales},
using node exchanges, positive scalars and $\boxplus$.
It gives the signed directions in any resolved system,
independently of its measure.

If all scales are available there is also a direct
formula for an arc. For $0<\alpha<\beta<p\alpha$ set
$\ell=(\alpha+\beta)/a$. Then
$\ell<\alpha<\beta<p\ell$ and
\[
     \frac12(\beta-\alpha-g_\ell)_+
       =\big(\min(r_\ell-\alpha,\beta-r_\ell)\big)_+ .
\]
Its positive set is the image of $(\alpha,\beta)$ on
the multiplicative circle, since $r_\ell$ takes the
representative in $[\ell,p\ell)$. Truncate $N$ times
this weight function at one and let $N$ increase. A singleton
at $\alpha$ is recovered by
$(1-Ng_{2\alpha/a})_+\to1_{\{\alpha\}}$ on the circle.

\subsection{Descent and equality of norms}
\sectionopening{In this subsection, we prove the norm equality \eqref{sourceequals} without assuming that the weak map commutes with interpolation.}

Suppose $i$ is an equivariant embedding preserving
linear operations and ranks, and the image of $X$
has a spectral resolution. The image cone is closed
by completeness and isometry. It contains the node
evaluations of every $\mathcal B_{\ell X}$ computed
in the larger model by compatibility of interpolation
with the embedding. Hence it contains the centered
directions of every spectral piece by the preceding
argument.

To recover the first pair of such a piece $Y$, vary
the second coordinate. In the plane $0,j$ the two
coordinate directions are
\[
             (f_0^Y\boxplus h_j^Y)/2,\qquad
             (h_0^Y\boxplus f_j^Y)/2 .
\]
Both belong to the image by equivariance. Sum the
first expressions successively for $1\le j\le n$
and multiply by $2/n$. The common coordinate splits
off. The remaining sum of $h_j^Y$ has norm
$\sqrt n\,|Y|$ since the coordinate pairs split
one another and are orthogonal. Thus the limit is
$f_0^Y$.

The second expressions similarly recover
$h_0^Y$. By equivariance every coordinate flag belongs
to the image. Pull back by the isometry. The system
identities, the isometry of weight functions and extremality
hold in the smaller model by preservation of the
operations and of interpolation.

\proofstep{Intervals for the logarithmic measure}
Here is a uniform version for use after \eqref{logmeasure}.
For a half-open interval $I\subset[1,p)$ of the form
$[\alpha,\beta)$ let $\gamma=1_I$ or $\gamma=u1_I$.
For $n\ge1$ take the values at $1+k/n$,
$0\le k<n(p-1)$, repeat the first value at $p$,
and interpolate affinely to obtain $\gamma_n$.
Use \eqref{scalarvertices} in each plane $0,j$ for
the two directions of $\gamma_n$. Sum each list over
$1\le j\le n$ in order and multiply by $2/n$,
obtaining $f_n,h_n$.

Then
\begin{equation}\label{scalarhatbound}
 \begin{aligned}
 \int_1^p|\gamma_n-\gamma|^2\,\frac{\dd u}u
                  &\le 3p^2/n,\\
 \max\big\{d(f_n,f_0^{X_\gamma}),d(h_n,h_0^{X_\gamma})\big\}
                  &\le \frac p{\sqrt n}
                        \big(\sqrt3+\sqrt{\log p}\big).
 \end{aligned}
\end{equation}
Indeed the possible exceptional mesh intervals are the
last and those containing $\alpha$ or $\beta$ when
counted open on the left and closed on the right.

On each the two values lie in $[0,p]$, and
$\dd u/u\le\dd u$. This proves the first bound. In
the coordinate average just computed the remainder
for $\gamma_n$ has norm $|X_{\gamma_n}|/\sqrt n\le
p\sqrt{(\log p)/n}$. Use the isometry for weight functions for the
remaining error. For fixed $p,n$ the list of possible
mesh data is finite even when both endpoints vary.

\Needspace{4\baselineskip}\proofstep{A bound uniform over further gradings}
Let $X$ now denote a system with the spectral
resolution above. Put $V_\psi=f_0^{X_\psi}\boxplus
f_1^{X_\psi}$, and use $\langle\ ,\ \rangle$
for integration of products of weight functions against $m$.
Choose a flag $z$ with
\[
 (z,f_1^{X_\psi})_0=(z,h_1^{X_\psi})_0=0
                          \quad\text{for all }\psi\ge0 .
\]
Use bounded measurable weight functions throughout.

For each
line $s$ take an ordered basis starting on $s$ and
denote by $z_s$ the corresponding translate of $z$.
Take $c$ with values in $\{0\}\cup u p^{\mathbb Z}$
at $u$. Set
\[
 K=\tfrac12\big(a^2\|z\|^2-N((z_s)_s)^2\big)
                         -p\langle c,c\rangle .
\]
We claim
\begin{equation}\label{uniformgrade}
 a\big((z,f_0^{X_\psi})_0-\langle\psi,c\rangle\big)
                       \le K\qquad(c\le\psi\le pc).
\end{equation}
Here $K$ is calculated before any further gradings.

Allow maps $d$ obtained by successively passing
to grades at images of flags $V_\delta$.
All opposite basis pairs in this plane and the
centered opposite pairs stay opposite. Indeed the
grading flag splits along all these pairs by the
compatible system rules. After passage the same
splittings persist, since both pairings with the
members of an opposite pair are preserved on its
split part. Write
\[
 H_d(\psi)=\sum_s(dz_s,dV_\psi)_0-a\langle\psi,c\rangle .
\]
The identity map gives the left side of
\eqref{uniformgrade}. In the basis chosen at $s$,
the pairings of $dz_s$ with the second vector and
its dual flag remain zero. Splitting along this
pair gives
\[
       (dz_s,dV_\psi)_0=2(dz_s,d(X_\psi)_s)_0 ,
\]
where $d(X_\psi)_s$ denotes the image of the
centered direction.

First let $\psi$ take either $c$ or $pc$ at each
point. Then $X_\psi$ is extremal. Indeed, put $\sigma=\|\psi\|_2/\sqrt2$. After any of these
gradings the $a$ directions are still pairwise opposite of norm
$\sigma$. Weak monotonicity bounds their interpolation norm below
by $(a-2)\sigma$, and deletion of two opposite inputs bounds it
above by the same quantity. Thus Proposition~\ref{alltosubset}
and the argument from \eqref{sharpW} to \eqref{vanishscale}
apply to the graded list itself. They require no equivariance of
the additional gradings.
In particular interpolation at $2d(X_\psi)_s/a$ vanishes.
The interpolation distance bound gives
\begin{align*}
 N((z_s)_s)^2
 &\le a\sum_s d_{\rm met}(dz_s,2d(X_\psi)_s/a)^2\\
 &=a^2\|z\|^2-2\sum_s(dz_s,dV_\psi)_0+2\langle\psi,\psi\rangle .
\end{align*}
Here $d_{\rm met}$ denotes flag distance. Since
$\psi^2-a\psi c=-pc^2$, this is $H_d(\psi)\le K$
for every $d$.

To pass to intermediate values use
\begin{equation}\label{gradeadd}
 H_d(\psi+\delta)\le H_{d'}(\psi)+H_d(\delta),
\end{equation}
where $d'$ appends the grading at $dV_\delta$.
Indeed the new pairing can only increase, and in
the new space the image of $V_\delta$ is a common
split summand whose pairing is unchanged. The
identity $V_{\psi+\delta}=V_\psi\boxplus V_\delta$
is preserved since the associated opposite pairs
split one another. This proves \eqref{gradeadd},
including the order of its terms.

For $c\le\psi\le pc$, approximate $\psi$ by the
average of $n$ endpoint weight functions. Where $c>0$
use $pc$ for the first
$\lfloor n(\psi-c)/((p-1)c)\rfloor$ terms and
$c$ thereafter. The error is at most $(p-1)c/n$.
By \eqref{gradeadd} the average satisfies the
bound uniformly over $d$. The dependence on the
weight function is Lipschitz in $L^2(m)$ uniformly in $d$
by Cauchy and $\|V_\delta\|^2=2\|\delta\|_2^2$.
This proves \eqref{uniformgrade}, with the stronger
conclusion $H_d(\psi)\le K$ for every $d$.

\proofstep{A linear majorant with a prescribed equality}
The same argument gives a quantitative version which
keeps track of the part of the spectrum where an error
can occur. Use $m$ for the finite spectral measure.
Write $r_+=\max(r,0)$ and $r_-=\max(-r,0)$.

\begin{lemma}\label{gradelinear}
Fix $d$ and a bounded nonnegative weight function $\delta$.
There is a real $r\in L^2(m)$ with
$\|r\|_2\le a(\sqrt2\,\|z\|+\|c\|_2)$ such that
\begin{align}
 H_d(\psi)&\le\langle r,\psi\rangle
         &&(\psi\ge0),\qquad H_d(\delta)=\langle r,\delta\rangle,
                                                \label{gradeanchor}\\
 \int\big((pc-v)r_++(v-c)r_-\big)\dd m
 &\le K-H_d(v) &&(c\le v\le pc).\label{gradeinterior}
\end{align}
In particular if $\psi\ge0$ is supported where both
$v-c$ and $pc-v$ are at least $\eta>0$, then
\begin{equation}\label{gradeinteriorerror}
      |H_d(\psi)|\le \eta^{-1}\|\psi\|_\infty(K-H_d(v)).
\end{equation}
\end{lemma}
\begin{proof}
Grade first at $dV_\delta$.

This leaves $H_d(\delta)$
unchanged. We explain why the equality persists at
later stages. The opposite of $V_\delta$ obtained
from the two dual coordinates and the pair for every
other $V_\psi$ split mutually by compatibility.
On grading at a member of one of these pairs,
the images of that pair remain opposite and every
image splits along them. Indeed the pairing with
the grading flag is preserved, and in the split
part the opposite to that flag is unique by inverse
translation.

For each earlier pair the new grading
preserves opposition by the split condition.
Pairings of any previously split test with its two
members can only increase and their sum cannot
exceed zero. Thus neither changes. Apply this to
each translated input $z_s$. This is also the
prescribed-opposite construction of Section~\ref{gradelimit}.

Choose a countable dense set of bounded nonnegative
weight functions in $L^2_+(m)$, using simple functions on
rational intervals. Successively grade at the current
images of their respective $V$'s. With $d_j$ denoting
the composites, $H_{d_j}(\psi)$ increases weakly for
each $\psi$. All these functions vanish at zero and
have Lipschitz constant at most
$a(\sqrt2\,\|z\|+\|c\|_2)$ by the pairing inequality.
Their pointwise limit is additive on the chosen set
in the following sense. Once two of its members
$\psi,\phi$ have been used, each $d_j z_s$ splits
along both pairs.

The identity for $V_{\psi+\phi}$
is preserved, and additivity on the common split part
gives
\[
     H_{d_j}(\psi+\phi)=H_{d_j}(\psi)+H_{d_j}(\phi).
\]
By continuity and positive homogeneity the limit
extends by differences to a bounded linear functional
on $L^2(m)$ with the same norm bound. Represent it
by $r$. The initial grading proves \eqref{gradeanchor}.
Only real numbers are passed to the limit here.

The endpoint bound passes to this functional. In
particular use $\psi=pc$ on $\{r>0\}$ and $\psi=c$
elsewhere. Subtract $\langle r,v\rangle\ge H_d(v)$
to obtain \eqref{gradeinterior}. For \eqref{gradeinteriorerror}
choose the initial $\delta$ equal to the test $\psi$
itself. On its support the integrand in
\eqref{gradeinterior} is at least $\eta |r|$.
\end{proof}

\Needspace{4\baselineskip}\proofstep{Equality of source and target norms}
Let $D$ be an equivariant weak map taking a source
system $X^0$ to $X$ and a compatible source system
$Y$ to $X_\gamma$. Suppose the first pairs remain
opposite. Construct the pencil data for $Y$ in the
source with splitting also along coordinate $2$
of $X^0$. Use the single graded evaluation before the
finite corrections, as in the calculation preceding
\eqref{penciltest}, with $X$ there replaced by $Y$.
Write $U_Y$ for the squared pencil norm for $Y$ and
$N_*$ for the corresponding norm of the translated list.
Before taking limits it gives
\[
 h(U_Y-pn)-2a\eta\sqrt{U_Y}
       -p(2\eta\sqrt n+\eta^2)
 \le \bigl(N_*+(2p+1)\eta\bigr)^2,\qquad n=|Y|^2 .
\]
The tests of the plane sum for $Y$ and the two
tests at coordinate $2$ for $X^0$ split along
the rounding pair of $Y$. Thus the trace and
these splittings pass to the limit. For $Y$
the defect at coordinate $0$ is at most
$2\eta\sqrt{U_Y}$, and splitting along the plane
sum gives the splitting at coordinate $1$ in the
limit. This argument applies before minimization of the source.

Use an ultrapower on both sides to make the errors
zero, transporting the spectral resolution by the
diagonal embedding. Write
\[
 y=J(e_0),\quad n=|Y|^2,\quad
 g=(y,f_0^Y)_0-\lambda n,\qquad
 z=D(y\boxplus(p/a)h_0^Y).
\]

The law of each unshifted $J(s)$ is the fixed law of the
uncentered pencil. To pass the translated flags to the limit,
clip both summands at height $B$. Their sum has weights in
$[-2B,2B]$ and the distance to the original sum is bounded
by the sum of the two clipping errors, uniformly in the
rounding of $f_0^Y$. Thus \eqref{uitail} applies to all
$a$ translated flags and to their images. In the limit
$y$ splits along $f_0^Y,h_0^Y$. Since this pair stays opposite,
both pairings are preserved by \eqref{weakgain}. In particular
\[
 D\big(y\boxplus(p/a)h_0^Y\big)
       =Dy\boxplus(p/a)D h_0^Y .
\]
The same identity holds for the translates by the tail action.
Use the tail numbering in \eqref{uniformgrade},
so its first two coordinates here are $1,2$.
We justify the zero pairings needed for $z$.

In the tail, $Dy$ splits along the basis pair of
$X$ at coordinate $2$ and has zero pairings with
it. Indeed the splitting follows from preservation
of opposition. For the vanishing, $y$ is invariant
under permutations fixing its defining tail vector.

The pairings with all distant coordinate flags of
$X^0$ agree and are zero by orthogonality and
Cauchy. More generally the two pairings vanish
with any tail basis pair whose covector annihilates
the defining vector, by a basis change fixing that
vector. This property passes to all spectral
weight functions in the following way.

Take any plane in the tail on two coordinates
distinct from $1$. For its centered directions
$X_s$, superadditivity gives $(Dy,X_s)_0\ge0$.
The same holds for their interpolated evaluations
at every scale. Indeed the variational inequality
with the constant test $Dy$ gives a lower bound
by the sum of the input pairings. The closed cone
$\{w:(Dy,w)_0\ge0\}$ is stable under $\boxplus$.
The generation argument after \eqref{positivenode}
therefore applies to this plane.

Varying its second
coordinate and taking the averages used for descent
gives nonnegative pairings with both members of
the spectral pair at coordinate $2$. They sum to
at most zero, hence both vanish. Adding the shift
from $h_0^Y$ leaves them unchanged, since the
shift and both tests split along the opposite
pair of $Y$ at coordinate $0$ after transport.
The same shift leaves the pairing at coordinate
$1$ unchanged.

Put $c=r_\gamma$ and
$F=\tfrac12\|a\gamma-2c\|_2^2$. Since
$c\le p\gamma\le pc$, \eqref{uniformgrade} gives
\[
 pa\big(\lambda n-g-\langle\gamma,c\rangle\big)
 \le pa\big((z,f_1^{X_\gamma})_0-\langle\gamma,c\rangle\big)
 \le K .
\]
The first inequality uses \eqref{planetrace} and
contraction. On the other hand \eqref{planebound}
and monotonicity give
\[
 N((z_s)_s)^2\ge h(U_Y-pn),\quad
 a^2\|z\|^2=a^2 U_Y+p^2n-2pa(\lambda n+g),
 \qquad U_Y=S(Y)^2+a^2n/2 .
\]
All the translates are the prescribed shifted
pencil flags by equivariance. Substituting gives
\[
 K\le p\big(\lambda^2 n+S(Y)^2/2-ag-\|c\|_2^2\big).
\]

Indeed $a^2-h=p$, $2\lambda=a$ and $p+h=a^2$ give
\[
  2K\le p U_Y-2pag-2p\|c\|_2^2 .
\]
Combining with the lower bound and using $n=\|\gamma\|_2^2$,
we obtain
\[
 S(Y)^2\ge \frac{a^2}2 n-2a\langle\gamma,c\rangle
                  +2\|c\|_2^2
             =\frac12\|a\gamma-2c\|_2^2 .
\]
Comparison cancels $g$ and yields
\begin{equation}\label{sourceequals}
 F\le S(Y)^2\le S(X_\gamma)^2=F .
\end{equation}
The second inequality is weak monotonicity and
the equality is \eqref{absolutenorm}. This argument
does not require the weak map to commute with interpolation.

\begin{corollary}\label{gradecontactset}
In the equality calculation \eqref{sourceequals} set
$E=\{\gamma=0\}\cup\{r_\gamma=\gamma\}$. Then
\[
       H_d(\psi)=H_d(\psi1_E)
                \qquad(\psi\ge0\text{ bounded})
\]
for every further grading $d$. If $E$ is null, $K=0$.
If $\gamma=\ell>0$ is constant and $u_*$ is its
representative in $[1,p)$ modulo powers of $p$, then
\[
       H_d(\psi)=\frac{K}{p\ell}\,\psi(u_*)
\]
when $m\{u_*\}>0$, and $H_d=0$ otherwise.
\end{corollary}
\begin{proof}
Put $v=p\gamma$.

The two bounds with the common
term $g$ in \eqref{sourceequals} coincide. Hence
$H_{\rm id}(v)=K$ and $H_d(v)=K$ by monotonicity.
On the complement of $E$ one has
$c<v<pc$, since $c=r_\gamma<p\gamma$ at positive
$\gamma$. Equation~\eqref{gradeinterior} forces every
representing $r$ of Lemma~\ref{gradelinear} to vanish
there. Take the initial weight function $\delta$ first equal
to $\psi$ and then to $\psi1_E$. Each functional
takes equal values on these two tests and majorizes
$H_d$, giving both inequalities. For constant $\gamma$
the set $E$ is the singleton $\{u_*\}$. Evaluate on
$v$ and use homogeneity.
\end{proof}

\par{We give also the direct variation argument for the
regular case of Corollary~\ref{gradecontactset}.
Take $Y=\ell X^0$ with $\ell>0$ and
$m\{u:r_\ell(u)=\ell\}=0$. Call such scales regular.
The exceptional scales lie among the integral
$p$-power multiples of atoms, a countable set.
Write $c=r_\ell$ and $P_i=f_i^{X_c}$.
By regularity $c<p\ell<pc$ almost everywhere.
All inequalities leading to \eqref{sourceequals}
are equalities, so $H_{\rm id}(p\ell)=K$.}

For a bounded signed $v$ clip $p\ell+\epsilon v$
to $[c,pc]$. The $L^2$ distance to the unclipped
function is $o(\epsilon)$ by dominated convergence
as $\epsilon\downarrow0$. Thus uniformly over $d$,
\[
          H_d(p\ell+\epsilon v)\le K+o(\epsilon).
\]
For $v=\pm p\ell$ homogeneity gives $K=0$.
Now use \eqref{gradeadd} with terms
$p\ell-\epsilon c$ and $\epsilon c$ to obtain
\[
 0=H_{\rm id}(p\ell)
   \le o(\epsilon)+\epsilon H_{\rm id}(c).
\]
Hence $H_{\rm id}(c)\ge0$ and in particular
$(Dy,P_1)_0\ge\|P_1\|^2$. The shift in $z$
has zero pairing here by compatibility. Also
\begin{equation}\label{regularg}
            \|P_1\|^2=\lambda^2 n+S(Y)^2/2-ag .
\end{equation}

Take the center $B$ in the source. For every
$i\ge1$ and weight function $\delta$, $DB$ splits along
the $i$th pair of $X_\delta$ with zero pairings.
For the unit weight function this follows from tail symmetry
and splitting, as for $Dy$ above. For all weight functions
apply the same generation argument, now on any
plane of the tail. In particular
$(DB,P_1)_0=0$. Define $T,\Sigma$ for $Y$ as above.
From \eqref{planechain}, $\|T\|^2\ge S(Y)^2/2$,
using only the unprimed pencil bound. Then
\begin{align*}
 \|DB\boxplus P_1\|^2
 &=\|B\|^2+\|P_1\|^2
   =U_Y+\|T\|^2-S(Y)^2/2\ge U_Y,\\
 (Dy,DB\boxplus P_1)_0
 &\ge (y,B)_0+\|P_1\|^2=\|DB\boxplus P_1\|^2 .
\end{align*}
Since $\|Dy\|^2=U_Y$, equality follows throughout.
In particular
\begin{equation}\label{splitmean}
 Dy=DB\boxplus P_1,\qquad (Dy,DB)_0=(y,B)_0,\qquad
                      \|T\|^2=S(Y)^2/2 .
\end{equation}

For signed $v$ write
$\mathcal F_i(v)=f_i^{X_{v_+}}\boxplus h_i^{X_{v_-}}$.
By compatible cancellation this is the signed
linear realization at coordinate $i$. Put
$w=\lambda\ell-c$. Translate \eqref{splitmean}
by $\lambda(h_0^Y\boxplus h_1^Y)$ in the transported
grading. The result is
\begin{equation}\label{signdecomp}
            D\Sigma=DT\boxplus\mathcal F_1(-w).
\end{equation}
Here $DT$ splits along the spectral pairs in the
tail with zero pairings, since $DB$ and the
transported $h_0^Y$ do. We shall choose the
evaluation so that $DT=\mathcal F_0(w)$.

\subsection{Lifting an adjustment and averaging the offset}
\sectionopening{In this subsection, we average the offsets in \eqref{targetalign} to lift an adjustment and descend the spectral resolution in Proposition~\ref{weakresolution}.}

For this purpose the comparison of the two
evaluations must work after $D$. Use the same
offset calculation as for \eqref{twistalign},
now testing against $v=\mathcal F_0(w)$.
This flag splits along the image of the plane
grading for $Y$. We claim that the direct and
dual choices can be made with
\begin{equation}\label{targetalign}
                (D(\tau\Sigma'),v)_0\le(D\Sigma,v)_0
\end{equation}
in the limit. Here we use the original pencil
evaluations, without the subsequent finite
corrections.

Indeed at fixed $J,\rho,j$ take all $J$ offsets
$i/J$ in the dual construction. Replace their
twists by the corresponding twists on $qA$ with
block offsets $\{(i-m)/J\}$ as in the proof of
\eqref{twistalign}. The \emph{average} discarded
rank is bounded by the same expression there,
since at most one $i$ fails per component outside
the tails.

Use a common level $q=p^j$ for both uncorrected evaluations.
By the centering and duality calculation before \eqref{twistalign}
both are modified evaluations of the same centered family, with
twists from $qA$ and $-qB_1$, respectively. No further grading
of the dual evaluation is made. If $\delta_i$ denotes the rank
discarded in the comparison at offset $i/J$, clipping the outputs
at $\pm L$ gives
\[
 \frac1J\sum_i d(R_i,\tau\Sigma'_i)
 \le 2e_L+\sqrt8\,L\left(\frac1J\sum_i\delta_i\right)^{1/2},
\]
where $R_i$ is the direct evaluation with the shifted offsets on
the blocks and $e_L$ is the clipping error for the common
distribution. Indeed on the clipped interval the rank distance
at each threshold is at most $2\delta_i$, and
$|x-y|^2\le2L|x-y|$. Choose $L$ first, then $J,\rho$, and
finally $j$ large enough for the rounding error.
The same estimate holds after $D$.
Indeed the two centering identities preceding \eqref{twistalign}
hold separately at every level. Under annihilation and interchange
of coordinates the parameter changes from $t$ to $-t$.
Substitution therefore multiplies the coefficient of order $h$
by $(-1)^h$, preserving the local conditions and the graded
images. The strict refinement in \eqref{twistalign} is unnecessary
here. To pass the clipped distance estimate to the completion,
approximate the common family at higher levels, multiplying both
integral twists by the same power of $p$. Agreement up to an
integral translation on the retained part of each block persists.
Apply the estimate before taking the limit and use continuity
of modified evaluation and of clipping.

For each fixed grade $m$ the new offsets permute
the original grid. The sum over $i$ of the pairings
with $v$ therefore equals the sum for the direct
evaluations with constant offsets $i/J$.

For the last assertion let $E_m$ be the blocks of
the clipped grading by $\lfloor Jq(A+B_1)\rfloor$.
The two plane flags with weights $\pm(A+B_1)$ remain
opposite under $D$ by the basis identities. At a
continuity cut their complementary terms therefore
map to complementary terms. A half-open interval
block is the intersection of two such terms with
opposite orientations.

Its image is contained in
the corresponding target block and has the full
rank there by the common marginal law. At atoms
approximate each cut from below through continuity
levels, taking the opposite term by the complementary
limit.

This includes the end blocks of the clipping.
The target flag $v$ splits on these blocks by
spectral compatibility. For every split source step
$S=\bigoplus_m S_m$ one has
\[
 D S=\bigoplus_m D S_m,\qquad D S_m\subset D E_m ,
\]
since the right side lies in the left and their ranks
agree. The graded evaluations split in the source
because all their defining equations respect these
projections. Write $Y_{m,i}$ for the direct evaluation
on block $m$ with offset $i/J$ and $v_m$ for the
corresponding target test. With unnormalized block
pairings the asserted equality is precisely
\[
 \sum_m\sum_{i=0}^{J-1}
   (D Y_{m,(i-m)\bmod J},v_m)_0
 =\sum_m\sum_{i=0}^{J-1}(D Y_{m,i},v_m)_0 .
\]

The argument changes only the offset on each block.
It does not commute $D$ past a graded evaluation.
Select an index with discrepancy no greater than
the average, then pass to an ultrapower to obtain
\eqref{targetalign}.

Apply \eqref{signdecomp} also to the dual system,
interchanging $f,h$ and then swapping the first
two coordinates. Its second term is now $v$,
and its first term is orthogonal to $v$.
Consequently
\[
 \|v\|^2\le(D(\tau\Sigma'),v)_0
         \le(D\Sigma,v)_0=(DT,v)_0.
\]
By \eqref{absolutenorm}, \eqref{sourceequals}
and \eqref{splitmean}, $\|v\|^2=\|DT\|^2$.
This gives $DT=v$.

\Needspace{4\baselineskip}\proofstep{Keeping the previously lifted weight functions}
Suppose $G$ is a source system compatible with
$X^0$, $G\le C_0X^0$, and $DG=X_\delta$.
We show that the uncorrected limiting pencil
evaluation $y$ for $Y=\ell X^0$ splits along
the first three pairs of $G$. This replaces the
finite corrections, which need not preserve the
specified target pairing. Only coordinate $0$
is in question by \eqref{penciltest} and the
defect inequality for coordinate $1$.

We first prove the jet bound needed here. For
an integral twist $C,C^-$ at the node and a test
$Z$ split along it, with $\mathcal J_C$ denoting
modified evaluation at the same level,
\begin{equation}\label{twistjet}
 I_0(\xi;Z)-I_0(\xi;C)
              \le(\mathcal J_C\xi,Z\boxplus C^-)_0 .
\end{equation}
For an integral test take one saturated family step
$D$ of rank $d$. Write $L(Z,k)$ for the jet conditions
$b_i\in Z(k-i)$ and likewise for $C$.

Choose an
integer $H$ larger than the sum of both weight
bounds and $T$ larger than $H$ plus both bounds.
Use the full jet image $J_0(2T;D)$, obtained
by taking the join over all coefficient lengths. Put
\[
 A_k=J_0(2T;D)\cap L(Z,T)\cap L(C,k),
                           \qquad T-H\le k\le T+H.
\]
At the lower endpoint the last condition is
redundant, and at the upper endpoint the middle
one is redundant. By the jet rank calculation of
Lemma~\ref{jetlimit},
\[
 [A_{T-H}]-[A_{T+H}]=Hd+I_0(D;Z)-I_0(D;C).
\]

For $k<T+H$ take the simultaneous projections of
$b_i$ to the grades $C=k-i$ and sum them in the
coefficient space. The kernel on $A_k$ is $A_{k+1}$.
The image is contained in the space $Y$ of
\eqref{residualeval} before the two gradings, with
$x=C$ in weight notation. Indeed remove the initial
zeros and truncate the free tail. The image also
lies in $(Z\boxplus C^-)(T-k)$, since on the
grade $C=k-i$ one requires $Z\ge T-i$.

Here $\mathcal R_C D$ denotes the full space $Y$ of
\eqref{residualeval}, independent of $k$. More explicitly,
choose an integral bound $R$ for $|C|$ with $T>H+R$.
The condition $L(C,k)$ imposes $k-R$ initial zeros.
After division by the corresponding power of the local
parameter the next $2R+1$ coefficients satisfy the
conditions defining $Y$. Conversely every such jet extends
to length $2T-k+R$ by surjective truncation and can then
be shifted back by $k-R$. Thus the simultaneous projection
of $J_0(2T;D)\cap L(C,k)$ is $Y$. Imposing $L(Z,T)$
may reduce this image. Put $U=Z\boxplus C^-$. By the single string
case of \eqref{residualeval},
$g_{-C}\mathcal R_C D=\mathcal J_C D$. In particular
$[\mathcal R_C D]=d$. Since $U$ splits along $C,C^-$,
\begin{equation}\label{twistlayers}
 [A_k]-[A_{k+1}]
 \le [\mathcal R_C D\cap U(T-k)]
 \le [\mathcal J_C D\cap U(T-k)] .
\end{equation}
Sum in $k$ and subtract $Hd$. The two images
preserve inclusion and rank, so they give flags
on applying them to the successive steps of $\xi$.
Integrate using $\mu(U)=\mu(Z)-\mu(C)$. This gives
the sharper comparison
\begin{equation}\label{rawtwist}
 I_0(\xi;Z)-I_0(\xi;C)
 \le(\mathcal R_C\xi,U)_0
 \le(\mathcal J_C\xi,U)_0 .
\end{equation}

For bounded real $Z$ at this level put
$Z_\theta=\lfloor Z+\theta\rfloor$, $0\le\theta<1$.
We have $Z_\theta\boxplus C^-=\lfloor U+\theta\rfloor$
on the blocks, and
\[
 I_0(\xi;Z)=\int_0^1 I_0(\xi;Z_\theta)\,\dd\theta .
\]
Indeed on a jet of length $2Tq$ after pullback by
$q=p^j$ take the integral test $\lfloor qZ\rfloor$.
On the string of exponents $qi+r$, $0\le r<q$,
the condition is
\[
         \lfloor qZ\rfloor\ge q(T-i)-r
              \quad\Longleftrightarrow\quad
                   Z_{r/q}\ge T-i .
\]
Divide the sum of the ranks by $q$ and pass to
the limit. Rounding converges in quadratic distance
on the left.

On the right the rounding averages
converge by the two-flag formula and dominated
convergence, since the rounded weight of each
scalar has only one jump in the offset. The
subtractions for a full family step agree by the
same computation. Averaging either pairing uses
$\int_0^1\lfloor u+\theta\rfloor\,\dd\theta=u$ in
the common two-flag law. This proves \eqref{rawtwist}
at the fixed level.

There is equality in the first inequality of
\eqref{rawtwist} if the weights of $U$ lie in any
interval of length one. First take the two integer
weights $b,b+1$. When $T-k>b+1$ the intersection
is zero. Otherwise write $B_k=J_0(2T;D)\cap L(C,k)$ and
let $\pi_k$ be the simultaneous projection on $B_k$ used in
\eqref{twistlayers}. On grade $C=c$ at exponent $i$ one has
$c+i\ge k$. If $c+i>k$, then
$Z+i\ge c+b+i\ge k+1+b\ge T$ on that grade.
If $c+i=k$, the remaining condition is precisely
$U\ge T-k$. Since $U$ splits along the grades of $C$, this gives
\[
 A_k=B_k\cap\pi_k^{-1}(U(T-k)),\qquad
 \pi_k A_k=(\pi_k B_k)\cap U(T-k)
           =\mathcal R_C D\cap U(T-k).
\]
The second identity is the image formula for the inverse image
of a subobject. This proves equality in the first comparison
of \eqref{twistlayers}.
The real case follows by the rounding average,
as every rounded interval has at most two consecutive
integer values. Equality in the second comparison
of \eqref{rawtwist} is equivalent by \eqref{weakgain}
to preservation of every intersection of a step
of $\mathcal R_C\xi$ with a step of $U$ under
$g_{-C}$.

For example take the saturated line generated by
$v+tw$ on a basis $v,w$ at the origin, and give
this line weight one and the quotient weight zero.
Use ordinary dimensions. With $C=(1,0)$ in that
basis the simultaneous image is the line of $v+w$,
and the modified image is the line of $v$. For
$U=(1,0)$ the three terms of \eqref{rawtwist}
are $0,0,1$. With $C=0$ and $U=(2,0)$ they are
$1,2,2$, since the coefficient of $w$ at order
one limits the jet increment.

Finally \eqref{twistjet} follows at any normalized
level by division by its scale. For a limiting
family pull the fixed twist along to the levels
of its approximants. Modified evaluation is
compatible with these pullbacks. Pass to the limit
and remove clipping by \eqref{fourjet}. The unit
interval assertion above concerns the unnormalized
weights at a fixed level.

Write $U(G)=N(F_G)^2$. For any compatible source
test system $Z$ the limiting pencil data satisfy
\begin{equation}\label{varypencil}
 U(Z)\le U(Y)+2a(y,f_0^Z\boxplus h_0^Y)_0
                    +a^2|Z-Y|^2.
\end{equation}
Indeed in Proposition~\ref{intervar} all $a$ jet
increments agree by change of basis. At $0$ apply
\eqref{twistjet} for the rounded pair of $Y$.
Replacing that pair by the actual one contributes at
most $2\eta\sqrt{U(Y)}$ per increment by
\eqref{fourjet} and contraction of translation.
The sum of the $a$ input distances is $a|Z-Y|$,
so its square is the last term. Take the limit.

\begin{proposition}[Splitting also at an atom]\label{atomsplit}
Let $\ell>0$, $Y=\ell X^0$, and take any uncorrected
limiting pencil evaluation $y$ obtained as above with
twists converging to the coordinate pair of $Y$.
Let $u_*$ be the representative of $\ell$ modulo
$p^{\mathbb Z}$ in $[1,p)$. For every previous lift
$G$ with weight function $\delta$ one has
\begin{equation}\label{atompair}
 \begin{aligned}
 (y,f_0^G)_0=-(y,h_0^G)_0
 &=\int(a\ell-r_\ell)\delta\,\dd m
             -\theta b\ell\int_{\{u_*\}}\delta\,\dd m ,
 \qquad 0\le\theta\le1 .
 \end{aligned}
\end{equation}
The same $\theta$ works for all such $G$ at this
evaluation.

In particular $y$ splits along all the
required previous pairs. Regularity is still used
in the construction of \eqref{splitmean}.
\end{proposition}
\begin{proof}
Use \eqref{sourceequals} on compatible perturbations
with positive weight function $s=s(u)$. Together with
\eqref{uncenteredline} this gives the integral of
\[
       H_u(s)=\tfrac12(as-2r_s(u))^2+\tfrac12a^2s^2
\]
for the squared uncentered norm. The two values
$r_s=s,ps$ give the same square at a change of
exponent. Between changes $H'_u(s)=2a(as-r_s(u))$.
At $s=\ell$ the left derivative has this value,
and the right derivative subtracts
$2ab\ell\,1_{\{u_*\}}(u)$. These derivatives are
uniformly bounded on every compact positive interval.

Since $y$ splits along the coordinate pair of $Y$,
put $L=(y,f_0^{X^0})_0=-(y,h_0^{X^0})_0$. Apply
\eqref{varypencil} to $Z=(\ell\pm t)X^0$.
Divide by $2at$ and let $t\downarrow0$ to get
\[
  \int(a\ell-r_\ell)\,\dd m-b\ell m\{u_*\}
        \le L\le\int(a\ell-r_\ell)\,\dd m.
\]
Write $L$ in the form \eqref{atompair} with $\delta=1$,
choosing $\theta=0$ if the point has zero mass.

Take $c=\delta(u_*)$ if the point has positive mass
and $c=0$ otherwise. The formal difference
$V=G-cX^0$ gives two actual positive systems
\[
 Y+tV=(\ell-tc)X^0+tG,\qquad
 Y-tV=(\ell+tc)X^0-tG
\]
for sufficiently small $t>0$. Indeed take
$t(C_0+c+\|\delta\|_\infty)<\ell$. Then
\[
 Y-tV=(\ell+tc-tC_0)X^0+t(C_0X^0-G),
 \qquad \ell\pm t(\delta-c)>0\quad\text{a.e.}
\]
The difference $C_0X^0-G$ exists in the compatible cone.
The basis pairs of $X^0,G$ remain opposite.
By \eqref{weakgain} the two pairings of a split flag
with an opposite pair can only increase. Their sum
was zero and is still at most zero by \eqref{super},
so both are unchanged. Thus the weak map preserves
the sums in \eqref{splittranslations}. For the minus
sign use the coordinate cancellation formula
\[
 f_i^{Y-tV}=(\ell+tc) f_i^{X^0}\boxplus t h_i^G
\]
and its dual. Consequently the transported weight
functions are $\ell\pm t(\delta-c)$, and
\eqref{sourceequals} applies to both systems. The integrated
derivative in direction $V$ now exists on both sides,
since $\delta=c$ almost everywhere on the
exceptional singleton. Dominated convergence gives
its value divided by $2a$ as
\[
        I=\int(a\ell-r_\ell)(\delta-c)\,\dd m .
\]

In \eqref{varypencil} the two increments after division
by $t$ are $f_0^G\boxplus c h_0^{X^0}$ and
$h_0^G\boxplus c f_0^{X^0}$. Pairing with $y$ adds
the common shifts exactly because all three flags
split along the original pair. Hence
\[
 I\le(y,f_0^G)_0-cL\le-(y,h_0^G)_0-cL\le I,
\]
where the middle inequality is opposition. This
proves \eqref{atompair}. The remaining two coordinates
follow from \eqref{penciltest} and the defect inequality
for the plane sum. At a regular scale we thus obtain
the required splitting.
\end{proof}

\proofstep{Uniformity in the earlier lifts}
Suppose $\dd m=\dd u/u$ on $[1,p)$. Keep the
interpolating family of $Y=\ell X^0$ fixed and let
$y_C$ denote its modified evaluation before any
further grading. Take the normalized coarsening pair
within distance $\eta$ of $f_0^Y,h_0^Y$, as in
\eqref{penciltest}, and put $M=\|y_C\|=\sqrt{U(Y)}$.
For every compatible previous lift
\[
 G\le C_0 X^0,\qquad DG=X_\delta,\qquad
 0\le\delta\le C_0,\qquad
 I_G=\int_1^p(a\ell-r_\ell)\delta\,\frac{\dd u}u ,
\]
and $0<tC_0<\ell$, we claim
\begin{equation}\label{uniformearlier}
 \begin{gathered}
 I_G-E_t\le(y_C,f_0^G)_0\le-(y_C,h_0^G)_0\le I_G+E_t,\\
 E_t=\tfrac12 bC_0^2 t+2\eta M/t .
 \end{gathered}
\end{equation}

Indeed let $Z_\pm=Y\pm tG$, using cancellation
for the second system, and write
$V_+=f_0^G$, $V_-=h_0^G$. Before passage to
the limit in \eqref{varypencil} the two bounds read
\[
 U(Z_\pm)\le U(Y)+2at(y_C,V_\pm)_0
                +a^2t^2|G|^2+4a\eta M .
\]
The last term includes both replacements of the
rounded flags. On the other hand the weight functions are
$\ell\pm t\delta$. For almost every $u$ and
$|v|<\ell$, let $J$ consist of the points $p^ju$,
$j\in\mathbb Z$, strictly between $\ell$ and $\ell+v$.

The change in slope at $\lambda\in J$ is $-2ab\lambda$
in the increasing direction. Hence
\begin{equation}\label{penciljumpcost}
 \begin{aligned}
 H_u(\ell+v)-H_u(\ell)
  &=2a(a\ell-r_\ell(u))v+a^2v^2\\
  &\quad-2ab\sum_{\lambda\in J}\lambda|\ell+v-\lambda|.
 \end{aligned}
\end{equation}
For $v=\pm t\delta(u)$ put $h=tC_0$. Under the
substitutions $\lambda=p^ju$ the intervals
$[p^j,p^{j+1})$ partition the positive axis and
$\lambda\,\dd u/u=\dd\lambda$.

For either sign the
integral of the sum is therefore at most
$\int_0^h(h-x)\,\dd x=h^2/2$, with $x=|\lambda-\ell|$.
By \eqref{sourceequals} and $\|\delta\|_2^2=|G|^2$,
\[
 U(Z_\pm)\ge U(Y)\pm2at I_G+a^2t^2|G|^2-abC_0^2t^2 .
\]
Cancelling the common quadratic term and using
opposition proves \eqref{uniformearlier}.

In fact $y_C$ splits along $V_G,V_G'$ by \eqref{penciltest}
applied to the two members. Since
$f_1^G=V_G\boxplus h_0^G$ and $h_1^G=V_G'\boxplus f_0^G$,
the contributions from $V_G,V_G'$ cancel in the sum
of the two pairings by \eqref{splittranslations}.
Thus $\Delta_{f_1^G}(y_C)=\Delta_{f_0^G}(y_C)$.

The defects at coordinates $0,1$ are thus at most
$2E_t$, and the one at $2$ vanishes by \eqref{penciltest}.
When $0<4\eta M<b\ell^2$ take
$t=2\sqrt{\eta M/b}/C_0$ to obtain
\[
 \sup_G\max_{0\le i\le2}\Delta_{f_i^G}(y_C)
                      \le 4 C_0\sqrt{b\eta M}.
\]
For $\eta M=0$ let $t$ decrease to zero. The case
$C_0=0$ is immediate. There is no dependence on
the number of previous lifts or on the rounding
offset. In particular these lifts can be chosen
after the offset, subject to the same compatibility
and bounds.

\proofstep{The remaining error at a jump}
The pairing with every target weight function can be calculated
even when the exceptional singleton has positive mass.
This gives an estimate for the part of \eqref{splitmean}
that is not determined by the previous lifts.

\begin{proposition}\label{atomiccenter}
In Proposition~\ref{atomsplit} put $A=\{u_*\}$,
$c=r_\ell$, $c_\theta=c+\theta b\ell\,1_A$ and
$P_\theta=f_1^{X_{c_\theta}}$, using the original numbering.
Then for every bounded measurable $\delta\ge0$,
\begin{align}
 (Dy,f_1^{X_\delta})_0&=\langle c_\theta,\delta\rangle ,
                                               \label{atomicpair}\\
 d(Dy,DB\boxplus P_\theta)^2+
      \|T\|^2-S(Y)^2/2
 &\le\theta(1-\theta)b^2\ell^2 m(A).           \label{atomicerror}
\end{align}
Both summands on the left of \eqref{atomicerror}
are nonnegative. At a positive mass atom both endpoint
choices $\theta=0,1$ can be realized in extensions by
taking limits from the respective sides. At either
endpoint \eqref{splitmean} holds with $P_\theta$.
\end{proposition}
\begin{proof}
Corollary~\ref{gradecontactset} already gives the
support assertion below.

To see it by variations,
take the functions $H_d$ and bound $K$ used in the
proof of \eqref{sourceequals}, with $\gamma=\ell$.
Equality throughout that proof and monotonicity of
pairings under all the further gradings give
\[
              K=H_{\rm id}(p\ell)=H_d(p\ell).
\]
Suppose first that $\delta$ vanishes on $A$. Both
$p\ell\pm t\delta$ are at $L^2$ distance $o(t)$ from
their clippings to $[c,pc]$, since on the complement
of $A$ the constant $p\ell$ is strictly interior.

The Lipschitz bound after \eqref{gradeadd} is uniform
over $d$. Superadditivity and then \eqref{gradeadd}
give, for $t>0$ sufficiently small,
\[
 \begin{aligned}
 K+tH_d(\delta)&\le H_d(p\ell+t\delta)\le K+o(t),\\
 K&\le H_{d'}(p\ell-t\delta)+tH_d(\delta)
                    \le K+o(t)+tH_d(\delta).
 \end{aligned}
\]
Thus $H_d(\delta)=0$ for all $d$. For any $\psi\ge0$
bounded, superadditivity and \eqref{gradeadd} now give
\[
 H_d(\psi)\le H_d(\psi+\delta)
       \le H_{d'}(\delta)+H_d(\psi)=H_d(\psi).
\]
Consequently $H_d(\psi)=\psi(u_*)K/(p\ell)$, with
zero understood if $m(A)=0$.

By \eqref{atompair} at
the unit weight function,
\[
 g=\lambda n-\ell\langle 1,c_\theta\rangle,\qquad
 K=pa(\lambda n-g-\ell\langle 1,c\rangle)
   =pa\theta b\ell^2m(A).
\]
For $d={\rm id}$ the shift by $(p/a)h_0^Y$ leaves
the pairing with $f_1^{X_\psi}$ unchanged, as in the
proof of \eqref{sourceequals}. This proves
\eqref{atomicpair}.

Write $E=\theta(1-\theta)b^2\ell^2m(A)$. Since $c=\ell$
on $A$ and $2+b=a$, expansion of \eqref{absolutenorm}
gives
\[
 \|P_\theta\|^2
  =\|c\|_2^2+a\theta b\ell^2 m(A)-E
  =\lambda^2n+S(Y)^2/2-ag-E .
\]
The tail splitting of $DB$ used before \eqref{splitmean}
requires no regularity. Thus $(DB,P_\theta)_0=0$.
Put $W=DB\boxplus P_\theta$. As in that calculation,
\[
 \|W\|^2=U_Y+\|T\|^2-S(Y)^2/2-E,\qquad
 (Dy,W)_0\ge(y,B)_0+\|P_\theta\|^2=\|W\|^2 .
\]
Using $\|Dy\|^2=U_Y$ gives \eqref{atomicerror}.
The unprimed inequality of \eqref{planechain} gives
$\|T\|^2\ge S(Y)^2/2$. If $E=0$, then $Dy=W$ and
the lower bounds on the two separate pairings are
equalities, proving the assertion about \eqref{splitmean}.

Finally let regular scales $s$ tend to $\ell$ strictly
from below or strictly from above. Respectively,
\[
       r_s\longrightarrow c\quad\text{or}\quad
       r_s\longrightarrow c+b\ell\,1_A
                         \quad\text{in }L^2(m).
\]
Indeed these are the pointwise limits and $r_s<ps$.
Take the ultraproduct of the corresponding uncorrected
constructions with the old models embedded diagonally.
Their twists tend to the required pair.
Indeed a finite coarsening of the pair for $sX^0$ is
also a coarsening for $\ell X^0$, by multiplying its cut
thresholds by $\ell/s$ and keeping the integer grades.
If its normalized distance from the former pair is at
most $\eta_s$ on either member, the corresponding distance
from the latter is at most $\eta_s+|s-\ell|\,|X^0|$.
We take $\eta_s\to0$. No continuity of the operation of
rounding at a prescribed cut is used here. With each
twist held fixed, replacing the interpolated inputs
at $s$ by those at $\ell$ contributes at most
$a|s-\ell||X^0|$ by contraction and the interpolation
distance bound.

Let $\xi_s,\xi_\ell$ be these two families and write
$r_H$ for the root mean square error of clipping. The joint
rank distribution gives
\[
 r_H(\xi_s)\le r_H(\xi_\ell)+d_*(\xi_s,\xi_\ell)
 \le r_H(\xi_\ell)+a|s-\ell|\,|X^0|.
\]
The same bound applies to the clipping errors of the
outputs, since evaluation and grading preserve the weight
law. Along the chosen sequence the finitely many initial
terms may be clipped separately. Finally
$x^2\mathbf1_{|x|>2H}\le4(|x|-H)_+^2$.

The distributions of the pencil
outputs have uniformly integrable squared tails by
the same bound on the families and preservation of
distributions. Their centers therefore pass to the
limit by Section~\ref{planelimits}. Passing to the limit
in the regular formula for the pairing with the unit
weight function in \eqref{atompair} gives exactly the stated
values of $\theta$ when $m(A)>0$.
\end{proof}

\Needspace{4\baselineskip}\proofstep{Lifting one adjustment through a weak map}
Each extension in this
construction means a pair of embeddings preserving
the full linear operations on the source and on
the target, with a weak map between the larger
models commuting with the old one. Ultrapowers
supply such extensions. A previous lift means a
system $G$ as in the preceding subsection. We
keep any finite list of mutually compatible
previous lifts including $X^0$.

\proofstep{An additional coordinate}
Let $S e_i=e_{i+1}$ and use $S$ on covectors by
shifting the support and setting the new coordinate
to zero. In each of the two models take the embedding
\[
 \iota A=[\rho_N A]_{\mathcal U},\qquad
 \rho_N=(0\ 1\ \cdots\ N),
\]
in an ultrapower for the same free ultrafilter.
This is an embedding for every finite linear operation
since each $\rho_N$ acts by an automorphism. Flag
distributions are constant, so the truncated step
calculations also give the embedding on flags.

The induced weak map commutes with these embeddings
by equivariance. Keep the original systems on all
coordinates in the ultrapowers by the diagonal maps.
For any finite basis change $a$ let $a^+$ fix the new
coordinate and act by $a$ on the tail in its new
numbering. Then
\[
 \rho_N a\rho_N^{-1}=a^+\quad(N\text{ sufficiently large}),
 \qquad \iota(aA)=a^+\iota A .
\]
Thus an earlier system embeds as the tail of its
diagonal copy, on vectors and on covectors.

The same applies to all earlier lifts and all target
weight functions, for each fixed argument. After the construction
restrict the action to the tail and relabel by $S$.
This makes the embedding equivariant for the original
group. Use a fresh such embedding for each repetition.

We record a further property before restricting the
action. Suppose $A$ splits along the basis pairs of
$X^0$ for all $(v,\phi)$ with $\alpha(v)=0$ and
$\phi(v)\ne0$, for a fixed finite covector $\alpha$.
Then $\iota A$ splits along the pairs of the diagonal
system for all $(w,\psi)$ with
$(S\alpha)(w)=0$ and $\psi(w)\ne0$. Indeed for large
$N$ use
\[
 v_N=\rho_N^{-1}w,\qquad \phi_N=\psi\circ\rho_N,
 \qquad \alpha(v_N)=0,\qquad \phi_N(v_N)=\psi(w).
\]
Apply $\rho_N$ to the splitting and pass to the limit.
This includes $w=e_0$, whose preimage varies with $N$.
The embedding is fixed independently of $A$ and of
all these tests.

\proofstep{The vector half of a lift}
Fix a regular $\ell>0$ and set
$Y=\ell X^0$, $c=r_\ell$, $w=\lambda\ell-c$.
Perform the shifted embedding before choosing either pencil.
Use the diagonal copies of the systems for the two pencil
constructions and retain the shifted images of all earlier tests.
After restriction to the tail the two copies of each system
agree in the new numbering.
First take the construction giving $DT=\mathcal F_0(w)$
on the dual side. In original coordinates this
produces a tail-invariant $u$ with
$Du=\mathcal F_0(-w)$. Then carry out the direct
construction in a further extension, retaining $u$.
Alternatively Theorem~\ref{jointoffset} below gives
both centers in a single extension, with $u=T'$.

This joint choice concerns only the centers within
one half of the lift.
By Proposition~\ref{atomsplit} both $u$ and $T$ split along the first two pairs of every
previous lift. For example, for the second pair
use the tail defining the center, and for the
first use the entire defining sequence. Put
\[
 B^-=u\boxplus\lambda h_0^Y,\qquad
 B=T\boxplus\lambda f_0^Y .
\]
The images are the signed flags at coordinate $0$
with opposite weight functions $-w-\lambda\ell,w+\lambda\ell$.
They are opposite. Since the weak map preserves
norm and contracts distance, $B,B^-$ are themselves
opposite.

We use the following grading. For an invariant
opposite pair $B,B^-$ with opposite images there
is, in an extension, an equivariant grading $g$
along this pair satisfying \eqref{graddist}, fixing
flags already split along the pair. Moreover
\begin{equation}\label{gradefixedimage}
 D(gx)=Dx\quad\text{if}\quad
 (Dx,DB)_0=(x,B)_0,\qquad
                 Dx\text{ splits along }DB,DB^- .
\end{equation}
We suppress the embeddings in this notation.
Use the tail group for equivariance.

By
\eqref{splitmean} and the formula for $DB$,
the hypotheses hold at $x=y$. Subtracting the
mean now gives
\[
 Q(v)=gJ(v)\boxplus B^-,\qquad
              DQ(e_0)=P_1 .
\]
For the second equality, $(gy,B^-)_0=-(y,B)_0$
and $(Dy,DB^-)_0=-(Dy,DB)_0$, so this sum
retains its distance between summands under $D$.
Cancel $DB$ in \eqref{splitmean}. Equivariance
gives the corresponding identity for all nonzero
tail vectors.

By \eqref{planechain} and
\eqref{splitmean}, these $Q$ have zero mean,
orthogonality, shear and the extremal uncentered
norm. They split along the transported earlier
coordinate pairs as in \eqref{qold}. Indeed $B,B^-$
split along those pairs, so the grading fixes them
by mutual splitting.

We detail the extra sign needed for the mixed
pairing. In the coordinates before adjoining a
new coordinate, let $A$ be a subspace splitting
along every pair
\[
 F_{X^0}(v),H_{X^0}(\phi)\qquad
              (e_1^*(v)=0,\ \phi(v)\ne0).
\]
Use the preceding calculation with $\alpha=e_1^*$.
After the embedding the hyperplane is $\ker e_2^*$,
including the additional coordinate. Write $z_A$ for the
one-step flag of $\iota A$. Splitting makes its two
pairings with each indicated pair opposite numbers.
Any two nonzero vectors in the hyperplane have a common
covector nonzero on both.

For independent vectors assign
one to each and extend linearly on their finite coordinate
box. For proportional vectors test on the first.
Thus the vector pairing is a constant $b$, and the
covector pairing is $-b$ on every covector nonzero
somewhere on the hyperplane. Taking $n$ coordinate
pairs in it, superadditivity and Cauchy give
\[
 n|b|\le\max\left\{
  \left(z_A,\mathop{\boxplus}_i f_i^{X^0}\right)_0,
  \left(z_A,\mathop{\boxplus}_i h_i^{X^0}\right)_0
              \right\}
       \le \|z_A\|\sqrt n\,|X^0|.
\]
The two sums have the stated norm by the orthogonal
basis identities. Letting $n$ increase gives $b=0$.

Apply \eqref{penciltest} with $z_A$ in every
coordinate plane $0,j$ with $j\ne0,2$. It gives
nonnegative pairing with the corresponding
evaluation. On the dual side the same assertion
holds since all nonzero coordinate covectors in
these planes are nonzero somewhere on the hyperplane.

The test is admissible on both sides by the zero
pairings at coordinate $0$. The omitted index $2$
does not affect either center. Indeed the set of flags
with nonnegative pairing against $z_A$ is closed and
convex by superadditivity, and each center belongs to
the closed convex hull of every tail by \eqref{asymvar}.

The coordinate shifts have zero pairing. Thus
\[
 (z_A,y)_0,\ (z_A,T)_0,\ (z_A,u)_0\ge0 .
\]
Thus the pairings with $B,B^-$ are nonnegative
and, by opposition, both zero. The grading fixes
$z_A$. Contraction and superadditivity yield
\begin{equation}\label{mixedpositive}
                 (z_A,Q(e_0))_0\ge0 .
\end{equation}
Here $e_0$ again denotes the first tail vector,
corresponding to the original coordinate $0$
under the shifted embedding.

Perform this entire vector construction first
for the dual system to obtain covector flags
$Q^*(\phi)$, then for the original system, with
the first construction retained by embedding.
Their images are the two parts of $X_c$.
Therefore $Q(e_0),Q^*(e_0^*)$ are opposite by
contraction. Also $(Q(e_0),Q^*(e_1^*))_0\le0$
by the target orthogonality. For the reverse
inequality take for $A$ each step of $Q^*(e_1^*)$
before starting the second construction.

This flag
is invariant under the stabilizer of $e_1^*$ and
splits along the coordinate $0$ pair of $X^0$
by compatibility with the earlier list. The
stabilizer transports this pair to all the pairs
required in \eqref{mixedpositive}. Indeed normalize
$\phi(v)=1$, choose the next vector in $\ker\phi$
with $e_1^*$ equal to one, and complete the basis
in the joint kernel inside a finite coordinate box.
More explicitly the second vector can be taken to be
$e_1-\phi(e_1)v$ after normalization. Complete by
the identity outside the box.

The second embedding
was made before the choices defining $Q$, simultaneously
for all steps of $Q^*(e_1^*)$. Hence \eqref{mixedpositive}
applies in the same model for every threshold. Integrate
first on a bounded interval and then let the endpoints
tend to infinity. The constant part pairs to zero by
centering of $Q(e_0)$ and clipping converges in quadratic
distance. This gives the reverse inequality.

\proofstep{A direct test on the retained flag}
Here is a second calculation of the mixed pairing.
It also determines the pairing before grading. In the
last extension, before relabelling the tail, write
$z=\iota Q^*(e_1^*)$. The shifted covector is $e_2^*$.
Use $y=J(e_0)$ in tail numbering, so its plane in
the old coordinates is $0,1$. We claim
\begin{equation}\label{wholecovector}
 (z,B)_0=(z,B^-)_0=(z,y)_0=(z,gy)_0
                          =(z,Q(e_0))_0=0 .
\end{equation}
The same calculation applies to any flag $z$ retained
from the shifted model before the two pencils are chosen,
provided it splits along the pairs of $X^0$ with vector
in $\ker e_2^*$ and is invariant under permutations of
the positive indices other than $2$. The first condition holds for the whole
flag by the basis completion above and the inverse
cycles. For the second use equivariance of $\iota$
on the tail.

The common covector argument gives zero against both
members of those pairs, now with $\|z\|$ in the
Cauchy bound. In every plane $0,j$, $j\ne0,2$, all
the input pairings in \eqref{penciltest} thus vanish
on both sides of the duality. The flag $z$ splits
along the rounding pair, since this pair coarsens
the one at coordinate $0$. Consequently $(z,y)_0\ge0$
and the same holds on the two sequences defining the
centers after omission of $j=2$. Passing to their
closed convex hulls and adding the shifts with zero
pairings gives
\[
 (z,B)_0,\ (z,B^-)_0\ge0 .
\]
Opposition makes both zero, so $gz=z$.

In particular
\[
 0\le (z,y)_0\le (z,gy)_0
        \le (z,gy\boxplus B^-)_0=(z,Q(e_0))_0 .
\]
For the upper bound take the subsequence starting
at old index $1$ and continuing at $3,4,\ldots$.
Let $L_n$ be the successive sum of the first $n$
graded differences on this subsequence, starting at
zero. Permutation invariance, superadditivity and
\eqref{meanbound} give
\[
 n(z,Q(e_0))_0\le(z,L_n)_0
     \le\|z\|\sqrt{n\big(\|y\|^2-\|B\|^2\big)} .
\]
Divide by $n$ and let $n$ tend to infinity.

This proves \eqref{wholecovector} entirely in the
source once the opposite centers have been obtained.
The bound for $L_n$ precedes the construction of
the combined system. In particular the calculation
uses no splitting between the two new halves.

This proves that the two halves form a compatible
system $P$ lifting $X_c$. The uncentered equality
gives extremality by \eqref{uncenteredline}. Finally
\eqref{sourceequals} gives
\[
         S(\ell X^0)^2=\tfrac12|a\ell X^0-2P|^2 ,
\]
because the transported systems retain their mutual
pairing. Thus $P$ adjusts $\ell X^0$, and in
particular $P\le p\ell X^0$, as required of a
previous lift at the next stage.

\Needspace{4\baselineskip}\proofstep{Returning to the source}
Choose a countable dense set of regular positive
scales. Lift one adjustment at a time in the
preceding extensions. The measure stays fixed on
the target side, so regularity persists. Take ultraproducts on both sides along the same
nonprincipal ultrafilter on the stages. Embed each
earlier model by its successive embeddings on the
remaining stages.

The commuting weak maps induce a
map between the two limits, since preservation of
rank and inclusion contracts rank distance.
Each two adjustments are compatible from the stage
where both exist. For each fixed lift the distributions
on this tail are constant, giving \eqref{uitail}.
Thus the pairings and interpolation norms pass to
the limit by Sections~\ref{flagultra} and
\ref{planelimits}, as do the weight function and
adjustment identities.

For selected scales $s<t<ps$ let $P_s,P_t$ be the
lifted adjustments with weight functions $r_s,r_t$. Their
pairings are preserved by the weak map since the
basis pairs split and have opposite images. Thus
\[
 \Pi(P_t,P_s)=\int (r_t-r_s)(r_t-p r_s)\,\dd m=0,
\]
since $r_t$ takes one of these two endpoint values
at each $u$. Proposition~\ref{polarinterval} proves
\eqref{interlaceadj} in the source extension. Only
the selected adjustments are used here. In particular
one need not lift adjustments of rational combinations
of them to invoke Lemma~\ref{orderjump}. We can now
recover the weight functions with their given target measure,
including all its atoms.

\begin{proposition}\label{weakresolution}
Assume the rank, grading and interpolation rules of this
section. Let $D$ be an equivariant weak map carrying the
basis pair of $X^0$ to the basis pair of a system $X$
with a spectral resolution $(m,X_\gamma)$.
There is a unique spectral resolution of $X^0$. It has
measure $m$, and for every bounded nonnegative Borel
weight function $\gamma$ and each of the $p+1$ nodes $s$,
\begin{equation}\label{weakprofiles}
 D X^0_\gamma=X_\gamma,\qquad
 D\big((\mathcal B_{X^0_\gamma})_s\big)
                    =(\mathcal B_{X_\gamma})_s .
\end{equation}

The first identity holds on both basis components in
every coordinate system. The second concerns the centered directions.
\end{proposition}
\begin{proof}
Use the common extension and the lifts just constructed.
Temporarily suppress its embeddings. Choose a selected
scale $1<l<p$ and put $x(u)=r_l(u)$. This is a Borel
bijection $[1,p)\to[l,pl)$ with inverse reduction by
powers of $p$. Set $P_{pl}=pP_l$, whether or not
$pl$ was selected. Indeed \eqref{interlaceadj}
applied to $l,t$ gives $P_l\le P_t\le pP_l$
for every selected $l<t<pl$, and $r_{pl}=p r_l$.
For a partition
\[
 l=t_0<t_1<\cdots<t_k=pl
\]
with selected interior endpoints set
\[
 E_i=\frac{P_{t_i}-P_{t_{i-1}}}{p-1},\quad
 A_i=\{u:t_{i-1}\le x(u)<t_i\}.
\]

The order already proved gives compatible positive
differences. They remain compatible with every lift
in the list by the coordinate cancellation formulas.
The weak map preserves these formulas since all
the constituent pairs have opposite images. Hence
\[
 \sum_i E_i=P_l,\qquad DE_i=X_{x1_{A_i}} .
\]
Indeed for $l\le t\le pl$ one has
$r_t=x(1+(p-1)1_{\{x<t\}})$, with a strict inequality
in the indicator even at a jump.

On this compatible cone the weak map preserves all
basis pairings, by opposition and contraction. Thus
for nonnegative step functions $h=\sum h_i1_{A_i}$,
$k'=\sum k_i'1_{A_i}$,
\[
 L(xh)=\sum_i h_i E_i,\quad DL(xh)=X_{xh},\quad
 (L(xh),L(xk'))=\int x^2hk'\,\dd m .
\]
Refinement leaves the sums unchanged by cancellation.
The selected cuts are dense, so the finite unions of
their half-open cells generate the Borel sets.

By the monotone class lemma~\cite[Lemma~2.35]{folland}
and approximation by simple functions in $L^2$, the formula extends isometrically
to all bounded nonnegative $\gamma=xh$, since
$l\le x<pl$. More explicitly the sets whose indicators
are approximable form a monotone class containing
the algebra of cells. Completeness, closedness of
splitting and continuity of the weak map give the
same system identities and $DL(\gamma)=X_\gamma$.
Also $L(1)=X^0$, since they have identical images and
their mutual basis pairing is preserved.

For every measurable $A$, $L(x1_A)$ is an orthogonal
summand of $P_l$ and hence extremal. On $\{u<l\}$
we have $u=x/p$, and elsewhere $u=x$. Scaling the
first piece by $1/p$ and recombining shows extremality
of $L(u1_A)$. This proves the resolution assertion
in the extension, with its specified images. Descend
along the source embedding as above.

The extended map
commutes with both embeddings, so injectivity on the
target gives the first identity of \eqref{weakprofiles}
in the original models. Apply \eqref{absoluteeval} on
both sides with the same weight function $|a\gamma-2r_\gamma|$
to get the second. In particular this conclusion uses
more than equality of interpolation norms.

For uniqueness compare two resolutions of the same
system with measures $m_1,m_2$. In the product of the
flag spaces the diagonal is a closed cone stable under
componentwise $\boxplus$. It contains the unit centered
directions and the corresponding evaluations at both
scales of Lemma~\ref{twoscales}, since these use only
the original unit system.

Apply its proof to pairs of
signed directions, taking the approximations in
$L^2(m_1+m_2)$. Every pair of corresponding centered
directions lies on the diagonal. Averaging over the
second coordinate as in descent through an embedding
gives equality of the two basis components for all
weight functions. Squared norms for indicators give $m_1=m_2$.
\end{proof}

This proves descent and the transport assertion \eqref{weakprofiles}.
In fact every normalized jet of the centered pencil
is transported. Indeed \eqref{absolutenorm} and
\eqref{pencildefect} give identical norms and defects
from the same measure and weight function. Apply
Theorem~\ref{realjetbudget} to see that
\begin{equation}\label{spectraljettransport}
 D J_{x,t}\mathcal B_{X^0_\gamma}
      =J_{x,t}\mathcal B_{X_\gamma}
 \quad(x\in\mathbb P^1(\overline{\mathbb F}_p),\
                  0<t\in\mathbb Z[1/p]).
\end{equation}
Here $D$ on jets is induced by its maps on the
coefficient powers. This conclusion follows after
descent of the weight functions. It need not be assumed
when constructing the lifts.

\subsection{Minimization and a common offset}
\sectionopening{In this subsection, we record how to obtain the hypotheses of
Proposition~\ref{weakresolution} on a single target.
The argument gives an alternative to the ultraproduct
over the operations at the end of Section~\ref{planelimits}.
After minimizing for a list, one can retain every linear
relation on its generated objects at all later stages.}

\begin{proposition}\label{stableadjustments}
Use the complete rank models over $\overline{\mathbb F}_p$
with the sections, gradings and interpolation operations
of Sections~\ref{gradelimit}, \ref{rankgraphs}, \ref{maxfamily}
and \ref{realinterp}. Start with any system $X^0$ as
in Section~\ref{orderspectrum}. There is an equivariant weak
map $d_0$ preserving its first opposite pair such that
the closed system generated by $d_0X^0$ has an extension
by an embedding where all the conditions of
Input~\ref{adjustmentinput} are realized together.
Consequently $X^0$ itself has a unique spectral resolution.
\end{proposition}
\begin{proof}
We distinguish the ambient model $\mathcal A$ from
the closed subsystem $\mathcal G$ generated by the
listed coordinate flags. Begin with a minimizer $d_0$ of
$\Phi$ in Proposition~\ref{invariantgrades} for the
one-element list. Denote its target by $\mathcal A_0$
and the generated model there by $\mathcal G_0$.

The proof gives the implication
\begin{equation}\label{exactold}
 \begin{gathered}
 d:\mathcal A_0\longrightarrow\mathcal A'
       \text{ equivariant weak, preserving the listed pairs}\\
 \Longrightarrow\quad
 d|_{\mathcal G_0}\text{ preserves all finite linear
 operations and ranks}.
 \end{gathered}
\end{equation}
Indeed $\Phi(d\,d_0)\le\Phi(d_0)$, so all test ranks
are equal, and the two kernel calculations in that
proof apply to $d$. This works for the minimizer of
any finite list. It requires a map on the ambient
model to form the composite.

More explicitly,
Proposition~\ref{weakwordloss} with the minimum
attained gives zero loss for both $AU$ and
$\binom A B U$, hence equality of the transported
and recomputed $B(U\cap\ker A)$. This applies to
the finite Taylor constraints of Lemma~\ref{nodeformula}
in the generated system. It concerns the maps
following $d_0$. For $d_0$ itself the general
comparison is the inclusion in \eqref{weakinterpol}.

Inductively suppose the list in $\mathcal A_n$ has
just been minimized. For addition, append
the sum in this model. For an adjustment use
the pencil construction of Section~\ref{projplanecount}
and the two graded passages of Section~\ref{orderspectrum}.
They produce an equivariant weak map on $\mathcal A_n$
preserving all the old first pairs and a compatible
adjustment of the requested image. To see the domain
assertion, compute the finite pencil flags in
$\mathcal G_n$.

The auxiliary embedding for the
invariant test is used only for the numerical
inequality \eqref{planecouple}. The finite corrections
act on the pencil flags. They do not change the map
on the old list. The latter is induced by the tail
renamings on $\mathcal A_n$, followed by grading at
the center and the gradings at $V(E)$ for the
hyperplane calculation.

Indeed let $\pi_l$ cycle $0,1,\ldots,l$ in that order.
For each fixed finitary $g$ the conjugate $\pi_l g\pi_l^{-1}$
is eventually its shift. Hence $S\mapsto[\pi_l S]$ on each
power intertwines the actions. Keep the pencil flags and
the distinguished coordinate constant in this ultrapower.
On each fixed finite set of old coordinates this map
eventually agrees with the prescribed renaming.

Each grading is defined on
all powers of the ambient space. In the last limit
each fixed group element preserves $E$ eventually,
which suffices for equivariance. Preservation of the
old pairs is precisely the splitting calculation at
the end of Section~\ref{orderspectrum}. The starting model
already satisfies the minimality needed for
\eqref{planecouple}.

In either case minimize for the enlarged list and
call the new ambient space $\mathcal A_{n+1}$.
An adjustment just constructed stays an adjustment
by \eqref{adjlip} and weak monotonicity, as in
Section~\ref{planelimits}. The composite on the old ambient
space satisfies \eqref{exactold} for the old list.

It therefore restricts to an embedding
$\mathcal G_n\hookrightarrow\mathcal G_{n+1}$, since
every word in old generators maps to the same word
in their new images. All steps at arbitrary real
levels are covered by continuity from the left.
In particular the kernels at the interpolation nodes
are preserved, by Lemma~\ref{nodeformula} at integral
levels and Section~\ref{realinterp} in the limit.

Embed the increasing generated systems in a common
ambient model as follows. Take a metric ultraproduct
of the $\mathcal A_n$ over a free ultrafilter on the
stages, with the coordinatewise group action. For
$U\in\mathcal G_i$ represent its image at $n\ge i$
by its successive images in $\mathcal G_n\subset\mathcal A_n$.
The earlier terms may be chosen arbitrarily. By
\eqref{exactold} this defines coherent isometric
embeddings preserving every finite linear operation
and rank. For each fixed transported flag all marginal
laws on this tail are identical. Hence \eqref{uitail}
holds, and truncation followed by approximation at
a fixed Frobenius level preserves the interpolation
norms and evaluations at the prescribed nodes. For the latter use
Lemma~\ref{nodeformula} and the distance bounds of
Section~\ref{realinterp}.

Use the enumeration with repetitions in
Section~\ref{planelimits}. Every pair of entries
occurs in a common finite list, and each requested
operation takes place after its indices have appeared.
Its result persists in the common ambient model.
The inequalities \eqref{vanishscale}--\eqref{adjsmooth}
and the bounds following \eqref{equalityadj} hold
there by the preceding arguments for individual
systems. Thus Lemma~\ref{orderjump} and the construction
through \eqref{sandwichspec} apply to this collection.
The resulting resolution of the image of the initial
system uses only the closed union of the generated
systems for its coordinate flags.

Descend by the embedding of $\mathcal G_0$, using
Lemma~\ref{twoscales} and the coordinate averages.
Include the result into $\mathcal A_0$ by the original
embedding of the generated model. There we can apply
Proposition~\ref{weakresolution} to $d_0$ and obtain
the assertion on $X^0$. This last inclusion matters
since $d_0$ need not send every subobject in its
domain into $\mathcal G_0$.

At this point the resolution is known in $\mathcal A_0$.
The comparison \eqref{sourceequals} requires only this target
resolution. Choose a countable dense set of positive scales outside
the $p$-power multiples of its atoms. For the resulting lifts at
$s<t<ps$, the identity $\Pi(P_t,P_s)=0$ gives the order comparisons through
Proposition~\ref{polarinterval}, independently of adjustments of
any other source systems. In particular no identification of the
measure or replication of the original system is needed here.
\end{proof}

\Needspace{14\baselineskip}
\proofstep{How the two matrix tests control the actual image}
The following gives a finite version of \eqref{exactold}
which also applies at the prescribed nodes. Write
$[S:T]=r(S)-r(S\cap T)$ for directed rank loss.

\begin{proposition}\label{weakwordloss}
Let $d_0$ be any competitor in
Proposition~\ref{invariantgrades}, and let
$D_0,\ldots,D_{n-1}$ be successive weak maps on
the ambient models such that all the composites
with $d_0$ remain competitors for the original list.
Take a product $U_0$ of the transported test
generators, put $U_{i+1}=D_i U_i$, and use
fixed scalar matrices $A,B$ on these variables.
Write
\[
 S_i=B(U_i\cap\ker A),\qquad W=\binom A B,
 \qquad c_M=r(MU_0)-r(MU_n).
\]

Then
\[
 \sum_{i<n}[S_{i+1}:D_i S_i]\le c_A,\qquad
 \sum_{i<n}[D_i S_i:S_{i+1}]\le c_W .
\]
Each $c_M$ for a test of index $j$ is bounded by
$2^j(1+b_j)(\Phi(d_0)-\inf\Phi)$, independently of
the number of subsequent maps.
\end{proposition}
\begin{proof}
Consider a single transition, writing $D$ for its
map and primes for the new data. Use $a,b$ for
the respective rank drops of $AU,WU$. Both are
nonnegative by the weak image rule. With
$K=U\cap\ker A$,
\[
 DK\le K',\quad r(K')-r(DK)=a,\quad
 B(DK)\le S'\cap DS .
\]

Thus $[S':DS]\le a$. On the other hand
\[
 [S':DS]-[DS:S']=r(S')-r(S)=a-b
\]
by subtracting the two image ranks in each model.
Hence $[DS:S']\le b$. Summing telescopes. The
last estimate follows by retaining term $j$ in the
drop of the original functional $\Phi$. For
comparison with the full composite use the directed
triangle inequality, since weak maps contract each
directed loss by the intersection inclusion.
\end{proof}

For instance take ordinary dimensions in a plane and
grade along the first coordinate line with the second
as complement. Write $L=\langle e_2\rangle$ and
$M=\langle e_1+e_2\rangle$. Both images are $L$.
Present
\[
 S=(L\cap M)\oplus(L+M)
\]
on two separate pairs of variables. Use the
difference as equation and the first projection as
output on the first pair, no equation and addition
on the second. Then $DS=0\oplus\langle e_1,e_2\rangle$
and $S'=L\oplus L$. Their ranks agree but both
directed losses equal one. Here $a=b=1$.

To apply the estimate to Lemma~\ref{nodeformula}
at a fixed integral level, use one presentation
for $W_e^{h+1}$, with separate coefficient lists.
Append the conditions $T_0=\cdots=T_{h-1}=0$
to its equation matrix $A$ and take $B=T_h$
on the retained coefficients. These are tests
on products of the original generators after writing
membership conditions with auxiliary variables.
In particular both ranks used in the proposition
include the lower Taylor functionals.

For finitely many
levels, points and orders take the union of the
resulting tests. For real cuts choose rational thresholds increasing to
the given thresholds in each occurrence of a generator.
Write $\widetilde U_i$ for the resulting larger domain
and $\epsilon=r(\widetilde U_0)-r(U_0)$. Left continuity
gives $\epsilon\to0$. Since ranks are preserved in every
power, $r(\widetilde U_i)-r(U_i)=\epsilon$ at every stage.
For either $M=A$ or $M=\binom A B$ one has
\[
 0\le r(M\widetilde U_i)-r(MU_i)\le\epsilon .
\]
The directed loss calculation of Proposition~\ref{weakwordloss}
up to the telescoping identity applies to arbitrary cuts.
For the resulting right hand sides compare only the two
endpoints, obtaining
\[
 c_M\le r(M\widetilde U_0)-r(M\widetilde U_n)+\epsilon
 \le 2^{j_M}(1+b_{j_M})(\Phi(d_0)-\inf\Phi)+\epsilon ,
\]
where $j_M$ is the index of the approximating test.
Thus the error does not depend on the number of maps.
First fix the rational approximants and then the tolerance
in $\Phi$. At a minimum let $\epsilon$ tend to zero.
This argument controls the maps \emph{after} $d_0$.
The initial map itself still requires the descent in
Proposition~\ref{weakresolution}.

Apply Proposition~\ref{weakresolution} to $d_0$ and
write $X^0_\gamma$ for the resulting resolution.
The systems $X^0_\gamma$ for bounded nonnegative measurable
$\gamma$ contain $X^0_1=X^0$ and are closed under
nonnegative rational combinations. For $Y=X^0_\gamma$
take $Q=X^0_{r_\gamma}$, with $r_\gamma=0$ where $\gamma=0$.
The exponent partition preceding
Proposition~\ref{resolvedpencilnorm} gives extremality of $Q$.
By additivity and \eqref{absolutenorm},
\[
 Y\le Q\le pY,\qquad S(Y)^2=\tfrac12|aY-2Q|^2.
\]
Together with \eqref{vanishscale}--\eqref{adjsmooth},
proved in the compatible cone, this gives
Input~\ref{adjustmentinput} on the original system.

\proofstep{Comparing two adjustments in finitely many directions}
For the resolution alone one can retain just an adjustment
$P_t$ of $tX$ for each positive rational $t$. No adjustments
of their sums have to be carried into the completed union.
We give the details, since the auxiliary comparisons may
then be made in different extensions.

Let $P,R$ be compatible extremal systems in one of the
minimized lists of Proposition~\ref{stableadjustments},
allowing also multiples by powers of $p$. Suppose
$P\le rR$ with $1\le r<p$ rational. Put
\begin{equation}\label{orderfold}
 r_n=\max\{1,p-2^n(p-r)\},\qquad
 r_{n+1}=\max\{1,2r_n-p\}.
\end{equation}
We claim $P\le r_nR$ for every $n$. Thus any $N$ with
$2^N(p-r)\ge p-1$ suffices for $P\le R$.

Assume $P\le dR$ for $d=r_n>1$, put $e=r_{n+1}$,
$V=P-eR$ and consider the single direction
\[
 Y=R+\epsilon V=\epsilon P+(1-\epsilon e)R,
             \qquad 0<\epsilon e\le1 .
\]
Recall $a=p+1$, $b=p-1$. For each $\eta>0$ it
suffices to have some $0<\epsilon\le\eta$ and,
in an extension by an embedding of the generated model,
an extremal $Q$ compatible with $P,R$ such that
\begin{equation}\label{separatetolerance}
 Y\le Q\le pY,\qquad
             \tfrac12|aY-2Q|^2\le S(Y)^2+\epsilon\eta .
\end{equation}
In particular the extension can depend on $n$ and $\eta$.

Indeed $G=Q-Y$ satisfies $0\le G\le p(1+\epsilon d)R$.
Apply \eqref{adjtest} and \eqref{Dtriangle} at $2dR$
to obtain
\[
 \frac b2(R,G)\le D(2P,aR;G)
          \le(dR-P,G)+\frac{|2d-a|}{2}(R,G).
\]
Since $d+(|2d-a|-b)/2=e$, this gives $(V,G)\le0$.
Use \eqref{adjlip} for $R,Q$ and the sharp form of
\eqref{adjsmooth} proved from \eqref{partialextreme}.
With $D_0=D(P,eR;R)$ we obtain
\begin{align*}
 ab\epsilon(R,V)+(\tfrac12a^2-2a)\epsilon^2|V|^2
 &\le \tfrac12|aY-2Q|^2-\tfrac12|aR-2Q|^2\\
 &\le S(Y)^2-S(R)^2+\epsilon\eta\\
 &\le -2ab\epsilon D_0+\tfrac12a^2\epsilon^2|V|^2
                                                +\epsilon\eta .
\end{align*}

The first inequality drops $-2a\epsilon(V,G)$.
The last uses $D(Y,R;R)=\epsilon D_0$ by cancellation.
Thus in the original generated model
\begin{equation}\label{foldloss}
 ab\big(2D_0+(R,V)\big)\le\eta(1+2a|V|^2).
\end{equation}
Let $\eta\downarrow0$. Multiply by $d$ and apply
\eqref{Dlargertest} with $A=eR$, $B=P$, $L=dR$,
using homogeneity in the test. This proves the induction.

To implement \eqref{separatetolerance}, take rational
$\epsilon$ in the indicated range. Append $Y$ to the
finite list and minimize, then perform one adjustment
construction for $Y$ on that enlarged list. Both maps
preserve the old basis pairs. By \eqref{exactold} their
composite embeds the old generated model, including
$Y$ since its basis sums are in that model.

In particular
the norms and the three-node pairing used in
\eqref{foldloss} are those in the old model. The new
adjustment satisfies \eqref{separatetolerance} with
zero error by \eqref{adjdistance} and the bounds following
\eqref{equalityadj}. Neither it nor its target is needed
in the next comparison.

Consequently in the nested construction we may just
enumerate the positive rational scales, adjoining
$tX$ and its adjustment and minimizing as before.
For $s<t<ps$ use a stage containing both adjustments.
In \eqref{orderfold} use first
\[
 (P,R,r)=(P_s,P_t,ps/t),\qquad
 \text{then}\qquad (P,R,r)=(P_t,pP_s,t/s).
\]
The starting inequalities follow from
$sX\le P_s\le psX$ and $tX\le P_t\le ptX$.
This gives \eqref{interlaceadj} in that stage.
All later embeddings preserve it. The differences
establishing the order are basis sums with the opposite
members, so they too belong to the generated model.
Now \eqref{stepstieltjes} through \eqref{sandwichspec}
and the identification of $J(x^{-1})$ apply in the
completion. There is no passage to a limit of the
auxiliary $Q$ in \eqref{separatetolerance}.

\Needspace{4\baselineskip}\proofstep{Opposition at distinct evaluation points}
There is a further consequence of the norm comparison
which can be used before lifting the spectral resolution
through a weak map. We work over $\overline{\mathbb F}_p$.
At two points use local parameters and identify coefficient
lists in order of increasing exponent. This convention
commutes with interleaving on passage to a finer level.

\begin{theorem}\label{allpointpencil}
Let $X$ have a spectral resolution and let
$Y=\mathcal B_{X_\gamma}$ for a bounded nonnegative
weight function. For any distinct $v,w\in
\mathbb P^1(\overline{\mathbb F}_p)$, the evaluations
$Y_v,Y_w$ are opposite. For each
$t>0$ in $\Z[1/p]$ the same holds for
$J_{v,t}Y,J_{w,t}Y$ in the normalized jet space.
\end{theorem}
\begin{proof}
Put $a=p+1$, $b=p-1$, $r=r_\gamma$ and $h=|a\gamma-2r|$.
On $\{a\gamma\ge2r\}$ put $c=r$ and on its complement
put $c=r/p$. As usual $r=0$ where $\gamma=0$.
For $s\in\mathbb P^1(\mathbb F_p)$ the interpolation distance
inequality gives
\[
 \|Y\|\le a\,d((X_\gamma)_s,2(X_r)_s/a)
          =\|h\|_{L^2(m)}/\sqrt2 ,
\]
since the distance is the same at all $a$ nodes and
\eqref{vanishscale} applies to $X_r$. Indeed, first retain
only finitely many sets on which $r(u)=up^k$ for one
exponent $k$. Their restrictions are extremal and pairwise
orthogonal. Recombine them and pass to the limit in $L^2(m)$
by contraction of interpolation. We have
\[
             h=bc-a|\gamma-c|,\qquad
             0\le h\le bc .
\]
Indeed for $a\gamma\ge2r_\gamma$ one has
$c=r_\gamma\ge\gamma$, and on the other branch
$c=r_\gamma/p\le\gamma$.

Partition $\{c>0\}$ into finitely many measurable
sets $E_i$. The systems $R_i=X_{c1_{E_i}}$ are
extremal since their nonzero weights at $u$ are
in $up^{\Z}$. Use the orthogonal recombination
preceding \eqref{absoluteeval}. Put
\[
 W_i=b^{-1}\mathcal B_{R_i},\quad
 L_i(v)=(W_i)_v,\qquad
 \sigma_i^2=\tfrac12\int_{E_i}c^2\,\dd m .
\]
For each $i$ the flags $L_i(v)$ have norm $\sigma_i$
and are opposite for distinct $v$. Indeed on the
prime field use \eqref{sharpW}. By
\eqref{subsetdeficitbound} the family of the triple
$0,1,\infty$ equals $W_i$ in generic distance.
Apply Proposition~\ref{pencilextension} to this triple.

For $i\ne j$ we have, even if $v=w$,
\[
     (L_i(v),L_j(w))_0=0,\qquad [W_i,W_j]=0 .
\]
First take $w$ in the prime field. Test the original
interpolation for $R_i$ by the constant family on
$L_j(w)$. Its objective is zero by \eqref{centerpair}.
Consequently the first pairing is nonnegative at
every $v$ by \eqref{evalpair}. Replacing $w$ by
another prime field point gives another nonnegative
pairing, and the two sum to at most zero by opposition.

Now fix arbitrary $v$ and repeat the constant test
in the interpolation for $R_j$ with $L_i(v)$. The
same argument gives zero at every $w$. For the family
pairing, evaluation gives the upper bound zero.
For the reverse inequality put $N^2=\sigma_i^2+\sigma_j^2$.
The objective bounds following \eqref{sharpW} give
\[
 bN^2\le\mathcal L_{R_i+R_j}(W_i\boxplus W_j)
 \le S(R_i+R_j)\|W_i\boxplus W_j\|
 \le bN\|W_i\boxplus W_j\|\le bN^2 .
\]
For $N>0$ equality gives
$2[W_i,W_j]=\|W_i\boxplus W_j\|^2-N^2=0$.
For $N=0$ both families vanish.

Take nonnegative constants $\alpha_i$ and set
$W=\boxplus_i\alpha_i W_i$ in a fixed order.
For each $v$ we have
\[
     W_v=\mathop{\boxplus}_i\alpha_i L_i(v),\qquad
     \|W\|^2=\sum_i\alpha_i^2\sigma_i^2 .
\]
To see this, fix a second point $w$. Each pair
$L_i(v),L_i(w)$ spans a line orthogonal to all
the others. Their successive sums form a Euclidean
flat by \eqref{conemetric}. Indeed the pairing of
a sum of the earlier members with either sign of
a later member is nonnegative by superadditivity,
hence zero by opposition.

At each addition of
families the pairing with the new term is at least
zero by superadditivity and at most zero by evaluation
and induction. Thus evaluation preserves that midpoint.
This proves both formulas and shows $W_v,W_w$ opposite.

Finally the calculation of \eqref{partialextreme}
with $G=R_i$ gives
\[
 \mathcal L_{X_\gamma}(W_i)
  =\tfrac12\int_{E_i}(bc-a|\gamma-c|)c\,\dd m
  =\tfrac12\int_{E_i}hc\,\dd m .
\]
Here $D(X_\gamma,R_i;R_i)$ is evaluated by
\eqref{signedthird} with signed weight function
$\gamma-c1_{E_i}$. By superadditivity of the objective
and Lemma~\ref{crossfamily},
\[
 d_*(Y,W)^2\le
      \tfrac12\int\left(h-\sum_i\alpha_i c1_{E_i}\right)^2\dd m
\]
by the upper bound on $\|Y\|$ and the norm formula for $W$.
Approximate $h/c\in[0,b]$
uniformly on $\{c>0\}$ by such simple functions.
Evaluation contracts, hence $Y_v,Y_w$ are opposite.

For jets of the same length the initial-zero filtration
in the proof of Lemma~\ref{evaluationjetcontact} gives
\[
 (J_{v,t}Y,J_{w,t}Y)_0\le(Y_v,Y_w)_0=-\|Y\|^2 .
\]
In fact on the intersection of two step jets, the
leading coefficient after any prescribed number of
zeros belongs to both evaluation steps. Divide by
the respective powers of the two local parameters.
Sum the rank bounds over the orders and normalize by
length. The inequality passes from finite flags to
the completion since both jet operations contract.
Their norms are $\|Y\|$, proving opposition.
\end{proof}

\begin{corollary}\label{weakoffpencil}
Under the hypotheses of \eqref{sourceequals}, denote
the source centered interpolation by $Y^0$ and its
resolved counterpart by $Y$. For any two distinct
points outside $\mathbb P^1(\mathbb F_p)$ the source
evaluations are opposite, and the weak map preserves
all sums and intersections between the two chains.
The same holds for their jets of each common
normalized length.
\end{corollary}
\begin{proof}
By \eqref{sourceequals} and \eqref{normjetequality}
the two evaluations and all the specified jets
are transported at these points.

The input list
is finite and the interpolation has finite defect.
Opposition of the images by Theorem~\ref{allpointpencil}
forces opposition in the source by contraction and
preservation of norms. Apply \eqref{weakgain} to each
pair, also in the normalized coefficient powers.
This does not require equality of defects. At a point
of the original list the argument needs separate
control of the jet loss, as in \eqref{spectraljettransport}.
\end{proof}

\begin{theorem}\label{jointoffset}
Fix a regular scale in \eqref{splitmean}. Let the integers
$j,\rho,J$ tend to infinity, with $q=p^j$. On each side
round the weight $x$ of its own first vector by
\[
    \left\lfloor q\max(-\rho,\min(\rho,x))+i/J\right\rfloor ,
                   \qquad 0\le i<J ,
\]
taking the negative twist on the opposite flag.
Use the uncorrected evaluations and denote their
translated centers by $T_i,T'_i$ in the original
coordinates, before the swap. Put
$v=\mathcal F_0(w)$ and $v'=\mathcal F_0(-w)$.

Then
\[
 \frac1J\sum_{i=0}^{J-1}
   \big(d(DT_i,v)^2+d(DT'_i,v')^2\big)\longrightarrow0 .
\]
In particular the same offset and the same extension
suffice for the two centers at each of any fixed
finite list of regular scales.
\end{theorem}
\begin{proof}
Write $\Sigma_i,\Sigma'_i$ for the centered evaluations.
The two relations
\[
 \begin{aligned}
 2\big(\|v\|^2-(D\Sigma_i,v)_0\big)
      &=d(DT_i,v)^2+o(1),\\
 (D(\tau\Sigma'_i),v)_0&=\|v\|^2+o(1)
 \end{aligned}
\]
hold uniformly in $i$. Indeed a sequence violating
either relation by a fixed amount would give the same
violation in an ultrapower.

The rounding errors after
division by $q$ tend to zero uniformly, by clipping
and the mesh bound $1/q$. The evaluations have fixed
distributions, and the centers pass to this limit by
the finite averages of Section~\ref{planelimits}.
The unprimed bound of \eqref{planechain} uses no
coupling. Thus \eqref{splitmean} and \eqref{signdecomp}
apply separately to the two limits.

In the first
pairing the tail term pairs to zero and
$\|DT\|^2=\|v\|^2$. In the second the swapped tail
term is $v$ and the swapped center term pairs to zero.
These pairings add exactly by splitting along the
spectral pair of the tail term. This contradicts
the violation.

More explicitly, in the two limits
\[
 D\Sigma=DT\boxplus\mathcal F_1(-w),\qquad
 D(\tau\Sigma')=D(\tau T')\boxplus\mathcal F_0(w).
\]
Contragredience interchanges the two basis flags, hence
takes $\mathcal F_i(z)$ to $\mathcal F_i(-z)$ in the
original coordinates. The swap takes index $1$ to $0$.
Thus $(D\Sigma,v)_0=(DT,v)_0$ and
$(D(\tau\Sigma'),v)_0=(v,v)_0$, with
$\|DT\|^2=\int w^2\,\dd m=\|v\|^2$.

Let $R_i$ be the direct centered
evaluation with offset $(i-m)\bmod J$ in units of
$1/J$ on block $m$ of \eqref{twistalign}.
The split block calculation proving \eqref{targetalign}
gives the exact identity
\[
      \sum_i(DR_i,v)_0=\sum_i(D\Sigma_i,v)_0 .
\]
Write $\delta_i$ for the discarded rank in comparing
$R_i$ with $\tau\Sigma'_i$, after the integral
translations on the blocks. With $\Pr$ denoting
the rank law as in \eqref{twistalign},
\[
  \bar\delta=\frac1J\sum_i\delta_i
   \le J^{-1}+\Pr(|A|>\rho-1)+\Pr(|B_1|>\rho-1).
\]
Clip both outputs at $\pm L$, with error $e_L$ each
in distance, where $e_L\to0$ by their common fixed
distribution. At every interior threshold the two
steps have rank distance at most $2\delta_i$ by
the common summand argument before \eqref{rankcommute}.

On the joint law of the two clipped flags the
integral of $|x-y|$ is the integral of these rank
distances over the thresholds. Since
$|x-y|^2\le2L|x-y|$, the clipped squared distance
is at most $8L^2\delta_i$. The same estimate follows
for real inputs by approximation with fixed twists.
Consequently
\[
 \frac1J\sum_i d(DT_i,v)^2
 \le 2\|v\|\big(2e_L+\sqrt{8}\,L\sqrt{\bar\delta}\big)+o(1)
\]
by contraction and Cauchy. First pass to the upper
limit for fixed $L$, then let $L$ increase.

Interchange the two systems and use the contragredient
action. The weights in the block argument are now
$-A,-B_1$ and the direct grid for this argument is
precisely the old primed grid with its original
indices. The proof gives the other mean square
bound. Sum all these nonnegative errors over the
finite list and take an index at most as bad as
the average. Passing to one ultrapower gives the
asserted choices.
\end{proof}

\section{The metric of passage to grades}\label{gradelimit}
\sectionopening{In this section, we supply the distance argument for \eqref{graddist}~(\S\ref{orderspectrum})
and the compatibility \eqref{gradefixedimage}.
The underlying rank model is assumed closed under
finite subquotients, their direct sums and metric
ultraproducts. We use the two-flag calculus and
the continuity of the rank operations in the
rank distance.}

\subsection{The distance bound for a finite chain of cuts}
\sectionopening{Lemma~\ref{finitecutdistance} bounds the limiting distance under common translation by the distance after grading along a finite chain.}

Choose cuts of a flag $B$ giving
$0=C_0\subset C_1\subset\cdots\subset C_k=E$.
For a subspace $S$ in any finite power use the
corresponding powers of the cuts and form
\[
             gS=\bigoplus_i
              \frac{(S\cap C_i)+C_{i-1}}{C_{i-1}} .
\]
Here and below we suppress the power on $C_i$.
The ranks telescope. Scalar matrices respect the
chain, so $L(gS)\subset g(LS)$, giving a weak
map.

For $S,T$ the intersection rank cannot
decrease. If $T$ is comparable with every cut,
the intersection rank is unchanged. Indeed if
$C_{i-1}\subset T\subset C_i$, all earlier
components of $gS$ are counted and on grade $i$
the intersection has rank
$[S\cap T]-[S\cap C_{i-1}]$. In particular
$(gx,gB)_0=(x,B)_0$ for all flags $x$.
An opposite pair splitting every cut stays opposite,
by applying the grade projections of the pair on
each subquotient, first with finite weights and
then by approximation. A group preserving the
cuts acts on their subquotients.

For a prescribed opposite put $B^-(u+)=\lim_{v\downarrow u,\ v>u}B^-(v)$.
The complement of $B(t)$ is $B^-((-t)+)$.
Indeed approach $t$ from below through continuity points of the weight
law and pass to the limit in the intersection and sum of the two cuts.
Thus a block $C_i/C_{i-1}$ is identified with
$C_i\cap C_{i-1}^{\rm comp}$. A rank preserving monotone map commutes
with these nested limits. Whenever we use the quantitative version
with several pairs, we retain the hypothesis that the defining
pairs have opposite images.

Write
\[
        d_\infty(x,y)=\inf_{r\ge0}
                       d(x\boxplus rB,y\boxplus rB).
\]
The distances decrease with $r$ by contraction
of common translation, since successive shifts
along $B$ add in the two-flag splitting.

\additionalresult
\begin{lemma}[Distance after a finite grading]\label{finitecutdistance}
For any two flags $x,y$ and the grading $g$ above,
\begin{equation}\label{cutmetric}
                   d_\infty(x,y)\le d(gx,gy).
\end{equation}
\end{lemma}
\begin{proof}
First suppose $x$ is bounded by $A$ in absolute
weight. Let $s_1,\ldots,s_j$ be the cut thresholds
and choose $H>2A$. Use the nondecreasing function
\[
          W(t)=H\sum_{\nu=1}^j 1_{[s_\nu,\infty)}(t).
\]
All steps of $x\boxplus W(B)$ are comparable with
the cuts, since the gaps of $W$ exceed the entire
spread of $x$.

The same holds for $W(B)$. Hence
$g$ preserves the pairings of $W(B)$ with both
$x,y$, so commutes with these two sums. Applying
the intersection calculation once more gives
\[
 d(x\boxplus W(B),y\boxplus W(B))
    =d(gx\boxplus gW(B),gy\boxplus gW(B))\le d(gx,gy).
\]
Approximate $W$ by increasing Lipschitz ramps
$W_n$ rising over $[s_\nu-1/n,s_\nu]$, with full
value at the right endpoints. If $r$ is at least
their Lipschitz constant, $rt-W_n(t)$ is also
nondecreasing.

In the splitting of $x,B$ add
$(r\,{\rm id}-W_n)(B)$ to $x\boxplus W_n(B)$,
and likewise for $y$. Both added weight functions are
ordered with $B$, so the sums are $x\boxplus rB$
and $y\boxplus rB$. Common translation contracts.
Thus $d_\infty$ is bounded above by the distance
with shift $W_n(B)$. Pass to $W$ by dominated
convergence. Finally clip $x$ and use contraction
on both sides.
\end{proof}\endgroup

\subsection{Finite coarsenings and the opposite flag in the limit}
\sectionopening{In this subsection, we pass from \eqref{finitegradebound} to the limiting metric and retain a prescribed opposite of the grading flag.}

For a finite coarsening $C$ of $B$ with the same
orientation of the cuts, denote its grading by $g_C$,
and write $d_r^B(x,y)=d(x\boxplus rB,y\boxplus rB)$.
The coarsening is a nondecreasing step function of the
weight, with cuts at the prescribed steps of $B$.
Put $\epsilon=d(B,C)$ and let $\alpha$ be the least
positive gap between distinct weights of $C$, using
$+\infty$ for a constant.

Then
\begin{equation}\label{finitegradebound}
 d_\infty(x,y)\le d(g_Cx,g_Cy)
                     \le d_r^B(x,y)+2r\epsilon
                    \qquad (r>0).
\end{equation}
If $r\alpha>2A$, with $x_A$ the clipping of $x$
to $[-A,A]$, also
\begin{equation}\label{finitegradeback}
 d_r^B(x,y)\le d(g_Cx,g_Cy)+2r\epsilon+2d(x,x_A).
\end{equation}
The first bound follows from Lemma~\ref{finitecutdistance}. Both
pairings with $C$ are preserved, so $g_C$ commutes
with the two sums with $rC$.

In the target every
image splits along $g_CC$ and its blockwise negative.
Thus
\[
 d(g_Cx,g_Cy)\le d_r^C(x,y),\qquad
 |d_r^B(x,y)-d_r^C(x,y)|\le2r\epsilon .
\]
For $x_A$ the weights of the sum on distinct blocks
are strictly ordered when $r\alpha>2A$. Every step
is then comparable with the cuts. The intersection
calculation preceding \eqref{cutmetric} gives
$d_r^C(x_A,y)=d(g_Cx_A,g_Cy)$, even for unbounded
$y$. Undo clipping on both sides to get
\eqref{finitegradeback}.

In particular for any sequence of such coarsenings
$C_n$ with $d(C_n,B)\to0$,
\[
 \lim_n d(g_{C_n}x,g_{C_n}y)=d_\infty(x,y).
\]
Use \eqref{finitegradebound} first at fixed $r$, then
take the infimum over $r$. No relation between the
minimum gap and the approximation error is required.
For a finite list of pairs the same index suffices
at any prescribed tolerance. The ramps used to prove
\eqref{cutmetric} take their upper value at the cut,
so this conclusion also applies at atoms.

To pass to the limit, take finite coarsenings $B_n$ converging to $B$
in norm distance, with cuts among steps of $B$.
On their quotient grades use the negatives of
the coarsened weights. These give flags opposite
to $g_n B_n$ and invariant under the stabilizer
of $B$. In the ultraproduct the images of $B_n$
and $B$ agree.

Thus the negatives give an opposite
$B^-$ to $gB$ along which all images split.
The distributions have uniformly integrable
squared tails by the norm approximation. Pairing
with $B$ is preserved by the finite calculation.
Since $g$ commutes with each shift by $rB$ and
translation in the split part is an isometry,
\[
 d(gx,gy)=d(g(x\boxplus rB),g(y\boxplus rB))
                       \le d(x\boxplus rB,y\boxplus rB).
\]
Take the infimum and combine with \eqref{cutmetric}
to obtain \eqref{graddist}.

If an invariant opposite $B^-$ is already given
in the source, identify each finite quotient with
its summand in the corresponding coarsened splitting.
The graded maps now take values in the original
model, and the limit in its ultrapower. Flags split
along $B,B^-$ are fixed under the diagonal
identification. The distance proof is unchanged.

\subsection{Equality of pairings with the grading flag}
\sectionopening{In this subsection, we prove \eqref{gradefixedimage}~(\S\ref{recoverflags}) by showing that equality of pairings preserves intersections with the grading cuts.}

Suppose $D$ is as in \eqref{gradefixedimage}.
For a step $S$ of $x$ and a cut $C_i$ of $B$,
\[
                D(S\cap C_i)=DS\cap DC_i .
\]
Indeed the difference of intersection ranks is
nonnegative and its double integral is the increment
of the pairing, here zero. Approximation of both
thresholds from below and left continuity give
equality at every step. In particular the ranks
of sums with these cuts are also preserved.

The two chains for the coarsened opposite flags
have complementary opposite cuts, and their
images have the same property. The finite grade
blocks are intersections of a cut and a reverse
cut. Their images are the corresponding blocks
by inclusion and equality of ranks, using
complementarity.

Let $E_i$ be the source block at $i$.
Its graded component for $S$ is
\[
        U_i=((S\cap C_i)+C_{i-1})\cap E_i .
\]
The sum inside the parentheses is preserved by
$D$ because its rank is
$[S\cap C_i]+[C_{i-1}]-[S\cap C_{i-1}]$.
Thus $DU_i$ is contained in the corresponding
target component, and their ranks agree by the
same difference formula. Since distinct components
are in disjoint blocks their sum is preserved too.
This proves $Dg_n x=g_{n,\rm target}Dx=Dx$,
using the splitting hypothesis on $Dx$ in the
last equality. Taking the diagonal extension of
$D$ gives \eqref{gradefixedimage}. This also
justifies the use of the prescribed opposite in
the lifting argument.

\subsection{Rank differences and increases in pairings under weak maps}\label{weaklimit}
\sectionopening{In this subsection, we express the changes in pairings and interpolation norms under a weak map by the rank differences in \eqref{weakgain} and \eqref{weakinterpol}.}

Work over $\overline{\mathbb F}_p$.
For a weak map $D$ and two subspaces in a common power,
\[
 D(U\cap V)\subset DU\cap DV,\qquad
 \delta(DU,DV)\le\delta(U,V).
\]
The first assertion uses monotonicity and the second
uses the rank formula for distance. Thus weak maps
act on metric ultraproducts by applying the maps at
each index. They preserve a flag's distribution since
they preserve ranks and increasing and decreasing
limits in bounded intervals.

For any two flags
$x,y$ one has
\begin{equation}\label{weakgain}
 \begin{aligned}
 (Dx,Dy)_0-(x,y)_0
 &=\tfrac12\left(d(x,y)^2-d(Dx,Dy)^2\right)\\
 &=\int_{\R^2}\big(r(Dx(s)\cap Dy(t))-
                   r(D(x(s)\cap y(t)))\big)\dd s\dd t .
 \end{aligned}
\end{equation}
Use the formula on clipped flags first and then
monotone convergence on the nonnegative difference.
Consequently equality of pairings preserves every
intersection of the two chains, by left continuity.
It preserves every sum of their two steps by inclusion
and equality of ranks. Preservation of the flag sum
also follows by the midpoint inequality.

For a list of integral flags at distinct nodes, put
$W'_e$ for the constraint space after applying $D$
to the flags. Write $Y,Y'$ for the interpolants. Then
\begin{equation}\label{weakinterpol}
 DW_e\subset W'_e,\qquad
 \|Y'\|^2-\|Y\|^2=2\sum_{e=1}^{2R}
                      (r(W'_e)-r(W_e)).
\end{equation}
Indeed for each Taylor functional $T$ with prescribed step
$U$ we have $T(DW_e)\subset D(TW_e)\subset DU$.
Use the summation by parts of \eqref{specnorm}.

If the norms agree then $DW_e=W'_e$ at every length
in the sum. Off the nodes the image of $DW_e$ under
evaluation lies in the transported evaluation image.
Both ranks equal $r(W_e)-r(W_{e-1})$, so
$Y'_s=D(Y_s)$. At a node the same argument works
if $D$ also takes the kernel in Lemma~\ref{nodeformula}
onto the corresponding new kernel. An embedding
preserving all linear operations has this property.
For the weak comparisons in Section~\ref{recoverflags}
we only use the norm inequality and the separately
proved pairing equalities.

\subsection{The distance away from the prescribed points}
\sectionopening{In this subsection, we count Taylor conditions to bound the discrepancy away from the nodes by the change in interpolation norm in \eqref{offdistance}.}

One can count the lost conditions at all Taylor orders
of an ordinary evaluation. The resulting estimate has
no factor depending on the denominator of the weights.

\begin{proposition}\label{offcost}
Let $s$ be outside the $K\ge2$ nodes and write
$t=K-1$. Let $A,B$ be the weights in the joint law
of $D(Y_s),Y'_s$, respectively, and put
$\Delta=\|Y'\|^2-\|Y\|^2$. Then
\begin{equation}\label{offdistance}
               d(D(Y_s),Y'_s)^2\le 2t\Delta .
\end{equation}
For integral data let $q=|B-A|$ and let $r$ be
the remainder of $q$ modulo $t$. More precisely,
\begin{equation}\label{offremainder}
       \mathbb E\big(q^2+tq+r(t-r)\big)\le 2t\Delta .
\end{equation}
\end{proposition}
\begin{proof}
First take integral data. Put $H=2R$, $c=t-1$ and
$\Delta_e=r(W'_e)-r(W_e)$, including $\Delta_0=0$.
At $b=R-e+1$ for $1\le e\le H$ we claim
\begin{align}
 \sum_{j\ge0}\Pr(B\ge b+j,\ A<b-cj)&\le\Delta_e ,
                                                   \label{forwardrows}\\
 \sum_{j\ge0}\Pr(A\ge b+cj,\ B<b-j)&\le\Delta_{e-1}.
                                                   \label{reverserows}
\end{align}
At $s$ filter $W'_e$ and $M_e=DW_e$ by vanishing
of the first $j$ Taylor coefficients.

On the $j$th
kernel of $W'_e$ the next coefficient has image
$Y'_s(b+j)$, by dividing out the vanishing factor.
The same functional on the $j$th kernel of $M_e$ has image
contained in
\[
             Y'_s(b+j)\cap D(Y_s(b-cj)).
\]
Indeed the functional on \emph{all} of $M_e$ lands in the
second step by the scalar image rule and
Lemma~\ref{derivative}. Taking the difference of
the ranks of the successive quotients and summing
gives \eqref{forwardrows}. For $j\ge e$ the first
step is zero.

We give the dual calculation, including its meaning
for abstract ranks. In a power of size $m$ write
$S^\perp$ for $S$ with order reversed and rank
$m-r(S)$. The image under a scalar matrix $L$ in
this dual system is
\[
       L(S^\perp)=\big((L^{\rm tr})^{-1}S\big)^\perp ,
\]
where the inverse denotes preimage. The preimage
rule interchanges image and preimage in the same
way. These rules amount to taking opposite arrows
on the subquotients. For example the rank formula
for an image is the rank formula for the preimage
under $L^{\rm tr}$, by subtracting the ranks of the
ambient powers. The map $D^\vee(S^\perp)=(DS)^\perp$
is weak, since
$D((L^{\rm tr})^{-1}S)\subset (L^{\rm tr})^{-1}DS$.
Products are preserved by $D$ by the projection
inclusions and equality of ranks.

Define $z_i^\vee(u)=z_i(1-u)^\perp$ at integer
thresholds. Write $W_h^\vee$ for the corresponding
constraint spaces. We need the identities
\begin{align}
 r(W_h^\vee)&=h+r(W_{H-h})-r(W_H) \quad(0\le h\le H),
                                                     \label{dualcounts}\\
 Y_s^\vee(1-b)&=Y_s(b)^\perp .                       \label{dualeval}
\end{align}
Send $s$ to infinity. Set $h_i=2R_i$ and omit
zero ranges. Identify polynomials of length $H$ with
their Taylor lists modulo
$P=\prod_i(X-a_i)^{h_i}$.

On scalar polynomials use
the perfect pairing
\[
            (f,g)\longmapsto [X^{H-1}](fg\bmod P).
\]
Its matrix has ones on the antidiagonal and zeros
before it. In the Taylor coordinates it is the sum
of the local pairings
\[
 [T^{h_i-1}]\,f(a_i+T)g(a_i+T)
              \prod_{\nu\ne i}(a_i-a_\nu+T)^{-h_\nu}.
\]
Indeed interpolate the remainder as the sum of
$P/(X-a_i)^{h_i}$ times the corresponding local
remainders of length $h_i$, divided locally by
this same unit. Multiplication by the unit preserves
the nested Taylor conditions. Reversal of the list
at $i$ takes the annihilator at $h_i-1-j$ to
\[
 z_i(R_i-h_i+1+j)^\perp=z_i^\vee(R_i-j).
\]
Thus the product of the dual conditions is precisely
the annihilator of the product of the given ones.
All identifications here use invertible scalar
matrices and the image and preimage rules above.

Let $P_h$ denote the space of polynomials of length
$h$ inside length $H$. Its annihilator is $P_{H-h}$
on the other side. Thus $W_h^\vee$ is the annihilator
of $W_H+P_{H-h}$, proving \eqref{dualcounts}.
With $h=H-e+1$ the pairing on $P_e,P_h$ reduces
to the product of their leading coefficients.
Consequently the leading image of $W_h^\vee$
annihilates that of $W_e$.

In matrix terms the
restriction of the pairing matrix to these powers
is the transpose of the last coefficient vector on one power
times the last coefficient vector on the other. By consecutive
differences in \eqref{dualcounts} the ranks add to
one, proving \eqref{dualeval}.

The corresponding identity holds in the target.
The joint weights of the dual pair are $-A,-B$,
by the rank formula for the join of two steps.
Since $\Delta_H=0$, the dual rank increase at $h$
is $\Delta_{H-h}$. Apply \eqref{forwardrows} there
at $1-b$ to obtain \eqref{reverserows}.

Sum over $b$ from $1-R$ to $R$. For fixed $A,B,j$
the first sum counts $(B-A-tj)_+$ integers and
the second counts $(A-B-tj)_+$. By \eqref{weakinterpol},
\[
 \mathbb E\sum_{j\ge0}(q-tj)_+\le
       \sum_{e=1}^{H}(\Delta_e+\Delta_{e-1})=\Delta .
\]
Summing the arithmetic progression proves
\eqref{offremainder}. For real data clip and take
the common Frobenius grids of Section~\ref{realinterp}.
Divide the quadratic bound by the square of the
grid scale. Rounding commutes with $D$, and the
interpolated flags converge by the distance bound
for evaluation. This proves \eqref{offdistance}.
\end{proof}

For specialization with $s$ still away from all
nodes and the nodes still distinct the integral
proof applies as well. Use charts invertible at
the place, with $s$ at infinity in the dual
calculation and one of the nodes at infinity in
Lemma~\ref{derivative}.

The scalar functional inclusions
use integral coefficients and hence also hold for
the reversed preimage rule. Thus in \eqref{specdist}
one may also use $4(K-1)\sum_e\Delta_e(P)$ as the
upper bound. For sharper quadratic bounds see
\eqref{sharpoff} and \eqref{sharedoff}. For a finite list of distinct
new points see Proposition~\ref{contactlist} and
Corollary~\ref{arraycontactlist}. At a prescribed point the division
used in \eqref{forwardrows} requires a separate test.

\begin{lemma}[Loss at a prescribed node]\label{weaknode}
At an integral level with equality of the two norms in
\eqref{weakinterpol}, fix a node $a$ and let $U_e,U'_e$
be the two kernels of Lemma~\ref{nodeformula}. Put
$\eta_e=r(U'_e)-r(U_e)$. Then
\[
 \partial\big(D(Y_a(R-e+1)),Y'_a(R-e+1)\big)\le 2\eta_e,
 \qquad d(DY_a,Y'_a)^2\le4R\sum_{e=1}^{2R}\eta_e .
\]
Here $Y_a$ denotes evaluation of the saturated step.
\end{lemma}
\begin{proof}
The weak image rule on the first $h$ functionals gives
$DU_e\subset U'_e$. On the last functional it gives
\[
 T_h(DU_e)\subset D(T_hU_e)\cap T_h U'_e,\qquad
 r(T_hU'_e)-r(T_h(DU_e))\le\eta_e .
\]
Both steps have rank $r_e$ by \eqref{weakinterpol}.
This proves the first estimate. On their joint
two-flag distribution, $(s-t)^2\le2R|s-t|$ and
the integral of $|s-t|$ is the sum of the step
distances. This gives the second estimate.
\end{proof}

For simultaneous estimates at all nodes see
Corollary~\ref{weakjointnodes} and \eqref{exactnodebudget}.
Proposition~\ref{lossbynode} identifies the individual contributions.
The kernel term cannot in general be omitted.
Take an infinite field $K$ and basis vectors $v,w$
in a two-dimensional coefficient space. Use nodes
$0,1,\lambda$ with $\lambda\ne0,1$ and weights $1,0$
at each node $t$, with upper line $K(v+tw)$ and
range one. Grade along $Kv$ with complement $Kw$.
The three new lines are $Kv,Kw,Kw$.

In ordinary
dimensions,
\[
 \begin{gathered}
 W_1=W'_1=0,\qquad W_2=K(v+Xw),\qquad W'_2=KXw,\\
 \dim W_e=\dim W'_e=2e-3\qquad(e\ge3).
 \end{gathered}
\]
Indeed at length two the three line conditions
determine a linear vector polynomial up to a scalar,
and from length three on independent evaluation is
surjective. Both weight lists are therefore $(2,1)$.
At zero, however, the old saturated top line is $Kv$
and stays $Kv$ under grading, whereas division by $X$
gives $Kw$ on the new side.

For $h=2$ write the three
input polynomials as multiples with coefficients
$c_0,c_1,c_2$ of the indicated generator. The old
kernel requires $c_0=c_1=0$, the new one only $c_0=0$.
Thus $\eta_2=1$ in ordinary dimensions, with equality
in the first estimate. This explains why descent
through an embedding and descent through a weak map
require separate arguments. The contact test
\eqref{gradecontact} below detects the loss directly.

For $B=1_{Kv}$ the pairing with the output at zero
is $2$ while the sum of the three input pairings
is $1$ in the same units. At a point outside the
nodes the top line differs from $Kv$, so the output
pairing is $1$ and the contact test holds.

For precision, in the minimality argument preceding
Section~\ref{planelimits} take all competitors with the
same source. The target can be restricted to the
closed linear model generated by the images in
all powers and their translates. If $\kappa$ bounds
the cardinalities of the source, the acting group,
the field and a countably infinite set, this uses at
most $\kappa^{\aleph_0}$ elements. There are at most
$\kappa$ finite expressions and every limit is a
limit of a sequence.

Hence the competitors can be
represented on sets of bounded cardinality. On a
descending chain use an ultrafilter on the chain
times the positive integers containing every lower
tail and every integer tail. The source maps into
the resulting target by
\[
             U\longmapsto [(D_iU)_{(i,n)}].
\]
All scalar inclusions and equivariance pass on
representatives. For an input flag its image agrees
with the limit of its images by Section~\ref{flagultra},
since the distributions are constant.

This proves
preservation of the required opposite pairs. Each
minimized rank is the infimum on the chain. The
same construction on a sequence of stages works
for a fixed earlier object by composing the successive
maps on its tail. Any entries before its appearance
are immaterial. For a sequence of embeddings the
resulting map on each earlier model is an embedding,
so the exact node comparison just proved applies.

\proofstep{The error in commuting with a grading}
We quantify the intersection argument of
\eqref{gradefixedimage}. Let $C$ be a finite flag with
an assigned opposite. Assume $D$ is weak and takes
this pair to an opposite pair. Use the corresponding
summands on both sides to perform the two gradings.
Put $X=Dg_Cx$ and $Y=g_{DC}Dx$. Write
\[
 \Delta_C=(Dx,DC)_0-(x,C)_0,\qquad
 d_{(1)}(X,Y)=\mathbb E|G_X-G_Y|
\]
in the two-flag law, with the given rank units.

\begin{proposition}[Error after grading]\label{gradecost}
If the distinct weights of $C$ are $c_1>\cdots>c_k$,
$k\ge2$, with least gap $\alpha$ and range $R=c_1-c_k$,
then
\[
 \frac{2\Delta_C}{R}\le d_{(1)}(X,Y)
                            \le\frac{2\Delta_C}{\alpha}.
\]
For $|G_x|\le A$ one has $d(X,Y)^2\le4A\Delta_C/\alpha$.
Both first moment bounds and the quadratic bound can
be equalities with positive increment.
\end{proposition}
\begin{proof}
Use the cuts $C_i=C(c_i)$ and $C_0=0$, in increasing
order of subspaces. At a step $S=x(s)$ put
\[
 e_i(s)=r(DS\cap DC_i)-r(S\cap C_i),\qquad e_0=e_k=0 .
\]

In the notation of Section~\ref{gradelimit} put
$U_i=((S\cap C_i)+C_{i-1})\cap E_i$.
The image under $D$ of each block $E_i$ is the
corresponding block by complementarity. Hence
$X(s)=\bigoplus_i DU_i$ by inclusion and rank.
Write $Y(s)=\bigoplus_i V_i$. The ranks in the
first $i$ blocks differ by $e_i(s)$, so
\[
 \max_i e_i(s)\le [Y(s):X(s)]=[X(s):Y(s)].
\]
Here brackets denote directed rank loss.
For the reverse bound put
\[
 T_i=\big(D(S\cap C_i)+DC_{i-1}\big)\cap DE_i.
\]

Then $T_i\le V_i$ since $D(S\cap C_i)\le DS\cap DC_i$.
Also $T_i\le DU_i$. Indeed it lies in
$D((S\cap C_i)+C_{i-1})$, whose intersection with
$DE_i$ contains $DU_i$ and has exactly its rank
since the larger object contains $DC_{i-1}$ and
lies in $DC_i$. By projection along $DC_{i-1}$,
\[
 r(DU_i)-r(T_i)
 =r(D(S\cap C_i)\cap DC_{i-1})-r(S\cap C_{i-1})
 \le e_{i-1}(s).
\]
Sum to obtain $[X(s):Y(s)]\le\sum_{i<k}e_i(s)$.

Now \eqref{weakgain} and the two-flag law give
\[
 \Delta_C=\sum_{i<k}(c_i-c_{i+1})\int_\R e_i(s)\dd s,
 \qquad d_{(1)}(X,Y)=2\int_\R [X(s):Y(s)]\dd s .
\]
These prove the bounds. For the quadratic estimate
use $|G_X-G_Y|\le2A$.

In a plane of mass one let $C$ give weights $\alpha,0$
on the two coordinate lines in that order. Grade for
$D$ in the reverse order, identifying the blocks with
these lines. Take $x$ with weights $A,-A$ and top line
spanned by $e_1+e_2$. Then $X,Y$ have top lines
$\langle e_2\rangle,\langle e_1\rangle$ respectively.
For $A,\alpha>0$ we get
\[
 \Delta_C=A\alpha,\qquad d_{(1)}=2A,\qquad d^2=4A^2.
\]
\end{proof}

There is a version for a finite list $x_j$ and a
general opposite pair $B,B^-$ with opposite images.
Write $\Delta_j=(Dx_j,DB)_0-(x_j,B)_0$.
Use any bounded interval of thresholds and take the
cuts of $B$ there on a grid $\theta+h\Z$, $h>0$.
One offset works for the entire list with
\[
 \sum_j d_{(1)}(Dg_Cx_j,g_{DC}Dx_j)
             \le\frac2h\sum_j\Delta_j .
\]
Indeed the upper bound before integration uses only
the sum of the $e_i$. Average that sum, integrated
in $s$ and summed over $j$, over $0\le\theta<h$.
By \eqref{weakgain} the average is at most
$\sum_j\Delta_j/h$. Repeated cuts can only increase
this upper estimate. Choose the offset before grading.

In particular, along a sequence with total increment
$o(h)$ and $h\to0$ the two outputs approach each
other in quadratic distance if the input squared
weights are uniformly integrable. Clip at $A$, use
$d^2\le 2A d_{(1)}$ for the clipped pair and then
let $A$ increase.

With uniformly integrable squared
weights of $B$ as well, let the interval exhaust
$\R$ and round on each cell, clipping at its ends.
Then $d(C,B)\to0$ uniformly in the offset.
If $Dx_j$ splits along $DB,DB^-$, its target grading
is $Dx_j$ itself. This gives \eqref{gradefixedimage}
in the zero-increment case and also permits a simultaneous
choice when the increments only tend to zero.

\subsection{Simultaneous coefficients at a prescribed point}
\sectionopening{In this subsection, we group the Taylor coefficients at a node into blocks to prove the transport estimate of Theorem~\ref{residualblocks}.}

Keep the integral list of \eqref{weakinterpol}, with
$C=z_i$ at $a=a_i$. Fix an opposite $C^-$ to $C$ and suppose
$D$ preserves this opposition. Denote the summand of
weight $c$ by $E_c$ and its projection by $\pi_c$.
In the local variable $T=X-a$ put
\[
       Lf=\sum_c T^{c-R_i}\pi_c f(a+T).
\]
The conditions at $a$ mean precisely that $Lf$ has
no negative powers. Write $L_n f$ for its coefficients
of orders $0,\ldots,n-1$, taken together. On a saturated
family step $A$ use all its jets at $a$ of length
$2R_i+n$ fulfilling these conditions, and denote
their image by $S_n(A)$. Thus $S_1=\mathcal R_C$
in \eqref{rawtwist}. Define $S'_n$ using the pair
$(DC,D(C^-))$.

Indeed $DE_c\subseteq (DC)(c)\cap D(C^-)(-c)$ by monotonicity.
Both sides have rank equal to the mass at $c$ by preservation
of rank and opposition, so equality holds.

\begin{theorem}\label{residualblocks}
In the power of length $n$ with ranks divided by $n$,
$S_nY$ has the law of $Y$. Put
$\Delta=\|Y'\|^2-\|Y\|^2$. For every partition
$n=v_1+\cdots+v_m$ into positive integers,
\[
 d_{(1)}(D S_nY,S'_nY')\le
 \frac{m\Delta+\sum_{\nu=1}^m v_\nu(v_\nu-1)}n .
\]
In particular at equality of interpolation norms
every $S_n$ is transported. On meshes of scale
$q\to\infty$, divide all weights by $q$.

If the
resulting squared norm difference tends to zero
and $\liminf n/q>0$, the first moment distance
in these weights tends to zero. For uniformly
bounded rescaled weights so does the quadratic
distance.
\end{theorem}
\begin{proof}
Use unnormalized ranks on powers in the calculation,
with the coefficient space of rank one. Set
\[
 A_e=Y(R-e+1),\qquad \rho_e=r(W_e)-r(W_{e-1}),\qquad \delta_e=r(W'_e)-r(W_e).
\]
Extend $W_e=0$ and
$\rho_e=\delta_e=0$ for $e\le0$. First,
\[
 \ker(L_v|W_e)=(X-a)^v W_{e-v},\qquad
 r(L_v W_e)=\sum_{j=0}^{v-1}\rho_{e-j}.
\]
Indeed vanishing requires order at least $R_i-c+v$
on each summand, so division is possible and restores
all the original conditions. At every other point
division by a unit preserves the nested constraints.

Write $h=2R_i$, $d_c=R_i-c$. Let $Z_m$ consist of the jets of
$A_e$ of length $m\ge h$ satisfying
$\pi_c f_j=0$ for $0\le j<d_c$, with $Z_0=0$ if $h=0$.
The truncation $Z_{h+n}\to Z_h$ is onto, since all conditions
refer to the first $h$ coefficients. Its kernel has rank $n\rho_e$
by the successive jet quotients of the saturated step.
On the other hand,
\[
 L_n f=0\quad(f\in Z_{h+n})
 \quad\Longleftrightarrow\quad
 \pi_c f_j=0\quad(0\le j<d_c+n,\ \text{all }c).
\]
Indeed the kernel of $J_{h+n}(A_e)\to J_n(A_e)$ contains
$T^nJ_h(A_e)$, and both have rank $h\rho_e$ by
Lemma~\ref{saturation}. On this kernel write $f=T^ng$.
The displayed conditions reduce to $\pi_c g_j=0$ for $j<d_c$,
so the kernel on $Z_{h+n}$ is precisely $T^nZ_h$.
Consequently $r(S_n(A_e))=r(Z_{h+n})-r(Z_h)=n\rho_e$.
The operation preserves inclusion, giving the asserted law.

For each $v$ there is an inclusion
\[
                   L'_v(DW_e)\subset D(L_vW_e).
\]
For the graph on $W_e$ use one variable $f\in W_e$ and auxiliary
variables $u_{jc}\in E_c$ with
$f_j-u_{jc}\in\sum_{b\ne c}E_b$, where $f_j$ denotes the Taylor
coefficient at $a$. The output at order $k$ is $\sum_c u_{d_c+k,c}$.
These are scalar conditions with the indicated subspace constraints.
The weak image of the graph lies in the new graph on $DW_e$.
Both have rank $r(W_e)$ by uniqueness of the auxiliary variables.
For a block beginning at $l$ use the same graph with the first $l$
output slots zero and the other slots those of $L_{n-l}$.
The old output lies in $S_n(A_e)$ by using $T^lf$ in the family step.
Projection of the equality of graphs gives the required inclusion
by the weak image rule.

At a block starting at offset $l$ of length $v$,
the intersection
\[
                D S_n(A_e)\cap S'_n(A'_e)
\]
contains $T^l L'_{n-l}(DW_e)$, with the initial
$l$ slots zero. This uses the graph argument on
$T^l L_{n-l}$ and $DW_e\subset W'_e$. Its next $v$
functionals have rank at least
\[
 r(L'_vW'_e)-\delta_e
     =\sum_{j=0}^{v-1}\rho_{e-j}-\delta_{e-v}.
\]
Filter the intersection by successive zero blocks
and add these lower bounds.

In its first ambient
step the codimension is therefore bounded by the
sum over blocks of
\[
 \delta_{e-v}+\sum_{j=0}^{v-1}(\rho_e-\rho_{e-j}),
\]
and in the second by the sum of
$\delta_e+\sum_{j=0}^{v-1}(\rho'_e-\rho'_{e-j})$.
Sum over $1\le e\le2R$. The two $\delta$ sums for
each block total at most $\Delta$ by
\eqref{weakinterpol}, and each sum of differences
at lag $j$ is at most $j$ by telescoping. The sum
of both codimensions divided by $n$ is exactly
the first moment distance.

Finally take blocks of length $u$ and one shorter
remainder if necessary. In rescaled weights the
bound becomes
\[
        \frac{\Delta}{q^2}\left(\frac q u+\frac q n\right)
             +\frac{u-1}{q}.
\]
Take $u=\lceil\epsilon q\rceil$, pass to the upper
limit and then let $\epsilon$ decrease to zero.
Use the uniform bound on weight differences for
the last assertion.
\end{proof}

At $\Delta=0$ on a fixed grid, passage to the
modified evaluation $\mathcal J_C$ requires one
more comparison. Apply Proposition~\ref{gradecost}
with $x=S_1Y$ and the grading flag $C^-$ to see
that transport of $\mathcal J_CY$ is equivalent
to
\[
              (Dx,DC^-)_0=(x,C^-)_0 .
\]
For a constant grading flag this holds automatically.
In the example following Lemma~\ref{weaknode} take
$a=0$ with summands $Kv,Kw$. The simultaneous top
line $K(v+w)$ maps to $Kw$, exactly the new
simultaneous top line. The last grading selects
$Kv$ in the source and $Kw$ in the target, and
$D(Kv)=Kv$. Thus the simultaneous comparison alone
does not transport either the modified or the
ordinary evaluation. The limit estimate above
also keeps positive normalized length and makes
no assertion at length one on varying grids.

The choice of opposite matters even for $D=\mathrm{id}$.
In the same example take $a=0$. The section $v+Xw$ gives
$\pi_1v+\pi_0w=v+w$ with summands $Kv,Kw$.
If one keeps $Kv$ but replaces the target complement
by $K(v+w)$, the same expression becomes $2v+w$,
since the projection of $w$ along $Kv$ is now $v+w$.
The two lines are distinct in every characteristic,
although $\Delta=0$.

Every local section of the top line has initial coefficients
$h_0v$ and $h_1v+h_0w$. The projection of $h_1v$ to either
complement is zero, so the two simultaneous images are exactly
$K(v+w)$ and $K(2v+w)$.

\subsection{Adjoining cuts to a system of equations}

\sectionopening{In the use of Proposition~\ref{weakresolution} it is
helpful to distinguish two questions. One concerns
the lift of each coordinate flag. The other concerns
equations involving arbitrarily many cuts of those flags.}

\begin{theorem}\label{adjoincuts}
Let $D$ be a weak map and $\mathcal H$ a closed system
in all powers on which $D$ preserves the finite linear
operations. Take a collection of mutually split opposite
pairs whose images are opposite. Suppose every member
of $\mathcal H$ in arity $k$ splits along the repeated
pairs in that power. Then $D$ is an embedding on the
closed system obtained from $\mathcal H$ by adjoining
all the steps of both members of every pair.

More generally take just a finite partition into common
blocks $E_i$ as in Lemma~\ref{spectralblocks}. In a finite
list of tests indexed by $j$ use
\[
 S_j=B_j(U_j\cap\ker A_j),\qquad
 S'_j=B_j(DU_j\cap\ker A_j),\qquad
 W_j=\binom{A_j}{B_j}.
\]
Assume each domain $U_j$ splits on these blocks and
each output has arity $k$. For any assignment $i\mapsto j(i)$
put
\[
 S=\bigoplus_i(S_{j(i)}\cap E_i^k),\qquad
 S'=\bigoplus_i(S'_{j(i)}\cap (DE_i)^k).
\]
Without assuming exactness on the tests one has
\[
 \begin{aligned}
 [S':DS]&\le\sum_j\big(r(A_jU_j)-r(A_j DU_j)\big),\\
 [DS:S']&\le\sum_j\big(r(W_jU_j)-r(W_j DU_j)\big).
 \end{aligned}
\]
The sums count each test once, even if its value
is used on many different blocks.
\end{theorem}
\begin{proof}
For complementary cuts $P,Q$ of one pair at a continuity
level, $DP,DQ$ are complementary by opposition.

If
$V$ in arity $l$ splits there, then
\[
        D(V\cap P^l)=DV\cap(DP)^l .
\]
Indeed the images of the two pieces lie in $DV$,
are disjoint and have total rank $r(V)$. In particular
every other cut preserved by both projections still
splits along their images. Thus the image projections
commute. Applying the identity successively gives
\[
 D(V\cap E_i^l)=DV\cap(DE_i)^l,\qquad
 DV=\bigoplus_i D(V\cap E_i^l)
\]
for every $V$ split on the blocks.

Here the identity
for $DE_i$ itself follows by intersecting the successive
cuts, taking their complementary cuts where needed.
Adjacent interval blocks in a chain are intersections
of an upper cut with a complementary cut.

Scalar equations on split domains are solved block
by block, by projection of solution vectors and then addition.
In particular $S_j,DS_j,S'_j$ split. The first loss
in the theorem is the sum over $j$ of the losses
$[S'_j:DS_j]$ restricted to the blocks assigned to $j$.
Each restricted loss is at most the corresponding
unrestricted one since the block losses are nonnegative.
Use the single-transition proof of
Proposition~\ref{weakwordloss}, which uses only
$D(U_j\cap\ker A_j)\le DU_j\cap\ker A_j$ and the
image inclusion. The other direction uses
$[DS_j:S'_j]$ and the stacked matrix.

For the embedding assertion use a finite set of cuts
first at continuity levels. Every expression in
$\mathcal H$ and these cuts has on $E_i$ the restriction
of an expression in $\mathcal H$ alone. Replace each
cut there by zero or the whole space. This works for
a shared solution vector too, since it is projected once in
each block.

The transported expression has exactly
the corresponding restrictions by the first identity
and the hypothesis on $\mathcal H$. This proves
preservation of the operations. It gives isometry by
computing intersections. At arbitrary thresholds
approach from below by continuity levels for the flag
in question. All finite expressions pass to this
limit by the auxiliary variable estimates, and the isometry
extends to the closure. Its range is closed and
contains the corresponding generators, so is the
whole generated system on that side.
\end{proof}

For instance start with the scalar subspaces tensored
with the full object. They are preserved by the image
inclusion and rank equality. After \eqref{weakprofiles}
one may therefore use the initial weak map on all
equations in any one of the coordinate systems there.

One can
also vary the coordinate system on disjoint spectral sets as in
Theorem~\ref{framecriterion}: complete the active
directions separately on each set, include the opposite
directions with the same weight functions and use orthogonality
between sets.

The resulting pairs split one another
and have opposite images. Recombination uses finite
sums of flags and their limits. This gives the actual
kernels of the Taylor functionals and their last images by
Lemma~\ref{nodeformula} for inputs so obtained, without
requiring independence of the joint weights.

Both restrictions matter. Grade a plane along $Ke_1$
with complement $Ke_2$. The opposite cuts $Ke_1,Ke_2$
survive. On the system generated by $L=K(e_1+e_2)$
alone the map preserves all scalar equations. Indeed
a presentation on copies of $L$ and the whole plane
splits on $L$ and a complement. Its equation rank and
stacked rank depend only on the two dimensions.

Use
the two loss bounds with one undivided block. But
$K(e_1+e_2)\cap Ke_2=0$ and the two images coincide.
If instead one starts only with scalar subspaces,
the complementary lines $K(e_1+e_2),Ke_2$ themselves
give a pair whose images lose opposition. In particular
the result gives no shortcut by treating the whole
projective pencil as one coordinate system.

\section{Replication of the residue flags}\label{resrep}
\sectionopening{In this section, we connect Proposition~\ref{simrep} to the rotation in
Section~\ref{spectral}. We use the signed residue
realization, the flag calculus and the spectral construction
of Sections~\ref{orderspectrum}--\ref{gradelimit}. Initially use
only standard coordinates, so that we can carry out the
argument before extending the weight functions to arbitrary uniform
observations.}

\subsection{The two flags on a coordinate}
\sectionopening{In this subsection, we construct the vector and covector flags in \eqref{initflag} from the reduced observations and verify the shear identities.}

Fix $p$ and work in the generated space $\mathcal C_p$
of Section~\ref{commonheight}. For a signed partition filtration $x$
write $\bar F_x=R_p F_x$ with scalar extension as
in Section~\ref{resfield}. Every pair $\bar F_x,\bar F_y$
has the original joint law, by \eqref{twogridpure}
at depth one. In particular the step convention is
preserved even at atoms, by continuity from below in
the threshold.

If $x,y$ have disjoint supports, then
\[
 \bar F_{x\boxplus y}
 =R_p(F_x\boxplus F_y)=\bar F_x\boxplus\bar F_y .
\]
For the first equality use the signed identity after
\eqref{signedmetric}, and for the second use the grid
of these two chains. Every partial product is itself
a signed partition filtration. Induction therefore gives this rule
on any finite list of disjoint boxes. The same argument
applies to the common translation on a single chain.
We use \eqref{experimentinvariance} for changes of the
finite coordinates. No assertion about reduction of
general sums of three subobjects is needed.

Let $E_i$ be the successive independent uniform coordinates
in $\mathbb F_p$. Write $[Z]$ for the positive flag of the
partition into fibres of $Z$. For a finite coordinate box
$I$ let $A_I=[(E_i)_{i\in I}]$ and let $A_I^-$ denote
the flag of the zero partition filtration translated down by one on
$I$. Thus the
two flags have weights $G,-G$ in the chain law. In particular
they are opposite. For $V_I=\mathbb F_p^I$ put
\[
    E(d)=\sum_{i\in I}d_iE_i,\qquad
    E|_U=(E(d))_{d\in U}\quad(U\le V_I).
\]
The initial system on nonzero vectors and covectors is
\begin{equation}\label{initflag}
    F(d)=[E(d)],\qquad
    H(\phi)=[E|_{\ker\phi}]\boxplus A_I^- .
\end{equation}
In the second expression extend the covector by zero
when enlarging $I$.

Here are the verifications. For a basis $d_i$ of $V_I$
put $T_i=E(d_i)$. The $T_i$ are again independent uniform
coordinates by invertibility. Both $A_I$ and $A_I^-$ are
fixed by the permutation of the box making this change.
By the signed product identity,
\[
 A_I=\mathop{\boxplus}_{i\in I}[T_i],\qquad
 A_I^-=\mathop{\boxplus}_{i\in I}[T_i]^-,
 \qquad H(d_i^*)=[T_i]^- .
\]
Here the superscript on $[T_i]^-$ means transport of
the negative coordinate flag by the \emph{whole} basis
change.

In the $T$ coordinates the filtration of the kernel
observation translated down by one is zero on every
factor $j\ne i$ and is the negative coordinate
filtration on factor $i$. Indeed for $-1<t\le0$ its
partition is equality in the other coordinates, for
$t\le-1$ it is equality in all coordinates, and for
$t>0$ it is the universal relation. The signed product
identity thus identifies it with $[T_i]^-$.
Adding unused coordinates cancels their pairs in the
same way. Thus \eqref{initflag}
is well defined and transforms contragrediently in
$\phi$. It also shows why a choice of complement
to $\ker\phi$ does not enter the definition.

The pairings in a basis are now
\[
 (f_i,f_j)_0=(h_i,h_j)_0=\delta_{ij}\log p,\qquad
 (f_i,h_j)_0=-\delta_{ij}\log p .
\]
Each flag is centered. Scaling a vector or covector
by a nonzero element leaves its partition unchanged.
The sums on a coordinate pair are $A_{\{i,j\}}$ and
$A_{\{i,j\}}^-$ respectively in that basis. Invariance
of both under elementary changes on the pair proves
the two shear identities of Section~\ref{orderspectrum}.
This gives the initial system for the spectral construction.

\subsection{A common model at weight one}
\sectionopening{In this subsection, we realize the normalized sums in \eqref{unitmatch} by two embeddings of a common system at weight one.}

Choose disjoint infinite subsequences of coordinates,
one for each $\alpha$ in a finite index set. On a second
copy of the ambient model choose disjoint subsequences
indexed by $(\alpha,h)$, $1\le h\le q_\alpha$, with
$q_\alpha$ positive integers. Use matching orders on
the subsequences. Denote the restrictions of the initial
system by $X^\alpha,X^{\alpha h}$, using zero extension
on the dual indices. For either component $C=F,H$ consider
the correspondence
\begin{equation}\label{unitmatch}
 C_{X^\alpha}(v)\quad\longleftrightarrow\quad
 q_\alpha^{-1/2}\mathop{\boxplus}_{h=1}^{q_\alpha}
                  C_{X^{\alpha h}}(v).
\end{equation}
The same correspondence holds for all indices in a
single pair of rank-preserving embeddings.

Indeed take any finite list of the left members. Choose
one sufficiently large finite box on each subsequence.
Both types of flags come from signed partition filtrations on that
box by \eqref{initflag} and the translation calculation.
In \eqref{reptest} take the partition filtrations in output coordinate $i$ to be
zero except in the column of its subsequence. The right
members are exactly the copied partition filtrations by the signed
product identity. Append zero partition filtrations as needed.

Here the passage from \eqref{reptest} to step ranks
uses the local precision formula \eqref{precision}.
The derivative in \eqref{recoverstep} recovers global
ranks only. To give the local argument, take $k$ partition filtrations
$x_i$ on the left, thresholds $b_i$ and an integral
lift $M$ of an $r$ by $k$ matrix over $\mathbb F_p$.
For $\xi>0$ put
\[
 A_i=p^{\xi b_i}N_p(\xi x_i),\qquad
 D_i(\xi)=((A_i\cap O)+pO)/pO .
\]

In the space of outputs at precision one this is the
intersection of the image of the tag $(\xi x_i,-\xi b_i)$
with the image of $(0,0)$. Indeed the two images are
represented by $A_i+pO$ and $O$ by Section~\ref{localmodel},
and $(A_i+pO)\cap O=(A_i\cap O)+pO$ by modularity.
Write $l$ for the list of these $k$ variable tags
followed by $k$ copies of $(0,0)$ and $\mathbf1_j$
for the list of $j$ unit precisions. Then
\begin{equation}\label{replicasteps}
\begin{aligned}
 r\big(\bar M\textstyle\prod_i D_i(\xi)\big)
 &=R\left(\mathbf1_{k+r},l,
          \begin{pmatrix} I&-I\\0&M\end{pmatrix}\right)
   -R\left(\mathbf1_k,l,\begin{pmatrix}I&-I\end{pmatrix}\right).
\end{aligned}
\end{equation}
In fact the projection onto the first $k$ components
has kernel given by the outputs $Mz$ with $u=z$
at precision one, where $u$ ranges over the first
tags and $z$ over the last. This proves the formula
by rank subtraction.

The common dilation $\xi$ commutes with forming
the copied partition filtrations. Hence both terms on the right
agree for the two lists by \eqref{reptest}, including
the identity columns appended in \eqref{precision}.
Here $J_p$ in \eqref{precision} denotes the limiting $J_p^*$
of \eqref{reptest}. For each subsequence we use the same renaming
on the union of the supports of all its columns, including repeated
columns. The extra zero columns are fixed and every shift is unchanged.
Thus this equality applies at arbitrary fixed output precisions.

By \eqref{liftlimit} and $F_{x_i}(b_i)^\circ\subset A_i\cap O$,
\[
 \lim_{\xi\to\infty}
 \delta\big(D_i(\xi),R_p(F_{x_i}(b_i))\big)=0 .
\]
Take this limit at the fixed precision one. Products
and matrix images are continuous for $\delta$, giving
equality of all the desired ranks over $\mathbb F_p$.
For each matrix over $\overline{\mathbb F}_p$ choose
a finite field containing its coefficients. Use the
regular representation of Section~\ref{fieldextension} on
the descended steps, repeating each step in the field
basis and dividing the rank by the extension degree.
This gives the same equality over the algebraic closure.

The calculation also gives a compatibility across
precisions which is useful when taking several
reductions. Let $\mathcal X$ be the list of original
partition filtrations, closed under dilations and including zero,
and $\mathcal X'$ the corresponding copied list.

For a fixed $p$ and every finite interval $O_a/O_e$
the substitution induces an isometry on the closures
of the systems generated there by these tags.
Indeed \eqref{precision} gives equal ranks for every
matrix with these variable tags and arbitrary coordinate
precisions. More explicitly, choose a common precision
$E$ at least as large as all the output and equation precisions.
Represent the $i$th output $X_i u$ modulo $O_{e_i}$ by
$z_i\in O_{a_i}$ satisfying
\[
 z_i-X_i u=v_i\pmod{O_E},\qquad v_i\in O_{e_i}.
\]
For an equation at depth $d$ use $z_i=0$ and $v_i\in O_d$.
Use the same variable at every occurrence of an unknown
and separate error variables for the congruences. All
these auxiliary tags are fixed under copying. Formula
\eqref{presdimension} gives equality of the lengths of
the resulting images in the common interval. Passing to
the indicated output quotients subtracts the same length
$\sum_i(E-e_i)$, since changing $z_i$ by any element of
$O_{e_i}$ merely changes $v_i$ by that element. The same
argument applies to joint presentations, hence to the rank
distance and its completion.

For $a\le d\le e$ the graph of projection to $O_a/O_d$
is given by equality at precision $d$. Its transport
is therefore the same graph. The isometries commute
also with shifts, which merely change $h$ and $d$ in
\eqref{precision}. Consequently they take the family
of projections of $F_x(b)^\circ$ to those of the
corresponding pure step, by the argument of
\eqref{replicasteps} at every precision $m>0$.
For any finite system of equations on these steps
first solve at $n\ge m$, then project to $m$ and let
$n\to\infty$ as in Section~\ref{satproof}.

The isometry
preserves this decreasing limit. It preserves saturation
as well by \eqref{incsat} and the increasing limit
of the shifted intersections. Thus it takes the pure
lift of a rational word on the list to the pure lift
of the substituted word by \eqref{rowpresentation}.
This argument uses only the generated intervals and
does not require a permutation of the original box
realizing the replication.

Take the generated model on the left. Map each finite
expression in steps to the corresponding expression
on the right. Its dimension is preserved by the
presentation formula \eqref{rowpresentation}, since
both ranks in the difference are preserved.

Applying
this also to intersections proves preservation of the
dimension distance. Hence the map is well defined and
extends to the closure in each arity. The two embeddings
$i,j$ are inclusion and this extension. No choice of embeddings depending
on a subsequent weight function is involved.

One may adjoin to the source generators all signed steps
on a fixed finite box $J$ disjoint from the chosen
subsequences on both sides. Give this box multiplicity
one in \eqref{reptest} and use the identity on $J$.
Apply the same rank difference to the joint list of
variables, keeping every repeated occurrence of each
variable in its original column. The two embeddings then
agree on every expression generated on $J$, and by
continuity on its closure in every arity.

\subsection{Rotation of the spectral measure under replication}
\sectionopening{We compute the spectral measure of the normalized sum \eqref{rotatedsum} before establishing rotation invariance.}

Restrict the resolved system $X_\gamma$ to the same
subsequences. For fixed $\alpha$ abbreviate $q=q_\alpha$,
$c=\sqrt q$. Form the system
\begin{equation}\label{rotatedsum}
       Y_\gamma=c^{-1}\sum_{h=1}^q
                          X^{\alpha h}_{\gamma\circ R_c}
\end{equation}
with addition of systems as in Section~\ref{orderspectrum}.
Use simultaneous changes of basis in the $q$ copies.

\additionalresult
\begin{lemma}[Spectral measure of the replicated system]\label{replicatedmeasure}
The systems $Y_\gamma$ form a resolution with measure
$(R_c)_*m$. In particular
\[
 (Y_\gamma,Y_\eta)=\int\gamma\eta\,\dd(R_c)_*m .
\]
\end{lemma}
\begin{proof}
The different summands split orthogonally. Indeed for
any basis on each copy use the union of the bases,
and apply the cross-coordinate identities for compatible
weight functions. This proves the basis identities for the sum,
including the shears by applying them in each copy.
Consequently
\[
 (Y_\gamma,Y_\eta)
 =\frac q{c^2}\int(\gamma\circ R_c)(\eta\circ R_c)\,\dd m
 =\int\gamma\eta\,\dd (R_c)_*m .
\]
For $\gamma(u)=u1_U(u)$ the weight function in each copy,
including its scalar multiplier, is
\[
 c^{-1}R_c(u)1_U(R_c(u))
     =u p^{-\lfloor\log_p(cu)\rfloor}1_{R_c^{-1}U}(u).
\]
Split by the value of the floor. Each piece is extremal
by the integral power rule. The pieces and copies
recombine orthogonally, so $Y_{u1_U}$ is extremal.
This gives the resolution
with measure $(R_c)_*m$.
\end{proof}\endgroup

\subsection{Reading the measure from the interpolation norms}
\label{readmeasure}
\sectionopening{In this subsection, we give an alternative determination of the measure
before matching any nonconstant weight functions. This also
checks the factor $1/2$ in \eqref{absolutenorm}~(\S\ref{recoverflags}).}

\begin{lemma}\label{measurefromnorm}
Put $P=\log p$, $a=p+1$ and let $\mu$ be the image
of $m$ by $\log$ on the circle $\R/P\Z$. For the
system $X=X_1$ set
\[
          H(t)=2\e^{-2t}S(\e^t X)^2 .
\]
Then $H$ is continuous and periodic of period $P$.
Writing $\partial=d/dt$ in the sense of distributions
on the circle, we have
\begin{equation}\label{invertmeasure}
  (1+\partial)(2+\partial)H
   =2a^2|X|^2\,\dd t-4(p^2-1)\mu .
\end{equation}

In particular the norms $S(\ell X)$ for $1\le\ell<p$
determine the entire spectral measure.
\end{lemma}
\begin{proof}
For $0\le x<P$ put $k(x)=(a-2\e^x)^2$ and extend
periodically. Its two endpoint values are $(p-1)^2$.
For $u=\e^x$ the ratio $r_{\e^t}(u)/\e^t$ is the
exponential of the representative of $x-t$ in $[0,P)$.
Thus \eqref{absolutenorm} for a constant weight function gives
\[
              H(t)=\int k(x-t)\,\dd\mu(x).
\]

This proves continuity even for a measure with atoms.
Away from zero $(1-\partial)(2-\partial)k=2a^2$.
The first derivative has jump
\[
   k'(0+)-k'(P-)=(-4a+8)-(-4ap+8p^2)=-4(p^2-1).
\]
Integrating by parts twice on $(0,P)$ gives precisely
this multiple of the point mass at zero in the second
derivative. The sign changes on the first derivatives
under $t\mapsto x-t$. Integrate the translated identity
against $\mu$ and use $\mu(\R/P\Z)=|X|^2$.
Even without prescribing the total mass one recovers it from
\[
 \int_0^P H(t)\,\dd t
 = |X|^2\int_0^P k(x)\,\dd x
 = |X|^2\big(a^2P-2(p^2-1)\big),
\]
where the integral of the continuous nonnegative function $k$
is positive.

\end{proof}

Now \eqref{unitmatch} and the two embeddings give
$S(\ell X^\alpha)=S(\ell Y_1)$ for every $\ell>0$.
Indeed at each integral approximation the two systems
have the same ranks of the Taylor constraints, since
the centered input directions use only the two matched
coordinate flags. Pass to real weights by Section~\ref{realinterp}.
Apply Lemma~\ref{measurefromnorm} to these two systems.
Their total masses agree, so
\[
           m=(R_{\sqrt q})_*m .
\]
Choosing $q=2$ for odd $p$ and $q=3$ for $p=2$ now gives
\eqref{logmeasure} by Lemma~\ref{rotationmeasure}.

In particular, in the initial
scalar system one obtains the exact identity
\begin{equation}\label{initialnorm}
 S(\ell X)^2
   =\frac{\ell^2}{2}\big((p+1)^2\log p-2(p^2-1)\big)
                        \qquad(\ell>0).
\end{equation}
Indeed integrate $k$ over one period. The continuous
scaling in \eqref{initialnorm} is a consequence of
the measure calculation for this system. The
general pullback rule only uses powers of $p$.

\proofstep{Determining the measure before lifting weight functions}
In the initial scalar construction we can establish
regularity of every positive scale already on the target
of the first weak map. It suffices to compare one norm
per replication degree.

\begin{proposition}\label{earlymeasure}
Let $D$ be an equivariant weak map taking the basis pairs
of $X^0$ to those of a resolved system $X$ of mass
$|X|^2=\log p$. Assume the plane and grading rules
used for \eqref{sourceequals}. Write $Y^0_q$ for the sum
of $q$ disjoint coordinate copies of $X^0$ divided by
$\sqrt q$, with the simultaneous linear action. Put
$P=\log p$ and $H(t)=2\e^{-2t}S(\e^t X)^2$. For $n\ge1$
we have
\[
 \sup_{t\in\R}|H(t)-H(0)|\le
 2\max_{p^{2n-2}\le q\le p^{2n}}
           |S(Y^0_q)^2-S(X^0)^2|
       +2p(p-1)P\,p^{2-2n}.
\]

In particular $S(Y^0_q)\to S(X^0)$ suffices for
\eqref{logmeasure} on the target. No resolution of
$X^0$ is assumed here.
\end{proposition}
\begin{proof}
For fixed finite $q$, extend a finitary change of basis to each
of the $q$ subsequences simultaneously and by the identity elsewhere.
This defines an action of the same finitary group, and $D$ still
intertwines the two actions. In each summand a finite permutation
identifies the two distinguished coordinates of the restricted
pencil with those of the original pencil, so its interpolation norm
is unchanged. Distinct summands have vanishing cross pairings
in the union of the bases. This verifies the action and compatibility
conditions for the use of \eqref{sourceequals} with the diagonal action.

Thus $D$ preserves their sums. Indeed
the mutual distances are unchanged, so midpoints
are preserved, and the same argument applies to
successive partial sums by the basis pairings.
Consequently $DY^0_q$ is the unit member of
\eqref{rotatedsum} formed in the target. By
Lemma~\ref{replicatedmeasure} its resolution has
measure $(R_{\sqrt q})_*m$. This calculation uses
no identities for weight functions in the source.

Apply \eqref{sourceequals} with constant weight function one,
first to $X^0$ and then to $Y^0_q$ with the restricted
action and this target resolution. In each case take
the source test system to be the source coordinate system itself.
By the formula for $k$ in Lemma~\ref{measurefromnorm},
\[
 2 S(X^0)^2=H(0),\qquad
 2 S(Y^0_q)^2=\int k(x+\tfrac12\log q)\,\dd\mu(x)
                         =H(-\tfrac12\log q).
\]
The periodic function $k$ is $4p(p-1)$-Lipschitz,
by its derivative between the joins and continuity
there.

Thus $H$ is $4p(p-1)P$-Lipschitz. For
$0\le t\le P$ choose $q=\lceil\exp(2nP-2t)\rceil$.
Then
\[
       0\le\tfrac12\log q-(nP-t)
                        \le\tfrac12 p^{2-2n}.
\]
This proves the estimate by periodicity. If $H$ is
constant, \eqref{invertmeasure} makes $\mu$ a constant
multiple of length. Its mass and the period both
equal $P$, giving the assertion.
\end{proof}

For \eqref{initflag}, \eqref{replicasteps} and
\eqref{unitmatch} already give equality of these
source norms. Indeed the centered inputs use two
matched coordinate flags at each node. The common model
preserves the ranks of the section equations on
every finite mesh, and the error in the norm is
bounded by the sum of the mesh errors.

Restricting
the first system to one subsequence does not change
its norm, since a finite permutation matches the
two coordinates used in the interpolation. This
argument uses the embeddings for the unit systems
in the source and only the norm comparisons for $D$.

In fact a single replication degree suffices for this
last application. Use $q=2$ for odd $p$ and $q=3$ for
$p=2$. For any $\ell>0$, take in \eqref{sourceequals}
the source systems $\ell X^0$ and $\ell Y^0_q$ in
the two respective comparisons. These are compatible
with their unit systems by dilation. Their target
weight functions in the respective resolutions are the same
constant $\ell$. Thus, for $t=\log\ell$,
\begin{equation}\label{onereplicanorm}
 H(t)=2\ell^{-2}S(\ell X^0)^2
     =2\ell^{-2}S(\ell Y^0_q)^2
     =H(t-\tfrac12\log q).
\end{equation}
The middle equality uses \eqref{unitmatch} at the
scaled inputs, the last uses \eqref{rotatedsum} in
the target. As $\log q/(2\log p)$ is irrational,
continuity gives $H(t)=H(0)$.

We give a direct calculation of the interval masses
needed for the lifts. For $1\le s\le p$ and $1\le u<p$
put $r_s(u)=u+(p-1)u1_{u<s}$ and
\[
 M(s)=\int r_s\,\dd m,\qquad
 G(s)=\int(r_s^2-asr_s)\,\dd m
     =\frac{s^2}{4}\big(H(\log s)-a^2P\big),\qquad a=p+1 .
\]
Here $P=\log p$. Between $s<t$ only the representatives
in $[s,t)$ change. Hence
\begin{align*}
 G(s)-G(t)-a(t-s)M(s)
   &=(p^2-1)\int_{[s,t)}u(t-u)\,\dd m(u),\\
 a(t-s)M(t)-G(s)+G(t)
   &=(p^2-1)\int_{[s,t)}u(u-s)\,\dd m(u).
\end{align*}
Both integrals are nonnegative. With
$\lambda=(a^2P-H(0))/(2a)$ this gives
\[
 M(s)\le\frac{G(s)-G(t)}{a(t-s)}
       =\lambda\,\frac{s+t}{2}\le M(t).
\]
Taking chords from both sides yields $M(s)=\lambda s$
in the interior. At the ends $M(1)\le\lambda$ and
$M(p)\ge p\lambda$, so $M(p)=pM(1)$ forces equality
at both.

Thus
\begin{equation}\label{chordmass}
 (p-1)\int_{[s,t)} u\,\dd m(u)=M(t)-M(s)=\lambda(t-s)
                    \qquad(1\le s<t\le p).
\end{equation}
The half-open intervals determine the measure on
$[1,p)$, including any mass at $1$. Dividing by $u$
and using $m([1,p))=P$ gives $\lambda=p-1$ and
$\dd m=\dd u/u$ in the target.

In particular all $\ell>0$ are regular when applying
Proposition~\ref{weakresolution} to this source.
For any two selected lifts in its common extension,
$s<t\le ps$, one has
\[
  |P_t-P_s|^2=\int_1^p(r_t-r_s)^2\,\frac{\dd u}{u}
           =\frac{(p-1)^2}{2}(t^2-s^2).
\]
Indeed $r_s$ carries logarithmic measure onto
$[s,ps)$ with the same density, and the change is
$(p-1)r_s$ on $s\le r_s<t$ and zero elsewhere.
The first equality uses preservation of the two
basis pairings after the lifts have been constructed.
The estimate on $H$ alone gives no transport of a
kernel at an original node.

\subsection{Matching the individual flags}
\sectionopening{In this subsection, we extend \eqref{unitmatch} to the individual spectral flags and deduce the rotation invariance needed for \eqref{logmeasure}~(\S\ref{spectral}).}

We still need the correspondence of flags for
the conditional moments. In the product of the two
ambient flag spaces put
\[
             \mathcal K=\{(i z,j z):z\text{ a flag
                                      of the common model}\}.
\]
It is closed by isometry and completeness and stable
under dilation and componentwise $\boxplus$.
By \eqref{unitmatch} it contains corresponding basis
components of $X^\alpha_1,Y_1$ and hence corresponding
centered directions. Interpolation commutes with both
embeddings. Thus for every $\ell>0$ it contains the
corresponding evaluations of the interpolations of
the two systems scaled by $\ell$. Apply
\eqref{absoluteeval} on each side. The weight function produced
on both sides is the same function $|a\ell-2r_\ell|$.

Apply Lemma~\ref{twoscales}
in the product, using $m+(R_c)_*m$ for the final
approximation. Indeed the squared product distance of
two signed weight functions on a pair of nodes is half their
squared distance for this sum measure. Thus all
corresponding centered weight functions belong to $\mathcal K$.
Perform the calculation in every coordinate system, and average
over the second coordinate as in Section~\ref{recoverflags}.

Indeed on the planes spanned by $e_i,e_j$ the doubled
direction at $e_i$ is $f_i\boxplus h_j$ for the chosen
weight function. For $n$ distinct indices $j\ne i$
the average of these doubled directions is
$f_i\boxplus n^{-1}\mathop{\boxplus}_j h_j$,
at distance $|X^\alpha_\gamma|/\sqrt n$ from $f_i$ on
the left and $|Y_\gamma|/\sqrt n$ on the right.
Interchanging the two indices recovers $h_i$.

This proves \eqref{unitmatch} with $X^\alpha$ replaced
by $X^\alpha_\gamma$ and the entire right side replaced
by $C_{Y_\gamma}(v)$ for every bounded nonnegative
measurable $\gamma$. Fix a basis on each subsequence.
For those bases all the lifted coordinate pairs, with
arbitrary weight functions on the individual coordinates,
split along one another. Indeed they do so in the
first embedding and pairings are preserved. This
assertion concerns one choice of the bases at a time.

Taking just one first coordinate and comparing squared
norms now gives
\[
             \int\gamma^2\,\dd m
                  =\int(\gamma\circ R_{\sqrt q})^2\,\dd m .
\]
In particular any prime $q\ne p$ proves the hypothesis
of the rotation argument giving \eqref{logmeasure}.
For $q=p^{4N}$ the comparison preserves every weight function
without change of variable, for all $\alpha$ at once.

\subsection{Using only planes transverse to a finite block}
\sectionopening{In this subsection, we restrict to planes transverse to a fixed finite block to obtain \eqref{repgeneral} for jointly uniform observations.}

We give the support argument needed to use the preceding
comparison after a nonlinear permutation. Let a closed cone
$\mathcal C$ be stable under $\boxplus$ and under evaluation
of interpolation on the projective line. Fix a finite initial
block $I$ and call the remaining coordinates the tail.
Suppose
\begin{equation}\label{taildata}
 F(d)\in\mathcal C\quad(d\notin V_I),\qquad
 H(\phi)\in\mathcal C\quad(\phi\ne0,\ \phi|_{V_I}=0).
\end{equation}

Then for every bounded measurable $\gamma\ge0$,
\begin{equation}\label{tailresult}
 F_{X_\gamma}(d)\in\mathcal C\quad(d\ne0),\qquad
 H_{X_\gamma}(\phi)\in\mathcal C
                         \quad(\phi\ne0,\ \phi|_{V_I}=0).
\end{equation}
Indeed complete the basis on $I$ by any basis projecting
to a basis of the tail, using finite changes. In each
two-plane of the added vectors the entire pencil and its
dual meet the conditions in \eqref{taildata}.

Apply
Section~\ref{recoverflags} to this plane and recover its basis
components by varying the second index among the added
vectors. Any $d\notin V_I$ can occur in such a basis,
and every nonzero tail covector can occur in its dual.
For $0\ne d\in V_I$ choose a tail index $j$. Suppress
the weight function subscript in the calculation
\[
      (F(d+e_j)\boxplus F(e_j))\boxplus H(e_j^*)
       =(F(d)\boxplus F(e_j))\boxplus H(e_j^*)=F(d).
\]

The first equality is the shear rule and the second is
cancellation in the basis beginning with $d,e_j$. This
proves \eqref{tailresult}. The proof also works for the
graph of a permutation or for corresponding components
in two models.

Fix a standard scalar $E_0$. Let $g$ be a permutation
of a finite box which fixes $E_0$ as a function. Restrict
the system to $E_0$ followed by infinitely many fresh
coordinates outside that box. In this restricted system
$g$ fixes every vector flag of weight one and every
covector flag of weight one supported in the tail.
Indeed for every finite vector $d$ in this restriction,
$E(d)=d_0E_0+\sum_{i>0}d_iE_i$ is fixed as a function.
For a nonzero covector vanishing at $e_0$, the kernel
contains the $e_0$ direction. In \eqref{initflag} its
positive term therefore includes $[E_0]$, which cancels
the negative $E_0$ term on the same product.
The remaining expression is supported entirely on the fresh
coordinates. The permutation acts on their complement alone
and hence fixes this signed expression. We do not use
fixedness of the covector dual to $e_0$.

Take for
$\mathcal C$ the fixed set of $g$ and $I=\{0\}$. The
restricted weight functions agree with those of the full system
on these indices, by the paired generation argument at
$q=1$ with identical unit components. Thus $g$ fixes
$F_{X_\gamma}(e_0)$.

For an arbitrary uniform scalar $E$ on a finite box,
match the fibres of $E_0$ to those of $E$ after passing
to a common box. Transport $F_{X_\gamma}(e_0)$ by this
permutation and denote the result by $X_\gamma(E)$.
The stabilizer calculation proves independence of the
matching and equivariance. A linear change of basis gives
$X_\gamma(E(d))=F_{X_\gamma}(d)$ for $d\ne0$. For a
jointly uniform tuple match the fibres of the entire
tuple simultaneously. Performing this separately on the
two sides of \eqref{rotatedsum} gives
\begin{equation}\label{repgeneral}
 X_\gamma(E_\alpha)\quad\longleftrightarrow\quad
 q_\alpha^{-1/2}\mathop{\boxplus}_{h=1}^{q_\alpha}
 X_{\gamma\circ R_{\sqrt{q_\alpha}}}(E'_{\alpha h})
\end{equation}
in the same sense of two embeddings, whenever each of
the two tuples is jointly uniform. There is no joint
hypothesis between the two tuples.

\section{Two conditional moments of the rank weights}\label{rankmom}
\sectionopening{In this section, we work in the residue model generated by signed steps,
with the metric and interpolation rules above. Write
$r$ for rank, $r(\top)=1$, and $1_S$ for the flag with
weight one on $S$ and zero on its quotient.
Call a flag local if it is fixed by all finite
permutations of the product alphabet preserving the
values on some finite coordinate block. The block can
be enlarged. Steps, their joins and meets, and sums
of finitely many such flags are local with a common
enlarged block.
Proposition~\ref{frameconditioning} treats several weight functions in a common basis.}

\Needspace{12\baselineskip}

\subsection{Rank factorization for one original step}
\sectionopening{Proposition~\ref{disjointstepfactor} gives the product formula for one original step and an arbitrary generated subspace on disjoint coordinates.}

\additionalresult
\begin{proposition}[An original step on disjoint coordinates]\label{disjointstepfactor}
If $A$ is a signed
observation flag supported on a finite box $J$ and
$S$ is generated in arity $k$ by steps supported off
$J$, then
\begin{equation}\label{oneprod}
       r(S\cap A(t)^{\oplus k})=r(S)r(A(t)).
\end{equation}
The generating equations may have arbitrary coefficients
in the residue field.
\end{proposition}
\begin{proof}
We average first with the whole flag $A$ and then with
its centered step at $t$.

First, for two original flags $A,B$ on disjoint boxes
their two-flag law is a product. In fact for $s,t>0$
the law of $sA\boxplus tB$ is centered Gaussian of
variance $s^2\|A\|^2+t^2\|B\|^2$ by the signed product
identity and entropy on the product. Thus the joint
moment generating function on the positive quadrant
is the product of the marginal ones. The Gaussian
marginals give absolute exponential moments in both
variables by Cauchy--Schwarz. Analytic continuation in
each variable gives the assertion, including zero
variances.

For a centered flag $D$ put
\[
        b_D(S)=(D^{\oplus k},1_S)_0 .
\]
This is supermodular in $S$, by the inclusion
$(U\cap S)+(U\cap T)\subset U\cap(S+T)$ applied at
each step $U$ of $D^{\oplus k}$ and integration.
Translations add a multiple of the modular function
$r(S)$. If $D$ has copies $D_i$ on arbitrarily many
fresh disjoint boxes with
$\|\boxplus_{i=1}^nD_i\|=O(\sqrt n)$, then
\begin{equation}\label{wordnonpos}
                   b_D(S)\le0
\end{equation}
for any finite expression $S$ off its box. Indeed
exchange the box with fresh copies by permutations on
the complement of the support of the expression alone.
These act identically on each fibre of that support,
so even the signed generators are fixed. Superadditivity gives
\[
 n b_D(S)\le b_{\boxplus_{i=1}^n D_i}(S)
       \le\sqrt{k r(S)}\,\|\mathop{\boxplus}_{i=1}^nD_i\| .
\]
Use successive sums in the same order throughout.

If in addition $b_D$ vanishes on each generating step
off the box, it vanishes on all finite expressions
there. It vanishes on full spaces and on scalar
linear subspaces tensored with the full space by a
basis change. Direct sums add the values. For two
zero values, supermodularity and \eqref{wordnonpos}
force zero on both sum and intersection.

To take
a linear image, intersect the graph of the matrix
with the constraint on its input, add the full input
space, and intersect with the output space. This
proves vanishing on \eqref{rowpresentation}. Approximation
extends it to the closure, by continuity of the pairing.

Apply this first with $D=A$. The norm condition follows
from the signed product formula and vanishing on the
generators from the two-flag law. Consequently
$(A,Y)_0=0$ for every flag $Y$ with steps generated off
$J$, by integration. This includes $Y\boxplus Z$ for
two such flags. Write $U=A(t)$ and
$D_t=1_U-r(U)1_\top$. We have
\begin{equation}\label{stepexact}
 (D_t,Y\boxplus Z)_0=(D_t,Y)_0+(D_t,Z)_0 .
\end{equation}
Indeed the difference is nonnegative by superadditivity
and additivity of degree. Its integral in $t$ is the
corresponding difference with $A$ in place of $D_t$,
hence zero. For this integral first clip $A$ to $[-R,R]$
and let $R\to\infty$ in quadratic distance. Left
continuity then gives equality at every $t$.

Now copies of $D_t$ on disjoint boxes are pairwise
orthogonal by the two-flag law. By \eqref{stepexact}
each new copy pairs to zero with the sum of all
previous copies. The successive sum therefore has
squared norm $n\|D_t\|^2$. Apply the vanishing argument
a second time with $D=D_t$, using again the two-flag
law on generators. Since
\[
 b_{D_t}(S)=r(S\cap U^{\oplus k})-r(S)r(U),
\]
we obtain \eqref{oneprod}.
\end{proof}\endgroup

It suffices that for every finite block $K$ disjoint from $J$
there be a copy $J'$ outside $J\cup K$ such that the exchange
of $J,J'$ fixing the remaining coordinates fixes $S$.
Indeed take $K$ to contain the part outside $J$ of the support
of a finite approximant. The exchange moves this approximant
off $J$ without changing its error.
In particular this applies to a local $S$ fixed over a block disjoint from $J$.

\proofstep{A step against a subspace of the entire residue space}
In the model constructed from \eqref{precision}, the same
product formula holds with $S$ in the full extended
residue space $\mathcal D_p$ of Section~\ref{commonheight} if $S$
is fixed over a block disjoint from $J$. In particular one
may take a reduction of a rational word there. We prove
this without assuming that such a reduction is generated
by the reduced steps.

Write $P=F_x(t)^\circ$ for the pure lift of the original
step giving $U=A(t)$, and put $a=r(U)$. Denote the image
of $P$ in $O/O_m$ by $P_m$, and length there by $\ell$,
so $\ell(P_m)=ma$. In an interval use the closed system
given by finite presentations whose variable tags are
supported off $J$. We claim that in this system
\begin{equation}\label{layerproduct}
 \ell(S\cap P_m^{\oplus k})=a\ell(S)
              \qquad(S\le (O/O_m)^k,\ m>0).
\end{equation}

First let $m$ be a positive integer and $S$ have finite
support off $J$. Write $S_j$ for the image of
$S\cap(O_j/O_m)^k$ in $(O_j/O_{j+1})^k$, translated to
depth one, for $0\le j<m$. We have
\[
 r(S_j\cap U^{\oplus k})\le a r(S_j).
\]
Indeed $S_j$ is fixed by the exchanges with fresh copies
of $J$. The upper bound \eqref{wordnonpos} with $D_t$
uses just this fact and the norm of the sum of the copies.
This norm is the same in the whole residue space, since the sums
use the same finite rank operations. Thus the upper bound
does not require $S_j$ to be generated by reduced steps.
Purity gives $P\cap O_j=p^jP$, so the $j$th layer of
$S\cap P_m^{\oplus k}$ lies in $S_j\cap U^{\oplus k}$.
Consequently
\begin{equation}\label{layerchain}
 \ell(S\cap P_m^{\oplus k})\le
 \sum_{j<m}r(S_j\cap U^{\oplus k})\le a\ell(S).
\end{equation}

Call the difference of the left and right sides of
\eqref{layerproduct} $b(S)$. It is supermodular and
additive on products. Hence if it vanishes on $S,T$,
it vanishes on both their sum and intersection by
\eqref{layerchain}. Graphs of integral matrices have
$b=0$, since on the graph membership in the indicated
power of $P_m$ is equivalent to membership on the
input coordinates. Thus the zero class is closed under
matrix images and restricted inverse images by the
graph argument above. Moreover
\[
 (S+T)\cap P_m^{\oplus k}
       =(S\cap P_m^{\oplus k})+(T\cap P_m^{\oplus k})
                \qquad(b(S)=b(T)=0)
\]
by inclusion and equality of lengths.

The standard floors and every shifted pure step off
$J$ have $b=0$. Indeed for $Q=F_y(v)^\circ$ with $y$
off $J$, and $0\le c<m$ real, one has
\[
 P_m\cap p^cQ_{m-c}
     =p^c(P_{m-c}\cap Q_{m-c}),\qquad
 \ell(P_m\cap p^cQ_{m-c})=(m-c)a\,r(F_y(v)).
\]
The first identity follows by intersecting $P_m$ with
$O_c/O_m$ first. For the second use \eqref{twogridpure}
and the product law on disjoint boxes. One can equally
use the inclusion of the pure lift of the rational
intersection for the lower bound and \eqref{layerchain}
for the upper bound. Take $Q=O$ for the floors.

We verify that these operations suffice. Translate a
bounded calculation to have lower endpoint zero, and
choose an integer $m$ beyond all its upper endpoints.
By \eqref{rayrep} the input from a tag $(y,h)$ in
this box is obtained from
\[
 O\cap p^{-h}N_p(y)=\bigvee_{v\le-h}
                   p^{-h-v}F_y(v)^\circ .
\]
In fact a finite sum in \eqref{rayrep} can always include
the term at $v=-h$. The terms with $v>-h$ together
lie in $p^{-c}F_y(-h)^\circ$ for $c$ sufficiently large.
By purity their sum meets $O$ inside $F_y(-h)^\circ$,
already present. Apply modularity with the remaining
terms, then take the increasing limit in the bounded
interval. This proves the formula modulo $O_m$ for
every $m$. Terms of shift at least $m$ have zero image
there. Hence the input has $b=0$ by the preceding
calculation and continuity.

Use the equation and projection rules with error
variables in the standard floors to impose the different
precisions. On passing from a numerator $S$ to $S/B$
with a standard denominator, the intersection length
in the section is
\[
 \ell(S\cap P_m^{\oplus k})-\ell(B\cap P_m^{\oplus k})
        =a\big(\ell(S)-\ell(B)\big)
\]
by modularity. In a translated interval $O_c/O_e$
the testing object is $p^cP_{e-c}$ by purity, so this
also gives the assertion at nonintegral depths.

For unbounded inputs $Y_i=p^{-h_i}N_p(y_i)$ first
restrict to $Y_i\cap O_{-b}$, with $b$ increasing.
In each of the two ranks of \eqref{presdimension} the
loss is at most $\sum_i[Y_i:O_{-b}]$, tending to zero
by finite directed distance to $O$. The projected
outputs are nested, so convergence of lengths gives
convergence in the rank metric. Take the closure at
the given output depth. This proves \eqref{layerproduct}.
In particular equality holds in each layer of
\eqref{layerchain}, even when $S$ is not pure.

At depth one, extend scalars first to a finite field.
In the expanded coordinates the original step is a
product of copies of $U$. Divide \eqref{layerproduct}
by the extension degree and pass to the completion as
in \eqref{frobregular}. For any $S$ fixed over a disjoint
block, move the supports of its finite approximants
off $J$ by exchanges fixing that block. The errors are
unchanged. We have therefore proved \eqref{oneprod}
for this $S$ in $\mathcal D_p$. For example, at any
unramified embedding and any global word $V$ on the
other block,
\begin{equation}\label{retainedreduction}
 r(R_\iota V\cap U^{\oplus k})=a\,r_L(V) .
\end{equation}
Here we used only rank preservation for $V$. Reduction
of an arbitrary intersection could give a proper
subspace of the intersection of the reductions.

\subsection{Local tests and a zero conditional mean}
\sectionopening{In this subsection, we use the local pairing inequality \eqref{locposres} to prove the vanishing of the conditional first moment.}

For a local flag $z$ we claim
\begin{equation}\label{locposres}
                (X_\gamma(E),z)_0\ge0
\end{equation}
for any uniform scalar $E$. To see this first permute
a finite box to make $E$ a standard coordinate. Enlarge
the block fixing $z$ to include this box and call the
initial block $I$. The closed cone of $x$ with
$(x,z)_0\ge0$ is stable under addition and dilation.

It is also stable under the evaluations used in
\eqref{taildata}. Indeed for data $x_s$ and interpolant
$\mathcal B$ the constant test gives
\[
       \sum_s(z,x_s)_0\le[\underline z,\mathcal B]
                          \le(z,\mathcal B_t)_0
\]
by Lemma~\ref{crossfamily} and contraction at evaluation.
For $d\notin V_I$ a change fixing $I$ takes a fresh
coordinate to $E(d)$, since the tail component is
nonzero. Its original flag pairs to zero with $z$ by
\eqref{oneprod} integrated in both variables.

The same
holds for $H(\phi)$ with $\phi|_{V_I}=0$, using a signed
flag supported entirely in the tail. We have verified
\eqref{taildata}, so \eqref{tailresult} proves
\eqref{locposres} directly from the pencil.

For the realization by \eqref{precision}, $z$ here may
be any local flag of $\mathcal D_p$. Indeed the argument
for the fresh coordinate uses \eqref{layerproduct}
at depth one with the cuts of $z$, followed by integration.
The same applies to the signed flag in the tail.
The constant test inequality holds in the larger
residue space, where the interpolations of the original
lists agree with those in $\mathcal C_p$ by
Section~\ref{commonheight}. Thus the closed cone
argument applies in the smaller space with the
functional $x\mapsto(x,z)_0$ computed in the larger one.

The flag $x=X_\gamma(E)$ is centered. Indeed in the
coordinate system the sum of $n$ copies on distinct
coordinates has norm $\sqrt n\,\|x\|$ and degree
$n\deg x$. Apply Cauchy--Schwarz against $1_\top$.
For local $y$ with $(x,y)_0=0$ it follows that
\begin{equation}\label{stepzerores}
                    (x,1_{y(t)})_0=0\quad(t\in\mathbb R).
\end{equation}
Each value is nonnegative by \eqref{locposres}. As in
\eqref{stepexact}, integrate first on $[-R,R]$, use
centering and let $R$ tend to infinity. The integral is
zero, and the function is left continuous.

Keep $x=X_\gamma(E)$ with $\gamma\ge0$. Suppose $x,y,z$
admit a common splitting with real weights $f,g,h$ and
that $y,z$ are local and both pair to zero with $x$. For
$U=y(s),V=z(t)$ we have
\[
  (x,1_{U\cap V})_0+(x,1_{U+V})_0
     =(x,1_U)_0+(x,1_V)_0=0 .
\]
The equality follows by the common splitting. Both
terms on the left are nonnegative by \eqref{locposres}.
Hence the signed measure
\[
       B\longmapsto\mathbb E[f\,1_{\{(g,h)\in B\}}]
\]
vanishes on upper rectangles. Since $f\in L^1$, this
is a finite signed measure. Its total mass vanishes by
centering. The upper rectangles form an intersection-stable
family generating the Borel sets, hence the measure is zero.
For an unbounded $G$ with $fG(g,h)\in L^1$ apply this first
to $G1_{\{|G|\le R\}}$ and then let $R\to\infty$ by
dominated convergence.
We obtain
\begin{equation}\label{zerocrossres}
        \mathbb E[f\,G(g,h)]=0
                \qquad\big(fG(g,h)\in L^1,\ G\text{ Borel}\big).
\end{equation}
This allows $y$ to be a flag on the same input as
$x$ when their spectral supports are disjoint.

We record integrability before taking powers. If
$0\le\gamma\le C$, let $g$ now be the weight of
$X_{C-\gamma}(E)$ in a common splitting with $x$.
Then $f+g$ has the centered Gaussian law of $C[E]$.
By \eqref{locposres} applied to $X_{C-\gamma}(E)$
and $1_{x(t)}$,
$\mathbb E[g1_{\{f\ge t\}}]\ge0$. Thus
\[
 \mathbb E(f-t)_+\le
 \mathbb E[(f+g-t)1_{\{f\ge t\}}]\le\mathbb E(f+g-t)_+ .
\]
Subtract the common mean less $t$ to obtain the
corresponding lower-tail inequality. For $n\ge2$
integrate both inequalities at thresholds $t,-t$
respectively against $n(n-1)t^{n-2}\dd t$ on $t>0$.
This gives $\mathbb E|f|^n\le\mathbb E|f+g|^n$.

\subsection{Rotating a restricted second moment}
\sectionopening{In this subsection, we apply the rotations in \eqref{repgeneral}~(\S\ref{resrep}) to compute the restricted second moment in \eqref{twomom}.}

Throughout the moment calculation all scalar weight functions
are bounded, nonnegative and measurable on $[1,p)$, up to
$m$-null sets.

Take a jointly uniform tuple $E_0,E_1,\ldots,E_k$,
and in its common splitting write
\[
     f_\gamma\ \text{for the weight of }X_\gamma(E_0),
     \qquad h\ \text{for the weight of }
             Y=\mathop{\boxplus}_{j=1}^kX_{\beta_j}(E_j).
\]
Fix $t$ and put
\[
                  Q_t(\gamma)=\mathbb E[f_\gamma^2 1_{\{h\ge t\}}].
\]
The two-flag law determines this quantity, so it is
preserved by both embeddings in \eqref{repgeneral}.
Moreover
\[
 \left|\sqrt{Q_t(\gamma)}-\sqrt{Q_t(\eta)}\right|
        \le\|\gamma-\eta\|_{L^2(m)},\qquad
 Q_t(c\gamma)=c^2Q_t(\gamma)\quad(c\ge0).
\]

For disjoint supports the mixed term in $Q_t(\gamma+\eta)$
vanishes by \eqref{zerocrossres}, taking
$G(g,h)=g1_{\{h\ge t\}}$ with $g=f_\eta$.
The two required zero pairings follow from disjoint
supports and distinct coordinates respectively.
Locality follows from equivariance under the stabilizers
of the observations. Consequently
\[
     \mu_t(B)=Q_t(1_B)
\]
is a finite measure. Countable additivity follows from
the norm estimate on increasing unions. By simple
approximation $Q_t(\gamma)=\int\gamma^2\dd\mu_t$.

Replicate just $E_0$ with multiplicity $q$, a prime
different from $p$, using one copy for each other
variable. The new first weight is
$q^{-1/2}\sum_{i=1}^q f'_i$ with weight function
$\gamma\circ R_{\sqrt q}$ on each copy. For $i\ne j$
apply \eqref{zerocrossres} to $f'_i$ and
$f'_j1_{\{h'\ge t\}}$, using orthogonality on distinct
coordinates. Joint uniformity identifies each diagonal term. Hence
\[
 \begin{aligned}
 Q_t(\gamma)
 &=\frac1q\sum_{i,j=1}^q
         \mathbb E[f'_if'_j1_{\{h'\ge t\}}]\\
 &=\frac1q\sum_{i=1}^q Q_t(\gamma\circ R_{\sqrt q})
   =Q_t(\gamma\circ R_{\sqrt q}).
 \end{aligned}
\]
For the total mass return to standard coordinates.
The flag $Y$ is fixed over the block $1,\ldots,k$.
By \eqref{oneprod} the original flag $[E_0]$ and $Y$
have product pair law. Hence
\[
       \mu_t([1,p))=\Pr(h\ge t)\log p .
\]
In particular take $q=3$ if $p=2$. For a finite invariant
measure $\mu$ in the coordinate $x=\log u\pmod{\log p}$,
\[
 (1-\exp(\pi\mathrm i n\log q/\log p))\widehat\mu(n)=0
 \qquad(n\in\mathbb Z).
\]
Unique factorization gives $\widehat\mu(n)=0$ for $n\ne0$.
By density of trigonometric polynomials,
$\mu=\mu([1,p))m/\log p$, including the zero measure.
Applied to $\mu_t$, this proves
\[
      \mu_t=\Pr(h\ge t)m,\qquad
      \mathbb E[f_\gamma^2 1_{\{h\ge t\}}]
                 =\mathbb E f_\gamma^2\,\Pr(h\ge t).
\]
Equality on upper rays determines the two finite
measures on the real line. Integration against powers
of $h$ is justified by the absolute moments already
proved. Together with \eqref{zerocrossres} this proves
\eqref{twomom} for the scalar sums of Section~\ref{spectral}
and the restricted second moment identity.
The passage from a higher digit to such a sum is a
separate issue.

\subsection{Conditioning on an arbitrary disjoint subspace}
\sectionopening{The scalar Gaussian calculation admits a version with
a subspace in place of the event $\{h\ge t\}$. We
include the proof since it gives the scalar case of
\eqref{scalarjoint}~(\S\ref{singlevarproof}) before the construction with carries.
It will also identify the linear operations on the
blocks of a fixed basis.}

For a finite set $I$ of standard scalar coordinates,
write $\mathcal R_I$ for the closed system in all
powers generated by original signed steps supported
off $I$. When we use the scalar basis on $I$ we take
the coordinate covectors extended by zero, as in
\eqref{initflag}. A partition filtration and its opposite refer
to this choice.

\proofstep{The permutations available on an outside expression}
A signed expression supported on $J$ is fixed by permutations
of the complementary coordinates alone, acting in the same way
on every fibre of $J$. The full stabilizer of $J$ can be
strictly larger. For example, take independent coordinates
$A,B$ uniform on $\mathbb F_p$ and the permutation
$\tau(A,B)=(A,B+A)$, with the action on observations written
by substitution. Set $D=[A]^-$ in the product decomposition.

On
the two-coordinate box translate $D$ and $\tau D$ by the
full observation of weight one. Their translates are $[B]$
and $[B+A]$ respectively, by the signed partition filtration rule.
The pair law is preserved under reduction by \eqref{twogridpure}
and the distance is preserved by common translation by
\eqref{signedmetric} and the calculation preceding it. Hence
\begin{equation}\label{oppositeshear}
 d(D,\tau D)^2=2\log p,\qquad
 r(D(0)\cap \tau D(0))=\tfrac14,\qquad
 \delta(D(0),\tau D(0))=\tfrac12 .
\end{equation}
Indeed in the basis $A,B$ the covectors for $D,\tau D$
are $(1,0)$ and $(1,-1)$, with kernels spanned by $B$
and $B+A$ respectively. They are exactly the dual basis
to $A+B,-B$, also in characteristic two.

Hence by
\eqref{initflag} these are the two negative coordinate
flags of that coordinate system. The product law proved before
\eqref{wordnonpos} gives independent centered Gaussian
weights of variance $\log p$. This proves the two
rank assertions as well as the distance. Thus even a
single negative step on $J=\{A\}$ can move while $A$
stays fixed.

\begin{lemma}\label{tailpositive}
Let $E$ be a standard scalar coordinate disjoint from
a finite block $J$. Let $T$ in arity $k$ of the generated
residue system be invariant under permutations on $E$ and
finitely many coordinates outside $J\cup\{E\}$ which preserve
$E$ and act independently of $J$. Then for every bounded
measurable $\gamma\ge0$,
\begin{equation}\label{weaktailpair}
             (X_\gamma(E)^{\oplus k},1_T)_0\ge0 .
\end{equation}

The conclusion holds also for any finite expression formed
from objects in $\mathcal R_{\{E\}}$ and objects fixed over
$E$, and for rank limits of such expressions.
\end{lemma}
\begin{proof}
Choose an infinite sequence of fresh scalar coordinates
outside $J\cup\{E\}$. For each finite subblock $B$ of
that sequence, $T$ belongs to the closure of expressions
off $B$. Indeed approximate $T$ by a finite expression
and exchange $B$ with a disjoint copy on the sequence
outside its support.

The exchange fixes $T$ and moves
the expression off $B$, including the complements in
its negative partition filtrations. By \eqref{oneprod} every original
centered signed flag on $B$ therefore pairs to zero,
on $k$ copies, with $1_T$.

Use the sequence beginning with $E$, and the closed cone
of $x$ satisfying $(x^{\oplus k},1_T)_0\ge0$.
It is stable under dilation and addition by superadditivity
of the pairing. For interpolation repeat the defining
equations $k$ times and use the constant test $1_T$ in
the argument for \eqref{locposres}. Direct sums commute
with the finite equations and then with their metric
limits, so this cone is stable under the required evaluations.

For $d$ with nonzero tail part a linear change of these
coordinates retaining $E$ takes one fresh coordinate
to $E(d)$. This change is independent of $J$, hence fixes
$T$. Thus $F(d)$ pairs to zero. For a nonzero covector
vanishing on the first coordinate, \eqref{initflag} uses
only a finite block of the tail, so its pairing is zero
as well. Apply \eqref{taildata}--\eqref{tailresult} with
initial block $\{E\}$ to obtain \eqref{weaktailpair}.

For the last assertion first approximate each outside
object by a finite signed expression off $E$. Let $J$
contain all the supports of these expressions and exclude
$E$. Each permitted permutation acts on the complement
of $J$ alone and preserves $E$, so fixes every input of
both kinds and their finite expression. Use continuity
of the operations and $d(1_T,1_{T'})^2=\delta(T,T')$ to pass to the limits.
\end{proof}

\Needspace{8\baselineskip}\begin{lemma}\label{offscalar}
Let $E$ be a standard scalar coordinate and
$S\in\mathcal R_{\{E\}}$ of arity $k$. In $k$ copies
each projection of a scalar weight function on $E$ along its
specified opposite preserves $S$. For the weight $f$
of $X_\gamma(E)$, with $0\le\gamma$ bounded and measurable,
one has
\begin{equation}\label{outsidepair}
 \int 1_S f=0,\qquad
 \int 1_S f^2=r(S)\int_1^p\gamma(u)^2\,\frac{\dd u}{u}.
\end{equation}

Here the joint measure on $k$ copies has mass $k$,
and $1_S$ denotes the weight of the indicator flag.
\end{lemma}
\begin{proof}
Take first a finite expression for $S$ supported on $J$,
with $E\notin J$. In a common standard basis choose $N$
distinct coordinates $E_1=E,E_2,\ldots,E_N$ off $J$.
Give each its own infinite subsequence starting with $E_i$,
disjoint from the others and from $J$, and extend the
coordinate covectors by zero. Both components of the
opposite pair on $E_i$ are recovered on this subsequence
alone. Indeed, apply \eqref{tailresult} with empty initial
block to the cone of flags whose steps belong to the
closed system generated on the subsequence.
Indeed, in any plane of that subsequence the two original
components are obtained from signed observations on a finite
box there by \eqref{initflag}. The cone is closed under
$\boxplus$ by \eqref{gridflag}. For integral interpolation
data the coefficient spaces, their polynomial multiples
and evaluation at a node use finite linear equations and
directed rank limits in fixed powers. All belong to the
same closed system. Rounding and passage to the flag limit
give the same conclusion for real data. To see closedness
at a continuity cut, use \eqref{flaglayerdistance} to
obtain convergence of steps almost everywhere along a
subsequence and approach the cut from both sides by
these levels. Left limits then give all weak cuts.
In particular the two averages in Section~\ref{recoverflags}
on the planes $E_i,B_j$ with distinct fresh $B_j$ in the assigned
subsequence converge to the original ambient components,
each with error $|X_\gamma|/\sqrt n$ after $n$ terms.

Let $D,D'$ be complementary steps of this pair at a
continuity cut. For each original signed step $A$ on $J$,
apply \eqref{oneprod} separately to $D$ and $D'$. Thus
\[
 r(A\cap D)+r(A\cap D')=r(A)(r(D)+r(D'))=r(A).
\]
It follows that the projection onto $D$ along $D'$ preserves
$A$. Its diagonal action commutes with every scalar matrix,
and therefore preserves the solutions of the defining
linear equations, including those involving auxiliary
variables, and their coordinate images. In particular it
preserves $S$. At an atom take complementary strict and
weak cuts by one-sided limits of the rank equality. The
same equality passes to limits of $S$ in the rank metric.

By Lemma~\ref{spectralblocks} all these projections commute.
Let $\lambda_N$ be the common law of the weights $f_i$
of $X_\gamma(E_i)$ on one copy. On each simultaneous
block $D$ put
\[
 \nu_N(D)=r(S\cap D^{\oplus k}),\qquad
 0\le\nu_N\le k\lambda_N,\qquad \nu_N(\mathbb R^N)=r(S).
\]
Direct sums give consistency under refinement, and domination
gives countable additivity on the interval algebra and
extension to the Borel sets. By exchanges of standard
coordinates off $J$ fixing $S$, the one-coordinate marginals
of $\nu_N$ agree. Its first marginal is independent of $N$
since it is determined by the intersections on $E$ alone.

Put $v=\int\gamma^2\,\dd m$ and take in turn
$g_i=f_i$ and $g_i=f_i^2-v$. For $i\ne j$,
\[
 \int g_i\,\dd\lambda_N=0,\qquad
 \int g_i g_j\,\dd\lambda_N=0 .
\]
For the first choice this follows from centering and
\eqref{zerocrossres}. For the second we give the moment bounds.
For clarity, if $0\le\gamma\le C$, the comparison with
$C[E]$ following \eqref{zerocrossres} gives
\[
 \int |f_i|^3\,\dd\lambda_N
 \le 2\sqrt{2/\pi}\,C^3(\log p)^{3/2},
 \qquad
 \int f_i^4\,\dd\lambda_N\le 3C^4(\log p)^2.
\]
The Gaussian law used here is that of the original flag
$C[E]$. For $i\ne j$, integrating the preceding restricted
second moment identity against $h^2$ with $h=f_j$ gives
$\int f_i^2f_j^2\,\dd\lambda_N=v^2$.
Thus
\[
 \left|\int g_1\,\dd\nu_N\right|^2
 =\left|\int \frac1N\sum_{i=1}^N g_i\,\dd\nu_N\right|^2
 \le \frac{k r(S)}{N}\int g_1^2\,\dd\lambda_N .
\]
The left side and the last integral are independent of $N$.
Letting $N\to\infty$ proves \eqref{outsidepair}.

For a bounded test $b$ of the first coordinate the change
in its restricted integral on replacing $S$ by $S'$ is
at most $\|b\|_\infty\delta(S,S')$, by passing through
$S\cap S'$. Apply this first to clipped weights and their
squares. Domination by $k\lambda_1$ permits the clipping
to be removed uniformly, proving the result in the closure.

Let $g$ correspond to another bounded nonnegative measurable
function with spectral support disjoint from that of $\gamma$.
On the simultaneous blocks the sum corresponds to the sum
of the two functions. Polarizing the second identity of
\eqref{outsidepair} gives
\begin{equation}\label{conditionzero}
                         \int 1_S fg=0 .
\end{equation}
\end{proof}

\begin{proposition}\label{frameconditioning}
Let $I$ be a finite block of standard scalar coordinates.
Choose a basis on this block, with dual covectors extended
by zero outside $I$. For each basis member $i$ take finitely
many bounded measurable functions $\gamma_{ij}\ge0$
on $[1,p)$ and write $X_{ij}$ for the corresponding
weights. Let $G=(G_{ij})$ be centered Gaussian with
\[
             \mathbb E G_{ij}G_{lh}
      =\mathbf1_{i=l}\int_1^p\gamma_{ij}\gamma_{lh}\,
                                           \frac{\dd u}{u}.
\]

For each Borel set $B$ of weight vectors there is
an allowed projection $e_B$ in the basis, with
image $D_B$, such that for $S\in\mathcal R_I$ in
any arity $k$,
\begin{equation}\label{conditionblock}
        e_B^{\oplus k}S=S\cap D_B^{\oplus k},
        \qquad r(S\cap D_B^{\oplus k})=\Pr(G\in B)r(S).
\end{equation}
The projections respect complements and finite
Boolean operations. In particular a cell of positive
mass gives an embedding of the outside system after
normalizing rank on that cell.
\end{proposition}
\begin{proof}
Apply one change of coordinates on $I$ carrying the chosen
basis to the standard one, together with the contragredient
change on the covectors. Extend this permutation by the
identity on the remaining coordinates. It fixes every
generator of $\mathcal R_I$, hence every outside relation
in every arity. We may therefore work with standard
coordinates throughout the proof and transport all
projections back by the same permutation.

First take one weight function on one coordinate with
$v=\int\gamma^2\,\dd m$.

For a finite expression
$S$ as in Lemma~\ref{offscalar} use the joint measure
there and put
\[
               \psi(t)=\int 1_S\e^{\mathrm i tf}.
\]
Replicate with $q=p^{4l}$, so the weight function remains
unchanged. Write $Z_i=q^{-1/2}f_i$ for the summands,
$Y=\sum_i Z_i$ and $Y_i=Y-Z_i$. Let $J$ support $S$.
For each finite list used in the recovery of the scalar
flags, use two columns in \eqref{reptest}. Put \emph{all}
signed generators of the presentation of $S$ in one
column on their common box $J$, of multiplicity one.
The other column, of multiplicity $q$, uses a finite
part of the scalar subsequence off $J$. Put zero in
the unused entries. Keep $J$ fixed and take the $q$
copies on pairwise disjoint subsequences off $J$, with
the same renaming for every entry of the scalar column.
By \eqref{replicasteps} the embeddings preserve every
presentation rank with these extra constraints.
The recovery in \eqref{unitmatch} in the product of the two models therefore
still applies with $S$ fixed. By \eqref{rotatedsum}, for every $a$,
\[
 r\big(S\cap X_\gamma(E)(a)^{\oplus k}\big)
   =r\big(S\cap \{Y\ge a\}^{\oplus k}\big),
\]
where the braces denote the corresponding upper step.
The pair laws of $1_S,f$ and $1_S,Y$ agree.
For fixed $q$ these choices are compatible on every finite
sublist. In the two isometric realizations the common recovery
sequence converges to the indicated pair of flags. At a
continuity level the steps converge in rank. For any $a$
take continuity levels $a_j\uparrow a$ of both laws and
use continuity of intersection in the rank metric and
left continuity of the upper steps. Thus no assertion of
convergence of approximating steps at an atom is required.

For example, to test a projected solution space against
a cut, append the cut constraints before eliminating the
auxiliary variables and subtract the dimension of the
solutions with zero output. Both dimensions are preserved
by the same two columns. This applies also to the
intersections of finitely many such conditions. We first
take the recovery limits with $J$ and $q$ fixed. Only
after obtaining the law restricted by $S$ do we let
$q$ increase.

Every upper step of
$Y_i$ intersected with $S$ belongs to the closed
system off $i$. Indeed the other flags use only
their own disjoint subsequences and steps of sums
are obtained there by grids and limits.

Thus by
\eqref{outsidepair}, first for upper intervals and
then for bounded Borel functions $g$,
\[
 \int 1_S Z_i g(Y_i)=0,\qquad
 \int 1_S Z_i^2 g(Y_i)=\frac vq\int 1_S g(Y_i).
\]
This conditioning does not assert any independence
of the copies. The steps of $Y_i$ and $S$ restrict
together to the simultaneous blocks, so the
indicator of their intersection gives precisely the
product of the two indicators.

Put $M_3=\int |f|^3$ on \emph{one} copy of the
rank space, finite by the tail comparison following
\eqref{zerocrossres}. Expand $\e^{\mathrm i tZ_i}$ to first
order in $\mathrm i\int 1_S Z_i\e^{\mathrm i tY}$.
Summing gives
\begin{align*}
 \left|\psi'(t)+\frac{tv}q\sum_i\int 1_S\e^{\mathrm i tY_i}\right|
 &\le\frac{t^2}2\sum_i\int 1_S|Z_i|^3
       \le\frac{kt^2M_3}{2\sqrt q},\\
 \frac vq\sum_i\left|\psi(t)-\int 1_S\e^{\mathrm i tY_i}\right|
 &\le\frac{k|t|v^{3/2}}{\sqrt q}.
\end{align*}

Since $v^{3/2}\le M_3$, integration from zero gives
\begin{equation}\label{condnormalerror}
 \left|\psi(t)-r(S)\e^{-vt^2/2}\right|
         \le\frac{kM_3|t|^3}{2\sqrt q}.
\end{equation}
Indeed the integrating factor gives the kernel
$\exp(-v(t^2-s^2)/2)\le1$ for $|s|\le|t|$.
The left side is independent of $l$. Let $l\to\infty$,
then approximate arbitrary $S$ by the bounded test
estimate of Lemma~\ref{offscalar}. This proves the
Gaussian law for one weight, including $r(S)=0$ and $v=0$.

On one coordinate a positive linear combination of
weights is the weight of the same combination of
weight functions. The preceding formula therefore gives
the Gaussian transform on the positive orthant
against $1_S$. The single marginal laws give all
absolute exponential moments by H\"older's inequality,
so continuation in each variable and uniqueness
give the full one-coordinate Gaussian law against
$1_S$.

For a rectangular event on several coordinates,
intersect $S$ with the blocks for all but one
coordinate. This intersection is still in the model
off that coordinate by recovery on disjoint
subsequences, including recovery of the chosen
opposite. Apply the one-coordinate law and remove
one coordinate at a time. This proves
\eqref{conditionblock} for the finite algebra of
interval blocks generated by continuity cuts.
Taking $S=\top$ gives the asserted joint law itself.

For two such events the image of the difference
of their projections is exactly the sum of the
blocks in their symmetric difference. Hence
\begin{equation}\label{blockmetric}
 \delta(\operatorname{graph}e_B,\operatorname{graph}e_C)
                   =2\Pr(G\in B\mathbin\triangle C)
\end{equation}
by \eqref{graphdistance}. The interval algebra
approximates every Borel event in measure, also
for a singular Gaussian law. Complete the graphs
in this metric. Composition and subtraction are
continuous on graphs, so the limits remain commuting
idempotents with $e_{B^c}=1-e_B$ and
$e_{B\cap C}=e_B e_C$.

The two equalities in
\eqref{conditionblock} pass to the limit by continuity.
Every outside relation is a direct sum of its parts
on $D_B$ and $D_{B^c}$. Coordinate maps respect this
decomposition, so restriction commutes with all
finite equations and eliminations. Normalizing by
$\Pr(G\in B)>0$ gives an isometry by
\eqref{conditionblock} on two subobjects and their
intersection.

\proofstep{A second proof by copying the whole basis}
We give another derivation of \eqref{conditionblock}.
The only conditional moments needed here are those
against powers of a sum of scalar weights. In particular
we can dispense with Lemmas~\ref{tailpositive}
and~\ref{offscalar} in this derivation.

First use the commuting projections of the basis
pairs to form their joint law, by the simultaneous
interval partitions of Lemma~\ref{spectralblocks}.
Take a positive linear combination $W$ of the
weights, grouping the weight functions on each coordinate
into one weight function. Replicate each coordinate $q=p^{4l}$
times by \eqref{repgeneral}. With notation as in
\eqref{twomom} we have
\[
 W\sim W_q=\sum_i Z_i,\qquad W_i=W_q-Z_i,\qquad
 \mathbb E Z_i W_i^j=0,\quad
 \mathbb E Z_i^2 W_i^j=\mathbb E Z_i^2\,\mathbb E W_i^j
 \quad(j\ge0).
\]
Indeed the last two identities follow from
\eqref{zerocrossres} and the rotation of $\mu_t$
in the preceding subsection. Put $v=\sum_i\mathbb E Z_i^2$,
the variance given by the covariance in the statement.

For every fixed integer $d\ge2$, expand
$\sum_i\mathbb E Z_i(W_i+Z_i)^{d-1}$ to get
\begin{equation}\label{framedrecursion}
 \mathbb E W^d
 =(d-1)\sum_i\mathbb E Z_i^2\,\mathbb E W_i^{d-2}
       +O_d(q^{-1/2})
 =(d-1)v\,\mathbb E W^{d-2}+O_d(q^{-1/2}) .
\end{equation}
The list and coefficients are fixed. The tail bound
after \eqref{zerocrossres} gives
$\|Z_i\|_d=O_d(q^{-1/2})$ and $\|W_i\|_d=O_d(1)$.
Thus each term with at least three factors $Z_i$
is $O_d(q^{-3/2})$ by H\"older, and replacing
$W_i^{d-2}$ by $W_q^{d-2}$ in expectation contributes
$O_d(q^{-1/2})$.

In fact $\|W_i\|_d\le \|W_q\|_d+\|Z_i\|_d
=\|W\|_d+O_d(q^{-1/2})$.
For $d\ge3$ the elementary difference of powers gives
\[
 \left|\mathbb E(W_i^{d-2}-W_q^{d-2})\right|
 \le(d-2)\|Z_i\|_d(\|W_i\|_d+\|W_q\|_d)^{d-3}.
\]
For $d=2$ the difference vanishes.

This includes odd $d$.
Letting $l$ tend to infinity and using $\mathbb E W=0$
gives the Gaussian moments. The even moments sum
to $\mathbb E\cosh(tW)=\exp(vt^2/2)$ for real $t$
by monotone convergence. This justifies the whole
exponential series. Continue in the coefficients as
above, using the single weight cases for absolute
integrability. This proves the joint Gaussian law
on every finite scalar basis before restriction to
any subspace.

Now take $N$ disjoint copies of the basis, including
the original, and on each use the same event of
probability $\pi$. First take a finite union of
interval blocks. Denote its image on copy $i$ by
$D_i$, and the complementary image by $D_i'$.
For an arbitrary subspace $S$ in arity $k\ge1$ put
\[
 s=r(S),\qquad d_i=r(S\cap D_i^{\oplus k})-s\pi .
\]
We claim
\begin{equation}\label{rankbessel}
 \sum_{i=1}^N(d_i)_+^2\le s(k-s)\pi(1-\pi).
\end{equation}
If $S$ is stable under the indicated projections,
one can replace $(d_i)_+$ by $d_i$.

Indeed pair the centered flag $1_S-s/k$ with the
sum of $w_i(1_{D_i^{\oplus k}}-\pi)$ for $w_i\ge0$.
These last flags add in the common splitting.
The copied events are independent by the joint law
just proved, since the covariance is block diagonal.
By \eqref{super} and Cauchy--Schwarz,
\[
 \sum_i w_i d_i\le
 \sqrt{s-s^2/k}\,
 \sqrt{k\pi(1-\pi)\sum_iw_i^2}.
\]
Take $w_i=(d_i)_+$. Under the stability assumption
\[
 r(S\cap(D_i')^{\oplus k})=s-r(S\cap D_i^{\oplus k}).
\]
Use the complementary event wherever $d_i<0$ and
take $w_i=|d_i|$. This proves both assertions.
For each changed event use the centered flag
$1_{(D_i')^{\oplus k}}-(1-\pi)$. Its squared norm is
$k\pi(1-\pi)$ and its pairing with $1_S-s/k$ is
$-d_i$. The new events are still independent, since
complementation acts on the individual copies.

For the need for stability take four coordinate lines
indexed by $00,01,10,11$, each of rank $1/4$.
Use the two events that the respective bit is one and
take $S$ spanned by $e_{00}+e_{11},e_{01}+e_{10}$.
Then $k=1$, $s=\pi=1/2$, and $d_1=d_2=-1/4$.
Thus the sum of the two squares is $1/8$ while the
bound is $1/16$.

Finally let $S$ be a finite expression on signed
steps on $J$ disjoint from the original basis.
Choose all copies off $J$. Both $D_i,D_i'$ are in
the closed system off $J$, by recovering both members
of the basis pairs on subsequences avoiding $J$
as in Section~\ref{recoverflags}. For each generating
step $A(t)$ on $J$, apply \eqref{oneprod} with
$D_i,D_i'$ as the two outside subspaces. This gives
\[
 r(A(t)\cap D_i)+r(A(t)\cap D_i')=r(A(t)).
\]

Thus the projection preserves $A(t)$. It preserves
$S$ as well, since simultaneous projection commutes
with scalar matrices and can be applied to every
auxiliary unknown in a presentation. Exchanging
the bases by permutations independent of $J$ fixes
$S$. Consequently
\[
             N d_1^2\le s(k-s)\pi(1-\pi)
                        \qquad(N\ge1).
\]
This proves the rank identity for the original
projection. Take the closure in $S$ and then complete
the projections by \eqref{blockmetric}. The argument
applies to a singular covariance and to events of
probability zero or one.
\end{proof}

\subsection{Equations with measurable choices of relations}
\sectionopening{In this subsection, we realize measurable choices of linear relations and compute their ranks and distances by integration in \eqref{measurablelaw}.}

\begin{corollary}\label{measurablewords}
Let $\lambda$ be the law of $G$ in
Proposition~\ref{frameconditioning}. For each $k$
the closed system in arity $k$ generated by
$\mathcal R_I$ and the $D_B$ is the space of
measurable maps $x\mapsto S(x)\in\mathcal R_I(k)$
with essentially separable range, up to equality
$\lambda$-almost everywhere. Its operations on
finite equations are pointwise and its rank and
distance are
\begin{equation}\label{measurablelaw}
      \int r(S(x))\,\dd\lambda(x),\qquad
      \int\delta(S(x),T(x))\,\dd\lambda(x).
\end{equation}
\end{corollary}
\begin{proof}
A simple map on a finite partition $B_j$, with
values $S_j$, gives
\[
           \bigoplus_j(S_j\cap D_{B_j}^{\oplus k}).
\]
Refinement does not change it. Applying
\eqref{conditionblock} on a common refinement
proves both formulas and the pointwise operation
rules, with inverse images computed inside the
corresponding full block. Simple maps include
both sets of generators and are generated by them.
A Cauchy sequence has a subsequence with summable
distances. Almost everywhere its successive
distances are summable, giving a pointwise limit
in the closure of the countable set of values of
the subsequence of simple maps.

Conversely partition
an essentially separable range into countably many
Borel sets of diameter at most $\epsilon$ using a
countable dense set. Keep finitely many of these
sets of total mass at least $1-\epsilon$ and replace
the remaining values by zero. This gives simple
approximation in the indicated distance since ranks
are bounded by $k$. The linear operations extend
by their distance estimates.
\end{proof}

For example choose a matrix with entries in
$\overline{\mathbb F}_p$ measurably as a function
of $G$, of fixed input and output arities. Its
graph is one of the preceding objects since the
field is countable. Its kernel on any outside
subobject has rank the integral of the corresponding
kernel ranks.

The same holds for a fixed number
of Taylor equations with measurable scalar entries.
This description is for the specified basis.
Changing to a different basis separately in each
equation would require additional commutation
identities.

\subsection{When scalar directions admit a common splitting}

\sectionopening{In this subsection, we characterize common splitting by linear independence and the incidences between the active vectors and covectors in Theorem~\ref{framecriterion}.}

\begin{theorem}\label{framecriterion}
On a finite coordinate space take a finite list of flags
\[
        F_{\gamma_i}(v_i),\qquad H_{\beta_j}(\phi_j)
\]
where the subscripts denote the systems $X_{\gamma_i}$
and $X_{\beta_j}$ of the resolution. All weight functions are
bounded and nonnegative. All directions $v_i,\phi_j$ are nonzero. Entries whose
weight function vanishes almost everywhere may be omitted.
At $u$ retain the two sets of indices
\[
 I(u)=\{i:\gamma_i(u)>0\},\qquad
 J(u)=\{j:\beta_j(u)>0\}.
\]
Within each set identify proportional vectors or covectors.
The list has a common splitting if and only if the
following conditions hold for $m$-almost every $u$.
\begin{enumerate}
\item The retained vectors are independent and the
retained covectors are independent.
\item For each retained $v_i$ there is at most one retained
$\phi_j$ with $\phi_j(v_i)\ne0$, and conversely for
each retained $\phi_j$.
\end{enumerate}
Here a common splitting means one decomposition on
which steps are weight cuts and sums correspond to
addition of weights, allowing rank limits of finite
decompositions.
\end{theorem}
\begin{proof}
Partition by the sets of active indices.

On each cell
normalize all nonzero incidences to one. For every
unmatched covector choose a further vector mapping
to its coordinate vector under the list of retained
covectors. This map is onto by independence.
The matched vectors already map to the other coordinate
vectors. Complete the unmatched original vectors to
a basis of the common kernel. This gives a basis
containing the required lines and dual lines.

Split each weight function into its restrictions to the cells.
Within a cell the resulting flags belong to mutually
split basis pairs. Between cells all four pairings of
any two such pairs vanish. Indeed with
$\langle f,g\rangle=\int fg\,\dd m$ the formulas are
\[
 \begin{aligned}
 (F_f(v),F_g(w))_0
   &=1_{\langle v\rangle=\langle w\rangle}\langle f,g\rangle,\\
 (H_f(\phi),H_g(\psi))_0
   &=1_{\langle\phi\rangle=\langle\psi\rangle}\langle f,g\rangle,\\
 (F_f(v),H_g(\phi))_0
   &=-1_{\phi(v)\ne0}\langle f,g\rangle .
 \end{aligned}
\]
Use a basis for just the two arguments in each
formula.

For the last one complete $v$ by vectors in
$\ker\phi$ if $\phi(v)\ne0$, and otherwise complete it
first in that kernel. Thus the opposite pairs have
commuting cut projections by Lemma~\ref{spectralblocks}.
Their finite joint decompositions and the weight function
addition rule give the asserted splitting.

For the converse a common splitting would give
\[
  (Y,Z)_0=\sum_i (Y_i,Z)_0,\qquad
            Y=\mathop{\boxplus}_i Y_i
\]
for any sublist and any other listed flag $Z$.
We exhibit a strictly positive excess if either
condition fails on a cell $U$ of positive measure.

For a dependent family of distinct vector lines
take a minimal dependence on the cell. Choose one
representative flag per line. Denote the last by
$Z=F_\beta(v)$ and the others by $Y_i=F_{\gamma_i}(v_i)$.
The $v_i$ are independent and span $v$. Put
\[
                 \eta=1_U\min_i\gamma_i,\qquad
                 Y_*=\mathop{\boxplus}_i F_\eta(v_i).
\]
Within a basis containing the $v_i$ we may write
$Y=Y_*\boxplus\mathop{\boxplus}_i F_{\gamma_i-\eta}(v_i)$
by \eqref{splittranslations}. By elementary shears and
scalings $Y_*$ is unchanged by any basis change in
their span. Choose a basis starting with $v$. Then
\[
       (Y,Z)_0\ge\langle\eta,\beta\rangle>0
                           =\sum_i(Y_i,Z)_0 .
\]
Indeed the remaining terms give nonnegative pairings
by superadditivity and the two-vector formula. The same
argument works for dependent covectors by the dual shear.

Finally suppose that $Z=H_\beta(\phi)$ meets two
distinct vector lines nontrivially on $U$. Use those
two vectors for the $Y_i$ and define $\eta,Y_*$ as
above. In their plane take a basis with just one
vector outside $\ker\phi$. Complete this basis by vectors in $\ker\phi$, so that
$\phi$ is proportional to the first dual basis vector
when the vector outside the kernel is taken first. Now
\[
 \begin{aligned}
 (Y_*,Z)_0&=-\langle\eta,\beta\rangle,\\
 (Y,Z)_0&\ge-\langle\eta,\beta\rangle
                 -\sum_{i=1}^2\langle\gamma_i-\eta,\beta\rangle
          =\sum_{i=1}^2(Y_i,Z)_0+\langle\eta,\beta\rangle .
 \end{aligned}
\]
This is again strict. Interchange vectors and covectors
for the other incidence violation. As the partition
is finite, these cases exhaust the failures up to null
sets.
\end{proof}

For example, with a common nonzero weight function the three
directions $e_1,e_2,e_1+e_2$ have pairwise independent
scalar weights by Proposition~\ref{frameconditioning}
but admit no common splitting. If their three weight functions
are never simultaneously positive outside a null set,
the splitting exists. Lemma~\ref{cellframes} below
then computes the law by using the indicated bases
separately on the cells.

\section{The metric product and the order defined by shears}
\label{shearorder}
\sectionopening{The rank formula \eqref{oneprod}~(\S\ref{rankmom}) concerns an original
observation on one side. We now derive a metric product
for more general flags. This is needed when the observation
on that side has itself been obtained by successive lifts.}

\subsection{Orthogonal cones}
\sectionopening{In this subsection, we prove that addition embeds the product of two orthogonal cones isometrically, as stated in Lemma~\ref{orthogonalsumdistance}.}

\additionalresult
\begin{lemma}[Metric product of orthogonal cones]\label{orthogonalsumdistance}
Let $P,Q$ be cones stable under $\boxplus$, with
$(x,y)_0=0$ for every $x\in P,y\in Q$. Then
\begin{equation}\label{conemetric}
 d(x\boxplus y,x'\boxplus y')^2
                =d(x,x')^2+d(y,y')^2
       \quad(x,x'\in P,\ y,y'\in Q).
\end{equation}
In particular the map from the product preserves sums
since it preserves midpoints and dilations.

\end{lemma}
\begin{proof}
Superadditivity and orthogonality give
\[
 (x\boxplus y,x'\boxplus y')_0
       \ge (x,x')_0+(y,y')_0,\qquad
 \|x\boxplus y\|^2=\|x\|^2+\|y\|^2 .
\]
Thus the left side of \eqref{conemetric} is at most the right side.
First fix $y=y'$. More generally if
\[
             (y,x\boxplus x')_0=(y,x)_0+(y,x')_0 ,
\]
the midpoint $m$ of $x,x'$ satisfies
\[
 d(y,m)^2=\tfrac12(d(y,x)^2+d(y,x')^2)-\tfrac14 d(x,x')^2 .
\]
Thus the triangle with vertices $x,x',y$ has equality
at the midpoint in comparison with the Euclidean triangle.
The distances from $y$ to the whole base
are the Euclidean ones.

The difference of squared
distances from the Euclidean values is convex along
the base, nonpositive and zero at the midpoint and endpoints.
For the other sides we use only
the squared distance inequality. Write $u$ for the
point at fraction $s\in(0,1)$ from $x$ to $y$ and
$w_t$ for the point at fraction $t\in(0,1)$ from
$x$ to $x'$. Put
\[
 A=d(x,y)^2,\qquad B=d(x,x')^2,\qquad C=d(y,x')^2.
\]
The triangle inequality through $u$
and weighted Cauchy give
\[
 d(y,w_t)^2\le (1-s)A+s^{-1}d(u,w_t)^2.
\]
Use the known value on the base and then CAT$(0)$:
\begin{align*}
 s\big((1-t)A+tC-t(1-t)B\big)-s(1-s)A
 &\le d(u,w_t)^2\\
 &\le (1-t)s^2A+t\,d(u,x')^2-t(1-t)B.
\end{align*}
Cancel $s^2A$, divide by $t$ and let $t\downarrow0$.

This gives
\[
        d(u,x')^2\ge (1-s)B+sC-s(1-s)A ,
\]
with the reverse inequality by CAT$(0)$. Take $u$
to be the midpoint of $yx$. The equality just proved
holds on the entire subsegment $yu$ for distances
from $x'$. Repeat the calculation in the triangle
with base $yu$, initial endpoint $y$ and third vertex
$x'$. For the midpoint $v$ of $yx'$ this gives
\[
 d(u,v)^2=\tfrac12 d(y,u)^2+\tfrac12 d(x',u)^2
                    -\tfrac14 C
          =\tfrac18 A+\tfrac14(B+C)-\tfrac18 A
                    -\tfrac14 C=B/4 .
\]
Dilation by two gives the translation identity.

For the general case put
\[
 A=x\boxplus y,\quad B=x'\boxplus y,\quad
 C=x'\boxplus y',\quad D=x\boxplus y'.
\]
Let $\alpha=d(x,x')$, $\beta=d(y,y')$. The preceding
identity gives lengths $\alpha,\beta,\alpha,\beta$.
Translation preserves the midpoints on each side by
isometry on the cone, so the midpoints of $AB,DC$
are at distance $\beta$. The midpoint of $AC$ is
within $\beta/2$ of both by convexity of distance.
The same holds for the midpoint of $BD$. Hence both
diagonals have the same midpoint $M$. Applying the
squared distance inequality on $AB$ from $M$ gives
\[
 \frac{\beta^2}{4}\le
     \frac{d(A,C)^2+d(B,D)^2}{8}-\frac{\alpha^2}{4}.
\]
Both squared diagonals are at most $\alpha^2+\beta^2$,
proving \eqref{conemetric}.
\end{proof}\endgroup

\subsection{Removing the invariant part}
\sectionopening{In this subsection, we remove the invariant part to obtain the regrouping identities \eqref{indregroup} on independent coordinates.}

Write $\Pi_0$ for projection on the cone fixed by all
finite permutations. Here the fixed set need only be a
cone. The criterion for $\Pi_0 x=0$ is
\[
              (x,z)_0\le0\qquad(z\text{ invariant}),
\]
by minimizing distance on each ray. This also gives
$\deg x=0$ by the two constant flags. For such $x$ fixed
over a finite block $I$, and $y$ fixed over a disjoint
block, we prove
\begin{equation}\label{zerolocal}
                         (x,y)_0=0 .
\end{equation}

Take disjoint copies $x_i$ of $x$ avoiding any given
additional finite block. Their asymptotic center $B$
from \eqref{asymvar} is invariant under every finite
permutation since each fixes all sufficiently remote
copies. Thus $\|B\|^2=(x_i,B)_0=(x,B)_0\le0$. If $S$
is any finite expression off $I$ choose the copies
avoiding its support, with $x_0=x$. Apply
\eqref{asymvar} in arity one to a flag fixed on that
support.

It pairs nonpositively with $x$ by the
constancy of the distances. In particular successive
sums of the copies have norm at most $\sqrt n\,\|x\|$.
Indeed at each stage apply the same argument to the
remaining sequence and the previous sum. This verifies
the norm hypothesis of \eqref{wordnonpos} in every
arity. On each original step off $I$ the pairing is
zero by \eqref{oneprod} applied to that step and the
steps of $x$, since $\deg x=0$. The vanishing argument
following \eqref{wordnonpos} and remote approximation
therefore give \eqref{zerolocal} after integration.

\begin{lemma}[Orthogonality on disjoint blocks]\label{disjointremote}
Let $I,J$ be disjoint coordinate blocks. Suppose $x$
is fixed by permutations acting on finitely many
coordinates outside $I$ alone, and $y$ has the
corresponding property for $J$. If $\Pi_0x=0$ then
$(x,y)_0=0$. Translation by $x$ on the cone of
all such $y$ preserves distances.
\end{lemma}
\begin{proof}
A permutation of the complement here acts identically
on each fibre of the retained coordinates.

Take
disjoint copies of $I$ avoiding a prescribed finite set
disjoint from $I$, including $I$ as the first copy.
Transport $x$ to $I_i$ by exchanging the two finite blocks
with their prescribed identification, acting identically
elsewhere. More generally use only product extensions
which are the identity outside a finite enlargement of
$I\cup I_i$, with the complement map independent of the
values on $I$.
Two such extensions differ on the source by a permutation
on the complement alone, so give the same $x_i$.
Each finite permutation of the ambient alphabet
therefore fixes all sufficiently remote $x_i$, and
permutations of the copies act on the sequence.
These are the invariances used for the center and
the $\sqrt n$ estimate in \eqref{zerolocal}.

For any original signed generator on a block $K$
off $I$, exchange $K$ with a fresh copy outside
a finite approximation to a step of $x$. This
fixes $x$ and yields \eqref{oneprod} in the limit.
Hence $b_x$ vanishes on the generators off $I$,
and \eqref{wordnonpos} with the vanishing argument
gives zero on every expression off $I$.

Finally
exchange $I$ with a fresh block outside a finite
approximation to a step of $y$. This fixes $y$, so
the step is a rank limit of expressions off $I$.
Integrate to obtain the pairing assertion, then
use \eqref{conemetric} with the ray of $x$.
\end{proof}

The lemma applies to a specified opposite on a
coordinate block carried along with its splitting.
It requires no invariance under a permutation of
the complement depending on the retained values.

In particular every original signed flag has zero
projection by averaging its disjoint copies against
an invariant test. The same holds for $X_\gamma(E)$
by the orthogonal sums on standard coordinates.
For independent finite observations we can always
use disjoint blocks.

Indeed reproduce the two
marginals separately on fresh copies of their boxes.
Independence gives the same joint fibre counts on
the enlarged box, so one permutation matches both
observations. In using this argument, being fixed
over an observation means being fixed by all
permutations preserving that observation.

For $x$ of zero projection fixed over one observation
and $y,y'$ fixed over an independent one, apply
\eqref{conemetric} with the ray of $x$ and the cone of
the second fixed set. It gives
\begin{align}
 d(x\boxplus y,x\boxplus y')&=d(y,y'),\notag\\
 (x\boxplus y)\boxplus y'&=x\boxplus(y\boxplus y').
                                                    \label{indregroup}
\end{align}
Also $\Pi_0(x\boxplus y)=\Pi_0 y$ by testing the
product pairing against invariant flags in the second
cone. More generally if $x,x',x\boxplus x'$ have zero
projection on the first side, their entire two-generator
cone does. For an invariant test all three pairings
vanish by \eqref{zerolocal}. Pair the sum of
$a x\boxplus b x'$ and $b x\boxplus a x'$ with the
test. Its pairing is zero and the two separate pairings
are nonnegative, so both vanish. This proves the product rule.

\subsection{Composition of shears}
\sectionopening{In this subsection, we compose shears to extend invariance under addition of a uniform variable to the shifts by $f(Z)$ in \eqref{fullabsorb}.}

Let $A$ be a finite abelian group and let $x,y$ be
equivariant functions on uniform observations in $A$.
Write $x\preceq y$ if for independent uniform $E,D$,
\[
       x(E+D)\boxplus y(D)=x(E)\boxplus y(D).
\]
We allow a distance error $\delta$ between these two
points, denoted by $x\preceq_\delta y$. Suppose $y$
has zero projection for every uniform argument.
For a local observation $Z$, a function $f$ into $A$
and a flag $z$ fixed over $Z$, assume
\[
 d(y(D+f(Z))\boxplus z,y(D)\boxplus z)\le\epsilon
                      \qquad(D\text{ uniform independent of }Z).
\]
Then the same estimate for $x$ holds with
$2\delta+2\epsilon$ if $x\preceq_\delta y$.

Indeed for $E$ independent of $Z$ take a fresh uniform
$D$ independent of the pair. Write $D'=D+f(Z)$,
$E'=E+f(Z)$ and $B=E-D$. With
$T(U,V)=x(U)\boxplus(y(V)\boxplus z)$ compare successively
\[
 T(E',D),\quad T(E',D'),\quad T(B,D'),\quad
 T(B,D),\quad T(E,D).
\]
The first and third distances are at most $\epsilon$.
In each pair $(U,V)$ used here, $U,V,Z$ are jointly
independent by the finite bijections conditional on $Z$.

Thus we may put $z$ last by \eqref{indregroup}.
Since $B+D'=E'$ and $B+D=E$, the second and fourth
distances are at most $\delta$. At the endpoints put
$y(D)$ last instead and remove it isometrically using
its independence of $(E,Z)$. Taking $Z$ uniform and $f$ the
identity proves transitivity at zero error. Taking
$y(D)=c[D]$, $z=c[Z]$ gives
\begin{equation}\label{fullabsorb}
 x\preceq c[\,\cdot\,]\quad\Longrightarrow\quad
 x(E+f(Z))\boxplus c[Z]=x(E)\boxplus c[Z],
\end{equation}
since the two joint observations with $Z$ have identical
fibres and the independent observation sums are their
full flags.

\subsection{Splitting along a full box}\label{boxsplitres}
\sectionopening{In this subsection, we prove that every flag fixed over a full box splits along its opposite pair by verifying \eqref{boxparallel}.}

We work in the closed system generated by the original signed
steps over $\overline{\mathbb F}_p$. In particular we may use
a scalar distinct from $0,1$, also when $p=2$.

Use the realization by linear subobjects, so that
complementary steps give idempotents and an invertible
linear map preserving the subobject calculus in both
directions acts by rank isometries. We prove
\begin{equation}\label{boxparallel}
     (y,A_I)_0+(y,A_I^-)_0=0
        \qquad(y\text{ fixed over the full box }I).
\end{equation}
Here $A_I^-$ is specified by the product decomposition,
as in \eqref{initflag}. This choice matters after a
change of variables.

For a centered opposite pair $n,n'$ and a continuity
level $t$ the steps $U=n(t)$ and $V=n'(-t)$ are
complementary, since their pair law is $(G,-G)$.
The nonnegative defect
\[
            r(S)-r(S\cap U)-r(S\cap V)
\]
integrates to $-(1_S,n)_0-(1_S,n')_0$ by the two
layer formulas. At a continuity level its vanishing
is equivalent to stability of $S$ under the projection
$e_t$ onto $U$ along $V$. Consequently splitting of
a flag along $n,n'$ is equivalent to stability of
each of its steps under all these projections.

Indeed
integrate first for the steps and then for the flag,
using centering, clipping, continuity at nonatoms and
left continuity in the flag variable. Stability under
a given projection persists under rank limits, by the
identity $S=(S\cap U)+(S\cap V)$. It also persists
under all linear presentations, using the projection
in each coordinate.

For $n=A_I,n'=A_I^-$ every signed generator within
$I$ splits by the chain law, since the full and the
trivial observations extend its chain. Every generator
supported off $I$ splits by \eqref{oneprod}. Thus
both generated systems separately split. For a flag
fixed over $I$ this already proves splitting along
$A_J,A_J^-$ for every $J$ disjoint from $I$, by moving
a finite approximation off $J$.

We use the following property of projection. If $m,m'$ are opposite and
both split along $n,n'$, then metric projection on
the splitting cone for $m,m'$ preserves splitting
along $n,n'$. For each $e=e_t$ above choose a scalar
$\lambda\ne0,1$. The map
\[
       T=1+(\lambda-1)e,\qquad
       T^{-1}=1+(\lambda^{-1}-1)e
\]
acts by isometries and fixes precisely the flags
stable under $e$. Indeed its graph is obtained by
writing a vector as $u+v$ in $U+V$ and returning
$\lambda u+v$. Thus it respects the allowed linear
operations, and the rank identity follows from
injectivity. It fixes $m,m'$ and hence preserves their
splitting cone. This cone is closed convex by
superadditivity and the nonpositive sum of opposite
pairings. Uniqueness of metric projection gives
the assertion for each $e$.

Approximate $y$ within $\epsilon$ by a flag generated
on $I\cup J$, $I\cap J=\varnothing$. Such approximation
follows by clipping and rounding $y$, then approximating
the finitely many nested steps in rank and taking sums
of the approximations to higher steps to restore
nesting. The rank error at each step is bounded by
the sum of the individual errors. Project $y$ on the
splitting cone of $A_{I\cup J},A_{I\cup J}^-$. The
result $z$ has $d(y,z)\le\epsilon$, and still splits
along $A_J,A_J^-$ by the preceding observation. Now
\[
 A_I=A_{I\cup J}\boxplus A_J^-,\qquad
 A_I^-=A_{I\cup J}^-\boxplus A_J .
\]
Superadditivity gives $(z,A_I)_0+(z,A_I^-)_0\ge0$.
The reverse inequality always holds. Letting $\epsilon$
decrease to zero proves \eqref{boxparallel}.

In particular for fixed flags on one box the pairing
against the full flag is additive. For fixed flags
$x,y$ on disjoint full boxes $I,J$, both split along
each of the two pairs. The same is true for their
sum. The independent translations in part two of
Input~\ref{splittinggeometry} can be cancelled in
either order.

Indeed on the splitting cone of an
opposite pair, translation by one member is an
isometry with inverse translation by the other.
Both translations preserve both cones. By \eqref{splittranslations}
and the identity following it,
\[
 (T_m x)\boxplus (T_n y)=T_{m\boxplus n}(x\boxplus y).
\]
This identity persists under any common permutation
of the product alphabet.

\subsection{Consequences of the order}
\sectionopening{In this subsection, we use the shear order to prove local positivity and the distance bound in terms of entropy in \eqref{shearentropy}.}

Let $x$ be equivariant, of zero projection, and
$x\preceq x$. Then
\begin{equation}\label{shearpositive}
        (x(E),u)_0\ge0\qquad(u\text{ local}).
\end{equation}
Take a fresh uniform $D$ independent of a common
block carrying $E,u$. Both $D$ and $E+D$ are independent
of the block. By \eqref{indregroup} and the shear,
\[
 (u,x(E))_0=(u,x(E)\boxplus x(D))_0
       =(u,x(E+D)\boxplus x(D))_0\ge0 .
\]

If $m=(x(E),[E])_0$, then on a common full box $I$
we have $(x(E),A_I)_0=m$. To see this, choose a
uniform complement $E'$ in $I$ by matching the equal
fibres and use the product pairing on $[E]\boxplus[E']$.
For any subbox $J$ of $I$, \eqref{shearpositive}
applied to the opposite on $I\setminus J$ would
require that opposite to be local in the strong
sense of being fixed over some finite observation.
This need not follow from its definition. Instead use
\[
    A_J^-=A_I^-\boxplus A_{I\setminus J},\qquad
    (x(E),A_J^-)_0\ge -m
\]
by \eqref{boxparallel} and positivity on ordinary
observations. Together with the opposite inequality
this bounds $(x(E),A_J)_0$ above by $m$.
Permuting a sufficiently large box gives the same
conclusion for transported subboxes. For a general observation
$V$ on $I$, the signed flag $A_I$ minus the observation
of $V$ need not be a positive partition flag. The bound
just proved concerns uniform subboxes with their chosen
complements.

\proofstep{An arbitrary finite observation}
For the same equivariant $x$ of zero projection
with $x\preceq x$ we can remove the uniformity
restriction. If $V$ is any observation
of a finite uniform box then
\begin{equation}\label{scalaranyobs}
           0\le (x(E),[V])_0\le (x(E),[E])_0=m .
\end{equation}
The lower bound is \eqref{shearpositive}. Here is
the additional argument for the upper bound.
For each integer $q\ge1$ take independent copies $(E_i,V_i)$
of the entire experiment, and put
\[
        X_q=\mathop{\boxplus}_{i=1}^q x(E_i),\qquad
        V^{(q)}=(V_1,\ldots,V_q).
\]
Superadditivity gives the direction needed here,
\begin{equation}\label{pairedobs}
    (X_q,[V^{(q)}])_0\ge q(x(E),[V])_0,\qquad
                         |X_q|=\sqrt q\,|x(E)|.
\end{equation}
Indeed $[V^{(q)}]=\boxplus_j[V_j]$ by independence.
Expanding both sums gives a lower bound by
$\sum_{i,j}(x(E_i),[V_j])_0$. All terms are
nonnegative by \eqref{shearpositive}, and the $q$
diagonal terms agree by equivariance. The norm
identity follows from \eqref{indregroup} on the
independent copies. Thus no replication identity
for $x$ is necessary.

For a uniform $W$ on any larger finite box $I$,
we have $(X_q,[W])_0\le qm$. Indeed each summand splits
along the full pair of $I$ with pairing $m$, so the
sum pairs to $-qm$ with $A_I^-$. For a uniform
complement $W'$ the corresponding opposite of $[W]$
is $A_I^-\boxplus[W']$. Each summand pairs
nonnegatively with $[W']$ by \eqref{shearpositive}.
Use superadditivity and the opposite inequality.

It remains to approximate $V^{(q)}$ by such a $W$.
Put $H=\mathsf H(V)$. The constant case is immediate, so take $H>0$.
For $I(v)=-\log\Pr(V=v)$ on the support of $V$,
$\mathbb E I(V)=H$. By independence and Chebyshev's inequality,
\[
 \delta_q:=\Pr\left(\sum_{j=1}^q I(V_j)<qH-q^{2/3}\right)
 \le\frac{q\operatorname{Var}(I(V))}{q^{4/3}}=o(1).
\]
Outside this event each atom has mass at most $\exp(-qH+q^{2/3})$.
Order the atoms as consecutive intervals of their
probabilities in $[0,1)$, and subdivide $[0,1)$ into
$M=\lfloor\exp(qH-2q^{2/3})\rfloor$ equal intervals
for $q$ large.

Let $W$ record the latter interval
using a uniform point within the given atom. All
endpoints are rational, so a finite independent uniform
coordinate suffices. The mass of good atoms crossing
an interior boundary is at most $M\exp(-qH+q^{2/3})$.
Hence
\[
 \begin{aligned}
 \mathsf H(W\mid V^{(q)})&\le
       (\delta_q+\exp(-q^{2/3}))\log M=o(q),\\
 \mathsf H(V^{(q)}\mid W)&=qH-\log M+
                            \mathsf H(W\mid V^{(q)})=o(q).
 \end{aligned}
\]
Passing through the joint observation gives
$d([W],[V^{(q)}])=o(\sqrt q)$.

The pairing error
against $X_q$ is $o(q)$ by \eqref{pairedobs}.
Divide by $q$ and pass to the limit to prove
\eqref{scalaranyobs}. In particular this applies to
ordered digit arrays by \eqref{arrayshear} and to
their sums on independent inputs by the componentwise
shear and the independent product rule.

Moreover
\begin{equation}\label{determinedmass}
 E=f(V)\quad\Longrightarrow\quad (x(E),[V])_0=m .
\end{equation}
To see the other inequality take $D$ a fresh independent
uniform coordinate in the same group as $E$. Write
$Z=[V,D]$. By independence and the two descriptions
of the joint observation,
\[
       Z=[V]\boxplus[D]=[V]\boxplus[E+D].
\]
All of $x(E),x(D),x(E)\boxplus x(D)$ split along
the full pair of $D$ by \eqref{boxparallel} and
independence.

Thus their pairings with $[D]$ add.
Also
$(x(E)\boxplus x(D),[V])_0=(x(E),[V])_0$
by \eqref{indregroup}. Since $[V]$ splits along
the same pair, translation by $[D]$ adds its pairing
on that cone. Consequently
\[
 \begin{aligned}
 (x(E),[V])_0+m
   &=(x(E)\boxplus x(D),Z)_0\\
   &=(x(E+D)\boxplus x(D),Z)_0\\
   &\ge (x(E+D),Z)_0+(x(D),Z)_0\ge 2m .
 \end{aligned}
\]
The second line uses the self-shear. For the last line
use the two descriptions of $Z$ separately, and
independence from $V$ for each of $D,E+D$.

In particular no complement independent of $E$ in
$V$ has to be selected. If $E$ is known from $V$
only approximately, apply the equality to $(V,E)$
and use the observation distance to obtain
\begin{equation}\label{recovermass}
  0\le m-(x(E),[V])_0
       \le |x(E)|\sqrt{\mathsf H(E\mid V)} .
\end{equation}
For a decoding error $\delta$ the entropy under the
root is at most $h_2(\delta)+\delta\log|A|$ by
conditioning on the error indicator.

For $x\preceq_\delta c[\,\cdot\,]$ with $x$ equivariant
and two uniform arguments $E_1,E_2$ (possibly dependent),
\begin{equation}\label{shearentropy}
 d(x(E_1),x(E_2))\le
       2\delta+4c\sqrt{\mathsf H(E_1-E_2)} .
\end{equation}
Take $D$ uniform independent of the pair and put
$U_i=E_i-D$, $z_i=c[U_i]$. Since $U_1$ is independent
of the pair, adding $z_1$ to both arguments preserves
their distance. Compare in sequence
\[
 x(E_1)\boxplus z_1,\quad x(D)\boxplus z_1,\quad
 x(D)\boxplus z_2,\quad x(E_2)\boxplus z_2,\quad
 x(E_2)\boxplus z_1 .
\]

The first and third errors are at most $\delta$, the
other two at most $d(z_1,z_2)$. The chain law through
the joint observation gives
\[
 d(z_1,z_2)\le c\sum_{i=1}^2
       \sqrt{\mathsf H(U_1,U_2)-\mathsf H(U_i)}
 \le 2c\sqrt{\mathsf H(E_1-E_2)} .
\]
Thus the last
estimate of \eqref{resrules} and \eqref{absorb}
follow as soon as the array is equivariant and below
the full observation in the shear order.

\subsection{Distance of a signed partition filtration from local flags}
\sectionopening{In this subsection, we show that deleting the negative weights gives a nearest local flag of zero invariant projection in Theorem~\ref{signedclip}.}

A change on the complement alone fixes every signed
partition filtration in the retained coordinates. We determine when
the full stabilizer fixes it. We work in the generated
residue space. As in Section~\ref{rankmom}, local means fixed
by the full stabilizer of some finite block.

\begin{lemma}[Uniform approximation of a chain]\label{uniformchain}
Let $P_0,\ldots,P_l$ be a chain of observations on a
uniform box of size $D>1$, from the trivial to the full
partition, in order of refinement. On $q$ independent
copies there is one bijection to $q$ uniform letters
of size $D$ such that for each $i$, the first
\[
             k_i=\left\lfloor qH(P_i)/\log D\right\rfloor
\]
letters $U_i$ satisfy
\[
 \begin{aligned}
 H(U_i\mid P_i^{(q)})&\le \log3+\tfrac12\sigma_i\sqrt q,\\
 H(P_i^{(q)}\mid U_i)&\le\log D+\log3+\tfrac12\sigma_i\sqrt q ,
 \end{aligned}
\]
where $\sigma_i^2$ is the variance of the negative
logarithm of the mass of the observed atom of $P_i$.

In particular $d([P_i^{(q)}],[U_i])=O_D(q^{1/4})$.
\end{lemma}
\begin{proof}
Order the $D^q$ points by the successive partitions,
keeping every atom at every stage consecutive. Use
the $q$ base $D$ digits of the index starting at zero.
An atom of probability $b$ meets at most $2+bD^{k_i}$
initial digit block cells. Its conditional entropy of the initial digit block is
at most
\[
        \log 3+(\log b+qH(P_i))_+ .
\]

The random variable inside the positive part is
centered with variance $q\sigma_i^2$, so the mean
of its positive part is at most $\sqrt q\,\sigma_i/2$.
Subtract the two marginal entropies for the reverse
estimate. Pass through the joint observation and
use \eqref{normalrank} on each of the two nested pairs.
\end{proof}

\begin{theorem}[Distance to local flags of zero projection]\label{signedclip}
Let $Y=\bar F_x$ be an original signed flag and
$Y_+=\bar F_{x_+}$ the flag obtained by replacing the
weight function by equality at $t\le0$, leaving it unchanged
at $t>0$. Then
\[
 \min_{\substack{z\ \mathrm{local}\\\Pi_0z=0}}
        d(Y,z)^2
   =d(Y,Y_+)^2=\int(-\lambda_x)_+^2\,\dd h .
\]
For every original nonnegative flag from a partition filtration $Z$,
\[
       d(Y,Z)^2\ge d(Y,Y_+)^2+d(Y_+,Z)^2 .
\]

In particular $Y$ is local exactly when
$\lambda_x\ge0$ almost everywhere.
\end{theorem}
\begin{proof}
Use a common finite box for $x$ and the block fixing
$z$, enlarging to size $D>1$ if necessary. Let
$Y_q,Y_{+,q},z_q$ be sums on $q$ disjoint copies,
in the same order. The two signed sums are the flags
of the product weight functions. Each new copy of $z$ pairs
to zero with the preceding sum by \eqref{zerolocal},
so $\|z_q\|=\sqrt q\,\|z\|$.

The sum is local.
By Lemma~\ref{disjointremote} the cross pairings
of different copies of $Y$ and $z$ vanish.
Superadditivity and the norm identities give
\[
            d(Y_q,z_q)^2\le q\,d(Y,z)^2 .
\]
For $z=Z$ this is equality by \eqref{signedmetric}
and preservation of the original pair laws. The
equality also holds for $Y_+$ in place of $Y$.

Take $P_i$ in Lemma~\ref{uniformchain} to be the
successive partitions of $x$, including both ends.
Write $a_i$ for the value of $\lambda_x$ on
$(H(P_{i-1}),H(P_i)]$, omitting repetitions. In the
new basis assign weight $a_i$ to letters $k_{i-1}+1$
through $k_i$, using the specified opposite of that
basis for a negative weight. Call the sum $W$, and
write $W_+$ for the sum with weights $(a_i)_+$. Then
\[
 d(Y_q,W)+d(Y_{+,q},W_+)=O_x(q^{1/4}).
\]
Indeed, translate by a common constant $c\ge0$ making
all weights nonnegative.

For $Y_q$ the translated
partition filtration is the sum of the observations $P_i^{(q)}$
with coefficients $a_i-a_{i+1}$ for $i<l$ and
$a_l+c$ for the last. This follows on a single
chain by \eqref{normalrank} and the midpoint inequality.
For $W$ use the same coefficients on $U_i$.
The distance between sums is at most the sum of
the distances by midpoint contraction. Remove the
translation using the original signed distance
identity. Apply the same argument to the clipped
weights. The constant here may depend on the fixed
common box.

Let $B$ have weights $(-a_i)_+$ on the same letters.
The product splitting gives $W_+=W\boxplus B$.
Each single uniform letter, regarded as an observation
in a cyclic group, satisfies the self-shear by
the joint full observation, and has zero invariant
projection. Thus \eqref{shearpositive} gives
$(B,z_q)_0\ge0$ by superadditivity. Hence
\[
 \begin{aligned}
 (W_+,z_q)_0&\ge(W,z_q)_0,\\
 d(W,z_q)^2&\ge d(W_+,z_q)^2+\|W\|^2-\|W_+\|^2 .
 \end{aligned}
\]
All norms are $O(\sqrt q)$. Substituting the original
sums therefore contributes $O(q^{3/4})$ in squared distances.
Divide by $q$ and use
$\|Y\|^2-\|Y_+\|^2=d(Y,Y_+)^2$ from the common chain.
Dropping the first distance on the right proves the
lower bound, and retaining it proves the stated
inequality for $Z$.

A nonnegative partition filtration is fixed over its box because
the extended partitions at nonpositive levels are
equality. All original signed flags have zero invariant
projection by the disjoint copy argument following
Lemma~\ref{disjointremote}. Thus $Y_+$ attains the
minimum, and a local $Y$ has zero negative part.
Conversely a zero negative part gives $Y=Y_+$.
\end{proof}

In particular the choice of product opposite in
\eqref{boxparallel} cannot be replaced by a flag fixed
over a larger finite observation if the box is
nontrivial. Its squared distance to the indicated
class of local flags is the entropy of the box.

More generally, let $N$ be any opposite of $A_I$ for a
nontrivial box. Regard that box as a cyclic group with the
uniform law. The self-shear for the full observation and
\eqref{shearpositive} give $(A_I,z)_0\ge0$ for each local $z$.
Since $(A_I,N)_0=-\|A_I\|^2$, the pairing bound gives
\[
 \|A_I\|\,d(N,z)\ge (A_I,z)_0-(A_I,N)_0\ge\|A_I\|^2 .
\]
Equality in the distance bound holds for $z=0$.
Thus the squared distance to the local flags is $\mathsf H(I)$,
even without imposing $\Pi_0z=0$.

\section{Compatibility of evaluation with passage to grades}\label{evalgrade}
\sectionopening{In this section, we compare evaluation before and after
passage to the associated graded object. We use the order
of Section~\ref{shearorder} in the comparison.}

Let $P_s(z)$ denote evaluation at $s$ of interpolation
at the nodes $v\in C$ with weights $z_v$. We use the
polynomial construction and its continuous extension
in characteristic $p$. We allow $s$ to be one of the
given nodes. We first consider ordinary evaluation
of the saturated family and then its jets at $s$.

\subsection{Restriction to a subobject}
\sectionopening{In this subsection, we compare interpolation on a subobject and its quotient to derive the equality criterion \eqref{gradecontact} for passage to grades.}

For a subobject $U$ of the coefficient object $E$,
write $z|_U,z/U$ for the data obtained by restriction
and quotient on each step. Put $Y=P_s(z)$. Then
\begin{equation}\label{restrictinterp}
        P_s(z|_U)\subset Y|_U,\qquad
        Y/U\subset P_s(z/U)
\end{equation}
where inclusion refers to all upper steps. For integral
tests use the same bounds for the three problems.
Inclusion and projection send polynomials satisfying
the jet conditions to polynomials satisfying the
respective conditions. This holds at each degree and
passes to the saturated subfamilies they generate.

Indeed the inverse image of a saturated family under a
constant coefficient map is saturated, by division by
a nonzero scalar polynomial. Thus the map sends the
saturation of the generators inside the saturation of
their images. Evaluating gives the stated inclusions.

For bounded real tests round at common Frobenius levels,
which commutes with restriction and quotient. At every
continuity level of the limiting flags, quadratic
convergence gives convergence of steps in rank distance.
For example, in the two-flag law, a discrepancy across
$t$ requires either mass within $\delta$ of $t$ in the limit
law or at least $\delta^2$ per unit mass in squared
distance.

Intersections with $U$ and images in $E/U$
are continuous at these levels. Passing at common
continuity levels and then from below gives
\eqref{restrictinterp}. For unbounded inputs clip first.
The restricted and quotient weight laws add to the
original one, so both clipping errors tend to zero.

The determinant rule and the two inclusions imply
\[
 \begin{split}
 (1_U,Y)_0-\sum_{v\in C}(1_U,z_v)_0
     &=\deg(Y|_U)-\deg P_s(z|_U)\\
     &=\deg P_s(z/U)-\deg(Y/U)\ge0 .
 \end{split}
\]
Equality gives equality in both inclusions, since the
nonnegative differences of step ranks are left
continuous and integrate to zero. For a chain of
subobjects at each of which equality holds, apply
restriction first to the larger member of each interval,
then quotient by the smaller one. The equality at the
smaller member within the restriction is the original
equality there. Thus evaluation commutes with passage
to all these grades at once, by direct sums.

\additionalresult
\begin{lemma}[Error on a finite grading]\label{restrictgradeestimate}
For a finite chain
$0=C_0\subset\cdots\subset C_m=E$ let $g$ denote
passage to its grades and put
\[
 e_i=(1_{C_i},Y)_0-\sum_v(1_{C_i},z_v)_0.
\]
Thus $e_i\ge0$ and $e_0=e_m=0$. Fix one input and
let $W$ be the sum of the weight widths of all other
inputs as in Proposition~\ref{quotientwidth}.
Then
\begin{equation}\label{gradeerror}
 d\big(gY,P_s((gz_v)_v)\big)^2
                   \le 2W\sum_{i=1}^{m-1}e_i .
\end{equation}
\end{lemma}
\begin{proof}
On the $i$th section compare
\[
 A_i=(Y|_{C_i})/C_{i-1},\quad
 B_i=P_s(z|_{C_i})/C_{i-1},\quad
 D_i=P_s((z|_{C_i})/C_{i-1}).
\]

By \eqref{restrictinterp}, $B_i$ lies below both
$A_i$ and $D_i$. Write $\deg$ for the integral of
the weights in the original rank units. Restriction
to $C_{i-1}$ preserves the inclusion
$P_s(z|_{C_i})\subseteq Y|_{C_i}$, so
\[
 0\le\deg A_i-\deg B_i\le e_i,\qquad
 \deg A_i-\deg D_i=e_i-e_{i-1}
\]
by the determinant formula on the section. Thus
$\deg D_i-\deg B_i\le e_{i-1}$. In the joint law
of $A_i,D_i$ integrate the absolute weight difference
by levels. At each level the intersection contains
the step of $B_i$, giving an integral at most
$e_i+e_{i-1}$.

Let $\mu_i$ be the joint weight law of $A_i,D_i$ in
the original rank units. By \eqref{interpolstrip} both flags
lie between translates of the same flag by constants differing
by $W$. Thus $A_i(t+W)\subseteq D_i(t)$ and
$D_i(t+W)\subseteq A_i(t)$ for every $t$. Taking rational $t$
shows that $|a-d|\le W$ almost everywhere for $\mu_i$. Hence
\[
 d(A_i,D_i)^2
  =\int |a-d|^2\,\dd\mu_i(a,d)
  \le W\int |a-d|\,\dd\mu_i(a,d)
  \le W(e_i+e_{i-1}).
\]
Summing and using $e_0=e_m=0$ gives \eqref{gradeerror}. The two-line example of
Proposition~\ref{quotientwidth} attains equality for
the single cut $O$. In particular for a finite
grading flag $B$ on this chain with successive
weight gaps at least $\alpha>0$ the right side is
at most
\[
 \frac{2W}{\alpha}
 \left((B,Y)_0-\sum_v(B,z_v)_0\right).
\]
Here each gap multiplies the corresponding $e_i$,
and the constant weight term cancels.
\end{proof}\endgroup

For a square-integrable grading flag $B$, the argument
with vanishing cut errors in
Lemma~\ref{restrictgradeestimate} gives
\begin{equation}\label{gradecontact}
 (B,P_s(z))_0=\sum_{v\in C}(B,z_v)_0
     \quad\Longrightarrow\quad
     g_B P_s(z)=P_s((g_B z_v)_{v\in C}),
\end{equation}
where $g_B$ is the grading in Section~\ref{gradelimit}.

Write $Y=P_s(z)$. For $B_R=\max(-R,\min(B,R))$ and
$e(U)=\deg(Y|_U)-\sum_v\deg(z_v|_U)$ we have
\[
 (B_R,Y)_0-\sum_v(B_R,z_v)_0
       =\int_{-R}^{R}e(B(t))\,\dd t .
\]
The constant term cancels by the determinant formula.
The integrand is nonnegative and left continuous since the
squared distance of nested indicators equals the difference
of their ranks.  Letting $R\to\infty$ gives $e(B(t))=0$
at every threshold under the stated equality.
Indeed the nonnegative differences for $U=B(t)$
integrate to the difference on the left by the
determinant rule, so they vanish for each $t$.
Use the finite calculation and then the ultraproduct.
For the latter step approximate the finitely many
inputs in quadratic distance by bounded common
Frobenius meshes. The interpolation distance bound controls
both approximation errors uniformly in the grading.

Here is the fixed-level argument, also valid for jets of
any fixed length $h$. At an integral upper step generated
by $W_e$, the spaces $W_e,W_{e-1}$ are given by the finite
equations \eqref{polypres}, hence pass to the ultraproduct.
The case $e=0$ is immediate. For $e>0$ the coefficientwise
ultraproduct of the saturated families is saturated, since
inverse images by each fixed linear form commute with the
ultraproduct. It contains $W_e$, so it contains the
saturation generated by $W_e$ in the limit.
In particular the jet image of this last family is
contained in the ultraproduct of the jet images, first
in every fixed degree and then by taking the directed join.
On both sides its rank divided by $h$ is
\[
                 r(W_e)-r(W_{e-1})
\]
by the calculation following \eqref{hilbert} and
Lemma~\ref{saturation}. Thus inclusion is equality,
including at a prescribed node. Taking $h=1$ gives the
evaluation assertion.

\additionalresult
\begin{proposition}[Jets at equality]\label{gradejetidentity}
Write
\[
 \mathcal Y=\mathcal B(z),\qquad \mathcal Y'=\mathcal B((g_Bz_v)_v).
\]
In the normalization
of \eqref{familytransport}, we claim that
\begin{equation}\label{gradejetcontact}
 (B,P_s(z))_0=\sum_v(B,z_v)_0
 \quad\Longrightarrow\quad
 g_B J_{s,t}\mathcal Y=J_{s,t}\mathcal Y'
 \qquad(0<t\in\Z[1/p]).
\end{equation}
On the left of the jet identity the cuts act on every
coefficient of the jet.

\end{proposition}
\begin{proof}
First use a finite chain as above and a common level
$q=p^j$ for the inputs and $t$. Put $h=qt$ and
$J(z)=J_{s,t}\mathcal B(z)$, with ranks divided by $h$.
For any cut $U$ one has
\begin{align}
 J(z|_U)&\subset J(z)|_{U^h},&
 J(z)/U^h&\subset J(z/U),\notag\\
 0&\le \deg(J(z)|_{U^h})-\sum_v\deg(z_v|_U)
       \le \deg(Y|_U)-\sum_v\deg(z_v|_U).
       \label{jetcutdefect}
\end{align}
Indeed the polynomial maps in \eqref{restrictinterp}
induce the two maps on jets.

For a saturated upper
step $A$ filter its jets lying in $U^h$ by requiring
the first $i$ coefficients to vanish. In ordinary
rank units let $a_i$ be the rank left. Division by the
$i$th power of the local parameter at $s^{1/q}$ gives
\[
 a_i-a_{i+1}\le r(A_s\cap U),\qquad a_h=0,\qquad
 h^{-1}a_0\le r(A_s\cap U).
\]
For $U=E$ each leading image is all of $A_s$, by
multiplication by the same power. In particular $J(z)$
and $Y$ have the same weight law. Integration gives
the upper bound in \eqref{jetcutdefect}. For the lower
bound apply the law identity to $z|_U$ and use the
determinant formula.

Let $e_i^J$ denote the middle difference for $U=C_i$.
In the proof of \eqref{gradeerror} replace $P_s$ by
$J$ and the output cuts by their $h$th powers. Thus
on section $i$ the image of $J(z|_{C_i})$ lies below
both flags being compared. The two excesses of degree
over this image are at most $e_i^J$ and $e_{i-1}^J$
respectively, since their difference is
$e_i^J-e_{i-1}^J$. Denoting the first absolute moment
of the weight difference by $d_1$, we obtain
\begin{equation}\label{gradejeterror}
 d_1\big(gJ(z),J(gz)\big)
 \le 2\sum_{i=1}^{m-1}e_i^J
 \le 2\sum_{i=1}^{m-1}e_i .
\end{equation}
Here $gz$ stands for the list of graded inputs. For
$R>0$ the squared distance after clipping both flags
to $[-R,R]$ is at most $4R\sum_i e_i$, by
$|a-b|^2\le 2R|a-b|$ on this interval.

Keep the chain fixed and approximate real inputs by
bounded flags on successively finer common meshes.
At equality in \eqref{gradecontact}, for cuts of $B$,
each approximating $e_i$ tends to zero. The two
clipping errors are exactly those for ordinary
evaluation of the approximating lists before and
after grading, by the weight law just proved and
preservation of ranks. These evaluations converge in
quadratic distance by Proposition~\ref{intervar}.

Thus we may pass first to the limit at fixed $R$ and
then let $R\to\infty$. The jet flags converge by
contraction, using the interleaved copies of
\eqref{powerjet}, which respect the powers of each cut.
This proves the assertion for every finite chain of
cuts of $B$.

For the ultraproduct fix $t$ and choose a bounded mesh
approximation $\widetilde z$ on a common level $q$ with
$qt\in\mathbb N$ and $\sum_v d(z_v,\widetilde z_v)<\varepsilon$.
For every finite chain of cuts of $B$ the two jet flags for
$\widetilde z$ have distance at most $2\varepsilon$, by the
identity already proved for $z$ and contraction on each side.
This estimate is independent of the number of cuts.
At fixed $q$ the jet length is fixed, so the preceding
saturation and rank argument applies to the ultraproduct.
Removing the approximation costs at most $2\varepsilon$
more. Let $\varepsilon$ tend to zero. This proves \eqref{gradejetcontact}.
\end{proof}\endgroup

In particular, if the equality holds at all prescribed
nodes, then
\begin{equation}\label{gradejetvalues}
 D_{\mathcal Y'}=D_{\mathcal Y},\qquad
 I_v(\mathcal Y';g_B z_v)=I_v(\mathcal Y;z_v)
                         \quad(v\in C).
\end{equation}
In \eqref{gradejetvalues} we may assume $C\ne\varnothing$,
the empty interpolation being zero. The identity of
Proposition~\ref{realinterplimit} gives
$D_{\mathcal Y}=\sum_v I_v(\mathcal Y;z_v)-\|\mathcal Y\|^2<\infty$,
as required by Theorem~\ref{realjetbudget}.

Indeed \eqref{gradecontact} at one node gives equal
norms by \eqref{evalpair}. Apply Theorem~\ref{realjetbudget}
with $\Psi=g_B$. The induced family is $\mathcal Y'$
by \eqref{normjetremainder}. By Proposition~\ref{gradejetidentity}
each $T_v(\mathcal Y)$ is zero, so \eqref{normjetequality}
gives both assertions. This last deduction uses the
jet comparison only for the cuts of this grading.

\additionalresult
\begin{lemma}[Jet pairing on complementary sections]\label{jetsectionbound}
Let $r(E)=1$, $r(U)=\epsilon$ and put
$\eta=\min(\epsilon,1-\epsilon)$. Write $Y,Y_-,Y_+$
for the interpolants of the list $z$, its restriction
to $U$ and its image in $E/U$, respectively. For a
test flag $w$ put $w_-=w|_U$, $w_+=w/U$. If the
input intervals have total width $A$ and the test
interval has width $B$, then at every point $s$
\begin{equation}\label{sectionjetpair}
 \big|I_s(Y_-;w_-)+I_s(Y_+;w_+)-I_s(Y;w)\big|
                   \le AB\eta .
\end{equation}
Ranks on the two sections are in the initial units.
In particular the error does not grow with the
length of the jets used in \eqref{finitejetpairing}.

\end{lemma}
\begin{proof}
First work at a common level $q=p^j$ with $qw$
integral of weights in $[-n,n]$, $n>0$. Use $h=2n$
coefficients, dividing their ranks by $h$. Write
$T=W_n(qw)$, $T_-=T\cap U^h$, $T_+=\pi T$, where
$\pi$ is projection modulo $U^h$. These are exactly
the three tests, since $T$ is a product of steps.
Put $o=r(T_-)$ and $b=r(T_+)$. At a given weight
let $X,X_-,X_+$ be the three upper jet steps. By
\eqref{jetcutdefect},
\[
 X_-\subset X\cap U^h,\qquad \pi X\subset X_+ .
\]
Set
\[
 \begin{aligned}
 d&=r(X_-)+r(X_+)-r(X),\\
 c&=r(X_-\cap T_-)+r(X_+\cap T_+)-r(X\cap T).
 \end{aligned}
\]
The two estimates we need are
\begin{equation}\label{jetcutranks}
 -o\le c\le b,\qquad
 -(1-\epsilon-b)\le c-d\le\epsilon-o .
\end{equation}
Indeed the first restricted intersection lies in
$X\cap T$, whose image lies in $X_+\cap T_+$ with
kernel of rank at most $o$.

For the second estimate
use
\[
 c-d=r(X+T)-r(X_-+T_-)-r(X_++T_+).
\]
The first sum on the right contains $X_-+T_-$ and
maps into $X_++T_+$, with kernel of rank at most
$\epsilon$. For the lower bound its image contains
$T_+$ and for the upper bound $X_-+T_-$ contains $T_-$.

All three jet flags lie in the interval obtained by
adding the input intervals, by comparison with constant
inputs. On this interval of length $A$ we have
$\int d=0$ by the determinant formula and the jet
weight law. Thus
\[
 -A\min(o,1-\epsilon-b)\le\int c\le A\min(b,\epsilon-o).
\]
By \eqref{finitejetpairing} the signed difference in
\eqref{sectionjetpair} is $(2n/q)\int c$. The terms
from the constant $-1/2$ cancel by $\int d=0$, and
the test ranks add. Each minimum is at most $\eta$.

Translating $w$ by a constant $a$ changes the pairing
by $a\deg Y$, and similarly on each section. For grid
translations this follows by deleting initial zeros and
appending free coefficients as in Lemma~\ref{jetlimit}.
Thus the signed difference is unchanged. Center the
test interval at zero and round on common Frobenius
meshes, taking $2n/q\to B$. The rounded input widths
sum to $A+o(1)$.

Pass to the limit by \eqref{fourjet}
and Proposition~\ref{intervar}. This proves
\eqref{sectionjetpair}. Equality is possible already
for a single input on a plane. Take the input and
test of respective positive weights $A,B$ on distinct
lines, zero on their quotients, and take $U$ a third
line. The original pairing is zero and the quotient
pairing is $AB/2$, since the one-input family is constant.
\end{proof}\endgroup

For fixed square-integrable data the restricted pairing
tends to zero as $\epsilon\to0$. Indeed its absolute
value is at most $\|w_-\|\sum_v\|z_v|_U\|$ by
\eqref{fourjet} and contraction. The restricted laws
are dominated by the original ones and have mass
$\epsilon$. Clipping all the flags first in
Lemma~\ref{jetsectionbound} and then removing the clippings
therefore gives convergence of the quotient pairing
uniformly in $s$. The same argument holds under
\eqref{uitail} for lists of bounded cardinality.

\subsection{Translation separately at the nodes}
\sectionopening{In this subsection, we show that separate translations at the nodes translate the evaluation by the sum of their coefficients in \eqref{evaltranslate}.}

If each $z_v$ splits along the opposite pair $n,n'$,
then so does $P_s(z)$, and
\begin{equation}\label{evaltranslate}
 P_s((z_v\boxplus t_v n)_v)
              =P_s(z)\boxplus\left(\sum_v t_v\right)n ,
\end{equation}
where negative coefficients use $n'$ with the opposite
sign. For finite weights of the pair decompose by the
common blocks. On each block the change is by constants
at the nodes.

In integral weights changing the lower
bound of the vanishing order by a constant amounts to
twisting by the corresponding power of the linear
form at that node. The degree shift is the sum of
these constants, and saturated evaluation removes
the common scalar factor even at its zero.

Thus the
evaluated weights shift by the sum of the input
shifts. Approximate on common meshes as above, first
for the weights on the blocks and then for the pair
by finite coarsenings. Splitting is closed.
For mutually splitting opposite pairs the projection at any
continuity cut of one pair preserves the two complementary
steps at each continuity cut of the other. Thus these
projections commute. Their finite coarsenings admit a common
decomposition by products of commuting idempotents. Apply the
scalar calculation on each summand and pass to the limit by
contraction.

\subsection{Equality detected by a shear on a second box}
\sectionopening{In this subsection, we use a shear on an independent box to bound the pairing in \eqref{shearcap} and detect equality before grading.}

Let $A=\Z/p^n\Z$. Take two independent lists $E,D$
of $d$ independent uniform variables in $A$. Write
$[E]$ for the entire first observation. Suppose $x$
is equivariant with zero projection on uniform
arguments, invariant under units, and satisfies
\[
 x\preceq x,\qquad x\preceq[\,\cdot\,],\qquad
                      (x(L),[L])_0=m .
\]
Then
\[
                  V(E)=\mathop{\boxplus}_{i=1}^d x(E_i)
\]
is unchanged by a basis change over $A$. The shear
definition gives elementary additions by iteration,
the product formula supplies the other coordinates,
and Gaussian elimination over the local ring finishes
the assertion. Moreover $V(E+D)\boxplus[E]=V(D)\boxplus[E]$
by applying \eqref{fullabsorb} on each independent
pair and regrouping.

In a chosen basis $g$ let $T_\beta(D)$ be the sum
with real weights $\beta_i$ of the full observations
of the $g$-coordinates of $D$, using their specified
opposites for negative weights. They form a flat by
the product decomposition. Suppose $u$ on the first
box splits along its full pair, and that
\begin{equation}\label{shearwitness}
                w=u\boxplus T_\beta(D)
\end{equation}
is invariant under $E\mapsto E+D$ with $D$ fixed.
Allow auxiliary coordinates off both lists provided
$u$ is supported away from the second list and splits
as indicated.

Then
\begin{equation}\label{shearcap}
                      (V(E),u)_0\le m\sum_i\beta_i .
\end{equation}
Indeed $V(E)$ pairs to zero with $T_\beta(D)$ by
the separate boxes. Hence
\begin{align*}
 (V(E),u)_0&\le(V(E),w)_0=(V(E+D),w)_0\\
 &\le(V(D)\boxplus[E],w)_0-([E],w)_0\\
 &=(V(D),w)_0=(V(D),T_\beta(D))_0=m\sum_i\beta_i .
\end{align*}
The penultimate line uses superadditivity. For the
last line $V(D),w$ split along the first full pair.
Also $V(D),u$ split along each full coordinate pair
in the chosen basis of $D$, and $(V(D),u)_0=0$.

Here and below an object supported off a box may be
a signed expression. In \eqref{zerolocal} the proof
used only invariance under remote renamings outside
its supporting block, which holds for those expressions.
In the last equality use the invariance of $V(D)$
under $g$.

Here is an exact test for using a common compensating
flag in two bases. Keep the outside coordinates unchanged.

\begin{proposition}[Distance under a shear]\label{compframes}
Let $D$ be uniform on a finite abelian group $G$.
Consider two chains
\[
 G=K_0\supseteq\cdots\supseteq K_m=0,\qquad
 G=L_0\supseteq\cdots\supseteq L_n=0
\]
of subgroups with respective nonincreasing real weights
$a_i,b_j$ starting at index one. Let $T,T'$ be the
signed flags whose partitions at $t$ on this box are
the cosets of $K_{\#\{i:a_i\ge t\}}$ and
$L_{\#\{j:b_j\ge t\}}$. Put
\[
 \begin{aligned}
 H_{ij}&=K_{i-1}\cap L_{j-1}
       &&(1\le i\le m+1,\ 1\le j\le n+1),\\
 q_{ij}&=[H_{ij}:H_{i+1,j}+H_{i,j+1}]
       &&(1\le i\le m,\ 1\le j\le n).
 \end{aligned}
\]

Then
\begin{equation}\label{kernelgrid}
 (T,T')_0=\sum_{i,j}a_i b_j\log q_{ij},\qquad
 d(T,T')^2=\sum_{i,j}(a_i-b_j)^2\log q_{ij}.
\end{equation}
Equality of flags is equivalent to equality of the two
subgroups at every threshold. In particular write
$T_{a,b}(X,Y)$ for the signed coordinate sum in the
basis of two independent uniform variables on a common
finite abelian group. For every endomorphism $r$,
\begin{equation}\label{compshear}
 d\big(T_{a,b}(X+rY,Y),T_{a,b}(X,Y)\big)^2
                  =2(a-b)_+^2\log|\operatorname{im}r|.
\end{equation}
\end{proposition}
\begin{proof}
Choose representatives $R_{ij}\subset H_{ij}$ for the
quotient of order $q_{ij}$. Addition gives bijections
\[
 \prod_{s\ge i,\,t\ge j}R_{st}\ \longrightarrow\ H_{ij}.
\]
Indeed reduce first modulo $H_{i+1,j}$, filtering
the quotient by the images of $H_{it}$ for $t\ge j$.
The kernel on $H_{it}$ is $H_{i+1,t}$, so $R_{it}$
represents the successive quotient. Subtract the
uniquely determined coefficient vector and repeat with $i+1$.
The proof also works with the columns first.

Thus $D$ is a sum of independent uniform letters.
Its coset modulo $K_i$ records precisely the first
$i$ coefficient vectors, and that modulo $L_j$ the first $j$ columns.
The bijection of alphabets need not preserve addition.
By the signed product identity the two flags have
coefficients $a_i,b_j$ on the same factor $(i,j)$,
of squared full norm $\log q_{ij}$.

The opposite on
each factor uses all the other letters as complement.
This proves \eqref{kernelgrid}. Zero distance forces
equal coefficients on each nonsingleton factor. The
two coset partitions then agree at every threshold.
Take the classes containing zero. Conversely equal
subgroups give identical weight functions.

For $a\le b$ the only possible intermediate observation
is $Y$ in both bases. For $a>b$ the intermediate
kernels are $\{(0,y)\}$ and $\{(-ry,y)\}$ with
intersection of order $|\ker r|$. Both off-diagonal
indices equal $|\operatorname{im}r|$, giving
\eqref{compshear}.
\end{proof}

For $T_\beta$ order the coordinates by decreasing
coefficient and take kernels of the successive
coordinate lists. On $\Z/p^n\Z$ a shear by $p^j$
contributes $2(a-b)_+^2(n-j)_+\log p$ in squared distance.
The signed product calculation applies on the rational
and residue sides. The common letters depend on the
two chains being compared.

Call the inequality tight for the specified $u,g,\beta$
when equality holds. For a fixed $g$ the flags with a
tight inequality and a coefficient vector satisfying \eqref{shearwitness} are
closed under sums and positive dilation with the same
operations on $\beta$. Indeed the translated flags add
by the common splitting on $D$, hence invariance is
preserved. Superadditivity gives the reverse bound on
the sum. Similarly, given such data $u_v$ with coefficient vectors
$\beta_v$, evaluation is admissible with coefficient vector
$\sum_v\beta_v$ by \eqref{evaltranslate} and equivariance.

Indeed all $u_v$ split along the first full pair and along
each coordinate pair of the second list in this same basis.
The evaluation retains these splittings and is fixed under
renamings on the second list alone. For the shear $\tau$,
equivariance and \eqref{evaltranslate} give
\[
 \tau\big(P_s(u)\boxplus T_{\sum_v\beta_v}(D)\big)
 =P_s\big((\tau(u_v\boxplus T_{\beta_v}(D)))_v\big)
 =P_s(u)\boxplus T_{\sum_v\beta_v}(D).
\]
Consequently \eqref{shearcap} applies to the evaluated flag.

The constant test gives
\[
  \sum_v(V(E),u_v)_0\le(V(E),P_s(u))_0
        \le m\sum_{v,i}\beta_{v,i}
        =\sum_v(V(E),u_v)_0 .
\]
Thus \eqref{gradecontact} and \eqref{gradejetcontact}
apply at every $s$ with $B=V(E)$. In particular the
prescribed jet values are unchanged by \eqref{gradejetvalues}.
For two members $u,u'$ of the cone we likewise have
\[
 (V(E),u\boxplus u')_0=(V(E),u)_0+(V(E),u')_0 .
\]
By the translation identity in Section~\ref{shearorder}
and \eqref{graddist}, grading by $V(E)$ is isometric
on this cone and therefore on its closure.

For growing $d$ first form the grading $g_d$ by $V(E)$
at each finite stage. For any two fixed members $u,u'$
of the eventual cone the equality
\[
 d(g_du,g_du')=d(u,u')
\]
holds for all sufficiently large $d$. The graded flags
have the original weight laws. We may therefore pass to
their ultraproduct, without forming a limiting flag out of
the grading vectors themselves. For a fixed finite list
of such inputs use the common bounded approximations of
\eqref{gradecontact}, and then contraction. For varying representatives of fixed arity with uniformly
integrable squared weights the same passage applies,
provided the representatives lie in the same cone of
equality at each stage on a set in the ultrafilter.
Indeed clipping and then rounding give uniform quadratic
approximation for the evaluation comparison, while the
distance equalities hold before approximation. Finally extend the
isometry and the evaluation identities by continuity.
In particular two flags in this cone with identical
graded images coincide in the original space.

\section{Lifting a spectral interval one digit at a time}
\label{digitlift}
\sectionopening{The flag on a residue modulo $p^n$ has two descriptions.
On the associated graded object its weights are added
on the ordinary digits. On the original object it must
respect linear changes of coordinates modulo $p^n$.
These requirements are different because of the carries.
We give the induction, separating the step producing a new
interval from the extension by limits.
Proposition~\ref{prefixenergy} identifies the measure in the minimization step.}

\subsection{Two operations on a flag of length \texorpdfstring{$j$}{j}}
\sectionopening{In this subsection, we extend a flag of length $j$ by one digit in two ways and compute the graded images of $P$ and $R$ in \eqref{prgrade}.}

Write $A_j=\Z/p^j\Z$, and for uniform $L$ in $A_n$
write $L_i$ for its digit of index $i$, starting at
zero, $L_{<i}$ for its reduction to $A_i$, and
$L^+=\lfloor L/p\rfloor$ using least nonnegative
representatives. For an equivariant function $G$ on
uniform arguments in $A_j$ set on $A_{j+1}$
\[
        P(L)=G(L_{<j}),\qquad
        R(L)=[L_0]\boxplus G(L^+).
\]

For a list $\gamma$ of scalar weight functions put
\[
 B_n(L)=\mathop{\boxplus}_{i=0}^{n-1}[L_{<i}],\qquad
 D_n(\gamma,L)=\mathop{\boxplus}_{i=0}^{n-1}X_{\gamma_i}(L_i).
\]
Thus $B_n$ weights digit $i$ by $n-1-i$.
We write $u\sim_B v$ if $d(u\boxplus tB,v\boxplus tB)$
tends to zero as $t\to\infty$. This is equality after
grading by $B$, by \eqref{graddist}. It implies equality
of the weight laws since grading preserves ranks of
steps.

Choose the opposite of $B_n$ in the coordinate
splitting of the digits. Every $D_n$ splits along this
pair by \eqref{boxparallel} on its own coordinate and
by \eqref{oneprod} on the others. Thus for two such
comparisons,
\begin{equation}\label{digitupper}
 \begin{split}
 u\sim_{B_n} D_n(\gamma,L),\quad
 v\sim_{B_n} D_n(\eta,L)
 \quad\Longrightarrow\quad
 (u,v)_0\le \sum_{i<n}\int_1^p\gamma_i\eta_i\,\frac{\dd t}t .
 \end{split}
\end{equation}
Use the grading with the specified opposite and the
independent product rule.

In particular the squared
norm of $u$ is the right side with $\eta=\gamma$.
Also $\Pi_0 u=0$. For an invariant $z$, it splits
over all digit pairs by remote approximation, with
zero pairing against $B_n$ by \eqref{zerolocal}.
Consequently $(u,z)_0\le(D_n(\gamma,L),z)_0=0$.

Fix $p\ge7$ and write
\[
  0<\eta<1/4,\quad b=\ell(1-\eta/4)\ge1,\quad
  c=\ell(1+\eta/2)\le p,\quad I=(b,c),\quad
  h=1_I,\quad \tau=\log(c/b) .
\]
Use $D_j(h,L)$ for a constant list. The induction
hypotheses on $G=G_j$ are equivariance, zero projection,
invariance under multiplication by units and
\begin{align}
 G&\preceq G,\qquad P\preceq R,\notag\\
 G(E)&\sim_{B_j(E)}D_j(h,E),\qquad
                  ([E],G(E))_0=j\tau .\label{digitIH}
\end{align}
They hold at $j=0$ with $G=0$. Put
$C_j(E)=D_j(1-h,E)$.

Then
\begin{equation}\label{digitcomplement}
        G(E)\boxplus C_j(E)=[E],\qquad
        (G(E),C_j(E))_0=0,\qquad G\preceq[\,\cdot\,] .
\end{equation}
Indeed the pairing is at most zero by
\eqref{digitupper} and at least zero by
\eqref{shearpositive}. The squared norm of the sum
is $j\tau+j(\log p-\tau)=j\log p$. Its pairing with
$[E]$ is at least the same by \eqref{digitIH} and the
scalar product rule, forcing equality of flags.

To
see the last comparison, append $C_j(E')$ to the
shear identity for $G(E),G(E')$. Regroup by
\eqref{indregroup} since $E$ and $E+E'$ are each
independent of $E'$. This argument permits addition
of any equivariant term on the right of a shear
comparison when the left flag has zero projection.

On $A_{j+1}$, both $P,R$ have zero projection and
\begin{align}
 P&\preceq P,\qquad R\preceq R,\qquad P,R\preceq[\,\cdot\,],
                                                        \notag\\
 R(L+pL')\boxplus P(L')&=R(L)\boxplus P(L')
           \qquad(L,L'\text{ independent uniform}).\label{pshear}
\end{align}
For $P$ use reduction and complete the reduced
observation by the independent top digit. For $R$,
addition has coordinates
\[
        (a,U)+(a',U')=(a+a',U+U'+\chi(a,a')) .
\]

In the sum of the two $R$ flags the first observations
are the full observation of $(a,a')$. Hence the carry
is absorbed by \eqref{fullabsorb}, since the two high
variables are independent of the low pair even after
the indicated high shear. More explicitly, in the sum
with $G(U')$ remove the carry from $G(U+U'+\chi)$
by first grouping with $[(a,a')]$, using independence
of $U'$ from $(U+U',a,a')$. Now use $G\preceq G$.

This proves $R\preceq R$ and the same argument gives
\begin{equation}\label{Rmono}
 G\preceq H,\ G\preceq[\,\cdot\,]\quad\Longrightarrow
           R_G\preceq R_H
\end{equation}
for equivariant zero-projection functions. Multiplication
by a unit acts by a unit on each part and adds a function
of $a$ on the high part. Thus $R$ is unit invariant.
Also $R(L)\boxplus C_j(L^+)=[L]$ by
\eqref{digitcomplement}, giving the full comparison.
For \eqref{pshear} the low digit is unchanged and the
high argument becomes $L^++L'_{<j}$, so only $G\preceq G$
is needed.

In these coordinates the two graded descriptions are
\begin{align}
 P(L)&\sim_{B_{j+1}}D_{j+1}((h,\ldots,h,0),L),\notag\\
 R(L)&\sim_{B_{j+1}}D_{j+1}((1,h,\ldots,h),L).
                                                    \label{prgrade}
\end{align}
For the first, the new grading adds $[L_{<j}]$ to
the old one. Both arguments and the old grading
split along the full initial block pair, hence that common
translation leaves distances unchanged. For the
second, the new grading adds $j[L_0]$ to the high
grading on an independent block. This holds also for $j=0$.

\subsection{The lower pairing forced by a shear}
\sectionopening{In this subsection, we derive the lower bound \eqref{shearlower} from approximate shear invariance and compute the pairings of $P$ and $R$.}

\additionalresult
\begin{lemma}[Lower bound from an approximate shear]\label{shearminimum}
Let $a\ge0$ and let $q$ be equivariant of zero projection with
$q\preceq a[\,\cdot\,]$. Suppose $U=f(Z)$ is uniform,
$y$ is fixed over $Z$ and
\[
  d(q(E+U)\boxplus y,q(E)\boxplus y)\le\delta
\]
for any fresh uniform $E$. We have
\begin{equation}\label{shearlower}
               (q(U),y)_0\ge\|q(U)\|^2-\delta\|q(U)\| .
\end{equation}
\end{lemma}
\begin{proof}
Put $T=q(E)\boxplus y$ and $z=a[E]$.
Then by independence of $E+U$ from $Z$,
\[
 \|q(U)\|^2-\delta\|q(U)\|
       \le(q(E+U),T)_0
       \le(q(U)\boxplus z,T)_0-(z,T)_0
       =(q(U),y)_0 .
\]
For the middle bound use $q(E+U)\boxplus z=q(U)\boxplus z$.
For the last equality take $E$ on a separate full box.
Both $q(U),T$ split along its full pair by
Section~\ref{boxsplitres}. Remove the $q(E)$ term by the
independent product.
\end{proof}\endgroup

In Lemma~\ref{shearminimum} take $q=P$, $a=1$, $U=Z=L$
and $y=R(L)$. The bound $P\preceq[\,\cdot\,]$ was proved
above, and $P\preceq R$ in \eqref{digitIH} gives $\delta=0$. Since
$R(L)\boxplus C_j(L^+)=[L]$, \eqref{shearpositive}
for $P$ gives
\[
 j\tau=\|P(L)\|^2\le(P(L),R(L))_0
      \le(P(L),[L])_0=j\tau .
\]
The last equality uses the full initial block and independent
last digit. In particular
\begin{equation}\label{prnumbers}
 \begin{gathered}
 (P,R)_0=j\tau,\qquad (P,C_j(L^+))_0=0,\\
 \|R\|^2=\log p+j\tau,\qquad d(P,R)^2=\log p .
 \end{gathered}
\end{equation}
Thus the squared distance $\log p$ is independent of $j$ and of the interval.

\subsection{The new projective system}
\sectionopening{In this subsection, we use the subspace metric \eqref{mdmetric} to construct the vector and covector flags of the new projective system.}

Let $L_1,\ldots,L_d$ be independent uniforms in $A_{j+1}$.
For a subspace $U\le\mathbb F_p^d$ choose a basis of
$A_{j+1}^d$ whose first $r=\dim U$ elements reduce to a
basis of $U$. In the corresponding linear coordinates
$T_i$ put
\[
 M_d(U)=\left(\mathop{\boxplus}_{i\le r}R(T_i)\right)
        \boxplus\left(\mathop{\boxplus}_{r<i\le d}P(T_i)\right),
 \quad V_d=M_d(0),\qquad W_d=M_d(\mathbb F_p^d).
\]
All three flags are intrinsic. Indeed the transition
matrix between two such choices is block triangular
modulo $p$, with invertible diagonal blocks. Eliminate
the off-diagonal blocks with elementary operations.
Adding a multiple of an $R$ coordinate to a $P$
coordinate is allowed by $P\preceq R$. The other
operation has coefficient divisible by $p$ and is
allowed by \eqref{pshear}. Within each block use unit
invariance and self-comparison. This proves independence.

Two subspaces admit a simultaneous adapted basis by
starting with their intersection. We can therefore
compute all pairwise distances in independent
coordinates. Put $m=j\tau$, $l_p=\log p$. Then
\begin{align}
 (M_d(U),M_d(U'))_0&=dm+l_p\dim(U\cap U'),\notag\\
 d(M_d(U),M_d(U'))^2
     &=l_p\big(\dim U+\dim U'-2\dim(U\cap U')\big).
                                                     \label{mdmetric}
\end{align}
For the regrouping, on each coordinate the cone of
$P,R$ has zero projection.

To verify this let
$C=C_j(L^+)$, $A=[L]$ and $A^-$ its prescribed
opposite. Since $R\boxplus C=A$, the flag
$R^-=C\boxplus A^-$ is opposite to $R$ by
\eqref{boxparallel}. The flag $P$ splits along
$R,R^-$ by \eqref{prnumbers} and
$(P,A)_0=m$. An invariant test $z$ also splits
along the pair, since it pairs to zero with $R,C$
and $A^-$, the latter by \eqref{oneprod}. Thus
$(z,aP\boxplus bR)_0=0$ for $a,b\ge0$.
This gives the product used in \eqref{mdmetric}.

The same reasoning shows that $R^-$ has zero
projection. More precisely for every invariant $z$
the common splitting along $R,R^-$ gives
\[
 (z,P\boxplus R^-)_0=(z,P)_0-(z,R)_0=0 .
\]
Thus the representative $P\boxplus R^-$ of a
coordinate covector also has zero projection.
For its pairing with a flag on a disjoint block
use Lemma~\ref{disjointremote} on the entire signed
coordinate box, before grading.

Let $A_d$ be the full observation of the $d$ variables.
In the original coordinates set
\[
        C_d=\mathop{\boxplus}_{i=1}^d C_j(L_i^+),
             \qquad W_d^-=C_d\boxplus A_d^- .
\]
Since $W_d\boxplus C_d=A_d$, this is an opposite
of $W_d$. All $M_d(U)$ split along this pair.
Indeed
\[
 (M_d(U),W_d)_0=\|M_d(U)\|^2=(M_d(U),A_d)_0
\]
by \eqref{mdmetric} and the independent full pairing.
Also $(M_d(U),C_d)_0\ge0$ by \eqref{shearpositive}
applied to each summand in an adapted basis.
Superadditivity forces equality to zero. Subtract
$A_d$ by \eqref{boxparallel} to get the claimed
splitting. The same calculation works for a single
$P(T_i)$ in any adapted basis, by using a basis
containing this primitive coordinate. It works with
$W_d^-$ formed in any of the bases.

Grade by $V_d$, with map $g_d$. For $V_d^-$ use
the opposite of $g_dV_d$ given by the negatives of
the weights on the quotient grades, as in
Section~\ref{gradelimit}. Thus every basis change preserving
$V_d$ fixes $V_d^-$ in the target. For fixed
finite coordinates let $\iota$ be the ultralimit of
$g_d$ as $d\to\infty$. Put
\[
  F_d(U)=g_d M_d(U)\boxplus V_d^-,\qquad
  F_*(U)=\lim_{\mathcal U}F_d(U).
\]
The difference is taken before passing to the limit.

In the next three identities first read $F_*,\iota$
as $F_d,g_d$ at each sufficiently large finite $d$.
For a fixed block of size $k$ containing $U$ the
expression, for $d\ge k$, can equally be computed by
subtracting the initial block on this block from $M_k(U)$
in the grading. We justify the cancellation more
explicitly below. For $k\le d$, take $U\le\mathbb F_p^k$ and
$\beta^{(k)}=(1,\ldots,1,0,\ldots,0)$ with $k$ ones.
Choose an adapted change $a$ on this block and set
$T=aE_{\le k}$, $T'=aD_{\le k}$.
For $q_i=R$ on the selected indices and $q_i=P$ otherwise,
\[
 q_i(T_i+T'_i)\boxplus[T'_i]=q_i(T_i)\boxplus[T'_i].
\]
The pairs $(T_i,T'_i)$ are independent.  By the product
rule we may sum these identities, since in each pair the
two terms are independent with zero projection, also after
the shear.  As $[T']=[D_{\le k}]$, this proves
\eqref{shearwitness} in the original basis with
$u=M_k(U)$ and $\beta=\beta^{(k)}$.  The full first pair
splits $u$ by \eqref{boxparallel}, including the unused
coordinates.  Using the same change on $V_d$ gives
\[
 (V_d,M_k(U))_0=\sum_{i\le k}(P(T_i),q_i(T_i))_0
              =km=m\sum_{i\le d}\beta^{(k)}_i.
\]
Thus all these flags, including $V_k,V_d$, belong to
one cone of equality in the original basis.  The grading
$g_d$ preserves sums and distances on it. In the target
the grading weights and their negatives give a split
pair, so translation by $V_d^-$ preserves distances. In particular \eqref{mdmetric} gives
\[
 F_*(0)=0,\qquad (F_*(U),F_*(U'))_0=l_p\dim(U\cap U').
\]
For $U\cap U'=0$ we have
\[
 M_d(U)\boxplus M_d(U')=M_d(U+U')\boxplus V_d
\]
by a common adapted basis. Grading and translating
gives $F_*(U)\boxplus F_*(U')=F_*(U+U')$.
Likewise for disjoint $U,U'$ in a block of size $k$,
\begin{equation}\label{partialnew}
       F_*(U)\boxplus\iota M_k(U')=\iota M_k(U+U').
\end{equation}
Indeed before subtracting $g_dV_d$ the equality to
grade is
\[
 M_d(U)\boxplus M_k(U')=V_d\boxplus M_k(U+U').
\]
All terms on the smaller block use the compensating
observation on that block, with zeros outside it.
The shear and pairing conditions hold on the larger
box as well. This proves \eqref{partialnew}, including
the cancellation assertion at $U'=0$.

For a flag $Z$ denote the integral of the squared
weight over $|w|>A$ by $T_A(Z)$. Use the two-flag
law of $F_d(U)$ and $g_d V_k$, writing their weights
as $f,b$. By the finite identity
$F_d(U)\boxplus g_d V_k=g_d M_k(U)$, the law of $f+b$
is that of $M_k(U)$, and $b$ has the law of $V_k$.
On $|f|>2A$ the larger of $|b|,|f+b|$ exceeds $A$
and is at least $|f|/2$. Hence
\begin{equation}\label{fixedblocktail}
 \sup_{d\ge k} T_{2A}(F_d(U))
       \le 4T_A(V_k)+4T_A(M_k(U))\longrightarrow0.
\end{equation}
Both terms on the right concern the fixed block.
Thus $F_*(U)$ exists in the flag space by
Section~\ref{flagultra}. All three identities pass to the
limit as stated. No limit of $V_d$ itself is used.

Use $F_*(\langle v\rangle)$ for the vector flag.
For a nonzero finite covector $\phi$ supported on the
first $k$ indices define
\[
       H_*(\phi)=\iota M_k(\ker\phi)\boxplus\iota W_k^- .
\]
Here $\ker\phi$ is taken on the block. The pair
$W_k,W_k^-$ splits the larger
$V_d$ and $M_d(U)$ for $U$ in this block, by the
calculation above and independence of the extra
coordinates. Hence this pair stays opposite in the
grading and its translations commute with grading on
these flags. Indeed the projections of a finite
coarsening of the pair preserve the grading cuts.
Their induced projections on each quotient commute
with its scalar weight and also with its negative.
Pass through the coarsenings of both flags.

In particular
$V_d^-$ splits along $g_dW_k,g_dW_k^-$. For any $x$
splitting along $W_k,W_k^-$ we have
\[
 0\ge (g_dx,g_dW_k)_0+(g_dx,g_dW_k^-)_0
    \ge (x,W_k)_0+(x,W_k^-)_0=0 .
\]
Both increments vanish separately by \eqref{weakgain}.
Thus $g_d$ commutes with either translation on $x$.
Apply this first to $M_d(U)$ and then use closure of
the splitting cone under addition of $V_d^-$.
This proves the splitting of $F_d(U)$ and hence of
$F_*(U)$ along the image pair.

Let $J$ be a disjoint extra block with its own sum
$W_J$ and opposite $W_J^-$ in the original basis.
Writing $\phi'$ for extension by zero we have
\[
 \begin{aligned}
 M_{k+|J|}(\ker\phi')&=M_k(\ker\phi)\boxplus W_J,\\
 W_{k+|J|}^-&=W_k^-\boxplus W_J^- .
 \end{aligned}
\]
Both identities pass through grading by the
splittings on the two blocks. Translation along
the second pair cancels the two added terms.
Thus $H_*(\phi)$ is independent of enlargement.

For example, the two members on $J$ pair to zero with both
members on the first block by Lemma~\ref{disjointremote}.
For the negative on either block use the full pair there
and the decomposition $W^- = C\boxplus A^-$, as in
\eqref{prnumbers}, to see that it has zero invariant projection.
Thus the two pairs split one another, even though the negative
member need only be fixed by permutations of the complement
alone. Apply the translation identity first along one pair,
then along the other.
For $\phi(v)\ne0$ use \eqref{partialnew} in the
split part for $\iota W_k,\iota W_k^-$ to get
\[
 F_*(\langle v\rangle)\boxplus H_*(\phi)
 =\big(F_*(\langle v\rangle)\boxplus
             \iota M_k(\ker\phi)\big)\boxplus\iota W_k^-
 =\iota W_k\boxplus\iota W_k^-=0 .
\]

\subsection{A change of the opposite on a whole list}
\sectionopening{In this subsection, we change the opposite simultaneously for a list of flags and prove that the generated systems are isomorphic in Lemma~\ref{oppositetransport}.}

We give a simultaneous comparison which also applies in the presence
of atoms in the weight laws.

\begin{lemma}[Simultaneous change of opposite]\label{oppositetransport}
Let $u,v$ be two opposites of $n$ in a complete linear
rank model. Suppose each $x_i$ splits along both
$(n,u)$ and $(n,v)$. For $t_i\ge0$ put
\[
        y_i=x_i\boxplus t_i u,\qquad z_i=x_i\boxplus t_i v .
\]
The assignments $y_i(s)\mapsto z_i(s)$ induce an
isomorphism between the closed systems generated by
the two lists of steps in all powers. This includes
columns with $t_i=0$.

For each finite coarsening $n_0$
by intervals with endpoints of zero mass, a single
automorphism $T$ fixes each $x_i$ and satisfies
\begin{equation}\label{chopposite}
                 d(Ty_i,z_i)\le2t_i d(n,n_0).
\end{equation}
\end{lemma}
\begin{proof}
Let $0=C_0\subset\cdots\subset C_r=\top$ be the
resulting cuts of $n$ in increasing order. The two
opposites give decompositions
\[
 C_j=C_{j-1}\oplus E_j=C_{j-1}\oplus E'_j .
\]

Write $e_j,e'_j$ for the projections on the respective
blocks of the two decompositions of $\top$. By the
graph calculus these are endomorphisms. Put
\[
        T=\sum_j e'_j e_j,\qquad T^{-1}=\sum_j e_j e'_j .
\]
Indeed the map from $E_j$ to $E'_j$ induces the
identity on $C_j/C_{j-1}$, and conversely. Thus
$(T-1)^r=0$. Every step of every $x_i$ is stable under
all these projections, hence is fixed as a subobject
by $T$. With opposite roundings $u_0,v_0$ on the
respective blocks we have $Tu_0=v_0$ and
$d(u,u_0)=d(v,v_0)=d(n,n_0)$. Applying the isometry
to the two sums and using contraction gives
\eqref{chopposite}.

Take coarsenings with $d(n,n_0)\to0$. The weight laws
of $y_i,z_i$ agree, since all $Ty_i$ have the first
law and converge to $z_i$. In their joint law write
$A,B$ for the weights of $Ty_i,z_i$. At every threshold
$s$, for every $\eta>0$,
\[
 \begin{aligned}
 \partial\big(Ty_i(s),z_i(s)\big)
 &=2\Pr(A\ge s,\ B<s)\\
 &\le 2\Pr(s-\eta\le B<s)
               +8t_i^2 d(n,n_0)^2/\eta^2 .
 \end{aligned}
\]
The first equality uses equality of the two step ranks.
The strip excludes the atom at $s$. First refine,
then let $\eta\downarrow0$. Each fixed presentation
now converges in rank distance, since $T$ on every
coordinate commutes with all scalar matrices, sums,
intersections and projections. Thus all word ranks
and all distances between words are preserved.
Completing in every power proves the claim.
\end{proof}

Apply this to a simultaneous basis change on a fixed
block. Lift the change to the local ring by lifting
entries, since its determinant remains a unit. It
preserves $V_d$ and $W_k$ and transports all $M$
flags. It may transport $W_k^-$ to another opposite.
In the grading take $n=\iota W_k$, with $u,v$ the
two images of these opposites. Use $t_i=0$ for the
vector flags $F_*(\langle v_i\rangle)$ and $t_i=1$
for the bases $\iota M_k(\ker\phi_i)$ of the covector
translations.

The splittings proved above hold for
both choices. Thus all matrix ranks on this list
are preserved with the prescribed opposite restored.
On the generated model the transport is determined
by the indices of the vectors and covectors. Any two
lifts give the same action there, and composition
holds on the generators, hence on the closure.
We use this action only on that model. In particular
it need not specify the action of the lift on arbitrary
initial block data.

Finally on a block of size two the two coordinate
covectors have squared norms $l_p$ by opposition,
and squared distance $2l_p$ by translating both
back and applying \eqref{mdmetric}. A coordinate
vector pairs nonnegatively with the other covector
by \eqref{partialnew} and the formula for the
hyperplane. To see the sign before taking the limit,
write $P_i,R_i,R_i^-$ for the flags on coordinate $i$,
$M=M_d(\langle e_1\rangle)$ and $Q=P_2\boxplus R_2^-$.

In the original basis
\[
 M_2(\ker e_2^*)\boxplus W_2^-
  =(R_1\boxplus P_2)\boxplus(R_1^-\boxplus R_2^-)=Q
\]
by \eqref{splittranslations}. Grading preserves the
first translation by the preceding splitting calculation.
Thus $g_dQ$ represents the second covector. By
Lemma~\ref{disjointremote} and \eqref{conemetric}
\[
 (M,Q)_0=(P_2,Q)_0=(V_d,Q)_0 .
\]
Indeed the off-coordinate sum has zero projection
and is orthogonal to the entire cone on the second
coordinate containing $P_2,Q$.

In the grading all
images split along $g_dV_d,V_d^-$, whence
\[
 \begin{aligned}
 (F_d(\langle e_1\rangle),g_dQ)_0
 &=(g_dM,g_dQ)_0-(g_dV_d,g_dQ)_0\\
 &\ge (M,Q)_0-(V_d,Q)_0=0 .
 \end{aligned}
\]
Here only the second pairing must be preserved, as
it involves the grading flag itself. Pass to the
limit using \eqref{fixedblocktail}. Opposition with the second vector
gives the reverse inequality. For the covector
shear, the sum of any two distinct hyperplane
flags in the plane is the same, since the two
$M_2$ terms sum to $W_2\boxplus V_2$ and the
common translation is by $2W_2^-$.

The vector
shear was proved by addition of disjoint spaces.
All means are zero by additivity. The
spectral construction of Proposition~\ref{stableadjustments}
therefore gives a resolution $Y_\gamma$ in the closed
system generated by these flags. Include it in the
grading by the original embedding, with measure $\nu$
of mass $\log p$ by \eqref{mdmetric}.
We determine $\nu$ separately.

\subsection{Backgrounds for a scalar pencil}
\sectionopening{In this subsection, we split off the contribution of the background flags to the evaluation of a scalar pencil in \eqref{bginterp}.}

We spell out the splitting needed for the comparison
of the two gradings. In a resolved system call a flag
$z$ a background if it splits along every opposite
unit pair $F_1(v),H_1(\phi)$ with $\phi(v)\ne0$.
Then
\begin{equation}\label{bgpair}
        (z,F_\gamma(v))_0=(z,H_\gamma(\phi))_0=0
\end{equation}
for all weight functions and nonzero indices. At weight one
the first pairing is a constant, since two vectors
have a common covector nonzero on both.

The second
pairing is its negative. Sum over $N$ different
coordinate vectors and then over their duals. The
norm of either sum is $O(\sqrt N)$, so by
superadditivity both signs of the constant are
nonpositive. For arbitrary weight functions use the cone
$(z,x)_0\ge0$ as in \eqref{locposres} and generate
the flags from the unit system. Opposition again
forces equality. In particular $z$ splits along
all the weight function pairs. Conversely the cone of
backgrounds is closed under interpolation evaluation,
since for each opposite pair this follows from
\eqref{evaltranslate}.

In a coordinate plane, put $V_\gamma=F_\gamma(e_1)
\boxplus F_\gamma(e_2)$. Its opposite is the sum
of the corresponding dual flags. Both are independent
of the basis of the plane by the shear identities.
For a direction $v$ and complementary vector $w$,
the centered flag is the half sum of $F_\gamma(v)$
and $H_\gamma(w^*)$ in the basis $v,w$.

For any
two distinct directions use them as the basis.
The background therefore splits along this centered
opposite pair, by the two coordinate splittings.
In terms of Section~\ref{boxsplitres} its steps are stable
under the projections for every pair of centered
directions. This is exactly the background condition
in the discretization of Section~\ref{tripleflags}.

Thus, under the rank realization and extension rules
there, interpolation of a scalar pencil with backgrounds
$z_v$ gives at $s$
\begin{equation}\label{bginterp}
 P_s((F_\gamma(v)\boxplus z_v)_v)
           =P_s((F_\gamma(v))_v)\boxplus P_s((z_v)_v),
\end{equation}
and the two terms on the right are orthogonal.
To verify it, first take $\gamma=t u1_U$.
Remove half the common pair at each node by
\eqref{evaltranslate}, apply \eqref{reprlimit}
to the centered system using extremality on $U$,
and restore the total translation.

The translated
flags at evaluation are those of \eqref{onecellout}.
For disjoint cells the other components still split
along the pairs for the cell under consideration.
Indeed in any basis their pairings with both members
of a pair on this cell vanish by \eqref{centerpair}
and disjoint supports, or directly by the vector
and covector rules. Apply the calculation successively,
then approximate $\gamma/u$ by simple functions.
Orthogonality follows from \eqref{bgpair} on the
evaluated background and the cell decomposition.

This proves the same rule also
for a spectral measure whose density is as yet unknown.
For cells containing the point $1$ use the same
calculation with $u=1$ there, since the extremal
and scaling identities hold on $[1,p)$.

The old initial block flags $\iota P(T)$ for primitive
linear coordinates $T$ are backgrounds for the
new system. In fact by \eqref{mdmetric} in a basis
containing $T$,
\[
        (M_d(U),P(T))_0=(V_d,P(T))_0=m
\]
for every $U$. Such a basis can be adapted to $U$
by including the reduction of $T$ either inside
the basis of $U$ or among its complementary vectors.
Grading and subtracting gives a nonnegative pairing
with $F_*(U)$.

For the covector calculation the
pairing with $M_k(\ker\phi)$ is $m$ and that with
$W_k^-$ is $-m$ by splitting. Thus the pairing with
$H_*(\phi)$ is also nonnegative. Opposite pairs
force both values to be zero. In using
\eqref{bginterp} here one can extend a background
calculation from the generated model to the ambient
one. The unit steps, their opposite projections
and the linear operations on them are the same,
and the stability condition on the background is
tested in the ambient model.

\subsection{The grading by ordinary digits}
\sectionopening{In this subsection, we use the weighted identity \eqref{weightedcarry} to account for carries in the grading by ordinary digits.}

On two independent inputs $E,F$ of length $n$ use
the grading flag $B=B_n(E)\boxplus B_n(F)$.
It is unchanged by any invertible linear change of
the pair over $A_n$, since for every $i$ the pair
of initial blocks is changed by a bijection. If
$(L,L')$ is such a change, and the two input flags
are equivalent to digit sums in their respective
gradings by initial blocks, their sum is equivalent in $B$
to the sum of the two digit expressions. Indeed add
$tB$ first.

On the two independent blocks regroup
the translations using \eqref{conemetric}. For this
use that each combination of an input $x$ and
$B_n(L)$ has zero projection. After grading it is
the corresponding combination of the digit sum and
$B_n(L)$, since the grading preserves the pairing
with its own flag. Test against invariants as after
\eqref{digitupper}. This gives the required product
calculation for the two translated inputs as well
as for the two translated digit sums.

We may replace the digits of $L,L'$ in the latter
sum by the linear combinations of $E_i,F_i$ with
the reduced matrix, omitting all carries. Here are
details of this step. Bounded scalar weight functions satisfy
$X_\gamma\preceq M[\,\cdot\,]$ if $0\le\gamma\le M$.
Indeed the shear identity gives self-comparison and
one can append $X_{M-\gamma}$ to the right side
as in \eqref{digitcomplement}.

More generally take $r$ independent uniform scalars
$U_{ia}$ at each level $0\le i<n$, $1\le a\le r$,
all levels independent. Set
$V_{ia}=U_{ia}+f_{ia}((U_{jb})_{j<i,b})$ with
$f_{0a}=0$. For $0\le\gamma_{ia}\le M$ and constants
$b_{n-1}\ge0$, $b_{i-1}\ge b_i+M$, we have
\begin{equation}\label{weightedcarry}
 \mathop{\boxplus}_{i,a}X_{b_i+\gamma_{ia}}(V_{ia})
 =\mathop{\boxplus}_{i,a}X_{b_i+\gamma_{ia}}(U_{ia}).
\end{equation}
Descend from the highest level. At $(i,a)$ with $i>0$
write $Z=(V_{jb})_{j<i,b}$.

The triangular bijection
expresses the carry as a function of $Z$. The current
coordinate, whether changed or unchanged, is uniform
independent of $Z$. The other coordinates at this
level and the already restored higher levels are
jointly independent of this entire calculation.
With $s=b_i+M$ we have
\[
 b_i+\gamma_{ia}\le s,\qquad
 b_j+\gamma_{jb}-s\ge0\quad(j<i).
\]
Consequently the lower sum is $s[Z]\boxplus Y(Z)$,
where $Y$ uses the residual weight functions $b_j+\gamma_{jb}-s$.
By \eqref{indregroup} put $Y$ last, apply
\eqref{fullabsorb} to the current weight function and $s[Z]$,
then restore $Y$ by the same rule. This proves
\eqref{weightedcarry}.

Here take $r=2$, $U_i$ the reduced matrix applied
to $(E_i,F_i)$, $V_i=(L_i,L'_i)$ and
$b_i=t(n-1-i)$, $t\ge M$. Addition of weight functions on
each digit incorporates the whole translation $tB$.
In particular the coefficient available from every
lower digit is at least $t(n-i)$, enough even for
the translated current weight function. This proves equality
after translation and hence after grading.

In particular, in the notation of Section~\ref{varydigit},
if each array has the asserted individual digit
description, the common grading has precisely the
carry-free data there. Use the opposite of $B$ from
the individual digit pairs to identify the target
flags with the original digit expressions.

Interpolation
norm cannot decrease under grading by the weak map
argument of Section~\ref{projplanecount}. For distinct
digit pairs the scalar system on one may be taken
on a subsequence disjoint from all the others.
Their flags are backgrounds by \eqref{oneprod}
and the unit construction, with the covector flags
taken on the same subsequence.

For precision include also the common term $y$ of
Section~\ref{varydigit}. It has zero invariant projection
and is fixed over the remaining independent inputs,
by the individual array construction and
\eqref{indregroup}. Let $x_v$ denote the active
point and $x_v^0$ its carry-free expression in the
original digit coordinates. Both are fixed over
the active box. Therefore
\begin{align*}
 d\big(tB\boxplus(x_v\boxplus y),
       tB\boxplus(x_v^0\boxplus y)\big)
 &= d\big((tB\boxplus x_v)\boxplus y,
          (tB\boxplus x_v^0)\boxplus y\big)\\
 &=d(tB\boxplus x_v,tB\boxplus x_v^0)
   \longrightarrow0 .
\end{align*}

Here use only the ray of $y$ against the fixed
cone of the active box. For each digit pair the
full observation and its product opposite split
the scalar flags there by \eqref{boxparallel}.
They split the other digit terms and $y$ by
\eqref{oneprod}, moving the auxiliary coordinates
of finite approximants off that pair. Their
weighted sums thus supply an opposite to $B$
fixing all the carry-free expressions under the
identified grading of Section~\ref{gradelimit}.

To see the background condition for $y$, assign
to one digit pair a countable sequence of scalar
coordinates containing this pair and otherwise
fresh. Every vector or covector at weight one
on this sequence is an original signed observation
on a finite block by \eqref{initflag}. For each
such block approximate $y$ by words off it, using
permutations fixing the remaining inputs.

Thus
\eqref{oneprod} gives zero pairing with both
members. By \eqref{bgpair} this suffices for all
spectral weight functions. The same argument works with
any other digit pair in place of the remaining
inputs. Thus \eqref{bginterp}
splits off one pencil at a time. A common weight function
on both coordinates of a pair is removed using
\eqref{evaltranslate}. This proves the required upper comparison of interpolation norms
under the individual digit
descriptions and the representation and rank rules
already specified.

\subsection{The mass distribution of the new system}
\sectionopening{In this subsection, we compare the two gradings on the projective line to identify the new spectral measure in \eqref{newmeasure}.}

We compare the two gradings on the full projective
line of $a=p+1$ nodes. With the notation of
Section~\ref{varydigit}, take $n=j+1$ and use the data
\[
              z_v=tR(L_v)\boxplus tP(L'_v),\qquad t>0 .
\]
For a measure $\sigma$ on $[1,p)$ put
\[
 \mathcal E_\sigma(t)=
       \tfrac12 a^2t^2\sigma([1,p))
       +\tfrac12\int(at-2r_t(u))^2\,\dd\sigma(u) .
\]
This is the squared norm of interpolation on the
uncentered scalar pencil of constant weight function $t$.
Indeed add back half the common pair at each node
in \eqref{absolutenorm}. The translation is orthogonal
to the centered output by the basis pairings.

First grade by the ordinary digits. By
\eqref{prgrade} both coordinates carry $t h$ in
the first $j$ places. In addition the first coordinate
carries $t(1-h)$ at digit zero and $t h$ at digit $j$.
For $j=0$ the two extra pieces are on the same digit.
In all cases the two pieces have disjoint spectral
support, so by the previous calculation
\begin{equation}\label{compareordinary}
 \|P_s(z)\|^2\le 2(at)^2m+\mathcal E_{\dd u/u}(t).
\end{equation}
Here the extra pieces together integrate over the
whole scalar interval.

Next grade by $V_d$. The two summands have the
same compensating weight $t$ on their respective
coordinates. Their joint compensating flag is the
full observation of the pair times $t$, independent
of the chosen basis. Equality holds in \eqref{shearcap}
by \eqref{prnumbers}. Thus evaluation commutes with
this grading by \eqref{gradecontact}. By
\eqref{partialnew} the data become
\[
                tF_*(\langle v\rangle)\boxplus t\iota V_2 .
\]
The second term is a constant background. By
\eqref{bginterp} the resulting squared norm is
$2(at)^2m+\mathcal E_\nu(t)$. This proves
$\mathcal E_\nu(t)\le\mathcal E_{\dd u/u}(t)$.

For completeness the comparison determines the
measure. Set $T=\log p$ and pass to the circle of
length $T$ in the variables $x=\log u,y=\log t$.
Subtract the equal mass terms and divide by $t^2/2$.
Since $r_t(u)/t=\exp((x-y)\bmod T)$, we have
\[
  \int K(x-y)\,\dd(\log_*\nu)(x)\le\int_0^T K(x)\dd x ,
         \qquad K(x)=(p+1-2\e^x)^2\quad(0\le x<T).
\]
The periodic kernel is continuous, with equal
endpoint values. Integration over $y$ gives equality
by the equal masses, so equality holds everywhere.

For $\xi=2\pi k/T$, $k\in\Z\setminus\{0\}$,
\[
 \int_0^T K(x)\e^{-i\xi x}\dd x
    =-\frac{4(p+1)(p-1)}{1-i\xi}
       +\frac{4(p^2-1)}{2-i\xi}
    =-\frac{4(p^2-1)}{(1-i\xi)(2-i\xi)}\ne0 .
\]
Thus all nonconstant Fourier coefficients vanish.
By trigonometric polynomial approximation~\cite[Theorem~4.51]{folland}
and the prescribed mass, we obtain
\begin{equation}\label{newmeasure}
                     \dd\nu(u)=\frac{\dd u}u .
\end{equation}
This proves uniqueness
without replicating the new coordinates.

\proofstep{A lower bound before resolving the new system}
The order of the last argument can be changed. We
first give a comparison that requires no common
splitting of the added flag with the inputs.

\begin{lemma}[Energy of a common summand]\label{backgroundenergy}
At a finite list of distinct nodes let $Y$ interpolate
$x_i$ and let $Y'$ interpolate $x_i\boxplus b_i z$,
where $b_i\ge0$ and $z$ is one flag. Put $b=\sum_i b_i$
and $W=Y\boxplus b\underline z$. Then
\[
 \|Y'\|^2\ge \|Y\|^2+
 2b\sum_i(x_i,z)_0+b^2\|z\|^2+d_*(W,Y')^2 .
\]
\end{lemma}
\begin{proof}
Write $\mathcal L'$ for the new functional.
By \eqref{shiftjet} and the constant family rule,
\[
 \begin{aligned}
 \mathcal L'(Y)&\ge\|Y\|^2+b[Y,\underline z],\\
 \mathcal L'(\underline z)
      &=\sum_i(x_i,z)_0+b\|z\|^2 .
 \end{aligned}
\]
The second identity uses just the two-flag law at
each node. By Lemmas~\ref{familyadd} and~\ref{crossfamily}
in the real completion,
\[
 \|Y'\|^2+\|W\|^2-d_*(W,Y')^2
       =2[W,Y']\ge2\mathcal L'(Y)+2b\mathcal L'(\underline z).
\]
Subtract
$\|W\|^2=\|Y\|^2+2b[Y,\underline z]+b^2\|z\|^2$.
\end{proof}

\begin{proposition}[Logarithmic measure of the new system]\label{prefixenergy}
Before lifting the weight functions through the initial
weak map, the target measure $\nu_0$ in the minimization
for $F_*,H_*$ satisfies
\[
                  \dd\nu_0(u)=\frac{\dd u}{u}\quad(1\le u\le p).
\]
The scalar calculation on the ordinary digits and the plane
norm comparison suffice, independently of \eqref{bginterp}
for the new system.
\end{proposition}
\begin{proof}
Stop the proof of Proposition~\ref{stableadjustments}
for the generated system $F_*,H_*$ once the image
of its basis under the first weak map has a
resolution.

As in Section~\ref{recoverflags}, this uses
only the descent through embeddings up to this point.

Write $X^0$ for the system generated by $F_*,H_*$ at the
present length $j$, and $X$ for its image under the minimizing
map. For each $t>0$ take $Y=tX^0$ and $\gamma\equiv t$ in
\eqref{sourceequals}. The source pair is compatible by
dilation, and the image of $Y$ is $X_\gamma$ since the map
commutes with dilation. We use the resolution of $X$ here,
prior to lifting any nonconstant weight function.
Denote the target measure by $\nu_0$. Its mass is
$\log p$. The source norm equality \eqref{sourceequals}
for the constant weight function $t$ and \eqref{uncenteredline}
give
\[
 \left\|\mathcal B\big((t F_*(\langle v\rangle))_v\big)\right\|^2
                      =\mathcal E_{\nu_0}(t).
\]
The uncentered identity uses just the two basis
components and shear invariance. Inclusion from the
generated model into the ambient grading preserves
the norm by the finite section equations.

Use the same two gradings as in \eqref{compareordinary}.
For the grading by the initial block fix $d\ge2$ and take $x=P$
in \eqref{shearcap}. In the basis starting with
$L_v,L'_v$ the compensating coefficients for $z_v$
are $(t,t,0,\ldots,0)$. Indeed $R,P\preceq[\,\cdot\,]$,
and $t[D_1,D_2]$ on the second list is unchanged by
the basis change in the first two coordinates. By
independence and \eqref{prnumbers},
\[
 (V_d,z_v)_0=t(P,R)_0+t\|P\|^2=2mt .
\]

Thus the coefficient vectors add in a single basis, and at every
$s$, including each of the $a$ nodes,
\begin{equation}\label{prefixcontacts}
 2amt=\sum_v(V_d,z_v)_0\le(V_d,P_s(z))_0\le 2amt .
\end{equation}
For $j=0$ the grading is trivial. In all cases
\eqref{gradecontact} gives preservation of the norm
and \eqref{gradejetcontact} gives the jet identities
before taking the limit in $d$. Only the norm is
needed here. After grading and passage to the limit
apply Lemma~\ref{backgroundenergy} with
\[
     x_v=tF_*(\langle v\rangle),\qquad
     z=t\iota V_2,\qquad b_v=1 .
\]

By \eqref{partialnew} the shifted input is
$t\iota M_2(\langle v\rangle)$. Its squared norm
is $t^2(2m+\log p)$, whereas the two summands
have squared norms $t^2\log p$ and $2t^2m$.
Thus $(x_v,z)_0=0$ even before identifying any
nonconstant weight function. With $W,Y'$ as in the lemma,
\[
 \mathcal E_{\nu_0}(t)+2(at)^2m+d_*(W,Y')^2
       \le\|P_s((z_v)_v)\|^2
       \le\mathcal E_{\dd u/u}(t)+2(at)^2m ,
\]
where $z_v$ denotes the original two-coordinate data
of \eqref{compareordinary}.

The upper bound uses
only the original scalar cells in the ordinary
grading. Integrating the periodic inequality as
above gives equality at every $t>0$. Therefore
$\dd\nu_0=\dd u/u$ by \eqref{invertmeasure}, and
$Y'=W$ in generic distance. Only now apply
Proposition~\ref{weakresolution} to lift the weight functions.
As for the initial scalar system, all positive scales
are regular. This argument makes no replication
assumption on the new basis.
\end{proof}

\section{Projection and truncation of digit weight functions}\label{digitproj}

\sectionopening{In this section, we study the effect of forgetting a digit
on the flags of Section~\ref{digitlift}. We first compute the
projection by averaging over independent copies of this digit.}

\subsection{Averaging over the forgotten coordinate}
\sectionopening{In this subsection, we approximate projection onto the flags fixed over $E$ by averaging independent copies of the forgotten coordinate, with error bounded by \eqref{freshdistance}.}

Write $\Pi_E$ for projection onto the closed convex cone of
flags fixed over $E$. Let $y(E,F)$ be equivariant on independent
uniform pairs, and choose $F_i$ on disjoint fresh blocks, also
independent of $E$. Put $y_i=y(E,F_i)$ and
\[
 f_N(z)=N^{-1}\sum_{i=1}^N d(y_i,z)^2,\qquad
 b_N=\arg\min f_N,\quad a_N=f_N(b_N).
\]
The proof of \eqref{asymvar}, with finite averages, gives
\[
 f_N(z)\ge a_N+d(z,b_N)^2,\qquad
 a_N=N^{-1}\sum_i\|y_i\|^2-\|b_N\|^2 .
\]

For the identity minimize on the ray of $b_N$. Symmetry
makes all $d(y_i,b_N)$ equal for $i\le N$, so
\[
 M\le N\quad\Longrightarrow\quad
 a_M+d(b_M,b_N)^2\le f_M(b_N)=a_N\le f_N(0)=\|y_1\|^2 .
\]
Hence $a_N$ converges and $(b_N)$ is Cauchy. Every permutation preserving $E$ fixes all sufficiently
remote $y_i$. Its action changes $f_N$ by $O(1/N)$ uniformly
on bounded balls, so the limit of $b_N$ is fixed over $E$.
On this fixed cone $f_N(z)=d(y_1,z)^2$, giving
\begin{equation}\label{forgetmean}
                   b_N\longrightarrow\Pi_E y_1 .
\end{equation}

The same conclusion holds when the retained observation
$E$ has unequal fibre sizes, provided the point on the
pair is fixed by the stabilizer of $(E,F)$ and the
$F_i$ are fresh independent copies of $F$ on disjoint
coordinates. Indeed exchange of the fresh blocks preserves
$E$ and realizes every finite permutation of the copies.
Every permutation fixing $E$ fixes the pair $(E,F_i)$
for all sufficiently large $i$. Thus the limit of the
means is fixed over $E$, and on this fixed cone all the
squared distances in $f_N$ are equal to $d(y_1,z)^2$.
This identifies the limit with $\Pi_Ey_1$ without
replacing $E$ by a larger uniform observation.

If $Z$ is independent of the joint observation $(E,F)$, then
$\Pi_{Z,E}y(E,F)=\Pi_Ey(E,F)$. Indeed realize this joint law
with $F_1=F$ on a fresh block away from $(Z,E)$ by matching
the fibres, and take all further copies off the same retained
block. The two applications of \eqref{forgetmean} have identical
finite means.
If in addition $x(Z)$ has zero projection, then
\[
 \Pi_{Z,E}\big(x(Z)\boxplus y(E,F)\big)
             =x(Z)\boxplus\Pi_E y(E,F).
\]
Indeed a finite mean belongs to the closed convex hull of
its inputs by nearest point projection. Translation by
$x(Z)$ embeds the fixed cone over $(E,F_1,\ldots,F_N)$
isometrically by \eqref{indregroup}, hence carries this
hull and its mean to their translated counterparts.

For any grading $g$ let $b_N'$ be the mean of $g y_i$.
Apply the variance inequality at $g b_N$ and use contraction
and preservation of norms. This yields
\begin{equation}\label{meanupper}
          \|b_N\|^2+d(g b_N,b_N')^2\le\|b_N'\|^2 .
\end{equation}
The grading may depend on $N$.

\begin{lemma}[Error of a finite mean]\label{freshbound}
In \eqref{forgetmean} put
\[
 P=\Pi_E y_1,\qquad D=d(y_1,y_2),\qquad A=d(y_1,P)^2.
\]
For any
finitely supported probability weights $\lambda_i$
let $b$ minimize $f(z)=\sum_i\lambda_i d(y_i,z)^2$
and put $a=f(b)$. For a fresh index $*$ one has
\begin{equation}\label{freshdistance}
 2d(b,P)^2\le d(y_*,b)^2-a
       \le D^2\sum_i\lambda_i^2 .
\end{equation}
In particular $d(b_N,P)\le D/\sqrt{2N}$.
\end{lemma}
\begin{proof}
For the first inequality, $a+d(b,P)^2\le f(P)=A$.
Also apply the variance inequality at $b$ to the
uniform mean of a growing list of fresh copies.
They all have distance $d(y_*,b)$ to $b$ by
symmetry. Their mean tends to $P$ by \eqref{forgetmean}
and their minimum tends to $A$ by the ray formula
for the minimum. Hence $d(y_*,b)^2\ge A+d(b,P)^2$.

For an index $i$ in the support let $b'$ be the
mean after exchanging $y_i$ and $y_*$. This exchange
is an isometry fixing the other inputs. With
$\Delta_i=d(y_*,b)^2-d(y_i,b)^2$ one has
\[
 d(b,b')^2\le f(b')-a=\lambda_i\Delta_i .
\]
The quadrilateral inequality used in \eqref{lipschitz}
gives
\[
 2\Delta_i=d(y_*,b)^2-d(y_i,b)^2
      +d(y_i,b')^2-d(y_*,b')^2\le 2D\,d(b,b').
\]
Thus $0\le\Delta_i\le\lambda_i D^2$, including when
$b=b'$. Sum with weights $\lambda_i$.
\end{proof}

This argument requires that the inputs on remote
copies be fixed by each given permutation over $E$
once the copies avoid its support. In \eqref{forgetmean}
this follows from equivariance on the pair of
observations. For a signed expression involving an
opposite one must verify the stabilizer separately.

\begin{lemma}[Transport of means by a contraction]\label{pairvariance}
Let $g$ be a contraction between complete CAT$(0)$
spaces and let $z_i$ be a finite list such that
$z'_i=gz_i$ belong to a common Euclidean convex
subset. Write $b_\lambda,b'_\lambda$ for the two
means with weights $\lambda$, and $a_\lambda,a'_\lambda$
for the respective minimum mean squared distances.
For probability weights $\lambda,\mu$ put
\[
 e_{\lambda\mu}=\sum_{i,j}\lambda_i\mu_j
     \big(d(z_i,z_j)^2-d(z'_i,z'_j)^2\big).
\]

Then
\begin{align}
 d(gb_\lambda,b'_\lambda)^2
 &\le a_\lambda-a'_\lambda\le\tfrac12 e_{\lambda\lambda},
 \notag\\
 d(b_\lambda,b_\mu)^2
 &\le d(b'_\lambda,b'_\mu)^2+e_{\lambda\mu}.
 \label{pairtransfer}
\end{align}
If $g$ preserves the distances of the input pairs,
it carries all these means to their corresponding
means and preserves all distances between them.
\end{lemma}
\begin{proof}
The variance inequality in the target and contraction give
\[
 a'_\lambda+d(gb_\lambda,b'_\lambda)^2
 \le \sum_i\lambda_i d(gb_\lambda,gz_i)^2
 \le \sum_i\lambda_i d(b_\lambda,z_i)^2=a_\lambda .
\]

Apply it on the source first for
$\lambda$ at $b_\mu$ and then for $\mu$ at each
$z_i$. This gives
\[
 a_\lambda+d(b_\lambda,b_\mu)^2+a_\mu
       \le\sum_{i,j}\lambda_i\mu_j d(z_i,z_j)^2 .
\]
For the images this is an equality by Euclidean
expansion. Indeed one may close the convex subset
and project to it before minimizing. Subtract,
first for $\mu=\lambda$ and then in general.
When the errors vanish, contraction gives the
opposite comparison of distances as well.
\end{proof}

\subsection{A minimum on the elementary abelian group}
\sectionopening{In this subsection, we compute the projection on an elementary abelian group as the pointwise minimum in \eqref{mindigit}.}

Here $E,F$ are independent uniform vectors of digits,
$T=E+F$ with componentwise addition, and $D_\alpha$
means the sum of the scalar flags for an array $\alpha$.
For bounded nonnegative arrays $\alpha,\beta$ we claim
\begin{equation}\label{mindigit}
 \Pi_E\big(D_\alpha(F)\boxplus D_\beta(T)\big)
                         =D_{\alpha\wedge\beta}(E).
\end{equation}
Put $\delta=\alpha\wedge\beta$, $x=D_\delta$,
$b'=D_{\beta-\delta}$, and for $r>0$ bounding $\alpha$ put
\[
 a=D_{(\alpha-\delta)/r},\qquad
 a'=D_{1-(\alpha-\delta)/r}.
\]

We use $a\boxplus a'=[\,\cdot\,]$ and the scalar shear
rule on each digit, which gives $D_\lambda\preceq D_\mu$
for $\lambda\le\mu$ by regrouping the independent digit
pairs. Set
\[
 C=[E]\boxplus a'(F),\qquad
 A^-=C\boxplus [E,F]^- .
\]
Then $A^-$ is opposite to $a(F)$ by \eqref{boxparallel}
and $a(F)\boxplus C=[E,F]$. To see which flags split
along this pair, it suffices for $v$ fixed over $(E,F)$
to verify
\[
      (v,a(F))_0+(v,C)_0\ge(v,[E,F])_0 .
\]

For $v$ fixed over $E$ this follows by independence.
For $v=x(F)$ use additivity against $a(F),a'(F)$ in
the digit basis. For $v=b'(T)$ use
\[
 C=a(E)\boxplus\big(a'(T)\boxplus a'(F)\big),\qquad
 (b'(T),a'(T))_0=(b'(T),[T])_0
\]
by self-shear of $a'$ and
$(\beta-\delta)(\alpha-\delta)=0$. The remaining pairings
are zero by independence. This proves the three splitting
assertions.

Now put $U=x(F)\boxplus D_\beta(T)$. Regrouping on the
independent blocks $F,T$ and using self-shear gives
\[
 U=(x(E)\boxplus x(F))\boxplus b'(T).
\]
Hence $U$ splits along the pair too. On the other hand
$x\preceq D_\beta$ applied to $-E,T$ and $x(-E)=x(E)$
give $U=x(E)\boxplus D_\beta(T)$. For every $v$ fixed
over $E$ we therefore have
\[
 \begin{aligned}
 (v,D_\alpha(F)\boxplus D_\beta(T))_0
    &=(v,U\boxplus r a(F))_0\\
    &=(v,U)_0+r(v,a(F))_0=(v,x(E))_0 .
 \end{aligned}
\]
The last equality uses the product with the independent
block $T$. Minimizing the squared distance proves
\eqref{mindigit}.

We shall also need the finite version, in which the
coordinates being averaged lie in one Euclidean flat.
We first record the choice of bases that allows this.

\begin{lemma}[Independent changes of basis on spectral sets]\label{cellbasis}
In a resolved system choose finitely many disjoint
measurable sets of the spectral variable. On each set
choose an arbitrary basis of the same finite block.
All coordinate pairs with nonnegative bounded weight functions
supported on the respective sets split one another.
Pairs from different sets are orthogonal. In particular
the basis may be changed separately on each set.
\end{lemma}
\begin{proof}
For weight functions on a single set use compatibility and
\eqref{splittranslations}.

On two different sets the
weight function inner product is zero. Two vectors can be
made coordinate vectors in one basis, allowing a
repeated index and rescaling. The same holds for
two covectors. For a mixed pair $v,\phi$ start the
basis with $v$ and complete in $\ker\phi$ if
$\phi(v)\ne0$.

If $\phi(v)=0$, complete $v$ first
in $\ker\phi$ and adjoin one vector outside it.
In either case these are a coordinate vector and
a coordinate covector up to rescaling. Thus all four
pairings vanish by the basis computation preceding
\eqref{centerpair}. This checks splitting without
requiring a single basis adapted to the two bases.
\end{proof}

\begin{proposition}[Distances between finite means]\label{capfinite}
Take $N$ independent copies $F_i$ on fresh blocks
independent of $E$. Put
\[
 y_i=D_\alpha(F_i)\boxplus D_\beta(E+F_i),\qquad
 D=D_{\alpha\wedge\beta}(E),\qquad
 H^2=\|D_{\alpha\vee\beta}(E)\|^2
\]
with digitwise addition. For probability weights
$\lambda=(\lambda_i)$ the mean $b_\lambda$ minimizing
$\sum_i\lambda_i d(y_i,b)^2$ satisfies
\begin{align}
 \|b_\lambda\|^2&=\|D\|^2+H^2\sum_i\lambda_i^2,\notag\\
 d(b_\lambda,D)^2&=H^2\sum_i\lambda_i^2,\qquad
 d(b_\lambda,b_\mu)^2=H^2\sum_i(\lambda_i-\mu_i)^2 .
 \label{capmetric}
\end{align}
\end{proposition}
\begin{proof}
Use one scalar basis containing every digit of
$E,F_1,\ldots,F_N$. Refine the spectral space by
all comparisons $\alpha_k\ge\beta_k$, one per digit
$k$.

On a cell keep $E$ and choose, for each $i$,
\[
 G_{ik}=
 \begin{cases}
 F_{ik}&\alpha_k\ge\beta_k,\\
 E_k+F_{ik}&\alpha_k<\beta_k .
 \end{cases}
\]
These form a basis together with the digits of $E$.
On the first region the scalar shear replaces
$E_k+F_{ik}$ by $E_k$ in the sum with $F_{ik}$.
On the second it replaces $F_{ik}$ by $-E_k$
in the sum with $E_k+F_{ik}$. Multiplication by
$-1$ leaves the flag unchanged.

To perform the
calculation, first split the two original weight functions
by cells in the basis $F_i,E+F_i$, using all the
digits of the two arguments. Then on each cell
regroup after the shear. Lemma~\ref{cellbasis}
justifies summing the results in the new bases.

Thus $y_i=D\boxplus Z_i$, with $Z_i$ carrying
the maximum on the coordinates $G_{ik}$ cell by cell.
The $Z_i$ are mutually orthogonal, of norm $H$,
and orthogonal to $D$ in a common flat. The Euclidean
weighted average minimizes in the whole cone by
projection to this flat, proving \eqref{capmetric}.
\end{proof}

\subsection{The upper bound in the presence of carries}
\sectionopening{In this subsection, we combine \eqref{meanupper} with the digit grading to bound the norm of the projection when addition involves carries.}

Return to $A_n$, and suppose $q$ is equivariant with
$q(F)\sim_{B_n(F)}D_n(\gamma,F)$, $\gamma$ bounded and
nonnegative. For $\theta\ge0$ write
\[
 Q(E)=\Pi_E\big(q(F)\boxplus\theta[E+F]\big),\qquad
 D=D_n(\gamma\wedge\theta,E).
\]
With $g_E$ grading by $B_n(E)$ we have
\begin{equation}\label{capupper}
           \|Q(E)\|^2+d(g_E Q(E),g_E D)^2\le\|D\|^2 .
\end{equation}
Indeed apply \eqref{meanupper} with grading by
$B_n(E)\boxplus\mathop{\boxplus}_{i\le N} B_n(F_i)$.

By \eqref{weightedcarry} and the preceding translation argument
the graded inputs are the images of
$D_\gamma(F_i)\boxplus\theta[T_i]$, using digit vectors
and digitwise sums $T_i=E+F_i$. These flags split along
the grading and its digit opposite, since on each digit
the full pair is unchanged by the linear substitution.
The same holds on the unused coordinates by independence.
Grading is isometric on this convex set, so the graded
mean is the image of the ordinary mean of these new
inputs.

By \eqref{forgetmean} and \eqref{mindigit} this
ordinary mean tends to $D$. Replace $b_N$ by $Q(E)$
and $b_N'$ by the image of $D$ with error $o(1)$ in
\eqref{meanupper}. The extra grading coordinates drop
out of the distance by \eqref{graddist} and
\eqref{indregroup}, since both arguments are fixed over
$E$.

\subsection{Subtracting a constant by changing the complement}
\sectionopening{In this subsection, we change the complement to subtract a constant from the digit weights and obtain the estimate \eqref{clipupper}.}

Take $\theta\ge0$ and bounded nonnegative weight functions $\alpha$.

Take $E$ a pair of independent $A_n$ coordinates, $F_i$
disjoint fresh pairs, and put
\[
 N_i=[E+F_i]\boxplus[E,F_i]^- ,\qquad
 y_i=u\boxplus\theta N_i .
\]
The opposite of the full box uses the original outside
coordinates. Thus $N_i$ is an opposite to $[E]$ in
the basis $(E,E+F_i)$. It is also an opposite to
$[F_i]$ in the basis $(F_i,E+F_i)$. Its dependence on
the complement is essential. Assume $u$ fixed over
$E$, with digit description $D_\alpha(E)$ for the
combined list of digits, relative to the sum $B_E$
of the two gradings by initial blocks. Define
\[
  M=D_{\alpha\wedge\theta},\quad K=D_{\theta-(\alpha\wedge\theta)},
  \qquad \xi=D_{(\alpha-\theta)_+}(E).
\]

Let $b_N$ be the mean of $y_1,\ldots,y_N$.
We claim
\begin{equation}\label{clipupper}
             \|b_N\|^2\le\|\xi\|^2+\frac{\|K(E)\|^2}N .
\end{equation}
If $b_N\to z$ with $z$ fixed over $E$ and
$\|z\|=\|\xi\|$, then $z\sim_{B_E}\xi$.

To prove this, grade by $B_E\boxplus\mathop{\boxplus}_{i\le N}B_{F_i}$.
Write $T_i$ for the digitwise sum and
$n_i=[T_i]\boxplus[E,F_i]^-$.
The images of the $y_i$ are the images of
\[
        y_i'=(\xi\boxplus M(E))\boxplus\theta n_i .
\]
Indeed in both bases the first summand splits along
the full pair of $E$ with the indicated complement
by \eqref{boxparallel}. The sum is a translation by
the negative member. To check passage through grading,
the pair $[E],N_i$ goes to the pair of images of
$[E],n_i$ by carry removal for $[E+F_i]$ and splitting
along the full box of $(E,F_i)$.

These images remain
opposite, since the digit pair splits along the grading.
A contracting grading preserves translation of any
flag splitting along such a pair. Indeed its two
pairings can only increase and their sum is at most
zero, so both are preserved. The segment to the
translating member is therefore mapped isometrically.
This proves the assertion, including the change of
opposite.

All $y_i'$ split along the digit grading pair.
We compute their mean before grading. In the
digit variables put $s_i=M(E)\boxplus\theta n_i$.
Since $M\preceq\theta[\,\cdot\,]$ and $M(-F_i)=M(F_i)$,
\[
 \begin{aligned}
 M(E)\boxplus\theta[T_i]&=M(F_i)\boxplus\theta[T_i],\\
 s_i&=M(F_i)\boxplus\theta n_i,\qquad
                  s_i\boxplus K(F_i)=0 .
 \end{aligned}
\]
For the second line translate the first by the negative
full box and use $M(F_i)\boxplus K(F_i)=\theta[F_i]$.

The pairs $s_i,K(F_i)$ lie on separate coordinates
in the single basis
\[
                E+\sum_{i=1}^N F_i,\ F_1,\ldots,F_N
\]
with digitwise addition. In fact deleting $F_i$ in
this basis leaves exactly the observation of $T_i$
and all $F_k$ for $k\ne i$. This gives the prescribed
opposite on $F_i$. Thus these pairs generate mutually
orthogonal lines. Moreover
\[
 (\xi,s_i)_0=(\xi,M(E))_0-\theta(\xi,[E])_0=0,\qquad
                    (\xi,K(F_i))_0=0 .
\]

The first identity uses splitting in the basis $E,T_i$
and the pointwise identity
$(\alpha-\theta)_+(\alpha\wedge\theta)=\theta(\alpha-\theta)_+$.
Consequently $\xi$ splits along all these lines, and
$y_i'=\xi\boxplus s_i$ by the same translation.
Their mean in the resulting Euclidean flat is
$\xi\boxplus N^{-1}\mathop{\boxplus}_{i\le N}s_i$,
at squared distance $\|K(E)\|^2/N$ from $\xi$ and
of squared norm $\|\xi\|^2+\|K(E)\|^2/N$.
Apply \eqref{meanupper}. In the equality limit the
graded distance to the image of $\xi$ tends to zero.
Replace $b_N$ by $z$ and discard the extra coordinates
as in \eqref{capupper}.

\section{Recovering a flag from two gradings}\label{twogrades}
\sectionopening{In this section, we recover the flag from the two gradings
by using the projection formulas of Section~\ref{digitproj}.}

Retain $n=j+1$ and the notation of Section~\ref{digitlift}.
Write $L_a$ for the linear observation with coefficient
vector $a$ in a free list over $A_n$, and $\bar a$ for
its reduction modulo $p$. In this section $L_{e_i}$
denotes a whole residue, and digit subscripts are
applied only to a single residue. Set
\[
 \Lambda_i(\rho,\gamma)=
 \rho h\,1_{i<j}+\gamma(1-h)1_{i=0}+\gamma h\,1_{i=j}
                    \qquad(0\le i\le j).
\]

For $j=0$ the two final terms combine to $\gamma$.
For all $j$,
\begin{equation}\label{liftgram}
 \sum_i\int\Lambda_i(\rho,\gamma)\Lambda_i(\sigma,\delta)
              \,\frac{\dd u}u
       =\rho\sigma m+\int\gamma\delta\,\frac{\dd u}u .
\end{equation}
All integrals here are on $[1,p]$. We call $q$ a
lift of $(\rho,\gamma)$, $\rho\ge0$ and $\gamma$ bounded
measurable nonnegative, if it is equivariant with zero
projection and satisfies
\begin{align}
 q&\preceq\rho[\,\cdot\,],&
 (q(L),P(L))_0&=\rho m,\notag\\
 \iota q(L_{e_1})&=\rho\iota P(L_{e_1})\boxplus Y_\gamma(e_1),
 &
 q(L)&\sim_{B_n(L)}D_n(\Lambda(\rho,\gamma),L).
 \label{liftdef}
\end{align}
By \eqref{partialnew}, \eqref{prgrade} and \eqref{prnumbers},
$P,R$ lift $(1,0),(1,1)$ respectively. In particular
the constant weight function in the second grading represents
a single new scalar direction.

\subsection{Transport, splitting and uniqueness}
\sectionopening{In this subsection, we compute the pairing of two lifts in \eqref{liftisom} and deduce uniqueness for prescribed data in the two gradings.}

A finite basis change on the list acts isometrically
after grading by $V_d$ since it preserves $V_d$ for all
sufficiently large $d$. On the unit vectors it acts
by the reduced matrix, by the definition of $M_d(U)$.
On unit covectors supported beyond the changed block
it acts trivially, using their expression on that tail
alone.

Thus the action on every $Y_\gamma(v)$ is
by the reduced matrix. Indeed apply \eqref{tailresult}
to the cone of pairs on which the actual and prescribed
actions agree, using the two copies of the system
related by the reduced matrix.

The graph is closed and
stable under the required operations by equivariance.
Explicitly, write $T$ for the actual action on the
graded space and $S$ for the action on the generated
model, included by $i$ in that space. For the moved
block $I$ the closed cone
\[
           \{x:T i(x)=i(Sx)\}
\]
contains every unit vector flag and every unit
covector flag vanishing on $V_I$. The maps on the
two sides commute with interpolation by preservation
of the linear operations.

Thus \eqref{tailresult}
places every vector weight function in the cone, including
those supported on $I$. No action on the other
covector weight functions is needed here.
Completing a primitive coefficient vector to a basis now gives
\begin{equation}\label{lifttransport}
 \iota q(L_a)=\rho\iota P(L_a)\boxplus Y_\gamma(\bar a)
                      \qquad(\bar a\ne0).
\end{equation}

To regroup the terms in \eqref{lifttransport}, choose a basis $a_i$ obtained by a finite basis
change, write $P_i=P(L_{a_i})$ and put
\[
 U_i=\iota P_i,\qquad
 U_i^-=\lim_{\mathcal U}
   \left(g_d\left(\mathop{\boxplus}_{k\le d,\ k\ne i}P_k\right)
                                      \boxplus V_d^-\right).
\]
These are opposite by addition in the tight cone.
Indeed the omitted sum and $P_i$ add to $V_d$ and
the distance from the omitted sum to $V_d$ is $\sqrt m$.
The difference laws reduce to the single omitted
coordinate as after \eqref{partialnew}. For any finite
set of indices all these lines form a flat by the same
argument applied to the partial sums in this basis.

For $v\ne0$ let $M=M_d(\langle v\rangle)$ and
$S=\mathop{\boxplus}_{k\le d,\ k\ne i}P_k$. By
\eqref{mdmetric} and the pairing of $M$ with each $P_k$,
\[
 d(S,M)^2\le(d-1)m+dm+l_p-2(d-1)m=m+l_p .
\]
After grading and common subtraction this implies
$(U_i^-,Y_1(v))_0\ge0$. Since $U_i$ is a background,
\eqref{bgpair} and opposition give equality. For a
unit covector in the unchanged tail beyond $i$ the
splitting follows directly.

In fact its representative
$z$ is supported in that tail. In the chosen basis
$S,P_i,V_d$ split along the full coordinate pair at
$i$, and $z$ is independent of this coordinate in
the sense of \eqref{zerolocal}. Thus
\[
       (S,z)_0=(V_d,z)_0
\]
by the independent product with $P_i$ on the separate
coordinate. Equivalently one uses \eqref{conemetric}
on the ray of $P_i$ and the cone supported off that
coordinate. Grading increases the left pairing and
preserves the right. Subtraction gives a nonnegative
pairing with $U_i^-$, hence equality as above.

Apply \eqref{tailresult} to the cone splitting along
$U_i,U_i^-$, stable by \eqref{evaltranslate}. Hence
the two pairings below sum to zero. The first
vanishes separately by \eqref{bgpair}, since $U_i$
is a background. We obtain
\begin{equation}\label{prefixsplit}
       (U_i,Y_\gamma(v))_0=(U_i^-,Y_\gamma(v))_0=0
                  \qquad(v\ne0).
\end{equation}
This permits separation of the
initial block translations from all the vector weight functions in
any one basis.

\Needspace{4\baselineskip}\proofstep{Pairing and uniqueness of lifts}
On a coordinate of the basis each lift has a tight
coefficient vector with entry $\rho$ there and zero
elsewhere. The shear is exactly the first comparison
in \eqref{liftdef} and the pairing with all other
initial blocks vanishes. Hence two lifts $q,q'$ of
$(\rho,\gamma),(\sigma,\delta)$ satisfy
\begin{equation}\label{liftisom}
 (q(L),q'(L))_0=\rho\sigma m+
                     \int\gamma\delta\,\frac{\dd u}u .
\end{equation}
Indeed use the isometry in Section~\ref{evalgrade},
\eqref{prefixsplit} and \eqref{newmeasure}.

For a fixed initial block construction this gives
\[
 d(q(L),q'(L))^2=m(\rho-\sigma)^2+\|\gamma-\delta\|_2^2 .
\]
In particular the lift at fixed $\rho$ is unique on
uniform arguments for a prescribed almost everywhere
class of $\gamma$.

Dilation scales both parameters. For addition put
$x(L)=q(L)\boxplus q'(L)$, which is equivariant.
By \eqref{liftgram} and \eqref{liftisom} the ordinary
grading preserves the distance between $q(L),q'(L)$,
hence their midpoint and sum. The digit weights of
$x$ are therefore $\Lambda(\rho+\sigma,\gamma+\delta)$,
and $\Pi_0 x=0$ as after \eqref{digitupper}. Moreover
\[
 (\rho+\sigma)m\le (x(L),P(L))_0\le(\rho+\sigma)m
\]
by superadditivity and \eqref{digitupper} with the
digit list of $P$.

For independent $E,D$ and $B=E$ or $E+D$, the rule
following \eqref{indregroup} applies to $q(B),q'(B)$
since both and their sum have zero projection. Thus
\[
 x(B)\boxplus(\rho+\sigma)[D]
  =(q(B)\boxplus\rho[D])\boxplus(q'(B)\boxplus\sigma[D]).
\]
The right side is the same for the two choices of $B$
by \eqref{liftdef}. Finally the tight isometry of Section~\ref{evalgrade}
gives $\iota x(L)=\iota q(L)\boxplus\iota q'(L)$ at
$L=L_{e_1}$.
By \eqref{prefixsplit} the two copies of the initial
block combine and the vector weights add in the same
direction. This verifies all of \eqref{liftdef} for $x$.

To pass to the limit, fix $\rho$.
Let $\mathcal Q_\rho$ consist of equivariant rules of
zero projection satisfying the shear and pairing in
the first line of \eqref{liftdef}. Give it the distance
at $L=L_{e_1}$. This is the distance at every uniform
argument.

Indeed, after enlargement to one box,
the fibres of any two such arguments can be matched
by a permutation. Thus a Cauchy sequence converges
uniformly on the uniform arguments. Equivariance,
zero projection, the shear identity and the pairing
are closed conditions, so $\mathcal Q_\rho$ is complete.

Write $g$ for the ordinary grading by $B_n(L)$.
On the product of the two graded spaces use the
maximum distance. Put
\begin{equation}\label{jointliftclosed}
 \begin{aligned}
 Tq&=(\iota q(L),gq(L)),\\
 Z_\gamma&=\big(\rho\iota P(L)\boxplus Y_\gamma(e_1),\,
                 gD_n(\Lambda(\rho,\gamma),L)\big).
 \end{aligned}
\end{equation}
Every member of $\mathcal Q_\rho$ has the tight
coefficient vector just used, independently of the two graded
equations.

Thus $\iota$ is isometric on these values.
Since $g$ contracts, $T$ is an isometry with closed image.
By \eqref{graddist} and equivariance, the remaining
conditions of \eqref{liftdef} are precisely $Tq=Z_\gamma$.
The first components of $Z_\gamma,Z_\delta$ have
distance $\|\gamma-\delta\|_2$ by \eqref{prefixsplit}
and \eqref{newmeasure}. The second components have
distance at most this by \eqref{liftgram} and contraction.
Consequently a bounded nonnegative $L^2$ limit of
lifted weight functions has a unique lift with this same $\rho$.

Multiplying the coordinate by a unit leaves its full
coefficient vector unchanged. The image \eqref{lifttransport} is
unchanged by invariance of $P$ and projectivity of
$Y_\gamma$. The tight isometry gives unit invariance
of $q$. More generally for independent $E,F$ and
$\rho\le\sigma$,
\begin{equation}\label{liftorder}
 q(E+rF)\boxplus q'(F)=q(E)\boxplus q'(F)
 \quad\text{if}\quad p\mid r\ \text{or}\ \gamma\le\delta .
\end{equation}
Work first on the first two coordinates.

The coefficient vectors
in the two bases agree since
$\rho[D_1+rD_2]\boxplus\sigma[D_2]=
 \rho[D_1]\boxplus\sigma[D_2]$.
Indeed \eqref{compshear} has $a=\rho\le b=\sigma$.
Thus both sums belong to a common tight cone.
In their images separate the initial block terms by
\eqref{prefixsplit}. They agree by self-shear of $P$
with the ordered coefficients. Indeed retain the
common weight $\rho$ on both coordinates and add
$(\sigma-\rho)P(F)$ in the independent coordinate system on
each side.

The weight function terms agree trivially for
$p\mid r$ and otherwise by the scalar shear rule
with $\gamma\le\delta$. Injectivity and transport
give \eqref{liftorder}.
In particular every lift satisfies self-shear.

\subsection{Evaluation in two gradings}\label{offtest}
\sectionopening{In this subsection, we use the equality criterion \eqref{offequal} to compare evaluations away from the nodes in the two gradings.}

We need the equality case of weak monotonicity away
from the nodes. We argue by variation. Let $d$ be a weak map,
$s\notin C$, $Y=P_s(z)$ and $Y'=P_s(dz)$. Then
\begin{equation}\label{offequal}
             \|Y'\|=\|Y\|\quad\Longrightarrow\quad dY=Y'.
\end{equation}
This follows directly from \eqref{offdistance},
in particular for a grading. For one node the
evaluation is the input itself. We also give the
variation proof, since its contact estimate is
needed for the independent jet tests below.

\begin{proposition}[Sharp evaluation bound away from the nodes]\label{sharpeval}
For $K\ge2$ prescribed points put
$\Delta=\|Y'\|^2-\|Y\|^2$. In characteristic $p$,
for real data,
\begin{equation}\label{sharpoff}
            \operatorname{dist}(Y',dY)^2\le(K-1)\Delta .
\end{equation}
The coefficient is best possible already for one cut
in dimension two.
\end{proposition}
\begin{proof}
Take $\epsilon>0$ with $(K-2)\epsilon\le1$.
For integral data Lemma~\ref{derivative} at $x=s$
works also at orders $i\ge p$. Jet generation and
\eqref{sharpjetadd} with $\nu=1/\epsilon$ give
\begin{equation}\label{offcontact}
       I_s(\mathcal B;\epsilon Y)=\epsilon\|Y\|^2
\end{equation}
for the interpolating family $\mathcal B$.
For the integral approximant, pairing \eqref{sharpjetadd}
with $J_m$ gives
\[
 (J_m,L_m(\epsilon Y))_0-(J_m,L_m(0))_0
     =\epsilon\|J_m\|^2=m\epsilon\|Y\|^2 .
\]
Divide by $m$ and take the long-jet limit, using the
common rounding offset in all coefficients for the
real test $\epsilon Y$. At a Frobenius level $Q$
both the evaluation and the test are in the integral
scale, so the resulting identity is divided by $Q^2$.
Now use \eqref{fourjet} and Proposition~\ref{intervar}.

Add the test $\epsilon Y$ at $s$ in the source and
$\epsilon dY$ at $s$ in the target. Denote the new
norms by $S_\epsilon,S_\epsilon'$. Write $M=\|Y\|$.
In the source the distance between the two families
is at least $|S_\epsilon-M|$. Hence by
Proposition~\ref{intervar} and \eqref{offcontact},
\[
 (S_\epsilon-M)^2
 \le S_\epsilon^2-M^2-2\epsilon M^2
 \le\epsilon^2 M^2 .
\]
The first inequality gives $S_\epsilon\ge(1+\epsilon)M$
when $M>0$, and the second gives equality for all $M$.
In particular the extra condition increases the norm
by its own norm.

In the target use only the upper bound of the jet
by the ordinary pairing. Weak monotonicity on the
enlarged list gives
\begin{align*}
 (1+\epsilon)^2 M^2
 &\le(S_\epsilon')^2
 \le\|Y'\|^2+2\epsilon(Y',dY)_0+\epsilon^2M^2\\
 &=(1+\epsilon)^2 M^2+(1+\epsilon)\Delta
                    -\epsilon\operatorname{dist}(Y',dY)^2 .
\end{align*}
Consequently
\begin{equation}\label{approxoffequal}
 \operatorname{dist}(Y',dY)^2\le(1+\epsilon^{-1})\Delta .
\end{equation}
For $K>2$ use $\epsilon=1/(K-2)$ and for $K=2$
let $\epsilon$ tend to infinity.

To attain the bound take a basis $v,w$ with normalized
rank $\dim/2$ and $K$ distinct nonzero finite points
$a_i$. At $a_i$ give $k(v+a_iw)$ weight one and
its quotient weight zero. Grade by $kv$ and take $s=0$.
Before grading the length $e$ constraints on $fv+gw$ are
\[
        \prod_i(X-a_i)\mid g-Xf .
\]
For $e<K$ they say $g=Xf$. For $e\ge K$ the $K$
conditions are independent by scalar interpolation.
Thus the two weights at zero are $(K-1,1)$ in the
given coordinate system, using the generator $v+Xw$ when $K>2$.
For $K=2$ the weights coincide. Grading preserves
these output steps and sends every input line to
$kw$, giving new weights $(0,K)$. Therefore
\[
   \Delta=\tfrac12(K^2-(K-1)^2-1)=K-1,\qquad
   \operatorname{dist}(Y',dY)^2=(K-1)^2 .
\]
\end{proof}

\Needspace{4\baselineskip}\proofstep{The three nodes in the two gradings}
On a plane with independent coordinates $L,L'$ take
$L_v=L+vL'$ using integer representatives, and any
complement $L_v'$ making a basis. Use the input
\[
              z_v=\ell R(L_v)\boxplus\ell P(L'_v),
              \qquad v\in\{0,2,3\}.
\]
Put $E=(L_6,L_2)$, a basis since $p\ge7$, and let
$u=P_6(z)$. Choose this basis as the first two standard
coordinates of the list.

For $t\in[1,p)$ put $\omega=\ell/t$ and
$\Delta=\Delta_{\{0,2,3\}}(\omega)$. In the directions
$6,2$ let $A,A'$ be the two functions
\[
 A_d(t)=\frac{3\ell-t\Delta}{2}
       +t\Delta\,\mathbf1_{\{\phi_\omega(6)=d\}},
 \qquad d=6,2 ,
\]
respectively, with the second term zero if $\Delta=0$.
These are the two spectral weights by \eqref{twooutputs}.
Then
\begin{align}
 \iota u&=3\ell(U_1\boxplus U_2)
               \boxplus(Y_A(e_1)\boxplus Y_{A'}(e_2)),\notag\\
 u&\sim_{B_E}D_{\Lambda(3\ell,A)}(E_1)
             \boxplus D_{\Lambda(3\ell,A')}(E_2).
                                                        \label{tentpair}
\end{align}
Indeed each coefficient vector is $\ell$ times the full pair.

Thus $u$ is tight with coefficients $(3\ell,3\ell)$.
The first identity uses \eqref{gradecontact} and
\eqref{lifttransport}. In this grading the data are
\[
        Y_\ell(v)\boxplus\ell(U_1\boxplus U_2).
\]
By \eqref{prefixsplit} the same two opposite pairs
split every $Y_\ell(v)$, and these pairs split one
another. Thus \eqref{evaltranslate} removes the
initial block, leaving only the interpolation on the
generated scalar system. Compute it there by
\eqref{onecellout} and the approximation by simple
ratios, then include the result in the ambient
grading. Inclusion commutes with the section equations
and evaluations. Only the other spectral cells of the
generated system occur as backgrounds in this calculation.

In the ordinary digit grading the reduced
pencils have the common weight $\ell h$ on both
coordinates for $i<j$, and the additional weight function
$\ell(1-h)$ at $0$ and $\ell h$ at $j$ on the
distinguished line. As in \eqref{compareordinary},
translation and splitting on disjoint spectral
sets give exactly the expression in the second
line for evaluation of the graded inputs. By
\eqref{liftgram} its squared norm is
\[
         2(3\ell)^2 m+\int(A^2+(A')^2)\,\frac{\dd t}t,
\]
equal to $\|u\|^2$ by the first line and
\eqref{newmeasure}. Hence \eqref{offequal} applies.
This proves the comparison for the constant weight function.

Write $\theta=2b=3\ell-c$. We have
\begin{equation}\label{exacttent}
      (A(t)-\theta)_+=\psi(t):=
        \max(0,\min(c-t,2t-2b)),\qquad
                   (A'(t)-\theta)_+=0.
\end{equation}
The restriction on the ratio of the endpoints matters
when the input coefficient is varied. For the scalar
calculation alone, allow $1\le b<c\le p$ and put
$M=3\ell=2b+c$. Then \eqref{exacttent} holds almost
everywhere if and only if
\begin{equation}\label{tentrange}
                         5c\le 8b .
\end{equation}
Indeed by Proposition~\ref{exactthree} the two weights
have sum $M$ and absolute difference
\[
 D=\sup_{i\in\Z,\ a\ge1\ {\rm odd}}
       (x-|M-3ax|)_+,\qquad x=tp^i.
\]

The larger weight exceeds $2b$ precisely when
$D>2b-c$. Under \eqref{tentrange} one has
$2b-c\ge M/9$. For $a\ge3$ the summand is at most
$M/(3a)$, by considering $x$ on either side of
$M/(3a)$. For $a=1$ the summand before taking the
positive part is $\min(M-2x,4x-M)$. It exceeds
$2b-c$ exactly for $b<x<c$. Since $1\le t\le p$
this forces $i=0$. In this case the larger weight
is in direction $6$ and is $\min(M-t,2t)$.
This proves \eqref{exacttent}, including at equality
in \eqref{tentrange}.

Conversely if $5c>8b$, take
\[
       M/9<x<\min(c/4,7M/57).
\]
The interval is nonempty. On a nonempty open subinterval
write $x=tp^i$, $1<t<p$, using $i=0$ above one and
$i=-1$ below one, since $1/p<M/9<p$.
At this scale the term for $a=3$ is
$M-8x>\max(2b-c,x/7)$. The terms for $a=1$ and
$a\ge5$ are nonpositive before truncation, since
$4x<M<14x$. Smaller scales contribute at most $x/p$,
and larger ones at most zero since $2px>M$.
Thus the unique maximizing pair gives direction $2$
and $A'>2b$ on a set of positive logarithmic measure.
For the original interval, $c/b<6/5$, well within
\eqref{tentrange}.

\proofstep{Both gradings at the prescribed nodes}
We give the comparison also when the weight functions
vary with the node. Here equality of the two
norms alone would leave the kernel in
Lemma~\ref{weaknode} undetermined.

\begin{proposition}[Preservation of jets in both gradings]\label{towerjets}
Fix the initial block in \eqref{digitIH}. At each
$v\in\mathcal N\subset\mathbb P^1(\mathbb F_p)$,
$|\mathcal N|\ge3$, use two lifts in \eqref{liftdef}
with parameters
\[
 q_v:(\rho_v,\gamma_v),\qquad
 q'_v:(\rho_v,\delta_v),\qquad
                    0\le\delta_v\le\gamma_v .
\]
Take a basis $L_v,L'_v$ as in \eqref{tentpair}, and put
\[
 z_v=q_v(L_v)\boxplus q'_v(L'_v),\qquad
 \mathcal Y=\mathcal B(z),\qquad T=\sum_v\rho_v .
\]

Let $\Psi$ be either the initial block map $\iota$ or the
ordinary digit grading in this plane. Write
$\mathcal Y'=\mathcal B((\Psi z_v)_v)$. For every
projective point $s$ over the coefficient field
and $0<t\in\Z[1/p]$,
\begin{equation}\label{bothgradejets}
 \begin{gathered}
 \|\mathcal Y'\|=\|\mathcal Y\|,\quad
 D_{\mathcal Y'}=D_{\mathcal Y},\quad
 I_v(\mathcal Y';\Psi z_v)=I_v(\mathcal Y;z_v),\\
 \Psi\mathcal Y_s=\mathcal Y'_s,\qquad
 \Psi J_{s,t}\mathcal Y=J_{s,t}\mathcal Y'.
 \end{gathered}
\end{equation}

Here $\Psi$ on a jet denotes the induced map on its
coefficient space. At a common Frobenius level $q$ with
$qt$ integral, the grading filtration on that space is
the product of $qt$ copies of the one on the underlying
space, with ranks divided by $qt$. For $\iota$ we use
this same convention before passing to the ultralimit.
\end{proposition}
\begin{proof}
In the coordinate system at $v$ the compensating flag is
$\rho_v[D_1,D_2]$ on the second list.

It is the
same in the original coordinate system. Each lift is tight in its own coordinate by
\eqref{liftdef}. Their coefficient vectors add in the coordinate system
at $v$ by the argument after Proposition~\ref{compframes}. Thus the flags $z_v$ have coefficient vectors in
a single coordinate system for every $d\ge2$. By \eqref{gradecontact},
\eqref{gradejetcontact} and \eqref{gradejetvalues},
the assertions hold for $g_d$.

They pass to $\iota$. Indeed each input has fixed
weight law. Use Section~\ref{flagultra} and at a fixed
bounded mesh take also the finitely many jet functionals
for the chosen $t$ and for the prescribed tests in
\eqref{finitejetpairing}. These pass to the limit
by the same section equations. Remove the mesh and
clipping by contraction and \eqref{fourjet}, uniformly
in $d$. For the defect use
\[
 D_{\mathcal Y}=\sum_v I_v(\mathcal Y;z_v)-\|\mathcal Y\|^2
\]
and its counterpart in each grading.

It remains to compare the two graded lists. In the
initial block grading \eqref{lifttransport} and \eqref{prefixsplit}
give
\[
 \iota z_v=\rho_v\iota V_2\boxplus
      \big(Y_{\gamma_v}(\bar L_v)\boxplus
                          Y_{\delta_v}(\bar L'_v)\big).
\]
Here bars denote the directions modulo $p$. The
initial block sum is independent of the basis by the shear of
$P$. It is a background as proved after \eqref{bginterp}.
In the ordinary grading apply \eqref{weightedcarry}
and use \eqref{liftdef}. Each of the first $j$
digit pairs has common weight function $\rho_v h$ on its
two coordinates. The two additional weight functions are
$\gamma_v,\delta_v$ on digit $0$ off $I$ and on
digit $j$ on $I$, in the reduced basis at $v$.
For $j=0$ this just gives one digit on the whole
interval.

First take the ratios $\gamma_v/u,\delta_v/u$
simple on a common partition refining $I,I^c$.
On a cell $U$ put
\[
 a_{vU}=(\gamma_v+\delta_v)/u,\quad
 \omega_{vU}=(\gamma_v-\delta_v)/u,\quad
 A_U=\sum_v a_{vU},\quad
 w_U=\int_U u^2\,\frac{\dd u}u .
\]
Use $\Delta_U,\nu_U,C^U_{sd}$ of \eqref{celljetorder}
for the list $(\omega_{vU})_v$. In both gradings
\begin{align}
 \|\mathcal Y'\|^2
   &=2mT^2+\tfrac12\sum_U w_U(A_U^2+\Delta_U^2),
                                             \label{towerenergy}\\
 I_v(\mathcal Y';\Psi z_v)
   &=2mT\rho_v+\tfrac12\sum_U w_U
       \big(A_U a_{vU}+\Delta_U C^U_{vv}(\omega_{vU})\big),
                                              \label{towercontact}\\
 D_{\mathcal Y'}&=\sum_U w_U\Delta_U\nu_U .   \label{towerdefect}
\end{align}
In fact on $U$ write the pair as $a_{vU}/2$ times
the common sum of the two vector flags of weight function
$u1_U$ plus $\omega_{vU}$ times the centered direction
at $v$.

The common sum splits along every pair of
centered directions by using that pair as coordinate system.
Terms on other cells split by disjoint supports, and
terms on other digits by \eqref{oneprod} as in
\eqref{compareordinary}. Thus \eqref{celljetorder}
and \eqref{cellmapdegree} remove the centered terms
one cell at a time, with $\sigma^2=w_U/2$.
The remaining flags lie in a common flat. Their
interpolant is constant with value their sum, by
\eqref{evaltranslate}.

The common sum on $U$ has
squared norm $2w_U$, orthogonal to the other cells
and to the initial block. The initial block has squared norm $2m$
at unit coefficient in either grading since $m=j\tau$.
This gives the first two formulas. Summing the
second and subtracting the first gives the third
by $\sum_v C^U_{vv}(\omega_{vU})=\Delta_U+2\nu_U$,
including the zero convention at $\Delta_U=0$.

For general weight functions approximate the ratios in
$L^2(u^2\,\dd u/u)$ on common refinements, preserving
the order by averaging. Only the two graded lists
are approximated. No existence assertion for lifts
of the approximants is needed. By Proposition~\ref{intervar}
and \eqref{costcontinuous} the norms and defects
in the two gradings agree. Hence in the ordinary
grading they equal those in the original space.
Now \eqref{normjetequality} gives zero loss at every
point, proving \eqref{bothgradejets}.
\end{proof}

For \eqref{tentpair} take $q_v=\ell R$, $q'_v=\ell P$
and $\rho_v=\ell$. In particular the ordinary
comparison there holds at $0,2,3$ as well, using at each
point the coordinate system of the corresponding scalar output.

\subsection{Truncation in the initial grading}
\sectionopening{In this subsection, we compute the pairing of a lift with the full observation in \eqref{liftmass} and the distances between the means in \eqref{submetric}.}

We record two pairing rules. For a flag $w$ fixed
over a finite initial block,
\begin{equation}\label{localY}
                (\iota w,Y_\gamma(v))_0\ge0\qquad(v\ne0).
\end{equation}
Indeed for a vector outside that block one can retain
the initial coordinates in a basis including a lift of
the vector. Then $M_d(\langle v\rangle),V_d$ have
the same pairing with $w$ by the product on the
remaining coordinates. After grading and subtraction
the pairing is nonnegative.

For a dual flag in the
tail use its representative there, which has zero
projection by the product and the splitting of $P$
along $R,R^-$ in Section~\ref{digitlift}. Apply
Lemma~\ref{disjointremote} before grading. For a
covector with several nonzero entries in the tail
pair its representative directly with invariant
tests. Both $M_k(\ker\phi)$ and $W_k$ pair to zero
with such tests by the product in adapted coordinates,
and subtraction of $W_k$ uses its given splitting.

Here the block of size $k$ is taken in the tail.
The cone of
nonnegative pairing with $\iota w$ is stable under
evaluation by the constant test, so \eqref{tailresult}
proves \eqref{localY}. The same argument works for
$w$ supported on the block in the weaker sense of
remote renamings if one knows
$(M_d(\langle v\rangle),w)_0\ge(V_d,w)_0$ for all
such vectors and sufficiently large $d$ for each
vector.

In any fixed basis put $A_i=[L_{a_i}]$, with opposite
$A_i^-$ in that coordinate system. Then
\begin{equation}\label{fullY}
 (\iota A_i,Y_\gamma(\bar a_k))_0
 =-(\iota A_i^-,Y_\gamma(\bar a_k))_0
 =1_{i=k}\int\gamma(t)\,\frac{\dd t}t .
\end{equation}
By transport it suffices to use the original basis.
Write $R_i=R(L_{a_i})$, $C_i=C_j(L_{a_i}^+)$,
$C_i^-=R_i\boxplus A_i^-$ and
$R_i^-=C_i\boxplus A_i^-$. We have
\[
       (M_d(U),C_i)_0=(M_d(U),C_i^-)_0=0 .
\]
Indeed each positive pairing with $C_i$ is nonnegative
and their sum is bounded above by the zero pairing
with $C_d$.

For the negative member use
\[
 C_i^-=\left(W_d\boxplus
             \mathop{\boxplus}_{k\ne i}C_k\right)\boxplus A_d^- ,
\]
where $A_d^-$ here denotes the opposite of the
\emph{whole} box. Pairing with $M_d(U)$ gives at least
$(M_d(U),W_d)_0-(M_d(U),A_d)_0=0$ and opposition gives
the other inequality. Consequently both $\iota C_i$
and $\iota C_i^-$ pair nonnegatively with all vector
weight functions by the preceding argument. Their opposition
is preserved because $V_d$ splits along the pair.
Thus both pairings vanish.

Similarly the full pair stays opposite since $V_d$
splits along it. The decompositions
\[
 A_i=R_i\boxplus C_i,\qquad A_i^-=R_i^-\boxplus C_i^-
\]
pass through grading since the pairings with $V_d$
are additive. In the second formula this follows by
translation along the full coordinate. Also
$\iota R_i=U_i\boxplus Y_1(e_i)$ and
the hyperplane formula reads
$H_*(e_i^*)=U_i\boxplus\iota R_i^-$. To undo the
last translation we verify the splitting for the
specific $U_i^-$ used in \eqref{prefixsplit}.
With $S$ the sum omitting $i$, independence and
the coordinate splitting give
\[
 (S,R_i^-)_0=0,\quad (V_d,R_i^-)_0=(P_i,R_i^-)_0=-m .
\]

Hence, using the grading before taking the limit,
\[
 \begin{aligned}
 (U_i^-,\iota R_i^-)_0
 &\ge\lim_{\mathcal U}\big((g_d S,g_d R_i^-)_0
                         -(V_d,R_i^-)_0\big)\ge m,\\
 (U_i,\iota R_i^-)_0&\ge -m .
 \end{aligned}
\]
The sum is at most zero by opposition. Both
inequalities are equalities and therefore
$\iota R_i^-=U_i^-\boxplus H_*(e_i^*)$.
Superadditivity, \eqref{prefixsplit} and the vector
and covector pairings give the two lower bounds
in \eqref{fullY} with opposite signs. Their sum is
at most zero.
In particular for any lift, splitting along the
full pair and \eqref{liftdef} give
\begin{equation}\label{liftmass}
             ([L],q(L))_0=\rho m+\int\gamma(t)\,\frac{\dd t}t .
\end{equation}

\Needspace{4\baselineskip}\proofstep{Attaining the truncation bound}
Use the $u,E$ of \eqref{tentpair} in \eqref{clipupper}.
The predicted values in the two gradings are
\[
 \begin{aligned}
 \Xi&=c(U_1\boxplus U_2)\boxplus Y_\psi(e_1),\\
 \xi&=D_{\Lambda(c,\psi)}(E_1)\boxplus
                        D_{\Lambda(c,0)}(E_2).
 \end{aligned}
\]
Indeed subtracting $\theta$ and taking positive parts
on the digit lists gives precisely these latter
weight functions by \eqref{exacttent}. Their common squared
norm is $2c^2m+\int\psi^2\,\dd t/t$.

In the basis $(E,E+F_i)$ the term $N_i$ is tight with
coefficients $(-1,-1)$ on $E$, zero elsewhere.
To verify the negative coefficient vector on a single coordinate
$X$ with compensating copy $D$, the sum of the two
specified negatives is the opposite of the full
$(X,D)$ observation with the outside coordinates
unchanged. Thus the shear fixes it. The pairing is
$-m$ by splitting. The positive coefficient vector of $u$ is
unchanged in this new basis.

In detail, writing
$D_E,D_F$ for the compensating pairs, we have
\[
 \begin{aligned}
 T_{3\ell,0}(D_E,D_E+D_F)
   \boxplus T_{-\theta,0}(D_E,D_E+D_F)
   &=T_{c,0}(D_E,D_E+D_F)\\
   &=T_{c,0}(D_E,D_F).
 \end{aligned}
\]
The first equality uses both signs in one coordinate system.
The second uses \eqref{compshear} with $0\le c$
after interchanging the slots. Moving the negative
summand alone to the last coordinate system would contribute
$2\theta^2\log|A_n^2|$ in squared distance.
Adding the coefficient vectors
shows $y_i=u\boxplus\theta N_i$ is tight with
coefficients $(c,c)$ on $E$.

To check the change of basis, include all the fresh
coordinates in the first list and the corresponding
coordinates in the compensating list. The simultaneous
shear is unchanged, since $g(E+D)=gE+gD$.
On unused coordinates the compensating coefficients
are zero. The negative term uses the complement
$(E+F_i,(F_k)_{k\ne i})$ of $E$, together with the
unchanged outside coordinates. It splits along the
full pair of the enlarged list by the product
decomposition. Only after adding the two compensations
in this basis do we replace the remaining positive
observation by $c[D_E]$ in the original basis.

The resulting coefficient vector
is positive and independent of the complementary
coordinates, so all $y_i$ belong to one tight cone
in the original coordinate system. In the adapted coordinate system we
also have $\iota y_i=\iota u\boxplus\theta\iota N_i$.

Now \eqref{fullY} in the adapted coordinate system and the
initial block pairings imply
\[
 \begin{aligned}
 (\iota N_i,\Xi)_0&\ge-2cm-\int\psi\,\frac{\dd t}t,\\
 (\iota u,\Xi)_0&\ge 6\ell cm+\int A\psi\,\frac{\dd t}t,\\
 (\iota y_i,\Xi)_0&\ge 2c^2m+\int(A-\theta)\psi\,\frac{\dd t}t
                          =\|\Xi\|^2 .
 \end{aligned}
\]
The same bound holds for the image of the finite
mean by isometry on the tight cone and concavity
of pairing on segments. Consequently
\[
 d(\iota b_N,\Xi)^2\le\|b_N\|^2-\|\Xi\|^2
                         \le\|K(E)\|^2/N .
\]

For any two finite lists of fresh pairs take one initial
block containing both lists. Extend each compensating
vector by zeros. After the cancellation in the adapted
basis all the compensating flags are $c[D_1,D_2]$,
also on every larger block. Thus both finite means
belong to the same closed cone on which $\iota$ is
isometric. If $b_J,b_{J'}$ are these means and
$\kappa=\|K(E)\|$, the preceding estimate gives
\[
 d(b_J,b_{J'})\le\kappa
    \big(|J|^{-1/2}+|J'|^{-1/2}\big).
\]
The means therefore converge in the original space
to a flag $\Phi$ with $\iota\Phi=\Xi$.
For a permutation acting on the complementary coordinates
alone, choose $J$ outside its finite support. The positive
observation and the prescribed negative full box in each
summand are then unchanged, so the permutation fixes
$b_J$. Passing to the limit proves this restricted
invariance without using equivariance of the signed inputs.
At this point we can already conclude
\begin{equation}\label{phigrade}
                   \Phi\sim_{B_E}\xi,\qquad\Pi_0\Phi=0.
\end{equation}
Here is the finite estimate justifying the first
assertion before proving full invariance.

Write $g_N$
for grading by $B_E\boxplus\boxplus_{i\le N}B_{F_i}$
and $b'_N$ for the mean after this grading. Put
$\kappa=\|K(E)\|$. The tight isometry, \eqref{meanupper}
and the calculation of the mean of the $y'_i$ give
\[
 \begin{aligned}
 d(b_N,\Phi)^2&\le\kappa^2/N,\\
 d(g_N b_N,b'_N)^2
 &\le\|\xi\|^2+\kappa^2/N-\|b_N\|^2\le\kappa^2/N,\\
 d(b'_N,g_N\xi)^2&=\kappa^2/N .
 \end{aligned}
\]
In the second line use $(\iota b_N,\Xi)_0\ge\|\Xi\|^2$
and $\|\Xi\|=\|\xi\|$.

The extra initial block sum has zero
projection and is supported on the $F_i$. By
Lemma~\ref{disjointremote} its ray is orthogonal
to the cone fixed by permutations on the complement
of $E$ alone. This cone contains $\Phi,\xi,B_E$.
Apply \eqref{conemetric} to remove the extra sum
at each common translation parameter, then take
the infimum in \eqref{graddist}. Thus
\[
 d(g_{B_E}\Phi,g_{B_E}\xi)
      =d(g_N\Phi,g_N\xi)\le3\kappa/\sqrt N .
\]
The left side is independent of $N$, proving equality.
For the second assertion test against invariants
as after \eqref{digitupper}.

\proofstep{The negative terms in a common coordinate system}
We give a second calculation of the subtraction,
retaining the distances for every finite number of
copies. Choose a new basis by a finite change of coordinates and
transport the entire auxiliary scalar system with
it. Its vector weight functions are $Y_\gamma(v)$ in the
transformed directions by the argument for
\eqref{lifttransport}. Write $H_\gamma(\phi)$ for its
covector weight functions, using the dual of this coordinate system.
We make no identification of these covector flags
with those from a different choice of opposite.

\begin{lemma}[Orthogonality to the omitted blocks]\label{dualprefix}
In this system, both signs of each omitted initial block
pair $U_i,U_i^-$ in \eqref{prefixsplit} pair to zero
with every vector and covector weight function. The initial block
basis can be any finite change of basis. The same
conclusion holds for $\iota C_l,\iota C_l^-$ of
\eqref{fullY} taken in the chosen scalar basis.
Moreover
\[
              (\iota P(L_a),\iota C_l^\pm)_0=0
                     \qquad(\bar a\ne0),
\]
where the plus sign denotes the original member.
\end{lemma}
\begin{proof}
Fix a unit covector. Enlarge its block to contain
the two changes of basis and the indices under
consideration.

In the chosen scalar basis put
\[
 M=M_k(\ker\phi),\qquad z=M\boxplus W_k^- .
\]
Its image is the unit covector by the splitting
and enlargement argument after \eqref{fixedblocktail}.
For any primitive coordinate $T$ of this block,
\[
 (P(T),M)_0=(P(T),W_k)_0=m,\qquad
 (P(T),W_k^-)_0=-m .
\]
Indeed use an adapted basis containing $T$, then
the splitting along the prescribed pair of $W_k$.
Thus $(P(T),z)_0=0$. Also $(V_d,z)_0=0$ for $d\ge k$
by the same splitting, since $V_d$ pairs with both
$M,W_k$ to give $km$.

On the remaining coordinates
use Lemma~\ref{disjointremote}. Hence for the sum
$S$ omitting the selected initial block,
\[
 (S,z)_0\ge0,\qquad
 (U_i^-,\iota z)_0
 =\lim_{\mathcal U}\big((g_d S,g_d z)_0-(V_d,z)_0\big)\ge0 .
\]
The positive initial block also pairs nonnegatively with
$\iota z$. Opposition gives equality. Together with
\eqref{prefixsplit} this proves the background condition
for both signs. Apply \eqref{bgpair} in the transported
system.

For $C_l^\pm$ the proof of \eqref{fullY} gives zero
pairings with $M,W_k$ and, after grading, with all
vector weight functions. Their pairings with $W_k^-$ are
also zero. Indeed the coordinate $l$ contributes
$R_l^-=C_l\boxplus A_l^-$, orthogonal to both signs
by the full splitting and $(C_l,R_l)_0=0$. The
other coordinates contribute zero by the product
rule. Thus $(C_l^\pm,z)_0\ge0$.

Grade and use
opposition again, then apply \eqref{bgpair}.
Finally $(P(L_a),C_l)_0\ge0$ by \eqref{shearpositive}.
For the other sign use the formula for $C_l^-$
in the proof of \eqref{fullY} with $k$ large enough
to include $a$. The contributions of $W_k$ and the
negative full box are $m,-m$, and the other terms
are nonnegative. Grading and opposition give the
last assertion.
\end{proof}

\begin{theorem}[Means after subtraction]\label{subflat}
Use the three-node output and the subtraction
$y_i=u\boxplus\theta N_i$ of \eqref{phigrade}.
For probability weights $\lambda,\mu$ on a common
finite list let $b_\lambda,b_\mu$ be the corresponding
means. With $\kappa=\|K(E)\|$ as there,
\begin{align}
 \|b_\lambda\|^2&=\|\Phi\|^2+\kappa^2\sum_i\lambda_i^2,
 &d(b_\lambda,\Phi)^2&=\kappa^2\sum_i\lambda_i^2,\notag\\
 d(b_\lambda,b_\mu)^2&=\kappa^2\sum_i(\lambda_i-\mu_i)^2 .
 \label{submetric}
\end{align}
The ordinary grading of the list carries each mean
to the mean of its images.
\end{theorem}
\begin{proof}
Write $A_1=A,A_2=A'$ for the scalar outputs of
\eqref{tentpair}, and put $k_h=(\theta-A_h)_+$
for $h=1,2$.

The digit description gives
\[
 \kappa^2=\sum_{h=1}^2\int k_h^2\,\frac{\dd t}t
                      +2\theta^2 j(\log p-\tau).
\]
Indeed the initial block positions on $I$ have weight
$3\ell>\theta$, the new position has weight $A_h$,
and on the complement of $I$ there are $j$ other
positions of weight zero in each output coordinate.

In the original residue module take the basis
\[
                  E+\sum_i F_i,\quad (F_i)_i
\]
of pairs. Let $\phi_{ih}$ be dual to component $h$
of $F_i$ in the reduced basis. Thus on component
$h'$ of $E$ its value is $-1_{h=h'}$. Use the
scalar system transported with this single basis.
Write $C_{ih}^-,U_{ih}^-$ for the corresponding
negative terms at $F_{ih}$. Omitting the pair $F_i$
retains exactly the observation of $E+F_i$ and the
other fresh pairs.

Hence $N_i$ is the sum of the
two negative full coordinate flags at $F_i$ in
this basis. By the decompositions in \eqref{fullY}
its graded image is
\[
 \iota N_i=\mathop{\boxplus}_{h=1,2}
       \big((U_{ih}^-\boxplus H_1(\phi_{ih}))
                       \boxplus\iota C_{ih}^-\big).
\]
The addition of the two coordinates passes through
grading since their full pairs remain opposite
and their cross pairings vanish. Put
\[
 D_i=\mathop{\boxplus}_{h=1,2}
       \big(H_{k_h}(\phi_{ih})\boxplus\theta\iota C_{ih}^-\big).
\]

The $C$ pairs on distinct coordinates remain
orthogonal by the product calculation and opposition
after grading. By Lemma~\ref{dualprefix} they split
along the scalar pairs with both pairings zero.
Thus $\|D_i\|^2=\kappa^2$ and $(D_i,D_l)_0=0$
for $i\ne l$.

For the test against $\Xi$ use the mixed pairing
\[
 (Y_f(v),H_g(\phi))_0
    =-\mathbf1_{\{\phi(v)\ne0\}}\int_1^p f(t)g(t)\,
                         \frac{\dd t}t .
\]
Indeed if $\phi(v)\ne0$, complete $v$ by a basis of
$\ker\phi$. Otherwise include $v$ in such a basis and
adjoin a vector on which $\phi$ is nonzero.
For $v$ the first direction of $E$ the only possible
overlap is $\psi k_1=0$.
Lemma~\ref{dualprefix} and splitting therefore give
$(\Xi,D_i)_0=0$. More explicitly each positive
initial block of $E$ pairs to zero with both signs of every
axis used in $D_i$, as does the vector with weight function
$\psi$.

Hence their sum has the same property.
Using superadditivity for the two remaining tests gives
\[
 \begin{aligned}
 (\iota u,D_i)_0&\ge-\sum_h\int A_h k_h\,\frac{\dd t}t,\\
 (\iota N_i,D_i)_0&\ge\sum_h\int k_h\,\frac{\dd t}t
                             +2\theta j(\log p-\tau).
 \end{aligned}
\]
In the second line $U_{ih}^-$ also pairs to zero
with $\iota C_{ih'}^-$ since the omitted sum pairs
nonnegatively with $C_{ih'}^-$, the total initial block
pairs to zero, and the positive initial block pairs to
zero after grading. This uses the same subtraction
as in Lemma~\ref{dualprefix}.

It follows that $(\iota y_i,D_i)_0\ge\kappa^2$.
Together with $(\iota y_i,\Xi)_0\ge\|\Xi\|^2$
proved above this gives
\[
 (\iota y_i,\Xi\boxplus D_i)_0
 \ge\|\Xi\|^2+\kappa^2=\|\Xi\boxplus D_i\|^2=\|y_i\|^2 .
\]
The last norm is the one-sample calculation after
\eqref{clipupper}, since grading preserves norms.
Thus $\iota y_i=\Xi\boxplus D_i$ and
$(y_i,y_l)_0\ge\|\Xi\|^2$ for $i\ne l$ by the tight
isometry. In the ordinary grading the images have
common part $\xi$ and mutually orthogonal remainders
of norm $\kappa$ in one flat, as after \eqref{clipupper}.
Contraction gives the reverse pairing inequality.
Apply Lemma~\ref{pairvariance} to get preservation
of all the means and their distances. Their norms
follow in that flat. For the distance to $\Phi$
let $\mu$ be uniform on a growing disjoint list
and use convergence to $\Phi$.
\end{proof}

\subsection{Independence of complements and truncation of lifts}
\sectionopening{In this subsection, we prove independence of the complement and use truncation to obtain the next digit as the limit in \eqref{digitlimit}.}

We now prove that $\Phi$ is fixed over $E$ in the full
sense. In this paragraph write $\Phi_{X;Z}$ for the
transport of $\Phi$ to coordinates $X$ in a coordinate system with
remaining coordinates $Z$. This is independent of
renamings of $Z$ alone. Take a fresh pair $F$ and
suppress the coordinates outside $E,F$. We claim
\begin{equation}\label{shearphi}
 \Phi_{E+F;E}\boxplus\Phi_{F;E}
                     =\Phi_{E;F}\boxplus\Phi_{F;E}.
\end{equation}
Indeed the first summand on the left belongs to the
closed tight cone in the basis $(E+F,F)$ as well as
in $(E+F,E)$.

To see this one uses the approximating
coefficient vectors, whose compensating observation is $c$ times
the full pair corresponding to $E+F$ and is independent
of which complement was used. Likewise the second
summand belongs to the cone in $(E+F,F)$. Here the
shear in \eqref{shearwitness} is simultaneous on the
entire list, so rewriting a coefficient vector in a different
basis changes only its compensating flag.
The two sums have the same total compensation on
the four coordinates.

Hence one may compare their
images isometrically. By transport, the initial block
contributions in each image are $c$ times the sum
of all four initial blocks. They separate from the weight function
terms by \eqref{prefixsplit}. These latter terms
agree by self-shear of $Y_\psi$ on the first
coordinates of the pairs. This proves \eqref{shearphi}.

Let $\pi$ be any finite permutation preserving $E$.
Choose $F$ outside its support. Then $\pi$ fixes
$\Phi_{F;E}$, and also $\Phi_{E+F;E}$. Indeed in
the basis $(E+F,E)$ it preserves $E+F$ and acts
on the complementary variables independently of
$E+F$, since its rule uses no $F$. Apply $\pi$ to
\eqref{shearphi} and cancel $\Phi_{F;E}$ from the
two right sides.

Indeed let $J$ contain $E$ and the support of $\pi$,
with $F$ chosen disjoint from $J$. Both $\Phi$ and
$\pi\Phi$ are fixed under permutations of the
complement of $J$ alone, since those permutations
commute with $\pi$. The flag $\Phi_{F;E}$ has zero
projection by \eqref{phigrade} and is fixed by
permutations of the complement of $F$ alone. Hence
Lemma~\ref{disjointremote} gives
\[
 d(\pi\Phi,\Phi)=d(\pi\Phi\boxplus\Phi_{F;E},
                          \Phi\boxplus\Phi_{F;E})=0 .
\]
This explains the choice of complement.

Write the resulting equivariant flag as $\Phi(E_1,E_2)$.
For another fresh coordinate $E_3$ we have
\[
 \Phi(E_1,E_2)\boxplus cP(E_3)
          =\Phi(E_1,E_3)\boxplus cP(E_2).
\]
Both sides are in the same closed tight cone and
their images are $c$ times the sum of three initial blocks
translated by $Y_\psi(e_1)$. Project over $(E_1,E_2)$
by \eqref{forgetmean} and the independent product
formula. This gives
\begin{equation}\label{phiproduct}
 \Phi(E_1,E_2)=q(E_1)\boxplus cP(E_2),\qquad
 q(E_1)=\Pi_{E_1}\Phi(E_1,E_2).
\end{equation}
The definition is independent of the choice of $E_2$
by transport. The projection of $q$ onto invariants
is zero by \eqref{indregroup} and \eqref{phigrade}.

We give details of descent of the shear requirement.
For each finite mean $b_N$ take the first list large
enough for all its inputs and take a disjoint second
list $D$ of the same size. The mean has coefficient vector
$c[D_1,D_2]$. Indeed translation by this fixed flag
is isometric on the supported cone, hence preserves
the finite mean, and the translated inputs are fixed
by the simultaneous shear.
For that list write $\sigma_N$ for the simultaneous
shear on the original and compensating coordinates and
$D_*=(D_1,D_2)$. The translated finite mean is fixed, so
\[
 d\big(\sigma_N(\Phi\boxplus c[D_*]),
                   \Phi\boxplus c[D_*]\big)
       \le 2d(b_N,\Phi).
\]
By the full stabilizer assertion the left member is
$d(\Phi(E+D_*)\boxplus c[D_*],\Phi(E)\boxplus c[D_*])$.
Any two choices of the joint uniform pair $(E,D_*)$
are related by a permutation after enlarging the box.
The displayed distance is therefore independent of $N$.
By contraction of addition the bound tends to zero.
Substitution of \eqref{phiproduct}
gives $q\preceq c[\,\cdot\,]$. Explicitly, on the
second coordinate use
\[
      cP(E_2+D_2)\boxplus c[D_2]
                 =cP(E_2)\boxplus c[D_2].
\]
Regroup first with $c[D_1,D_2]$ using independent
blocks $(E_i+D_i,D_i)$ or $(E_i,D_i)$ and cancel
the common second factor. Its projection is zero
since $cP(E_2)\boxplus c[D_2]$ is an independent
product.

Pair \eqref{phiproduct} with $P(E_1)$ in the closed
tight cone containing $\Phi$ and $P(E_1)$. By
\eqref{prefixsplit} this gives $(q(E_1),P(E_1))_0=cm$.
Thus $q$ itself is tight and applying $\iota$ to
\eqref{phiproduct} gives
\[
                  \iota q(E_1)=cU_1\boxplus Y_\psi(e_1)
\]
by cancellation along $U_2,U_2^-$. For this cancellation
the image of $q$ splits along that pair since the
initial block sum omitting coordinate two pairs with $q$
exactly as the full sum does, by independence.

Finally compare \eqref{phiproduct} with \eqref{phigrade}
after adding $t B_E$. On the second coordinate
$cP(E_2)$ can be replaced by its digit description
with error $o(1)$. Translation on that independent
coordinate cancels, giving the first coordinate
description. To justify the product here, combinations
of $cP(E_2)$ with its grading have zero projection,
as in the carry calculation.

Apply \eqref{conemetric}
to that two-generator cone and the entire first
fixed cone. Addition of the two initial block terms is
componentwise in this product, without a condition
on combinations in the first cone. We have proved
that $q$ lifts $(c,\psi)$.

\Needspace{4\baselineskip}\proofstep{Capping a lift and closing the induction}
Suppose $x$ lifts $(r,\beta)$ with $0\le\beta\le r$.
For $0<a\le r$ put $\delta=a\wedge\beta$.
We prove that
\begin{equation}\label{liftcap}
 Q(E)=\Pi_E\big(x(F)\boxplus a[E+F]\big)
                      \quad\text{lifts }(a,\delta).
\end{equation}
The expression is equivariant by uniqueness of projection.
It satisfies $Q\preceq a[\,\cdot\,]$. Indeed take $E,F,D$
jointly independent. By \eqref{forgetmean} and the product
rule, adding $a[D]$ to $Q(E)$ amounts to projecting
\[
              x(F)\boxplus a[E+F,D]
\]
over $(E,D)$. Here the regrouping uses independent
$F,E+F,D$. Replacing $E$ by $E+D$ preserves both
the observation inside the brackets and the projection
cone, proving the shear.

For the cap we shall need below, the weight function may be nonzero outside $I$.
For any function $f$ on the nonnegative reals with
$f(0)=0$, applied entry by entry, one has
\begin{equation}\label{profileapply}
              f(\Lambda(r,\beta))=\Lambda(f(r),f(\beta)).
\end{equation}
Indeed the list is $(r,\ldots,r,\beta)$ on $I$ and
$(\beta,0,\ldots,0)$ off $I$. At $j=0$ both lists
consist of $\beta$ alone. Taking $f(z)=a\wedge z$
gives $a\wedge\Lambda(r,\beta)=\Lambda(a,\delta)$.

Thus \eqref{capupper} gives, with $D_*=D_n(\Lambda(a,\delta),E)$,
\[
 \|Q\|^2+d(g_E Q,g_E D_*)^2\le a^2m+\int\delta^2\,\frac{\dd t}t
                   =\|Z\|^2,\qquad Z=aU_1\boxplus Y_\delta(e_1).
\]
Use $E$ on coordinate one and $F$ on a fresh coordinate
$i$. We show that each input $w=x(F)\boxplus a[E+F]$
satisfies
\begin{equation}\label{caplower}
                       (\iota w,Z)_0\ge\|Z\|^2 .
\end{equation}
In the basis $F,E+F$ its coefficient vector has entries $r,a$.

Since $a\le r$ the same compensation works in $F,E$
by \eqref{compshear},
so these inputs all lie in the standard tight cone.
Put $T=E+F$, $C(T)=C_j(T^+)$. Then
\[
 w=(x(F)\boxplus aR(T))\boxplus aC(T).
\]
This uses the independent product and $R(T)\boxplus C(T)=[T]$.
Grading preserves the last sum since the first term and
$w$ have the same tight pairing and $C(T)$ pairs to zero
with $V_d$. By \eqref{lifttransport}, \eqref{prefixsplit}
and the ordered shear for the initial blocks,
\[
 \iota w=
 \left((rU_i\boxplus aU_1)\boxplus
    (Y_\beta(e_i)\boxplus Y_a(e_1+e_i))\right)
                       \boxplus a\iota C(T).
\]

The last term pairs nonnegatively with $Y_\delta(e_1)$
by \eqref{localY} and with $U_1$ by independence
before grading. The initial block contribution to the lower
bound is $a^2m$. For the remaining contribution take
out the common weight function $\delta$ in the basis
$e_i,e_1+e_i$. By the scalar shear its pair sum is
$Y_\delta(e_i)\boxplus Y_\delta(e_1)$. The two excess
weight functions pair to zero with $Y_\delta(e_1)$ since their
directions are independent of $e_1$. Superadditivity
gives at least $\int\delta^2\,\dd t/t$, as required.

In particular, on $I^c$ the contribution of the
ordinary minimum to the squared norm is
$\int_{I^c}\delta^2\,\dd t/t$, on digit zero.
On $I$ the contribution is
$a^2j\tau+\int_I\delta^2\,\dd t/t$.
The vector calculation in \eqref{caplower} uses
$\delta$ on the whole interval with measure
$\dd t/t$ by \eqref{newmeasure}. Thus the two
bounds agree also when $\beta$ is supported on
$I^c$, and no comparison of two different initial
block gradings is used.

For a finite mean of these inputs, the same bound
holds after applying $\iota$. Indeed the mean belongs
to their closed convex hull, $\iota$ is isometric on
the closed tight cone, and the superlevel set in
\eqref{caplower} is closed and convex by superadditivity.
Pass to $Q$ by \eqref{forgetmean}. Hence
$(\iota Q,Z)_0\ge\|Z\|^2$. The upper estimate forces
$\iota Q=Z$ and $Q\sim_{B_n(E)}D_*$. This gives zero
projection, and the pairing with $P(E)$ is $am$ by
the isometry on the same cone. This proves \eqref{liftcap}.

Apply this result with $x=\rho q$, $r=\rho c$,
$a=\ell$, $\beta=\rho\psi$, for $\rho\ge1$.
The cap $Q_\rho$ lifts $(\ell,\ell\wedge\rho\psi)$.
The nonnegative error on $I$ is the maximum of
$(\ell-\rho(c-t))_+$ and $(\ell-2\rho(t-b))_+$.
Bound its square by the sum of their squares and
integrate the two one-sided linear functions:
\[
 \int_1^p(\ell h-\ell\wedge\rho\psi)^2\,\frac{\dd t}t
 \le\frac1b\left(\frac{\ell^3}{3\rho}
                  +\frac{\ell^3}{6\rho}\right)
 \le\frac{\ell^2}{\rho}.
\]
Consequently there is a lift $G_{j+1}$ of $(1,h)$ with
\begin{equation}\label{digitlimit}
            d(Q_\rho(E),\ell G_{j+1}(E))^2\le\ell^2/\rho .
\end{equation}
Indeed use completeness and \eqref{liftisom} on
$Q_\rho/\ell$. Its list is the constant $h$ on all
$j+1$ digits, and \eqref{liftmass} gives $(j+1)\tau$.
Unit invariance, self-shear and
$P\preceq G_{j+1}\preceq R$ follow from \eqref{liftorder}.

On $A_{j+2}$ the last comparison gives
\[
 G_{j+1}(L_{<j+1})\preceq
 [L_0]\boxplus G_j((L^+)_{<j})
 \preceq [L_0]\boxplus G_{j+1}(L^+)
\]
as functions of $L$, by the first comparison and
\eqref{Rmono}. This establishes \eqref{digitIH} at
the next length. Starting from the zero flag therefore
gives the interval construction under the structural hypotheses
of the preceding sections.

\Needspace{4\baselineskip}\proofstep{Exact finite means for the cap}
The preceding cap comparison in fact preserves the
entire finite configuration, including its means. This
gives a check on the use of different coordinate systems in the two
gradings.

\begin{theorem}[Means after truncation]\label{capflat}
Under the hypotheses of \eqref{liftcap} take fresh
independent uniforms $F_i$ in $A_n$ independent of $E$.
For finite probability weights $\lambda$ write
\[
 w_i=x(F_i)\boxplus a[E+F_i],\qquad
 b_\lambda=\arg\min_b\sum_i\lambda_i d(w_i,b)^2,\qquad
 H^2=\|D_n(\Lambda(r,\beta)\vee a,E)\|^2 .
\]
Then \eqref{capmetric} holds with $D$ replaced by
$Q(E)$ and this value of $H$. In particular
\begin{equation}\label{finitecaprate}
 d(b_{(1/N,\ldots,1/N)},Q(E))^2
    =\frac{r^2m+\int(\beta\vee a)^2\,\dd t/t
                      +a^2j(\log p-\tau)}{N}.
\end{equation}
Grading by the ordinary initial blocks of the whole list
preserves these means.
\end{theorem}
\begin{proof}
Use the common finite list of both weight vectors,
inserting zero coefficients as needed.

Write $g$
for its ordinary grading. As in \eqref{capupper},
$gw_i$ are the images of the data in
Proposition~\ref{capfinite} with weight functions
$\Lambda(r,\beta),a$. They belong to the isometric
image of the split cone there. In particular their
mean $b'_\lambda$ satisfies
\[
 \|b_\lambda\|^2+d(gb_\lambda,b'_\lambda)^2
 \le\|b'_\lambda\|^2=\|Z\|^2+H^2\sum_i\lambda_i^2 ,
 \qquad Z=aU_1\boxplus Y_\delta(e_1).
\]
Here $\delta=a\wedge\beta$ and the weighted version of
\eqref{meanupper} uses the same variance inequality
with weights $\lambda_i$.

The minimum weight function is
$\Lambda(a,\delta)$. By \eqref{liftgram} and
$\beta^2+a^2-(\beta\wedge a)^2=(\beta\vee a)^2$,
\[
 H^2=\|x\|^2+a^2n\log p-\|Z\|^2
     =r^2m+\int(\beta\vee a)^2\,\frac{\dd t}t
                       +a^2j(\log p-\tau).
\]

Use the grading by the initial block $\iota$ for the reverse bound.
Index the fresh coordinates by $i\ge2$ with $E$ first,
and set $T_i=E+F_i$. By the calculation of
\eqref{caplower} all $w_i$ belong to the same tight
cone in the original coordinate system. Put
\[
 A_i=aU_1\boxplus rU_i,\qquad
 B_i=Y_\beta(e_i)\boxplus Y_a(e_1+e_i),\qquad
 C_i'=\iota C_j(T_i^+).
\]
Thus
\[
 \iota w_i=(A_i\boxplus B_i)\boxplus aC_i'.
\]
For any of the three lists write the subscript
$\lambda$ for the weighted sum in its own flat.
We verify these flats and the cross pairings explicitly.

The initial block pairs give the flat of the $A_i$ and
\eqref{prefixsplit} gives their splitting with all
the $B_i$. For the latter use Lemma~\ref{cellbasis}
in the auxiliary system with measure \eqref{newmeasure}.
Keep $e_1$ on both sets and use the other coordinates
$e_i$ on $\{\beta\ge a\}$ and $e_1+e_i$ on its
complement. The two shears of Proposition~\ref{capfinite}
give the common term $Y_\delta(e_1)$ and orthogonal
terms with weight function $\beta\vee a$.

For the $C_i'$ use the one basis $E,T_2,T_3,\ldots$,
with the unchanged tail. In that basis the positive
and negative members $C_i,C_i^-$ in the proof of
\eqref{fullY} form orthogonal lines for different
$i$. Indeed they are supported on separate blocks,
with zero projection by splitting along each full
pair and testing against invariants.

Each pair stays
opposite in the grading. The four cross pairings
can only increase, so all remain zero. This gives
the flat of the $C_i'$, with squared norm
$j(\log p-\tau)$ on each coordinate. By the same
proof of \eqref{fullY}, both signs pair to zero
with every $Y_\gamma(v)$. Hence $B_\lambda$ splits
along these pairs with zero pairings.

We need only the positive $C_i'$ against the initial block
pairs in the \emph{original} coordinate system. Before grading,
$T_i$ is independent of each original coordinate
separately. Thus $C_j(T_i^+)$ pairs to zero with
each $P_k$, and nonnegatively with the sum omitting
$P_k$. Its pairing with $V_d$ is zero, computed
in the basis containing $T_i$. Subtracting $g_d V_d$
from the graded omitted sum as in \eqref{prefixsplit}
therefore gives
\[
 (C_i',U_k)_0\ge0,\qquad (C_i',U_k^-)_0\ge0 .
\]
Both vanish by opposition. This step avoids moving
the negative member of the $C_i$ pair to an unrelated
complement.

Consequently for
$L_\lambda=(A_\lambda\boxplus B_\lambda)
                 \boxplus a C_\lambda'$
the three terms have zero cross pairings. In computing
the pairing of the first sum with the last term,
translate along the initial block pairs. We obtain
\[
 \|L_\lambda\|^2=\|Z\|^2+H^2\sum_i\lambda_i^2,\qquad
 (\iota w_i,L_\lambda)_0\ge \|Z\|^2+H^2\lambda_i .
\]
The inequality follows by superadditivity and the
three flat calculations.

The tight isometry carries
$b_\lambda$ to the mean of the images since the mean
belongs to the closed convex hull. For any test $L$
its pairing with the mean is at least the weighted
average of its pairings with the inputs. Indeed use
the variance inequality at $L$ and the value of the
minimum obtained by testing on the ray of the mean.
Thus
\[
  \|L_\lambda\|^2\le(\iota b_\lambda,L_\lambda)_0
               \le\|b_\lambda\|\|L_\lambda\|
               \le\|L_\lambda\|^2.
\]
This proves $\iota b_\lambda=L_\lambda$ and
$gb_\lambda=b'_\lambda$, including at zero.

Finally superadditivity gives
\[
 (L_\lambda,L_\mu)_0\ge\|Z\|^2+H^2\sum_i\lambda_i\mu_i.
\]
Contraction under $g$ gives the reverse inequality
for the original means by the ordinary flat formula.
This proves the distance identity between two means.
Let $\mu$ be uniform on a growing list of fresh
coordinates. By \eqref{forgetmean} its mean converges
to $Q(E)$, while $\sum_i\mu_i^2$ and
$\sum_i\lambda_i\mu_i$ tend to zero. This proves
the remaining identities.
\end{proof}

\proofstep{A proof using only pairs in the grading by the initial block}
To prove Theorem~\ref{capflat} by pairs, retain the ordinary grading $g$ of the whole finite
list. By Proposition~\ref{capfinite} its images lie
in one Euclidean convex set, with
\[
             d(gw_i,gw_l)^2=2H^2\qquad(i\ne l).
\]
We show the reverse comparison of pairings using
only two inputs in the grading by the initial block. Keep the
notation $A_i,B_i,C_i'$ above.

By tightness and
\eqref{super},
\[
 (w_i,w_l)_0=(\iota w_i,\iota w_l)_0
       \ge (A_i,A_l)_0+(B_i,B_l)_0\quad(i\ne l).
\]
Indeed $C_j(T_i^+)$ is fixed over the initial block
containing $E,F_i$. Its pairing after grading with
every vector weight function is nonnegative by \eqref{localY}.
It has zero pairing before grading with each initial block
separately by independence, and with $C_j(T_l^+)$
since $T_i,T_l$ are independent. These pairings
can only increase upon grading. The initial block and vector
terms pair to zero by \eqref{prefixsplit}.

The first term on the right is $a^2m$. In $B_i$
take the common weight function $\delta=\beta\wedge a$ on
both $e_i$ and $e_1+e_i$ in that basis. The remaining
terms have weight functions $\beta-\delta$ and $a-\delta$.
The shear on the common part gives
\[
 B_i=\big(Y_\delta(e_1)\boxplus Y_\delta(e_i)\big)
       \boxplus\big(Y_{\beta-\delta}(e_i)
                          \boxplus Y_{a-\delta}(e_1+e_i)\big).
\]
This regrouping takes place before the shear in
the single basis of the two original directions.
Every pair of vector terms has nonnegative pairing,
using a basis containing the two directions when
independent and the common integral of the weight functions otherwise.

Thus \eqref{super} gives
\[
 (B_i,B_l)_0\ge\|Y_\delta(e_1)\|^2,\qquad
 (w_i,w_l)_0\ge\|Z\|^2 .
\]
As $\|w_i\|^2=\|Z\|^2+H^2$, contraction for $g$
forces equality of the pair distances. Now
Lemma~\ref{pairvariance} gives preservation of
every finite mean and of their mutual distances.
Norm preservation for $g$ gives the norm formula.
For the distance to $Q(E)$ take a uniform mean
on $M$ fresh coordinates. Its squared distance
to $b_\lambda$ equals $H^2(\sum_i\lambda_i^2+1/M)$.

By \eqref{freshdistance} its distance to $Q(E)$
is at most $H/\sqrt M$, giving \eqref{capmetric}
and \eqref{finitecaprate} on passage to the limit.
In particular the general bound \eqref{freshdistance}
is attained here. The pair calculation has used
only the positive members $C_i'$.

\subsection{Order and simultaneous lifts}

\sectionopening{In this subsection, we use the shear order to prove that a lift exists precisely when $\gamma\le\rho$ almost everywhere, as stated in Theorem~\ref{alllifts}.}

The following estimates apply to a candidate digit
description before one knows that ordered arrays
can be realized. No relations between different
interval constructions are used.

\begin{theorem}[Comparison of consecutive digit weights]\label{shiftedshear}
Let $x,y$ be equivariant flags on uniform arguments
of length $n\ge1$ with ordinary digit descriptions
$\alpha,\beta$ as in \eqref{digitupper}. Assume only
that the weight functions are bounded and nonnegative.
For independent uniforms $E,F$ and $r\in A_n$ write
\[
 \begin{aligned}
 H_r&=x(E+rF)\boxplus y(F),\\
 k&=\min(n,\operatorname{ord}_p r)
                   \quad(k=n\text{ if }r=0).
 \end{aligned}
\]
Then
\[
 d(H_r,H_0)^2\ \ge\
       2\sum_{0\le i<n-k}\|(\alpha_{i+k}-\beta_i)_+\|_2^2 .
\]

In particular, $x\preceq_\epsilon x$ implies
\[
       \sum_{i<n-1}\|(\alpha_{i+1}-\alpha_i)_+\|_2^2
                                        \le p^2\epsilon^2/2 .
\]
\end{theorem}
\begin{proof}
For $k<n$ write $r=p^k b$ with $b$ a unit.
Grade by
\[
 B=(B_n(E)\boxplus k[E])\boxplus B_n(F)
   =\mathop{\boxplus}_{0\le j<n+k}
             [E_{<j},F_{<j-k}],
\]
clipping the initial segment lengths to $[0,n]$. Each
joint initial segment is unchanged as a partition by
the shear, since $rF$ modulo $p^j$ needs only
the first $(j-k)_+$ digits of $F$ when $j\le n$.

The extra full shift on $E$ does not change its
digit description by \eqref{boxparallel}.
In either independent coordinate system the translation
argument before \eqref{weightedcarry} thus applies.
In descending order of grading weight one has the
first $k$ digits of $E$, then the pairs
$(E_{i+k},F_i)$, then the last $k$ digits of $F$.
On a pair the new first digit is
$E_{i+k}+\bar b F_i$ plus a function of preceding
levels.

Apply \eqref{weightedcarry}, with only one
coordinate on each unpaired level. Its proof uses
the full observation of lower levels and works
unchanged for these sizes. Use the digit opposite
of $B$ to identify the two graded flags. Each
linear change within one level preserves its full
pair, so the resulting sums already split along $B$
and that opposite.

Here is the exact contribution of a paired level.
In any resolved scalar system compare
\[
 F_f(e)\boxplus F_g(d),\qquad
 F_f(e+\bar b d)\boxplus F_g(d)
\]
on independent directions $e,d$. Put $l=f\wedge g$.
The part $F_l(e)\boxplus F_l(d)$ and its dual opposite
are unchanged by the shear. All remaining flags split
along that pair in the respective coordinate systems, so remove
the common translation. The remaining weight function $g-l$
on $d$ is disjoint from $f-l$.

Both remaining first
terms split along the same pair on $d$ for $g-l$,
since both pairings are zero. Cancel this translation
too. The two distinct first directions with weight function
$f-l$ are orthogonal. Their squared distance is
$2\int(f-g)_+^2\,\dd m_{\rm sc}$, where $m_{\rm sc}$
is the scalar spectral measure. In this calculation
only pairs of directions were used.

The levels are on independent blocks, with the two
compared flags on each level in the scalar system.
To add their squared distances, after the cancellations
just described restore the shifts on each level.
Equivalently choose a basis on each spectral cell
for the two compared sums. On $\{f\le g\}$ the sums
are equal.

On $\{f>g\}$ the two first directions form
a basis and the common part is the full pair sum in
that basis. Thus Lemma~\ref{cellbasis} gives a common
splitting by taking the union over the levels.
The unpaired terms agree. Use $dm_{\rm sc}=du/u$
and contraction to get the bound. For $k=n$ it is
immediate. Finally take $y=x$ and add $F$ successively
$p$ times. Each intermediate first argument remains
uniform and independent of $F$, giving distance at
most $p\epsilon$ for $r=p$.
\end{proof}

\begin{corollary}[Necessary order of lift parameters]\label{liftnecessary}
For a lift $q$ of $(\rho,\gamma)$ one necessarily
has $\gamma\le\rho$ almost everywhere. For any two
lifts $q,q'$ of $(\rho,\gamma),(\sigma,\delta)$ in
the same construction put $H_r=q(E+rF)\boxplus q'(F)$.
Then
\[
 d(H_1,H_0)^2\ge
       2m(\rho-\sigma)_+^2+2\|(\gamma-\delta)_+\|_2^2 .
\]
If $\rho\le\sigma$ there is equality. In particular
\[
 q\preceq q'\quad\Longleftrightarrow\quad
       m(\rho-\sigma)_+=0,\qquad \gamma\le\delta
                              \quad\text{almost everywhere},
\]
where the two conditions on the right are simultaneous.
\end{corollary}
\begin{proof}
Use Theorem~\ref{shiftedshear} at $r=1$ with
$\alpha=\Lambda(\rho,\gamma)$ and the constant
list $\beta_i=\rho$.

The shear in \eqref{liftdef}
gives zero. The two extra parts of $\Lambda$ cover
the whole spectral interval, even for $j=0$.
For the second assertion use $\beta=\Lambda(\sigma,\delta)$.
The common initial segment occupies $j$ copies of $I$,
of total mass $m=j\tau$, and the extra parts use
the complement of that initial segment on the indicated digits.

For $\rho\le\sigma$ the two coefficient vectors agree by
\eqref{compshear}. Thus the grading by the initial block preserves
the distance as in the proof of \eqref{liftorder}.
The initial block terms agree after the shear. Separate
the weight function terms in each coordinate system by \eqref{prefixsplit},
then remove the common initial block sum using the original
basis.

This is valid also for the sheared vector
weight function since \eqref{prefixsplit} holds for every
vector against each original initial block pair. The remaining
distance is the scalar calculation in the theorem
with measure $\nu$, which is logarithmic by
\eqref{newmeasure}. Finally if $m=0$ then $j=0$.
The length-one grading is zero and the descriptions
already identify the lifts with scalar flags. Thus
the same distance formula holds in this case without
an order restriction on the first parameters.
\end{proof}

\begin{theorem}[Existence and uniqueness of lifts]\label{alllifts}
Fix the initial block data and the two gradings of
\eqref{liftdef}, assuming \eqref{digitIH}. For
$\rho\ge0$ and a bounded measurable $\gamma\ge0$
there exists a lift of $(\rho,\gamma)$ if and only if
$\gamma\le\rho$ almost everywhere. It is unique as
a flag for each argument. All such lifts are obtained
with the same initial block grading.
\end{theorem}
\begin{proof}
Corollary~\ref{liftnecessary} gives necessity and
\eqref{liftisom} gives uniqueness. For existence the
zero flag lifts $(0,0)$. For $\rho>0$ it suffices to
construct the normalized lift, since
\[
 q\text{ lifts }(1,\gamma/\rho)
 \quad\Longrightarrow\quad
 \rho q\text{ lifts }(\rho,\gamma).
\]

Keep $P,R,h$ and $m$ fixed. Let $J=(b',c')$ be any
interval in $(1,p)$ with $1\le b'<c'\le p$ and
$c'/b'<6/5$. In the three-node calculation use
\[
 \ell'=(2b'+c')/3,\qquad
 \eta'=4(c'-b')/(2b'+c'),\qquad
 \theta'=2b'=3\ell'-c'.
\]
In particular $0<\eta'<1/4$. Replace the common
input coefficient $\ell$ in \eqref{tentpair} by
$\ell'$. The two calculations still use the same
old indicator $h$. For the resulting outputs $A,A'$
write
\[
       \psi_J(t)=\max(0,\min(c'-t,2t-2b')) .
\]

Since $5c'<8b'$, \eqref{exacttent} and \eqref{tentrange}
give the positive excesses $\psi_J,0$ above $\theta'$.
Apply \eqref{profileapply} with $f(z)=(z-\theta')_+$.
This gives
\[
 \begin{aligned}
 (\Lambda(3\ell',A)-\theta')_+&=\Lambda(c',\psi_J),\\
 (\Lambda(3\ell',A')-\theta')_+&=\Lambda(c',0).
 \end{aligned}
\]
Indeed the $j$ initial block entries on $I$ carry $3\ell'$,
and the extra entry is at $j$ on $I$ and at zero
off $I$.

For $j=0$ there is only the extra entry.
The lower pairing in the subtraction therefore uses
$(A-\theta')\psi_J=\psi_J^2$, with exactly the same
two compensating coefficients $c'$ after cancellation.
The proof of \eqref{phigrade}--\eqref{phiproduct}
gives a lift of $(c',\psi_J)$. None of these
identities requires $J\subseteq I$.

Multiply this lift by $N\ge1$ and use \eqref{liftcap}
at level one, which is allowed since $Nc'\ge1$.
The new lift has parameters $(1,1\wedge N\psi_J)$.
The weight functions tend in $L^2(\dd t/t)$ to $1_J$ by
dominated convergence. Completeness and
\eqref{liftisom} give the desired lift for $1_J$.

For a nonempty finite union of such intervals add the
lifts and cap again at one. The first coefficient
before capping is the number of summands and the
weight function after capping is the indicator of the union.
For the empty set use $P$. Every half-open subinterval
of $[1,p]$ is, up to endpoints, a finite union of the
admissible intervals. Indeed subdivide it into pieces
of length at most $1/8$, so $5c'<6b'$ on each piece.

The endpoints have zero mass. Finite unions of such
intervals approximate every measurable set in measure
by regularity. Since the squared distance of indicators
is the measure of their symmetric difference, the closed
image in \eqref{jointliftclosed} gives every measurable
indicator with first coefficient one. Finally use
\[
       \gamma_M=\frac1M\sum_{a=1}^M 1_{\{\gamma\ge a/M\}},
       \qquad \|\gamma-\gamma_M\|_2\le\sqrt{\log p}/M .
\]
The average of the corresponding lifts still has
first coefficient one. Take the limit as before.
\end{proof}

In particular the existence argument uses no comparison
between the gradings by the initial blocks of different intervals.
Such a comparison is needed to identify the flags
obtained from different initial data.

\section{Comparison of intervals and superposition}\label{intervalcomp}
\sectionopening{The induction for a single interval gives no immediate
identification of the gradings by the initial blocks constructed for
different intervals.
We compare the evaluations at each node in Proposition~\ref{pointcomp} and treat the means on disjoint blocks in Proposition~\ref{coupledmeans}.}

We first compare them in the
original space. Write $G_j^I$ for any of the towers
just constructed for $I$. We prove
\begin{equation}\label{intervalorder}
              J\subseteq I\quad\Longrightarrow\quad
                         G_j^J\preceq G_j^I .
\end{equation}
This includes $J=I$ with two separately chosen
towers in the same scalar system. At length zero both
flags vanish. In the induction step the tentative lifts
are identified by \eqref{liftisom} only within their
respective constructions. To compare them we use the same
three nodes and the same subtraction on the two sides.

\subsection{An independent argument at the nodes}
\sectionopening{In this subsection, we prove that adding data on an independent observation to the three inputs of \eqref{tentpair}~(\S\ref{twogrades}) adds their evaluation at $6$.}

For the three-node data $z_v$ of \eqref{tentpair}
one may use an arbitrary admissible scale $\ell'$
in place of $\ell$, keeping the tower for $I$.
Then for any $w_v$ fixed over a common independent
observation,
\begin{equation}\label{splittrip}
        P_6((z_v\boxplus w_v)_v)=P_6(z)\boxplus P_6(w).
\end{equation}
To prove this, choose infinitely many coordinates
for the grading by the initial block, disjoint from the support
of the extra observation.

The $w_v$ have tight
zero coefficient vector, by \eqref{zerolocal} and splitting
along the full box of the first list. Their images
are backgrounds for the new system. Indeed pair
before grading with $M_d(U),V_d$ and with the
representative of each unit covector. All pairings
are zero by independence and zero projection of
the representatives. After grading and subtraction
the vector and covector pairings are nonnegative,
hence zero by opposition.

The same argument with
the omitted initial block gives splitting with zero pairings
along $U_i,U_i^-$. These assertions also apply
to $P_6(w)$ by equivariance. Thus after grading
we may translate out the common initial block at each
node by \eqref{evaltranslate} and separate the
scalar pencil from the remaining background by
\eqref{bginterp}. This proves the equality of the
images. Both sides belong to the same tight cone,
giving \eqref{splittrip}.

\proofstep{A proof using the ordinary grading for the external data}
One may also keep the entire list $w$ out of the
auxiliary scalar calculation. The following comparison
tests equality at a single evaluation, even at a node.

\begin{proposition}[Comparison at one evaluation]\label{pointcomp}
For two lists $x,y$ at the same points, fix $s$ and put
\[
 X=P_s(x),\qquad Y=P_s(y),\qquad
 Z=P_s((x_i\boxplus y_i)_i),\qquad Q=\sum_{i,j}(x_i,y_j)_0 .
\]
Then
\[
 d(Z,X\boxplus Y)^2
 \le \|Z\|^2-\|X\boxplus Y\|^2+4\big((X,Y)_0-Q\big).
\]
In particular if $(X,Y)_0=Q$ it suffices to bound
$\|Z\|^2$ above by $\|X\|^2+\|Y\|^2+2Q$ in order
to conclude $Z=X\boxplus Y$.
\end{proposition}
\begin{proof}
Let $A$ interpolate $x$. By \eqref{shiftjet} the
change of its objective is at least
$\sum_j[A,\underline{y_j}]\ge Q$, the last inequality
by the constant test. Thus by Lemma~\ref{crossfamily}
and contraction of evaluation,
\[
       (Z,X)_0\ge\|X\|^2+Q,\qquad
       (Z,Y)_0\ge\|Y\|^2+Q
\]
using also the reversed comparison. Add, use
superadditivity against $X\boxplus Y$, and expand
the squared distance.
\end{proof}

Apply the proposition to $z,w$ at $6$.
Each $z_v$ has zero invariant projection by the
independent coordinates in its own coordinate system. The
same is true of $P_6(z)$ by the second line of
\eqref{tentpair}, testing against invariant flags
as in \eqref{digitupper}. Both are fixed over the
active pair. The $w_v$ and $P_6(w)$ are fixed over
the independent observation by equivariance. Thus
$Q=(P_6(z),P_6(w))_0=0$ by \eqref{zerolocal}.

Grade only by the ordinary digits in the active pair.
Use the prescribed opposite and let $z_v^0$ denote
the ordinary expressions without carries.
For the external list, realize the common independent observation
on a separate block by matching the fibres of the joint
observation. Approximate each of its steps by expressions off the
active digits, moving the finite supports by permutations fixing
the external observation. Apply \eqref{oneprod} to both signs of
each active digit and use continuity. Thus the external flags
split along the chosen grading pair. The active flag and its
ordinary digit expression both have zero invariant projection,
so their pairings with the external flag vanish by
\eqref{zerolocal}. The common grading therefore preserves the
distance between the two summands at each node, and hence their
midpoint and sum.
The image of $z_v$ is $z_v^0$ by \eqref{weightedcarry},
so that of the sum is $z_v^0\boxplus w_v$. Weak monotonicity
gives
\[
 \|P_6((z_v\boxplus w_v)_v)\|^2
       \le\|P_6((z_v^0\boxplus w_v)_v)\|^2
       =\|P_6(z^0)\|^2+\|P_6(w)\|^2 .
\]
Indeed use \eqref{bginterp} only on the original
scalar digit pairs, using a separate subsequence
for each, disjoint from the external box.

For each pair all other terms split along its
unit pairs by \eqref{oneprod}, including the
covectors on that subsequence. The common term
on the two coordinates is removed by
\eqref{evaltranslate}. Apply this argument one
pair at a time as in the proof of
\eqref{compareordinary}. At each step the evaluated
external term is still a background. No zero
projection of $w_v$ is required.
Finally $\|P_6(z^0)\|=\|P_6(z)\|$ by
\eqref{tentpair}. This proves \eqref{splittrip}
by Proposition~\ref{pointcomp}.

Let $J=(b',c')$ have parameters $\ell',\eta'$.
Use $\ell'$ on both towers, $\theta'=2b'$ and the
tent $\psi'$ of $J$. In the construction from
\eqref{tentpair} through \eqref{phiproduct} one may
change these three parameters independently of the
interval used for the initial segment. In detail the scalar
weights $A,A'$ are calculated with $\ell'$.
In each $\Lambda$ the factors $h,1-h$ still refer
to the initial segment interval.

The truncation identity is
\[
 (\Lambda(3\ell',A)-\theta')_+=\Lambda(c',\psi'),
 \qquad
 (\Lambda(3\ell',A')-\theta')_+=\Lambda(c',0).
\]
It follows separately on the two sets $h=0,1$,
including $j=0$. All subsequent pairings use only
$(A-\theta')\psi'=(\psi')^2$. Consequently on
either tower $B=I,J$ the means for subtraction
converge to
\[
       \Phi_B(E)=q_B(E_1)\boxplus c'P_B(E_2)
\]
where $q_B$ lifts $(c',\psi')$ in that tower. In particular $q_J$
agrees with the tent in the chosen tower by
\eqref{liftisom}.

\subsection{Simultaneous subtraction}
\sectionopening{In this subsection, we subtract the independent components simultaneously to obtain the shear comparison \eqref{tentorder} for the two lifts.}

Suppose $G_j^J\preceq G_j^I$. Then $P_J\preceq P_I$
and $R_J\preceq R_I$ by \eqref{Rmono}. On independent
pairs $E,D$ in the output basis $(6,2)$ let $u_J(E)$
and $u_I(D)$ be the corresponding evaluations before
subtraction. The input sum at each node is unchanged
by $E\mapsto E+D$. Indeed the same linear change
takes each pair into the node basis. Regroup on the
two independent components, apply the comparisons
for $R,P$ and regroup back. It follows by
\eqref{splittrip} that
\[
         u_J(E+D)\boxplus u_I(D)=u_J(E)\boxplus u_I(D).
\]

We spell out why this equality persists after
subtraction. Use disjoint fresh pairs $F_i,H_i$.
Write $y_i$ and $z_i'$ for the respective inputs
to the subtraction means on $(E,F_i)$ and $(D,H_i)$.
The joint subtraction input on the four coordinates
is
\[
 \begin{split}
 w_i={}&(u_J(E)\boxplus u_I(D))\\
 &\boxplus\theta'\left(
       [E+F_i,D+H_i]\boxplus[E,D,F_i,H_i]^-\right)
       =y_i\boxplus z_i'.
 \end{split}
\]
For the last equality translate first by the full
positive observations of the sums, then by the
negative full boxes.

On each side the first
translation uses independent coordinates, and the
second is along the splitting of the whole box.
Equivalently, $u_J(E),u_I(D)$ have zero projection
by their digit descriptions. The corresponding
negative terms have zero projection by the signed
box rule. Their sums have zero projection as well,
since invariant flags split along the full pairs
in the changed coordinate systems with zero pairings. Thus
\eqref{conemetric} applies to the two generated
cones on disjoint blocks.

Let $b_N^*$ be the mean of the $w_i$ and
$V=\Phi_J(E)\boxplus\Phi_I(D)$. Denote by
$\kappa_J,\kappa_I$ the two values of $\|K\|$
in \eqref{clipupper} with threshold $\theta'$.
We have
\[
       \|b_N^*\|^2\le\|V\|^2+(\kappa_J^2+\kappa_I^2)/N .
\]
Indeed \eqref{clipupper} applies without change to
four coordinates, since it uses only the product
alphabet and digitwise addition. The ordinary
description of the joint input is the concatenation
of the two descriptions by the independent product,
and its truncated list has squared norm $\|V\|^2$.

On the other hand
\[
 (y_i,\Phi_J(E))_0=\|\Phi_J(E)\|^2,\qquad
 (z_i',\Phi_I(D))_0=\|\Phi_I(D)\|^2.
\]
For example the pairing of $y_1$ with its $N$-term
mean equals the squared norm of that mean by symmetry
and minimization on the ray. Pass to the limit and
permute the fresh coordinates. The cross terms
vanish by Lemma~\ref{disjointremote}. Superadditivity
and concavity give $(b_N^*,V)_0\ge\|V\|^2$, whence
\[
 d(b_N^*,V)^2\le\|b_N^*\|^2-\|V\|^2
                  \le(\kappa_J^2+\kappa_I^2)/N .
\]

For each $N$ shear $E$ by $D$ and each $F_i$ by
$H_i$ simultaneously. This fixes all $w_i$, since
the two full observations in the displayed formula
are unchanged, including the outside complement.
It therefore fixes $b_N^*$. The distance from $V$
to its transform is at most $2d(V,b_N^*)$ and is
independent of $N$, since $V$ is fixed over $(E,D)$.
Thus $\Phi_J\preceq\Phi_I$. Project the equality
over the first components to obtain
\begin{equation}\label{tentorder}
                         q_J\preceq q_I .
\end{equation}
Write $V_1=q_J(E_1)\boxplus q_I(D_1)$ and
$V_2=c'(P_J(E_2)\boxplus P_I(D_2))$. By the product rule on
independent boxes $V=V_1\boxplus V_2$ and $\Pi_0 V_2=0$.
For any $z$ fixed over $(E_1,D_1)$,
\[
 d(V,z)^2=d(V_1,z)^2+\|V_2\|^2
\]
by \eqref{conemetric} on the ray of $V_2$ and the first fixed
cone. Hence $\Pi_{E_1,D_1}V=V_1$. The shear preserves this cone,
so it fixes $V_1$, which is \eqref{tentorder}.

\subsection{Passing the comparison through the cap}
\label{passcaptransfer}
\sectionopening{In this subsection, we pass \eqref{tentorder} through truncation and use \eqref{digitlimit}~(\S\ref{twogrades}) to deduce the order for nested intervals.}

Since $\psi'\le c'1_I$, \eqref{liftorder} in the
$I$ tower and \eqref{tentorder} give
\[
                q_J\preceq q_I\preceq c'G_{j+1}^I .
\]
Use transitivity and multiply by $\rho\ge1$. Cap
both ends at $\ell'$ as in \eqref{liftcap}. The
right result is precisely $\ell'G_{j+1}^I$ by
\eqref{liftcap} applied to the lift of
$(\rho c',\rho c'1_I)$ and uniqueness. The left
result tends to $\ell'G_{j+1}^J$ by \eqref{digitlimit}.

For these two applications of the cap the comparison
is preserved. Here is a
proof using the equality already established in
\eqref{capupper}. Denote the scaled end functions by
$x,y$, their caps by $X,Y$ and the common cap level
by $a$. On independent $E,D,F,H$ form
\[
     w=(x(F)\boxplus a[E+F])\boxplus
                         (y(H)\boxplus a[D+H]).
\]
This is unchanged under simultaneous addition of
$(D,H)$ to $(E,F)$ by regrouping on the independent
coordinates $F,H,E+F,D+H$. Project over $(E,D)$.

The projection is $X(E)\boxplus Y(D)$. Indeed its
squared norm is at most $\|X(E)\|^2+\|Y(D)\|^2$
by the proof of \eqref{capupper} on the two-coordinate
alphabet. The inputs there are the concatenated digit
lists of $x,y$, and their componentwise minima have
these squared norms by equality in the individual
bounds. The pairing of $w$ with $X(E)\boxplus Y(D)$
is at least this sum by superadditivity, independence
and minimization along the individual projection rays.

Put $T=X(E)\boxplus Y(D)$ and $P=\Pi_{E,D}w$.
Then $(w,T)_0\ge\|T\|^2$ and $\|P\|\le\|T\|$.
Minimizing along the ray of $P$ gives $(w,P)_0=\|P\|^2$.
Consequently
\[
 d(w,T)^2\le\|w\|^2-\|T\|^2
       \le\|w\|^2-\|P\|^2=d(w,P)^2 .
\]
Since $T$ belongs to the projection cone, uniqueness gives $P=T$. Since the shear
preserves the projection cone, $X\preceq Y$.
Letting $\rho$ tend to infinity proves the induction
step in \eqref{intervalorder}. The initial comparison
at length zero is immediate.

\proofstep{A finite comparison using only the two separate gradings}
We give a second proof of the two comparisons above.
It applies also when the two initial segment intervals have
different lengths or coincide. We keep the same
number of digits on the two sides.

\begin{proposition}[Means on disjoint blocks]\label{coupledmeans}
Take two lists on disjoint blocks. Each may be a
subtraction list as in Theorem~\ref{subflat} or a
cap list as in Theorem~\ref{capflat}. Write $y_i,z_k$
for their entries and $b_\lambda,c_\mu$ for their
weighted means. For any matrix $\pi$ satisfying
\[
 \pi_{ik}\ge0,\qquad \sum_k\pi_{ik}=\lambda_i,\qquad
 \sum_i\pi_{ik}=\mu_k,\qquad \sum_{i,k}\pi_{ik}=1,
\]
we have
\begin{equation}\label{diagonalmeans}
 \arg\min_x\sum_{i,k}\pi_{ik}d(x,y_i\boxplus z_k)^2
                         =b_\lambda\boxplus c_\mu .
\end{equation}

In particular a simultaneous isometry fixing
$y_i\boxplus z_k$ for $\pi_{ik}>0$ fixes the right
side.
\end{proposition}
\begin{proof}
First we prove
\begin{equation}\label{meanzero}
                      \Pi_0 b_\lambda=0 .
\end{equation}
Grade by the ordinary digits of this list alone.
By the two theorems its mean has image $g b'_\lambda$,
where $b'_\lambda$ is the mean in the corresponding
digit flat before grading. For any invariant flag $v$,
\[
 (b_\lambda,v)_0\le(g b'_\lambda,gv)_0=(b'_\lambda,v)_0 .
\]
Indeed the digit flat splits along the grading pair,
as does $v$ by the argument following \eqref{digitupper}.

For subtraction write
$b'_\lambda=\xi\boxplus\mathop{\boxplus}_i\lambda_i s_i$
as in the proof of \eqref{clipupper}. In that flat
\[
 b'_\lambda\boxplus\mathop{\boxplus}_i\lambda_i K(F_i)=\xi .
\]
The positive digit flags on the left and $\xi$ pair
to zero with $v$. Thus $(b'_\lambda,v)_0\le0$ by
superadditivity. This calculation uses the single
changed complement for the whole list. It works also
with the tent of $J$ on the initial segment of $I$, since
$3\ell'>\theta'$ and the two positive excesses at
the new positions are still $\psi',0$.

For the cap, in the flat of Proposition~\ref{capfinite}
the coefficients of $b'_\lambda$ on each cell are
the minimum on $E$ and the maxima multiplied by
$\lambda_i$ on the indicated coordinates $G_{ik}$.
Choose a common upper bound $M$ and fill every
coefficient up to $M$. The added flag $R$ is a sum
of nonnegative scalar weight functions in the cell bases.
In particular $(R,v)_0\ge0$. The filled sum is
\[
 b'_\lambda\boxplus R=M[E,F_1,\ldots,F_N].
\]
Indeed on each cell the common weight function on all axes
is unchanged by the shears defining $G_{ik}$. Sum
in the initial coordinate system over the cells. The right side
pairs to zero with $v$, proving \eqref{meanzero} also
in this case.

The set of means of the first list is a Euclidean
simplex, possibly collapsed to a point, by
\eqref{submetric} or \eqref{capmetric}. The same
norm and distance formulas show that its nonnegative
multiples form a convex cone. Explicitly the points
$t b_\lambda$ have the distances of
\[
                  (tL,tH\lambda_1,\ldots,tH\lambda_N)
\]
where $L$ is the norm of the limiting flag and $H$
is the norm of a single remainder. This follows by
polarization and homogeneity. The displayed set is
convex, and its segments give the unique geodesics.
All these flags are fixed by permutations of the
complement of the first block alone. Hence by
\eqref{meanzero} and Lemma~\ref{disjointremote}
they pair to zero with the cone from the second list.

By \eqref{conemetric} the sum embeds the product
of the two simplices isometrically. Its image is
compact and convex, so we may project to it before
minimizing. There the objective at $x=x_1\boxplus x_2$
is
\[
 \sum_i\lambda_i d(x_1,y_i)^2+
 \sum_k\mu_k d(x_2,z_k)^2 .
\]
The separate minimizers belong to the two simplices.
This gives \eqref{diagonalmeans}, and uniqueness
gives the assertion on isometries.
\end{proof}

Apply the proposition with $\pi_{ii}=1/N$ and
zero other entries. In the subtraction argument
the simultaneous shear fixes the sum of the two
finite means exactly. Let $N\to\infty$ in
\eqref{submetric}. On the limiting sum the shear
acts only through its action on $E,D$, so this gives
the comparison of the two $\Phi$ and hence
\eqref{tentorder}.

For the cap use the same diagonal
matrix and shear all the fresh coordinates in pairs.
Equation~\eqref{capmetric} gives the comparison of
the caps on taking the limit. Now \eqref{digitlimit}
gives \eqref{intervalorder}. Neither argument requires
a grading of the joint mean.

\subsection{Exact intersections}
\sectionopening{In this subsection, we use \eqref{intervalorder} to compute the pairing of two interval lifts in Lemma~\ref{intervalpairing}.}

\additionalresult
\begin{lemma}[Intersection of spectral intervals]\label{intervalpairing}
Let $I,J\subseteq(1,p)$ admit towers $G^I,G^J$ in the same
scalar system as in \eqref{intervalorder}, without requiring
either interval to contain the other.
For uniform $L$ modulo $p^n$ and $0\le j,k\le n$, write
$T(I,j)=G_j^I(L_{<j})$ and likewise for $T(J,k)$. The
corresponding digit expression in the $B_n$ grading
is $D_n((1_I1_{i<j})_i,L)$ by successive initial segment
extension as in \eqref{prgrade}. We claim
\begin{equation}\label{intergram}
       (T(I,j),T(J,k))_0=\min(j,k)\int_{I\cap J}\frac{\dd t}t .
\end{equation}
\end{lemma}
\begin{proof}
Grading gives the upper bound. For $I\subset J$
and $j\le k$, the lower bound is \eqref{shearlower}
by \eqref{intervalorder} and the comparisons of
successive initial segments. For disjoint intervals apply \eqref{shearpositive} to
$T(I,j)$ with the local test $T(J,k)$ on the same $L$.
Self-shear of the first function on $A_n$ follows by reducing
two independent uniforms in $A_n$ to $A_j$. No independence
between $L_{<j}$ and $L_{<k}$ is required.

If $I$ is cut into adjacent subintervals $I_1,I_2$
we therefore have
\[
              T(I,j)=T(I_1,j)\boxplus T(I_2,j).
\]
Indeed the sum has the same norm as the left side
by disjointness and its pairing with the left side
is at least the squared norm by inclusion. Endpoints
have mass zero. Each subinterval $(a,d)$ is admissible,
since $5d<6a$ and
\[
 \ell_*=(2a+d)/3,\qquad \eta_*=4(d-a)/(2a+d)
\]
give $0<\eta_*<1/4$ after the sharper bound
$d/a\le c/b<(1+1/8)/(1-1/16)=6/5$.
Now if $j\le k$, cut $I$ at the endpoints of its
intersection with $J$ that are interior to $I$.
The pairing of the intersection piece with $T(J,k)$
gives the desired lower bound, and the remaining
pieces contribute nonnegatively. This proves
\eqref{intergram}, including independence of the
tower chosen for one interval.
\end{proof}\endgroup

\subsection{Bounded measurable weight functions}
\sectionopening{In this subsection, we use \eqref{zgram} to extend the sums over disjoint intervals to bounded nonnegative measurable functions.}

For a nonnegative interval step function $f$ on
$(1,p)$ use a disjoint sufficiently fine partition
and put
\[
    Z_j(f;L)=\mathop{\boxplus}_I f_I T(I,j).
\]
The notation uses $L$ reduced to its first $j$
digits. Grading carries every such finite sum,
in any bracketing, to the corresponding digit
expression. Indeed for any two partial sums the
pairing is at least the sum of the pairings of
their terms by superadditivity, and at most this
number by grading and \eqref{intergram}.

Hence the
grading preserves the segment and the sum. This
induction also proves the result for overlapping
intervals, arbitrary lengths and any extra summands
proportional to the full flag, using \eqref{liftmass}.
In particular
\begin{align}
 (Z_j(f;L),Z_k(g;L))_0&=\min(j,k)\int fg\,\frac{\dd t}t,
                                                        \notag\\
 ([L],Z_j(f;L))_0&=j\int f\,\frac{\dd t}t .
                                                        \label{zgram}
\end{align}
In fact for any two such finite sums $S,T$ with
total digit weights $a_i,b_i$ the same comparison gives
\[
              d(S,T)^2=\sum_i\int(a_i-b_i)^2\,\frac{\dd t}t .
\]
Thus identical lists give equality before grading,
even for different subdivisions and bracketings.
This proves additivity and independence of partition,
and the metric at length $j>0$ is $\sqrt j$ times
the scalar $L^2$ metric. All sums have zero
projection by their digit description.

For $i=0,1$ and $j\le k+i$ one has
\begin{equation}\label{zshift}
 Z_j(f;E+p^i F)\boxplus Z_k(f;F)
              =Z_j(f;E)\boxplus Z_k(f;F)
\end{equation}
on independent uniforms. For a single interval
and $j\le k$ use successive initial segment comparison and
iterate the shear. For $j=k+1,i=1$ use
\eqref{liftorder} for the next interval flag and
the old initial segment with equal first parameter. Scaling
preserves the identity. For addition regroup the
two expressions on the independent sides before
and after the shear. This is allowed by
\eqref{conemetric} since the two summands and
their sum have zero projection on the first side,
as in the argument following \eqref{indregroup}.

Finally interval step functions are dense among
bounded nonnegative measurable weight functions for the
$L^2(\dd t/t)$ metric. In the logarithmic variable
approximate each level set of a simple function
in measure by a finite union of intervals using
regularity, subdividing to meet the length bound.
Take the same approximants $f_\nu$ for all lengths.
By \eqref{zgram},
\[
 d(Z_j(f_\nu;L),Z_j(f_\mu;L))^2
      =j\|f_\nu-f_\mu\|_{L^2(\dd t/t)}^2 .
\]
Thus for each fixed $j$ the limit is independent of the
approximation and convergence is uniform over uniform
arguments. In \eqref{zshift} fix $j,k$ before passing
to the limit. All the identities
above, the digit description, unit invariance and
zero projection persist by continuity.

\subsection{Identification of all lifts in the original space}

\sectionopening{In this subsection, we express each lift as a sum at lengths $1$, $j$ and $j+1$ in Theorem~\ref{liftarray}, independently of the auxiliary system.}

Here $G_j^I$ is from an interval tower as above.
Write $q_I(\rho,\gamma)$ for the lift of
Theorem~\ref{alllifts}, suppressing its argument.
We allow also $I=\varnothing$ by putting
\[
 h=\tau=0,\qquad G_j=P=0,\qquad R(L)=[L_0],
 \qquad q_\varnothing(\rho,\gamma)(L)=X_\gamma(L_0).
\]
In this convention the length is still $n=j+1$.

\begin{lemma}[Order of lifts on nested intervals]\label{commoncap}
For $J\subseteq I$, including the empty set and
equality, and $0\le\gamma\le\rho$,
\[
                   q_J(\rho,\gamma)\preceq q_I(\rho,\gamma).
\]
The choices for the two interval towers may be independent
in the same original scalar system.
\end{lemma}
\begin{proof}
First verify the empty convention at this length.
In \eqref{digitIH} both sides of the grading comparison
are zero and the shear of the zero flag is automatic.

Here $V_d=0$ and $M_d(U)$ observes the linear forms
of $U$ on the low digits. The grading by zero is the
identity. The complement $C_d$ is the full observation
on the high digits. Choose the full opposite in the
digit basis, so $W_d^-=C_d\boxplus A_d^-$ is exactly
the opposite on the low digits. Thus $F_*,H_*$ are
the original unit vector and covector flags on this
subsequence, embedded diagonally. Use the original
resolution there, as at $j=0$.

In particular
$\iota X_\gamma(L_0)$ gives the vector weight function.
The ordinary description already holds before
grading and the comparison with $\rho[L]$ follows
from the scalar comparison with $\rho[L_0]$ by
appending the independent high digits. This verifies
\eqref{liftdef}. The cap on this side acts on the low
weight function, with zero on all other digits. Indeed the
proof of \eqref{liftcap} applies with $m=0$, the
complementary sum in \eqref{fullY} consisting of
the high digits.

Take a short interval $K=(u,v)$ with $v/u<6/5$.
For both sides use the same input coefficient
$(2u+v)/3$, threshold $2u$ and tent
$\psi_K(t)=\max(0,\min(v-t,2t-2u))$.
We have $G_j^J\preceq G_j^I$ by \eqref{intervalorder}
or the zero comparison. The simultaneous subtraction
giving \eqref{tentorder} therefore gives
\[
                     q_J(v,\psi_K)\preceq q_I(v,\psi_K).
\]
In detail, the input shear uses only $P_J\preceq P_I$
and $R_J\preceq R_I$.

The two independent evaluations
split by \eqref{splittrip}. In the bound for the joint
mean each summand uses the truncation calculation
of Theorem~\ref{alllifts} with its own initial segment.
On an empty side the two input terms are just the
scalar direction and zero, and the ordinary positive
excess is $\psi_K$ on digit zero with all other
entries zero.

The signed full boxes in the joint
mean still use all $n$ digits. Thus the simultaneous
shear and the projection to the first components
are unchanged. There is no inclusion condition on $K$.

Multiply both sides by $N\ge1$ and cap at one.
The proof in \S\ref{passcaptransfer} applies directly to this pair.
The concatenated minima in \eqref{capupper} have
squared norm equal to the sum of the two separate
cap norms squared by \eqref{liftcap}. Thus the
projected sum is the sum of the two caps, and
the comparison holds for $(1,1\wedge N\psi_K)$.
Pass to the limit to obtain it for $(1,1_K)$.

Comparisons add here. Regroup independent arguments
by \eqref{conemetric} before and after the shear, using
that within each construction sums of lifts are lifts
and have zero projection. Addition and another cap at
one therefore give the comparison for finite unions.
The empty union uses $P_J\preceq P_I$. Approximate
measurable indicators, then use the level averages
of Theorem~\ref{alllifts}. The two limits are taken
separately by \eqref{liftisom} and the shear equality
passes to the limit in the original space.
Scaling gives the assertion, including $\rho=0$.
\end{proof}

\begin{theorem}[Digit description of the lift]\label{liftarray}
For $h=1_I$, $0\le\gamma\le\rho$ and $L$ uniform
modulo $p^{j+1}$, the flag in the original space is
\[
 \begin{aligned}
 q_I(\rho,\gamma)(L)
  ={}& Z_{j+1}(h\gamma;L)
       \boxplus Z_j(h(\rho-\gamma);L)\\
     &\boxplus Z_1((1-h)\gamma;L).
 \end{aligned}
\]
Here $Z_0=0$. In particular the choice of the
auxiliary system does not affect the lift.
\end{theorem}
\begin{proof}
For $\rho=1$ and $\gamma=1_S$ with $S$ a finite
union of intervals, put $Q=q_I(1,1_S)$. Partition
at the endpoints of $I,S$, and subdivide into short
intervals $K$.

We work up to null sets. At length
$n=j+1$ the following functions are absorbed by $Q$
in the sense of $\preceq$.
\[
 \begin{array}{c|c|l}
 K\subseteq & \text{function}&\text{comparison}\\ \hline
 I\cap S       &T(K,j+1)&q_K(1,1_K)\preceq q_I(1,1_K)\preceq Q\\
 I\setminus S  &T(K,j)&G_j^K\preceq G_j^I\text{ on the initial segment},
                                  \quad P_I\preceq Q\\
 S\setminus I  &T(K,1)&q_\varnothing(1,1_K)\preceq q_I(1,1_K)\preceq Q .
 \end{array}
\]
Indeed $G_{j+1}^K$ is the lift of $(1,1_K)$ by the
interval construction, and the length-one grading
is zero, giving $T(K,1)=X_{1_K}(L_0)$. Now use
Lemma~\ref{commoncap}, \eqref{intervalorder} and
\eqref{liftorder}. The middle comparison persists
under reduction of both arguments since the two
reduced uniforms are independent.

Each listed $T=T(K,k)$ has zero projection and
$T\preceq[\,\cdot\,]$ on the full alphabet by
\eqref{digitcomplement}, appending independent
digits. Thus \eqref{shearlower} gives
$(T,Q)_0\ge\|T\|^2$ at the same argument.
Let $D$ be the sum of the listed terms.
They are pairwise orthogonal by \eqref{intergram},
and their sums have the Gram formula \eqref{zgram}.
Consequently
\[
 (D,Q)_0\ge\sum_T\|T\|^2=\|D\|^2
    =j\int h\,\frac{\dd t}t+\int 1_S\,\frac{\dd t}t
    =\|Q\|^2 ,
\]
using \eqref{liftgram} for the last equality.
This proves $D=Q$, including the empty sum.

Approximation in measure proves the formula for
every measurable $S$ by \eqref{liftisom} and
\eqref{zgram}. Apply it to the superlevel sets,
average and pass to the limit. On the left use
addition of lifts. On the right all regroupings
hold by the finite sum argument for \eqref{zgram}.
Finally scale, with the zero case immediate.
\end{proof}

For example, when $S$ is disjoint from $I$, the
new part of $q_I(1,1_S)$ is entirely on the first
digit. When $S\subseteq I$, it extends the initial segment
by one digit precisely on $S$. Both statements
are identities before grading.

\section{Evaluation with one varying digit}\label{singlevarproof}
\sectionopening{In this section, we return to Input~\ref{unitdigit}. All arrays here
are bounded, nonnegative, measurable and decreasing
in the digit index, with zero extension at $n$.
Changes on null sets of the scalar variable are
immaterial.}

\subsection{Ordered arrays in two directions}
\sectionopening{In this subsection, we use \eqref{zgram}~(\S\ref{intervalcomp}) to compute pairings of ordered digit arrays in two directions.}

Define
\[
 Z(a;L)=\mathop{\boxplus}_{j=1}^n Z_j(a_{j-1}-a_j;L).
\]
By \eqref{zgram} and the argument for finite sums,
this flag has digit description $D_n(a,L)$ and
\[
 (Z(a;L),Z(c;L))_0=\sum_{i<n}\int a_ic_i\,\frac{\dd t}t,
 \qquad Z(a+c;L)=Z(a;L)\boxplus Z(c;L).
\]
Indeed at each scalar parameter,
\[
 \begin{aligned}
 &\sum_{j,k=1}^n\min(j,k)(a_{j-1}-a_j)(c_{k-1}-c_k)\\
 &\quad=\sum_{i=0}^{n-1}
   \left(\sum_{j=i+1}^n(a_{j-1}-a_j)\right)
   \left(\sum_{k=i+1}^n(c_{k-1}-c_k)\right)
 =\sum_{i=0}^{n-1}a_ic_i ,
 \end{aligned}
\]
since $a_n=c_n=0$.
In this notation Theorem~\ref{liftarray} reads
\[
          q_I(\rho,\gamma)(L)=Z(\Lambda(\rho,\gamma);L).
\]
Indeed the three contributions at digit $i$ are
$h\gamma 1_{i\le j}$, $h(\rho-\gamma)1_{i<j}$ and
$(1-h)\gamma 1_{i=0}$.

In particular the displayed
Gram formula applies across different initial block systems,
also at unequal lengths after reducing the argument
and extending the arrays by zero.
Let $E,F$ be independent uniforms in $A_n$.
For $\lambda=0,1$, if $a_{i+\lambda}\le c_i$ for all $i$ then
\begin{equation}\label{arrayshear}
 Z(a;E+p^\lambda r F)\boxplus Z(c;F)
                    =Z(a;E)\boxplus Z(c;F)
\end{equation}
for all $r\in A_n$. Round the entries
down on a common mesh $1/M$. At height $l/M$, let
$j(t),k(t)$ count the entries of $a,c$ at least
that high.

Then $j(t)\le k(t)+\lambda$. Partition
the scalar interval by these two counts. On each
piece use \eqref{zshift} for its indicator, iterating
for $r$. Add the identities using the independent
product as for \eqref{zshift}, sum the heights and
let $M\to\infty$. Unit invariance follows termwise.

Write $Z_v(a,c)=Z(a;L_v)\boxplus Z(c;L_v')$.
For $a\ge c$ any complementary coordinate to $L_v$
can be used by \eqref{arrayshear} with $\lambda=0$
on $c,a$ and unit invariance. If $c_i\ge a_{i+1}$
the distinguished coordinate can also be replaced
by any lift of its projective direction by using
$\lambda=1$. In particular equal arrays give a
basis-independent pair. For $a\ge c,b\ge e$ and
$v\ne w$ the basis $(L_v,L_w)$ gives
\begin{equation}\label{arraycross}
 (Z_v(a,c),Z_w(b,e))_0
        =\langle a,e\rangle+\langle c,b\rangle ,
\end{equation}
since the determinant of the two covectors is a unit.
For $v=w$ and a common lift of the first direction, the pairing
is $\langle a,b\rangle+\langle c,e\rangle$ by \eqref{zgram}.
If either pair interlaces, its lift can be chosen to agree
with the other one by \eqref{arrayshear}. Equality of the
directions modulo $p$ alone does not suffice.

For example,
take $n=2$, $a=b=(1,1)$ and $c=e=(0,0)$. The first
coordinates $E$ and $E+pF$ agree modulo $p$, but the flags
are $[E]$ and $[E+pF]$. Write $E=E_0+pE_1$ and
$F_0=F\bmod p$. The digits $E_0,E_1,E_1+F_0$ are
jointly independent and uniform over $\mathbb F_p$.
Removing the common term $[E_0]$ by \eqref{indregroup}
leaves the independent flags $[E_1]$ and $[E_1+F_0]$,
whose squared distance is $2\log p$.
This proves the assertions in part one of
Input~\ref{unitdigit} used in Section~\ref{varydigit}.

\subsection{Restriction and summation on an initial segment}\label{arrayrestriction}
\sectionopening{In this subsection, we prove Proposition~\ref{prefixproject} and use projection onto the first $k$ digits to estimate sums over shorter intervals.}

Use $\|f\|_2$ for the norm with measure $\dd t/t$ on $(1,p)$.
The following observation allows a separate choice of auxiliary
spaces at every stage of the interval construction. All final
flags are compared in the original space with the same scalar system.

\begin{proposition}[Projection onto an initial segment]\label{prefixproject}
Let $L$ be uniform in $A_n$, $0\le k\le n$ and $E=L_{<k}$.
Write $a|k$ for the first $k$ entries of a decreasing array $a$,
extended by zero. Then
\begin{align}
 \Pi_E Z(a;L)&=Z(a|k;E),\notag\\
 d(Z(a;L),u)^2&\ge
     \sum_{i=k}^{n-1}\|a_i\|_2^2+d(Z(a|k;E),u)^2
                  \qquad (u\text{ fixed over }E).
 \label{prefixdistance}
\end{align}
In particular for two families $Z,\widetilde Z$ satisfying
the digit descriptions, \eqref{zgram}, \eqref{zshift},
equivariance and zero projection, put
\[
 e_j(f)=d(Z_j(f;L_{<j}),\widetilde Z_j(f;L_{<j})).
\]

This number is independent of the choice of uniform argument.
For a finite partition into intervals $I$ up to endpoints,
$s=\sum_I c_I1_I$, $c_I\ge0$, and any lengths $n_I\ge k$,
\begin{equation}\label{intervalerror}
 e_k(f)\le 2\sqrt k\,\|f-s\|_2+
              \left(\sum_I c_I^2 e_{n_I}(1_I)^2\right)^{1/2}.
\end{equation}
One may use any larger alphabet to define the errors.
\end{proposition}
\begin{proof}
For the first assertion put $H=(L_i)_{i<k}$ and
$T=(L_i)_{k\le i<n}$. Split the ordinary expressions as
\[
       B_n=B_H\boxplus B_T,\qquad D_n=D_H\boxplus D_T ,
\]
retaining the weights $n-1-i$ even on $H$.

The two-generator
cone of $B_T,D_T$ has zero projection, by addition of scalar
weight functions on the independent digits. It is orthogonal to the
entire cone fixed over $H$ by \eqref{zerolocal}. Hence for
every $r\ge0$ the product identity \eqref{conemetric} gives
\[
\begin{split}
 d(D_n\boxplus rB_n,u\boxplus rB_n)^2
   &=d(D_H\boxplus rB_H,u\boxplus rB_H)^2\\
   &\quad+d(D_T\boxplus rB_T,rB_T)^2
     \ \ge\ \sum_{i=k}^{n-1}\|a_i\|_2^2 .
\end{split}
\]
The last distance squared is precisely the displayed sum by
the scalar isometry.

By the digit description we can replace
$D_n$ by $Z(a;L)$ in the limit as $r\to\infty$. Contraction
therefore gives the same lower bound for $d(Z(a;L),u)^2$.
Equality holds at $u=Z(a|k;E)$ by the Gram formula,
since each retained initial segment uses the same observation in
the two alphabets. This proves the projection assertion.
The projection inequality in the complete cone gives
\eqref{prefixdistance}. For constant lists this argument
uses just the individual digit descriptions and \eqref{zgram}.

Nonexpansion of projection now gives $e_k(g)\le e_j(g)$
for $j\ge k$. Within either family \eqref{zgram} implies
additivity, by pairing the sum with the flag of the sum and
comparing norms. Between families, self-shear and
\eqref{shearpositive} give
\[
 (Z_k(1_I;E),\widetilde Z_k(1_J;E))_0\ge0.
\]
Thus superadditivity, keeping only the diagonal terms, gives
\[
 e_k(s)^2\le
 2k\|s\|_2^2-2\sum_I c_I^2
    (Z_k(1_I;E),\widetilde Z_k(1_I;E))_0
 =\sum_I c_I^2e_k(1_I)^2 .
\]
Approximate $f$ on the two sides by $s$ using \eqref{zgram}.
This proves \eqref{intervalerror}.
\end{proof}

In particular it suffices to prescribe agreement on admissible
intervals with rational endpoints at arbitrarily large lengths
for each such interval. Even a lower limit of zero for the
errors at these lengths suffices. Indeed use a fixed rational
partition first, then take the infimum separately for its
finitely many cells, and finally use density.
For the construction above, take any tower with
\eqref{digitIH} at each stage and the pair of lifts and cap
estimate of \eqref{digitlimit} at each step.

In \eqref{intervalorder} put $J=I$,
using this tower on one side and the chosen tower on the
other. By \eqref{shearlower} their pairing at length $j$ is
at least $j\int_I\dd t/t$, the common squared norm. Thus
every tower agrees with $Z_j(1_I)$ on uniform inputs,
including for irrational endpoints. The countable
criterion and the initial segment sum defining $Z(a;L)$ give uniqueness
simultaneously for all lengths and bounded measurable arrays
under this condition. No choice on a nonuniform input enters
the assertion.

\Needspace{4\baselineskip}\proofstep{A small interval at a single level}
Let $\mathcal N\subseteq\mathbb P^1(\mathbb F_p)$ have
$K\ge3$ elements and put $\epsilon=1/K$. Take $0\le m<n$.
For a bounded nonnegative measurable $f$ on $(1,p)$ denote by $b_v(f)$
the pair carrying $f$ for the first $m+1$ and $m$
digits respectively. Let $T_s(f)$ have $Kf$ on
the first $m$ digits on both sides and
$((K-1)f,f)$ on digit $m$, zero thereafter.
Put $Y_s(f)=P_s((b_v(f))_v)$. The desired identity is
\begin{equation}\label{singlevar}
                    Y_s(t1_U)=T_s(t1_U).
\end{equation}
Here $U\subseteq(1,p)$ is measurable and $t1_U$ denotes
the function $t\mapsto t1_U(t)$. We allow any rational
direction $s$, including a node of $\mathcal N$.
Both sides depend only on residues of length $m+1$,
so use that length in the construction.

For the proof of \eqref{cellerror} and the ensuing approximation
by intervals, take $\mathcal N=\mathbb P^1(\mathbb F_p)$ and
$K=p+1$. We shall recover the other lists from
Lemma~\ref{fullblockline} after verifying its norm hypothesis.

First take an admissible $I=(b,c)$, $f=b1_I$. We
claim
\begin{equation}\label{cellerror}
 d(Y_s(f),T_s(f))\le (K+\sqrt{(K-1)^2+1})\,
                               (c-b)\sqrt{\log(c/b)}.
\end{equation}
Indeed in the grading by the initial block for $I$, $b_v(f)$
is the sum of $bG_{m+1}^I$ and $bP$ on the two
coordinates. It is tight with uniform compensation
$b$ on the pair. The candidate $T_s(f)$ is also
tight, now with uniform compensation $Kb$, since
its two components are
\[
      b((K-1)G_{m+1}^I\boxplus P),\qquad
      b(G_{m+1}^I\boxplus(K-1)P)
\]
on their own coordinates.

To see that the grading is common, work at each sufficiently
large auxiliary dimension $d$ with $j=m$ and put
$P(L)=G_m^I(L_{<m})$ for $m>0$, with $P=0$ for $m=0$. By \eqref{digitlimit} and
\eqref{liftdef}, $G_{m+1}^I$ has coefficients $(1,1_I)$,
whereas $P$ has coefficients $(1,0)$. In the chosen basis
the compensating coefficients of $b_v(f)$ on the first two
coordinates are therefore $(b,b)$, with zeros elsewhere.
The compensating flag is $b$ times the full observation of
the pair and is unchanged by the basis change. The two terms
of $T_s(f)$ give $(Kb,Kb)$ by addition.
Writing $V_d$ for the initial sum, \eqref{shearcap} and the
constant test now give
\[
 \sum_{v\in\mathcal N}(V_d,b_v(f))_0
 \le (V_d,Y_s(f))_0
 \le 2Kb\,m\log(c/b)
 =\sum_{v\in\mathcal N}(V_d,b_v(f))_0 .
\]
Thus $Y_s(f)$ and $T_s(f)$ belong to the same cone of
equality in \eqref{shearcap}. The equalities hold before
taking the limit in $d$ and also when $m=0$.

By the tight isometry and
\eqref{gradecontact}, compare the two outputs in
the grading by the initial block. There the inputs have initial block
$b(U_1\boxplus U_2)$ and the candidate has initial block
$Kb(U_1\boxplus U_2)$. Remove these terms by
\eqref{prefixsplit} and \eqref{evaltranslate}, using
the same two opposite pairs also on the candidate.
Translation is isometric on this split part. The remaining
distance is between interpolation of $Y_f(v)$ in
the new scalar system and
$(K-1)Y_f(s)\boxplus Y_f(s')$ for a complementary
direction $s'$.

Put $f_0(u)=u1_I(u)$, $x_v=Y_{f_0}(v)$ and
$\kappa_I=\int_I u\,\dd u$. In the new scalar system
$Y_{f_0}$ is extremal by the defining property of the
spectral resolution. For its uncentered pencil $\mathcal D$
on the full line, \eqref{uncenteredline} gives
\[
       \|\mathcal D\|^2=(p^2+1)\kappa_I .
\]
Fix $s$ and take $i\ne s$. By \eqref{twoev}, the variational
identity and superadditivity of the pairing,
\[
 \begin{aligned}
 \|\mathcal D\|^2
 &\le \frac1p\sum_{v\ne i}
     \big((\mathcal D_v,x_i)_0+p(\mathcal D_v,x_v)_0\big)\\
 &\le \frac1p\sum_{v\ne i}
         (\mathcal D_v,x_i\boxplus p x_v)_0
 \le \|\mathcal D\|\sqrt{(p^2+1)\kappa_I}.
 \end{aligned}
\]
Here the first estimate uses
$I_i(\mathcal D;x_i)-D_{\mathcal D}\le(\mathcal D_v,x_i)_0$
at each $v\ne i$, so the defect occurs only once. The last
estimate uses orthogonality in the basis $i,v$.
Equality holds at every summand of the last estimate.
In particular $\mathcal D_s=p x_s\boxplus x_i$, also when
$\kappa_I=0$. Since every rational direction is on this list,
we may take $i=s'$ in the preceding comparison.
Changing $f_0$ to $f=b1_I$ changes the scalar interpolation by
at most $K\|f-f_0\|_2$ and the comparison flag by at most
$\sqrt{(K-1)^2+1}\|f-f_0\|_2$. The bound
$\|f-f_0\|_2\le(c-b)\sqrt{\log(c/b)}$ proves \eqref{cellerror}.

\proofstep{Reduction to one norm on the full line}
We first deduce the jet formulas for the full list
from a lower bound on its norm. The interval calculation
will give this bound and the evaluations for any list.
All tests in the next lemma are on the original residues.

\Needspace{7\baselineskip}

\begin{lemma}[Jets on the full coefficient line]\label{fullblockline}
Put $q=p+1$, $w=t1_U$, $\kappa=\int_U t\,\dd t$ and
$b_v=b_v(w)$, $v\in\mathbb P^1(\mathbb F_p)$.
For $0\le a_v\le1$ let $\mathcal A(a)$ interpolate
the tests $a_v b_v$. Choose $i$ with $a_i=1$. Write
\[
 T=\sum_v a_v,\qquad C(T)=(2mT^2+(T-1)^2+1)\kappa .
\]
If $T\ge2$ and $\|\mathcal A(\mathbf1)\|^2\ge C(q)$,
then at every $s\in\mathbb P^1(\mathbb F_p)$
\begin{align}
 \|\mathcal A(a)\|^2&=C(T),&
 \mathcal A(a)_s&=V\boxplus (T-2)b_s,\notag\\
 I_s(\mathcal A(a);b_s)&=((2m+1)T-1)\kappa ,
 & V&=b_i\boxplus b_j\quad(i\ne j).
 \label{lineblockjet}
\end{align}
If $1\le T\le2$, without any norm hypothesis,
$\mathcal A(a)$ is the constant family of value
$(2-T)b_i\boxplus(T-1)V$. Its squared norm is $C(T)$.
The jet on $b_s$ equals $(2mT+1)\kappa$ at $s=i$
and $(2mT+T-1)\kappa$ elsewhere.

In both cases $I_s(\mathcal A(a);\lambda b_s)$ is
$\lambda$ times the given jet for $0\le\lambda\le1$,
even at a point with $a_s=0$.
\end{lemma}
\begin{proof}
In the basis of any two distinct directions $i,j$, the
weight functions of $b_i,b_j$ are interchanged. The sum $V$ has
$2w$ on each of the first $m$ digits and $w$ on digit $m$
on both sides. It is independent of the pair by
\eqref{arrayshear}. For $T\ge2$ put
$W_s(T)=V\boxplus(T-2)b_s$.

In the basis at $s$ the earlier entries are $Tw$ and
the last pair is $((T-1)w,w)$. In particular
\[
 |W_s(T)|^2=C(T),\quad
 (V,b_s)_0=(4m+1)\kappa,\quad |b_s|^2=(2m+1)\kappa .
\]
Write $A=\mathcal A(a)$. For $T>1$ put
$B_v=b_i\boxplus(T-1)b_v$ for $v\ne i$.
In this basis the last pair is $(w,(T-1)w)$, so
$|B_v|^2=C(T)$. Use the defect just once, at $i$.
By Lemma~\ref{crossfamily} and \eqref{twoev},
\[
 \begin{aligned}
 \|A\|^2
 &= I_i(A;b_i)-D_A+\sum_{v\ne i} I_v(A;a_v b_v)\\
 &\le\sum_{v\ne i}\frac{a_v}{T-1}
       \big((A_v,b_i)_0+(T-1)(A_v,b_v)_0\big)\\
 &\le\sum_{v\ne i}\frac{a_v}{T-1}(A_v,B_v)_0
 \le\|A\|\sqrt{C(T)} .
 \end{aligned}
\]
For $T=1$ use $\|A\|^2\le(A_i,b_i)_0$ instead.

If $1\le T\le2$, set $B=(2-T)b_i\boxplus(T-1)V$.
It equals $b_i\boxplus(T-1)b_v$ for every $v\ne i$
by the flat of this pair. Hence
\[
 \begin{aligned}
 [\underline B,A]&\ge\sum_v a_v(B,b_v)_0\\
 &=\big(2mT+1+(T-1)(2mT+T-1)\big)\kappa
 =C(T)=|B|^2 .
 \end{aligned}
\]
The norm bound gives $A=\underline B$. This proves
the assertion on this interval by the constant jet formula.

For $T\ge2$ we have $B_v=W_v(T)$ in the same flat.
For $Q=\mathcal A(\mathbf1)$ all inequalities in the
upper bound must be equalities. Given $s$, take $i\ne s$.
Each individual loss at $s$ vanishes since its coefficient
is positive. Thus
\[
 Q_s=W_s(q),\qquad
 I_s(Q;b_s)=(Q_s,b_s)_0=((2m+1)q-1)\kappa .
\]
Now Proposition~\ref{intervar} gives $d_*(A,Q)\le(q-T)|b_s|$.
Use \eqref{fourjet} with the second test zero and apply
the constant test to $A$.

This gives
\[
 \begin{aligned}
 (A_s,b_s)_0&\ge I_s(A;b_s)
   \ge I_s(Q;b_s)-(q-T)|b_s|^2=(W_s(T),b_s)_0,\\
 (A_s,V)_0&\ge[A,\underline V]\ge T(4m+1)\kappa
                                      =(W_s(T),V)_0 .
 \end{aligned}
\]
Hence $(A_s,W_s(T))_0\ge C(T)$, while $\|A\|^2\le C(T)$.
This gives equality of the flags and both bounds on the jet.
Finally the jet as a function of $\lambda$ is concave
on this ray, vanishes at zero and is bounded above
by $\lambda(A_s,b_s)_0$ with equality at one. This
proves the last assertion.
\end{proof}

\proofstep{The entire family on $2\le T\le q$}
Keep $\max_v a_v=1$ and the norm hypothesis of
Lemma~\ref{fullblockline}. Then $\mathcal A(a)$
depends only on $T$ in this interval, even as a
family before evaluation. Writing $A_T$ for it,
we have
\[
 \begin{aligned}
 d_*(A_T,A_{T'})&=|T-T'|\sqrt{(2m+1)\kappa},\\
 D_{A_T}&=(T-2)\kappa,\\
 I_s(A_T;\lambda b_s)&=
 \big((2mT+1)\lambda+(T-2)\min(\lambda,1)\big)\kappa
                                     \qquad(\lambda\ge0).
 \end{aligned}
\]
Here the parameter $\lambda$ changes the test against
a fixed family. The coefficients defining the family
retain their prescribed maximum.

Indeed for $A=\mathcal A(a)$ the variational equality
and the jets on $[0,1]$ give
\[
 D_A=T((2m+1)T-1)\kappa-C(T)=(T-2)\kappa .
\]
For another such list $a'$ with sum $T'$ the variational
inequality and evaluation give
\[
 \begin{aligned}
 ((2m+1)TT'-T-T'+2)\kappa
 &\le[A,\mathcal A(a')]\\
 &\le (W_s(T),W_s(T'))_0
       =((2m+1)TT'-T-T'+2)\kappa .
 \end{aligned}
\]
This proves the distance formula and uniqueness for
fixed $T$. In particular the families describe the
segment from $\underline V$ to $\mathcal A(\mathbf1)$.

Since $A_2=\underline V$, the triangle inequality gives
\[
 d_*(A_T,\underline{b_s})\le (T-2)|b_s|+|b_s|.
\]
Evaluation at a point $v\ne s$ gives the reverse bound,
since $W_v(T)=b_s\boxplus(T-1)b_v$.
Consequently $[A_T,\underline{b_s}]=(2mT+1)\kappa$.
For $\lambda>1$ use \eqref{shiftjet} from one to
$\lambda$ for the lower bound. For the upper bound
apply \eqref{twoev} at $v\ne s$, using the defect just
computed. The upper inequality passes to the completion
along a sequence realizing the infimum of the defect
as in Section~\ref{realinterp}. This proves the formula.

\Needspace{4\baselineskip}\proofstep{Summation without an independence assumption on cells}
For two lists $z,r$ the following consequence of
\eqref{shiftjet} is useful:
\begin{equation}\label{testsubpencil}
 (P_s(z),P_s(z\boxplus r))_0
 \ge\|P_s(z)\|^2+\sum_{v,w\in\mathcal N}(z_w,r_v)_0 .
\end{equation}
Indeed test the second interpolation against the
family of the first in Lemma~\ref{crossfamily}.
The shift in its objective is at least the sum of
its pairings with the constant families $\underline{r_v}$.
Each of these is at least the sum over $w$ by the
constant test. Evaluation can only increase the
family pairing.
In particular for $0\le f\le g$ we have
\[
             (Y_s(g),Y_s(f))_0\ge\|Y_s(f)\|^2
\]
by \eqref{arraycross} applied to $f,g-f$.

Let $U$ first be open in $(1,p)$, $g=t1_U$.
Choose finitely many disjoint intervals $I$ within
$U$ of lengths at most $\delta$ and covering all
but $\delta$ of its Lebesgue measure. This is possible
by taking finitely many components and subdividing,
and for $\delta<1/5$ they are admissible. Write
$f_I=b_I1_I$ using left endpoints and $g_\delta=\sum_I f_I$.
Set $e_I$ equal to the right side of \eqref{cellerror}.
Then
\[
 \sum_I e_I\le 2K\sum_I |I|\sqrt{|I|}
            \le2Kp\sqrt\delta,\qquad
                   \|g_\delta-g\|_2\longrightarrow0 .
\]
Put $B=\|Y_s(g)\|$.

The pairing estimate and
\eqref{cellerror} give
\[
 \begin{aligned}
 (Y_s(g),T_s(g_\delta))_0
 &\ge\sum_I\big(\|Y_s(f_I)\|^2-Be_I\big)\\
 &\ge\|T_s(g_\delta)\|^2-
              \big(B+2\|T_s(g)\|\big)\sum_I e_I .
 \end{aligned}
\]
Indeed $T_s(g_\delta)$ is the sum of the $T_s(f_I)$
in the same basis. Superadditivity of the pairing and
$d(Y_s(f_I),T_s(f_I))\le e_I$ give the first inequality.
For the second use
\[
 \|Y_s(f_I)\|^2\ge\|T_s(f_I)\|^2-2\|T_s(f_I)\|e_I .
\]
The candidates on distinct intervals are orthogonal, and
$0\le f_I\le g$ gives $\|T_s(f_I)\|\le\|T_s(g)\|$.
No orthogonality of the interpolated flags $Y_s(f_I)$
is needed.
Still taking $\mathcal N=\mathbb P^1(\mathbb F_p)$, fix any
$s\in\mathbb P^1(\mathbb F_p)$. Letting $\delta\downarrow0$
gives
\[
 (Y_s(g),T_s(g))_0\ge\|T_s(g)\|^2
   =\big(2mK^2+(K-1)^2+1\big)\int_U t\,\dd t=:C(K).
\]
For the reverse norm bound write $\mathcal A$ for the family
interpolating $b_v(g)$, abbreviated to $b_v$, and choose
$i\in\mathcal N$. For each $v\ne i$, \eqref{twoev} gives
\[
 I_i(\mathcal A;b_i)-D_{\mathcal A}
       \le(\mathcal A_v,b_i)_0,\qquad
 I_v(\mathcal A;b_v)\le(\mathcal A_v,b_v)_0 .
\]
Average the first inequality over $v\ne i$ and sum the
second. By the variational equality and \eqref{super},
\[
 \|\mathcal A\|^2\le
 \frac{1}{K-1}\sum_{v\ne i}
    (\mathcal A_v,b_i\boxplus(K-1)b_v)_0
 \le \|\mathcal A\|\sqrt{C(K)} .
\]
Indeed, in the basis $(L_i,L_v)$ the two weights on digit
$m$ are $g,(K-1)g$ and both earlier weights are $Kg$.
Since $\|Y_s(g)\|=\|\mathcal A\|$, we obtain
\[
 d(Y_s(g),T_s(g))^2\le C(K)+C(K)-2C(K)=0 .
\]
This includes $C(K)=0$. For measurable $U$, choose open
$U_r\supseteq U$ in $(1,p)$ with $|U_r\setminus U|\to0$.
Then $\|t1_{U_r}-t1_U\|_2^2\le p|U_r\setminus U|$.
Proposition~\ref{intervar} and \eqref{zgram} give
\eqref{singlevar} for the full line, hence
$\|\mathcal A(\mathbf1)\|^2=C(p+1)$ in
Lemma~\ref{fullblockline}. Now let $\mathcal N$ be any of the
prescribed lists and take $a_v=1_{\mathcal N}(v)$ in that
lemma. The zero tests do not change the family. Thus at
every rational $s$ the evaluation is $V\boxplus(K-2)b_s$,
with $K=|\mathcal N|$. Its entries are $Kw$ on both
initial segments and $((K-1)w,w)$ on the varying digit
in the basis at $s$. This proves \eqref{singlevar} for the
given list. Divide the resulting family by $K$ to obtain
the evaluation of $\mathcal J_{m,U}$.

\subsection{Evaluation of sums and reconstruction of digits}
\label{arraynormal}
\label{arraysteps}
\sectionopening{In this subsection, we use \eqref{evalpair}~(\S\ref{swapsection}) to recover the digits of sums of interpolation families from their evaluations.}

For two interpolation families $\mathcal B,\mathcal B'$
with respective inputs $z,r$ we have
\begin{equation}\label{familycrosslower}
             [\mathcal B,\mathcal B']\ge\sum_{v,w}(z_v,r_w)_0.
\end{equation}
Indeed for each point $s$ of the projective line over
the infinite coefficient field, apply the constant
test twice, first with $\mathcal B'_s$, then with
each $z_v$.

By \eqref{evalpair} this bounds
$(\mathcal B_s,\mathcal B'_s)_0$ below by the right
side. Take the limit outside finite sets of points.
For justification, for steps $A,B$ evaluate their
polynomials of degree less than $d$ at $d$ distinct
affine points. The Vandermonde matrix is invertible,
so
\[
 \begin{aligned}
 \sum_s\operatorname{rk}(A_s+B_s)
 &\ge\operatorname{rk}(A_d+B_d)\\
 &\ge d\big(\rho(A)+\rho(B)-\rho(A\cap B)\big)
                          -D(A)-D(B).
 \end{aligned}
\]
The excesses of the evaluated intersection ranks
over the generic intersection rank are nonnegative,
so at most $(D(A)+D(B))/\delta$ points have excess
at least $\delta$.

This proves convergence of pairings for finite flags.
For the passage between levels we use
$\overline{\mathbb F}_p$, on which each Frobenius power
permutes the points. At a fixed level infinity may be
included by changing the affine chart. Approximation in
family distance is uniform after evaluation by contraction. This gives \eqref{familycrosslower}.

Apply \eqref{familycrosslower} to the unscaled interpolants
$K\mathcal J_{m,U}$ and $K\mathcal J_{r,V}$, whose input lists
are denoted by $b_{v,m,U}$ and $b_{w,r,V}$. Dividing the resulting
pairing inequality by $K^2$, for $m<r$ we obtain
\[
 \begin{aligned}
 [\mathcal J_{m,U},\mathcal J_{r,V}]
 &\ge K^{-2}\sum_{v,w\in\mathcal N}
             (b_{v,m,U},b_{w,r,V})_0 \\
 &=(2m+1)\int_{U\cap V}t\,\dd t
   =((\mathcal J_{m,U})_s,(\mathcal J_{r,V})_s)_0 .
 \end{aligned}
\]
For distinct directions use \eqref{arraycross}. For equal
directions use \eqref{zgram}, taking a common lift by
interlacing. The longer array has equal weights on both
coordinates through digit $m$, giving $2m+1$ contributions
of $\int_{U\cap V}t\,\dd t$ for each pair of nodes.
For $m=r$ and disjoint cells the contributions vanish.
For the constant terms of Input~\ref{unitdigit} use the
constant test with only one factor $K^{-1}$. Indeed, if
$C$ has the same array $a$ on both coordinates, then
\[
 K^{-1}\sum_v(C,b_{v,m,U})_0
 =\sum_{i<m}2\langle a_i,t1_U\rangle
       +\langle a_m,t1_U\rangle
 =(C,(\mathcal J_{m,U})_s)_0 .
\]
Here $s$ is rational. For a term on an independent block
both sides are zero by orthogonality. The lower bound from
the constant test and the upper bound from \eqref{evalpair}
therefore coincide.

Hence all
these pairings are preserved by evaluation.
For a sum of the families with nonnegative coefficients
use induction. Pair the next term with the preceding
sum by superadditivity, then use \eqref{evalpair}
and additivity in the evaluated array cone for the
reverse bound. Thus evaluation preserves the segment,
and hence the sum. This proves the rule required
in part two of Input~\ref{unitdigit}. Part three
follows from Lemma~\ref{familyadd} and the passage
to the completed family space following
\eqref{integralpull}, including \eqref{shiftjet}.

\Needspace{4\baselineskip}\proofstep{Scalar rank laws and reassembly of the digits}
For a finite list of the arrays of Section~\ref{singlevarproof}
on independent uniform inputs, write $Z$ for their sum.
Under the preceding realization rules, at every auxiliary
prime $p\ge7$ one has
\begin{equation}\label{arraygaussian}
 \lambda_Z=\mathcal N(0,\sigma^2),\qquad
       \sigma^2=\sum_{\alpha,i}\int_1^p a_{\alpha i}(u)^2
                                                    \frac{\dd u}u .
\end{equation}

This includes point mass at zero for $\sigma=0$.
The restriction $p\ge7$ is used for the several-digit
construction at \eqref{tentpair}. It holds throughout
the auxiliary sample since $p>Y\ge X^{a_0}$ in
Proposition~\ref{cluster} for sufficiently large $X$.
For scalar flags alone the argument below starts
directly on the separate coordinates and works at
every prime, using \eqref{repgeneral}.
In particular the moments used in Section~\ref{sharpfinish}
and after \eqref{zires} can be taken at the actual
weight function norm, independently of the number of terms.

First grade by the sum of all initial block flags $B_n$,
one for each input, using the appropriate length.
As in the proof of \eqref{upperdigits}, after adding
$t$ times this sum the distance to the similarly
translated digit expression is at most the sum of
the separate distances.

Indeed for either expression
regroup the translations by \eqref{conemetric}, using
the two-generator cone after \eqref{indregroup} for
each weight function and its own initial block flag. Their sums
have zero projection as established in the ordinary
digit grading argument.

Now change one translated
term at a time and use contraction. The sum of
distances tends to zero. Thus the
two expressions have the same graded image. The
grading preserves individual weight laws, so we
can work with the scalar sum on the separate digits.
Its law already follows by taking $S=\top$ in
Proposition~\ref{frameconditioning} and applying the sum
map to the Gaussian vector. We give a second deduction
directly from the two moments.

\begin{lemma}[Gaussian law for a sum of scalar weights]\label{scalarsumlaw}
On independent scalar coordinates at any prime, take
one bounded nonnegative weight function $\gamma_\alpha$ per
coordinate. Let $X_\alpha$ denote the corresponding
rank weights. Under the scalar splitting, replication
and conditional moment rules of Section~\ref{rankmom},
\[
 \sum_\alpha X_\alpha\ \sim\ \mathcal N(0,\sigma^2),
 \qquad
 \sigma^2=\sum_\alpha\int_1^p\gamma_\alpha(u)^2\,\frac{\dd u}u .
\]
\end{lemma}
\begin{proof}

A finite collection of scalar flags on
independent digits has a common weight law. Match
the digits simultaneously to coordinate vectors.
Each flag belongs to an opposite pair and these pairs
split one another. At continuity cuts the projections
commute, since each preserves both the image and kernel
of the other by Section~\ref{boxsplitres}.

The ranks of
the simultaneous blocks give consistent probability
tables on finite interval partitions. Refining gives
a law on the finite product of real lines, since the
marginals give tightness and there is no mass at the
chosen endpoints. On the finite grids addition adds
weights. This persists by quadratic approximation.
At this stage no independence of the weights is needed.

Here is a direct identification of the distribution
using just the conditional moments of Section~\ref{rankmom}.
Write $X_\alpha$ for the scalar weights, now indexing
the individual digits, and $S$ for their sum. In
\eqref{repgeneral} use $q=p^{4N}$ on every digit,
so the rotation is the identity. The replicated sum
$S_q$ has the law of $S$ by preservation of steps and
sums in both embeddings. Write $Z_i$ for a summand,
$S_i=S_q-Z_i$, $v_i=\mathbb E Z_i^2$.

Then
\[
 \sum_i v_i=\sigma^2,\qquad
 \sum_i\mathbb E|Z_i|^3
          =q^{-1/2}\sum_\alpha\mathbb E|X_\alpha|^3 .
\]
The last moments are finite by the scalar tail bound
in Section~\ref{rankmom}. Put $\phi(t)=\mathbb E e^{itS}$.
Each upper step of $S_i$ belongs to the closed system
off coordinate $i$, by finite grids on the other
coordinates followed by approximation. Thus
\eqref{outsidepair} applies first on these upper
intervals and then against the bounded function
$e^{itS_i}$. Taylor expansion gives
\begin{align*}
 \phi'(t)&=i\sum_i\mathbb E(Z_i e^{itS_q})
          =-t\sum_i v_i\mathbb E e^{itS_i}+E_q(t),\\
 |E_q(t)|&\le\tfrac12 t^2\sum_i\mathbb E|Z_i|^3,\\
 \left|\sum_i v_i(\mathbb E e^{itS_i}-\phi(t))\right|
 &\le |t|\sum_i v_i^{3/2}
 \le |t|\sum_i\mathbb E|Z_i|^3 .
\end{align*}
Letting $N$ tend to infinity with the original list
fixed gives $\phi'=-t\sigma^2\phi$, $\phi(0)=1$.
Thus $\phi(t)=\exp(-\sigma^2t^2/2)$. Uniqueness of characteristic
functions~\cite[\S3.3]{durrett} gives the assertion.
\end{proof}
Applying the lemma to the digits after grading gives
\eqref{arraygaussian}. The replication limit
precedes any choice of a growing order of moments.

\proofstep{The joint law on separate digits}
We can now deduce independence in the common splitting
used above. Take one nonnegative bounded scalar weight function
on each of $m$ independent digits. Write $X_i$ for
its weight and $v_i$ for its second moment. By applying
Lemma~\ref{scalarsumlaw} at one digit per input, with
the weight functions multiplied by arbitrary positive $c_i$,
\[
 \mathbb E\exp\left(\sum_i c_i X_i\right)
                 =\exp\left(\tfrac12\sum_i c_i^2 v_i\right).
\]
Indeed positive rescaling only relabels the cuts in
the simultaneous splitting.

For every $A>0$,
\[
 \mathbb E\exp\left(A\sum_i|X_i|\right)
 \le\prod_i\left(\mathbb E\exp(mA|X_i|)\right)^{1/m}
 <\infty
\]
by the already proved marginal laws. Both sides of
the preceding transform identity are entire in each
coordinate. Continue one coordinate at a time and
take imaginary arguments. This proves the product
law, including all degenerate coordinates. In particular
if $S_i(t)$ denotes the step at $t$ of the $i$th
scalar flag, then
\begin{equation}\label{scalarproductlaw}
       r\left(\bigcap_{i=1}^m S_i(t_i)\right)
                      =\prod_i r(S_i(t_i)).
\end{equation}
For arbitrary thresholds approach from below through
continuity levels and use left continuity of the steps.

\proofstep{Several weight functions of one digit}
For each independent scalar $E_i$ take a finite list
of bounded nonnegative weight functions $\gamma_{ij}$. Write
$X_{ij}$ for the weights of $X_{\gamma_{ij}}(E_i)$.
These have a joint centered Gaussian law with
\begin{equation}\label{scalarjoint}
  \mathbb E X_{ij}X_{kl}=
       \mathbf1_{i=k}\int_1^p
                  \gamma_{ij}(u)\gamma_{kl}(u)\,\frac{\dd u}{u}.
\end{equation}
Indeed take the common coordinate basis.

For a fixed
coordinate the compatible systems split along each
other's basis pairs. On distinct coordinates all
four pairings vanish. Thus the commuting projection
argument above gives a simultaneous splitting of the
whole list. For $c_{ij}>0$ the sum of the weights
on coordinate $i$ is the weight of the single weight function
$\sum_j c_{ij}\gamma_{ij}$ when the summands are
multiplied by $c_{ij}$. Consequently
\[
 \mathbb E\exp\Big(\sum_{i,j} c_{ij}X_{ij}\Big)
   =\exp\left(\frac12\sum_i\int_1^p
               \Big(\sum_j c_{ij}\gamma_{ij}(u)\Big)^2
                          \frac{\dd u}{u}\right).
\]
Continue in the finitely many coefficients as above.

In particular disjoint spectral supports on one
coordinate give independent weights. For example the
two weight functions $1_{[1,b)}$ and $1_{[b,p)}$ with $1<b<p$
give variances $\log b$ and $\log(p/b)$ and their sum
has the law of the original observation. This conclusion
uses the scalar basis and does not presume joint
splitting of flags on arbitrary dependent variables.

There is a corresponding two-flag assertion before
removing carries. For arrays on two independent inputs,
let $(X,Y)$ have the pair law of their flags. For
$a,b>0$ the two-flag rule gives the law of $aX+bY$
as that of the sum of the two rescaled arrays. Apply
\eqref{arraygaussian} and the same transform argument.
Thus this pair law too is a product. This statement
requires neither a splitting of three general array
flags nor preservation of their intersections by
the grading.

\begin{lemma}[Vector and covector weights on spectral sets]\label{cellframes}
Partition the scalar interval into finitely many
measurable sets. On each set choose a basis of the
same finite block of scalar coordinates, independently
of the other choices. Use bounded nonnegative weight functions
supported on the respective sets, with any finite
number per basis vector.

In the common splitting of
Lemma~\ref{cellbasis} the weights of the vector flags
are jointly centered Gaussian. Their covariances are
given by \eqref{scalarjoint} within each set and vanish
between sets. A covector flag of the dual basis with
the same weight function gives the negative of the corresponding
weight.
\end{lemma}
\begin{proof}
Include the vector flag for every dual flag in question.
Opposition gives the last assertion, so retain just the
vector weights $X_b$. Denote the stated covariance
matrix by $C$.

We first check a conditional identity
for \emph{two} such weights. Take several copies of
the block on disjoint coordinates. Their splittings
are simultaneous by applying Lemma~\ref{cellbasis}
to the union of their bases on each cell. Fix a copy
$h$. For any bounded measurable function $f$ of all
the weights on the other copies we have
\begin{equation}\label{blocksecond}
 \mathbb E(X_{hb}f)=0,\qquad
 \mathbb E(X_{hb}X_{hd}f)=C_{bd}\mathbb E f .
\end{equation}
Indeed first take $f$ to indicate an upper orthant.

The intersection $S$ of the corresponding steps is
in the system off copy $h$, by recovery on the other
subsequences. The two vector directions in copy $h$
are either proportional or part of one basis. In
that basis apply Proposition~\ref{frameconditioning}
to the two positive weight functions and $S$. If the two
weight functions are on different cells, their product is
zero even in the proportional case. Changing to this
basis is legitimate since, for any $s,t$, the mass
\[
 r\big(S\cap X_{hb}^{\ge s}\cap X_{hd}^{\ge t}\big)
\]
uses only the positive steps, here denoted by the
corresponding upper events.

In either splitting this
rank computes the joint upper probability. No equality
of the two choices of dual projections is required.
Upper orthants determine the measures. Truncation
and the marginal second moments give \eqref{blocksecond}.

For real coefficients $c_b$ put $L=\sum_b c_b X_b$,
$v=c^{\mathsf T}Cc$. Apply \eqref{unitmatch} and the
weight function matching after \eqref{initialnorm} to a single
subsequence containing the entire block, with
$q=p^{4N}$. The rotation is trivial. In particular
all directions, including those in different bases,
are copied by the same two embeddings.
Use one common model for all positive directions in the block
as in the subsection on matching the individual flags.
For each finite set of thresholds the intersection of the
corresponding steps has the same rank in the two embeddings.
On the replicated side, Lemma~\ref{cellbasis} on the union of
the copy bases computes this intersection by the simultaneous
events for the sums $q^{-1/2}\sum_h X_{hb}$. Thus the \emph{vector}
$(X_b)_b$ has the law of $(q^{-1/2}\sum_h X_{hb})_b$.
Taking a real linear form now gives the stated scalar identity. Thus
\[
 L\ \overset{\rm law}=\sum_{h=1}^q Z_h,\qquad
 Z_h=q^{-1/2}\sum_b c_b X_{hb}.
\]
The coefficients here act on real random variables.
Negative coefficients do not require subtraction
of unsplit flags. By \eqref{blocksecond}, conditionally
on the other copies $Z_h$ has first moment zero
and second moment $v/q$. Each copy has the original
joint law, and $M=\mathbb E|L|^3<\infty$ by the
individual Gaussian laws.

Thus
$\sum_h\mathbb E|Z_h|^3=M/\sqrt q$. For
$\varphi(t)=\mathbb E\exp(itL)$ expand
$\exp(itZ_h)$ through its linear term in
$i\mathbb E(Z_h\exp(it\sum_l Z_l))$. As in
\eqref{condnormalerror},
\[
 |\varphi'(t)+tv\varphi(t)|
 \le \frac{t^2}{\sqrt q}\left(\tfrac12 M+v^{3/2}\right).
\]
Letting $N\to\infty$ gives $\varphi(t)=\exp(-vt^2/2)$,
which proves the joint assertion.
\end{proof}

\Needspace{4\baselineskip}\proofstep{Several arrays before removal of carries}
There is a stronger conclusion for lists on a fixed
collection of independent inputs. The issue is that
preservation of pairwise intersections alone gives
no formula for a triple intersection. We first prove
a consequence of \eqref{cutmetric}.

\begin{lemma}[Preservation of linear expressions on a flat cone]\label{flatcuts}
Let $\mathcal H$ be a cone of flags closed under
$\boxplus$ with
\[
 (x\boxplus y,z)_0=(x,z)_0+(y,z)_0
                         \qquad(x,y,z\in\mathcal H).
\]
The lattice generated by its steps is distributive.
If a weak map $D$ is isometric on $\mathcal H$, it
preserves every finite linear expression in these
steps, including the subobject obtained as its value.
\end{lemma}
\begin{proof}
Fix $B\in\mathcal H$ and let $z=1_{B(s)}$ be the flag
with weight one on the step $B(s)$ and zero on the
quotient. Grade at this single cut by $g$.

By expansion
of squared norms and \eqref{cutmetric},
\[
 d(x,y)=\inf_{r\ge0}d(x\boxplus rB,y\boxplus rB)
      \le d(gx,gy)\le d(x,y)\qquad(x,y\in\mathcal H).
\]
Thus $g$ preserves sums in $\mathcal H$ by the midpoint
inequality. It preserves pairing with $z$ on all flags,
and all images split along $gz$ and its grade opposite.
In particular $(x\boxplus y,z)_0=(x,z)_0+(y,z)_0$.
For $t,u\ge0$ this gives
\begin{equation}\label{adjoincut}
 \begin{aligned}
 (x\boxplus tz,y\boxplus uz)_0
   &=(x,y)_0+t(z,y)_0+u(x,z)_0+tu\|z\|^2 .
 \end{aligned}
\end{equation}
Indeed superadditivity gives the lower bound. Grading
gives the upper bound since it preserves the two sums
with $z$ and the right side is exact after grading by
\eqref{splittranslations}.

The enlarged set of $x\boxplus tz$ is a cone of the
same kind. In fact the sum of two such terms and
$(x\boxplus y)\boxplus(t+u)z$ have the same squared
norm by \eqref{adjoincut}. Their mutual pairing is at
least that squared norm by expanding from below against
the four terms. Hence they coincide, and additivity
follows from the formula. For $D$ as in the statement,
$D\mathcal H$ satisfies the same hypotheses. Moreover
\[
 Dz=1_{(DB)(s)},\qquad (Dx,Dz)_0=(x,z)_0
\]
by \eqref{weakgain} for $x,B$, including at an atom.
Thus $D$ preserves the sum with $tz$ and is isometric
on the enlarged cone by \eqref{adjoincut} on both sides.

Adjoin finitely many such cuts successively. If
$1_A,1_C$ have already been obtained, the cuts at
$1,2$ of $1_A\boxplus1_C$ give $1_{A+C},1_{A\cap C}$.
Here and below taking a cut means adjoining its indicator
flag. The map $D$ therefore preserves these joins and
meets. For any third obtained subobject $E$, additivity
against $1_E$ gives
\[
 r((A+C)\cap E)+r(A\cap C\cap E)
       =r(A\cap E)+r(C\cap E).
\]
By inclusion and equality of ranks this is distributivity.

For the last assertion take the finite distributive
lattice generated by the finitely many steps, zero and
the whole space. It is finite since each element is a
join of meets of generators. Index its nonzero
join-irreducible elements $P$ in a linear extension of
inclusion.

Put $P^-=\sum_{Q<P}Q$ over these indices.
Then $P$ meets the join of all earlier elements in
$P^-$. Indeed distribute the meet and use that each
proper subobject in this lattice is a join of
join-irreducibles below it, by finite induction.

Thus for scalar subspaces $L_P\le K^b$ with
$L_Q\supseteq L_P$ for $Q<P$, the argument of
\eqref{gridmatrixrank} gives
\begin{equation}\label{flatword}
 r\left(\sum_P L_P P\right)
       =\sum_P\big(r(P)-r(P^-)\big)\dim_K L_P .
\end{equation}
At each addition the intersection with the preceding
sum is exactly $L_P P^-$, by the same containment in
the preceding join and scalar change of basis. Meets
are computed on the $L_P$ by inclusion and rank
subtraction, images by matrix multiplication and
inverse images by the graph.

Thus to evaluate a word
at $P$ replace a step $U$ by $K$ if $P\le U$ and by
zero otherwise. The weak image of the original word
contains the sum of the $L_P\,DP$ by the scalar image
rule and monotonicity. Its rank is the rank of that sum
by \eqref{flatword}, proving equality.
\end{proof}

\begin{remark}
Consider the three coordinate planes $A,B,C$ in $K^3$.
Their indicator flags generate a cone as in the lemma.
Grade by $H=\{x_1+x_2+x_3=0\}$. Each plane becomes
the sum of its intersection line in $H$ and the full
quotient $K^3/H$. The three lines in $H$ are distinct,
so all three pairwise intersection dimensions stay one.
Yet the triple intersection grows from zero to one.
Indeed
\[
 (1_A\boxplus1_B,1_C)_0=2,\qquad
 (1_{DA}\boxplus1_{DB},1_{DC})_0=3
\]
in ordinary dimensions. Thus isometry fails on the
cone. The image rank of $(x,y,z)\mapsto(x+z,y+z)$
on $A\times B\times C$ drops from six to five,
since the kernel has dimension $\dim(A\cap B\cap C)$.
\end{remark}

\begin{proposition}[Joint rank law for digit arrays]\label{arraywordlaw}
Let $p\ge7$. Fix independent uniform residues $L_\alpha$
of lengths $n_\alpha$ and finitely many arrays
$a^{j,\alpha}$ of bounded nonnegative measurable functions,
nonincreasing in the digit index. Write
\[
 Z^j=\mathop{\boxplus}_\alpha Z(a^{j,\alpha};L_\alpha).
\]
Let $(G_j)$ be centered Gaussian with covariance
\[
 C_{jk}=\sum_{\alpha,i}\int_1^p
      a_i^{j,\alpha}(u)a_i^{k,\alpha}(u)\,\frac{\dd u}u .
\]
For any finite expression $W$ in the steps $Z^j(s_j)$
using sums, intersections, products and scalar matrix
images and inverse images, one has
\begin{equation}\label{arraywordexpected}
 r\big(W((Z^j(s_j))_j)\big)=
  \mathbb E\dim_K W\big((K\,1_{\{G_j\ge s_j\}})_j\big).
\end{equation}

Here $K=\overline{\mathbb F}_p$ and $K\,0$ denotes
the zero space. In particular the rank of the joint
intersection is the joint upper tail probability.
\end{proposition}
\begin{proof}
All such sums form an additive cone for the pairing,
by \eqref{zgram}, telescoping and the independent
product \eqref{conemetric}. The common ordinary digit
grading used in \eqref{arraygaussian} takes each sum
to its separate digit expression, using the opposite
from the digit coordinates.

The pairing there is the
same $C_{jk}$. Hence Lemma~\ref{flatcuts} transports
the entire word. In the digit expression the scalar
flags have a common splitting and law \eqref{scalarjoint}.
On finite grids the word is computed on each block by
the indicated zero or full scalar spaces. Refine the
grids and remove clipping. Quadratic convergence gives
convergence of threshold steps in rank at continuity
levels, and each finite word is continuous for this
distance.

For a threshold with mass, take levels
increasing to it from below on both sides. Bounded
convergence applies since the scalar dimensions are
bounded by the output arity. This proves
\eqref{arraywordexpected}, also for singular $C$.
\end{proof}

The same input may occur in any number of coordinates here.
All coordinates use a single coordinate system of independent residues.
Arbitrary changes of coordinate system from coordinate to coordinate are outside
this assertion.

\begin{theorem}[Linear expressions in the steps of finite means]\label{meanwords}
Use either of the following lists separately, with
the designated common term $x_0$ and number $h$:
\[
\begin{array}{c|ccc}
 &x_i\ (1\le i\le N)&x_0&h\\ \hline
 \text{Theorem~\ref{subflat}}&y_i&\Phi&\kappa\\
 \text{Theorem~\ref{capflat}}&w_i&Q(E)&H
\end{array}
\]
Let $b_\lambda$ be the mean for any probability vector
on $\{0,\ldots,N\}$. On the steps of all $t b_\lambda$,
$t\ge0$, both the ordinary grading of the list and
the initial block map $\iota$ preserve the values and ranks of
all finite linear expressions.

For a list of such flags
$t_j b_{\lambda^j}$ at thresholds $s_j$, formula
\eqref{arraywordexpected} holds with Gaussian variables
\begin{equation}\label{meannoise}
 G_j=t_j\left(\|x_0\|g_0+h\sum_{i=1}^N\lambda_i^j g_i\right),
 \qquad g_0,\ldots,g_N\ \text{independent standard normals}.
\end{equation}
In particular on the system generated by these steps one
may compute a kernel, then its projected image, before
or after either grading.
\end{theorem}
\begin{proof}
Denote the ordinary grading by $g$.

In its target write
$gx_0=D$, $gx_i=D\boxplus R_i$. These flags lie in
one flat with $D,R_1,\ldots,R_N$ mutually orthogonal,
$\|R_i\|=h$. For subtraction use \eqref{phigrade}
and the calculation after \eqref{clipupper}. For the
cap use \eqref{liftcap} and Proposition~\ref{capfinite}.
In either case adjoining the unused gradings by initial blocks
to the retained block preserves the digit description
of $x_0$ by the independent product.

By \eqref{submetric} or \eqref{capmetric} the map $g$
preserves the distances of all pairs on the augmented
list. Thus by Lemma~\ref{pairvariance} it takes
$b_\lambda$ to the Euclidean mean in the indicated
flat. It preserves distances of these means and hence,
by preservation of norms and homogeneity, of their
nonnegative multiples. Explicitly
\[
 (t b_\lambda,u b_\mu)_0
     =tu\left(\|x_0\|^2+h^2\sum_{i=1}^N\lambda_i\mu_i\right).
\]

The set of multiples is a cone under $\boxplus$.
Indeed the weighted mean for
$(t\lambda+u\mu)/(t+u)$ lies at the corresponding
fraction along the segment by the distance formula,
for $t+u>0$. Consequently the pairing is additive
on this cone. Also $\iota$ is isometric there, since
the entire list belongs to the same closed tight
cone in each application. Lemma~\ref{flatcuts} now
applies to both maps. This step uses all positive
combinations and includes the step at a mass point.

It remains to identify the law in the ordinary
grading. Work on the separate digits in its split
part. For the cap, partition by the comparisons of
the two weight functions on each digit.

Proposition~\ref{capfinite}
uses a single basis per cell, with the minimum on the
retained digits and the maximum on the chosen fresh
directions. For subtraction, on each digit with input
weight function $\alpha$ use the basis of the retained and
fresh coordinates on $\{\alpha\ge\theta\}$. There
only the retained weight function $(\alpha-\theta)_+$ occurs.

On $\{\alpha<\theta\}$ replace the retained coordinate
by its sum with all fresh coordinates. There the
remainder $s_i$ after \eqref{clipupper} is the
dual flag of the fresh coordinate with weight function
$\theta-\alpha$. Indeed the negative full coordinate
is taken in that coordinate system, and the positive term on
the same coordinate cancels the minimum.

Refine
all the digit partitions together and use the union
of the indicated bases on each cell. Lemma~\ref{cellframes}
gives independent Gaussian weights for $D,R_i$,
including the zero variances. The weighted means
therefore have joint law \eqref{meannoise}. Evaluate
the word on their common splitting as in the proof
of Proposition~\ref{arraywordlaw}.
\end{proof}

The same assertion of preservation holds on the
closed generated systems, by continuity of every
finite expression in rank distance. In particular
the coefficient spaces and the saturated Taylor images
of integral data there are preserved by
\eqref{polypres}, \eqref{finitepreimage} and
\eqref{finitejetlength}. This conclusion uses a fixed
list in one line of the table. It does not allow one
to combine different towers or different cap levels
in a single kernel without another comparison.

\subsection{Linear equations and the defect in two directions}
\sectionopening{In this subsection, we extend Proposition~\ref{arraywordlaw} to equations
in which only some of the variables come from the
arrays. The other subobjects can have arbitrary mutual
intersections. This will also give a translation
formula at a node without choosing opposites for
the array flags.}

\begin{proposition}[Linear equations with parameters on a separate block]\label{mixedarray}
Realize the independent residues of
Proposition~\ref{arraywordlaw} on a finite block $I$
of standard coordinates. Let $\mathcal R$ be the
closed system generated in every power by original
signed steps on boxes disjoint from $I$. Put
$U_j=Z^j(s_j)$ and let $S_i$ be any members of
$\mathcal R$, possibly in different powers. For a
finite linear expression $W$ of output arity $d$,
\begin{equation}\label{mixedrank}
 r(W((U_j)_j,(S_i)_i))=
  \mathbb E\,r(W((\mathbf1_{\{G_j\ge s_j\}}\top)_j,(S_i)_i)).
\end{equation}

Here $0\top=0$, $1\top=\top$ and the $S_i$ stay
fixed. Let $P$ run through the nonzero join-irreducibles
of the finite lattice generated by the $U_j$, zero and
the whole space, and write $W_P$ for the expression
on the right with truth values $1_{\{P\subseteq U_j\}}$.
Then the subobject itself is
\begin{equation}\label{mixedword}
         W((U_j)_j,(S_i)_i)=\sum_P(P^{\oplus d}\cap W_P).
\end{equation}
\end{proposition}
\begin{proof}
For any lattice member $C$ and $S\in\mathcal R$
of arity $k$ we first prove
\begin{equation}\label{arraycutrank}
              r(C^{\oplus k}\cap S)=r(C)r(S).
\end{equation}
Use $D=1_C-r(C)1_\top$.

By equivariance, steps of
the arrays and hence $C$ are fixed over $I$.
Take $n$ disjoint copies of $I$. For their corresponding
cuts $C_i$, the squared norm of the successive sum of
the $n$ copies of $D$ is $n r(C)(1-r(C))$. Indeed
apply Proposition~\ref{arraywordlaw} to the single
list on all copies, using zero arrays in unused columns.

The Gaussian vectors on different blocks are independent,
and the cuts of a sum of indicators are the lattice
expressions for at least a given number of successes,
by \eqref{gridflag}. Thus the sum before centering
has the binomial law.

Now \eqref{wordnonpos} holds for $D$ on finite expressions
off $I$. On each signed generating step $b_D$ is zero
by \eqref{oneprod} applied in the reverse order, with
the original step as the first flag and $C$ as the
local subobject. The supermodularity argument following
\eqref{wordnonpos} gives zero on $\mathcal R$.
This is \eqref{arraycutrank}, including arbitrary arity.
If an object is fixed under exchanges of $I$ with
arbitrarily remote copies, it belongs to $\mathcal R$
by moving each finite approximation off $I$.

Put $R_C(S)=C^{\oplus k}\cap S$. For fixed $C$ this
operation preserves intersections and products, and
also sums by inclusion and rank subtraction using
\eqref{arraycutrank}. It commutes with scalar matrix
images by subtracting the rank of the restricted kernel.
For fixed $S$ it preserves sums in $C$ by the very
same dimension formula. For $S_P\in\mathcal R$ with
$S_Q\supseteq S_P$ for $Q<P$ put
\[
       V(S_\bullet)=\sum_P R_P(S_P),\qquad
       \delta_P=r(P)-r(P^-).
\]

In a linear extension of inclusion let $A$ be the
join of the predecessors already used. The preceding
sum lies in $A^{\oplus d}$, and contains
$R_{P^-}(S_P)$ by the sum identity in $C$. Since
$A\cap P=P^-$ by distributivity, the rank increment
is $\delta_P r(S_P)$. Thus
\[
             r(V(S_\bullet))=\sum_P\delta_P r(S_P).
\]
Sums of such expressions are computed on the individual
$S_P$. Intersections are too, by inclusion and this
rank formula. Products and scalar images commute with
$V$ by the preceding identities, and inverse images
follow by intersecting with the graph and projecting.

For a constant input the expression is the input
itself by the sum identity in $C$. For a step $U_j$
it is the join of the $P$ below $U_j$. Every operation
is monotone in the inputs, so the required nesting
persists. This proves \eqref{mixedword} by induction.
Finally the masses $\delta_P$ give the probabilities
of these patterns, since the upper intersections agree
by \eqref{arraywordexpected} and the individual masses
follow by inclusion-exclusion. This proves
\eqref{mixedrank}.
\end{proof}

\proofstep{Parameters in the full residue space}
In the realization of Section~\ref{commonheight}, let
$\mathcal R$ instead consist of the objects of
$\mathcal D_p$ fixed over a given finite block $J$
disjoint from $I$. Equations \eqref{mixedrank} and
\eqref{mixedword} still hold for $p\ge7$. In particular
we may retain several reductions on $J$ together with
all their mutual intersections in the residue space.

Fix $S$ of arity $k$ in this system. On the original
flag cone put $b(x)=(x^{\oplus k},1_S)_0$, using the
inclusion in $\mathcal D_p$. The set $b\ge0$ is closed,
convex and stable under positive dilations and addition.
It contains every finite quadratic mean of its elements
since the mean belongs to their closed convex hull.
It is stable also under interpolation followed by
evaluation. For an integral list the direct product of $k$ identical lists
has constraint spaces $W_e^{\oplus k}$. The inverse image in
\eqref{finitepreimage} and each Taylor image commute with this
product. Its evaluation is therefore $P_s((x_v)_v)^{\oplus k}$.
This persists under the common Frobenius approximations.
Apply the constant test $\underline{1_S}$ in arity $k$ to obtain
the inequality
\[
     b(P_s((x_v)_v))\ge\sum_v b(x_v).
\]
For both signs of an original observation supported
off $J$ we have $b=0$ by integration and the extension
of \eqref{layerproduct} at depth one to arbitrary fixed
objects of $\mathcal D_p$, proved after \eqref{layerchain}.

We claim that the construction of each $Z^j$ stays
in $b\ge0$. Use boxes outside $J$ throughout. For a
single interval start with $G_0=0$. If the assertion
holds at length $j$, it holds for
\[
 G_j(L_{<j}),\quad [L_0]\boxplus G_j(L^+),\quad
 z_v=\ell R(L_v)\boxplus\ell P(L'_v),\quad u=P_6(z)
\]
in the construction of \eqref{tentpair}. Uniform
arguments in such a box may be made standard coordinates
by permuting the box alone.

In the subtraction leading
to \eqref{clipupper} use the actual inputs
\[
 y_i=u\boxplus\theta\big([E+F_i]\boxplus[E,F_i]^-\big).
\]
Both observations in parentheses are original signed
observations on the enlarged box. Choose all $F_i$
outside $J$. Thus $b(y_i)\ge0$, and the convergence of
the finite means preceding \eqref{phigrade} gives
$b(\Phi)\ge0$. In \eqref{phiproduct} and \eqref{liftcap}
write each projection as the limit \eqref{forgetmean},
again with the fresh copies outside $J$.

This proves
successively
\[
 b(q(E_1))\ge0,\qquad b(Q_\rho(E))\ge0,\qquad
 b(G_{j+1}(E))\ge0
\]
by \eqref{digitlimit}. Here we used no assertion about
projection of an arbitrary flag in $b\ge0$. Positive
interval sums, \eqref{zgram} and the differences
$a_{i-1}-a_i\ge0$ now prove the claim.

For $C$ in the finite lattice of cuts put
\[
       D(C)=r(C)r(S)-r(C^{\oplus k}\cap S).
\]
The binomial calculation above takes place entirely in
the original system. Its ranks are unchanged by inclusion.
All exchanges used in \eqref{wordnonpos} may fix $J$,
so $D(C)\ge0$. Apply this first to individual cuts of
$Z=Z^j$, allowing any additional threshold. Since $Z$
is centered,
\begin{equation}\label{ambientcutzero}
       0\le\int_{\mathbb R}D(Z(t))\,\dd t=-b(Z)\le0 .
\end{equation}
Indeed for the clipped flag the integral over $[-M,M]$
is $r(S)$ times its degree minus its pairing with
$1_S$ in $k$ copies.

Let $M\to\infty$, using quadratic
convergence and monotone convergence on the two sides.
Left continuity gives $D(Z(t))=0$ at every threshold.
Finally
\[
 D(C\cap C')+D(C+C')\le D(C)+D(C')
\]
by modularity and inclusion. Thus $D$ vanishes on the
entire lattice. This proves \eqref{arraycutrank} for
the enlarged system. The argument with $R_C$ now gives
both assertions since fixed objects are closed under
all the indicated operations.

\begin{corollary}[Interpolation with independent arrays]\label{arraybackground}
At distinct nodes $v$ let $x_v$ be array flags in
one coordinate system as above and let $z_v$ have steps in
$\mathcal R$. For every evaluation point $s$,
including the nodes, one has
\begin{align*}
 P_s((x_v\boxplus z_v)_v)
     &=\left(\mathop{\boxplus}_v x_v\right)\boxplus P_s((z_v)_v),\\
 \|\mathcal B((x_v\boxplus z_v)_v)\|^2
     &=\left\|\mathop{\boxplus}_v x_v\right\|^2
                      +\|\mathcal B((z_v)_v)\|^2 .
\end{align*}
\end{corollary}
\begin{proof}
First clip and round the flags on a common grid of
mesh $p^{-j}$ and work with their integral numerators.

Take all the resulting array cuts at once. Each
output step on either side of the first identity is
a finite expression by \eqref{gridflag},
\eqref{polypres} and Lemma~\ref{nodeformula} at
the prescribed nodes. In \eqref{mixedword} a rounded
array flag at $P$ becomes a scalar weight.

For these
weights the two expressions coincide by
\eqref{shiftthrough} on one block. Thus the actual
output steps agree. The scalar shifts on the different
nodes are added in the same order on both sides.
Return to normalized weights and remove the
approximations by contraction and Proposition~\ref{intervar}.

The two summands on the right have product pair law
by \eqref{arraycutrank}, since the evaluated background
has steps in the closed model. The first summand is
centered, proving the norm formula. This proof uses
only the one coordinate system and would not justify replacing
the varying directions of \eqref{bginterp} by a
single array basis.
\end{proof}

\begin{proposition}[Jets with independent arrays]\label{independentjets}
Keep the hypotheses of Corollary~\ref{arraybackground}.
Put
\[
 X=\mathop{\boxplus}_v x_v,\quad
 Y=\mathcal B((z_v)_v),\quad
 Y^+=\mathcal B((x_v\boxplus z_v)_v).
\]
Let $w$ be a further array flag in the same coordinate system
as the $x_v$, and $b$ any flag with steps in
$\mathcal R$. Then at every point $s$, including
a prescribed point,
\begin{equation}\label{independentjetformula}
 I_s(Y^+;w\boxplus b)=I_s(Y;b)+(X,w)_0,
 \qquad D_{Y^+}=D_Y .
\end{equation}

Here all the arrays on the first block are centered.
The tests and inputs on the other block can be dependent.
\end{proposition}
\begin{proof}
On a common mesh first clip and round the individual
flags, before taking any sums. Work with integral
numerators, using the corresponding roots of the points.
Denote the rounded flags by the same letters for now.
For the cuts of all $x_v,w$ use the patterns $P$ of
Proposition~\ref{mixedarray}, with masses $\delta_P$.
On such a pattern the weights of $x_v,w$ are single
integers $\alpha_{vP},\beta_P$. Put
$\alpha_P=\sum_v\alpha_{vP}$. Write $\mathbb E_P$
for the average with masses $\delta_P$.

Fix a jet length $m$. We claim that the flags in the
long jet formula of Lemma~\ref{jetlimit} reduce on $P$ to
\[
 \begin{array}{c|c}
 \text{flag}&\text{flag on }P\\ \hline
 J_m(Y^+) & J_m(Y)+\alpha_P\\
 L_m(w\boxplus b)& L_m(b)+\beta_P\\
 L_m(0)&L_m(0)
 \end{array}
\]
where $+$ on the right means translation of every weight.
For the first line form $W_e$ by \eqref{polypres}. For
each nontrivial step take its maximal coefficient space
in length $e+m-1$ by \eqref{finitepreimage}, and then
its Taylor image at $s$.

This is the full jet by
\eqref{finitejetlength}. All are finite linear expressions,
so \eqref{mixedword} permits the substitution of the
pattern before these operations. On the pattern the
inputs are $z_v+\alpha_{vP}$. By the one-block
calculation of \eqref{shiftthrough} the interpolation
steps are translated by $\alpha_P$, including their
saturated jets. In particular this calculation does
not use the image of $W_e$ under ordinary evaluation
at a prescribed point. The second line follows on
each coefficient separately from the shift by its
order.

By \eqref{mixedrank} the two pairings are averages
of the corresponding pairings on the patterns.
For a flag $c$ write $\deg c$ for its integrated
weight, in the original rank units. Since the
coefficient power has rank $m$,
\[
 \deg J_m(Y)=m\deg Y_s,\qquad
 \deg L_m(b)-\deg L_m(0)=m\deg b .
\]
In rank $m$, translation of the two flags $A,B$ by scalars
$\alpha,\beta$ gives
\[
 (A+\alpha,B+\beta)_0=(A,B)_0+
   \alpha\deg B+\beta\deg A+m\alpha\beta .
\]
Subtract the translated reference with $\beta=0$ and
$B=L_m(0)$. The only term involving $\deg L_m(0)$ cancels.
Use $\deg J_m(Y)=m\deg Y_s$, since the full saturated jet
of each step has rank $m$ times its evaluation rank.

Thus after subtraction and division by $m$ the
extra terms are exactly
\[
 (\mathbb E_P\alpha_P)\deg b+
 (\mathbb E_P\beta_P)\deg Y_s+
                  \mathbb E_P(\alpha_P\beta_P).
\]
They are independent of $m$. The proof of
Lemma~\ref{jetlimit} applies at $s$ since division
after initial zeros uses only saturation. Let
$m\to\infty$. The three coefficients are the mean
of $X$, the mean of $w$ and the pairing $(X,w)_0$
by the common basis law.

At level $q=p^j$ the normalized jet is
$q^{-1}I_{s^{1/q}}(\xi;qz)$, with
$\xi=q^{-1}\mathcal B((z_{v,j})_v)$ for the integral numerators.
Homogeneity in $\xi$ supplies the second factor $q^{-1}$.

Return to the mesh $1/q$ by dividing the entire
identity by $q^2$, one factor for the family and
one for the test as in Section~\ref{realinterp}. Pass to
the original flags by \eqref{fourjet} and
Proposition~\ref{intervar}. The two first moments of
the rounded array sums tend to zero.

This proves the
jet identity. Finally apply it at every original node
with $w=x_v$ and $b=z_v$. The sum of the changes
of the jets is $\sum_v(X,x_v)_0=|X|^2$. The squared
interpolation norm increases by the same amount by
Corollary~\ref{arraybackground}. Subtract the two
variational equalities of Lemma~\ref{crossfamily}
to obtain the defect identity.
\end{proof}

\Needspace{4\baselineskip}\proofstep{Two directions determine the defect}

There is a direct way to compute the defect before
introducing any further independent residues. In this
calculation both tests can be at prescribed nodes.

\begin{theorem}[Evaluation and defect in two directions]\label{twodirections}
Use the data of Section~\ref{varydigit} with $p\ge7$ and
$3\le K\le p+1$. Assume the one-digit rules proved
above and the ordinary grading bound \eqref{upperdigits}.
For $0\le i<n$ set
\[
 f_i=(n-i)u,\qquad g_i=(n-i-1)u,\qquad R_s=Z_s(f,g),
 \qquad s\in\mathbb P^1(\mathbb F_p).
\]
Write $B=\langle A,g\rangle+\langle C,f\rangle$
and $D_0=\langle G,u\rangle$, with $u$ repeated
on every layer.

Then
\[
 \begin{aligned}
 D_{\mathcal Y}&=D_0,\\
 I_s(\mathcal Y;R_s)&=(\mathcal Y_s,R_s)_0=B+D_0,\\
 I_s(\mathcal Y;R_s)-D_{\mathcal Y}
              &=(\mathcal Y_v,R_s)_0=B\qquad(v\ne s)
 \end{aligned}
\]
at rational directions. Also every prescribed jet on
its input attains the evaluation pairing.
\end{theorem}
\begin{proof}
Since $f_i-g_i=u$ and $g_i=f_{i+1}$, the test
interlaces. At $s$ take the same first lift for the
evaluation and the test in \eqref{zgram}. At $v\ne s$
apply \eqref{arraycross}. Their difference is
$\langle A-C,f-g\rangle=D_0$ by the calculation
in Section~\ref{varydigit}.

The common
independent term contributes zero. At the prescribed
nodes use the interpolation equality and \eqref{twoev} to obtain
\[
 \begin{aligned}
 D_{\mathcal Y}
 &\le\sum_{v\in\mathcal N}(\mathcal Y_v,z_v)_0-\|\mathcal Y\|^2\\
 &=\langle A,Ka-A\rangle+\langle C,Kc-C\rangle
   =\langle G,h\rangle=D_0 .
 \end{aligned}
\]
Here $h_i=u$ wherever $G_i>0$.

Fix two different directions $s,t$. We prove
\[
         I_s(\mathcal Y;R_s)+I_t(\mathcal Y;R_t)
                   -D_{\mathcal Y}\ \ge\ 2B+D_0 .
\]
First take the simple ratios of \eqref{commonarray}.
For $J=\mathcal J_{m,U}$ let $b_s$ be its defining
test in direction $s$, whether or not $s$ was used
to define $J$. By Lemma~\ref{fullblockline} and
\eqref{singlevar},
\[
 I_s(J;b_s)=(J_s,b_s)_0=(2m+1-\epsilon)\kappa_U,
 \qquad D_J=(1-2\epsilon)\kappa_U .
\]
Extend the node coefficients by zero to the full projective line.
For every comparison family the objective is unchanged, since
the jets against zero vanish. Applying the variational inequality
in both directions to the two interpolants shows that each squared
norm is bounded by their mutual pairing. Their distance is zero.
Thus Lemma~\ref{fullblockline} applies with $T=K$ also when
$s\notin\mathcal N$. Scale the \emph{family} by $K^{-1}$,
leaving the test $b_s$ unchanged.
The interpolation equality then gives the defect.

In the basis at $s$ subtract the two lists of $b_s$
from $f,g$, obtaining a test $H_s$ with
$R_s=b_s\boxplus H_s$. On $U$ this subtracts $u$
from the first $m+1$ and $m$ entries respectively.
At each boundary of a shortened list the gap was
exactly $u$ if a next entry exists. The last retained
entries are nonnegative, including for $m=0$ and
$m=n-1$. The residual lists are decreasing and
ordered, and have equal entries at $m$ on $U$.
Consequently
\[
            (b_v,H_s)_0=(J_s,H_s)_0
                        \qquad(v\in\mathcal N)
\]
by \eqref{arraycross} for $v\ne s$. At $s$ use the
basis of $H_s$ for both $b_s$ and $J_s$, which interlace,
and apply \eqref{zgram}. Use \eqref{constantjet},
\eqref{shiftjet} and \eqref{twoev} to obtain
\[
 (J_s,R_s)_0\ge I_s(J;R_s)
    \ge I_s(J;b_s)+[J,\underline{H_s}]
    \ge (J_s,b_s)_0+(J_s,H_s)_0=(J_s,R_s)_0 .
\]

The same holds at $t$. Apply Lemma~\ref{familyadd}
to the objective with these two tests on the
family sum \eqref{commonarray}. Its evaluations add
in their respective bases. The common and independent constant families have defect
zero. The sum of the individual weighted defects is
\[
 \sum_{m,U}\gamma_{m,U}D_{\mathcal J_{m,U}}
 =\sum_{m,U}\gamma_{m,U}(1-2\epsilon)\kappa_U
 =\langle G,u\rangle=D_0 .
\]
Hence superadditivity gives
\[
 I_s(\mathcal Y;R_s)+I_t(\mathcal Y;R_t)-D_{\mathcal Y}
 \ge 2(B+D_0)-D_0 .
\]
No additivity of the defect is assumed.

For general ratios take the approximations of
Section~\ref{varydigit}. Both jets converge by \eqref{fourjet}
and the defect of the limit is at most the lower
limit of the defects by Section~\ref{realinterp}. Thus the
same objective bound holds. On the other hand each
jet is at most $B+D_{\mathcal Y}$ by \eqref{twoev}
at the other direction. Hence
\[
  2B+D_0\le I_s(\mathcal Y;R_s)+I_t(\mathcal Y;R_t)
             -D_{\mathcal Y}\le2B+D_{\mathcal Y}\le2B+D_0 .
\]
All inequalities are equalities. This gives the two
jets, and equality in the initial bound on the defect
gives contact at every prescribed input.
\end{proof}

\section{Independent extensions in the jet test}\label{jetrules}
\sectionopening{In this section, we prove the rules of Input~\ref{indjets} under
the same model hypotheses. Keep the notation of
Lemma~\ref{blocktest}. In particular $s$ is outside
the $K$ nodes, $J=K^{-1}\mathcal B$ for the family
of the $b_v=b_v(w_U)$, and $\widehat J=J\boxplus C$
with $C=\underline{h[W]}$.}

\subsection{Constant terms and pairings with a second family}
\sectionopening{In this subsection, we prove \eqref{jetconstantshift} for a constant summand. In Lemma~\ref{secondfamilycontact} we use the jet identity underlying \eqref{offcontact}~(\S\ref{twogrades}) to test a second family.}

Choose the independent coordinates $W$ in a separate
box, with the corresponding full opposite, and put
$C^-=\underline{h[W]^-}$. The array $b_v$ has zero invariant projection and is
fixed over the active box. Thus $(b_v,h[W])_0=0$
by \eqref{zerolocal}. By the disjoint box assertion
following \eqref{boxparallel} it splits along the
specified full pair on $W$. Consequently
$(b_v,h[W]^-)_{0}=-(b_v,h[W])_0=0$.
Apply \eqref{constantjet} in both signs. Since
$[J,C]+[J,C^-]\le0$, both pairings vanish and $J$
splits along this pair.
For every test $z$ splitting along
the full pair on $W$,
\begin{equation}\label{jetconstantshift}
 D_{\widehat J}=D_J,\qquad
 I_s(\widehat J;z)=I_s(J;z)+(h[W],z)_0 .
\end{equation}
Indeed apply Lemma~\ref{familyadd} with no tests
to $J,C$ and then to $\widehat J,C^-$, using
$\widehat J\boxplus C^-=J$ and zero defect of
constant families.

For the jet apply the lemma
with one test in the same two directions. The
resulting bounds coincide whenever $z$ splits
along $h[W],h[W]^-$, which holds for the tests
on the independent active pair used here. Accordingly
the second identity of \eqref{jetconstantshift}
is asserted for such $z$. In particular
$I_s(\widehat J;z(b))=I_s(J;z(b))$.

Every $b_v$ splits along the same pair on $W$.
Applying Lemma~\ref{gradedshift} with this common shift
at all $K$ nodes gives the family identity
\[
 \mathcal B((b_v\boxplus h[W])_v)
   =\mathcal B((b_v)_v)\boxplus K C
   =K\widehat J .
\]
For $z=b_v$ the comparison
$Z(a;\cdot)\preceq h[\,\cdot\,]$ on each component
follows from \eqref{arrayshear} since $a_i\le h$
and $Z(1;L)=[L]$ by \eqref{zgram}. The full term
absorbs arbitrary shifts of the two coordinates by
functions of $W$ by \eqref{fullabsorb}. In fact fix
one basis $(L,L')$ above $s$ and write
\[
 \binom{L_v}{L'_v}=M_v\binom{L}{L'},\qquad
 M_v\in {\rm GL}_2(A_n),\qquad
 \binom{\beta_v}{\delta_v}=M_v\binom01 .
\]
The single change $L'\mapsto L'+W_j$ acts at every
node by
\[
 (L_v,L'_v,W)\longmapsto
 (L_v+\beta_v W_j,L'_v+\delta_v W_j,W).
\]
Conditional on $W$, each partial translation preserves
the product uniform law. Absorb the first shift against
$h[W]$, keeping the second coordinate separate by
\eqref{indregroup}, then do the same for the second
shift. Every extended input is thus fixed by the same
permutation. Equivariance fixes $\widehat J$.

\additionalresult
\begin{lemma}[Contact with a second family]\label{secondfamilycontact}
Let $s$ be outside the $K$ nodes and $J=K^{-1}\mathcal B$
as above. For any family $\eta$ in the completion,
\begin{equation}\label{contactsecond}
             I_s(\eta;\theta J_s)\ge\theta[\eta,J]
                                \qquad(0\le\theta\le1).
\end{equation}
\end{lemma}
\begin{proof}
At an integral level write $B$ for the unscaled
interpolation and $J_d(B)$ for its jet of length $d$.
For $0<\theta\le1$ take $\nu=K/\theta$ in
\eqref{sharpjetadd}. For a second finite flag $H$
of finite-defect families, superadditivity gives
\[
 \frac{(J_d(H),L_d(\theta B_s/K))_0-
              (J_d(H),L_d(0))_0}{d}
 \ge \frac{\theta}{K d}(J_d(H),J_d(B))_0 .
\]
By Lemma~\ref{jetlimit} with the real-test extension
and the two-family limit of Section~\ref{variation},
the two sides tend respectively to
$I_s(H;\theta B_s/K)$ and $(\theta/K)[H,B]$.
At level $Q=p^j$ take $B$ to be the interpolant of
the integral approximations to the scaled inputs.
Divide by $Q^2$, once for $H$ and once for the test,
as in \eqref{powerjet}. The normalized families are
$H/Q$ and $B/(KQ)$. The point $s$ stays outside
the prescribed nodes under pullback. Take common
levels with $H/Q\to\eta$ and $B/(KQ)\to J$.

More precisely, write \(I^{(j)}\) for the normalized
functional at level \(j\), and \(B_*=B_{s^{1/Q}}\).
Then
\[
 I_s^{(j)}(H/Q;\theta B_*/(KQ))
   =Q^{-2}I_{s^{1/Q}}(H;\theta B_*/K),\qquad
 [H/Q,B/(KQ)]=(KQ^2)^{-1}[H,B].
\]
First take the long-jet limit at this fixed level.
Only then let \(j\) tend to infinity.
The inequality
\[
 |I_s(F;z)-I_s(F';z')|
 \le \|z\|\,d_*(F,F')+\|F'\|\operatorname{dist}(z,z')
\]
follows from \eqref{fourjet} by using zero arguments.
This proves \eqref{contactsecond}. Both sides vanish
for $\theta=0$.
\end{proof}\endgroup

\Needspace{4\baselineskip}\proofstep{Increasing one component of a test}
One cannot in general subtract two decreasing arrays
and retain a decreasing array. The following shear
argument avoids using such a difference. If $\eta$
is fixed over a finite observation $T$ and $A$ is
a fresh independent uniform, then for $w$ fixed
over $T$ and $u(A)$ equivariant of zero projection,
\begin{equation}\label{jetdiscard}
 I_s(\eta;w\boxplus u(A))\le I_s(\eta;w).
\end{equation}
Indeed take disjoint copies of $A$. Their test
values are equal by equivariance. Their finite means
converge to $w$ by \eqref{forgetmean} since the
projection of $u(A)$ over $T$ is zero and translation
by $w$ on the independent copies can be dealt with
as follows.

With $w$ of zero projection this is
the independent product formula directly. More
generally each test pairs with every $v$ fixed
over $T$ exactly as $w$ does by \eqref{indregroup},
so its projection there is $w$. Concavity on
segments keeps the value on the closed convex
hull of the copies at least the common value,
proving \eqref{jetdiscard}.

Take $T=(L,L',W)$ and suppose $x\preceq R$,
$R\preceq R$ with $x,R,x\boxplus R$ equivariant
of zero projection. Let $z'$ be of zero projection
fixed over $L'$. For a fresh $A$ distributed as
$L$, put $B=L-A$. Both $A,B$ are independent of
$T$ separately. Then
\[
 \begin{aligned}
 ((x(L)\boxplus z')\boxplus R(B))\boxplus R(A)
   &=(z'\boxplus(x(A)\boxplus R(B)))\boxplus R(A)\\
   &=(x(A)\boxplus R(A))\boxplus(z'\boxplus R(L)).
 \end{aligned}
\]
For the first line use $x(A+B)\boxplus R(B)=
x(A)\boxplus R(B)$.

For the second, leave $z'$ separate by independence
of $L'$ from $(A,L)$. Both $(A,B)$ and $(A,L)$ are
uniform pairs. Thus \eqref{indregroup} and $R\preceq R$
give
\[
 \begin{aligned}
 (x(A)\boxplus R(B))\boxplus R(A)
   &=x(A)\boxplus(R(B)\boxplus R(A))\\
   &=x(A)\boxplus(R(L)\boxplus R(A))\\
   &=(x(A)\boxplus R(A))\boxplus R(L).
 \end{aligned}
\]
Here the first regrouping uses independence of $B$
from $A$, and the last uses independence of $L$ from $A$.
Both $[\widehat J,\underline{R(A)}]$ and
$[\widehat J,\underline{R(B)}]$ are zero by
\eqref{evalpair} and the constant test on the
extended inputs. Use \eqref{shiftjet} twice on
the left and \eqref{jetdiscard} on the right.
This proves
\[
      I_s(\widehat J;x(L)\boxplus z')
                   \le I_s(\widehat J;R(L)\boxplus z').
\]

Take $x(L)=\theta x_1$, $z'=\theta x_2$ and
$R(L)=z(b)$. The required comparisons are
\eqref{arrayshear} since $\theta t\le b$ on $U$.
The sum on one coordinate is again a decreasing
array. This proves the second inequality of part three.

Finally for a uniform observation with independent
complement in a common full box the mass bound in
part two is \eqref{shearpositive} and the following
subbox calculation, with mass evaluated by
\eqref{zgram}. For sums on independent variables
use their joint uniform observation.

The product
is equivariant of zero projection, satisfies
self-shear componentwise and has total mass the
sum of the masses. For an arbitrary finite observation
use \eqref{scalaranyobs} on this product. Only
uniform subboxes are used in Lemma~\ref{blocktest}.
Together with \eqref{fourjet} and concavity this
supplies the independent extension estimates used
there.

\begin{lemma}[Removal of an independent array]\label{arraydiscard}
Let $A$ be a uniform residue of length $n$ independent
of a finite observation $T$. Let $\eta$ be a family
and $w$ a flag, both fixed over $T$. For any bounded
decreasing nonnegative array $a$ one has
\begin{equation}\label{fresharray}
       I_s(\eta;w\boxplus Z(a;A))=I_s(\eta;w).
\end{equation}
This equality uses only the given copy of $A$.
\end{lemma}
\begin{proof}
Write $a_n=0$, $f_j=a_{j-1}-a_j$ and fix
$h\ge\sup a_0$.

For $1\le j\le n$ use
\[
     U_j=Z_j(f_j;A),\qquad
     U_j^-=Z_j(h-f_j;A)\boxplus h[A_{<j}]^- .
\]
Choose product coordinates for $T,A$, using a box
for $T$ on which it is an observation. Such coordinates
exist by matching the independent marginals on an
enlarged box. The complementary digits of $A$ belong
to the complement of the indicated initial segment. The two
positive terms add to $h[A_{<j}]$ and split along
its full pair by \eqref{boxparallel}, so $U_j^-$
is opposite to $U_j$ by translation on that splitting.
The full pair here uses only $j$ digits. Subtraction
inside a longer array could leave increasing entries.

For a flag $v$ fixed over $T$, the two positive
terms pair to zero with $v$ by \eqref{zerolocal}.
The negative full term also pairs to zero, since
$v$ splits along this full pair. Superadditivity and
opposition give $(v,U_j^-)_0=0$. Apply this at all
evaluations of $\eta$, which are fixed over $T$ by
equivariance. The generic pairing limit in the proof
of \eqref{familycrosslower} gives
\[
         [\eta,\underline{U_j}]=[\eta,\underline{U_j^-}]=0 .
\]

For $i<j$, $U_i$ is fixed over the $j$-digit box.
By \eqref{zgram} and \eqref{boxparallel},
\[
 (U_i,U_j^-)_0\ge i\int_1^p
          \big(f_i(h-f_j)-hf_i\big)\frac{\dd u}u
                 =-(U_i,U_j)_0 .
\]
Again opposition forces equality. Thus when adding
$U_j$ in increasing order of $j$, the previous sum
including $w$ splits along $U_j,U_j^-$. Apply
\eqref{shiftjet} with $U_j$ and then with $U_j^-$.
The two lower bounds have zero increment, and
translation back restores the previous sum. Hence
the first bound is an equality. The resulting sum
is $w\boxplus Z(a;A)$ by \eqref{indregroup} and
the addition rule following \eqref{zgram}.
\end{proof}

In particular when $x$ and $R$ above are decreasing
arrays on the same uniform variable, with componentwise
$x\le R$, the comparison of their jets uses just one
fresh residue $A$. Indeed \eqref{arrayshear} gives
the two shears and \eqref{fresharray} removes
$x(A)\boxplus R(A)$ in the last expression. The
same proof works for any family fixed over $T$,
since the constant pairings against $R(A),R(B)$
vanish separately by the evaluation argument in the
lemma. Here $A,B$ need only be independent of $T$
one at a time.

\subsection{The first jet and removal of carries}
\sectionopening{In this subsection, we sharpen Lemma~\ref{blocktest} by separating the first jet from the contributions of carries.}

Here we improve the estimate of Lemma~\ref{blocktest}.
Take $p\ge7$, $3\le K\le p+1$ and any $s\in\mathbb P^1(\mathbb F_p)$.
Keep $\epsilon=1/K$, $m<n$
and abbreviate $w=w_U$, $\kappa=\int w^2\,\dd u/u$.
On the residues of length $m+1$ write
\[
       X(B)=Z_{m+1}(w;B),\qquad P(B)=Z_m(w;B).
\]
Use $X=X(L)$ when the argument is omitted. Thus
$b_s=X\boxplus P(L')$ and $KJ$ interpolates the
prescribed $K$ data $b_v$. All formulas include $P=0$
when $m=0$.

\begin{lemma}[An initial segment in the jet test]\label{prefixjetone}
Let $f=(f_i)_{0\le i<m}$ be a bounded decreasing
nonnegative array, extended by zero at $m$. Put
\[
 Y(D)=Z(f;D),\qquad c=\sum_{i<m}\int_1^p f_i w\,\frac{\dd u}u .
\]
For any flag $x$ fixed over $L$ and $r\ge0$,
\begin{equation}\label{prefixjetformula}
       I_s(J;x\boxplus rY(L'))=I_s(J;x)+rc .
\end{equation}
One additional uniform residue of length $m+1$ suffices.
\end{lemma}
\begin{proof}
Each datum $b_v$ has pairing $c$ with $Y(L')$.
Indeed its first $m$ layers agree in both directions.
Use the basis with first linear form $L'$ and apply
\eqref{arraycross}, choosing the lift of the first
direction of $b_v$ if it coincides with that linear form.
Thus $[J,\underline{Y(L')}]\ge c$ by \eqref{constantjet}.
The lower bound follows from \eqref{shiftjet}.

Take $W$ uniform independent of $L,L'$ and put
\[
 C_0=X(W),\qquad C=\underline{C_0},\qquad H=J\boxplus C.
\]
For $h\ge\sup w$ take the opposite
\[
 C_0^-=Z_{m+1}(h-w;W)\boxplus h[W]^- .
\]
As in Lemma~\ref{arraydiscard}, every flag fixed over
$(L,L')$ pairs to zero with both signs, and the same
holds for $J$ against the constant families. Also
\[
 (C_0,Y(W))_0=c,\qquad
 (C_0^-,Y(W))_0
    \ge \sum_{i<m}\int_1^p\big((h-w)f_i-hf_i\big)\frac{\dd u}u=-c .
\]
The reverse inequality follows by opposition.

Put $z_a=x\boxplus aY(L')$. For $a,b\ge0$ we claim
\begin{equation}\label{freshprefix}
 I_s(H;z_a\boxplus bY(W))=I_s(J;z_a)+bc .
\end{equation}
To see the splitting of the test, put $R=z_a\boxplus bY(W)$.
By independence and the two pairings just computed,
\[
 (R,C_0)_0\ge bc,\qquad (R,C_0^-)_0\ge-bc .
\]
Their sum is at most $(R,C_0\boxplus C_0^-)_0=0$.
Thus both are equalities. The same argument for $J$
uses \eqref{constantjet} on both signs, so
$H\boxplus\underline{C_0^-}=J$.
Applying Lemma~\ref{familyadd} to these two translations,
first with no tests and then with the single test $R$, gives
\[
 D_H=D_J,\qquad I_s(H;R)=I_s(J;R)+bc .
\]
Finally \eqref{fresharray} for $bf$ gives $I_s(J;R)=I_s(J;z_a)$.

\proofstep{Identifying the family from the prescribed nodes}
We show directly that $KH$ interpolates the data
$d_v=b_v\boxplus C_0$. The norm identity for the
original list is
\[
 K^2\|J\|^2=\big(2mK^2+(K-1)^2+1\big)\kappa
\]
by Lemma~\ref{fullblockline} with the indicator of the
list. Its full-line norm hypothesis follows from
the full-line case in the proof of \eqref{singlevar}. Write $\mathcal B$ for the
interpolant of the $d_v$.

Fix a prescribed node $i$.
For each other node $v$ the two bounds in \eqref{twoev}
give
\begin{align*}
 I_i(\mathcal B;d_i)-D_{\mathcal B}
       +(K-1)I_v(\mathcal B;d_v)
 &\le(\mathcal B_v,d_i)_0+(K-1)(\mathcal B_v,d_v)_0\\
 &\le(\mathcal B_v,d_i\boxplus(K-1)d_v)_0 .
\end{align*}
By independence of $W$ the last test has squared norm
\[
 |b_i\boxplus(K-1)b_v|^2+K^2|C_0|^2
 =K^2\big(\|J\|^2+|C_0|^2\big)=K^2\|H\|^2 .
\]
The first term uses the two distinct directions as
in Lemma~\ref{fullblockline}. Average over $v\ne i$.
The left side becomes $\|\mathcal B\|^2$ and the right
side is at most $K\|\mathcal B\|\|H\|$.

In the other direction \eqref{shiftjet} and $[J,C]=0$
give $I_v(J;d_v)\ge I_v(J;b_v)$. Thus
Lemma~\ref{crossfamily} gives
\[
 [J,\mathcal B]\ge K\|J\|^2,\qquad
 [C,\mathcal B]\ge\sum_v(C_0,d_v)_0=K|C_0|^2.
\]
The first inequality uses the original interpolation
identity for $KJ$. Consequently
$[KH,\mathcal B]\ge K^2\|H\|^2$, and polarization
gives $\mathcal B=KH$, including when $\|H\|=0$.
For the use of \eqref{fresharray} above, with
$\eta=J$, the two constant pairings in its proof
also follow directly from \eqref{constantjet} applied
to the two opposite flags. Each pairs to zero with
every $b_v$, so both lower bounds are zero and
opposition forces equality.

\proofstep{Removing the initial segment}
Work modulo $p^{m+1}$. Write
$(L_v,L'_v)^{\mathsf T}=M_v(L,L')^{\mathsf T}$ and
$(\beta_v,\delta_v)^{\mathsf T}=M_v(0,1)^{\mathsf T}$.
The permutation fixing $L,W$ and sending $L'$ to $L'+W$
acts on the triple by
\[
 (L_v,L'_v,W)\longmapsto
 (L_v+\beta_vW,L'_v+\delta_vW,W).
\]
Both changes, separately and together, preserve the product
law of the triple. First put $P(L'_v+\delta_vW)$ aside by
\eqref{indregroup} and use \eqref{arrayshear} on
$X(L_v+\beta_vW)\boxplus X(W)$. Then put $X(L_v)$ aside
and apply the same identity to $P(L'_v+\delta_vW)\boxplus X(W)$.
Indeed the initial segment defining $P$ is bounded entrywise
by the array defining $X$. Thus this single permutation
fixes every $d_v$ and hence fixes $H$ by equivariance.
If the variables are given with more digits, perform the
permutation on the low digits and keep the remaining
coordinates fixed.
Hence the jets of $H$ on $z_r$ and on
$x\boxplus rY(L'+W)$ coincide. Their \emph{tests}
have midpoint
\[
          z_{r/2}\boxplus (r/2)Y(W).
\]
In fact $L',L'+W$ are independent and
$Y(L')\boxplus Y(L'+W)=Y(L')\boxplus Y(W)$ by
\eqref{arrayshear} and unit invariance. The entire
two-generator cone has zero projection by
\eqref{indregroup} and is orthogonal to the ray of
$x$. Hence \eqref{conemetric} allows the common $x$
to be added before or after the midpoint.

Concavity and \eqref{freshprefix} now give
\[
 I_s(J;z_r)=I_s(H;z_r)
   \le I_s(H;z_{r/2}\boxplus (r/2)Y(W))
   =I_s(J;z_{r/2})+rc/2 .
\]
Put $f(r)=I_s(J;z_r)$. Iteration on the same box
and \eqref{fourjet} give for every integer $j\ge0$
\[
 0\le f(r)-f(0)-rc
 \le f(2^{-j}r)-f(0)-2^{-j}rc
 \le 2^{-j}r\big(\|J\|\,|Y(L')|-c\big).
\]
Here $d(z_a,x)=a|Y(L')|$ by independence.
Letting $j\to\infty$ proves \eqref{prefixjetformula}.
When $m=0$, $Y=0$ and $c=0$ throughout.
\end{proof}

\begin{theorem}[Jet formula on one block]\label{exactblock}
For every $\lambda\ge0$ one has
\begin{align}
  [J,\underline X]&=(m+\epsilon)\kappa,\qquad
              D_J=(1-2\epsilon)\kappa,                \label{blockdefect}\\
 I_s(J;\lambda X)&=
 \big((m+\epsilon)\lambda
           +(1-2\epsilon)\min(\lambda,1)\big)\kappa .
                                                    \label{blockexactjet}
\end{align}
Moreover $I_v(J;b_v)=(2m+1-\epsilon)\kappa$ at
each prescribed node as well as at $s$.
\end{theorem}
\begin{proof}
Take $a=1_{\mathcal N}$ in Lemma~\ref{fullblockline}.
Its norm hypothesis was proved for measurable $U$ in
the proof of \eqref{singlevar}.

Since $\mathcal A(a)=KJ$,
homogeneity in the family gives at every rational point
\[
 I_s(J;b_s)=K^{-1}((2m+1)K-1)\kappa
           =(2m+1-\epsilon)\kappa=(J_s,b_s)_0 .
\]
This works also for the three-point list and for the full
line, with the same test at a prescribed or an additional point.

\proofstep{A direct calculation for every multiple}
To prove \eqref{blockexactjet}, in the calculation following
Lemma~\ref{fullblockline} take $T=K$ and the given
indicator list. Use homogeneity in the family only.
For every $\lambda\ge0$ it gives
\[
 I_s(J;\lambda b_s)
    =\big((2m+\epsilon)\lambda+
             (1-2\epsilon)\min(\lambda,1)\big)\kappa .
\]
In Lemma~\ref{prefixjetone} take $x=\lambda X$,
$f_i=w$ on $i<m$ and $r=\lambda$. Then
\[
 I_s(J;\lambda X)=I_s(J;\lambda b_s)-\lambda m\kappa .
\]
Subtracting gives
\[
 I_s(J;\lambda X)=\big((m+\epsilon)\lambda+
             (1-2\epsilon)\min(\lambda,1)\big)\kappa .
\]
This uses one extra residue. In particular the part with
$\lambda>1$ does not rescale the input of an
interpolation. The following arguments also give
the constant pairing and an alternative derivation
from contact at one.

\proofstep{Removing the second initial segment}
Take $x=X$, $f_i=w$ for $i<m$, $r=1$ in
\eqref{prefixjetformula}. Subtraction of $m\kappa$
from the value at $b_s$ gives \eqref{firstcontact}
directly. We include another proof which gives a
finite error estimate when averaging several copies.
Choose independent fresh copies $W_1,\ldots,W_M$ of
a uniform residue of length $m+1$. Put
\[
 C_0=\mathop{\boxplus}_{j=1}^M X(W_j),\qquad
 C=\underline{C_0},\qquad \widehat J=J\boxplus C .
\]

For any $h\ge\sup w$, an opposite to $C_0$ is
\[
 C_0^-=
   \left(\mathop{\boxplus}_{j=1}^M Z_{m+1}(h-w;W_j)\right)
                                  \boxplus h[W]^- .
\]
Indeed the two positive arrays add to $h[W]$ by
\eqref{zgram} and split along the full pair.
The active flags pair to zero with $C_0,C_0^-$
by independence and splitting along that same pair.
Thus the proof of \eqref{jetconstantshift} applies
with this $C$.

In particular
\[
 I_s(\widehat J;b_s)=I_s(J;b_s),\qquad
 I_s(\widehat J;X)=I_s(J;X),\qquad
              d_*(\widehat J,C)=\|J\|.
\]
The last identity uses $[J,C]=0$. For the interpolation assertion repeat the argument of
\eqref{freshprefix} and the norm comparison immediately following it.
Indeed the active block is independent of the whole tuple $W$, and
for $i\ne v$ we have
\[
 |(b_i\boxplus C_0)\boxplus(K-1)(b_v\boxplus C_0)|^2
 =K^2(\|J\|^2+|C_0|^2).
\]
Thus the interpolant $\mathcal B$ of these data satisfies
$\|\mathcal B\|\le K\|\widehat J\|$.
The two constant pairings and \eqref{shiftjet} give
$[K\widehat J,\mathcal B]\ge K^2\|\widehat J\|^2$,
whence $\mathcal B=K\widehat J$.
These inputs are fixed by $L'\mapsto L'+W_j$.
In the basis at $v$ both components change by
multiples of $W_j$. Apply \eqref{arrayshear} with
$\lambda=0$ to one component at a time, since both
arrays are bounded coordinatewise by the array of
$X(W_j)$. The other coordinates remain independent
in each basis.

Write
\[
 T_j=L'+W_j,\qquad Y_j=P(T_j),\qquad \bar Y=M^{-1}\boxplus_jY_j.
\]
The $T_j$ are
independent uniforms, jointly independent of $L$.
Consequently $|\bar Y|^2=m\kappa/M$. There is also
an exact pairing
\[
                    (C_0,\bar Y)_0=\frac{M-1}{M}m\kappa .
\]
Indeed replace each of the lists $W,T$ by its first
coordinate and its differences from that coordinate.
The two sums are unchanged by \eqref{arrayshear}.
The $M-1$ differences agree, while the two first
coordinates $W_1,T_1$ and all the differences are
jointly independent. Use $(X(B),P(B))_0=m\kappa$.

By invariance, concavity and \eqref{fourjet},
\begin{align*}
 (2m+1-\epsilon)\kappa
 &=M^{-1}\sum_j I_s(\widehat J;X\boxplus Y_j)
       \le I_s(\widehat J;X\boxplus\bar Y)\\
 &\le I_s(J;X)+\tfrac{M-1}{M}m\kappa
                         +\|J\|\sqrt{m\kappa/M}.
\end{align*}
Here the constant-family increment is
$(C_0,\bar Y)_0$ by independence of $L$ from
$(W,T)$. Let $M\to\infty$ and apply \eqref{twoev}.
This gives
\begin{equation}\label{firstcontact}
          I_s(J;X)=(J_s,X)_0=(m+1-\epsilon)\kappa .
\end{equation}

\proofstep{The pairing with a constant family}
In the coordinate system $L,L'$ let $Q$ have the same two
initial segments as $J_s$, but with its last pair interchanged.
Thus the last pair is $(\epsilon w,(1-\epsilon)w)$.
Put
\[
 \alpha=\frac{1-2\epsilon}{2-2\epsilon},\qquad
 B=(1-\alpha)Q\boxplus\alpha X .
\]
Both last entries of $B$ are $w/2$. At all earlier
digits its entries are $w,(1-\alpha)w$. In particular
$B$ is a common equal array on the two directions
plus $\alpha P(L)$.

The common array decreases since
$1-\alpha\ge1/2$. For every prescribed $v$,
\[
       (b_v,B)_0=\big(m(2-\alpha)+1/2\big)\kappa=(Q,B)_0 .
\]
For $v\ne s$ use \eqref{arraycross} in the basis
$L_v,L$. For $v=s$ use $L,L'$ and the chosen lift $L$
for $b_s$. The two contributions agree because the first
$m$ entries of $b_v$ agree on both coordinates and
the last entries of $B$ coincide.
By \eqref{constantjet}
and $\|J\|=|Q|$ we obtain
\[
 d_*(J,\underline B)\le d(Q,B),\qquad
 d_*(J,\underline X)\le d(Q,B)+d(B,X)=d(Q,X).
\]
Thus
\[
 [J,\underline X]\ge(Q,X)_0=(m+\epsilon)\kappa.
\]
Evaluation at any prescribed $v\ne s$ gives the
opposite inequality by \eqref{evalpair}.

\proofstep{All multiples and the defect}
Use \eqref{twoev} at $s$ and at a prescribed $v$
to get
\[
 I_s(J;\lambda X)\le
 \min\{\lambda(m+1-\epsilon)\kappa,\,
                    \lambda(m+\epsilon)\kappa+D_J\}.
\]
The defect inequality here holds in the real completion.
Apply \eqref{twoev} at a common level, dividing
the jet and defect by the level denominator for a
fixed family. Pass along an approximating sequence
realizing the infimum for the extended defect.

On the other hand,
\[
 D_J=\sum_v I_v(J;b_v)-K\|J\|^2
 \le K(2m+1-\epsilon)\kappa-K\|J\|^2=(1-2\epsilon)\kappa .
\]
At $\lambda=1$, \eqref{firstcontact} forces equality
in this bound and hence in every summand. For
$0\le\lambda\le1$ use concavity from zero to
\eqref{firstcontact}. For $\lambda\ge1$ use
\eqref{shiftjet} with the additional test
$(\lambda-1)X$ and the pairing just computed.
These give the two matching lower bounds.
\end{proof}

\begin{theorem}[Simultaneous tests by ordered arrays]\label{orderedcertificate}
Use the array identities of Input~\ref{unitdigit}, the
independent products above and the ordinary grading estimate
\eqref{upperdigits}. Fix $K$ directions and $\epsilon=1/K$.
For bounded nonnegative $B_i\ge D_i\ge B_{i+1}$ put
\[
 H=B-D,\qquad B^\circ=B-\epsilon H,\qquad
 D^\circ=D+\epsilon H .
\]
There is a family $J$ with $J_s=Z_s(B^\circ,D^\circ)$
at every point of $\mathbb P^1(\mathbb F_p)$ and with the observation
bounds of Lemma~\ref{spareprefix} with total mass
$\int_*(B+D)$.

For any list of distinct rational
directions choose one test $r_v$ at each. Give it
the value $T_v$ below.
\begin{enumerate}
\item For $r_v=Z_v(f,g)$ on any chosen lift with
bounded decreasing nonnegative $f\ge g$, take
\[
 T_v=\langle D^\circ,f\rangle+\langle B^\circ,g\rangle
            +(1-2\epsilon)\langle H,\min(f-g,u)\rangle .
\]
\item For $r_v=t[Z]$, $t\ge0$, with $Z$ equivalent
to $(L_v,Z')$ for an independent complement $Z'$,
take
\[
 T_v=t\int_*D^\circ+(1-2\epsilon)\int_* H\min(t,u).
\]
\end{enumerate}
Then
\begin{equation}\label{oneobjective}
 \mathcal L_r(J)\ge\sum_v T_v-(1-2\epsilon)\int_*uH .
\end{equation}

The directions used to form $J$ may occur in the list.
No conditions relate the complements at different points.
\end{theorem}
\begin{proof}
We give a direct proof using the first-direction
calculation of Theorem~\ref{exactblock}. For that
calculation use Lemma~\ref{prefixjetone}. For increase
of a test use the two shears with Lemma~\ref{arraydiscard}.
Neither step requires a limit in the number of fresh
variables.

First take all ratios to $u$ simple on a common
partition. Put $\varphi_i=D_i-\sum_{j>i}H_j$.
Then
\[
 \varphi_i-\varphi_{i+1}=D_i-B_{i+1}\ge0,\qquad \varphi_{n-1}=D_{n-1}.
\]
Set
\[
 J=\underline{Z_0(\varphi,\varphi)}
       \boxplus\mathop{\boxplus}_{m,U}(H_m/u)|_U\,\mathcal J_{m,U}.
\]
By Input~\ref{unitdigit} the evaluations have the
stated weight functions. The constant test as in
Lemma~\ref{spareprefix} gives the observation bounds,
since $2\int_*\varphi+\sum_m(2m+1)\int H_m\,\dd u/u
=\int_*(B+D)$.

On a cell $U$ write $f_i=F_i u$, $g_i=G_i u$.
For the block $\mathcal J_{m,U}$ first discard all
test entries outside $U$ and past digit $m$. This
can only decrease the jet by the increase rule just
proved, applied in each coordinate. In the retained
test split off $(F_m-G_m)X$ in direction $v$, using
that lift for $X$. The remainder consists of an equal
pair $G_m w$ through digit $m$ and the two earlier
initial segment arrays $(F_i-F_m)w,(G_i-G_m)w$ for $i<m$.

Each earlier array decreases, but their difference
need have no fixed sign. Test them separately, placing
the coordinate being tested first and zero second.
Against a defining datum in a different direction use
\eqref{arraycross}. In the same direction choose the
lift of the interlacing datum to agree with the test
and use \eqref{zgram}.

Both coordinates of the datum
have weight $w$ before $m$, so the two contributions
sum to $\kappa_U\sum_{i<m}(F_i-F_m+G_i-G_m)$.
The equal pair contributes $(2m+1)G_m\kappa_U$.
These tests add in the original fixed basis. Thus by
\eqref{blockexactjet}, \eqref{shiftjet} and
\eqref{constantjet}, the jet is at least
\[
 \kappa_U\left(
  \sum_{i<m}(F_i+G_i)+\epsilon F_m+(1-\epsilon)G_m
       +(1-2\epsilon)\min(F_m-G_m,1)\right).
\]
We treat observations after taking the limit.

Sum the objectives by Lemma~\ref{familyadd}. Each
block contributes its defect $(1-2\epsilon)\kappa_U$
just once by \eqref{blockdefect}, irrespective of
the number of tests. The common pair contributes
$\langle\varphi,f+g\rangle$ at an ordered test.
The coefficient of $f_i$ is therefore
$\varphi_i+\sum_{m>i}H_m+\epsilon H_i=D_i^\circ$,
and that of $g_i$ is $B_i^\circ$. This proves
\eqref{oneobjective} for simple ratios.

For precision on refinements, if $U$ is partitioned
into cells $V$, $\mathcal J_{m,U}$ is the sum of the
$\mathcal J_{m,V}$. Apply the proof of \eqref{commonarray}
to the data $b_v$ on the refined partition. Its only
nonzero coefficient array is $K w_U$ on digit $m$,
and its common part is zero. This argument uses
Lemma~\ref{lowerunit} and \eqref{upperdigits}.

Place the two simple families \(U,V\) on a common
refinement. Write their summands, including their
coefficients, as \(U_i,V_j\). At any rational \(s\),
\[
 [U,V]\ge\sum_{i,j}[U_i,V_j]
   =\sum_{i,j}((U_i)_s,(V_j)_s)_0
   =(U_s,V_s)_0\ge[U,V].
\]
For distinct blocks use the calculation following
\eqref{familycrosslower}, and for a repeated block
use preservation of its norm. The penultimate equality
uses the single coordinate system at \(s\).
Consequently \(d_*(U,V)=d(U_s,V_s)\). In particular
two expressions with the same evaluated arrays agree,
regardless of the order of summation or subdivision.
Approximate all
ratios by jointly attained vectors on partitions with
mesh tending to zero in the range.

This preserves the
order constraints. For the observation use an ordered
test approximating $t[L_v]$ first and add the complement
after taking the limit, by the constant observation
bound. The families converge by the distance identity,
the jets by \eqref{fourjet}, and the defect is lower
semicontinuous. This gives the stated lower bound
simultaneously for every finite list, with $J$ depending
only on the original directions and $B,D$.
\end{proof}

\begin{corollary}[Additional observations in several directions]\label{jointordered}
In the setting of Section~\ref{varydigit}, add tests
$t_s[Z_s]$ at any number of distinct additional
directions in $\mathbb P^1(\mathbb F_p)$, where $t_s\ge0$.
For a set $S_s$ of background indices require $Z_s$
to have $L_s$ and each $e_\alpha$, $\alpha\in S_s$,
as factors, each with its own independent complement. Write $\mathcal Y^+$
for the enlarged interpolation. Then
\begin{align}
 \frac{\|\mathcal Y^+\|^2-\|\mathcal Y\|^2
                -d_*(\mathcal Y^+,\mathcal Y)^2}{2}
 \ \ge\ \sum_s\left(
 t_s\int_* C+\int_* G\min(t_s,u)
                  +K t_s\sum_{\alpha\in S_s} M_\alpha\right).
 \label{severalobservations}
\end{align}
\end{corollary}
\begin{proof}
Take $H=\gamma$ from \eqref{commonarray} and
$D_i=\varphi_i+\sum_{j>i}H_j$, $B=D+H$.

Thus
\[
 D_i-B_{i+1}=\varphi_i-\varphi_{i+1}\ge0,\qquad (B^\circ,D^\circ)=(A,C).
\]
Use \eqref{oneobjective}
on the whole list with the common independent term
$y$ initially omitted. At the original tests
$f=a$, $g=c$, the difference is at most $u$. Hence
their total after including the defect bound is
\[
 K\langle A,a\rangle+K\langle C,c\rangle-\int_*uG
                     =\langle A,A\rangle+\langle C,C\rangle .
\]
Restore $y$ at each original node by \eqref{shiftjet}
using independence. Each defining
block and the common pair are orthogonal to $y$ at the
input, so the constant test gives $[J,\underline y]\ge0$.
Add $\underline{Ky}$ to the family by Lemma~\ref{familyadd}.

It contributes $K^2|y|^2$ at the original nodes and at least
$K t_s\sum_{\alpha\in S_s}M_\alpha$ at $s$ by
\eqref{shearpositive} and the factor property on each
specified coordinate. By \eqref{commonarray} the resulting
family is $\mathcal Y$. The original terms therefore
supply exactly the required $\|\mathcal Y\|^2$ in
the lower bound. Apply Lemma~\ref{crossfamily} to the
enlarged list and polarize.
\end{proof}

Thus one can use \eqref{oneobjective} for both
arithmetic comparisons. For the additional point take
a singleton in \eqref{severalobservations}. For
\eqref{exacttestone}--\eqref{exacttestthree} all
three tests are ordered. Take $(B,D)=(A,C)$ in
the first and $(P,Q)$ in the other two, in the
notation there. Substitution gives the three displayed
right sides as lower bounds.

These directions suffice
in \eqref{sharpcompensate} and \eqref{pairedrate},
since the upper bound at the uncorrected datum uses
only the evaluation at a different direction and
\eqref{oppositeerror}. In particular these two
applications need neither the reverse jet bound
for general ordered tests nor the formula for tests
whose two linear forms change order.

\Needspace{4\baselineskip}\proofstep{The additional observation without a loss}
Write $z_v=Z_v(a,c)\boxplus y$ and
$\mathcal Y=\mathcal B((z_v)_v)$ as in Section~\ref{varydigit}.
Keep $A_i=Ka_i-h_i$, $C_i=Kc_i+h_i$, $G_i=A_i-C_i$,
where $h_i=u1_{a_i>c_i}$. To distinguish the observed
index set from the array $A$, denote it here by $S$.

\begin{lemma}[Lower bound on a single spectral set]\label{digitblockobservation}
Let $0\le m<n$, $3\le K\le p+1$, $\epsilon=1/K$, and
let $U\subset(1,p)$ be measurable with
$h/(1+\delta)\le u\le h$ on $U$, where $h>0$ and $\delta\ge0$.
Use the hypotheses of Theorem~\ref{exactblock}. Suppose
$Z$ is equivalent to $(L_s,Z')$ with $Z'$ independent of
the uniform residue $L_s$, and use the nonnegative observation
pairings of Section~\ref{jetrules}. For $J=\mathcal J_{m,U}$
and $t\ge0$ one has
\begin{equation}\label{digitblockgain}
 I_s(J;t[Z])\ge
 \frac1{1+\delta}\int_U
 \big((m+\epsilon)t+(1-2\epsilon)\min(t,u)\big)\dd u .
\end{equation}

The point $s$ may belong to $\mathcal N$.
\end{lemma}
\begin{proof}
Write $L=L_s$, $L_0=L_{<m+1}$, and let $L_1$ consist
of its remaining digits. Uniformity makes $L_0,L_1$
independent, and $Z'$ is independent of their pair.
Take $X$ of Theorem~\ref{exactblock} on $L_0$ with
$w_U=u1_U$ and put $\lambda=t/h$.
On the first $m+1$ digits the array with each entry
$t-\lambda w_U$ is nonnegative and constant in the layer
index. Denote its flag by $R$.

In the common coordinate system
\[
 \lambda X\boxplus R=t[L_0],\qquad
 t[Z]=\big((\lambda X\boxplus R)\boxplus t[L_1]\big)
              \boxplus t[Z'] .
\]
When $m+1=n$ the middle observation is constant and
its flag is zero. The order of addition first restores
the full shorter residue, so no array increasing in the
layer index is introduced.

For each $v\in\mathcal N$ the array pairings give
$(b_v,R)_0\ge0$. The observation bound gives
$(b_v,[L_1])_0,(b_v,[Z'])_0\ge0$ as well.
By \eqref{constantjet} each of the three corresponding
constant families pairs nonnegatively with $J$.
Thus three applications of \eqref{shiftjet} give
$I_s(J;t[Z])\ge I_s(J;\lambda X)$.
Since $\kappa_U=\int_U u\,\dd u$, \eqref{blockexactjet}
gives
\begin{align*}
 I_s(J;\lambda X)
 &=\big((m+\epsilon)\lambda
             +(1-2\epsilon)\min(\lambda,1)\big)\kappa_U\\
 &=\int_U\frac{u}{h}
       \big((m+\epsilon)t+(1-2\epsilon)\min(t,h)\big)\dd u .
\end{align*}
Use $u/h\ge1/(1+\delta)$, $\min(t,h)\ge\min(t,u)$ and
$1-2\epsilon\ge0$. This proves \eqref{digitblockgain}.
Only the test has changed. No new interpolation node was
introduced.
\end{proof}

\begin{corollary}[Jet lower bound and exact defect]\label{losslessjet}
Let $s\in\mathbb P^1(\mathbb F_p)$, possibly one of the prescribed
points, and write $L=L_s$. Suppose that $Z$ and $(L,Z')$ determine
each other with $Z'$ independent of $L$. For every $\alpha\in S$
suppose also that $Z$ and $(e_\alpha,Z'_\alpha)$ determine each
other with $Z'_\alpha$ independent of $e_\alpha$.
For every $t\ge0$,
\begin{equation}\label{exactextralower}
 I_s(\mathcal Y;t[Z])\ge
 t\int_* C+\int_*G\min(t,u)+Kt\sum_{\alpha\in S}M_\alpha .
\end{equation}
Furthermore
\begin{equation}\label{arraydefect}
 D_{\mathcal Y}=\int_*uG,\qquad
 I_v(\mathcal Y;z_v)=(\mathcal Y_v,z_v)_0
                            \quad(v\in\mathcal N).
\end{equation}

For $Z=L$ and $S=\varnothing$ there is equality in
\eqref{exactextralower} when $t\le u$ almost everywhere
on $\{G>0\}$ or when $t\ge u$ almost everywhere there.
\end{corollary}
\begin{proof}
Take simple ratios as in \eqref{commonarray}. Refine
the partition until on each cell $U$ one has
$h/(1+\delta)\le u\le h$, with $h$ depending on $U$.
Apply Lemma~\ref{digitblockobservation} on each cell.
The coefficient $m+\epsilon$ in \eqref{digitblockgain}
includes the second entry of the varying layer.

In the family sum of \eqref{commonarray} evaluation
at $s$ preserves the pairing of each partial sum with
the next term, by the argument after \eqref{familycrosslower}.
Apply \eqref{jetsumcontact} successively. This works
at a prescribed node too, since no repeated point
is inserted in the interpolation problem.
The sum of the families equals $\mathcal Y$ by
Section~\ref{varydigit}. Thus we may add the displayed
lower bounds with coefficients
$\gamma_{m,U}$, together with $t\int_*\varphi$ for
the common pair and $Kt\sum_{\alpha\in S}M_\alpha$
for the independent terms. Each observed factor
has an independent complement as in \eqref{fullblocktest}.

Now
\[
 \int_*\varphi+\sum_m(m+\epsilon)
          \int_1^p\gamma_m(u)\,\frac{\dd u}u=\int_*C,
 \qquad (1-2\epsilon)\gamma=G .
\]
Let $\delta\downarrow0$. The norms of the original
inputs, the extra test and the sum of the families
are independent of the refinement. For general
arrays approximate the ratios by attained values,
keeping each zero stratum as in Section~\ref{varydigit}.
Use Proposition~\ref{intervar} and \eqref{fourjet}
on the left and bounded convergence on the right.
This proves \eqref{exactextralower}.

To compute the defect use the interpolation equality
and the first estimate in \eqref{twoev},
\begin{align*}
 D_{\mathcal Y}
 &\le\sum_v(\mathcal Y_v,z_v)_0-\|\mathcal Y\|^2\\
 &=\int_*\big(A(Ka-A)+C(Kc-C)\big)=\int_*uG .
\end{align*}
The common independent terms cancel. In the last
identity $Ka-A=h_i$ and $Kc-C=-h_i$ on layer $i$.
Specialize the lower bound just proved to $Z=L_s$ and
$S=\varnothing$, taking the complementary observation constant.
The family $\mathcal Y$ is unchanged. The two bounds of \eqref{twoev}, at $s$
and at any $v\in\mathcal N$ distinct from $s$, give
\[
 I_s(\mathcal Y;t[L])
       \le\min\left(t\int_* A,\ t\int_* C+D_{\mathcal Y}\right).
\]
Take $t=p$ in \eqref{exactextralower}. This forces
the reverse bound on the defect and equality in
each prescribed jet. The same minimum gives the
two assertions about equality.
\end{proof}

\proofstep{A direct proof for an extra point}
For $s\notin\mathcal N$ there is also a proof of
\eqref{exactextralower} using the original objective
at the prescribed nodes. It requires neither the
transport of jet flags through a weak map nor a
comparison of defects under this map.

Use first the refined simple data above. In the sum
\eqref{commonarray} write the families with their
coefficients included as $U_j$, including the
constant terms. By Lemma~\ref{lowerunit} and the
norm calculation in Section~\ref{varydigit},
\[
 \|\mathcal Y\|^2\le\sum_j\mathcal L_z(U_j)
   \le\mathcal L_z(\mathcal Y)=\|\mathcal Y\|^2 .
\]
Now add the test $t[Z]$ at $s$ to form $z^+$.
Use Lemma~\ref{familyadd} on this list first.

The preceding equality permits subtraction in the form
\[
 \begin{aligned}
 I_s(\mathcal Y;t[Z])
   &=\mathcal L_{z^+}(\mathcal Y)-\mathcal L_z(\mathcal Y)\\
   &\ge\sum_j\big(\mathcal L_{z^+}(U_j)-\mathcal L_z(U_j)\big)
     =\sum_j I_s(U_j;t[Z]).
 \end{aligned}
\]
Use the preceding cell estimate with $\lambda=t/h$,
obtained from \eqref{prefixjetformula} and the
full-line calculation, and restore the constants.
The two limits are the refinement at fixed simple
data and then approximation of the input ratios.

Thus the estimate for an additional point follows
without \eqref{jetsumcontact}. The equality of the
two original objective values is needed here, since
two superadditivity inequalities alone would not
permit subtraction.

For $s$ outside the original list, writing $B(t)$ for the right side of
\eqref{exactextralower}, we have
\begin{equation}\label{augmentedstrong}
 \frac{\|\mathcal Y^+\|^2-\|\mathcal Y\|^2}2
 \ge B(t)+\frac12d_*(\mathcal Y^+,\mathcal Y)^2
 \ge B(t)+\frac{B(t)^2}{2\|\mathcal Y\|^2}
\end{equation}
when $\|\mathcal Y\|>0$. Indeed
$[\mathcal Y,\mathcal Y^+]\ge\|\mathcal Y\|^2+B(t)$
by Lemma~\ref{crossfamily}, and Cauchy's inequality
gives $\|\mathcal Y^+\|-\|\mathcal Y\|\ge B(t)/\|\mathcal Y\|$.
For $\|\mathcal Y\|=0$ the first inequality still
holds and $B(t)=0$.

\par{The equality in \eqref{upperdigits} gives more than
equality of the norms. We use the following consequence
of Theorem~\ref{realjetbudget} below. All lengths in
the jet flags have the normalization in
\eqref{familytransport}.}

\begin{lemma}[Transport of jets from equality at one test]\label{witnessjet}
In the notation of Theorem~\ref{realjetbudget} put
$L=D_Y-D_{FY}$ and take a point $s$ off the prescribed
nodes, a different point $v$, and any test $b$. Then
\begin{equation}\label{witnessloss}
 0\le L\le D_Y+(Y'_v,\Psi b)_0-I_s(Y;b)
               +\tfrac12\Delta+\tfrac12|b|^2
                 -\tfrac12\big(|b|-d_*(FY,Y')\big)^2 .
\end{equation}
In particular at equal norms, if
$I_s(Y;b)=D_Y+(Y'_v,\Psi b)_0$, the weak map
transports every jet flag and evaluation of $Y$ to
the corresponding one of $Y'$.
\end{lemma}
\begin{proof}
Let $d=d_*(FY,Y')$.

By \eqref{familytransportcost},
\eqref{familytransporttest} and \eqref{normjetremainder},
\[
 T_s(Y)\le L-\sum_i b_i\le(\Delta-d^2)/2 ,
\]
where $b_i$ are the differences of the prescribed
jet values. Indeed $s$ has no term among the $b_i$.
Consequently
\[
 \begin{aligned}
 I_s(Y;b)&\le I_s(FY;\Psi b)+T_s(Y)\\
 &\le D_{FY}+((FY)_v,\Psi b)_0+(\Delta-d^2)/2\\
 &\le D_{FY}+(Y'_v,\Psi b)_0+d|b|+(\Delta-d^2)/2 .
 \end{aligned}
\]
Use \eqref{twoev}, contraction of evaluation and the
metric pairing inequality. This proves \eqref{witnessloss}.
At equal norms $d=0$ and the stated equality forces
$L=0$. Now use \eqref{normjetequality}.

At equal norms there is also a test with no
restriction on $s$. Omitting the bound on $T_s(Y)$
from this calculation gives
\begin{equation}\label{twowitness}
   L-T_s(Y)\le D_Y+(Y'_v,\Psi b)_0-I_s(Y;b).
\end{equation}
If the right side vanishes at two different $s$
(possibly with different $v,b$), then
$2L\le T_{s_1}(Y)+T_{s_2}(Y)\le L$, again forcing
$L=0$.
\end{proof}

\begin{corollary}[Preservation of jets under digit grading]\label{digitjets}
For the ordinary digit grading $\Psi$ of \eqref{upperdigits},
let $\mathcal Y'=\mathcal B((\Psi z_v)_v)$ in the graded
space. Under the hypotheses of Corollary~\ref{losslessjet},
at every projective point $x$ over the coefficient field
and every $t\in\Z[1/p]$, $t>0$,
\begin{align}
 F\mathcal Y&=\mathcal Y',\qquad
 D_{\mathcal Y'}=D_{\mathcal Y}=\int_*uG,\notag\\
 \Psi J_{x,t}\mathcal Y&=J_{x,t}\mathcal Y',\qquad
 \Psi(\mathcal Y_x)=\mathcal Y'_x .\label{carryalljets}
\end{align}
\end{corollary}
\begin{proof}
The graded data are the separate digit expressions
by \eqref{weightedcarry}, with the independent term
unchanged.

The calculation of \eqref{upperdigits}
and equality there give $\Delta=0$. Take any
$s\in\mathbb P^1(\mathbb F_p)$ and $v$ among the
nodes distinct from $s$.
Use $b=p[L_s]$ on the whole first residue at $s$.
The last assertion of Corollary~\ref{losslessjet}
and $u\le p$ give
\[
           I_s(\mathcal Y;b)=p\int_* C+D_{\mathcal Y}.
\]
On digit $i$ the target evaluation at $v$ has
weights $(A_i,C_i)$ in the basis of directions $v,s$
by \eqref{rootscores}. Indeed the first weight is on
$v$ and any complementary direction may be used for
the second.

By \eqref{weightedcarry} the target test
has weights $(0,p)$ there. The independent term
pairs to zero. Thus $(\mathcal Y'_v,\Psi b)_0=p\int_*C$.
For $K\le p$ use one $s$ outside the nodes in
Lemma~\ref{witnessjet}. For $K=p+1$ use two $s$
in \eqref{twowitness}. Thus one test when $K\le p$, and two tests when $K=p+1$,
control all orders at the original nodes.
\end{proof}

Alternatively, for all $K$ use the two tests $R_s,R_t$
of Theorem~\ref{twodirections}. In the graded basis
$v,s$ at a direction $v\ne s$, \eqref{weightedcarry}
gives the test arrays $g,f$ on the two axes, hence
$(\mathcal Y'_v,\Psi R_s)_0=B$. Thus the right side
of \eqref{twowitness} is zero, and similarly at $t$.
This proves \eqref{carryalljets} directly from the
one-digit calculation, the ordinary norm equality
and Theorem~\ref{realjetbudget}, without the extra
observation estimate.

\proofstep{Using only the prescribed evaluations}
Here is another way of proving \eqref{carryalljets}.
It does not require a test on an additional observation
or the jet values of any initial segment. We first record a
bound for an arbitrary weak map as in
Theorem~\ref{realjetbudget}. At the prescribed points put
\[
 \begin{aligned}
 P_i&=(Y_{a_i},z_i)_0,& e_i&=P_i-I_{a_i}(Y;z_i),\\
 P'_i&=(Y'_{a_i},\Psi z_i)_0,&
 e'_i&=P'_i-I_{a_i}(Y';\Psi z_i).
 \end{aligned}
\]
All $e_i,e'_i$ are nonnegative by \eqref{twoev}.
With $l=d_*(FY,Y')$ and $\Delta=\|Y'\|^2-\|Y\|^2$,
\begin{equation}\label{targetcontact}
 \sum_x T_x(Y)+\sum_i e_i
 \le D_Y-D_{FY}+\sum_i e_i
 \le \sum_i(P_i-P'_i+e'_i)
          +l\sum_i|z_i|+\frac{\Delta-l^2}2 .
\end{equation}
Indeed the first inequality is \eqref{familytransportcost}.
Add $\sum_i e_i$ to the upper estimate in
\eqref{normjetremainder} and use
\[
 I_{a_i}(Y';\Psi z_i)-I_{a_i}(FY;\Psi z_i)
                         \le l|z_i|
\]
by \eqref{fourjet} with the zero test.

Thus if $\Delta=0$
and $\sum_i P_i\le\sum_i P'_i$ it suffices to establish
contact $e'_i=0$ on the target. Every prescribed jet in
the source then attains its evaluation pairing and all
the jet flags are transported. Indeed $l=0$ by
\eqref{normjetremainder}. This implication uses only a
sum of ordinary pairings in the source.

Return to the digit grading. Assume the evaluation
formula and equality of the norms in \eqref{upperdigits}.
In the target use \eqref{cellmapdegree} on each
digit with all other terms as backgrounds, as in
the proof of \eqref{upperdigits}. For simple ratios
on a cell $U$ the centered weights are $d_i/u$
and the equal pair has coefficient $(a_i+c_i)/(2u)$.
The latter splits along every centered pair on $U$
in its two directions.

On a positive gap the
maximizing map at level $q$ is $X\mapsto X^q$,
so $\nu=1$, $\Delta_{\mathcal N}=G_i/u$ and
$2\sigma_U^2=\int_U u^2\,\dd u/u$. The zero gap
contributes nothing, including at $Kd_i=2u$.
On removing all centered terms the input is constant
on the nodes. Its interpolant has defect zero. Thus
\begin{equation}\label{targetdigitdefect}
 \begin{aligned}
 D_{\mathcal Y'}&=\int_*uG
      =\sum_{v\in\mathcal N}P'_v-\|\mathcal Y'\|^2,
 \\
 P_v=P'_v&=\langle A,a\rangle+\langle C,c\rangle+K|y|^2 .
 \end{aligned}
\end{equation}
The second equality uses $Ka-A=h$, $Kc-C=-h$
and $hG=uG$.

The pairings use the indicated
evaluations in the two models, before and after
removing the carries. For general data take the
common simple approximations of Section~\ref{varydigit}
and use \eqref{costcontinuous}. The first two expressions
in \eqref{targetdigitdefect} now give $\sum_v e'_v=0$
by the interpolation identity. Apply \eqref{targetcontact}.
This proves both \eqref{arraydefect} and
\eqref{carryalljets} from the evaluations, the norm
equality and the scalar calculation.

For any other test $r$ one consequently has
$I_x(\mathcal Y;r)\le I_x(\mathcal Y';\Psi r)$
by \eqref{familytransporttest}. The comparison of
intersections with a test in the graded space still
has this direction even though the jet flags themselves
are transported exactly.

\proofstep{Transport by addition at the prescribed points}
We also give a proof of \eqref{carryalljets} using
only the norms of the individual blocks, the norm
comparison for the whole list and ordinary pairings.
In particular we shall not need a calculation of the
defect in the graded space.

First write $Y=\mathcal B(z)$ for any list of at
least two real tests, indexing by the points themselves.
Fix one point $i$. Choose $w_v>0$ for $v\ne i$ with
$\sum_{v\ne i}w_v=1$ and put
\[
 W_v=z_i\boxplus w_v^{-1}z_v,\qquad
 B_i=\sum_{v\ne i}w_v|W_v|^2-\|Y\|^2 .
\]
Set $e_v=(Y_v,z_v)_0-I_v(Y;z_v)$ and
$f_{iv}=(Y_v,z_i)_0-I_i(Y;z_i)+D_Y$.
Both are nonnegative by \eqref{twoev}. We have
\begin{equation}\label{nodeweights}
 \sum_{v\ne i}\big(w_v d(Y_v,W_v)^2+
                 2e_v+2w_v f_{iv}\big)\le B_i .
\end{equation}
Indeed $\sum_{v\ne i}I_v(Y;z_v)+I_i(Y;z_i)-D_Y
=\|Y\|^2$ and
\[
 w_v(Y_v,W_v)_0\ge w_v(Y_v,z_i)_0+(Y_v,z_v)_0 .
\]
Multiply the latter inequality by two and use
$|Y_v|^2=\|Y\|^2$ in the distance formula.

Suppose $B_i=0$ for two distinct choices of $i$
and a weak map $\Psi$ preserves the pairings
$(z_i,z_v)_0$ for these choices and every $v\ne i$.
With primes for the corresponding data after the map,
\[
 |W'_v|^2=|z_i|^2+2w_v^{-1}(z_i,z_v)_0+
                w_v^{-2}|z_v|^2=|W_v|^2 .
\]
Hence $0\le B'_i=B_i-\Delta\le0$ by
\eqref{normjetremainder}. For each $v$ use $i\ne v$.
Equation~\eqref{nodeweights} in the two spaces gives
\[
 \begin{aligned}
 Y_v&=W_v,\qquad Y'_v=W'_v,\qquad e_v=e'_v=0,\\
 I_v(Y;z_v)&=(z_i,z_v)_0+w_v^{-1}|z_v|^2
                  =I_v(Y';\Psi z_v).
 \end{aligned}
\]
The second line uses the ordinary flat of the two tests.
Thus $FY=Y'$ and every $b_v$ in Theorem~\ref{realjetbudget}
is zero. By \eqref{normjetequality}, at every $x$ and
every allowed length $t$,
\begin{equation}\label{nodeblocktransport}
 \Psi J_{x,t}Y=J_{x,t}FY,\qquad \Psi Y_x=(FY)_x .
\end{equation}

Apply this to $K\mathcal J_{m,U}$ with $z_v=b_v(w_U)$
and $w_v=1/(K-1)$. For all $i\ne v$ the two weights
on digit $m$ of $W_v$ are $w_U,(K-1)w_U$ in that
basis. Lemma~\ref{fullblockline} gives
\[
 |W_v|^2=\big(2mK^2+1+(K-1)^2\big)\kappa_U
             =K^2\|\mathcal J_{m,U}\|^2 .
\]
The ordinary grading preserves the input pairings
by \eqref{weightedcarry} and the two-direction
calculation in Input~\ref{unitdigit}. This proves
\eqref{nodeblocktransport} on each block by homogeneity.
It holds for the constant terms too, since both
constructions there use products of the same step.

\proofstep{How many pairings suffice on one block}
For $K\ge3$ and $Y=K\mathcal J_{m,U}$ one can use a single fixed
$i$ in \eqref{nodeweights}, provided one checks one
further pair. Write
\[
 u=K-1,\quad R=(2m+1)\kappa_U,\quad c=2m\kappa_U,\quad
 N=(1+u^2)R+2uc .
\]
Thus $|b_v|^2=R$ and $(b_v,b_w)_0=c$ for $v\ne w$.
By \eqref{lineblockjet} and the interpolation identity,
\[
 \|Y\|^2=N,\qquad I_v(Y;b_v)=uR+c,\qquad
 D_Y=K(uR+c)-N=(u-1)(R-c).
\]
Suppose $(\Psi b_i,\Psi b_v)_0=c$ for all $v\ne i$.
Take any distinct $j,k$ different from $i$ and put
\[
 b'_v=\Psi b_v,\quad
 \delta=(b'_j,b'_k)_0-c,\quad Z=b'_k\boxplus u b'_j .
\]
Then $FY=Y'$ and
\begin{equation}\label{onepairbound}
 2(D_Y-D_{Y'})+d(Y'_j,Z)^2\le 2u\delta .
\end{equation}
In particular $\delta=0$ gives \eqref{nodeblocktransport}
also at $i$.

Indeed $|b'_i\boxplus u b'_v|^2=N$ for $v\ne i$.
With $w_v=1/u$, \eqref{nodeweights} in the target gives
$\|Y'\|^2\le N$. By \eqref{normjetremainder} equality
holds and $FY=Y'$. Each summand on the left of
\eqref{nodeweights} vanishes, whence for $v\ne i$
\[
 Y'_v=b'_i\boxplus u b'_v,\qquad
 I_v(Y';b'_v)=(Y'_v,b'_v)_0=uR+c .
\]
Put $L=D_Y-D_{Y'}$. Apply \eqref{twoev} from $k$ to
$j$, then \eqref{super}, to get
\[
 \begin{aligned}
 (Y'_j,b'_k)_0&\ge uR+c-D_Y+L=R+uc+L,\\
 (Y'_j,Z)_0&\ge R+uc+L+u(uR+c)=N+L .
 \end{aligned}
\]
Since $|Z|^2=N+2u\delta$, polarization gives
\eqref{onepairbound}. Use $L\ge0$ and
\eqref{normjetequality} for the assertion about all jets.

The pairings through $i$ alone do not suffice in
general. In the three-line example after
Lemma~\ref{weaknode} take $i=0$. In ordinary rank units
$K=3$, $R=1$, $c=0$ and $N=5$.
Both pairings through $0$ remain zero, but the pairing
between $1$ and $\lambda$ increases from zero to one.
Only at $0$ does evaluation fail to commute with the grading.

\proofstep{Passage from a block to a sum}
We explain the passage to the sum in \eqref{commonarray}.
Fix $s\in\mathcal N$ and a length $t$. Consider the
three contractions
\[
 P(U)=(FU)_s,\qquad Q(U)=J_{s,t}FU,\qquad
 R(U)=\Psi J_{s,t}U .
\]
They preserve norms and commute with nonnegative
scalars. For a partial sum $U$ and the next term $V$,
suppose $P$ has given the sum of the graded evaluations
so far and $Q(U)=R(U)$. Both assertions hold on
each term by \eqref{nodeblocktransport}.

Now
\begin{equation}\label{nodesumsqueeze}
 [U,V]\le (Q(U),Q(V))_0\le(P(U),P(V))_0=[U,V].
\end{equation}
The middle inequality is the leading coefficient
bound in the proof of \eqref{jetsumcontact}. For
the last equality use the calculation following
\eqref{familycrosslower}. The evaluated weight functions
at $s$ add in their common basis. In the ordinary
grading they have the same pairings by
\eqref{weightedcarry}, including zero pairings
with the independent term.

Thus $P,Q$ preserve
the distance between the endpoints. So does $R$,
since it agrees with $Q$ there. Each contraction
therefore takes the midpoint to the midpoint and
preserves this sum. This proves both induction
assertions.

For simple ratios the sum is $\mathcal Y$ by
Section~\ref{varydigit}. It follows that
$T_s(\mathcal Y)=0$ at every prescribed point.
For the general arrays use the common partitions
there and Proposition~\ref{intervar}. The equality
of $Q$ and $R$ passes to the limit for each $t$
before taking any supremum.

Finally the norm
equality in \eqref{upperdigits} gives $\Delta=0$
for the entire list. Equation~\eqref{normjetequality}
now gives zero loss also away from the nodes and
equality of the defects. This proves the transport
identities in \eqref{carryalljets} even for $K=p+1$.
The value of the defect then follows from
\eqref{arraydefect}.

\subsection{Ordered pairs of tests}
\sectionopening{In this subsection, we vary the two tests separately to compute the pairing in \eqref{externaljet}.}

The following consequence of preservation of one
interpolation norm permits a different list of tests
in the objective. Zero tests may be inserted so that
the two lists have the same index set.

\begin{proposition}[Comparison of objectives under a weak map]\label{weakobjective}
Let $\Psi$ be a weak map over $\overline{\mathbb F}_p$.
For real inputs $z$ put
\[
 Y=\mathcal B(z),\qquad Y'=\mathcal B(\Psi z),\qquad \Delta=\|Y'\|^2-\|Y\|^2.
\]
For any finite list $r$,
\begin{equation}\label{objectiveerror}
 \mathcal L_r(Y)\le\mathcal L_{\Psi r}(Y')
            +\sqrt\Delta\sum_i d(\Psi r_i,\Psi z_i).
\end{equation}
In particular at $\Delta=0$ one has
\begin{equation}\label{objectivechange}
             \mathcal L_r(Y)\le[Y',\mathcal B(\Psi r)] .
\end{equation}
\end{proposition}
\begin{proof}
First take integral lists, using the coefficient defects
on this level. At each step $A$ of $Y$,
apply $\Psi$ to every coefficient piece, saturate
and take the maximal representative, as in
Proposition~\ref{weakjetbudget}. These operations
preserve inclusions.

Write $F$ for the resulting
family of flags, with the same generic ranks as $Y$.
For either list $b=z,r$ one has
\begin{equation}\label{objectiveintegral}
                  \mathcal L_b(Y)\le\mathcal L_{\Psi b}(F).
\end{equation}
To verify \eqref{objectiveintegral}, at point $i$ take
$h_i$ twice the range of $b_i$ and omit zero ranges.
In length $m$ let $T$ be the Taylor matrix, $U$
the product of the $h_i$ prescribed steps and
$M_m=\Psi A_m$.

Since
\[
 \Psi(A_m\cap T^{-1}U)
          \subset M_m\cap T^{-1}\Psi U ,
\]
the rank loss of the conditions cannot increase.
The two unrestricted jet images increase to
$J_i(h_i;A)$ and $J_i^0(h_i)$, of ranks
$h_i\rho$ and $h_i\rho-o_i$, respectively.
Thus the constrained jet rank on $A$ is at most
the one on the saturated image plus $o_i$.
Maximalization preserves jets. The proof of
\eqref{defectdistance} gives
$\sum_i o_i\le D(A)-D(F_{\rm step})$, where
$F_{\rm step}$ denotes the corresponding step of $F$.
Integrate, using equality of the mean corrections,
to obtain \eqref{objectiveintegral}.

Apply this first to $z$. By Lemma~\ref{crossfamily},
\[
 \|Y\|^2\le\mathcal L_{\Psi z}(F)
       \le [F,Y']=\tfrac12(\|Y\|^2+\|Y'\|^2-d_*(F,Y')^2).
\]
In particular
\[
 d_*(F,Y')\le\sqrt\Delta,\qquad \mathcal L_{\Psi z}(F)\le\mathcal L_{\Psi z}(Y').
\]
For $r$ subtract the two objectives on the target.
Their defect terms cancel, so \eqref{fourjet} gives
\begin{align*}
 \mathcal L_r(Y)-\mathcal L_{\Psi r}(Y')
 &\le\mathcal L_{\Psi r}(F)-\mathcal L_{\Psi r}(Y')\\
 &\le d_*(F,Y')\sum_i d(\Psi r_i,\Psi z_i).
\end{align*}

For real data approximate both lists on a common
Frobenius grid and divide the inequality by the
square of its denominator. For passage to the limit
write
\[
 \mathcal L_r(Y)=\|Y\|^2+
        \sum_i\big(I_i(Y;r_i)-I_i(Y;z_i)\big)
\]
and similarly on the target. Thus \eqref{fourjet}
and Proposition~\ref{intervar} suffice. No convergence
of defect for arbitrary transported steps is required.
Theorem~\ref{realjetbudget} below gives a second proof
and identifies the entire change of defect in the
case of equality of the two limiting norms.
Finally apply Lemma~\ref{crossfamily} on the target.
\end{proof}

\Needspace{4\baselineskip}\proofstep{An exact formula for an ordered pair of tests}
Use the arrays and independent term of Section~\ref{varydigit},
with $p\ge7$ and $3\le K\le p+1$, as in the proof of
Corollary~\ref{losslessjet}. Write
$\langle a,c\rangle=\int_*ac$ as in Section~\ref{varydigit}.

\begin{theorem}[Jet formula for ordered arrays]\label{orderedjet}
Let $f,g$ be decreasing bounded nonnegative arrays with
$f\ge g$. For any $s\in\mathbb P^1(\mathbb F_p)$
and any basis lifting that first direction,
\begin{equation}\label{orderedjetformula}
 I_s(\mathcal Y;Z_s(f,g))
  =\langle A,g\rangle+\langle C,f\rangle
                   +\int_*G\min(f-g,u).
\end{equation}
The test need not interlace. The ordinary evaluation pairing minus this jet equals
$\int_*G(f-g-u)_+$. In particular
\begin{equation}\label{purefirstjet}
             I_s(\mathcal Y;t[L_s])
                     =t\int_*C+\int_*G\min(t,u)
                           \qquad(t\ge0).
\end{equation}
\end{theorem}
\begin{proof}
We first prove the lower bound. The initial segment descriptions use
the chosen lift since $b_s$ and $J_s$ interlace.

Suppose all ratios to $u$ are simple on a common
partition. On $U$ write $f_i=F_i u$, $g_i=H_i u$.
For $J=\mathcal J_{m,U}$ we claim
\begin{align}
 I_s(J;Z_s(f,g))\ \ge\ \kappa_U\bigg(
      &\sum_{i<m}(F_i+H_i)+\epsilon F_m+(1-\epsilon)H_m
                                                        \notag\\
      &+(1-2\epsilon)\min(F_m-H_m,1)\bigg).        \label{orderedlower}
\end{align}
First restrict both arrays to $U$ and digits $i\le m$,
setting all other entries to zero. This can only
decrease the jet by the argument after \eqref{jetdiscard},
applied to one coordinate at a time with $J$ in
place of $\widehat J$. Indeed the retained and full
arrays satisfy the ordered shear by \eqref{arrayshear},
their sum is a decreasing array, and the constant
tests on the fresh variables have pairing zero by
independence from the original inputs and evaluations.

In the restricted test take out $(F_m-H_m)X$ on
the first coordinate and apply \eqref{blockexactjet}.
There remain the equal pair of height $H_m w_U$
through digit $m$ and two arrays of earlier heights
$(F_i-F_m)w_U,(H_i-H_m)w_U$. All decrease. Apply
\eqref{shiftjet} and \eqref{constantjet}. The equal
pair contributes at least $(2m+1)H_m\kappa_U$.
All the additions in this calculation take place on the
fixed independent coordinates $L,L'$. On a single coordinate
the sum is addition of arrays, and the independent factors
regroup by \eqref{indregroup}. The two earlier arrays need
not be ordered relative to each other. For each of them
separately, the two entries of $b_v$ agree at every digit
in its support, so \eqref{arraycross} gives the same
pairing for every $v$. With $\lambda=F_m-H_m$ the lower
bound, including the equal pair, is
\[
 \kappa_U\left((m+\epsilon)\lambda+
 (1-2\epsilon)\min(\lambda,1)+(2m+1)H_m
 +\sum_{i<m}(F_i-F_m+H_i-H_m)\right).
\]
Collecting the coefficients gives \eqref{orderedlower}.

Now use the family sum in \eqref{commonarray} with
the objective having just the one condition at $s$.
The defects in this sum are additive since
\[
  D_{\mathcal Y}=\int_*uG
      =\sum_{m,U}\gamma_{m,U}(1-2\epsilon)\kappa_U
      =\sum_{m,U}\gamma_{m,U}D_{\mathcal J_{m,U}}
\]
by \eqref{arraydefect} and \eqref{blockdefect}.
Thus Lemma~\ref{familyadd} gives the sum of the
jet lower bounds. The constant pair contributes
$\langle\varphi,f+g\rangle$ and the independent
term contributes zero.

The two coefficients at $i$
are
\[
 \varphi_i+\sum_{m>i}\gamma_m+\epsilon\gamma_i=C_i,\qquad
 \varphi_i+\sum_{m>i}\gamma_m+(1-\epsilon)\gamma_i=A_i .
\]
The remaining coefficient is $(1-2\epsilon)\gamma_i=G_i$.
This proves the required lower bound. Approximate
the ratios of all the arrays together by attained
values, preserving the zero strata as in
Section~\ref{varydigit}. Use \eqref{fourjet} and bounded
convergence. In particular the lower bound applies
to any ordered test with difference at most $u$,
where it coincides with the upper bound of \eqref{twoev}.

\proofstep{The auxiliary list}
For the reverse bound choose any three projective
directions $\mathcal M$ other than $s$. Write
$k=|\mathcal M|=3$, independently of $K$. For each
digit put
\[
 E_i=\{u:f_i(u)-g_i(u)\le u\},\qquad
 q_i=u1_{E_i},\qquad b_i=\sum_{j>i}q_j .
\]
The auxiliary tests $r$ are
\[
        r_v=Z_v(b+q,b)\quad(v\in\mathcal M),\qquad
        r_s=Z_s(f,g).
\]
The pair $b+q,b$ interlaces since $(b+q)_{i+1}=b_i$.
Its common part permits arbitrary sets $E_i$.
By the lower bound already proved and \eqref{twoev},
\begin{equation}\label{probepairing}
     I_v(\mathcal Y;r_v)
          =\langle A+C,b\rangle+\langle A,q\rangle
                                  \qquad(v\in\mathcal M).
\end{equation}

Let $\Psi$ be the ordinary digit grading on the
active pair. It preserves the interpolation norm of
the original inputs by equality in \eqref{upperdigits}.
By \eqref{weightedcarry} it takes every auxiliary test
to its digit expression. For $r_s$ use the actual
chosen basis with its reduced matrix. No comparison
between two lifts of this test is needed.
In the identified grading evaluate both target
families at a fixed $v_0\in\mathcal M$.

Take the
directions $v_0,s$ as the basis on each digit.
The original interpolation has weights $(A_i,C_i)$
and independent term $Ky$. This follows from
\eqref{rootscores} as in \eqref{upperdigits}. For
the auxiliary interpolation first remove the common
pair $k b_i+g_i$ by translation. Write $d_i=f_i-g_i$.
The remaining weights in this basis are
\begin{equation}\label{probeout}
 \begin{cases}
     ((k-1)u+d_i,u),&u\in E_i,\\
     (0,d_i),&u\notin E_i .
 \end{cases}
\end{equation}
Take the union of the original and auxiliary node sets,
extending each list separately by zero. Thus $v_0$ may be
an original node even when $K=p+1$. 
On a cell of $E_i$ where $\theta=d_i/u$ is constant,
use \eqref{reprlimit} with ratios $1$ at the $k=3$ points
of $\mathcal M$ and $\theta$ at $s$. For $Q=p^j$, $j\ge1$,
the map $F(X)=X^Q$ has contact order $Q$ at every rational
point, also at infinity in the reciprocal coordinate. The
rounded weights give
\[
 \sigma_{a_j}(F)=k(Q-1)+2\lfloor Q\theta/2\rfloor-2Q
                   \ge Q-3>0,\qquad
 0\le k-2+\theta-Q^{-1}\sigma_{a_j}(F)\le(k+2)/Q .
\]
By Lemma~\ref{scoreuniq} this is the maximizing map, and
$F(v_0)=v_0$. The translations by half the common pair
are made at the individual nodes. Their total coefficient
on each axis is $(ku+d_i)/2$, in addition to $kb_i+g_i$.
The centered term has opposite coefficients
$\pm((k-2)u+d_i)/2$ in the basis $(v_0,s)$.
Adding gives $((k-1)u+d_i,u)$ after removal of
$kb_i+g_i$. Off $E_i$ there is just one remaining
condition, at $s$, giving $(0,d_i)$.
The other cells and digits split along the relevant
pairs by the argument of Lemma~\ref{celldistance}
and \eqref{bginterp}. Approximation by simple ratios
in $[0,1]$ on each $E_i$ gives \eqref{probeout}.

First partition by all the sets $\{a_i=c_i\}$,
$\{f_i-g_i<u\}$ and $\{f_i-g_i=u\}$.
On each part
partition the joint range of $(a_i,c_i,f_i,g_i)_i/u$
into sets of diameter at most $\eta$ and choose one attained
tuple on each nonempty inverse image. Multiply by $u$
to obtain the approximating arrays. This retains the two
orders, the allowed gaps, and every branch of the auxiliary
calculation, including the set of equality at the cutoff.
The error of each entry is at most $p\eta$. For fixed $n,p,K$
the Gram identities and Proposition~\ref{intervar} give
convergence of the tests and interpolants. Equation~\eqref{fourjet}
then gives convergence of the jets.

By \eqref{objectivechange} and \eqref{evalpair},
$\mathcal L_r(\mathcal Y)$ is at most the pairing of
these two evaluations. The independent term pairs
to zero. Subtract the $k$ equal quantities in
\eqref{probepairing} and add back $D_{\mathcal Y}$.
The common $kb_i$ cancels. The remaining integrand
bounding $I_s(\mathcal Y;r_s)$ is $(A_i+C_i)g_i$ plus
\[
 \begin{cases}
 uG_i+A_i((k-1)u+d_i)+C_i u-k A_i u=A_i d_i,& u\in E_i,\\
 uG_i+C_i d_i,&u\notin E_i .
 \end{cases}
\]
In both cases the total is
$A_i g_i+C_i f_i+G_i\min(d_i,u)$. This proves
\eqref{orderedjetformula}. Put $f_i=t$, $g_i=0$
at all digits for \eqref{purefirstjet}.
\end{proof}

For example take $p=7$, $K=4$ and one digit with
$a=u$, $c=0$ on $1<u<7$. Then $A=3u$, $C=u$
and $G=2u$. At $1<t<7$ the two parts of the
integral give
\[
 I_s(\mathcal Y;t[L_s])
     =6t+2\int_1^t u\,\dd u+2\int_t^7 t\,\dd u
     =20t-t^2-1.
\]
The difference from the ordinary pairing $18t$
is $(t-1)^2$ in absolute value. The upper bound
from any different direction is $6t+48$ and exceeds
the exact value by $(7-t)^2$.

\begin{theorem}[Jet formula for two arbitrary decreasing arrays]\label{unorderedjet}
Let the interpolating family be as in
Theorem~\ref{orderedjet}. Fix $s\in\mathbb P^1(\mathbb F_p)$
and any basis $(L,L')$ with first direction $s$.
For two bounded nonnegative arrays $f,g$, each decreasing
in the digit index, put $R=Z(f;L)\boxplus Z(g;L')$.
Then
\begin{equation}\label{unorderedformula}
  I_s(\mathcal Y;R)=\langle A,f\rangle+\langle C,g\rangle
                       -\int_* G(f-g-u)_+ .
\end{equation}

In particular the formula allows the sign of $f-g$
to change both between digits and within each digit.
\end{theorem}
\begin{proof}
In the proof of \eqref{orderedlower} the restriction
to a cell and an initial segment is applied separately in each
coordinate and needs no comparison between them.
For a block $J=\mathcal J_{m,U}$ let $X'=X(L')$.
We have
\[
              [J,\underline{X'}]=(m+\epsilon)\kappa_U.
\]
If the direction of $L'$ is off the nodes, use
\eqref{blockdefect} in that direction.

If it is
prescribed, \eqref{constantjet} gives the lower bound
by taking $L'$ itself as the lift at that point.
There is one contribution $(m+1)\kappa_U$ and $K-1$
contributions $m\kappa_U$ before division by $K$.
Evaluation in any different direction gives the
upper bound by \eqref{arraycross}.

Suppose $F_m<H_m$ on the cell in the notation of
\eqref{orderedlower}. In the restricted test take out
$(H_m-F_m)X'$. There remain the equal pair of height
$F_m w_U$ through digit $m$ and the two earlier
arrays with coefficients $F_i-F_m,H_i-H_m$.
By \eqref{shiftjet} and \eqref{constantjet} the
lower bound for $I_s(J;R)$ divided by $\kappa_U>0$ is
\[
 \begin{aligned}
 &(m+\epsilon)(H_m-F_m)+(2m+1)F_m
                +\sum_{i<m}(F_i-F_m+H_i-H_m)\\
 &\qquad=\sum_{i<m}(F_i+H_i)+(1-\epsilon)F_m+\epsilon H_m .
 \end{aligned}
\]
This is precisely \eqref{orderedlower} on this branch.
The other branch was proved there. Sum as before,
using the actual defect \eqref{arraydefect}, then
approximate on common partitions. This proves the
lower bound in \eqref{unorderedformula}.

For the upper bound work in the same two-coordinate
flat throughout. Choose auxiliary arrays
\[
 g_i^0=2(n-i)u,\qquad
 f_i^0=g_i^0+
 \begin{cases}
   2u,&f_i-g_i>u,\\
   u/2,&f_i-g_i\le u .
 \end{cases}
\]
They are decreasing, with $f^0\ge g^0$. For
$0\le\theta\le1$ take the affine combinations
$f^\theta,g^\theta$ from this pair to $f,g$.
On $f_i-g_i>u$ the difference stays above $u$.
On the rest it stays at most $u$ and is nonnegative
for all sufficiently small $\theta$, uniformly by
boundedness and $u\ge1$.

Thus the right side of
\eqref{unorderedformula} is affine on the entire
segment and equals the jet near its initial point
by Theorem~\ref{orderedjet}. The segment of tests is
geodesic by \eqref{zgram} and the independent product
rule. Concavity of the jet on segments gives the
upper bound at the final point.
\end{proof}

\proofstep{An upper bound directly from the graded tests}
We can obtain the upper bound in \eqref{unorderedformula}
without first treating ordered tests. Use
\eqref{targetdigitdefect}, \eqref{targetcontact} and
\eqref{familytransporttest}. By \eqref{weightedcarry}
the graded image of $R$ uses the reduced basis of
$L,L'$ at every digit. Take simple ratios, separating
the signs of $f_i-g_i$. On a cell $U$ remove the
centered component from the input list and the test
at the same time by \eqref{celljetorder}.

The test
weight there is $|f_i-g_i|/u$. The normalized order
of the maximizing map over the chosen direction at
$s$ is one if $f_i\ge g_i$ and zero otherwise,
whenever the gap is positive. In fact the other
direction differs from $s$ by independence of the
two reduced linear forms. The remaining equal pairs give
ordinary pairings since the final family is constant.
The term $Ky$ pairs to zero. Consequently
\begin{equation}\label{gradedarraytest}
 \begin{aligned}
 I_s(\mathcal Y;R)&\le I_s(\mathcal Y';\Psi R)\\
 &=\frac12\int_*\big((A+C)(f+g)
              +G(2\min(f-g,u)-(f-g))\big)\\
 &=\langle A,f\rangle+\langle C,g\rangle
                   -\int_*G(f-g-u)_+ .
 \end{aligned}
\end{equation}
On the negative branch the coefficient of $G$
inside the integral is $f-g$. Approximate both
lists on common partitions using attained vectors
of ratios.

The pairings converge by \eqref{fourjet}
and the integrals by bounded convergence. The lower
bound already proved gives equality throughout.
In particular this identifies the intersections
in the jet functional in aggregate for these tests.
Preservation of jet flags alone would give only the
first inequality.

The same calculation shows that the family itself
does not depend on which $K$ projective points were
used. Indeed for any other list $\mathcal M$ of size $K$
take the same weight functions and background. At each
$v\in\mathcal M$ the positive part in
\eqref{unorderedformula} vanishes for $f=a,g=c$.
Also $[\mathcal Y,\underline y]=K|y|^2$ by the
constant test and evaluation. Use \eqref{shiftjet}
and the first inequality in \eqref{twoev} to obtain
\[
 I_v(\mathcal Y;Z_v(a,c)\boxplus y)
     =\langle A,a\rangle+\langle C,c\rangle+K|y|^2 .
\]
The sum over $\mathcal M$ less $D_{\mathcal Y}$ is
$\|\mathcal Y\|^2$ by \eqref{arraydefect}. The two
interpolation norms agree by \eqref{upperdigits}
with equality. Lemma~\ref{crossfamily} therefore
forces distance zero between the two families.

\proofstep{Changing the direction while retaining a separate block}
Work in $\mathcal D_p$ in the realization of
Section~\ref{commonheight}, with $p\ge7$. On one block
take $x_v=Z_v(a_v,c_v)$, where $a_v\ge c_v$ are
decreasing bounded nonnegative arrays. On a disjoint
block let $y_v$ be arbitrary flags fixed over that
block. Write
\[
 \mathcal X=\mathcal B((x_v)_v),\quad
 \mathcal H=\mathcal B((y_v)_v),\quad
 \mathcal W=\mathcal B((x_v\boxplus y_v)_v).
\]
Here the nodes $v$ are distinct members of
$\mathbb P^1(\mathbb F_p)$. Denote the set of distinct rational nodes by $\mathcal N$.
If necessary insert zero data on both blocks at additional
rational points so that $|\mathcal N|\ge3$. The new points
impose no conditions and add zero to every score. Put
\[
 M_i=\sum_v(a_{v,i}+c_{v,i}),\qquad
 G_i^*=u\Delta_{\mathcal N}
           \big(((a_{v,i}-c_{v,i})/u)_v\big).
\]
Then
\begin{equation}\label{externalupper}
 \|\mathcal W\|^2\le
 \|\mathcal H\|^2+\tfrac12\int_*(M^2+(G^*)^2).
\end{equation}

Use the ordinary digit grading $\Psi$ on the first
block with the opposite in the digit coordinates.
Every step on the second block splits along the full
pairs on the individual digits. Indeed the pairings
with both signs vanish by \eqref{layerproduct}, using its
extension to fixed objects after passage to depth one in the
proof of \eqref{retainedreduction}.
The criterion following \eqref{boxparallel} applies,
hence all these steps split also along the initial segment
grading and its opposite.

Thus the grading fixes
the second block in the diagonal copy. By
\eqref{weightedcarry} the graded $x_v$ are the digit
expressions in the reduced bases. On either side
the pairing with $y_v$ is zero by \eqref{ambientcutzero},
applied separately in the basis at $v$. Preservation
of this pairing gives
\[
        \Psi(x_v\boxplus y_v)=\Psi x_v\boxplus y_v .
\]
It is therefore unnecessary to assert a joint
splitting for the different bases at the nodes.

For simple ratios to $u$, take a common partition.
On digit $i$ and cell $U$ let $V(h)$ denote the equal
pair with weight function $h$ on that digit. Write
$\gamma=u1_U$. In a basis beginning with $d$, the
centered direction, writing $d$ also for the linear
coordinate in that direction, is
\[
 L_d=X_\gamma(d)\boxplus\tfrac12 V(p-\gamma)
                       \boxplus\tfrac p2 [E_i,F_i]^- .
\]
Indeed adding $\tfrac p2 [E_i,F_i]$ in this splitting
gives $X_\gamma(d)\boxplus\tfrac12 V(p-\gamma)$.

The pairing of each of the three displayed summands
with an indicator from the second block is zero by
\eqref{ambientcutzero} and \eqref{layerproduct}.
Superadditivity gives a nonnegative pairing with
$L_d$, hence zero by opposition with any $L_{d'}$,
$d'\ne d$. Thus each background step is stable under
the projections required in \eqref{celljetorder}.
Use \eqref{bginterp} for the other
digits and disjoint cells. The equal pair splits in
the basis of any two distinct directions.

Let $\mathcal W'$ interpolate the graded inputs.
Remove one centered component at a time by
\eqref{cellmapdegree} with weights
$\omega_v=(a_{v,i}-c_{v,i})/u$ and
$2\sigma^2=\int_U u^2\,\dd u/u$. After all removals
the remaining digit weights at $v$ are
$(a_{v,i}+c_{v,i})/2$ in both directions.
These equal pairs can all be put in the same coordinate system.
By Corollary~\ref{arraybackground} in the full residue space
their contribution to the squared norm is
$\tfrac12\int_*M^2$, in addition to $\|\mathcal H\|^2$.

This proves \eqref{externalupper}, since the right
side is exactly $\|\mathcal W'\|^2$ and grading can
only increase this norm.
For general weight functions approximate the vector of ratios
by values attained on cells of a finite partition,
preserving all the pointwise inequalities. Use the
Lipschitz bound for $\Delta_{\mathcal N}$ and
Proposition~\ref{intervar}. This argument for the upper
bound precedes the identification of the interpolant
in the original space.

\proofstep{The jet after identification of the active family}
For the common weight functions $a_v=a,c_v=c$ of
Section~\ref{varydigit} there is equality in
\eqref{externalupper}. With
$A,C,G$ from that section one has
\begin{equation}\label{externalfamily}
 \mathcal W=\mathcal X\boxplus\mathcal H,\qquad
 D_{\mathcal W}=D_{\mathcal H}+\int_*uG .
\end{equation}
For $R=Z(f;L)\boxplus Z(g;L')$ as in
Theorem~\ref{unorderedjet} and any test $b$ fixed over
the second block,
\begin{equation}\label{externaljet}
 I_s(\mathcal W;R\boxplus b)=I_s(\mathcal H;b)
        +\langle A,f\rangle+\langle C,g\rangle
                 -\int_*G(f-g-u)_+ .
\end{equation}

This includes $s$ among the prescribed points. No
ordering of $f$ relative to $g$ is needed.
Here we use the conclusions for the first block alone,
including \eqref{residuecurve} and \eqref{unorderedformula}.
As for the inputs, $\Psi(R\boxplus b)=\Psi R\boxplus b$,
and the steps of $b$ are stable under the same projections.

For the common weight functions each positive gap has
normalized degree one. At $s$ the normalized contact
order over $s$ is one and that over the complementary
direction is zero. Remove the test components on the
same cells by \eqref{celljetorder}. Apply
\eqref{independentjetformula} to the final equal pairs
and the second block. We obtain
\begin{align*}
 \|\mathcal W'\|^2&=\|\mathcal H\|^2+\|\mathcal X\|^2,
 &D_{\mathcal W'}&=D_{\mathcal H}+D_{\mathcal X},\\
 I_s(\mathcal W';\Psi(R\boxplus b))
      &=I_s(\mathcal H;b)+I_s(\mathcal X;R).
\end{align*}
Indeed the defect increment is $\int_*uG$ by
\eqref{arraydefect}, and the jet increment is exactly
the last line of \eqref{gradedarraytest}. All the
calculations after grading use the diagonal copy of
the digit and background flags. Finite coefficient
equations agree there by the embedding and the real
identities follow by approximation.

To pass from
simple ratios to the stated weight functions choose values
of the entire vector of ratios on each cell, preserving
the pointwise inequalities. Use the Lipschitz bound
for $\Delta_{\mathcal N}$, Proposition~\ref{intervar},
\eqref{fourjet} and \eqref{costcontinuous}.

It remains to descend the equalities. Equation
\eqref{familycrosslower} gives
$[\mathcal X,\mathcal H]\ge0$. Evaluation at a
rational point gives the reverse inequality by
\eqref{residuecurve} and \eqref{ambientcutzero}, since
$\mathcal H_s$ is fixed over the second block.
Similarly the pairings of either family with constant
tests from the other list are zero. Put
$N=\|\mathcal X\|^2+\|\mathcal H\|^2$. By
\eqref{shiftjet}, Lemma~\ref{familyadd} and
Lemma~\ref{crossfamily},
\[
 N\le\mathcal L_{(x_v\boxplus y_v)_v}
                      (\mathcal X\boxplus\mathcal H)
   \le[\mathcal W,\mathcal X\boxplus\mathcal H].
\]
The squared norm of the sum is $N$ and that of
$\mathcal W$ is at most $N$. Thus the families agree,
with equality of norms before and after grading.
Their evaluations add at every rational point since
the mutual pairing is preserved there.

By Theorem~\ref{realjetbudget} the transported family
equals $\mathcal W'$. Taking no tests in
Lemma~\ref{familyadd} now gives
\[
 D_{\mathcal X}+D_{\mathcal H}=D_{\mathcal W'}
 \le D_{\mathcal W}-\sum_x T_x(\mathcal W)
 \le D_{\mathcal X}+D_{\mathcal H}.
\]
This proves \eqref{externalfamily} and forces every
$T_x$ to vanish. Therefore \eqref{familytransporttest}
bounds the left side of \eqref{externaljet} from above
by the graded jet. For the reverse inequality use just
the point $s$ in Lemma~\ref{familyadd}. The defects
cancel, giving
\[
 \begin{aligned}
 I_s(\mathcal W;R\boxplus b)
 &\ge I_s(\mathcal X;R\boxplus b)
                  +I_s(\mathcal H;R\boxplus b)\\
 &\ge I_s(\mathcal X;R)+I_s(\mathcal H;b)
 \end{aligned}
\]
by \eqref{shiftjet}, since the two constant cross
tests pair to zero. This proves \eqref{externaljet}.

\subsection{Changes of coordinates and jets on the coefficient line}\label{framescompare}
\label{jetallpoints}
\sectionopening{In this subsection, we use \eqref{arrayshear}~(\S\ref{singlevarproof}) to compare jets in different bases and extend the calculation to the full projective line.}

Let $E,F$ be independent uniforms on $\Z/p^n\Z$.
For linear forms $L,L'$ forming a basis in these coordinates put
\[
    R_{L,L'}(a,c)=Z(a;L)\boxplus Z(c;L').
\]
In this subsection the two arrays in a coordinate system may cross,
both in the digit index and in the spectral variable.
Each individual array is bounded, nonnegative and
decreasing in the digit index. We give the exact
pairing in the case where any common projective
directions have compatible lifts.

\begin{lemma}[Monotonicity in one array]\label{arrayincrease}
For any flag $H$ fixed over the full box of $E,F$
and $a\le b$ pointwise,
\[
 (H,R_{E,F}(a,c))_0\le(H,R_{E,F}(b,c))_0 .
\]
\end{lemma}
\begin{proof}
Choose a fresh uniform $D$ and put $B=E-D$.
Each of $B,D$ is independent of the box. Write
\[
 x=Z(a;\cdot),\qquad y=Z(b;\cdot),\qquad z=Z(c;F).
\]
Use $x\preceq y$ and then $y\preceq y$ from
\eqref{arrayshear} to obtain
\begin{align*}
 ((x(E)\boxplus z)\boxplus y(B))\boxplus y(D)
   &=((x(D)\boxplus z)\boxplus y(B))\boxplus y(D)\\
   &=(x(D)\boxplus y(D))\boxplus(z\boxplus y(E)).
\end{align*}
Indeed keep $z$ on its independent factor. After
the first shear, put the two $D$ terms together
with $B$ independent. Interchange $y(B)\boxplus y(D)$
with $y(E)\boxplus y(D)$ before putting the $D$
terms together again, now with $E$ independent.
These regroupings follow from \eqref{indregroup}
and additivity for arrays on one variable. Pair
with $H$.

The left side has pairing at least
$(H,x(E)\boxplus z)_0$ by \eqref{super} and
\eqref{zerolocal}. On the right the whole $D$ term
has zero projection and is independent of the box.
Thus the pairing is $(H,z\boxplus y(E))_0$ by
\eqref{conemetric}.
\end{proof}

For a linear form $V$ of the first coordinate system set
\[
 q_V(f,g)=
 \begin{cases}
 f&\bar V=\bar E,\\
 g&\bar V=\bar F,\\
 \min(f,g)&\text{otherwise},
 \end{cases}
\]
where bars denote projective directions modulo $p$.
All operations on these functions are pointwise.

\begin{theorem}[Pairings under a change of basis]\label{frameproduct}
Suppose each linear form of $(L,L')$ whose direction agrees
with $\bar E$ or $\bar F$ is a unit multiple of that
linear form over $\Z/p^n\Z$. With $b=\min(a,c)$ one has
\begin{align}
 (R_{L,L'}(a,c),R_{E,F}(f,g))_0
  &=\langle b,f+g\rangle+\langle a-b,q_L(f,g)\rangle
                \notag\\
  &\quad+\langle c-b,q_{L'}(f,g)\rangle .\label{frameformula}
\end{align}
In particular if $a\ge c$ and $\bar L$ is distinct
from both $\bar E,\bar F$, the value is
\begin{equation}\label{frameordered}
 \langle c,f+g\rangle+\langle a-c,\min(f,g)\rangle
\end{equation}
without any further condition on $L'$. Ordinary digit
grading preserves distances on any collection using a
fixed lift up to units for each projective direction.
\end{theorem}
\begin{proof}
The graded pairing gives an upper bound by contraction
and preservation of individual norms.

By
\eqref{weightedcarry} compute it separately on the digits.
On a cell of one digit put the larger weight first in
each coordinate system. Each complementary direction can be replaced
arbitrarily by \eqref{arrayshear}. For equal first
directions multiply the weights in the same order,
and for distinct ones in the opposite order, using the
two first directions as basis. This gives the integrand
of \eqref{frameformula}.

The calculation on cells is
justified as in Lemma~\ref{celldistance}. For simple
weight functions proportional to $u$ on the cells, use one
basis for the two compared flags on each cell.
All the chosen opposite pairs on different cells
split one another, since their pairings vanish for
both signs. Approximate the ratios to $u$ by common
simple functions and pass by continuity.

For the reverse bound we can subdivide the first
pair into layers. Round $a,c$ down to multiples
of $1/M$ and decompose as the sum of the pairs of
superlevel indicators divided by $M$. Partition at
each height by the lengths of the two initial segments.
Every summand is an array pair on the original coordinate system.

Their sum returns the rounded pair by \eqref{zgram}
and \eqref{conemetric}, and the right side
adds exactly since the shorter initial segment at every height
counts the level of $\min(a,c)$. Thus superadditivity
reduces the lower bound to one cell $U$ and initial segment
lengths $l\ge k$, after possibly exchanging the linear forms.
The first $l$ digits on $L$ and the first $k$ on
$L'$ carry $1_U$. Write $H$ for this pair. If $l=k$
a basis change gives equality. If $\bar L=\bar E$
or $\bar F$, use the common lift and change the
complement, giving equality again.

Suppose now $k<l$ and $\bar L$ differs from both.
Put $h_i=\min(f_i,g_i)$ and form the two smaller
test arrays
\[
 f'_i=\begin{cases} f_i&i<k,\\ h_i&i\ge k,\end{cases}
 \qquad
 g'_i=\begin{cases} g_i&i<k,\\ h_i&i\ge k.\end{cases}
\]
Both decrease. Apply Lemma~\ref{arrayincrease} twice
with this $H$. Write $w_i=h_k$ for $i<k$ and
$w_i=h_i$ for $i\ge k$. The new test splits on its
coordinate system into the pair $w,w$ and the two earlier arrays
$f'-w,g'-w$, each decreasing and nonnegative.

The common pair can be computed on $L,L'$.
For the first earlier array use $E$ as complement
to $L$ in $H$, and for the second use $F$.
Superadditivity thus gives the lower bound
\[
 \int_U\bigg(\sum_{i<k}(f_i+g_i)
                  +\sum_{k\le i<l}h_i\bigg)\frac{\dd u}u .
\]
This is exactly the required contribution. Let
$M\to\infty$. In \eqref{frameordered} the complement
can first be changed to $E$ by \eqref{arrayshear},
so no consistency for the original second lift is
needed. The distance assertion follows by polarization.
\end{proof}

\Needspace{4\baselineskip}\proofstep{The jet at every point of the coefficient line}
We give another proof of both upper bounds. It uses
one auxiliary test when the point is one of the two
directions. It also determines the jet at every other
point, including points outside the prime field.

\begin{lemma}[Small and large multiples of a test]\label{endsjet}
In the completed space of families of Section~\ref{realinterp},
for a fixed family $Y$ and a fixed test $R$,
\begin{equation}\label{slopespair}
 \lim_{\lambda\downarrow0}\frac{I_s(Y;\lambda R)}{\lambda}
       =(Y_s,R)_0,\qquad
 \lim_{\lambda\to\infty}\frac{I_s(Y;\lambda R)}{\lambda}
       =[Y,\underline R] .
\end{equation}
Both convergences are uniform in $s$.
\end{lemma}
\begin{proof}
Take a finite family on level $q$ and a bounded
finite flag $R$.

For $q\lambda\|R\|_\infty<1/2$
round the weights of $q\lambda R$ by a common
uniform offset as in Section~\ref{swapsection}. Each
rounded test has weights in $\{0,1\}$ or in
$\{-1,0\}$. In the first case the jet condition
of length two restricts only the constant coefficient.
In the second it kills that coefficient and restricts
the next.

In both cases the normalized pairing
before division by $q$ is the evaluation pairing
with the rounded flag. Indeed the first coefficient
image of a step and the second image after a zero
first coefficient both equal its evaluation by
division.

The unrestricted coefficient, when present,
contributes the step rank cancelled by the shift
in the jet formula. Averaging and dividing by $q$
proves the first assertion at this level, with
equality for all sufficiently small $\lambda$.

For finite defect, \eqref{shiftjet} at zero and
Lemma~\ref{crossfamily} for a single test give
\[
 0\le I_s(Y;\lambda R)-\lambda[Y,\underline R]\le D_Y .
\]
For both limits the quotient changes by at most
$d_*(Y,Y')|R|$ on changing the family, by \eqref{fourjet},
and by at most $\|Y\|d(R,R')$ on changing the test.
Approximation thus proves \eqref{slopespair} without a
finiteness assumption on the limiting defect.
\end{proof}

We use the following fact about a fixed coordinate system.
Interpolation of any list of tests $R_{L,L'}(f_i,g_i)$
at distinct points gives the constant family on
$R_{L,L'}(\sum_i f_i,\sum_i g_i)$. For evaluation use
Corollary~\ref{arraybackground} with zero background.
Thus the interpolation norm equals the norm of this
constant family. Using it as competitor in
Lemma~\ref{crossfamily} gives that squared norm by
additivity of pairings on the fixed coordinate system and zero
defect for constants. This proves equality of families.

\begin{theorem}[Jets in arbitrary directions]\label{everyjet}
Keep $\mathcal Y,A,C,G$ as in Corollary~\ref{losslessjet}.
Let $R=R_{L,L'}(f,g)$ with arbitrary bounded decreasing
nonnegative arrays on a basis, and put
\[
 r=\bar L,\qquad t=\bar L',\qquad
 B(f,g)=\langle C,f+g\rangle+\langle G,\min(f,g)\rangle .
\]
For every $s\in\mathbb P^1(\overline{\mathbb F}_p)$
one has
\begin{align}
 [\mathcal Y,\underline R]&=B(f,g),\notag\\
 I_s(\mathcal Y;R)&=B(f,g)+
       \int_* G\min(u,d_s),\label{allsjets}\\
 (\mathcal Y_s,R)_0&=B(f,g)+\langle G,d_s\rangle,\qquad
 d_s=1_{s=r}(f-g)_++1_{s=t}(g-f)_+ .\notag
\end{align}
\end{theorem}
\begin{proof}
We use only the lower bounds of
\eqref{orderedjetformula} and \eqref{unorderedformula},
obtained by summation of the individual blocks.

For $s=r$ the lower bound reads
\[
 I_r(\mathcal Y;R)\ge
 \langle A,f\rangle+\langle C,g\rangle
                         -\int_* G(f-g-u)_+ .
\]
Apply it to $\lambda R$, divide by $\lambda$ and
let $\lambda\to\infty$. Lemma~\ref{endsjet} gives
$[\mathcal Y,\underline R]\ge B(f,g)$. Conversely
evaluate the pairing at any rational direction
$v\ne r,t$. Here the independent term pairs to zero
by \eqref{indregroup}, and \eqref{frameordered} gives
exactly $B(f,g)$. This proves the first assertion.

Write $\mathbf u_i(u)=u$ for all digits. At $t$ the
test $Q_t=Z(\mathbf u;L')$ satisfies
$I_t(\mathcal Y;Q_t)=\langle A,\mathbf u\rangle$
by the lower bound and the ordinary evaluation upper
bound. Likewise use $Q_r=Z(\mathbf u;L)$ at $r$.
Apply Lemma~\ref{crossfamily} with $R$ at $r$ and
$Q_t$ at $t$. The constant family calculation gives
\[
 I_r(\mathcal Y;R)
 \le D_{\mathcal Y}+B(f,g+\mathbf u)
                         -\langle A,\mathbf u\rangle
 =B(f,g)+\int_*G\min(u,(f-g)_+)
\]
by \eqref{arraydefect}. This is exactly the lower
bound. Interchanging the coordinate system gives the result at $t$.

For $s\ne r,t$ take $R$ at $s$ and both $Q_r,Q_t$.
The same comparison yields
\[
 I_s(\mathcal Y;R)\le D_{\mathcal Y}
       +B(f+\mathbf u,g+\mathbf u)-2\langle A,\mathbf u\rangle
       =B(f,g).
\]
The opposite bound is \eqref{shiftjet} at zero.
Finally use the first limit of \eqref{slopespair}
to obtain the evaluation pairing. This last deduction
does not assign an $\mathbb F_p$ direction to an
evaluation point outside the prime field.
\end{proof}

In particular, for $s\ne r,t$ the jet maps of
\eqref{familytransport} preserve the distance between
$\mathcal Y$ and the constant family $\underline R$
at every length. Indeed the two extreme pairings
in the proof of \eqref{jetsumcontact} agree. This
gives equality for their normalized jets before
passing to any limit in the length.

\Needspace{4\baselineskip}\proofstep{Different arrays at different nodes}
The common weight functions in the arithmetic application allow
a more general conclusion. We state the conditions on
the sums of the entries. Individual tests may fail
to interlace and their chosen lifts can matter before
interpolation.

\begin{theorem}[Different arrays at the prescribed nodes]\label{nodearrays}
Let $p\ge7$, $k=|\mathcal M|\ge3$ and
$\mathcal M\subseteq\mathbb P^1(\mathbb F_p)$.
At each $v\in\mathcal M$ fix a basis $(L_v,L'_v)$
over $\Z/p^n\Z$ with first direction $v$. Use bounded
nonnegative arrays $f_v,g_v$, each decreasing in the
digit index, and the same independent term $y$ as in
Section~\ref{varydigit}. Put
\[
 z_v=Z(f_v;L_v)\boxplus Z(g_v;L'_v)\boxplus y .
\]
Form the following arrays pointwise, writing $u$ for
the scalar variable at every digit,
\[
 \begin{aligned}
 d_v&=f_v-g_v,\qquad P=\sum_v(d_v-u)_+ ,\\
 B&=\sum_v f_v-P,\qquad E=\sum_v g_v+P,\\
 \delta&=B-E=\sum_v\big(u-|d_v-u|\big).
 \end{aligned}
\]
Suppose almost everywhere, in each digit $i$,
\begin{equation}\label{totalgap}
 E_i\ge B_{i+1},\qquad
 \text{either all }d_{v,i}=0\quad\text{or}\quad\delta_i\ge2u ,
 \qquad B_n=0 .
\end{equation}

Write $h=u1_{\delta>0}$, $A=B-h$, $C=E+h$, $G=A-C$.
Then $\mathcal B(z)$ equals the interpolation on the
full line of $q_0=p+1$ points with the \emph{same}
arrays $B/q_0,E/q_0$ and background $ky/q_0$ at each
point. In particular
\begin{align}
     \mathcal B(z)_s&=Z_s(A,C)\boxplus ky
                    &&(s\in\mathbb P^1(\mathbb F_p)),\notag\\
     D_{\mathcal B(z)}&=\int_*uG .\label{varyingout}
\end{align}
The full family, including all of its jets, is independent
of the lifts in these data.
\end{theorem}
\begin{proof}
Since $\delta_i\le k u\le q_0u$, the two reference
arrays satisfy all conditions of Section~\ref{varydigit}.

In fact $B_i\ge E_i\ge B_{i+1}$ and the nonzero
difference divided by $q_0$ is in $[2u/q_0,u]$.
Let $Y$ be the reference interpolation. By
\eqref{upperdigits} with equality, the evaluation
formula there and \eqref{arraydefect},
\[
      Y_s=Z_s(A,C)\boxplus ky,\quad
      \|Y\|^2=\langle A,A\rangle+\langle C,C\rangle
                 +k^2|y|^2,\quad D_Y=\int_* uG.
\]

First use $Y$ as test family in the original problem.
We have $[Y,\underline y]=k|y|^2$ by the constant test
and evaluation. Therefore \eqref{unorderedformula}
and \eqref{shiftjet} give
\[
 \begin{aligned}
 \mathcal L_z(Y)
 &\ge \sum_v(\langle A,f_v\rangle+\langle C,g_v\rangle)
                        -\int_* GP+k^2|y|^2-D_Y\\
 &=\langle A,B\rangle+\langle C,E\rangle
                         +k^2|y|^2-\int_*uG
   =\|Y\|^2 .
 \end{aligned}
\]
For the last step $hG=uG$. It remains to bound the
norm of $\mathcal B(z)$ from above.

Use the ordinary grading on the active digits.
Each test goes to its own digit expression by
\eqref{weightedcarry}, including when $g_{v,i}>f_{v,i}$.
The two linear forms of the reduced basis are independent.
As in \eqref{upperdigits}, the other digits and $y$
are backgrounds. Fix one digit on a cell where all
ratios $f_{v,i}/u,g_{v,i}/u$ are constant. If all
differences vanish, the equal pairs translate and
the assertion follows. Otherwise put
$\omega_v=d_{v,i}/u$, and let $w_v$ be $v$ for
$\omega_v\ge0$ and the second direction at $v$
for $\omega_v<0$. The centered data have magnitudes
$|\omega_v|$ and directions $w_v$.

We verify the scalar calculation with these target lines.
In \eqref{scored} use $l_{w_v}$ at $v$ and let the
order be that of the transverse coordinate to this
line. The same primitive vector computation gives
the displayed degree there. The determinant proof of
Lemma~\ref{scoreuniq} uses the same line for the two
maps at each point, so is unchanged. Existence of a
map of nonnegative score for even weights likewise
uses only the number of linear conditions.

The proof
of Proposition~\ref{ranktwocalc} uses a basis with
first line $l_{w_v}$ in the local lattice and keeps
the base point $v$ in its polynomial equations. This
gives the same evaluation rule for the new scores.
In the bounded actions of Section~\ref{slbuild} this change
uses only the already available directions, with
the same invariant backgrounds. The coefficient
calculation for \eqref{reprlimit} thus applies also
when some target lines coincide.

For $q=p^j$, take weights $2\lfloor q|\omega_v|/2\rfloor$.
The map $x\mapsto x^q$ has order $q$ at $v$ relative
to $w_v=v$ and order zero otherwise. Its normalized
score tends to
\[
 \sum_{\omega_v\ge0}(2\min(1,\omega_v)-\omega_v)
                 -\sum_{\omega_v<0}|\omega_v|-2
       =\delta_i/u-2 .
\]
If this is positive the maximizer is precisely that
map for all large $j$. If it is zero the normalized
maximum tends to zero too, since every distinct map
has score at most the negative of the displayed map's
score before normalization. In the first case the
output direction at a rational point $s$ is $s$.
In the second there is no directional term. Restoring
the equal pair gives a sum of the two weights
$\sum_v(f_{v,i}+g_{v,i})=A_i+C_i$ and difference
$\delta_i-2u=G_i$.

For general weight functions take simple approximations by
attained vectors of ratios, separating the zero
strata and the signs of $d_{v,i}$. This keeps
\eqref{totalgap} and all basis directions. Use
\eqref{bginterp} on the cells as in \eqref{probeout},
then pass by metric continuity. The graded norm is
therefore exactly $\|Y\|$. By \eqref{weakinterpol}
and Lemma~\ref{crossfamily},
\[
 \|\mathcal B(z)\|\le\|Y\|,\qquad
               [Y,\mathcal B(z)]\ge\mathcal L_z(Y)\ge\|Y\|^2 .
\]
Thus the distance is zero. This proves the equality
of families, without deducing it from evaluation at
finitely many points.
\end{proof}

For example on one digit take six nodes and the
six differences
\[
      (d_v)_v=u(1,1,1,1,3/2,-1),
      \qquad f_v=(d_v)_+,\quad g_v=(-d_v)_+ .
\]
Then $P=u/2$, $B=5u$, $E=3u/2$ and $\delta=7u/2$.
The two output weights at any rational direction
are $4u,5u/2$. The reversed datum may use any
complement to its first direction.

\begin{corollary}[Interlacing of the output arrays]\label{totalcut}
In Theorem~\ref{nodearrays} retain the condition on
$\delta_i$ but replace $E_i\ge B_{i+1}$ by
\begin{equation}\label{outputinterlace}
          C_i-\frac{G_i}{p-1}
            \ge A_{i+1}+\frac{G_{i+1}}{p-1}
                  \quad(0\le i<n),
 \qquad A_n=G_n=0 .
\end{equation}
Then \eqref{varyingout} and the independence of the
family from the lifts still hold.
\end{corollary}
\begin{proof}
The former condition implies \eqref{outputinterlace}
since $0\le G_i\le(p-1)h_i$.

For the new condition
put
\[
   B'=A+G/(p-1),\qquad D'=C-G/(p-1).
\]
These arrays interlace, and with $\epsilon=1/(p+1)$
we have
\[
 B'-\epsilon(B'-D')=A,\qquad D'+\epsilon(B'-D')=C.
\]
Take $J=J(B',D')$ from
Proposition~\ref{spareexact} with $K=p+1$. Then
\[
 J_s=Z_s(A,C),\qquad D_J=\int_*uG,\qquad
 I_v(J;Z_v(f,g))=\langle A,f\rangle+\langle C,g\rangle
                       -\int_*G(f-g-u)_+ .
\]
Replace $Y$ by $J\boxplus\underline{ky}$ in the
proof of Theorem~\ref{nodearrays}. Indeed $J$ pairs
to zero with $\underline y$ by its construction from
the individual blocks.

The lower bound follows for
each block from the constant test and independence,
and the upper bound by evaluation. Thus evaluation
preserves this sum and the squared norms add.
By \eqref{jetsumcontact} the jet at the full test
is at least the sum of the two jet values. For
the $J$ term discard $y$ by \eqref{shiftjet}. The
constant term gives $k|y|^2$. The defect is at most
$D_J$. The same lower bound on the objective follows.

The graded upper bound used only the condition on
$\delta_i$. This again forces equality of the
families. The objective attains the squared norm,
so the upper bound on the defect must also be exact.
\end{proof}

\proofstep{Varying the two linear forms also at the prescribed points}
Under either \eqref{totalgap} or \eqref{outputinterlace}
with the stated condition on $\delta_i$, the identities
\eqref{carryalljets} hold with $\mathcal Y=\mathcal B(z)$
and $\mathcal Y'=\mathcal B(\Psi z)$ for the varying
list itself. In fact \eqref{cellmapdegree} still
applies on each graded cell with target lines $w_v$
as in Theorem~\ref{nodearrays}. Its proof uses the
coordinate system of $w_v$ at $v$ and the same primitive column
at the test point.

The positive score is again
attained by $X\mapsto X^q$, of normalized degree one.

When $\delta_i=2u$, no choice of an eventual maximizing
direction is needed. For the actual maximizing map $F_q$
the nonnegative score gives $2\deg F_q\le\sum_v a_{v,q}$,
where $a_{v,q}=2\lfloor q|\omega_v|/2\rfloor$.
Thus $\deg F_q/q$ is bounded and its product with the
normalized score tends to zero. The contact expression is
bounded by the test weight in absolute value.
The common term contributes zero defect, so
$D_{\mathcal Y'}=\int_*uG=D_{\mathcal Y}$. As the
norms agree, Theorem~\ref{realjetbudget} gives the
assertion for all lengths. More precisely at a
prescribed point one has
\begin{equation}\label{overshootjet}
 (\mathcal Y_v,z_v)_0-I_v(\mathcal Y;z_v)
 =(\mathcal Y'_v,\Psi z_v)_0-I_v(\mathcal Y';\Psi z_v)
 =\int_*G(d_v-u)_+ .
\end{equation}

The first equality follows from \eqref{normjetequality}
and the equal ordinary pairings in the two coordinate systems.
For the second use \eqref{gradedarraytest} on the
target, with $(f,g)=(f_v,g_v)$. The same computation
uses only the sum, the gap and the maximizing map.
The extra term $y$ in the test contributes $k|y|^2$
on both sides by the final constant family. Thus
transport still holds when a prescribed test fails
to attain its evaluation pairing.

For strict improvement take two digits and three
directions. Give each direction the arrays
$f=(u,u)$ and $g=(u/2,0)$ except that the first
entry of $g$ is zero on two of the directions.
Then $E_0=u/2<B_1=3u$ and the second digit has
$A_1=2u$. To meet \eqref{outputinterlace} add
$u/2$ to both entries of the pair at digit zero
in each direction. Now $E_0=2u<B_1$, while
$C_0-A_1=u$ and $(G_0+G_1)/(p-1)=3u/(2(p-1))$.
The final boundary inequality holds since
$C_1=u$ and $G_1=u$.

\subsection{Refining the data of a jet}
\label{refinementjet}
\sectionopening{In this subsection, we deduce monotonicity of the jet under refinement from the conditional entropy bound \eqref{jetentropy}.}

One can keep the original uniform tuple in the proof of
\eqref{jetlow}. We first check positivity against an
observation on several copies. This is needed because
an observation chosen jointly on the copies need not
belong to the image of the original model.

Use \eqref{reptest} with a single column, repeated $q$
times with weights $q^{-1/2}$. On the generated residue
model this gives an embedding $D_q$ with
\begin{equation}\label{repeatobs}
 D_q[Z]=q^{-1/2}[Z_1,\ldots,Z_q] .
\end{equation}
Here an entire finite experiment is copied, including
all dependencies. Indeed use disjoint copies of all
coordinates, initially on finite boxes. The substitutions
agree upon enlargement, by the zero extension rule.
Equation~\eqref{replicasteps} and the argument following
it give preservation of ranks of presentations on any
finite list. Extend by continuity in each power.

This
also proves equivariance for a permutation of the source
applied diagonally on the $q$ copies. Integral
interpolation and the finite jets commute with this
embedding by the finite equations and directed limits
of Section~\ref{commonheight}. Thus the pairing of families
and $I_s$ are preserved, first at each level by
Section~\ref{variation}, then by \eqref{fourjet} in the
completion. In \eqref{repeatobs} the product is a
single observation by independence.

In the next lemma and proposition the source flags belong
to the model generated by the signed observations, completed
in each power. All the digit arrays used below belong to
this model by their construction. No such restriction to
the image of $D_q$ is imposed on a finite observation of the
copied experiment.

\begin{lemma}[Nonnegative pairings after repetition]\label{repeatshear}
Suppose $x(E)$ is equivariant on uniform observations
of a finite abelian group, has zero invariant projection
and satisfies $x\preceq x$. For every finite observation
$H$ on the copied boxes, allowing extra independent
coordinates,
\[
                      (D_q x(E),[H])_0\ge0.
\]
\end{lemma}
\begin{proof}
Put $X=D_qx(E)$. Realize fresh independent uniforms
$B_j$ on single coordinates of the source, outside
the blocks for $E$ and $H$, and put $Y_j=D_qx(B_j)$.

For each $j$,
\[
                 (Y_j,[H])_0=(D_qx(E+B_j),[H])_0=0 .
\]
For the first equality to zero approximate $x(B_j)$
by flags on finite expressions avoiding the whole
source block used by $H$. To do so move that block
in a finite approximation to fresh coordinates by a
permutation fixing $B_j$. After copying, use
\eqref{oneprod} with the original observation $[H]$
on one side, then take limits. For the other equality
translate $B_j$ by $E$ diagonally. This fixes $H$.

We also have $(Y_j,X)_0=0$ by \eqref{zerolocal} in
the source. The number $(Y_j,X\boxplus[H])_0$ is
nonnegative and independent of $j$, by superadditivity
and permutation of the fresh coordinates. It is zero
since
\[
 \left|\mathop{\boxplus}_{j=1}^r Y_j\right|
         =\sqrt r\,|x(B_1)|,\qquad
 r(Y_1,X\boxplus[H])_0
   \le \sqrt r\,|x(B_1)|\,|X\boxplus[H]| .
\]
The norm identity holds before copying by the independent
product. We now have equality at the midpoint of
$X,[H]$ in the comparison from $Y_1$. The equality
on the other sides proved in Section~\ref{shearorder} gives
\[
 (X,[H])_0=(X\boxplus Y_1,[H])_0
          =(D_qx(E+B_1)\boxplus Y_1,[H])_0\ge0 .
\]
Only the shear in the source was used.
\end{proof}

\Needspace{8\baselineskip}

\begin{proposition}[Refinement of the observation]\label{jetrefine}
Let $\mathcal B$ interpolate finitely many data, each of
the form $x_i(E_i)$ as in Lemma~\ref{repeatshear}, or a
finite parenthesized sum of such data with nonnegative
coefficients. For arbitrary finite observations $Z,V$,
any point $s$ and $t\ge0$,
\begin{equation}\label{jetentropy}
 I_s(\mathcal B;t[Z])\ge I_s(\mathcal B;t[V])
                  -t\|\mathcal B\|\sqrt{\mathsf H(V\mid Z)} .
\end{equation}

In particular the jet is increasing under refinement
of the observation. Neither uniformity of the refining
observation nor independence of the inputs at distinct
nodes is required.
\end{proposition}
\begin{proof}
Suppose first that $Z$ determines $V$. Put
$h=\mathsf H(Z\mid V)$ and use a superscript $(q)$
for a tuple of independent repetitions. If $h=0$ the
partitions agree. For $h>0$ set
$M=\lfloor\exp(qh)\rfloor$.

We claim that one can
choose $H$ uniform on $M$ letters, independent of
$V^{(q)}$, with
\begin{equation}\label{conditionalcoding}
 d\big([Z^{(q)}],[V^{(q)},H]\big)
 \le 2\sqrt{2\log 2+\sigma\sqrt q/2},\qquad
 \sigma^2=\operatorname{Var}(-\log\Pr(Z\mid V)).
\end{equation}
Here the logarithm uses the mass at the realized
letter. At each value of $V^{(q)}$ place the conditional
atoms of $Z^{(q)}$ on consecutive intervals in $[0,1)$.
Use a uniform point in the indicated atom to select
one of $M$ equal bins, with index $H$. This requires
only one finite independent coordinate, since the
conditional probabilities and bin endpoints are
rational.

For an atom of conditional mass $p_0$ put $x=Mp_0$.
In every coupling with $H$ uniform in the fibre,
each bin has conditional probability at most $1/x$
given the atom. Thus the entropy on that atom is
at least $(\log x)_+$. For our construction it is
at most $(\log x)_++\log 2$. Indeed this is clear
for at most two occupied bins. Otherwise there are
$j\ge1$ whole bins and two end pieces of lengths
$u,v\in[0,1]$ in bin units, $x=j+u+v$.

The entropy is
\[
 \log x+\frac{u\log(1/u)+v\log(1/v)}{x}
 \le\log x+\frac{(u+v)\log 2+1/e}{x}
 \le\log x+\log 2
\]
by $\sup_{u>0} u\log(1/(2u))=1/(2e)$.
Put $S_q=-\log\Pr(Z^{(q)}\mid V^{(q)})$.
Since $V^{(q)}$ is known from $Z^{(q)}$,
\begin{align}
 \mathbb E(\log M-S_q)_+
  &\le u_q:=\mathsf H(H\mid Z^{(q)})
  \le \mathbb E(\log M-S_q)_++\log 2,\label{binexcess}\\
 \mathsf H(Z^{(q)}\mid V^{(q)},H)&=qh-\log M+u_q .\notag
\end{align}
Now $0\le qh-\log M\le\log 2$ and
$\mathbb E(qh-S_q)_+=\frac12\mathbb E|S_q-qh|
\le\sigma\sqrt q/2$ by independence.
Passing through the joint observation bounds the
distance by $\sqrt{u_q}+\sqrt{qh-\log M+u_q}$,
proving \eqref{conditionalcoding}.

By Lemma~\ref{repeatshear} and superadditivity, every
copied datum pairs nonnegatively with $[H]$. The
constant-family test of Lemma~\ref{crossfamily} gives
$[D_q\mathcal B,\underline{[H]}]\ge0$. With $r=t/\sqrt q$,
\eqref{fourjet}, \eqref{repeatobs} and \eqref{shiftjet}
therefore give
\[
 \begin{aligned}
 I_s(\mathcal B;t[Z])
   &= I_s(D_q\mathcal B;r[V^{(q)}]\boxplus r[H])+o(1)\\
   &\ge I_s(D_q\mathcal B;r[V^{(q)}])+o(1)
    = I_s(\mathcal B;t[V])+o(1).
 \end{aligned}
\]
The error is bounded by $r\|\mathcal B\|$ times
the distance in \eqref{conditionalcoding}. Let
$q\to\infty$. For general $Z,V$ use this result
for $(Z,V)$ over $V$, followed by \eqref{fourjet}
with the zero family as the second family and
$d([Z,V],[Z])^2=\mathsf H(V\mid Z)$.
\end{proof}

Apply the proposition to $\mathcal B=\mathcal Y$ in
Input~\ref{resinterp}, taking
$V=(L,(e_\alpha)_{\alpha\in A})$ in the basis at $s$.
Each datum satisfies the hypotheses by
\eqref{arrayshear} and the independent product rule.
By \eqref{exactextralower} with the exactly observed
tuple $V$, in the notation of Section~\ref{secondprime},
\[
 I_s(\mathcal Y;t[V])\ge K L_A(t)+
         \int_* u1_{d>0}\big(t-2\min(t,u)\big)
                      \ge K L_A(t)-U^2T .
\]
Indeed on this support $u\le U$ and $t\le U$,
and $n\log p\le T$. With the actual test $t[Z]$
apply \eqref{jetentropy} before the variational
comparison.

Insert the new point $s\notin\mathcal N$ with test zero in
the original list. The lower inequality of
Proposition~\ref{intervar} gives
\[
 \frac{\|\mathcal Y^+\|^2-\|\mathcal Y\|^2}{2}
 \ge I_s(\mathcal Y;t[Z])+\tfrac12d_*(\mathcal Y^+,\mathcal Y)^2,
\]
since the two objectives on $\mathcal Y$ differ by precisely
this jet.

This gives
\begin{equation}\label{recoveryextra}
 \frac{\|\mathcal Y^+\|^2-\|\mathcal Y\|^2}2
 \ \ge\ K L_A(t)-U^2T
       -t\|\mathcal Y\|\sqrt{\mathsf H(V\mid Z)} .
\end{equation}
If each entry can be read with error $\le T^{-900}$,
the joint error is at most $T^{-899}$ and the log
cardinality of $V$ is at most $T^2$. Thus
\[
 \mathsf H(V\mid Z)\le h_2(T^{-899})+T^{-897},
 \qquad
 t\|\mathcal Y\|\sqrt{\mathsf H(V\mid Z)}=o(U^2T)
\]
by \eqref{curvenorm} and $K=\lceil T^{60}\rceil$.
This supplies the estimate for both endpoints in
Section~\ref{secondprime} on the unchanged tuple, including
when the test is read from a nonuniform alphabet.

\Needspace{4\baselineskip}\proofstep{A conditional entropy bound for the jet}
For observations $E,V$ of the same finite uniform
experiment write
\[
          I(E;V)=H(V)-H(V\mid E).
\]
The following upper bounds use the same joint law as
the test, allowing arbitrary dependence. In contrast
with \eqref{conditionalcoding}, the extra uniform
observation will be approximately readable from $V$
alone, with exact independence from $E$.

\begin{lemma}[Independent observations and conditional entropy]\label{hashobservation}
For $q$ independent repetitions there is a uniform $R$
independent of $E^{(q)}$, on a finite extension, with
\[
 H(R)=qH(V\mid E)+o(q),\qquad
                  H(R\mid V^{(q)})=o(q).
\]
\end{lemma}
\begin{proof}
Put $h=H(V\mid E)$. For random binning at a fixed rate below
$h$, see the one-variable case of \cite[Theorem~1]{yassaee}.
Here the rate tends to $h$ and a coupling gives exact independence.
If $h=0$, take $R$ constant.
Otherwise let $M=\lfloor\exp(qh-2q^{2/3})\rfloor$
for large $q$. Assign each value of $V^{(q)}$ to a
uniform bin in $\{1,\ldots,M\}$, independently
across values and using one assignment on all
fibres of $E^{(q)}$. In a fibre $e$ write $b_v$
for the conditional probabilities, and set aside
the entries larger than $\eta=\exp(-qh+q^{2/3})$.
Write $\delta_e$ for their total mass.
For $X=-\log\Pr(V=v\mid E=e)$
evaluated at $(v,e)=(V,E)$ we have $\mathbb E X=h$ and
$\operatorname{Var} X<\infty$. For independent copies $X_i$,
\[
 \mathbb E\delta_e=\Pr\left(\sum_{i=1}^q X_i<qh-q^{2/3}\right)
 \le q^{-1/3}\operatorname{Var} X .
\]

In each bin the retained mass has mean
$(1-\delta_e)/M$ and variance at most
$\sum_{b_v\le\eta} b_v^2/M\le\eta/M$.
Thus the expected total variation distance to the
uniform law in this fibre is at most
\[
                  \delta_e+\tfrac12\sqrt{M\eta}.
\]
Averaging over $e$ fixes one assignment with mean
distance $\epsilon=o(1)$. Write $B$ for the assigned bin.
In each fibre couple $B$ maximally to the uniform law
by retaining the common mass and coupling the
remainders~\cite[Proposition~4.7]{levin}. This realizes a uniform $R$ with conditional
law independent of $e$, disagreeing with the assigned
bin with probability $\epsilon$. All tables are
rational and one extra finite uniform coordinate suffices.
Since $B$ is a function of $V^{(q)}$, Fano's
inequality~\cite[Theorem~2.10.1]{cover} gives
\[
 H(R\mid V^{(q)})\le H(R\mid B)
 \le h_2(\epsilon)+\epsilon\log M=o(q).
\]
\end{proof}

\begin{theorem}[Mutual information bound for a pair of flags]\label{obscap}
For any two finite observations the original flags satisfy
\[
 0\le([E],[V])_0\le I(E;V),\qquad
 d([E],[V])^2\ge H(E\mid V)+H(V\mid E).
\]
The bounds on the pairing are attained for independent
observations and the upper one is attained on nested
partitions. The assertions hold in the generated residue
space and for the original rational flags.
\end{theorem}
\begin{proof}
First $0\le([E],[V])_0\le H(V)$.
For uniform $V$ use \eqref{scalaranyobs} with the full
observation on a cyclic group, which satisfies the
self-shear. In general replace $[V^{(q)}]$ by the
uniform initial segment of Lemma~\ref{uniformchain}. The error
in pairing with $[E^{(q)}]$ is $O(q^{3/4})$ by
Cauchy--Schwarz for differences. The original pairing
is multiplied by $q$ on joint repetitions by
\eqref{signedmetric}, so division proves the claim.

Take $R$ from Lemma~\ref{hashobservation}. Write
$E'=E^{(q)},V'=V^{(q)}$. Independence, superadditivity
and the bound just proved give
\[
 qH(V)\ge ([E',R],[V'])_0
      \ge q([E],[V])_0+([R],[V'])_0 .
\]
The last pairing differs from $([R],[V',R])_0=H(R)$
by at most $\sqrt{H(R)H(R\mid V')}=o(q)$.
Divide by $q$ and let $q$ increase. Polarization gives
the distance inequality. The equality cases follow
from the disjoint product and the common chain laws.
The pair laws at reduction are unchanged by
\eqref{twogridpure}.
\end{proof}

\begin{theorem}[Mutual information bound for a jet]\label{arrayinfo}
Suppose $\mathcal B$ is as in Proposition~\ref{jetrefine},
and its evaluation at $s$ is a sum $X$ of digit arrays
$a$ on the independent uniform coordinates of $E$ as
in Section~\ref{singlevarproof}. Write $\|\cdot\|_2$ for the sum
of squares integrated against $\dd u/u$ over all digits
and coordinates, followed by the square root. Then
for $t\ge0$ and any finite observation $V$, putting
$J=I(E;V)$, we have
\[
 0\le I_s(\mathcal B;t[V])\le t(X,[V])_0
 \le t\inf_{c\ge0}
      \left\{cJ+\sqrt J\,\|(a-c)_+\|_2\right\}.
\]

In particular if $V$ is independent of the full input
to the evaluation, the jet is zero even when $V$ is
dependent on other data of the family.
\end{theorem}
\begin{proof}
The first two inequalities follow from \eqref{jetentropy}
with the trivial observation as the lower test, and
\eqref{twoev}. For the last one take $q$ copies of the
whole experiment. Write $X_q$ for the sum of the copied
evaluations, $Y_q$ for the corresponding sum with entries
$\min(a,c)$.

Then
\[
  q(X,[V])_0\le (X_q,[V'])_0,\qquad
  d(X_q,Y_q)^2=q\|(a-c)_+\|_2^2
\]
by superadditivity, independence off the diagonal and
\eqref{zgram} with the product rule. Here $E',V'$ are
as in Theorem~\ref{obscap}. We also have
\[
              (Y_q,[V'])_0\le c([E'],[V'])_0\le cqJ .
\]
Indeed increase one array at a time to the constant
$c$. Use the proof of Lemma~\ref{arrayincrease} with
the whole remaining sum as $z$ and the fresh coordinate
independent of the full experiment, including $V'$.

The first shear uses the clipped array against the
constant one and the second uses the constant against
itself. All other coordinates remain independent of
the changed pair, and the last fresh term pairs to
zero against $[V']$ by independence. The constant
array on each coordinate is its full observation
times $c$ by \eqref{zgram}. Apply Theorem~\ref{obscap}
to the full tuple.

Use $R$ of Lemma~\ref{hashobservation} again.
Both $X_q,Y_q$ pair to zero with $[R]$ by independence
and zero invariant projection. The quadrilateral
estimate in the proof of \eqref{lipschitz} thus gives
\[
 |(X_q,[V'])_0-(Y_q,[V'])_0|
          \le d(X_q,Y_q)\,d([V'],[R]).
\]
Pass through $[V',R]$ to bound the last distance by
\[
 \sqrt{H(R\mid V')}+\sqrt{H(V'\mid R)}
     \le o(\sqrt q)+\sqrt{qJ+o(q)} .
\]
Divide by $q$, pass to the limit at fixed $c$ and
then take the infimum. This uses no equality of the
pairing with $[V']$ under repetition of a general
digit array.
\end{proof}

For instance in \eqref{recoveryextra} take $E$ to
be the whole independent coordinate system at $s$ and $a$ the
arrays of the actual evaluation, including the
factor $K$. For $t>0$ the test must satisfy
\[
 K L_A(t)-U^2T-t\|\mathcal Y\|\sqrt{H(V\mid Z)}
 \le t\inf_{c\ge0}\left\{
 cI(E;Z)+\sqrt{I(E;Z)}\,\|(a-c)_+\|_2\right\}.
\]
Here the left side bounds the jet itself from below
by the argument before \eqref{recoveryextra}, prior
to varying the objective.

\section{Projection formulas for the sampled weight functions}\label{sampleproj}
\sectionopening{In this section, we compute the projections of the sampled
weight functions required for the Galois sum in Section~\ref{galoisarray}.}

Write $\Gamma_a(E)=Z(a;E)$ on a uniform residue
modulo $p^n$, using the ordered arrays of
Section~\ref{singlevarproof}. The full observation is
$\Gamma_{\mathbf1}(E)$ by \eqref{zgram}. Thus
$0\le a\le S$ implies $\Gamma_a\preceq S[\,\cdot\,]$
by \eqref{arrayshear}. Equations \eqref{fullabsorb}
and \eqref{shearentropy} give \eqref{absorb} and
the distance bound of \eqref{resrules} at $S=1$.
Positivity follows from \eqref{shearpositive}.
For the opposite bound take the full product $I$ with
$W$ as subbox $J$. Then by \eqref{boxparallel},
\eqref{shearpositive} and \eqref{zgram},
\[
 (\Gamma_a(E),[W]^-)_{0}
 =(\Gamma_a(E),A_I^-\boxplus A_{I\setminus J})_0
 \ge-(\Gamma_a(E),A_I)_0=-|a|_1 .
\]
Indeed the last pairing is computed after completing $E$
to uniform coordinates on $I$ by matching its equal fibres.
This computes the full positive observation without changing
the original choice of $[W]^-$.

In particular if $E$ agrees with a function of $U$
outside probability $\nu$, then for $2\nu\le1/2$
\begin{equation}\label{samplefix}
 d(\Gamma_a(E),\Pi_U\Gamma_a(E))
 \le4S\sqrt{b(2\nu)+2\nu n\log p}.
\end{equation}
Every permutation preserving $U$ changes $E$ with
probability at most $2\nu$. Condition the difference
on the disagreement bit to bound its entropy.
Projection belongs to the closed convex hull of
the orbit, since projection onto that hull is fixed
and cannot increase distance to the orbit. This
proves the bound. One may sum it for a finite list
by contraction of addition and closure of the fixed
cone under addition.

For $q=\Pi_U x$ and any flag $w$ fixed over $U$,
nonexpansion gives $d(q,tw)^2\le d(x,tw)^2$ for $t>0$.
Thus
\[
 (x,w)_0-(q,w)_0\le
       \frac{\|x\|^2-\|q\|^2}{2t}.
\]
Letting $t\to\infty$ proves the asserted monotonicity,
in particular for the full observation $[U]$.

\subsection{Truncations, shears and changes of lift}
\sectionopening{In this subsection, we derive the truncation formulas \eqref{samplecap} and \eqref{samplecut} and estimate the effect of changing a lift.}

For independent uniform residues $E,F$ modulo $p^n$ and
$\theta\ge0$ put $b=a\wedge\theta$, $c=(a-\theta)_+$.
The projection formulas are
\begin{align}
 \Pi_E\big(\Gamma_a(E+F)\boxplus\theta[F]\big)
      &=\Gamma_b(E),\label{samplecap}\\
 \Pi_E\big(\Gamma_a(E)\boxplus\theta[E]^-\big)
      &=\Gamma_c(E).\label{samplecut}
\end{align}
In \eqref{samplecut} take $E$ to be a full coordinate
box, or transport the pair and the projection
together. The formulas hold also for lists on
independent coordinates with the same threshold
and the full product observation.

Choose $S\ge\max(\theta,\sup_i\|a_i\|_\infty)$.
We first compute the pairing with the retained observation
by grading, before projecting.
Put
\[
 X=\Gamma_a(E+F)\boxplus\theta[F],\qquad
 b=a\wedge\theta,\qquad c=(a-\theta)_+ .
\]
By \eqref{indregroup} in the independent coordinates
$E+F,F$, followed by \eqref{arrayshear},
\[
 X=(\Gamma_b(E)\boxplus\theta[F])
                      \boxplus\Gamma_c(E+F).
\]
Thus $(X,[E])_0\ge m(b)$ by \eqref{super} and independence.

For the reverse inequality grade by
$B_n(E)\boxplus B_n(F)$. This grading flag is unchanged
in the coordinates $E+F,F$, since the two initial blocks
of each length determine one another under the shear.
By the digit description in Section~\ref{singlevarproof}
and \eqref{weightedcarry}, the graded comparison is that
of the ordinary digit sums
\[
 D_a(\mathbf E+\mathbf F)\boxplus D_\theta(\mathbf F),
 \qquad [\mathbf E],
\]
where the bold letters are digit vectors and addition
in the first expression is digitwise. Indeed the
translation by $tB$ in \eqref{graddist} supplies the
weights $t(n-1-i)$ and the carries disappear for
$t\ge\max(\sup_i\|a_i\|_\infty,\theta)$. The ordinary
digit sums split along this grading and its digit
opposite, so their pairing is unchanged by grading.

Partition the scalar interval by all comparisons
$a_i\le\theta$. On each part keep the $E_i$ and
complete them by $F_i$ where $a_i\le\theta$, and by
$E_i+F_i$ otherwise. In the former case the scalar
shear replaces $E_i+F_i$ by $E_i$. In the latter it
replaces $F_i$ by $-E_i$ in the presence of $E_i+F_i$.
The sign has no effect. Thus the coefficient on $E_i$
is $b_i$ in either case. Lemma~\ref{cellbasis} permits
these choices independently on the parts. The pairing
with $[\mathbf E]$ is therefore $m(b)$. Since grading
can only increase pairings, $(X,[E])_0=m(b)$.

Put $x=\Gamma_b(E+F)\boxplus\theta[F]$,
$y=\Gamma_c(E+F)$ and $z=S[E]$. Since $X=x\boxplus y$,
the calculation gives $(x\boxplus y,z)_0=S m(b)$. Compute
$(x,y)_0$ on the independent coordinates $E+F,F$ and
$(x,z)_0$ on $E,F$, using
$x=\Gamma_b(E)\boxplus\theta[F]$. Since $bc=\theta c$
and $E+F$ is independent of $E$, we get
\[
 (x,y)_0=\theta m(c),\qquad (x,z)_0=S m(b),\qquad
 (y,z)_0=0 .
\]
As $c\le S$, the shear gives
$y\boxplus z=\Gamma_c(F)\boxplus S[E]$. Thus on $E,F$,
\[
 (x,y\boxplus z)_0=\theta m(c)+S m(b)=(x,y)_0+(x,z)_0.
\]
Thus $w=x\boxplus(y\boxplus z)$ and $w'=(x\boxplus y)\boxplus z$
have equal norm, and
\[
 (w',w)_0\ge(x,w)_0+(y,w)_0+(z,w)_0
 \ge |x|^2+2(x,y\boxplus z)_0+|y\boxplus z|^2=|w|^2 .
\]
Hence $w'=w$ before projecting. Thus
\[
 X\boxplus S[E]
   =(\Gamma_b(E)\boxplus S[E])\boxplus\Gamma_{c+\theta}(F),
\]
where $c+\theta$ is taken on the first $n$ entries.
For a finite list of independent pairs take the same $S$
throughout. The sums $X$ for different pairs are on
independent blocks. Each $X$ has zero invariant projection
by \eqref{indregroup} in the coordinates $E+F,F$, and
so does $X\boxplus S[E]$ by the displayed identity.
Indeed, write $X_i$ for the expression on pair $i$.
The three flags $X_i,S[E_i],X_i\boxplus S[E_i]$ have
zero invariant projection. By the argument following
\eqref{indregroup}, the same holds throughout the cone
generated by the first two. This cone is orthogonal to
the entire fixed cone of the remaining pairs. Applying
\eqref{conemetric} successively gives
\[
 \left(\mathop{\boxplus}_i X_i\right)\boxplus S[E]
      =\mathop{\boxplus}_i(X_i\boxplus S[E_i]),
 \qquad [E]=\mathop{\boxplus}_i[E_i].
\]
The same argument in the coordinates $E_i+F_i,F_i$
identifies the first sum with $X$ for the joint tuple.
The common coefficient $S$ permits translation along
the full retained observation even when the test does
not decompose into tests on individual coordinates.
In what follows $E,F$ may denote these lists.

For any $w$ fixed over $E$, use \eqref{super},
\eqref{indregroup} and \eqref{boxparallel} to obtain
\[
 \begin{aligned}
 (w,X)_0+S(w,[E])_0
   &\le (w,X\boxplus S[E])_0\\
   &=(w,\Gamma_b(E))_0+S(w,[E])_0 .
 \end{aligned}
\]
The $F$ term drops out by independence, and the
translation is along the full joint $E$ box. Hence
\[
 d(w,X)^2\ge\|X\|^2-\|\Gamma_b(E)\|^2
                    +d(w,\Gamma_b(E))^2 .
\]
At $w=\Gamma_b(E)$ equality follows from the first
decomposition of $X$ by superadditivity, since $E+F$
is independent of $E$. This proves \eqref{samplecap}
for the full fixed cone, including tests depending on
all retained coordinates. Together with \eqref{samplefix}
and Section~\ref{boxsplitres} this proves
Input~\ref{splittinggeometry}.

For \eqref{samplecut} choose fresh independent $F_i$
and use the opposite $N_i=[E+F_i]\boxplus[E,F_i]^-$
instead. It is obtained by a permutation preserving
$E$, so the projection is the same. Denote this
projection by $Q$. All inputs $y_i=\Gamma_a(E)
\boxplus\theta N_i$ pair with $Q$ to give $\|Q\|^2$.
By concavity their mean does so at least, whence
\[
        \|Q\|^2\le\|b_N\|^2
         \le\|\Gamma_c(E)\|^2+O(N^{-1})
\]
by \eqref{clipupper} and the digit metric.

On the
other hand by \eqref{boxparallel}
\[
 (\Gamma_c(E),y_i)_0
       =\langle c,a\rangle-\theta m(c)
       =\langle c,c\rangle .
\]
Pass to the projection and let $N\to\infty$.
This proves the second formula. The proof is
unchanged with any finite list, since the opposite
of the full list is used. This calculation identifies
the projection for the exact box. The approximation
of the projection by finite group averages is a
separate question.

For a list, index the scalar digits by the pairs $(j,i)$ of
residue and digit. Use the sum of the initial-block gradings
over $j$. The carry in coordinate $j$ depends only on earlier
digits of that coordinate. Thus the argument of
\eqref{clipupper} applies to this single list, with
$E+\sum_i F_i,F_1,\ldots,F_N$ taken in the product of the
digit groups. Writing $b_N$ for the mean of the $N$ translated flags, we obtain
\[
 \|b_N\|^2\le
 \sum_j\|(a^{(j)}-\theta)_+\|_2^2+
 \frac1N\sum_j\|(\theta-a^{(j)})_+\|_2^2 .
\]
Each norm sums only over the digits present in residue $j$.
The right hand side is the squared norm of the comparison
mean in the common flat.

\Needspace{4\baselineskip}\proofstep{The shear by one power of the prime}
Here $U,V$ are uniform independent modulo $p^{n+1}$.
Take decreasing arrays $a,c$ of length $n+1$ with
$c_n=0$ and $a_{i+1}\ge c_i$ for $0\le i<n$.
Define
\[
 \begin{gathered}
 x_j=\Gamma_a(U+jpV)\boxplus\Gamma_c(V)\quad(j=0,1),
 \qquad d_i=(a_{i+1}+c_i)/2,\\
 A=(a_0,d_0,\ldots,d_{n-1}),\qquad D=(d_0,\ldots,d_{n-1},0).
 \end{gathered}
\]
The assertion in part two of Input~\ref{coupleinput} is
\begin{equation}\label{offsetmidpoint}
      \operatorname{mid}(x_0,x_1)=\Gamma_A(U)\boxplus\Gamma_D(V).
\end{equation}

The candidate $z$ on the right is unchanged by
$U\mapsto U+pV$ by \eqref{arrayshear}. Hence
\[
        d(x_0,z)^2=d(x_1,z)^2=
                \frac12\sum_{i<n}\|a_{i+1}-c_i\|_2^2 .
\]
For the reverse distance estimate use the grading
\[
                  B_{n+1}(U)\boxplus B_n(V_{<n}).
\]
The last digit of $V$ is unused. This grading gives
equal weights to $U_{i+1},V_i$. It is unchanged by
the shear, since it is the sum of the observations
of $(U_{<i+1},V_{<i})$ for $0\le i<n$.

Order the levels as $U_0$ followed by
$(U_{i+1},V_i)$ for $0\le i<n$, omitting $V_n$.
Their grading weights are $n,n-1,\ldots,0$.
Multiply these weights by $s$ larger than every entry
of $a,c$ and, if necessary, pad the first level by
one independent unused scalar. In each pair first use
the independent coordinates $(U_{i+1}+V_i,V_i)$.
The actual digit differs from the first of these by a
function of the preceding levels, since the preceding
changes are triangular bijections. Formula~\eqref{weightedcarry}
therefore removes these carries in the translated digit sums.
The padding term cancels by the independent product rule.
Passing to the grading limit leaves these same paired
coordinates, and \eqref{arraycross} applies on each pair.
The graded distance squared is consequently
\[
     \sum_{i<n}2\int_1^p (a_{i+1}(t)-c_i(t))^2\,\frac{\dd t}t
\]
Grading
is contracting, so $d(x_0,x_1)\ge2d(x_0,z)$.
The triangle inequality proves equality, yielding
\eqref{offsetmidpoint}. Independent extra coordinates
contribute their own midpoints by the product rule.

\Needspace{4\baselineskip}\proofstep{Pairings for arbitrary changes of lift}
One can allow unequal arrays in the two coordinate systems,
arbitrary valuation of the shear, and both orders
on the two entries. This gives an exact distance
before taking the midpoint. Use length $N$ and
extend every array by zero past the last digit.
Write
\[
 x_r(a,c)=\Gamma_a(U+rV)\boxplus\Gamma_c(V),\qquad
      h=\min(N,\operatorname{ord}_p r),
\]
where $U,V$ are independent uniforms modulo $p^N$.
Use $h=N$ for $r=0$. For $0\le i<N$ set
$e_i(a,c)=(a_{i+h}-c_i)_+$.

\begin{proposition}\label{mixedshear}
For any four decreasing bounded nonnegative arrays,
\begin{align}
 (x_0(a,c),x_r(b,d))_0
   &=\langle a,b\rangle+\langle c,d\rangle
                     -\langle e(a,c),e(b,d)\rangle,       \label{mixedliftgram}\\
 d(x_0(a,c),x_r(a,c))^2&=2\|e(a,c)\|_2^2 .                \label{mixedliftdistance}
\end{align}
For equal arrays in the two coordinate systems the midpoint
has the form $x_0(A,D)=x_r(A,D)$ where
\[
 A_j=a_j\ (j<h),\qquad
 A_{i+h}=a_{i+h}-\tfrac12 e_i(a,c)\ (i+h<N),
 \qquad D_i=c_i+\tfrac12 e_i(a,c).
\]
\end{proposition}
\begin{proof}
The case $r=0$ is immediate. First,
\begin{equation}\label{longshear}
        a_{i+h}\le c_i\quad\text{for all }i
            \quad\Longrightarrow\quad x_r(a,c)=x_0(a,c).
\end{equation}

For $h=0,1$ use \eqref{arrayshear}. Induct for
$r=p^h u$ with $h\ge2$, adding a fresh coordinate
$W$ with array $g_i=a_{i+1}$. The three-term sum
is fixed by
\[
       U\mapsto U+pW,\qquad W\mapsto W+p^{h-1}uV
\]
by the first step and the induction hypothesis.
Their commutator or its inverse adds $rV$ to $U$
with $W,V$ unchanged. Cancel the independent
$W$ component by \eqref{indregroup}.

We also need monotonicity. Against any local flag
$z$, the pairing $(z,x_r(b,d))_0$ is increasing in
each array for pointwise order. To see this for $b$,
write $L=U+rV$ and take $\beta\le b$ decreasing.
Use the argument of \eqref{jetdiscard} with the
constant family $\underline z$, $x=\Gamma_\beta$,
$R=\Gamma_b$ and $z'=\Gamma_d(V)$. Enlarge the
retained observation to include $L,V$ and a support
of $z$. For a fresh $F$, both $F$ and $L-F$ are
separately independent of the retained observation.
In particular both new $R$ terms pair to zero
with $z$. The two shears there therefore give
\begin{align*}
 (z,x_r(\beta,d))_0
 &\le (z,(x_r(\beta,d)\boxplus R(L-F))\boxplus R(F))_0\\
 &= (z,x_r(b,d)\boxplus (x(F)\boxplus R(F)))_0
   =(z,x_r(b,d))_0 .
\end{align*}
The last equality is the independent product. Exchange
the two coordinates in the coordinate system for the other assertion.

For the upper bound in \eqref{mixedliftgram} grade by
\[
              (B_N(U)\boxplus h[U])\boxplus B_N(V).
\]
Equivalently, it is the sum of the observations of
$(U_{<j},V_{<j-h})$ for $0\le j<N+h$, interpreting
initial segment lengths outside $[0,N]$ by clipping. This
description shows invariance under the shear.
The additional full shift of $U$ does not change
its digit comparison by \eqref{boxparallel}.
In order of decreasing grading weight the first
$h$ digits of $U$ occur alone, then the pairs
$(U_{i+h},V_i)$ and finally the last $h$ digits of
$V$ alone.

The change on a pair is
\[
           (U_{i+h},V_i)\mapsto
                  (U_{i+h}+\bar u V_i,V_i)
\]
up to a carry from earlier levels. Apply
\eqref{weightedcarry} with the missing entries at
the ends omitted, or pad with independent unused
digits of zero weight function and cancel their translations.
The two graded flags are therefore the stated
digit sums with these reduced changes.

On a pair write $\alpha=a_{i+h},\beta=b_{i+h}$,
$\gamma=c_i,\delta=d_i$. Its contribution is the
integral of
\[
       \alpha\beta+\gamma\delta
                     -(\alpha-\gamma)_+(\beta-\delta)_+ .
\]
Indeed if either first weight is at most the second,
that pair is unchanged by the shear on this spectral
set. Otherwise use \eqref{arraycross} in the two
different directions. Split the scalar interval by
these comparisons, using orthogonality of disjoint
weight functions as in Lemma~\ref{celldistance}. The
unpaired digits are unchanged. Grading increases
pairings, giving the desired upper bound.

For the reverse bound first take a common spectral
set $I$ and indicator arrays on initial segments of lengths
$j,k$ for the first coordinate system and $l,m$ for the second.
In units of $\int_I\dd t/t$ the upper bound is
\[
       \min(j,l)+\min(k,m)
                 -\big(\min(j,l)-h-\max(k,m)\big)_+ .
\]
When $k\le m$ reduce $l$ to $\min(l,m+h)$. This
only decreases the pairing by monotonicity. The
new second flag is unchanged by the shear by
\eqref{longshear}, so the reduced pairing equals
$\min(j,l,m+h)+k$, exactly the upper bound.
When $m<k$ reduce $j$ to $\min(j,k+h)$ and use
the second coordinate system for both. This gives the same
conclusion. Null spectral sets contribute zero.

Round all four arrays down with the same mesh.
For each positive mesh height take the two initial segment
lengths in each coordinate system. Use one partition of
the scalar interval by all four lengths at all heights
simultaneously. It is finite by boundedness. Within one coordinate system these indicators
sum with their mesh weights to the rounded flag.

Apply superadditivity to all pairs of terms. Distinct
cells contribute nonnegatively by \eqref{shearpositive}
on the two components. For a common cell use the
initial segment calculation at the two respective heights.
At fixed $i$ the total height with $i+h<j$ and
$i\ge k$ is exactly the positive difference of the
rounded entries there. The two height sums thus
give the product of the two positive differences,
and the two minimum terms give the ordinary array
pairings. Passing to the limit proves
\eqref{mixedliftgram}.

The distance follows by taking identical arrays.
The displayed $A,D$ decrease, since their changed
parts are the averages with the pointwise minimum
and maximum respectively. Also $A_{i+h}\le D_i$,
so \eqref{longshear} applies. The candidate has
squared distance $\|e(a,c)\|_2^2/2$ to each endpoint
in its own coordinate system. This proves the midpoint formula.
\end{proof}

\proofstep{Pairings over the same projective direction}
Consider two ordered pairs $a\ge c$, $b\ge d$ with the
same first direction modulo $p$. Complete the first
covector $U$ to a basis $(U,V)$. The other first covector
has the form $\alpha U+\beta V$ with $\alpha$ a unit and
$p\mid\beta$. By unit invariance and \eqref{arrayshear}
with $\lambda=0$ we may use $V$ as the second covector
in both bases and take $r=\beta/\alpha$.
Thus the direct pairing $\langle a,b\rangle+\langle c,d\rangle$
holds precisely when
\[
 (a_{i+h}-c_i)_+(b_{i+h}-d_i)_+=0
 \quad\text{almost everywhere for each }0\le i<N-h .
\]
Indeed the correction in \eqref{mixedliftgram} is a sum of
integrals of these nonnegative products. For the direct
pairing to hold for every choice of lifts it suffices
to check $h=1$, by decrease of the arrays. This is also
necessary by taking $r=p$ when $N>1$, and the condition
is empty for $N=1$. In particular, taking identical
pairs in \eqref{mixedliftdistance}, the flag itself is
independent of the first lift precisely when
$a_{i+1}\le c_i$ almost everywhere for every $i<N-1$.

\proofstep{Two scalar tests for the distance}
For \eqref{mixedliftdistance} one can dispense with
the monotonicity argument and with the splitting over
spectral sets in the mixed pairing. We give this
calculation since the midpoint is used in the common
prime sample.

Take $r=p^h u$ with $h<N$ and $u$ a unit, and put
$e_i=(a_{i+h}-c_i)_+$, $D=\sum_i\|e_i\|_2^2$.
Use the same invariant grading as above, ordering
the digits of $U,V$ by weights $N-1-i+h,N-1-i$.
Add $t$ times this grading flag to both points.
Up to errors in distance tending to zero, the
translated points are the scalar digit sums $P,Q$
with carries omitted, by \eqref{weightedcarry}. At
the paired positions set
\[
 W_i=U_{i+h},\qquad W'_i=U_{i+h}+\bar u V_i,
 \qquad t_i=t(N-1-i),\qquad 0\le i<N-h .
\]

In $P$ use $W_i,V_i$ with weight functions $t_i+a_{i+h}$
and $t_i+c_i$. In $Q$ use $W'_i,V_i$ with these
same weight functions. All unpaired digit terms agree.
Take the tests
\[
 R=\mathop{\boxplus}_{i<N-h}X_{e_i}(W_i),\quad
 R'=\mathop{\boxplus}_{i<N-h}X_{e_i}(W'_i),\quad
 S=\mathop{\boxplus}_{i<N-h}X_{e_i}(V_i).
\]
No decrease in $i$ is needed for these scalar weight functions.
Each two of the three lists of arguments form
independent coordinates.

By invariance for equal weight functions
in each pair and the independent product rule,
\[
 R\boxplus R'=R\boxplus S=R'\boxplus S,\qquad
 d(R,R')^2=2D .
\]
Write $\alpha=\sum_i\langle t_i+a_{i+h},e_i\rangle$
and $\beta=\sum_i\langle t_i+c_i,e_i\rangle$ on the
paired indices. In the two respective coordinate systems
\[
 (P,R)_0=(Q,R')_0=\alpha,\qquad
 (P,R\boxplus R')_0=(Q,R\boxplus R')_0=\alpha+\beta .
\]
Hence $(P,R')_0,(Q,R)_0\le\beta$ by superadditivity.

The quadrilateral inequality now yields
\[
 4D=4(\alpha-\beta)
 \le 2\big((P,R)_0+(Q,R')_0-(P,R')_0-(Q,R)_0\big)
 \le d(P,Q)^2+2D .
\]
The bound is independent of $t$. Translation is
contracting, so letting $t\to\infty$ gives the lower
bound $2D$ in the original space. The upper bound
follows by going through the indicated midpoint
candidate, using only \eqref{longshear} and the
single-basis distances.

\proofstep{A common center for a family of lifts}
Fix $0\le h<N$ and let $r$ vary over a class
$C=r_0+p^h A_N$. Write $P_r=x_r(a,c)$ and put
$M=x_{r_0}(A,D')$, with $A,D'$ the two midpoint
arrays of Proposition~\ref{mixedshear} at depth $h$.
In the following formula $D=\sum_i\|e_i\|_2^2$ as
above. For every probability distribution $w$ on $C$
giving each class modulo $p^{h+1}$ mass at most $1/2$,
and every point $z$ in the original cone, we have
\begin{equation}\label{liftcenter}
 \max_{r\in C} d(z,P_r)^2
 \ \ge\ \sum_{r\in C}w_r d(z,P_r)^2
 \ \ge\ d(z,M)^2+D/2 .
\end{equation}
Both bounds are equalities at $z=M$. In particular
$M$ is independent of the distribution. It is also
the projection of any $P_r$ onto the fixed set of
the shears by multiples of $p^h$.

Indeed \eqref{longshear} gives $M=x_r(A,D')$ for
every $r\in C$. It has squared distance $D/2$ from
each $P_r$. If $r,s$ lie in different classes modulo
$p^{h+1}$, use the basis $(U+rV,V)$ and the change
$s-r$. Their midpoint is $M$. Divide the unit circle
into consecutive half-open intervals of lengths $w_r$,
keeping each class together. A uniform point and its
translate by $1/2$ give two samples of law $w$ in
different classes.

Apply the squared distance
inequality at their midpoint and integrate. This
proves \eqref{liftcenter}. For a fixed point of the
shears all distances on the left are equal, proving
the projection assertion by the same inequality.

There is a corresponding estimate for approximations
$Q_r$ to the flags on this class. Let $M'$ minimize
$\sum_r w_r d(z,Q_r)^2$. Such a point exists by
completeness, since the midpoint inequality makes
every minimizing sequence Cauchy. Then
\begin{equation}\label{liftcentererror}
           d(M,M')\le \sum_r w_r d(P_r,Q_r).
\end{equation}
Indeed along the segment from $M'$ to $M$ use the
squared distance inequality at fraction $\theta>0$,
subtract the minimum, divide by $\theta$ and let
$\theta\downarrow0$.

The increase of the objective
at $M$ is at least $d(M,M')^2$. Add \eqref{liftcenter}
at $M'$ with its value at $M$ subtracted. The
quadrilateral bound following \eqref{lipschitz} gives
\[
 \begin{aligned}2d(M,M')^2
 &\le \sum_r w_r\big(d(M,Q_r)^2-d(M',Q_r)^2
                  +d(M',P_r)^2-d(M,P_r)^2\big)\\
 &\le 2d(M,M')\sum_r w_r d(P_r,Q_r).\end{aligned}
\]
For $w=(\delta_r+\delta_s)/2$ with $r,s$ in distinct
classes, $M'$ is the midpoint of $Q_r,Q_s$. No average
of interpolation families or compatibility of their
gradings is used.

\subsection{Permutations and matching of complements}
\sectionopening{In this subsection, we use Lemma~\ref{matchedcomplements} to compare projections when two observations agree outside a set of small measure.}

For any $x$ fixed over a finite uniform box $U$ put
\[
             C_e^U(x)=\Pi_U(x\boxplus e[U]^-),\qquad e\ge0 .
\]
The choice of product coordinates on the complement
does not affect the result. Indeed two such choices
on finite refinements are related by a permutation
preserving $U$, and projection removes that permutation.
We claim that for $T=(U,K)$ with independent uniform
$K$,
\begin{equation}\label{cutextension}
                      C_e^T(x)=C_e^U(x).
\end{equation}

Take the opposites in a common coordinate system. Write
$y=x\boxplus e[U]^-$ and $y'=x\boxplus e[T]^-$.
Then $y=y'\boxplus e[K]$ by the splitting along
the full box of $T$. If $v$ is fixed over $T$,
\[
                   (y',v)_0\le(y,v)_0
\]
by positivity of $[K]$ against local flags. On
the cone fixed over $U$ equality holds, by
\eqref{boxparallel} on $U,T$ and
$([T],v)_0=([U],v)_0$ there. Now copy the $K$
coordinate of $v$ to disjoint fresh blocks, keeping
$U$ fixed. All these copies have the same pairing
with $y$, since renaming the complement alone fixes
the specified opposite.

By \eqref{forgetmean} and
concavity,
\[
 (y,v)_0\le(y,\Pi_U v)_0\le\|C_e^U(x)\|\|v\|.
\]
Consequently the maximum of
$2(y',v)_0-\|v\|^2$ over the $T$ cone is attained
at $C_e^U(x)$, which proves \eqref{cutextension}.
In applying \eqref{forgetmean} to $v$, transport
its value on the joint uniform alphabet to define
the equivariant function, using its stabilizer
property.

Any two finite supporting boxes can be enlarged to
one common box, on which each uniform observation
has equal fibres and admits an independent complement.
Thus we can write $C_e(x)$ without a superscript.
On a common box use contraction twice to get
\begin{equation}\label{cutlip}
                   d(C_e(x),C_e(x'))\le d(x,x').
\end{equation}
In particular \eqref{samplecut} holds for every
uniform residue list using this intrinsic operation.

\proofstep{Projection of all original signed weight functions}
The fixed cone in the definition of $C_e$ places
no condition on invariant projection. We remove that
condition from Theorem~\ref{signedclip}.

\begin{theorem}\label{fullsignedprojection}
Let $Y=\bar F_x$ be an original signed flag and
$Y_+=\bar F_{x_+}$ as in Theorem~\ref{signedclip}.
For any finite block $I$ containing the support of $x$,
\[
             \Pi_I Y=Y_+ .
\]
Consequently for every local flag $v$,
\[
 (Y,v)_0\le(Y_+,v)_0,\qquad
 d(Y,v)^2\ge d(Y,Y_+)^2+d(Y_+,v)^2 .
\]
\end{theorem}
\begin{proof}
Write $z=\Pi_I Y$. We first prove that two disjoint
copies $z_1,z_2$ have nonnegative pairing. The point
$z$ lies in the closed convex hull of the orbit of
$Y$ under permutations fixing $I$ as an observation.
Indeed projection of $z$ onto that hull is fixed and
cannot increase its distance to $Y$. Use uniqueness
of the fixed projection.

Approximate $z_1$ by a finite expression in geodesic
segments of orbit points. Each of these points is
an original signed partition filtration on a finite box, possibly
larger than the retained block. Choose the second
block disjoint from the entire finite list of supports.

This does not change $(z_1,z_2)_0$, by renaming off
the first block, since the projected flags are
fixed over their respective blocks. Each orbit point
used pairs to zero with $z_2$ by
Lemma~\ref{disjointremote} and its zero invariant
projection. Concavity of the pairing in the first
variable gives nonnegativity for the approximant.
Pass to the limit, using the common bound $\|z_2\|=\|z\|$.
In particular $d(z_1,z_2)^2\le2\|z\|^2$.

Take $q$ disjoint copies of the block, with $Y_i,z_i$
the respective flags and $Y^{(q)}$ the signed sum of
the $Y_i$. Put $P=\Pi_0 z$ and let $b_q$ be the mean
of the $z_i$. Its inputs are equivariant on uniform
copies of the block since $z$ is fixed over $I$.
Apply Lemma~\ref{freshbound} with the common observation trivial.
\[
           d(b_q,P)\le\|z\|/\sqrt q .
\]
Here and below the mean uses the projected points.
The signed flags themselves need not be fixed over
their blocks.

For each $j$, $(z_i,Y_j)_0=0$ if $i\ne j$ by
Lemma~\ref{disjointremote}, and $(z_j,Y_j)_0=\|z\|^2$
by minimizing on the ray. Applying the variance
inequality for the mean to each $Y_j$ gives
\[
 (b_q,Y^{(q)})_0\ge\sum_j(b_q,Y_j)_0
       \ge q^{-1}\sum_{i,j}(z_i,Y_j)_0=\|z\|^2 .
\]
Indeed if $b$ minimizes $\sum_i w_i d(z_i,b)^2$, minimization
on its ray gives $\sum_iw_i(z_i,b)_0=\|b\|^2$, also for $b=0$.
Expanding the variance inequality at $v$ therefore yields
$(b,v)_0\ge\sum_i w_i(z_i,v)_0$.

Use the single coordinate system $W,W_+,B$ of the proof of
Theorem~\ref{signedclip} for $Y^{(q)}$ and its clipped
sum $Y_+^{(q)}$. The mean $b_q$ is local, being fixed
over the union of the blocks. Thus $(b_q,B)_0\ge0$
by \eqref{shearpositive} on each uniform letter, giving
$(b_q,W)_0\le(b_q,W_+)_0$.

All four flags $Y^{(q)},W,Y_+^{(q)},W_+$ pair to
zero with $P$ by Lemma~\ref{disjointremote}. Hence
the total error in transferring the last inequality
is at most
\[
 d(b_q,P)\big(d(Y^{(q)},W)+d(Y_+^{(q)},W_+)\big)
                      =O_{x,I,z}(q^{-1/4})
\]
by the quadrilateral estimate of \eqref{lipschitz}.
In particular no decay of $\|b_q\|$ is required.
It follows that
\[
 \|z\|^2\le (b_q,Y_+^{(q)})_0+o(1)
    \le d(b_q,P)\sqrt q\,\|Y_+\|+o(1).
\]
Thus $\|z\|\le\|Y_+\|$. Since $Y_+$ is fixed over
$I$ and $(Y,Y_+)_0=\|Y_+\|^2$, this forces equality
of the two distances to $Y$ and proves the projection
identity. Enlarge $I$ to include a block fixing $v$.
Apply the projection inequality and polarize.
\end{proof}

For a nonnegative original partition filtration on $I$, translation
by the specified product opposite subtracts $e$ from
the entropy weights. Thus $C_e$ replaces $\lambda_x$
by $(\lambda_x-e)_+$ on the same chain. In particular
\[
 C_f C_e(\bar F_x)=C_{e+f}(\bar F_x),\qquad
 C_e([V])=(1-e)_+[V]\qquad(e,f\ge0)
\]
for every finite observation $V$, including nonuniform
ones. Taking $Y=[V]\boxplus[I]^-$ for $V$ determined
by $I$ gives $Y_+=0$. For $v$ fixed over $I$ use
\eqref{boxparallel} to conclude
\[
       ([V],v)_0-([I],v)_0\le (Y,v)_0\le0 .
\]
These formulas concern original partition filtrations.
The calculation for the digit arrays in \eqref{samplecut}
also requires the order and spectral properties.

\Needspace{4\baselineskip}\proofstep{A common finite group of permutations}
Let $I$ now denote the sampled full observation of
Section~\ref{pairedobservations}. Write $A=[I]$ and take
a product opposite $O$ to $A$. For a finite group $G$
of permutations preserving $I$ set
\[
 H_\theta(x)=\frac1{|G|}\sum_{g\in G}
                I_v(W;t(x\boxplus\theta\,gO)),\qquad
                        L=t\|W\|.
\]
By \eqref{fourjet} this is $L$-Lipschitz in $x$.

On the cone fixed over $I$ the translations preserve
midpoints by \eqref{boxparallel}, so $H_\theta$
is concave there. Also on that cone
$H_{e+1/2}(x\boxplus A/2)=H_e(x)$.
Thus if the indicated $x,x'$ are within $\delta$
of that cone, projection and midpoint contraction
give
\begin{align*}
 \tfrac12(H_\theta(x)+H_\theta(x'))&
       \le H_\theta(\operatorname{mid}(x,x'))+2L\delta,\\
 H_{e+1/2}(x\boxplus A/2)&\le H_e(x)+2L\delta .
\end{align*}

Put $v_0=\Pi_I x$ and $y=v_0\boxplus eO$.
Let $\Pi_G$ project to the fixed cone of $G$.
The mean of the finite orbit $gy$ is fixed by $G$
and minimizes squared distance to $y$ among its
fixed points, hence equals $\Pi_G y$. For any
continuous concave functional $f$,
\[
             |G|^{-1}\sum_g f(gy)\le f(\Pi_G y).
\]
Indeed the group average of $f$ is itself concave
and constant on the orbit, and the mean belongs
to its closed convex hull. Exhaust the permutations
preserving $I$ by the finite subgroups on successive
uniform refinements.

As in the proof of
\eqref{exactdisjoint}, the fixed projections converge
to $\Pi_I y=C_e(v_0)$. For the finitely many primes,
nodes and inputs of a fixed sampling experiment take
a single stage at which all projection distances
$d(\Pi_G y,\Pi_I y)$ are at most $\delta$. The
projection is chosen before testing $W$, and there
is no dependence on $W$. By \eqref{cutlip} we can compare
the two averages. Here $x$ is local on a possibly larger box and
$d(x,\Pi_I x)\le\delta$. With $f(z)=I_v(W;tz)$ we have
\[
 H_e(x)\le H_e(v_0)+L\delta
 \le f(\Pi_G y)+L\delta
 \le f(C_e(v_0))+2L\delta
 \le f(C_e(x))+3L\delta.
\]
Only the second average, with input $v_0$, is evaluated as
the average over the orbit of $y$.
The same finite permutations act in each realization.

\par{The next result allows us to do the compensation on an exact
product box. The error from changing the opposite will then
occur outside the square root in \eqref{sharpcompensate}.}

\begin{lemma}\label{matchedcomplements}
On a finite uniform box $T$ let $I,B$ be uniform observations
of sizes $m\ge n$, respectively. On a set of mass $1-\nu$
suppose their values match by a partial bijection. For each
observation choose a complement by an independent uniform
permutation of the indices in each of its fibres. The two
random choices can be coupled so that, for every outcome,
the corresponding full opposites $O_I,O_B$ satisfy
\begin{equation}\label{complementdistance}
 d(O_I,O_B)^2\le 4 b(2\nu)+4\nu\log(mn)
                     \qquad(0\le\nu\le1/4).
\end{equation}

Here $b$ is binary entropy. For a specified complement of
$I$ there is a complement of $B$ with $2\nu$ replaced by
$\nu$ throughout the entropy estimate.
\end{lemma}
\begin{proof}
Put $a=|T|/m$, $c=|T|/n$. In a matched pair of fibres
order the common points of the agreement set first, in
the same order, then complete each list arbitrarily.
Choose a uniform permutation of $1,\ldots,c$ on the
$B$ side.

For the $I$ side keep its first $a$ indices
except that each index greater than $a$ is replaced by
one of the missing indices in the order they occur in
the suffix. Equivariance under permutations of $1,\ldots,a$
makes the resulting permutation uniform. Treat all pairs
independently and fill the remaining fibres independently.

For the two indices $K,C$, at most $c-a$ agreements
per pair can be lost. Since $1-\nu\le n/m$,
\[
 \Pr_T(K\ne C)\le\nu+\frac{n(c-a)}{|T|}
                   =\nu+1-n/m\le2\nu .
\]
With $K$ prescribed, instead put $C=K$ at every agreement
and complete the unused indices bijectively in each $B$ fibre.

Conditionally on $K$ there are at most $m$ possible points
of $T$, and conditionally on $C$ at most $n$. Thus with
$q=\Pr_T(K\ne C)$ we have
\[
 H(C\mid K)+H(K\mid C)\le 2b(q)+q\log(mn).
\]
The product decompositions give
$O_I=[K]\boxplus[T]^-$ and $O_B=[C]\boxplus[T]^-$
with the very same negative full box. Apply contraction
and the distance bound through $[(K,C)]$ of
Section~\ref{pairedobservations}. In particular no factor
$\log|T|$ is incurred, even after arbitrarily many
refinements of the experiment.
\end{proof}

\begin{proposition}\label{finitegroupcut}
Let $B=(D,R)$ consist of a pair of independent uniform
residues $D$ and an independent uniform auxiliary observation
$R$. Suppose $x$ is a pair of digit weight functions on $D$ with
entries $\alpha$ in the two weight functions and $\xi=C_e(x)$.
Let $T$ be a finite uniform box carrying $B$ and at least
$l\ge1$ further copies jointly independent of one another
and of $B$. Choose the product complement on this same
box, so $T\cong(B,K)$ by a bijection, and put
\[
     O_B=[K]\boxplus[T]^-,\qquad y=x\boxplus e O_B .
\]

For $G_B$ the whole group of fibre permutations
of $T$ preserving $B$,
\begin{equation}\label{groupcutrate}
 d(\Pi_{G_B}y,\xi)^2
 \le \frac{\|\left(e-\alpha\right)_+\|_2^2+
                e^2\log|\operatorname{range}R|}{l}
 \le \frac{e^2\log|\operatorname{range} B|}{l}.
\end{equation}
The norm of a weight function here sums over both weight functions.
\end{proposition}
\begin{proof}
Write $Q=\Pi_{G_B}y$. The projection does not depend on
the initial complement, since $G_B$ acts transitively on
the choices on $T$.

In fact in each fibre match equal
indices of the two complements. The resulting permutation
fixes $[T]^-$ and $x$. The joint tuple of copies is
uniform, so its fibres have the same size. Number those
fibres bijectively to obtain the unused coordinate of
$T$ in the coordinate system of the copies.
Write $D_i,R_i$ for the fresh copies and put
\[
 N_i=[D+D_i]\boxplus[D,D_i]^- ,\qquad
 M_i=[R+R_i]\boxplus[R,R_i]^- .
\]
Give the auxiliary alphabet any cyclic group law. Use
product complements on the two blocks.

Then
\[
 y_i=(x\boxplus eN_i)\boxplus eM_i \ \in G_B y .
\]
Indeed use the triangular permutations replacing the
complementary coordinates $D_i,R_i$ by $D+D_i,R+R_i$,
respectively. The action is on the entire signed
experiment. The two translations regroup by the product
splitting. More explicitly the $M_i$ are the negative
coordinate observations on the $R_i$ in the common coordinate system
$(R+\sum_i R_i,R_1,\ldots,R_l)$.

Indeed, after adjoining the remaining coordinates, the complement
of $R_i$ in this system records
$(R+\sum_j R_j,(R_j)_{j\ne i})$. Subtracting the other $R_j$
gives exactly $(R+R_i,(R_j)_{j\ne i})$. This is the complement
specifying $M_i$ and proves the assertion for all $i$ at once.

Both rays of each
line pair to zero with $x\boxplus eN_j$ and all their
means by Lemma~\ref{disjointremote}, applied with
the signed ray on the auxiliary side. The other side
is invariant under permutations on its complement alone.
Thus \eqref{conemetric} gives an orthogonal product.

Let $b_l$ be the mean of $x\boxplus eN_i$.
As in \eqref{samplecut}, \eqref{clipupper} gives
\[
 \|b_l\|^2\le\|\xi\|^2+\|(e-\alpha)_+\|_2^2/l.
\]
The mean $c_l$ of the $y_i$ has squared norm
$\|b_l\|^2+e^2\log|\operatorname{range}R|/l$ by the
product calculation. Every $y_i$ pairs with $Q$ to
give $\|Q\|^2$ by minimization on its ray. Since
$\xi$ is fixed over $D$, \eqref{boxparallel} and
the digit pairing give
\[
 (c_l,Q)_0\ge\|Q\|^2,\qquad
 (Q,\xi)_0\ge(y,\xi)_0=\|\xi\|^2 .
\]
The first inequality uses concavity and the second
uses projection. Hence
$d(Q,\xi)^2\le\|c_l\|^2-\|\xi\|^2$.
\end{proof}

\begin{theorem}\label{allcomplements}
In Proposition~\ref{finitegroupcut} allow $l\ge0$ and
put
\[
 r=l+1,\qquad Q=\Pi_{G_B}y,\qquad h_V=\log|\operatorname{range}V|.
\]
For $h_T>0$ let
\[
 k=(e-\alpha)_+,\qquad
 m(k)=\sum_{j,i}\int_1^p k_{j,i}(t)\,\frac{\dd t}t ,
\]
summing over the two weight functions and their digits. Then
\begin{equation}\label{sharpgroupcut}
 \frac{(m(k)+e h_R)^2}{h_T}
 \ \le\ d(Q,\xi)^2
 \ \le\ \frac{\|k\|_2^2+e^2 h_R}{r}
 \ \le\ \frac{e^2 h_B}{r}.
\end{equation}

For $x=0$ and $h_T=r h_B$ one has
$Q=(e/r)[T]^-$ and both bounds are exact. More generally
if $R$ is trivial, $h_T=r h_B$ and both weight functions are
constant of value $a$ throughout, then
\[
 Q=(a-e)_+[B]+\frac{(e-a)_+}{r}[T]^- .
\]
Here $+$ joins two terms at least one of which vanishes.
\end{theorem}
\begin{proof}
Give the alphabet of $B$ the product group law of
the active residues and a cyclic group on the
auxiliary alphabet.

By the fibre counts one may
write $T$ in independent uniform coordinates as
\[
       T=(Y_0,\ldots,Y_{r-1},W),\qquad B=\sum_{i=0}^{r-1}Y_i .
\]
Indeed take $Y_1,\ldots,Y_{r-1}$ to be the extra
copies, put $Y_0=B-\sum_{i>0}Y_i$ and number the
unused fibres by $W$. For each $i$ the list
$K_i=((Y_j)_{j\ne i},W)$ is a bijective parametrization
on every fibre of $B$. Thus
\[
 O_i=[K_i]\boxplus[T]^-,\qquad
 y_i=x\boxplus eO_i\in G_B y .
\]

To use the averaging calculation for all $r$ terms
at once, take a fresh independent $Z$ with alphabet
that of $B$. Define
\[
 F_0=Z-Y_0,\qquad F_i=-Y_i\quad(1\le i<r).
\]
Then $(B,F_0,\ldots,F_{r-1},W)$ is a product decomposition,
since $Y_0=B+\sum_{i>0}F_i$ and $Z=Y_0+F_0$.
For each $i$ there is an equality of observations up
to bijective relabelling
\begin{equation}\label{omittedcoordinate}
     (K_i,Z)\ \simeq\ (B+F_i,(F_j)_{j\ne i},W).
\end{equation}
For $i=0$ use $B+F_0=Z+\sum_{j>0}Y_j$.
For $i>0$ recover $Y_0$ from $B+F_i$ and
$(Y_j)_{j>0,\,j\ne i}$, then $Z$ from $F_0$.
All maps are invertible on the displayed coordinates.

In the enlarged coordinate system the signed extension of $O_i$
is $[K_i,Z]\boxplus[T,Z]^-$ by the product rule
of Section~\ref{experimenttransport}. By \eqref{omittedcoordinate}
this is precisely the opposite on $B$ with complement
$B+F_i$ inside $(B,F_i)$ and the remaining coordinates
unchanged. The extra variable has only verified an
identity between flags. Every $y_i$ used for the
comparison still belongs to the original orbit on
$T$, and $G_B$ has not been enlarged.

Consequently the calculation of the mean $c$ of
these $r$ points in Proposition~\ref{finitegroupcut}
applies with all $r$ inputs. On the active block use
\eqref{clipupper} with the fresh pairs from the $F_i$,
and on the auxiliary block average the $r$ orthogonal
negative directions. This gives
\[
 \|Q\|^2\le(c,Q)_0\le\|c\|\|Q\|,\qquad
 \|c\|^2\le\|\xi\|^2+\frac{\|k\|_2^2+e^2h_R}{r}.
\]
Since $(Q,\xi)_0\ge\|\xi\|^2$ this proves the upper
bound, including $r=1$.

For the lower bound note that both $[T]$ and $[T]^-$
are fixed by the group acting on $T$ alone. All the
orbit points split along this pair by \eqref{boxparallel}
and the product splitting for the complement.
The pairings of $Q$ with the two members are at
least the respective pairings of $y$ by projection.
The latter sum to zero and the former sum to at
most zero, so equality holds separately. In particular
\[
 (Q,[T])_0=m(\alpha)-e h_B,\qquad
 (\xi,[T])_0=m((\alpha-e)_+).
\]
Here $m$ acts on any digit list by the same integral.
Indeed $[T]=[B]\boxplus[K]$, and the active
weight functions pair to zero with the independent complement
and with $[R]$. The difference of the two displayed
pairings is $-m(k)-e h_R$. Apply \eqref{super}
using $\|[T]\|^2=h_T$.

When $x=0$ and $h_T=r h_B$, the bounds give
$\|Q\|^2=e^2 h_B/r$ and $(Q,[T]^-)_0=e h_B$.
The squared distance to $(e/r)[T]^-$ is therefore
zero. For constant weight functions and trivial $R$ the input is
$a[B]$. If $a\ge e$ cancellation gives the fixed
point $(a-e)[B]$. Otherwise apply the case $x=0$
with $e$ replaced by $e-a$.
\end{proof}

Apply these results with $B=(U,F,R_0,R_1)$ of
\eqref{injectionbox}. Use the product coordinates
\[
 D=(U\bmod p^n,F)=(E+\tilde v F,F),\qquad
 R=(\lfloor U/p^n\rfloor,R_0,R_1).
\]
The midpoint remainder $x$ is a pair of digit weights on $D$.
The two lower coordinates generate the same observation as $(E,F)$
by a bijection. In particular the fibre group is unchanged.
The lift $\tilde v+p$ gives the same remainder and truncation
by \eqref{arrayshear}, since the adjacent equalities survive
both subtraction of $1/2$ and application of $(\,\cdot\,-e)_+$.
The agreement in Section~\ref{pairedobservations} remains a
partial bijection after redistribution.

Take a single $T$ containing all the joint experiments,
enlarged by $l$ fresh copies for each pair at each prime.
Use the full fibre group preserving $I$ for the actual
randomization. At each pair separately couple it to
the full fibre group preserving $B$ using
Lemma~\ref{matchedcomplements}.

In both groups the
permutation of each fibre is equivalent to its new
bijective parametrization, starting from the fixed complement
on $T$. In particular the uniform law on the indices
is exactly the uniform distribution on the group.

The law of the original
randomization is the same in every comparison, and
the same new opposite is used on both sheets. This
construction requires only the uniform marginal on
each group. It does not require a simultaneous
identification of all the new complements.

For clarity, denote the two averages of
$I_v(W;t(x\boxplus e\,gO))$ by $H_e^I(x)$ and
$H_e^{\mathcal B}(x)$, according to the observation used.
Put $x=Z_v(\widehat a-1/2,\widehat c-1/2)$,
$\xi=C_e(x)=Z_v(X,Y)$ and $L_W=t\|W\|$.
The paired permutations and \eqref{fourjet} give
\[
 H_e^I(x)\le H_e^{\mathcal B}(x)
   +L_W e\sqrt{4b(2\nu)+4\nu\log(|\mathcal I|
                       |\operatorname{range}\mathcal B|)} .
\]
Since $x$ is fixed over $\mathcal B$, the second average
uses the orbit of $x\boxplus eO_{\mathcal B}$.
Concavity on this orbit's closed convex hull and
\eqref{sharpgroupcut} give
\[
 H_e^{\mathcal B}(x)
 \le I_v(W;t\xi)+L_W e\sqrt{\frac{\log|\operatorname{range}\mathcal B|}{l+1}}.
\]
Both errors together are $O_L(t\|W\|S^{-99})$
for $l=\lceil S^{200}\rceil$.
This comparison holds simultaneously for every test $W$.

\subsection{A uniform error bound for the opposite}
\sectionopening{Lemma~\ref{oppositeuniformerror} bounds the error in \eqref{oppositeerror}~(\S\ref{randomgap}) independently of the permutation of each fibre in \eqref{injectionbox}.}

\additionalresult
\begin{lemma}\label{oppositeuniformerror}
For the data of \eqref{oppcompat} use the bounds of \S\ref{randomgap} and the matching
\eqref{injectionbox} on a paired sample of
Input~\ref{coupleinput}. Write $A=[I]$ and let $O$ be
the specified product opposite of $A$. On sheet $j$ take
$R=[T_j]$, where $T_j$ consists of the top digit of
$U+jpV$ and $R_j$. Use the same permutation $g$ preserving
each fibre of $I$ on both sheets. With $gO$ as the opposite
in the definition of $b$, for every $w\ne v$,
\eqref{oppositeerror} holds with $\eta=O_L(S^{-78})$
uniformly in $g$.
\end{lemma}
\begin{proof}
Each of $E,F$ agrees with a function of $I$ outside probability
$O_L(S^{-200})$. This is also true for any of the
linear combinations on the first $n$ places. The
top digit of $U_j$ and the coordinate $R_j$ are
jointly independent of the two active residues,
and their joint observation agrees with a function
of $I$ off the same exceptional set. All the arrays
in \eqref{oppcompat} and in the positive parts
before taking the midpoint are bounded by $O(S^2)$
in height and norm.

By \eqref{samplefix} and the
conditional entropy bound after \eqref{injectionbox}
each of those positive parts is within $O_L(S^{-96})$
of the fixed cone. The same is true of $J_w$ using
its evaluation weight functions, and of the midpoint
remainder and its truncation. For the extra observation
one can use the orbit argument in \eqref{samplefix}
with the two conditional entropies, since its alphabet
has logarithmic size $O_L(S)$. Here the top digit
of $V$ is unused. We can therefore take
$\delta=S^{-80}$ for all sufficiently large $S$.

More explicitly let $x=Z_v(z+1,z)\boxplus R$
and $y=J_w$ in \eqref{oppcompat}. For every $g$
as above, replace both by their fixed projections
and split along $A,gO$. By the pairing distance
bound and contraction, restoring them contributes
$O_L(S^2\delta)$, giving
\[
     (x\boxplus\theta\,gO,y)_0
                =(x,y)_0-\theta(A,y)_0+O_L(S^2\delta).
\]
Independence removes $R$ from the first pairing.
Here $v\ne w$, $z+1\ge z$ and
$P^\circ-Q^\circ=(1-2\epsilon)(P-Q)\ge0$.
Thus \eqref{arraycross} applies separately to each
lift of $v$, without identifying the two flags. With
Proposition~\ref{spareexact} it equals
$\langle z+1,Q^\circ\rangle+\langle z,P^\circ\rangle$
for the weight functions of \eqref{oppositeerror}.

For the second replace $A$ by $[(U,F,R_0,R_1)]$.
This contributes $O_L(S^{-99}\|y\|)$, and the result
equals $m(P,Q)$ by \eqref{zgram} and independence
of the complement to the active residues, since
$P^\circ+Q^\circ=P+Q$. Since $\theta=1/2+1/(2B)\le3/4$
and $\|y\|=O(S^2)$, the total error in
\eqref{oppositeerror} is therefore
\[
 O_L(S^2\delta+S^{-99}\|y\|)=O_L(S^{-78}).
\]
\end{proof}\endgroup

Lemma~\ref{oppositeuniformerror} gives the estimate for
the original opposite. For the product opposite required in
the first coupling condition there is an exact calculation.
Fix a sheet $j$, put $R=[T_j]$ and take
$x=Z_{v,j}(z+1,z)\boxplus R$, $y=J_w$ with $w\ne v$.
Both points are fixed over $\mathcal B$. Indeed, if
$T_j=(d_j,R_j)$, the coordinates $(E,F,T_j,R_{1-j})$
recover $U$ by
\[
 U\equiv ((E+v_jF)\bmod p^n)+p^nd_j-jpF
                  \pmod {p^{n+1}} .
\]
Thus these coordinates have product law and $R$ pairs
to zero with $y$. For every $g\in G_{\mathcal B}$,
\eqref{boxparallel}, \eqref{arraycross} and \eqref{zgram}
give
\[
 \begin{aligned}
 (x\boxplus\theta gO_{\mathcal B,0},y)_0
 &=(x,y)_0-\theta([\mathcal B],y)_0\\
 &=\langle z+1,Q^\circ\rangle+\langle z,P^\circ\rangle
                 -\theta m(P,Q).
 \end{aligned}
\]
Here $P^\circ+Q^\circ=P+Q$. This proves
\eqref{oppositeerror} with $\eta=0$ on the product.
Replacing the two circled arrays by $Q,P$ changes the
mixed sum by $\epsilon\langle1,H\rangle=O(S^{-98})$,
so \eqref{oppcompat} follows. Together with
\eqref{offsetmidpoint} and the averaging bound for
$H_e^{\mathcal B}$ this supplies the residue estimates
for the required coupling, conditional on the common action
and transport of the specified opposites through reduction.

\subsection{Cosets and chains of submodules}\label{spectralcosets}
\sectionopening{In this subsection, we give a second derivation of the metric used in
\eqref{offsetmidpoint}. It also compares any two bases
in any dimension. The point is to separate the choice
of spectral set from the subgroups of the observation
group. Two subgroups need not have a common basis of
elementary divisors.}

Write $R=\Z/p^N\Z$, $B=R^d$, $p\ge7$, and take $E$
uniform in $B$ as a column. Use the dual module $B^*$
with its pairing into $R$. For a submodule $M\subset B^*$
put
\[
 \ell(M)=\log_p|M|,\qquad
 M^\perp=\{e\in B:me=0\ (m\in M)\},\qquad
 A_M=[E\bmod M^\perp].
\]
For a measurable $U\subset(1,p)$ use
$\mu(U)=\int_U\dd u/u$. Choose a covector basis $L_i$
and $N\ge j_1\ge\cdots\ge j_d\ge0$ such that
$M=\sum_i R p^{N-j_i}L_i$. Define
\begin{equation}\label{cosetlevel}
       T_U(M;E)=\mathop{\boxplus}_{i=1}^d
                           Z_{j_i}(1_U;L_iE).
\end{equation}
Write $T_U(M)$ when the argument is understood.
In particular $T_{(1,p)}(M)=A_M$, since the
observed initial segments on the chosen basis are independent.
We use $T_\varnothing(M)=T_U(0)=0$.

\begin{lemma}\label{moduleorder}
The flag \eqref{cosetlevel} is intrinsic, fixed over
the coset observation and of zero invariant projection.
For $M\subseteq P$ one has $T_U(M)\preceq T_U(P)$
as functions of the full uniform argument. For any
$M,P,U,V$,
\begin{equation}\label{modulegram}
           (T_U(M),T_V(P))_0=\mu(U\cap V)\ell(M\cap P).
\end{equation}
\end{lemma}
\begin{proof}
For existence of a basis, select a nonzero entry
of least valuation among generators, move it to
the first position and divide out its unit factor.

It divides every entry. Elimination by left and right multiplication
and induction give the required form. The lengths
are intrinsic since $\ell(p^sM)=\sum_i(j_i-s)_+$.
The transition matrix $D$ between two such bases
satisfies
\[
             D_{ik}\in p^{(j_i-j_k)_+}R .
\]
These invertible matrices are generated by the
elementary additions with the indicated divisibilities,
unit scalings and permutations within equal lengths.
Indeed reduction modulo $p$ gives a block lower
triangular matrix with invertible diagonal blocks.

Choose a unit pivot within the first block, clear
the column by elementary operations and the coefficient vector by column
operations, then repeat. The inequalities on the
valuations are preserved since
$(a-b)_++(b-c)_+\ge(a-c)_+$.
Each permitted addition preserves the corresponding
two terms by \eqref{longshear}, and the other terms
are independent. This proves basis independence.
The observation determines all the initial segments used
in \eqref{cosetlevel}. Equivariance and the independent
product give the first assertions, including
$\|T_U(M)\|^2=\mu(U)\ell(M)$.

On two copies the shear $(E,D)\mapsto(E+D,D)$
preserves the dual submodule $M\oplus P$ when
$M\subseteq P$. This proves the asserted order,
including self-comparison. Each flag is also below
the full observation by \eqref{arrayshear}. Thus
\eqref{shearpositive} applies against every local
flag. For $M\subseteq P$, \eqref{shearlower} gives
\[
       (T_U(M),T_U(P))_0\ge\mu(U)\ell(M).
\]
Apply the same argument to the complementary set
$U^c$. The two lower bounds sum to
$(A_M,A_P)_0=\ell(M)\log p$. The two cross terms
are nonnegative and superadditivity bounds all four
terms together by this same number. Hence equality
holds in both bounds.

We need one consequence for a nested pair $M\subseteq P$.
Write
\[
 x=T_U(M),\qquad y=T_U(P),\qquad y'=T_{U^c}(P).
\]
Realize the observation for $P$ as a coordinate box
by choosing a uniform complement. Use the corresponding
opposite $A_P^-$, kept fixed in this paragraph. Then
\[
 y^-=y'\boxplus A_P^-,\qquad
 y\boxplus y^-=0,\qquad (x,y^-)_0=-(x,y)_0 .
\]
Indeed $y\boxplus y'=A_P$ and all three flags split
along the full pair of this box by \eqref{boxparallel}.
For $x$ use $(x,y')_0=0$ and $(x,A_P)_0=\|x\|^2$,
by the nested calculation with the full spectral
set on $P$ and the two complementary pieces on $M$.
For an invariant test $w$ apply Lemma~\ref{disjointremote}
with the empty block on the side of $w$. Each of
$x,y,y',A_P^-$ has zero invariant projection and is fixed by
changes on its complement alone. Thus all four pairings
with $w$ vanish. Since $w$ and $y'$ split along $A_P,A_P^-$,
one also has $(w,y^-)_0=0$. Consequently $w,x$ both split
along $y,y^-$, and $(w,x\boxplus y)_0=0$.
This proves zero projection of the sum.

Consequently for every local $z$ on the original box,
\begin{equation}\label{cosetorder}
                         (z,x(E))_0\le(z,y(E))_0 .
\end{equation}
Take $D$ fresh. The two shears give
\[
 (x(E)\boxplus y(E-D))\boxplus y(D)
     =(x(D)\boxplus y(D))\boxplus y(E).
\]
After replacing $x(E)$ by $x(D)$, put $y(E-D)$
last by \eqref{indregroup}, or regroup it with
$y(D)$ on the independent factors. Replace
$y(E-D)\boxplus y(D)$ by $y(E)\boxplus y(D)$
and regroup with $y(E)$ independent of $D$.
Pair with $z$. The two added terms on the left
have zero pairing separately. On the right the
entire $D$ term can be removed by its zero projection.

For arbitrary $M,P$, reduce $P$ to $M\cap P$ in
the second argument by \eqref{cosetorder}. The nested
case gives the lower bound $\mu(U)\ell(M\cap P)$.
On any finite partition into cells $U$, the sum of
these bounds is
\[
 \ell(M\cap P)\log p=(A_M,A_P)_0 .
\]
Indeed the joint observation has kernel
$(M+P)^\perp$, and \eqref{kernelgrid} gives the
identity since $\ell(M)+\ell(P)-\ell(M+P)=\ell(M\cap P)$.
Again every off-diagonal term is nonnegative.
All the diagonal bounds are therefore equalities.
To accommodate overlapping $U,V$, partition by both
sets. Superadditivity gives the stated lower
bound, and applying it to the four pairs from
$U,U^c$ and $V,V^c$ gives equality.
\end{proof}

\Needspace{4\baselineskip}\proofstep{Two chains of submodules}
Let $\mathcal M=(M_a)_{a>0}$ be a decreasing chain
in $B^*$, left continuous and zero for large $a$.
For a stepwise constant choice of such a chain write
\[
 X_U(\mathcal M)=\mathop{\boxplus}_{i}
              (a_i-a_{i-1})T_U(M_{a_i}),\qquad 0=a_0<\cdots<a_r ,
\]
where the chain is constant on each $(a_{i-1},a_i]$
and zero after $a_r$. Define
\[
       H(\mathcal M,\mathcal P)=
         \int_0^\infty\!\!\int_0^\infty
                 \ell(M_a\cap P_b)\,\dd a\,\dd b .
\]

\begin{proposition}\label{cosetflat}
The sum defining $X_U$ is independent of subdivision
and bracketing. For two chains
\begin{equation}\label{cosetpair}
       (X_U(\mathcal M),X_V(\mathcal P))_0
                      =\mu(U\cap V)H(\mathcal M,\mathcal P).
\end{equation}
For fixed $U$ the flags $X_U$ form a cone closed under
$\boxplus$. With $M_0=P_0=B^*$ the sum corresponds to
the chain
\begin{equation}\label{moduleconv}
      C_t=\sum_{a,b\ge0,\ a+b\ge t}(M_a\cap P_b),
                        \qquad t>0 .
\end{equation}
\end{proposition}
\begin{proof}
First consider any finite list of nested submodules
and arbitrary spectral sets, with repetitions allowed.

For a largest submodule $P$ in the list take the
pair $y,y^-$ of Lemma~\ref{moduleorder} for any one
of its spectral sets $U$. Every other term $x=T_V(M)$
splits along the pair since \eqref{modulegram} gives
\[
 (x,y)_0+(x,T_{U^c}(P))_0=(x,A_P)_0
\]
and $x$ splits along the full pair of the $P$
observation. Thus translation by the selected term
commutes with forming the sum of the remaining terms.
This is the distributivity proved after \eqref{splittranslations}.
Remove a largest term and repeat. This proves
independence of bracketing and the pairwise expansion
of the squared norm. It also permits summation over
a partition of the spectral interval inside any
one chain.

For two chains, superadditivity and \eqref{modulegram}
give the lower bound in \eqref{cosetpair}.
On the entire spectral interval the flags are
ordinary coset flags. Their pairing is exactly
$(\log p)H(\mathcal M,\mathcal P)$. In fact the
letters in \eqref{kernelgrid} recording both
observations at thresholds $a,b$ have total entropy
$\ell(M_a\cap P_b)\log p$. Integrate in both
thresholds. Applying the lower bound with the two
partitions $U,U^c$ and $V,V^c$ now forces equality
in each term, which proves \eqref{cosetpair}.

For the sum use the same table of letters for the
two ordinary chains. At $(a,b)$ the common letters
record precisely the quotient by
$M_a^\perp+P_b^\perp=(M_a\cap P_b)^\perp$.
Indeed either observation records its own set
of letters. The shared letters are a common
function, hence constant on this sum of kernels,
and the two observations have the indicated
common entropy. Equivalently the coset of the sum
of kernels is a function of each list, hence of
their common letters by the full product support.

The annihilator equality follows by inclusion
and counting. Consequently the observation for
$C_t$ records exactly the letters whose two weights
sum to at least $t$, allowing a zero weight on
one side. This is a decreasing left continuous
chain, since finitely many right endpoints and zero
suffice in \eqref{moduleconv}. Thus the ordinary
flag for $\mathcal C$ is the sum in the common
table, and
\[
 \begin{aligned}
 H(\mathcal C,\mathcal C)
  &=H(\mathcal M,\mathcal M)+2H(\mathcal M,\mathcal P)
                      +H(\mathcal P,\mathcal P)\\
  &=H(\mathcal C,\mathcal M)+H(\mathcal C,\mathcal P).
 \end{aligned}
\]
For the second equality use the very same letters
for all three flags. By \eqref{cosetpair} the
sum and $X_U(\mathcal C)$ therefore have
the same norm and their pairing is at least its
square. This proves \eqref{moduleconv}.
\end{proof}

\subsection{Intersections and the mixed pairing}
\sectionopening{In this subsection, we apply the coset formula \eqref{cosetpair} to express the mixed pairing as an integral of lengths of intersections.}

Let $L,L'$ be any bases of covectors over $R$. Use bounded
nonnegative arrays $a_{ij}(u),b_{ij}(u)$ decreasing in
$j=0,\ldots,N-1$ for each $i=1,\ldots,d$. Put
\[
 \begin{aligned}
 X&=\mathop{\boxplus}_i\Gamma_{a_i}(L_iE),&
   M_s(u)&=\sum_{i=1}^d R p^{N-m_i(s,u)}L_i,\qquad
   m_i(s,u)=\#\{j:a_{ij}(u)\ge s\},\\
 Y&=\mathop{\boxplus}_i\Gamma_{b_i}(L_i'E),&
   P_t(u)&=\sum_{i=1}^d R p^{N-n_i(t,u)}L_i',\qquad
   n_i(t,u)=\#\{j:b_{ij}(u)\ge t\}.
 \end{aligned}
\]

\Needspace{9\baselineskip}

\begin{theorem}\label{allframes}
For the original flags before digit grading,
\begin{equation}\label{framekernel}
 (X,Y)_0=\int_1^p\int_0^\infty\!\!\int_0^\infty
        \ell(M_s(u)\cap P_t(u))\,\dd s\,\dd t\,\frac{\dd u}u .
\end{equation}
Both basis matrices and their lifts are unrestricted
apart from invertibility over $R$.
\end{theorem}
\begin{proof}
First take simple arrays on a common finite partition.
Within a cell $U$ the first expression with all
weight functions restricted to $U$ is $X_U(\mathcal M)$,
by decomposing the heights into the cuts $s$ and
using additivity on the fixed coordinate system. Similarly the
second expression is $X_U(\mathcal P)$. For disjoint
cells their respective cones are orthogonal by
\eqref{cosetpair}. We justify application of
\eqref{conemetric} by induction on the number of cells.

For a cell $U$ put $H_U=T_U(B^*)$. A sum $z$ of
terms supported on the other cells pairs to zero
with $H_U$ and its opposite
$H_U^-=T_{U^c}(B^*)\boxplus A_{B^*}^-$.
Indeed this holds termwise by \eqref{modulegram}
and the full splitting, and the common splitting
persists under sums. We claim that $z$ pairs to
zero with every $x=X_U(\mathcal M)$. The lower bound
follows term by term from \eqref{shearpositive}.
For the upper bound let $c$ be the largest height
in the description of $x$.

Then
\[
       x\preceq cH_U,\qquad
       \Pi_0 x=\Pi_0(x\boxplus cH_U)=0 .
\]
For the projections remove largest terms successively
as in Proposition~\ref{cosetflat}. Invariant tests
split along each of the selected pairs with zero
pairings, so this works for every nested sum including
the added full term. For the shear, take the two lists
on disjoint boxes. On each height interval pair its
term with the same multiple of $H_U$ on the other
box. Regrouping over the two boxes is valid since
the cone of sums for the fixed nested list has
zero projection.

Indeed let $q_i=T_U(M_{a_i})$, $s_i=a_i-a_{i-1}$ and
$c=\sum_i s_i$. For independent $E,D$ the cone generated
by this nested list on $E$ is closed under sums by removal
of a largest term. Every element has zero invariant
projection, so the cone is orthogonal to the ray of $H_U(D)$
by Lemma~\ref{disjointremote}. Thus \eqref{conemetric} gives
\[
 \begin{aligned} x(E)\boxplus cH_U(D)
 &=\mathop{\boxplus}_i s_i\big(q_i(E)\boxplus H_U(D)\big)\\
 &=\mathop{\boxplus}_i s_i\big(q_i(E+D)\boxplus H_U(D)\big)\\
 &=x(E+D)\boxplus cH_U(D).\end{aligned}
\]
The last product uses the independence of $E+D,D$.
The proof of \eqref{cosetorder} used only this shear,
self-comparison of the larger term and the three zero projections. Hence
\[
                0\le(z,x)_0\le c(z,H_U)_0=0 .
\]
Here $z$ is fixed over the full box. By induction
the other cells form a cone under sums, and the
preceding argument proves orthogonality to the
whole new cone. Thus \eqref{conemetric} applies.
This last step is needed because pairwise orthogonality
of the initial terms alone would not give the formula
on their sums.

The pairing is therefore the sum over cells in
\eqref{cosetpair}, proving \eqref{framekernel}.
Round down all entries to a mesh tending to zero.
The left side converges by the fixed coordinate system metric.
For each $u$ the submodules stabilize except at
finitely many heights, and the integrand is bounded
by $dN$ on a fixed bounded range of heights. Dominated
convergence gives the assertion.
\end{proof}

For example the two bases $(U,V)$ and
$(U+rV,V)$ of \eqref{mixedliftgram} give at heights
$s,t$ initial segment lengths $(j,k)$ and $(l,m)$, respectively.
Put $h=\min(N,\operatorname{ord}_p r)$. The joint
observation has length
\[
 \max(j,l)+\max\{k,m,\min(j,l)-h\}.
\]
Indeed keep the longer first observation and use the
overlap of the two first observations to read the
additional digits of $V$. The retained first linear form
and $V$ are independent. Thus the intersection
length is
\[
       \min(j,l)+\min(k,m)-(\min(j,l)-h-\max(k,m))_+ .
\]
The subtracted term counts indices $i$ with
$k,m\le i$ and $i+h<j,l$. Integrating in the heights
gives exactly the product of positive differences
in \eqref{mixedliftgram}. This recovers the distance
and hence the midpoint used in \eqref{offsetmidpoint}
without choosing a grading that pairs the shifted
digits.

\Needspace{4\baselineskip}\proofstep{Splitting by the mixed pairing}

There is a direct proof of \eqref{splitidentity}
and \eqref{samplecap} in the original residue model.
It allows a nonconstant second weight function. The amount
to add on the retained coordinate can also vary.

\begin{theorem}\label{exactsplit}
Use $p\ge7$ and $U,V,r,h,N,x_r$ as in
Proposition~\ref{mixedshear}.
Let $a,c,g$ be decreasing bounded nonnegative arrays.
Put
\[
 \begin{gathered}
 e_i=(a_{i+h}-c_i)_+,\qquad D_i=c_i+e_i,\qquad
 b_j=\begin{cases}
        a_j&j<h,\\
        a_j-e_{j-h}&j\ge h ,
      \end{cases}\\
 x=x_r(a,c),\quad G=\Gamma_g(U),\quad
 y=x\boxplus G,\quad z=x_0(b+g,D).
 \end{gathered}
\]
Then
\[
 \Pi_U x=\Gamma_b(U),\qquad
 y=z\quad\Longleftrightarrow\quad
 g_{i+h}\ge e_i\quad\text{a.e. for each }i .
\]

In fact with $\delta_i=(e_i-g_{i+h})_+$ and any
decreasing bounded nonnegative arrays $k,l$,
\[
 \begin{aligned}
 (z,x_0(k,l))_0-(y,x_0(k,l))_0
    &=\sum_{0\le i<N-h}\langle\delta_i,(l_i-k_{i+h})_+\rangle,\\
 d(y,z)^2&=2\|\delta\|_2^2.
 \end{aligned}
\]
The statements hold on a finite list of independent
pairs, taking the projection onto the joint retained
observation and summing the corresponding formulas.
\end{theorem}
\begin{proof}
The tail of $b$ and the corresponding part of $D$
are the minimum and maximum of the two aligned lists.

In particular both arrays decrease, though $e$ need
not decrease. By \eqref{mixedliftgram},
\[
 \begin{aligned}
 (x,G)_0&=\langle b,g\rangle,&
 \|y\|^2&=\|b+g\|_2^2+\|D\|_2^2=\|z\|^2,\\
 (x,z)_0&=\langle a,b+g\rangle+\langle c,D\rangle
        -\sum_i\langle e_i,(b_{i+h}+g_{i+h}-D_i)_+\rangle .
 \end{aligned}
\]
On $\{e_i>0\}$ the positive part in the sum is
$(g_{i+h}-e_i)_+$. Also
$\langle a,b\rangle+\langle c,D\rangle
=\|x\|^2-\|e\|_2^2$.

Hence
\[
 (x,z)_0=\|x\|^2+\langle b,g\rangle-\langle e,\delta\rangle ,
 \qquad
 (y,z)_0\ge (x,z)_0+(G,z)_0
         =\|z\|^2-\langle e,\delta\rangle .
\]
This gives the equality criterion by \eqref{super},
since $(y,x)_0-(z,x)_0=\langle e,\delta\rangle$
and $\delta=0$ is equivalent to vanishing of that
last pairing. Thus the criterion uses only the mixed
pairing.

For the exact error we use the two chains in
Proposition~\ref{cosetflat}. First suppose the
arrays are simple on a common finite partition.
Work on one spectral cell and denote by $U_j,V_j,L_j$
the cyclic submodules of length $j$ on the linear forms
$U,V,L=U+rV$ respectively, as in \eqref{cosetlevel}.
For $t>0$ write $A_t,C_t,B_t,D_t$ for the initial segment
lengths at height $t$ of $a,c,b+g,D$ respectively.
The submodules of $x,y,z$ are
\[
 \begin{aligned}
 M_t&=L_{A_t}+V_{C_t},\\
 Y_t&=M_t+U_{B_t},&
 Z_t&=U_{B_t}+V_{D_t},\qquad
 D_t=\max(C_t,A_t-h).
 \end{aligned}
\]
Indeed $M_t\cap U_N=U_{\min(A_t,C_t+h)}$, precisely
the initial segment of $b$.

In \eqref{moduleconv} the zero
height of $G$ contributes $M_t$. At a positive height
of $G$ only this restricted chain on $U_N$ matters,
with full $U_N$ at height zero of the first chain.
The convolution of the two initial segments has the lengths
for $b+g$, since at each index their heights add.
This proves the formula for $Y_t$. In particular
$Y_t\cap U_N=U_{B_t}$, and the projection along
$U_N$ is $V_{D_t}$. Thus $\ell(Y_t)=\ell(Z_t)$.

At height $s>0$ write $P_s=U_{K_s}+V_{H_s}$ for
the test with arrays $k,l$. Set $J=\max(B_t,K_s)$
and $I=\max(C_t,H_s)$. Then
\[
 \begin{aligned}
 \ell(Y_t+P_s)&=J+I+A_t-\min(A_t,J,I+h),\\
 \ell(Z_t+P_s)&=J+I+(A_t-I-h)_+ .
 \end{aligned}
\]
In the first line the part of $L_{A_t}$ already
in $U_J+V_I$ must have length at most $J$ on its
first coordinate and at most $I$ after multiplying
by $r$. These conditions suffice.

Since
$\min(A_t,C_t+h)\le B_t$, the difference is
\[
 \begin{aligned}
 \ell(Z_t\cap P_s)-\ell(Y_t\cap P_s)
   &=(\min(A_t,I+h)-J)_+\\
   &=(\min(A_t,H_s+h)-\max(B_t,K_s))_+ .
 \end{aligned}
\]
The indices counted lie at $i+h$ with $0\le i<N-h$,
since $b_j=a_j$ for $j<h$. Index $i+h$ contributes
precisely on the rectangle
\[
 b_{i+h}+g_{i+h}<t\le a_{i+h},\qquad
              k_{i+h}<s\le l_i .
\]
Now integrate by \eqref{cosetpair} and sum over cells
using the orthogonal product in Theorem~\ref{allframes}.
Rounding all entries down on a common mesh proves
the pairing formula by continuity of addition and
bounded convergence. For $(k,l)=(b+g,D)$ the second
interval has length $\delta_i$ wherever the first
has positive length. Equal norms now give the
distance formula.

To compute the projection, now take $g$ constant
equal to $S\ge\sup a$. Then $y=z$. For any $w$
fixed over $U$, \eqref{super}, \eqref{indregroup}
and the splitting \eqref{boxparallel} give
\[
 \begin{aligned}
 (w,x)_0+S(w,[U])_0&\le(w,z)_0\\
  &=(w,\Gamma_b(U))_0+S(w,[U])_0 .
 \end{aligned}
\]
Here the term on $V$ has zero invariant projection.
The equality with $w=\Gamma_b(U)$ in the resulting
bound follows from \eqref{mixedliftgram}. Consequently
\[
 2(w,x)_0-\|w\|^2\le\|\Gamma_b(U)\|^2-d(w,\Gamma_b(U))^2.
\]
The maximum is attained at the asserted projection.
For a list over $R$, apply the preceding argument on
the direct sum of the active pairs. For simple arrays
choose one simultaneous spectral partition. On each
cell the two chains for the inputs have threshold
modules $\bigoplus_i M_t^{(i)}$ and
$\bigoplus_i G_t^{(i)}$, where $G_t^{(i)}$ denotes the
module at height $t$ for the added term on pair $i$.
This follows from the fixed-basis descriptions.
In \eqref{moduleconv} both intersections and sums
commute with these direct sums, also at height zero.
Thus the resulting module is $\bigoplus_iY_t^{(i)}$.
The corresponding modules for $z$ and the test
are likewise direct sums. Lengths of intersections
therefore add, and \eqref{cosetpair} with the orthogonal
decomposition of Theorem~\ref{allframes} gives the
claimed pairing and distance. Rounding proves the
general case. For projection take the same $S$ on
all retained coordinates, so the translation is
along the full joint observation even for a test
depending on all these coordinates.
\end{proof}

For $r=1$, $c_i=\theta$ and $g_i=S\ge\sup a$ this
gives \eqref{splitidentity}, since
$D_i=\theta+(a_i-\theta)_+$. For this particular
split the criterion requires only
$S\ge\max_i\|(a_i-\theta)_+\|_\infty$.
The proof uses neither the projection by averaging
fresh coordinates nor a reassociation of three
arbitrary flags. The cancellation of the two
full observations after passing to the arithmetic
boxes still uses their specified opposites.

\section{The Galois sum on disjoint coordinates}\label{galoisarray}
\sectionopening{In this section, we derive \eqref{galsum}~(\S\ref{fixedproj}) from \eqref{indarray} and
\eqref{regularmodel}.}

This explains why averaging over
all embeddings occurs even though the input variables
are supported on disjoint boxes. Let $L/\Q$ be Galois
of degree $d$ with basis $\omega_1,\ldots,\omega_d$
and group $G$. Use the rank normalization
$r_\Q(eU)=d\,r_L(U)$ of Section~\ref{fieldextension}.
Here $U,V$ are one-coordinate $L$-subobjects.
In the array of $d$ horizontal lines and $d$ columns put
\[
             M=(eU)\odot(eV).
\]
The column conditions are $eU$ and the horizontal conditions
are $eV$.

\begin{lemma}[Rank after restriction of scalars]\label{galoisarrayrank}
For arbitrary $U,V$ as above, without a disjointness assumption,
\begin{equation}\label{galoisrank}
             r_\Q(M)=d\sum_{\sigma\in G}
                               r_L(U\cap\sigma V).
\end{equation}

\end{lemma}
\begin{proof}
Group the first index into a single $L$-coordinate
using the basis. The column conditions become $U^d$.
The horizontal conditions become $(eV)_L$, since they
consist of $d$ identical copies of the rational
condition on the second index. In these coordinates
apply the invertible $L$-matrix
\[
                   B=(\sigma\omega_j)_{\sigma\in G,\,j\le d}.
\]
Invertibility follows from the nonzero discriminant.

This preserves $U^d$ and carries $(eV)_L$ onto
$\prod_{\sigma\in G}\sigma V$. Indeed the coefficient vector
$(\omega_j)_j$ has image $V$ by \eqref{recoverregular}.
Its conjugate has image $\sigma V$ because extension
of a rational object is invariant under $G$.
Thus we have inclusion in the indicated product.
The image has rank $r_\Q(eV)=d\,r_L(V)$, equal
to the sum of the ranks of these projections, giving
equality. Intersect with $U^d$, use preservation of
meets under the invertible map and multiply the rank
by $d$.
\end{proof}
The action used here is the
regular rational matrix of each $\sigma$ on the
basis of $L$. Conjugation takes multiplication by
$a$ to multiplication by $\sigma a$, so it preserves
the class of stable objects, acts semilinearly on
scalar equations and commutes with permutations
of the observation coordinates. It preserves rank
by invertibility over $\Q$.

If $U,V$ are words on disjoint boxes, restriction
of scalars gives rational words on those same boxes.
Each step is a product of $d$ copies of the original
step, and each new scalar equation becomes a rational
block equation. By \eqref{indarray} in the signed
realization,
\[
          r_\Q(M)=r_\Q(eU)r_\Q(eV)=d^2r_L(U)r_L(V).
\]
Comparison with Lemma~\ref{galoisarrayrank} proves \eqref{galsum}. All operations
are continuous in rank distance.

For example replacing
$eU$ by $eU'$ changes the column space by at most
$d\,\delta(eU,eU')$, and meeting with the fixed
horizontal space is contracting. This proves the formula
also on the closures of words from the two given
boxes. By \eqref{recoverregular} finite words are
dense in the extension of the rational word model.

For flags one can first restrict the weight range,
round on a finite mesh and approximate the finitely
many steps in rank. Replace the approximation at
each threshold by the sum of those at equal or
higher thresholds to restore nesting.

Indeed for steps $U_i$ in decreasing order and
approximants $V_i$,
\[
 \delta\Big(U_i,\bigvee_{j\ge i}V_j\Big)
 \le \sum_{j\ge i}\delta(U_j,V_j),
 \qquad U_i=\bigvee_{j\ge i}U_j .
\]
On a fixed mesh the two-flag formula now gives
convergence in quadratic distance. Thus the
finite-support approximation used in Section~\ref{fixedproj}
holds in this model. In particular Lemma~\ref{invdecomp}
and \eqref{exactdisjoint} apply subject to the
rank completeness and metric hypotheses there.

\subsection{One opposite for the whole list}\label{listopposite}
\sectionopening{Proposition~\ref{simultaneousopposite} gives \eqref{simopp} for every bracketing with the same opposite fixed before the changes of variables.}

Fix the product coordinates of the list before making
any change of variables. Write $I$ for one full input
box and $A,A^-$ for its full and negatively translated
observations, extended from $\Q$.

\additionalresult
\begin{proposition}\label{simultaneousopposite}
In the word model, under the metric and local rank rules
above, we have
\begin{equation}\label{simopp}
 (J,A)_0+(J,A^-)_0=0,\qquad
 (R_\iota J,R_\iota A^\pm)_0=(J,A^\pm)_0
\end{equation}
at every unramified place, with $A^+=A$.
Fix the factor $I$ and its product complement before
forming $A,A^-$. Here $J$ is any finite bracketed sum of
nonnegative multiples of Galois conjugates of flags
fixed over $I$ or over the complementary
block. The latter block may contain several factors.
We allow arbitrary parentheses. A direction fixed over
a subtuple of either block is fixed over that block.
The correction in \eqref{invline} preserves these
stabilizers, since the added flag is invariant.
\end{proposition}
\begin{proof}
The splitting proof of Section~\ref{boxsplitres}
works in the $L$-model. For an original rational step $U$ on $I$ and a word $V$ over $L$
on the complementary block, restriction of scalars and
\eqref{indarray} in arities $1,d$ give
\[
 d\,r_L(U_L\cap V)
 =r_\Q(U^{\oplus d}\cap eV)
 =r_\Q(U)\,r_\Q(eV)
 =d\,r_L(U_L)r_L(V).
\]
Apply this to either sign. Both pairings with a word flag on
the complementary block vanish by integration, since the two
signed observations are centered.
For a flag fixed over that block move the extra
coordinates in a finite approximation off $I$, keeping
the block fixed, and take the limit.

On $I$ itself
the signed chain law holds after extension by
\eqref{regularmodel}. The projections onto complementary
steps preserve all words on $I$ since their diagonal
actions commute with $L$-linear matrices. 

Here is the passage to a flag $y$ fixed over $I$.
Approximate it within $\epsilon$ by a word flag on
$I\sqcup J_0$. By moving the extra coordinates of
arbitrarily accurate approximations off $J_0$ while
fixing $I$, we find that $y$ splits along
$A_{J_0},A_{J_0}^-$. Project $y$ to the split cone
of $A_{I\sqcup J_0},A_{I\sqcup J_0}^-$, obtaining $z$
within $\epsilon$ of $y$. For a continuity cut of
$A_{J_0}$ let $e$ be its projection along the
complementary step of $A_{J_0}^-$. The map
$1+(\lambda-1)e$, $\lambda\ne0,1$, fixes $y$ and both
full flags on $I\sqcup J_0$, by \eqref{projectordefect}
and Lemma~\ref{framecuts}.
It therefore fixes $z$ by uniqueness of projection.
Thus $z$ splits on $J_0$ as well. The two cancellations
following Lemma~\ref{framecuts} and \eqref{super} give
\[
 0\ge (z,A_I)_0+(z,A_I^-)_0
 \ge \sum_{K\in\{I\sqcup J_0,J_0\}}
       \big((z,A_K)_0+(z,A_K^-)_0\big)=0 .
\]
Let $\epsilon\to0$. The argument over the residue
field takes place in $\mathcal C_p$ after scalar
extension, so a scalar $\lambda\ne0,1$ exists also
when $p=2$.
Galois conjugation preserves this conclusion,
since it fixes both signed flags. For $x,y$ split along $A,A^-$ put
\[
 d_\pm=(x\boxplus y,A^\pm)_0-(x,A^\pm)_0-(y,A^\pm)_0 .
\]
By \eqref{super},
\[
 d_\pm\ge0,\qquad d_++d_-\le(x\boxplus y,A\boxplus A^-)_0=0.
\]
Thus both pairings add and the sum still splits.
Induction on the bracketing gives the first assertion,
including zero coefficients.

For the second assertion, at each continuity level
we have the following sequence of operations on either
signed generator:
\[
 (F_x(b))_L\ \longmapsto\ (F_x(b))^d
 \ \longmapsto\ P_x(b)^d
 \ \longmapsto\ B_\iota\big((P_x(b)\bmod p)^d\big)
             = P_x(b)\bmod p .
\]
These are restriction of scalars, pure lift by
Section~\ref{ranklift}, and \eqref{fieldred}. The last
equality uses a nonzero entry of $B_\iota$.

Thus
the two images are precisely the original signed
residue observations, opposite by the residue chain
law. For any two steps $S,T$ the inclusion
$R_\iota(S\cap T)\subset R_\iota(S)\cap R_\iota(T)$
and \eqref{embedloss} show that the joint upper
rectangle mass can only increase, while both
marginal masses are unchanged. For bounded step
weights, summation by parts multiplies the
differences of rectangle masses by products of
nonnegative successive weight gaps. Hence the
mixed moment can only increase. Clipping and
rounding, with the same marginal second moments
before and after reduction, give this inequality
for the present flags.
For $D_\pm=(R_\iota J,R_\iota A^\pm)_0-
(J,A^\pm)_0$ we obtain
\[
      D_\pm\ge0,\qquad
      D_++D_-\le (R_\iota J,R_\iota A\boxplus
                                     R_\iota A^-)_0=0 .
\]
This proves \eqref{simopp} without commuting reduction
with the addition defining $J$. In particular the
two negative tests in \eqref{swapmass} use the same
choices as the positive tests. Transport of the entire
decomposition by a permutation gives the assertion
after a shear, by equivariance of the pure lift and
\eqref{fieldred}.

\end{proof}\endgroup

To apply Proposition~\ref{simultaneousopposite} to the
fibres in \eqref{fullmass}, write $X=(\iota(X),W)$ using the chosen numbering,
and take the fibre index of $\widetilde X$ in
Lemma~\ref{resampling}. Its conditional law given the
old data is uniform, so it is an independent copy of $W$.
Number the remaining equal fibres to obtain product coordinates
first. In this product choose the opposite on the $W$ factor
and transport the full product decomposition and its opposite
back by the same bijection. The old observations are unchanged,
and $(\widetilde X,\mathbf X_-)$ lies on the complementary block.

The preceding disjoint calculation
gives zero against both signs of $W$ there and
\eqref{simopp} retains zero on reduction. If the
complementary block contains several inputs, use it
as a single box. The signed chain on the two factors
of $X$ gives $R_\iota[X]\boxplus R_\iota(W^-)
=[\iota(X)]$ directly in the residue model. This
also explains the choice of complement when extra
digits are removed in Section~\ref{obsfinish}.

\paperpart{Simultaneous realization of ranks and heights}\label{part:joint}

\section{The complete metric on flags}\label{flagcompletion}
\sectionopening{In this section, we supply the metric construction used in
Sections~\ref{geometry}, \ref{heightaddition} and
\ref{fixedproj}.}

Let $\mathcal D$ be a bounded modular
lattice with faithful increasing dimension $r$ of total
mass one, satisfying
\[
 r(U)+r(V)=r(U\vee V)+r(U\wedge V),\qquad r(0)=0.
\]
Assume completeness for $\delta(U,V)=r(U\vee V)-r(U\wedge V)$.
For a finite total mass $M>0$, apply the construction to $r/M$.
On returning to $r$, the joint weight measure has mass $M$,
and squared flag distances and integrated rank distances
are multiplied by $M$. In particular the last inequality in
\eqref{flaglayerdistance} becomes
\[
 \int_{\mathbb R}\delta(X(t),Y(t))\,\dd t\le \sqrt M\,d(X,Y).
\]
At mass zero faithfulness leaves only one element. Both lattice operations contract $\delta$
in either argument, by comparison first on nested pairs
and then through the meet. Monotone sequences converge,
since their ranks converge and rank differences give their
distances. The limits are suprema or infima by closedness
of the order relation.

\subsection{Triangle and comparison inequalities on two chains}
\sectionopening{In this subsection, we use the joint distribution on two chains to prove the triangle inequality and the comparison inequality \eqref{flagcn}.}

For finite decreasing flags $X,Y$ list their steps as
increasing chains $0=U_0<\cdots<U_m=\top$ and
$0=V_0<\cdots<V_n=\top$, with descending weights
$a_i,b_j$ on the increments. Write $D_{ij}=U_i\wedge V_j$
and
\[
 p_{ij}=r(D_{ij})-r(D_{i-1,j}\vee D_{i,j-1})\ge0 .
\]
By modularity these are double differences. To a lower
set $H$ in the product of the two index chains assign
$D(H)=\bigvee_{(i,j)\in H}D_{ij}$.

Then
\begin{equation}\label{gridflag}
 r(D(H))=\sum_{(i,j)\in H}p_{ij},\qquad
 D(H)\wedge D(K)=D(H\cap K).
\end{equation}
Indeed in any ordering respecting the product order
the increment at $(i,j)$ is at most $p_{ij}$, since
both predecessors have been included. The sums agree
at the last index so all increments are exact. Put
$H$ first to obtain the rank formula. Joins correspond
to unions, hence the meet formula follows by rank and
inclusion.

Thus nonincreasing functions of the two indices
give flags by their upper level sets, with all pair
distances equal to the corresponding $L^2(p)$ distances
by \eqref{gridflag}. In particular $X,Y$ correspond
to $a_i,b_j$, and every nonnegative linear combination
has this interpretation. This is the common splitting
needed for the two-flag sum formula. It requires no
choice of a subobject complementing each increment.
The statement concerns monotone functions on this
grid. Arbitrary signed changes of weights require
additional splittings.

\begin{lemma}[Comparison for finite flags]\label{flagsegmentcomparison}
The two-flag distance is a metric on finite flags. The unique
segment from $X$ to $Y$ is given by the weights $(1-s)a_i+sb_j$
on the common grid. Its point $Z_s$ satisfies
\begin{equation}\label{flagcn}
 d(Z_s,W)^2\le (1-s)d(X,W)^2+s d(Y,W)^2
                   -s(1-s)d(X,Y)^2
\end{equation}
for every finite flag $W$ and every $s\in[0,1]$.
\end{lemma}
\begin{proof}
Write $Z_s$ for the flag of $(1-s)a_i+sb_j$, $0\le s\le1$.

Then
\[
 d(Z_s,Z_t)=|s-t|d(X,Y),\qquad
 Z_{(s+t)/2}=m(Z_s,Z_t)
\]
by \eqref{gridflag}, since intersecting the two upper
sets and taking their joins computes the upper sets
of the averaged weight. Reversing the signs of the
weights in \eqref{flagmid} converts its increasing
convention to the present one. Iteration at dyadic
points gives \eqref{flagcn} for dyadic $s$ and any third finite flag $W$.
At this stage the triangle inequality is still to be
proved.

For dyadic $0<s<1$ discard the left side and
take the infimum of $d(X,W)^2/s+d(Y,W)^2/(1-s)$.
This gives $d(X,Y)\le d(X,W)+d(W,Y)$, including the
case of a vanishing term. Distance zero forces equality
of all threshold steps by \eqref{gridflag}. Continuity
now gives \eqref{flagcn} for every $s$, and the same
inequality implies uniqueness of segments. Applied
twice it bounds the distance squared between points
on two sides of a triangle by that in its Euclidean
comparison triangle, since both applications are
equalities in the plane.

In particular
\[
 d(m(X,Y),m(X',Y'))\le
       \tfrac12\big(d(X,X')+d(Y,Y')\big)
\]
by inserting $m(X',Y)$. Thus $\boxplus=2m$ is
contracting in either argument. The law of each
sum, its mean, and the polarization formula follow
by integrating the corresponding functions on the grid.
\end{proof}

\subsection{Completion by square-integrable flags}
\sectionopening{For a Cauchy sequence, \eqref{flaglayerdistance} gives convergence of the steps of a subsequence at almost every threshold. Proposition~\ref{squareflagcompletion} uses this to recover a square-integrable flag.}

Take decreasing left-continuous flags $X(t)$ with
limits $\top,0$ at $-\infty,+\infty$, respectively,
and square-integrable real rank law
$\Pr(f\ge t)=r(X(t))$. For two flags use the joint law
\[
        \Pr(f\ge s,g\ge t)=r(X(s)\wedge Y(t)).
\]
\additionalresult
\begin{proposition}\label{squareflagcompletion}
The completion of the finite flags consists of these
square-integrable flags with
\[
 d(X,Y)^2=\mathbb E(f-g)^2 .
\]
The centered flags form a closed subset.
\end{proposition}
\begin{proof}
The joint law exists by nonnegativity of the rectangle differences
and one-sided continuity. Equivalently take nested finite
partitions by dyadic thresholds exhausting the line.

The grid laws are consistent under coarsening and their
two marginal tails tend to zero. Clipping and rounding
the two variables give finite flags whose distances
converge to $\|f-g\|_2$ by dominated convergence.
Using three such approximations gives the triangle
inequality. Also
\begin{equation}\label{flaglayerdistance}
 \int_{\mathbb R}\delta(X(t),Y(t))\dd t
        =\mathbb E|f-g|\le d(X,Y),
\end{equation}
by integration of the disagreement of the two indicators.
Thus zero distance implies equality by left continuity.

For completeness let $X_j$ be Cauchy, passing to a
subsequence with summable successive distances.
By \eqref{flaglayerdistance} its steps converge in rank
at almost every threshold. On that full measure set
the limits form a decreasing chain. Take the meet of
its values along thresholds increasing to $t$ from
below to define $X(t)$ everywhere.

Monotonicity and
faithfulness show that this changes the given limits
at most at the countably many jumps of their ranks.
If $\sup_j\|X_j\|\le C$, both tails at distance $R$
have mass at most $C^2/R^2$ in the limit, by taking
continuity points and then one-sided limits. Thus the
two endpoint conditions hold.

For $R>0$ write $T_R f=\max(-R,\min(R,f))$.
Both $T_R$ and $u\mapsto u-T_R u$ are increasing contractions.
Consequently
\[
 \sup_j\|f_j-T_R f_j\|_2\longrightarrow0.
\]
Indeed compare the tails of the Cauchy sequence with
one fixed late member in their respective joint laws,
and treat the finite initial part separately. The
marginal laws converge weakly by convergence at almost
all thresholds, so the same tail estimate holds for
the limiting law by truncating the squared tail
function first.

In particular this law has finite
second moment. For fixed $R$ the clipped flags satisfy
\[
 d(T_R X_j,T_R X)^2\le
        2R\int_{-R}^R\delta(X_j(t),X(t))\dd t\to0 .
\]
Now let $R$ tend to infinity. This proves convergence
of the subsequence and then of the entire sequence.
The centered cone is closed since
\[
 |\mathbb E f-\mathbb E g|\le \|f-g\|_2=d(X,Y).
\]
\end{proof}\endgroup

By Proposition~\ref{squareflagcompletion} all the preceding
metric inequalities, including \eqref{flagcn} of
Lemma~\ref{flagsegmentcomparison}, and
the nonnegative two-flag calculations pass to this completion. In particular the complete
CAT$(0)$ cone used for averaging is available whenever
the underlying rank lattice has the stated properties.

\section{Subquotients and maps in the rank construction}\label{rankgraphs}
\sectionopening{In this section, we return to the systems of Section~\ref{tagsystems}. We
explain which linear algebra operations survive when
zero rank is identified with zero. We work in a finite
interval and its finite powers with the induced scalar
action. A subobject always means an allowed element of
the lattice. None of the arguments below requires an
arbitrary inclusion to have a retraction.}

\subsection{Realization of finite equations on subquotients}
\label{vectorrealization}
\sectionopening{In this subsection, we realize the finite systems of Section~\ref{tagsystems} on subquotients and compute the ranks of the induced maps.}

A relation from $D$ to $E$ is a subobject of $D\oplus E$.
Use the coordinate projections for its domain and range,
swap the coordinates for its transpose, and put
\[
 SR=\operatorname{pr}_{13}
       \big((R\oplus F)\cap(D\oplus S)\big)
 \qquad(R\subset D\oplus E,\ S\subset E\oplus F).
\]
In particular composing relations is contracting in
either entry for $\delta$. The projection cannot increase
the distance, and adjoining a fixed direct factor
preserves it. The same argument works for systems of
finitely many relations with auxiliary variables. If
a relation occurs $h$ times, replacing it by another
changes the value by at most $h$ times their distance.

Here is a justification of the usual rules for manipulating
such systems. In a formal image $(A,X)$ an occurrence
of a condition $v\in (A,X)$ introduces variables $w$
with $Aw=0,\ Xw=v$. Several occurrences use separate
variables. Intersecting conditions stacks these equations,
while eliminating a variable retains the equations and
forgets its output. Thus two successive eliminations
are one elimination, and introducing an extra copy of
an output constrained to equal it changes nothing,
by substitution in both directions in the preliminary
order of Section~\ref{tagsystems}.

In particular composition
is associative and the diagonal is an identity.
All these calculations concern equations on outputs,
with a scalar operation repeated identically on all
their output tags. They therefore respect the tag rules.
The distance bound extends the identities to completed
objects.

For example a rank-zero discrepancy in a
relation involving auxiliary variables gives a rank-zero discrepancy after
eliminating any fixed number of variables. This permits
the same calculations with inclusions in the quotient,
since $R\le S$ there means $R=R\cap S$.

We apply this description to a subquotient. For $B\subset A$ use $D=A/B$ with
\[
    \operatorname{Sub}(D^n)=[B^n,A^n],\qquad
    r_D(U)=[U:B^n].
\]
When the two ranks are finite this is
\[
    r_D(U)=r(U)-n r(B).
\]
The notation $B^n$ denotes a direct power. In a sum
of different sections take the direct sums of their
numerators and denominators. For a matrix $T$ from
$n$ copies to $m$ the image and inverse image are
represented by
\[
                TU+B^m,\qquad A^n\cap T^{-1}V .
\]
Equality of representatives is imposed modulo $B$,
by requiring the difference to belong to $B$.
Changing a representative by a member of $B$ preserves
every lifted condition, since its subobject contains
the whole denominator.

Thus the calculation with auxiliary variables
still holds. In particular the diagonal is now the
relation of equality modulo $B$.
Put $K=U\cap T^{-1}B^m$. Since $TK=TU\cap B^m$ and
$K\cap\ker T=U\cap\ker T$, Lemma~\ref{tagfiniteinterval}
gives
\[
 [TU+B^m:B^m]=[TU:TU\cap B^m]=[U:K].
\]
All three lengths are at most $[A^n:B^n]$.
For a projection between different sections the same
formula uses the denominator of the target. Nested
sections reduce to one interval with rank differences
telescoping.

For $[A:B]<\infty$ the interval is closed for the
original rank metric, which agrees with its intrinsic metric. In particular for two representatives $U,V$
in the same interval one has
\[
 r_D(U)+r_D(V)-2r_D(U\cap V)
       =[U:U\cap V]+[V:U\cap V].
\]
A scalar image or inverse image on sections therefore
has the same contraction estimate as on representatives.
For a product of different sections retain the sum
of the rank differences, with no separate division
by the ranks of the individual sections. All these arguments apply also when ranks are
defined only relatively, since only differences on
the given finite intervals occur.

\Needspace{4\baselineskip}\proofstep{Graphs of maps}
A relation $G$ represents a map $D\to E$ if
\[
       \operatorname{pr}_1G=D,\qquad
       G\cap(0\oplus E)=0 .
\]
Equivalently $G^\top G$ contains the diagonal on $D$
and $GG^\top$ is contained in the diagonal on $E$.
Indeed the first condition on the products asks that
each input have an output, and the second that the
difference of two outputs at equal inputs vanish.

That difference is exactly the second projection of
$G\cap(0\oplus E)$, by subtraction and by adjoining
the zero pair. These identities for relations follow
from the linear substitutions on auxiliary variables above.
They show that any system using a map may introduce
its output once and reuse it.

In particular addition
of maps by adding the outputs at equal inputs and
composition obey distributivity, and block equations
can be imposed by graph conditions. The rank of $G$
is $r(D)$, and projection on its second factor yields
\[
 r(\ker G)+r(\operatorname{im}G)=r(D).
\]
If both objects have the same rank and the image has
that rank, the transposed relation is the inverse.

For graphs $G,H$ on the same source and target,
projection onto the first factor identifies their
intersection with the kernel of the difference. Hence
\begin{equation}\label{graphdistance}
      \delta(G,H)=2r(\operatorname{im}(G-H)).
\end{equation}
The graph conditions are closed under rank convergence.
It follows that the endomorphism algebra in
Section~\ref{slbuild} is complete for the metric there.
For $D=U\oplus V$ internally, the relation
$\{(u+v,u):u\in U,\ v\in V\}$ has full domain
and vertical part zero by the two defining identities
$U+V=D$, $U\cap V=0$.

It is the required projection.
For a countable independent decomposition exhausting
$D$, the join of the terms outside a finite set
complements their finite sum by monotone continuity.
Finite sums of maps on the separate input terms,
extended by these projections, are Cauchy as the
omitted rank tends to zero.

Their limit is unique,
since a map vanishing on the terms vanishes on
each finite sum and hence has image of rank zero.
This also justifies countable sums with independent
output blocks of summable ranks, by bounding the
image of a difference by the sum of the omitted
output ranks.

\Needspace{4\baselineskip}\proofstep{An exact realization of the finite equations}
We give a direct construction for use with the vector
notation in the polynomial arguments. Compare the first
embedding theorem of Freyd~\cite[Theorem~7.14]{freyd}. We include the argument to specify which
operations it preserves on the completed rank spaces.

\begin{proposition}\label{exactvectors}
Fix a system of powers with complete finite rank intervals
and the auxiliary variable and section rules above over a commutative
ring $R$. Its allowed sections and
graphs admit a simultaneous faithful exact realization by
$R$-modules and linear maps.

Here a linear equation uses scalar matrices on the indicated
powers or maps whose graphs belong to the given system.
When a matrix between different sections is given on representatives,
it must carry the numerator and denominator of the source into
the respective terms of the target.

For any finite list of linear
equations and membership conditions on the resulting
submodules, eliminating the auxiliary variables gives
precisely the submodule representing the solution space.
Inclusion and equality of allowed subobjects are reflected,
and arbitrary existing intersections of subobjects of
one object are preserved.

The realization may also be
chosen so that
every countable system of such conditions, with vector
parameters and finitely many arguments per condition,
has a solution if each finite subsystem does.
\end{proposition}
\begin{proof}
Take the category $\mathcal A$ of the sections, with the
graphs above as maps. All objects and graphs form sets
since the allowed subobjects in each finite power form
a set. One can include finite sums of different sections
and their sections, using the same rules.

We record why
this gives an abelian category. The diagonal and the zero
graph give identity and zero. Addition by the common-input
rule and scalar multiplication make each group of maps
an $R$-module with bilinear composition. Direct sums are
both products and coproducts by their projections and
inclusions. For a map $f:D\to E$ take
\[
 K=\operatorname{pr}_1(G_f\cap(D\oplus0)),\qquad
 I=\operatorname{pr}_2 G_f .
\]
The inclusion of $K$ and quotient onto $E/I$ are kernel
and cokernel. Indeed a graph killed by $f$ has its range
in $K$. A graph out of $E$ killing $I$ is unchanged by
adding $I$ to its input, so descends uniquely to $E/I$.

The image of $G_f$ in $(D/K)\oplus I$ has full domain
and range and zero vertical and horizontal parts, by
the two definitions. Its transpose gives the inverse.
Thus the canonical map from coimage to image is an
isomorphism. These verifications use only finite
auxiliary variable substitutions. In particular a surjection
means a graph with full range, and the pullback of a
surjection is surjective by projection of the defining
relation.

We construct a representation with two additional
properties. Every vector has a least allowed subobject
containing it, and we can solve countably many simultaneous
linear conditions. First consider variables of specified
object types $D_i$ and for each finite set $I$ of
variables a subobject
\[
 P_I\le\bigoplus_{i\in I}D_i,\qquad
      \pi_{JI}P_J=P_I\quad(I\subseteq J),
\]
with $\pi_{JI}$ the coordinate projection. Start with
one unrestricted variable per object and $P_I$ the
full direct sum. An extension of this data leaves every
old $P_I$ unchanged.

Here is one extension step. Consider a finite or countable
list of new variables together with a finite or countable
list of conditions. Each condition asks that a finite
tuple of old and new variables belong to a specified
subobject of the corresponding direct sum. For any
finite subsystem use $P_I$ on the old variables present,
allow the new variables freely, and intersect with the
specified conditions.

Require this solution object to
project onto $P_I$ for every finite subsystem. Enlarging
$I$ by further old variables preserves this property by
pullback. Add disjoint lists of new variables for all
such systems at once, one list per system. These are
set-sized choices, using natural numbers to index the
variables within a list.

For a finite selection of
conditions from different systems, the solution object
projects onto the entire old $P_I$ since the systems
have disjoint new variables. Indeed the combined
solution is the fibre product of the separate solutions
over $P_I$.

For any finite set $J$ of variables, old or new, project
these finite solution objects to $J$, including all
variables of $J$ even if unused. Define $P'_J$ to be
the intersection of the resulting decreasing directed
family. Projection to $I\subseteq J$ commutes with
this intersection. To see this for a decreasing directed
family $(U_\lambda)$ in one interval, put
$c=\inf_\lambda r(U_\lambda)$. For any two terms choose
a common smaller term. Then
\[
 \delta(U_\lambda,U_\mu)
 \le r(U_\lambda)+r(U_\mu)-2c .
\]
Thus the family converges in the complete interval.
Closedness of order identifies its limit with its meet.
The same reasoning applies to the projected family,
and projection contracts rank distance. Hence the
projection of the meet is the meet of the projections. Including $J$
in every calculation of $P'_I$ makes no difference
since unused coordinates project away surjectively.
Thus
\begin{equation}\label{liftoldvectors}
 \pi_{JI}P'_J=P'_I,\qquad P'_I=P_I\ \text{for old }I.
\end{equation}
Each new condition holds on the corresponding $P'_J$
by using the finite subsystem containing it.

Repeat through all countable ordinals. At a limit stage
take the union, using the unchanged object of each finite
tuple. This gives final data in which every countable
list of variables occurs together before some further
extension step, since the supremum of countably many
countable ordinals is countable. Set
\[
 \mathcal V(D)=\varinjlim_I
       \operatorname{Hom}_{\mathcal A}(P_I,D),\qquad
 f\longmapsto f\pi_{JI}\quad(I\subseteq J).
\]

The transition maps are injective since the projections
of solution objects are surjective. Maps from $D$ act
by postcomposition. The free variable of type $D$
distinguishes all maps from $D$ by its identity map,
so this functor is faithful. Finite sums and kernels
are computed on one common finite set of variables.
For a surjection $q:D\twoheadrightarrow E$ and a vector
represented by $f:P_I\to E$, impose on a new variable
$y$ of type $D$ the condition
\[
           (x_I,y)\in\{(x,y)\in P_I\oplus D:q y=f(x)\}.
\]
The displayed relation is a kernel and projects onto
$P_I$ by pullback. Thus it was included in the next
extension, and the coordinate $y$ gives the required
lift. This proves exactness.

For a vector $v$ represented by $f:P_I\to D$ put
$S(v)=\operatorname{im} f$. This is well defined since
$\operatorname{im} f\pi_{JI}=\operatorname{im} f$.
Identifying a subobject with the image of its inclusion,
we have
\begin{equation}\label{leastvector}
 v\in\mathcal V(A)\ \Longleftrightarrow\ S(v)\le A,
 \qquad \mathcal V\left(\bigcap_i A_i\right)
               =\bigcap_i\mathcal V(A_i).
\end{equation}
The equivalence is factorization through $A$ at one
finite stage. The vector from a free variable with
map $A\hookrightarrow D$ has $S(v)=A$, so inclusion
is reflected. Sums are images of addition and
existence of an auxiliary variable is an image under projection.
Exactness preserves these operations.

Finally consider a countable system with parameters
in the resulting modules, every finite subsystem of
which has a solution. Represent its parameters by maps
on finite tuples, all available at some countable stage.
Use graphs of these maps to impose the conditions on
the tuples and the new variables. Each finite subsystem
passes the required projection test.

Indeed take a
solution in the final modules and represent the finitely
many vectors involved on a common $P_J$. By
\eqref{leastvector} the map from $P_J$ factors through
the finite solution object. Its projection onto the
old parameter tuple is $\pi_{JI}:P_J\to P_I$, which
is surjective. Since $P_I$ was unchanged, the test
already held at the indicated stage. Consequently
the next extension supplied a whole list of variables
satisfying the system. Their coordinate maps give a
simultaneous solution.
\end{proof}

A symmetry of the system acts on free variables by type
and on each subsequent list by transporting its defining
conditions, keeping the indices in that list. Intersections
and coordinate projections commute with this action.
It therefore descends to $\mathcal V$ with composition
given by the original group law. For a scalar automorphism
the action on vectors is semilinear.

For $R$ a field the construction gives ordinary vector
spaces. A polynomial matrix on a finite coefficient
list therefore acts on actual vectors. The rank
assigned to an allowed subspace remains its original
real dimension function $r$. In particular a directed join of polynomial images is
formed in the rank lattice.

The finite images may be
computed on vectors, but their algebraic union need not
represent that join. The representation gives
no rank to an arbitrary linear complement. In particular
a projection used as a morphism must still have its
graph in the model.

\begin{lemma}\label{integralvectors}
At a fixed prime one may realize all integral precisions
$m\ge1$ simultaneously by quotients $V/p^m V$ of one
complete separated torsion-free $\Z_p$-module $V$.
The projections of each closed object are the reductions
of a closed submodule of $V$. For a pure object that
submodule is saturated in $V$.
\end{lemma}
\begin{proof}
Take the system of all bounded intervals with integral
endpoints at this prime. A finite list can be placed
in one interval by \eqref{prectower}, using the largest
precision and smallest lower endpoint. Enlarge the
interval by lifting every relation including its full
denominator.

By the auxiliary variable rule for sections all the
equations, graphs, compositions and dimensions agree
on overlaps. Thus one can take maps represented at
any common stage, identifying them at larger stages.
The interval of subobjects of a fixed section is
unchanged on enlarging the quotient. Indeed the
denominator contains the new projection kernel and
every intermediate object is the full preimage of
its projection.

Indeed let the retained tuples have arities $r_i$ and precisions
$d_i$. At a common depth $e\ge\max_i d_i$, a presentation
with outputs $X_i u$ is lifted by imposing
\[
                z_i-X_i u\in O_{d_i}^{r_i}
\]
on representatives of the retained variables, leaving every
auxiliary equation at its original precision. Conversely projection
changes only the precision of the outputs in this presentation.
The kernel on these slots has length $\sum_i r_i(e-d_i)$.
Every full inverse image and its denominator acquire this same
summand, by adjoining the slots one at a time in \eqref{prectower}.
Intersections of full inverse images are full inverse images.
The correspondence is therefore isometric and extends to the
closures, even when the auxiliary precisions of the approximating
presentations are unbounded.
Every verification of the category rules above takes
place at one stage. Apply Proposition~\ref{exactvectors}
over $\Z_p$ and write $V_m=\mathcal V(O_0/O_m)$.
Multiplication and translation agree by
Section~\ref{localmodel}. For integers $m,n>0$ this gives
\[
 0\longrightarrow V_n\xrightarrow{\,p^m\,}V_{n+m}
                \longrightarrow V_m\longrightarrow0 ,
\]
where the first arrow means multiplication on any lift.
The injections commute with reduction in $n$.

Set $V=\varprojlim_n V_n$. The projections are onto
by successive lifting. For a sequence vanishing at
level $m$, read its coordinates at $n+m$ through the
first arrow. The preimages are unique and compatible,
so form the unique element of $V$ whose $p^m$ multiple
is the sequence. This proves all the assertions about
$V$.

Likewise for a closed object $A$ the submodules
$\mathcal V(A_n)\subset V_n^r$ have surjective
transition maps, so their inverse limit is closed and
has precisely those projections. If $A$ is pure, at
each $n+m$ its intersection with the kernel of reduction
to $m$ is the translate of $A_n$ by $m$. Thus the same
division of a sequence by $p^m$ stays in the submodule.
\end{proof}

For this realization the inverse limit also respects
the closed intersections of Section~\ref{satproof}.
To see the lifting step, let $X_n$ be subobjects in
the finite quotients with $\pi_{nm}X_n\le X_m$ for
$n\ge m$. Put
\[
             Y_m=\bigcap_{n\ge m}\pi_{nm}X_n .
\]
For $l\ge m$, continuity of projection in the rank
metric gives
\[
 \pi_{lm}Y_l=\lim_{n\to\infty}\pi_{lm}\pi_{nl} X_n=Y_m .
\]
Thus the maps on the $\mathcal V(Y_m)$ are surjective.
Starting with any vector in $\mathcal V(Y_m)$ we may
lift recursively. Conversely any compatible vector
sequence in the $\mathcal V(X_n)$ belongs at each
precision to $\mathcal V(Y_m)$ by \eqref{leastvector}.
This proves the assertion for intersections by taking
$X_n=A_n\cap B_n$.

For images take compatible vectors
$y_n\in\mathcal V((TA)_n)$. Use the countable system
\[
     x_n\in\mathcal V(A_n),\qquad Tx_n=y_n,\qquad
                   \pi_{nm}x_n=x_m\quad(n\ge m).
\]
Every finite part has a solution by lifting at its
largest precision and projecting. Thus we can solve
the system simultaneously. Writing $A_\infty$ for
the represented closed submodule gives
\[
          (TA)_\infty=T A_\infty,\qquad
          (A+B)_\infty=A_\infty+B_\infty .
\]
The second identity applies the first to addition.
This also proves the corresponding assertion for
finite systems of homogeneous integral equations on
closed subobjects by intersection and projection.

There is a distinction between joins in rank
and algebraic unions. If $A_j$ increase strictly to
$D$ in rank, the vector given by the identity on the
free variable of type $D$ lies in no $\mathcal V(A_j)$.
Thus the saturation by an increasing limit in
\eqref{incsat} is still an operation in the rank
model. More precisely let $\langle U\rangle_m$ be
the smallest represented subobject at precision $m$
containing a set $U$ of vectors, which exists by
\eqref{leastvector}.

For a closed $A$ one has
\begin{equation}\label{vectorsat}
 \mathcal V((\widehat A)_m)=
 \left\langle
 \bigcup_{s\in\Z_{\ge0}}\{x\bmod p^m:x\in V^r,\
                                      p^s x\in A_\infty\}
 \right\rangle_m .
\end{equation}
Indeed at fixed $s$ the vectors inside the braces
form $\mathcal V((A^{(s)})_m)$. This follows by the
closed intersection just proved and division on the
last $m$ layers of the quotient at $m+s$. Integers are
cofinal in \eqref{incsat}. Taking the smallest allowed
upper bound proves \eqref{vectorsat}.

\subsection{Completed lattices and compatibility at finite precision}
\label{allprecision}
\sectionopening{In this subsection, we recover the relative lengths of completed lattices from their reductions at finite precision by \eqref{completeclength}.}

We now include the lattices of Section~\ref{localmodel} that
need not be contained in any $O_{-a}^r$. This requires
care even at one precision. For instance in a product
of ordinary local lines with weights $2^{-j}$, $j\ge1$,
the family with $j$th component $p^{-j}\Z_p$ has length
$\sum_j j2^{-j}=2$ above the unit lattice.

Its
intersection with the box at $-a$, for $a$ a positive
integer, loses $2^{1-a}$ in length. No fixed box gives
the whole object. In an exact representation the free
variable of the full quotient would be missed by the
union of these boxes.

Let $\mathcal L_r$ be the $d_1$-completion of the
finite-volume lattices constructed in Section~\ref{localmodel},
$L_b=O_b^r$, with the arity determined by the expression.
At depth $n$ use the collection
\[
 \mathcal U_n(r)=\{B\in\mathcal L_r:L_n\le B\},
 \qquad |B|_n=\nu(B)+rn .
\]
We use $B$ for the full lift and $B/L_n$ for the object
of length $|B|_n$. The projection of a full lift from
$m$ to $n\le m$ will be written $\rho_{mn}B=B+L_n$.

\begin{lemma}\label{windowcategory}
All sections of the $\mathcal U_n(r)$ with finite $r$
and integral $n\ge0$ have one exact realization as in
Proposition~\ref{exactvectors} over $\Z_p$. It restricts
to the systems of Lemma~\ref{integralvectors}. There
are modules $W_n$ in which the realized $B/L_n$ are
submodules of $W_n^r$. Projection is surjective and
multiplication on lifts gives isomorphisms
\begin{equation}\label{windowp}
 W_{n+1}\twoheadrightarrow W_n,\qquad
 W_n\xrightarrow[\sim]{p} W_{n+1}.
\end{equation}

The composite in either order is multiplication by $p$
on the corresponding module.
\end{lemma}
\begin{proof}
First fix $n$. The collection is closed and complete
for $d_1$. For each $B$ let $B(a)=B\cap L_{-a}$.
For $a\ge0$ one has
\[
 d_1(B,B(a))=[B:L_{-a}]\longrightarrow0,\qquad
 0\le |B|_n-|B(a)|_n=[B:L_{-a}].
\]
Indeed approximate by a bounded lattice and use the
directed triangle inequality. Thus this is the completion
of the increasing system of boxes at this depth, with
no change of length units. Subobjects in a fixed interval
are obtained in the same way, truncating the two endpoints
and all intermediate objects together.

For finite equations first place a bound $B/L_n$ on
each variable, with a separate bound for each tuple.
A relation already bounds all its coordinates by its
projections. At cutoff $a$ do the calculations inside
$L_{-a}/L_n$. Enlarging this box preserves the result
for the same bounded data by the description by auxiliary variables.
Every occurrence of a varying relation or bound contributes
at most its $d_1$ change in the projected solution.

For example a constraint $Tx\in Y$ on $x\in X$ is
the projection of
\[
                 (X\oplus Y)\cap\{(x,Tx)\}
\]
at this precision. Compare any two cutoffs in the
larger box using the same graph there. Entries of
$\Z_p$ act by reduction as in Section~\ref{localmodel}, with
the reductions agreeing on the smaller box. The total
error therefore tends to zero with the sum of the
discarded lengths, counting repetitions. All finite
auxiliary variable identities and rank equalities pass to the
limit. In particular this argument needs no finite
length for the graph on the entire union of the boxes.

For clarity fix $B\ge L_n$ and $\alpha\in\Z_p$.
On $B(a)/L_n$ use an integer representative of $\alpha$
modulo $p^{n+a}$ for integral $a\ge0$. Its graph $G_a$
in two copies of $B/L_n$ is independent of that choice.
For $a'\ge a$ the restrictions agree, whence
\[
      G_a\le G_{a'},\qquad
      \delta(G_a,G_{a'})=|B(a')|_n-|B(a)|_n .
\]
Thus the limit has domain $B/L_n$ and zero vertical part.
It preserves every allowed subobject by applying the same
construction to its intersections with the boxes.
The ring identities follow by composition and addition on
the common bounded domains and continuity of the finite
relations. In particular, for any allowed graph the coordinatewise
action preserves the graph, so scalar multiplication commutes
with the map. This gives a central $\Z_p$-action, also on
sections by passage to their denominators.

For $m\ge n$ lift $B/L_n$ as the section of $B/L_m$
by $L_n/L_m$. The preimage rule of \eqref{prectower}
passes to these objects since
\[
         |B|_m-|B|_n=r(m-n),\qquad
         \rho_{mn}(B\cap L_{-a})=(\rho_{mn}B)\cap L_{-a}
\]
in the second formula for $B\in\mathcal U_m(r)$.
The last identity is modularity. In a section with
lower endpoint containing $L_n$, the intermediate
lifts at depth $m$ are exactly the same lattices as
at depth $n$.

The full denominator has to be included
also on every tuple of outputs of a relation. With this
convention all projected equations agree on passage
to $m$, by the bounded calculation and the error bound
just proved. We may therefore take all sections and
graphs using a common depth for each finite diagram.
Their object and arrow collections are sets and the
subobject intervals are complete with finite rank.
Apply Proposition~\ref{exactvectors} once to this system.

In all bounded diagrams below we take the restriction of
this same functor. In particular, the maps to smaller
precisions and their kernels belong to the one system
on which exactness and preservation of countable
intersections are being used.

Define
\[
 W_n=\varinjlim_{B\in\mathcal U_n(1)}
                  \mathcal V(B/O_n),
\]
using inclusions and sums for common upper bounds.
Every $B/L_n$ in arity $r$ embeds into a power of
a single such object by taking the sum of its
coordinate images as upper bound. All choices agree
in a larger power, where inclusions, sums, intersections
and coordinate equations are realized exactly. In
particular any individual vector tuple is tested in
some finite-length object. Every $B/L_n$ receives the
surjection from $B/L_m$, of kernel $L_n/L_m$. Thus
the induced projections $W_m^r\to W_n^r$ are onto
with precisely $\mathcal V(L_n/L_m)$ as kernel.

On $B/L_n$ the graph taking a lift to its multiple
at depth $n+1$ is an isomorphism onto
$pB/L_{n+1}$. On bounded objects this is the kernel
and image calculation of Section~\ref{localmodel}. On
arbitrary $B$ use the same calculation on $B(a)$,
lifting first to $n+1$ and then passing to the limit
of the graphs.

The full domain, image and zero kernel
conditions persist by the finite equations above.
Translation by one bijects the two collections of
lattices. Taking the directed union proves
\eqref{windowp}, with both composites given by the
same calculation on lifts.
\end{proof}

Put $W=\varprojlim_{n\ge0}W_n$. By \eqref{windowp},
multiplication by $p$ on $W$ is invertible. Indeed read
the coordinate at $n+1$ through the inverse isomorphism
to obtain the divided coordinate at $n$. These maps
commute with projection. Thus $W$ is a $\Q_p$-space and
\[
 O_0=\ker(W\to W_0)=\varprojlim_m\mathcal V(O_0/O_m),
 \qquad O_n=p^n O_0=\ker(W\to W_n).
\]
In particular this $O_0$ serves as $V$ in
Lemma~\ref{integralvectors}. We have made no assertion
that $W$ is the union of $p^{-a}O_0$.

\begin{proposition}\label{localmodule}
In $W^r$ let $\mathcal C_r$ consist of the inverse limits
of $\mathcal V(S_n/L_n)$ with
\begin{equation}\label{compatibleC}
 S_n\in\mathcal U_n(r),\qquad S_m+L_n=S_n\quad(m\ge n).
\end{equation}
This class contains zero and contains $\mathcal L_r$ by
$B\mapsto(B+L_n)_n$. It is closed under finite products,
sums, intersections, integral images and
$S\cap T^{-1}U$ for integral matrices $T$ and $S,U$
in the respective classes.

The length and shifts satisfy
\begin{align}
 [S:U]&=\sup_n [S_n:U_n],\label{completeclength}\\
 [TS:U]&=[S:S\cap T^{-1}U],\label{completecmap}\\
 (p^t S)+L_b&=p^t(S+L_{b-t}),\qquad
             p^t S\le S\quad(t\ge0).\label{completecshift}
\end{align}
The floor identity holds for all real $b,t$. Shifts
form an isometric action for the directed lengths,
and $q S=p^{v_p(q)}S$ for every nonzero integer $q$.
The extended metric $d_1$ is complete and
$\mathcal L_r$ is the component at finite distance
from $L_0$.
\end{proposition}
\begin{proof}
Every projection from the inverse limit onto its
prescribed object is surjective by successive lifting.
Inclusions are therefore equivalent to all the
componentwise inclusions.

The family of $B\in\mathcal L_r$
is faithful since
\[
       [L_n:B]+[B:L_{-n}]\longrightarrow0 .
\]
Both terms tend to zero by approximation by a bounded
lattice. Its represented submodule when $B\ge L_n$ is
the full preimage at depth $n$, by the section rule.
Thus $S+L_n$ as a sum of submodules equals the represented
$S_n$. More generally, $S+L_b=S_n+L_b$ for $n\ge b$
by the full preimage calculation in the finite-length
objects. This also specifies all real floors.

Products are componentwise. For the image at depth $n$
take $TS_n+L_n$. Given a compatible family $y_n$ there,
ask for $x_n$ in the objects $S_n/L_n$ with
\[
             Tx_n=y_n,\qquad \rho_{mn}x_m=x_n .
\]
The displayed conditions are on finite-length objects,
including the graphs linking depths. Every finite
subsystem is soluble at its largest depth followed by
projection. The countable assertion of
Proposition~\ref{exactvectors} gives the desired
preimage in $S$. This proves the image assertion,
and also the sum assertion by addition.

For $H=S\cap T^{-1}U$ form $H(n)$ by imposing
$Tx\in U_n/L_n$ on $S_n/L_n$, using full lifts of the
solutions. Then
\begin{equation}\label{closedtestC}
              H_m=\bigcap_{n\ge m}\rho_{nm}H(n).
\end{equation}
Indeed these decreasing intersections exist inside
$S_m/L_m$. They project onto one another by metric
continuity, and a compatible tuple lies in all of them
exactly when it satisfies all tests. Here we use
\eqref{leastvector} inside each upper object.
For $T=1$ this gives intersections. If both inputs
are lattices, the meet so computed is their original
meet, since $S_n\cap U_n\to S\cap U$ in $\mathcal L_r$.
Thus the represented order, joins and meets agree with
the original ones.

The losses in \eqref{completeclength} are increasing.
This gives strictness, the directed triangle inequality
and additivity on nested triples. On $\mathcal L_r$ it
gives the original loss by the tail estimate. For
\eqref{completecmap} use rank-nullity at $n$ to get
\[
 [TS_n+L_n:U_n]=[S_n:H(n)]\le [S_n:H_n].
\]
In the other direction
\[
 [S_m:\rho_{nm}H(n)]\le [S_n:H(n)] .
\]
Let $n$ tend to infinity using \eqref{closedtestC},
then take the supremum over $m$. The case $T=1$ gives
$[S:U]=[S:S\cap U]$.

Define the family for $p^t S$ by the right side of
\eqref{completecshift} at integral $b\ge0$. The shift
on $\mathcal L_r$ preserves sums and takes $L_c$ to
$L_{c+t}$, proving compatibility and the formula at
every real floor. This proves the group law and the
isometry by cofinality. For $t\ge0$ one has
$p^t(S+L_c)\le S+L_c$ for every $c$ by the presentation
rule.

Fix a tested floor $b$ and take $c\ge b$. Since $c+t\ge b$,
\[
 p^tS+L_b=p^t(S+L_c)+L_b\le S+L_c+L_b=S+L_b .
\]
This holds at each floor and hence $p^tS\le S$.
At $t=1$ the formula at $b=n+1$ is exactly the image
under \eqref{windowp}, so agrees with actual multiplication.
Units of $\Z_p$ act invertibly on every object, proving
the scalar assertion. The image, sum and restricted
inverse image formulas consequently hold also for
rational matrices by clearing denominators.

For a $d_1$-Cauchy sequence take its limits separately
in the $\mathcal U_n(r)$. The limits satisfy
\eqref{compatibleC} by continuity and convergence is
uniform in $n$ by the Cauchy bound and
\eqref{completeclength}. Finally if $[L_0:S]<\infty$,
then
\[
        [S_0:S_n]=[S_n+L_0:S_n]=[L_0:S_n]
                     \le [L_0:S].
\]
The decreasing $S_n$ are Cauchy in $\mathcal L_r$
by additivity. Their limit has the prescribed floors
by continuity. Conversely every member of $\mathcal L_r$
has finite distance from $L_0$.
\end{proof}

\Needspace{4\baselineskip}\proofstep{Unrestricted inverse images}
We now enlarge the class of bounded presentations to
allow unrestricted inverse images.

\begin{corollary}\label{cylinderlength}
In each $W^r$ there is a class $\mathcal D_r$ of
submodules containing $\mathcal C_r$, zero and the
whole space, closed under finite sums, intersections,
products, rational matrix images and inverse images.
The length extends to this class with
\begin{align}
 [A:B]=0&\ \Longleftrightarrow\ A\le B,\qquad
 [A:B]=[A:A\cap B],\notag\\
 [A:C]&=[A:B]+[B:C]\qquad(C\le B\le A),\notag\\
 [TA+B:B]&=[A:T^{-1}B].\label{cylindermap}
\end{align}
Every monotone sequence with bounded distance from
its first term converges in $d_1$ to its supremum or
infimum as appropriate.

The finite-distance component
of $L_0$ is still $\mathcal L_r$. If $A,B$ are
lattices, then
\[
             TA+B,\qquad A\cap T^{-1}B
\]
are lattices for integral $T$. An integral split
surjection takes lattices to lattices and a split
injection pulls them back to lattices. These operations
and direct products commute with all real shifts.
\end{corollary}
\begin{proof}
For $K\le\Q^r$ let $KW$ denote the image of a basis
matrix of $K$ acting on copies of $W$.

Write $\pi_K$
for a rational quotient matrix with kernel $K$, in
arbitrary basis coordinates. Take
\[
 \mathcal D_r=\{A=X+KW:X\in\mathcal C_r,\ K\le\Q^r\}.
\]
Equivalently $A=\pi_K^{-1}(\pi_K X)$. Conversely
a preimage under $\pi_K$ of any member of the smaller
class has this form by a rational section. No member
of $\mathcal C_1$ contains $W$, since its image at
depth zero has finite length and
$|O_{-a}|_0=a$ is unbounded. Applying $\pi_K$ and
a coordinate functional now shows that $KW$ is the
largest subspace of the indicated form contained in
$A$. Call $K$ its direction.

Images, sums and products have the corresponding images,
sums and products of directions. To pull back a condition
$Tx\in Y+HW$ write it as
\[
                 Fx\in Z,\qquad F=\pi_H T,\quad Z=\pi_H Y .
\]
Choose a rational complement of $\ker F$, with
inclusion $i$, and a left inverse $u$ of $Fi$.
The preimage on that complement is
$uZ\cap(Fi)^{-1}Z$, in the smaller class. Add
$(\ker F)W$ to its image under $i$. Stacking two
quotient conditions proves the intersection assertion,
with direction the intersection of the two directions.

For $A=X+KW$, $B=Y+HW$ define
\begin{equation}\label{cylinderdir}
 [A:B]=
 \begin{cases}
   [\pi_H X:\pi_H Y],& K\le H,\\
   \infty,&K\not\le H .
 \end{cases}
\end{equation}
This is intrinsic by \eqref{completecmap} for a
change of quotient basis and its inverse. It separates
inclusions. It equals $[A+B:B]$ by the sum formula.
If $TK\not\le H$, both sides of \eqref{cylindermap}
are infinite. Otherwise $\ker F$ contains $K$.

Write
$F=J\pi_{\ker F}$ with $J$ injective. The two sides are
\[
 [FX:Z]=[J\pi_{\ker F}X:Z]
       =[\pi_{\ker F}X:J^{-1}Z],
\]
by \eqref{completecmap}, since the inverse image by
an injection belongs to the smaller class. To see the
meet rule, the case $K\not\le H$ is immediate. If
$K\le H$, work modulo $KW$. There $A$ has image
$X'=\pi_K X$, and the condition of membership in $B$
becomes $Gx\in Z$ with $G\pi_K=\pi_H$. Thus
\[
 [A:A\cap B]=[X':X'\cap G^{-1}Z]=[GX':Z]=[A:B].
\]

For $C\le B\le A$, the directions are nested.
If the outer directions differ, at least one
successive loss is infinite. With equal directions
the formula reduces to additivity after one quotient.
For the directed triangle inequality a finite right
side requires the three directions to be increasing.
Project to the quotient by the largest direction.
The first loss can only decrease by \eqref{completecmap},
and the other two are unchanged.

Apply the triangle
inequality there. In particular $d_1$ is an extended
metric. A sequence at bounded distance has constant
direction.
In the corresponding quotient a monotone sequence
is Cauchy by additivity, and complete by
Proposition~\ref{localmodule}. Order is closed there,
giving the required extremum among objects of this
direction.

For an increasing sequence any upper bound
contains the direction. In the quotient its membership
condition has the form $Gx\in Z$ as above, closed
under metric convergence by \eqref{completecmap}.
For a decreasing sequence any lower bound projects
into every term in the quotient, hence into the limit,
by the floor tests. This proves the extremum in the
whole class.

Finally $[S:L_0]$ is finite for every $S\in\mathcal C_r$
by its zeroth floor. For $TA+B$ use $B\le TA+B$,
and for $A\cap T^{-1}B$ use
\[
 [L_0:A\cap T^{-1}B]\le [L_0:A]+[TL_0:B]
                   \le [L_0:A]+[L_0:B] .
\]
For a split surjection $T$, $TL_0=L_0$, and for a
split injection $i$ one has $i^{-1}L_0=L_0$ and
$i^{-1}B\in\mathcal C$. This proves finiteness by
\eqref{cylindermap} and the component assertion.
For the commutation rules, at every real precision
$b$ the translated computation agrees with the one
at $b-t$ followed by translation, by
Section~\ref{localmodel} on bounded presentations and the
cutoff estimate in Lemma~\ref{windowcategory}.

For the restricted inverse image use
\eqref{closedtestC} with the cofinal translated
precisions. For a split injection restrict first
to $uB$ where $ui=1$, using the image rule. Products
are componentwise. The expanding shift by $t$ is $p^{-t}$.
\end{proof}

In particular the limit clause for a sequence of
lattices $S_n=S_{n+1}+L_n$ follows immediately
from \eqref{compatibleC}. A least upper bound
computed in $\mathcal C_r$ is still least in
$\mathcal D_r$. Indeed intersect any other upper
bound with the join in $\mathcal C_r$. The intersection has
zero direction and thus belongs to $\mathcal C_r$.
This applies to the bounded joins of translated
steps used below.

\Needspace{4\baselineskip}\proofstep{Changing the coefficient matrix at fixed precision}
There is a useful distinction between a bounded box and
a fixed output precision. On the former a sufficiently
accurate integral representative of a $p$-adic matrix
gives the exact value. In the latter case the following
estimate measures the possible difference.

\begin{proposition}\label{padictail}
The matrix assertions of Proposition~\ref{localmodule}
hold over $\Z_p$ and, after clearing denominators,
over $\Q_p$. The class in Corollary~\ref{cylinderlength}
can be enlarged by using all $\Q_p$-linear directions
in the finite coordinate space. If $S\in\mathcal C_r$,
$A,B\in M_{s,r}(\Z_p)$ and $A-B\in p^k M_{s,r}(\Z_p)$,
then at every real $b$
\begin{equation}\label{matrixmove}
 d_1(AS+L_b,BS+L_b)\le
     2[(A-B)S:L_b]\le 2[S:L_{b-k}].
\end{equation}

For fixed $b$ the last bound tends to zero as
$k\to\infty$. All real shifts on $\mathcal C$ commute
with these matrix images and restricted inverse images.
\end{proposition}
\begin{proof}
On a box $L_{-a}/L_n$, use reduction modulo $p^j$
for $j\ge a+n$. Every relation, including one
linking two precisions, is computed with a common
representative after placing the finite diagram in
one box. This gives precisely the $\Z_p$-action
of Lemma~\ref{windowcategory}.

The proofs of
\eqref{closedtestC} and \eqref{completecmap} apply
unchanged. For $A=p^{-h}A_0$ with $A_0$ integral,
use $AS=p^{-h}(A_0S)$ and
$A^{-1}U=A_0^{-1}(p^h U)$. Length is invariant
under the common shift. The proof of
Corollary~\ref{cylinderlength} uses only the matrix
rules and linear splittings of finite coordinate
spaces over the coefficient field. Thus it applies
with $\Q_p$ throughout.

The inclusion $AS\le BS+(A-B)S$ and its reverse
with $A,B$ exchanged prove the first inequality.
For the second, $(A-B)L_{b-k}\le L_b$ by the box
calculation. Apply \eqref{completecmap}. For $k\ge b$
one has $[S:L_{b-k}]=[S_0:L_{b-k}]$, which tends
to zero by the lattice tail estimate. To see the
shift assertion first fix a box and its translate,
using the same representative in both, and then
remove the upper cutoff as in
Lemma~\ref{windowcategory}. For inverse images use
the decreasing intersection in \eqref{closedtestC}.
\end{proof}

For example take $S$ with components $p^{-j}\Z_p$
and weights $2^{-j}$ as above. At $b=0$ put
$A=p^k$ and $B=0$. The distance on the left is
$\sum_{j>k}(j-k)2^{-j}=2^{1-k}$ for every integer
$k\ge0$. The zero map and multiplication by $p^k$
give different results at every finite $k$, despite
agreement modulo $p^k$.

\begin{corollary}\label{placeprojection}
Let $E_i$ be finitely many orthogonal idempotent
matrices over $\Z_p$ with sum one. On objects stable
under all of them, the operations of sum, intersection
and shift are componentwise, and
\begin{equation}\label{placelength}
 [S:U]=\sum_i [E_i S:E_i U]\qquad(S,U\in\mathcal C).
\end{equation}
A stable lattice is equivalently a sum of supported
objects at finite distance from their respective
$E_i L_0$. A supported object means one on which
the corresponding projector acts as the identity.
Symmetries of the generating equations preserving
the lengths, scalar matrices, floors and translations
act simultaneously on these components.
\end{corollary}
\begin{proof}
The maps $x\mapsto(E_i x)_i$ and $(y_i)_i\mapsto
\sum_i y_i$ are inverse on the indicated objects.
Each contracts the directed loss by
\eqref{completecmap}.

Apply additivity on products
at every depth and then take the increasing limit.
This gives \eqref{placelength} including infinite
values. The lattice assertion follows on taking
$U=L_0$ in both directions, and commutation with
shifts follows from Proposition~\ref{padictail}.
For example the floors of $E_i S$ within its
component are $E_i S+E_i L_b=E_i(S+L_b)$.
A supported object at finite distance from $E_i L_0$
can be completed to a lattice by adjoining the other
$E_j L_0$. The product formula therefore gives
completeness also on each component.

For the last assertion transport all the presentations
of Lemma~\ref{windowcategory} and their graphs, then
the compatible families of \eqref{compatibleC}. The
action on vectors following Proposition~\ref{exactvectors}
commutes with inclusions and projections, so acts on
$W$ by taking the two limits. The group law holds on
the presentations and persists on the limits. Thus one
action suffices for all operations on $\mathcal C$. The
projectors commute with it by reduction on boxes,
or by \eqref{matrixmove} at each fixed precision.
\end{proof}

\begin{lemma}\label{vectorscalar}
Let $j$ be a rank-preserving embedding of systems of
powers which respects the finite equations and sections
above. Using the simultaneous construction in the proof of
Proposition~\ref{exactvectors} on both systems, we obtain
compatible injections
\[
       \iota_D:\mathcal V(D)\longrightarrow\mathcal V'(jD),
       \qquad S(\iota_D v)=jS(v).
\]
Here scalar multiplication is transported by the given
map of coefficient rings. In particular in the regular
extension \eqref{regularmodel} one has an injection
\begin{equation}\label{vectorscalarmap}
 E\otimes_K\mathcal V(D)\hookrightarrow
                  \mathcal V'(D_E),\qquad
     \sum_i\omega_i\otimes v_i\longmapsto
                           \sum_i\omega_i\iota_D(v_i).
\end{equation}

For every allowed $E$-subobject $S\le D_E$, the
preimage of $\mathcal V'(S)$ in these basis coordinates
is exactly $\mathcal V(eS)$.
\end{lemma}
\begin{proof}
Use the same stages in the two constructions, distinguishing
section names by their presentations. Transport the free
variables and then each list of new variables with all its
conditions. At a successor step every finite projection
test is preserved. On the transported variables the new
solution objects are precisely the transports of the old
ones.

In fact one may omit every additional list in the
target from a projection calculation on those variables.
Its finitely many conditions project onto the full old
solution object, even after pullback along the conditions
already imposed. Any additional old variables project
away by \eqref{liftoldvectors}. For a decreasing directed family $(D_\lambda)$ of projected
solution objects in one finite interval, put
$D=\bigcap_\lambda D_\lambda$. Then
\[
 \delta(jD_\lambda,jD)=r(D_\lambda)-r(D)\longrightarrow0.
\]
Indeed one can choose a decreasing sequence with ranks tending
to the infimum. Its limit lies below every $D_\lambda$ by
directedness and contraction of meet. As the order is closed,
every lower bound of the $jD_\lambda$ lies below $jD$.
Thus $jD=\bigcap_\lambda jD_\lambda$ even in the larger system. This proves
the assertion inductively, the union stages being immediate.
Thus $[f:P_I\to D]\mapsto[jf:jP_I\to jD]$ is well
defined and injective, with the asserted least subobject
by preservation of images.

For \eqref{vectorscalarmap} write $U=S((v_i)_i)$
for the least subobject of the tuple, using $S(\cdot)$
as in \eqref{leastvector}. The least subobject of
the image is $B(U_E)$ with $B((x_i)_i)=\sum_i\omega_i x_i$,
since postcomposition takes the image of a map to
the image of that subobject. In regular coordinates
\[
 B(U_E)\le S
 \ \Longleftrightarrow\
       \sum_i[\omega_i]_\omega U\le eS
 \ \Longleftrightarrow\ U\le eS .
\]
The second equivalence uses stability of $eS$ under
the multipliers and their inverses. This proves the
preimage assertion and, at $S=0$, injectivity.
\end{proof}

In the residue construction this applies to each
finite field in Section~\ref{fieldextension} and to its
isometric inclusion in the rank completion. Equivalently,
map the prime field variables directly into that
completion. Any finite dependence over
$\overline{\mathbb F}_p$ occurs over one $E_j$, where
the calculation of the least subobject in
\eqref{vectorscalarmap} applies.

For comparison at precision one, restrict the scalars of
the prime field system along $\Z_p\twoheadrightarrow\mathbb F_p$.
On $O_0/O_1$ and its sections the $\Z_p$-action factors through
this same quotient. A matrix over $\mathbb F_p$ may therefore
be represented by any integral lift, independently of the
lift, and the projection and incidence equations are unchanged.
Apply the embedding assertion over $\Z_p$. On these objects
the resulting injection is $\mathbb F_p$-linear. Thus we may
use the representation of the prime field system as a common
source, mapping it into the precision-one part of the integral
representation on one side and into the scalar extension on
the other. For a tuple from the common source, membership
in a transported subobject can be tested in either target by
the least-subobject identity of Lemma~\ref{vectorscalar}.
Neither injection is required to be onto. In particular
we do not assert that every vector after rank completion
has an expression over some finite field.

\subsection{Common projections and their limits}
\sectionopening{In this subsection, we construct the common projections of Lemma~\ref{spectralblocks} and study their limits under refinement.}

\begin{lemma}\label{spectralblocks}
In this rank model let $(n_i,n_i')_{1\le i\le h}$
be mutually split opposite pairs of centered flags.
For finite partitions of their weight axes at continuity
points, the interval projections have a common direct
sum decomposition. A flag splitting along every pair
is the sum of its restrictions to these blocks, in
the sense that each step is their direct sum.

The same holds for simultaneous scalar equations on such steps,
and more generally for maps intertwining the indicated projections
on source and target. Arbitrary real linear combinations of the
$n_i$, using $n_i'$ for the negative sign, have the
corresponding joint weight law.
\end{lemma}
\begin{proof}
For one pair and a continuity point $t$ the joint
weights are $(f,-f)$, since the norm of the sum
is zero. Hence $n(t),n'(-t)$ have zero intersection
and their ranks sum to one. They give a projection
$e_t$ by the graph construction.

More generally write $n(t+)=\lim_{s\downarrow t,\ s>t}n(s)$.
The complementary pairs at an arbitrary threshold are
\[
  \big(n(t),n'((-t)+)\big),\qquad
  \big(n(t+),n'(-t)\big).
\]
Indeed they are obtained by approaching $t$ through
continuity points from below and above, respectively.
For either pair $(U,V)$ the graph of the projection
onto $U$ along $V$ is
$\{(x,y):y\in U,\ x-y\in V\}$.
Thus this projection is available in every closed
system containing the two terms. The reversal of the
threshold comes from the real weight $-f$, also in
characteristic two.

For a subobject $S$
write $1_S$ for the flag with weights one on $S$
and zero on the quotient. By integrating the joint
distribution functions,
\begin{equation}\label{projectordefect}
 -(1_S,n)_0-(1_S,n')_0
 =\int_\R\big(r(S)-r(S\cap n(t))-r(S\cap n'(-t))\big)\dd t .
\end{equation}
Indeed substitute $-t$ in the second integral, so
the two subtracted negative half-line terms add to
$r(S)$ almost everywhere. The integrand is nonnegative
at every continuity point, where it vanishes precisely
when $e_t S\subset S$.

For a flag $x$ integrate this
identity with $S=x(s)$ first on $[-A,A]$, giving
the formula for the clipped flag since $n,n'$ have
zero mean. Let $A$ increase to infinity. The integral
of the defect is zero if $x$ splits along the pair.
For almost every $s$ the integrand thus vanishes at
every continuity point $t$, by rank continuity there.
Approximate any $s$ from below by such levels and
use closedness of the stability condition. This
also proves the converse.

For $s<t$ in one pair, nested images and reversely
nested kernels give $e_s e_t=e_t e_s=e_t$.
For distinct pairs each projection preserves both
the image and kernel of the other by
\eqref{projectordefect}, so they commute as well.
Adjoin $e_{-\infty}=1$, $e_{+\infty}=0$ and take
consecutive differences. Products with one difference
from each partition are idempotents with pairwise
zero products and sum one.

Their images therefore
give the asserted decomposition. Every solution vector for
a scalar equation may be projected on each block,
and the finitely many resulting solution vectors may be
added. This proves the statement also after elimination
of variables.

The block ranks give consistent masses under refinement
since each subdivided projection is a sum of the finer
ones. They determine a joint probability law by
refining at countably many dense continuity levels,
using the marginal tail bounds as in
Section~\ref{flagcompletion}. On each finite decomposition
one may assign any real weights to the blocks.

Opposition negates them and addition adds them by
\eqref{gridflag}. Approximate each coordinate in
$L^2$ by interval steps of this kind. The error for
a sum with coefficients $a_i$ is at most the sum
of the individual errors times $|a_i|$. Passage to
the limit proves the law, without any independence
assumption.
\end{proof}

\Needspace{4\baselineskip}\proofstep{Generated models and limits}
Begin with designated subobjects and in every power
close under sums, intersections, products and scalar
images and inverse images, including the zero and full
objects. Taking metric closures leaves all these
operations defined by their distance bounds. Graphs
used in this smaller model must themselves belong
to it. In particular the projections just constructed
are available whenever both complementary terms
belong to it.

For a group preserving the designated
objects as a family, each symmetry preserving ranks
of words acts isometrically on the closures. Indeed
the distance of two words is given by three word
ranks. For a single map of generating lists preserving
those ranks this gives an isometry onto the generated
target, with every operation preserved by continuity.

Finally for models over a common field with bounded
total ranks take the metric ultraproduct in every
power. Dimension, lattice identities, equations and
rank-nullity pass to the limit by the distance bounds.
For an inclusion required only in the limit replace
the smaller term by its meet with the larger, which
changes its class by zero.

For a section this permits
choosing nested representatives. The diagonal argument
of Section~\ref{tagsystems} gives completeness for the
ultrafilters with a diverging integer used here.
Alternatively complete the quotient and extend its
operations.

Thus the finite sums of successive sections
used in Section~\ref{gradelimit} and their limits satisfy
the same linear rules. A new graph in the limit need
only satisfy the graph conditions there. The proof
does not assume a lifting of such a graph to exact
isomorphisms at the finite stages.

\begin{corollary}\label{parametertransport}
Let $j$ be an embedding as in Lemma~\ref{vectorscalar}
between two systems containing all the indicated integral
quotients, commuting with their projections and the maps
given by multiplication on lifts. Use the representations
of Lemma~\ref{integralvectors}. Denote the induced map on
inverse limits by $i:V\to V'$. Consider a countable list
of conditions on countably many integral variables, each
condition given by an allowed linear relation on a finite
tuple of reductions at finite, possibly different depths.

For any fixed finite tuple of outputs let $P$ be the set
of attainable values in $V^r$, and $P'$ the corresponding
set for the transported conditions. Then
\begin{equation}\label{outputreflection}
                 (i^r)^{-1}P'=P .
\end{equation}
The same is true with prescribed vector parameters
transported by $i$. Without parameters the projections
of the two solution sets at every depth are represented by
corresponding subobjects.

This applies also with membership
conditions in closed objects given by their quotients.
\end{corollary}
\begin{proof}
Take the injections of Lemma~\ref{vectorscalar} for
the whole system of sections. They commute with all
the projection graphs, hence give $i$. For a finite
system with specified values $v$ of the parameters and
outputs in the relevant sections, write $D$ for the
projection of the homogeneous solution object to
these slots, treating the parameters as variables.

By \eqref{leastvector} the two solvability tests are
\[
 S(v)\le D,\qquad jS(v)\le jD .
\]
They are equivalent since order is reflected. In
particular this argument works when several entries
of $v$ are reductions of one given vector.

For each unknown use variables at every positive depth
and adjoining equations between consecutive depths.
Impose the values of the retained tuple at every depth.
The preceding calculation compares all finite subsystems.
By Proposition~\ref{exactvectors} these subsystems are
soluble precisely when the entire list is soluble.
The adjacent equations now give vectors of the inverse
limit. This proves \eqref{outputreflection}.

To prescribe
only one output depth $m$ without parameters, let $D_{F,m}$
be the projection onto these slots for a finite subsystem
$F$, leaving the slots unrestricted when unused. Thus
\[
 D_m=\bigcap_F D_{F,m},\qquad
 jD_m=\bigcap_F jD_{F,m},\qquad
 r(D_m)=\inf_F r(D_{F,m}).
\]
Indeed the directed intersections are rank limits, and
the represented vectors in them are exactly the attainable
ones by the same solvability argument.
For instance $pz=0$ tested only at depth $m$ permits
$p^{m-1}V/p^mV$ there. Testing at depth $m+1$ already
reduces that output to zero.
\end{proof}

The preceding example concerns the projection of a kernel.
For the index of an image we likewise keep one closed
submodule fixed as the precision varies.

\begin{lemma}[The index at two depths]\label{twodepthindex}
Let $A\subseteq\Lambda$ be a closed integral object as in
Proposition~\ref{localmodule}. Write $\widehat A$ for its
saturation, $l_j=\ell_j(A)$ for its length at depth $j$
and $l_0=0$. Then
\[
 0\le l_{2m}-2l_m \ \uparrow\ [\widehat A:A]_p
       \qquad (m\to\infty,\ m\in\N).
\]
The limit may be infinite. For a family $A_p$ one may
use the same $m$ at every prime in the sum with weights
$\log p$.
\end{lemma}
\begin{proof}
For integers $m,s\ge0$, equation~\eqref{incsat} gives
\[
 g(m,s):=l_{m+s}-l_s-l_m
       =\ell_m(A^{(s)})-\ell_m(A).
\]
Since $A^{(s)}$ increases from $A$ to $\widehat A$,
continuity of length at fixed depth gives
\[
 0\le g(m,s)\uparrow\ell_m(\widehat A)-l_m
                 \qquad(s\to\infty).
\]
Integer shifts are cofinal among nonnegative real shifts.
Symmetry makes $g$ increasing in $m$ as well. Hence for
$j=\max(m,s)$ we have $g(m,s)\le g(j,j)$, and by
\eqref{completeclength}
\[
 [\widehat A:A]_p
   =\sup_m\big(\ell_m(\widehat A)-l_m\big)
   =\sup_{m,s} g(m,s)=\sup_j g(j,j).
\]
Apply monotone convergence to $\sum_p(\log p)g_p(j,j)$.
\end{proof}

For example take $A=p^\nu\Z_p\subseteq\Z_p$,
$\nu\ge0$ integral. Then
\[
 l_j=(j-\nu)_+,\qquad
 l_{2m}-2l_m=
 \begin{cases}
 0&2m\le\nu,\\
 2m-\nu&m<\nu<2m,\\
 \nu&m\ge\nu .
 \end{cases}
\]
If one were to saturate before comparing lengths, $l_j$
would instead equal $j$ and the whole index would disappear.

\subsection{Ultralimits of flags and uniform integrability}\label{flagultra}
\sectionopening{Under \eqref{uitail}, Lemma~\ref{flagtailultralimit} reduces the computation of distances, pairings and sums to finite grids.}

\additionalresult
\begin{lemma}\label{flagtailultralimit}
Use total mass one. For a sequence
of flags $X_j$ let $\mu_j$ be its sequence of weight laws.
Write $\mathcal U$ for the ultrafilter and assume
\begin{equation}\label{uitail}
 \lim_{A\to\infty}\lim_{\mathcal U}
          \int_{|w|>A}w^2\,d\mu_j(w)=0 .
\end{equation}
All limits here may be taken on sets in $\mathcal U$.
There is a flag $X$ in the limit rank model whose steps
at continuity levels are the classes of the respective
steps of $X_j$. For two such sequences,
\[
             d(X,Y)=\lim_{\mathcal U}d(X_j,Y_j).
\]
The assertion includes convergence of norms, pairings
and sums, and the sum sequence again satisfies
\eqref{uitail}.

\end{lemma}
\begin{proof}
Clip at $\pm A$ and round down on a finite grid
of mesh $\eta$ including the endpoints. For a grid flag
take the classes of its steps at the grid values. The
two-flag formula for the squared distance uses only the
grid values and ranks of intersections. It passes to
the limit even on two different grids. The distance
to the original flag is bounded by
\[
       \eta+\left(\int_{|w|>A}w^2\,d\mu_j(w)\right)^{1/2}.
\]

Thus the grid flags have a unique limit by
Proposition~\ref{squareflagcompletion},
and the distance identity follows. At a continuity level
$s$, sandwich the step between the rounded steps at
$s-\epsilon,s+\epsilon$ with $A>|s|+1$ and
$\eta<\epsilon$. Taking these two levels to be continuity
levels gives the assertion by the layer distance formula
\eqref{flaglayerdistance} and monotonicity.

More explicitly,
convergence in integrated rank distance implies convergence
at any continuity level by averaging the two inclusion
errors on the adjacent intervals of length $\epsilon$
and then sending $\epsilon$ to zero. At an atom use
the left limit to define the step. The class of the
steps at the atom itself need not give that limit.

Sums on grids use finitely many meets and joins and
therefore commute with the construction. By contraction
the sum sequence can be approximated to arbitrary
accuracy in limiting distance by sequences bounded
in weight. For any such approximation $Z_j$ bounded
by $B$, the pair law gives
\[
       \int_{|w|>2B}w^2\,d\mu_{X_j}(w)
                        \le4d(X_j,Z_j)^2 .
\]
Applying this to the sums gives \eqref{uitail} and
the assertion for arbitrary sums. The same argument
works for any fixed finite iteration of midpoints.

\end{proof}\endgroup

We apply Lemma~\ref{flagtailultralimit} in
Sections~\ref{planelimits} and~\ref{gradelimit}.
For a fixed list of distinct nodes over the common
perfect field of Section~\ref{realinterp}, the interpolation
norm and the evaluated flags at every fixed point also
commute with this construction. In fact use grids of
step $p^{-m}$ and multiply by $p^m$. At these fixed
integer bounds, \eqref{polypres} and the rank increments
determine the complete weight law by finitely many
operations.

Off the nodes take the image of $W_e$.
At a node take the image of the kernel in
Lemma~\ref{nodeformula}, including the factor $h+1$
in the number of copies. These images pass to the
limit by the same finite operations. Use the prescribed
$p^m$-th roots of the points throughout. Divide the
weights by $p^m$.

By Proposition~\ref{intervar} and
\eqref{evalpair} the errors in norm and in evaluated
distance are each at most the sum of the input errors,
uniformly in $j$. The bounded approximation argument
also proves \eqref{uitail} for the evaluated flags.
This proves the limit rule without interchanging the
ultralimit with an unbounded order of jets or with a
supremum over families.

\section{Generic rank and maximal polynomial families}\label{maxfamily}
\sectionopening{There are two issues in using Section~\ref{poly} in continuous
rank. The generic distance can forget a bounded loss in
each coefficient length. The defect records precisely a
limit of such losses. We specify when it is legitimate to
identify families. The proof uses just the rank operations
of Section~\ref{rankgraphs} over the coefficient field.}

\subsection{Maximal interpolating steps and Frobenius pullback}
\sectionopening{We compare generic ranks under saturation. Lemma~\ref{maximalpullback} allows us to take the greatest representative before or after Frobenius pullback.}

Let $M$ be a graded system of coefficient subobjects
stable under multiplication by the two variables. Write
$M_m$ for its part of degree $m-1$. Denote by $M^s_m$
the directed join of $P^{-1}M_{m+\deg P}$ for products
of nonzero linear forms $P$, including $1$. These terms
increase under divisibility. Inverse images, intersections
and images commute with increasing directed joins here,
since in each fixed power one can approximate the join
in rank and all these operations are continuous.

Thus
$M^s$ is saturated in the sense of Lemma~\ref{saturation}.
For example taking the inverse image by $l$ replaces
$P$ by $Pl$ in this formula, a cofinal change.
For every such system
\begin{equation}\label{gradedgrowth}
             \lim_{m\to\infty}r(M_m)/m=\rho(M^s).
\end{equation}
Indeed the upper bound follows by inclusion. For fixed
$P,e$ take $V=P^{-1}M_{e+\deg P}$. The monomial
argument after Lemma~\ref{saturation} gives
\[
  (t+1)r(\operatorname{ev}_x V)
                \le r(M_{e+\deg P+t}).
\]
First take the lower limit in $t$, then the supremum
in $P$ and $e$. This proves \eqref{gradedgrowth}.

Use degreewise intersection for $A\wedge B$ and
$(A+B)^s$ for $A\vee B$. The first is saturated by
the inverse image definition, and the second is the
least saturated upper bound. Taking limits of the
degreewise dimension formula gives
\begin{equation}\label{genmod}
   \rho(A\vee B)+\rho(A\wedge B)=\rho(A)+\rho(B).
\end{equation}
The same calculation before taking the limit, with the
inequality $A_m+B_m\subset(A\vee B)_m$, gives
$D(A\vee B)+D(A\wedge B)\le D(A)+D(B)$ when both
defects on the right are finite. Directed joins of
saturated families are computed degreewise, again by
continuity. Their rank is the supremum of their ranks,
by taking the two suprema in the evaluation formula.

\Needspace{4\baselineskip}\proofstep{Greatest representatives and Frobenius pullback}
Identify families at distance
$\rho(A\vee B)-\rho(A\wedge B)=0$. This is a lattice
congruence by \eqref{genmod} and the argument in
Section~\ref{tagsystems}. Each class has a greatest member
\[
     A^{\rm max}=\bigvee_{C\supset A,\ \rho(C)=\rho(A)} C .
\]
The indexing set is directed by \eqref{genmod}, so its
join retains rank. Every equivalent family lies in this
join by first adjoining $A$. Moreover $A\subset B$
implies $A^{\rm max}\subset B^{\rm max}$ by joining
each candidate to $B$.

Thus the meet of maximal families
is the ordinary meet, and their generic join is the
maximalization of the saturated join. The resulting
rank is faithful and modular. For limits take its
metric completion as in Section~\ref{tagsystems}, then
apply Section~\ref{flagcompletion}. This makes no claim
that every point of the completion has a polynomial
representative. Only finite lattice operations on
polynomial families are used before completion.

At every point $x$ the evaluation and every fixed jet
space are unchanged on passing from $A$ to $A^{\rm max}$,
by inclusion and the ranks $\rho(A),m\rho(A)$ of
Lemma~\ref{saturation}. For the local division used
in the graded evaluation, truncation from length $m$
to $m-1$ is onto by the directed image description.
The kernel of the constant term on the length $m$
image contains the shifted length $m-1$ image by
multiplication by the vanishing form. Their equal
ranks $(m-1)\rho(A)$ give equality. More explicitly, if $\delta$ denotes rank distance,
then for $h\ge1$
\[
 \frac1h\delta(J_x(h;A),J_x(h;B))
 \le \rho(A)+\rho(B)-2\rho(A\wedge B).
\]
Indeed both jet spaces contain $J_x(h;A\wedge B)$.
This proves contraction, including evaluation for $h=1$,
before completing the generic metric. The same inclusion
at two arbitrary thresholds bounds the squared distance
of the jet flags, with ranks divided by $h$, by the
generic squared distance via the intersection formula.
Neither bound requires finite defect.

In general the defect can only decrease on passing
to the maximal representative. For finite defect,
\begin{equation}\label{defequal}
 A\subset C,\quad \rho(A)=\rho(C),\quad D(A)=D(C)
                \quad\Longrightarrow\quad A=C .
\end{equation}
Indeed the differences $r(C_m)-r(A_m)$ are nonnegative
and nondecreasing, by the injection on quotients under
multiplication by a linear form. Their limit is zero.
Thus in Lemma~\ref{familyadd} we use maximal representatives
throughout. Replacing the join by the maximal join preserves
the inclusion used in the proof, all jet terms are unchanged
and the negative defect can only increase.

In particular
for the two inputs of Lemma~\ref{swlower} we may first
pass to maximal representatives. All jet lower bounds
are retained, the two lower bounds involving negative
defects improve weakly, and generic pairings are unchanged.

\additionalresult
\begin{lemma}\label{maximalpullback}
For any saturated family $A$ in characteristic $p$
and any $q=p^j$ the pullback of \eqref{pull} satisfies
\begin{equation}\label{pullmax}
                   (P_q A)^{\rm max}=P_q(A^{\rm max}).
\end{equation}
\end{lemma}
\begin{proof}
Since $P_q$ preserves inclusions and generic ranks,
it suffices to prove maximality when $A=A^{\rm max}$.
Suppose $C$ is saturated, contains $P_q A$, and has
the same generic rank. At length $qm$ let $D_{i,m}$
be the projection of $C_{qm}$ on the coefficients
in positions $i+qk$, $0\le k<m$, for $0\le i<q$.

For fixed $i$ these images form a graded system
$D_i$. Indeed multiplication by the $q$th powers
of the two homogeneous variables induces the two
ordinary degree increases on this string. We have
\[
 A_m\subseteq D_{i,m},\qquad
 0\le r(D_{i,m})-r(A_m)
             \le r(C_{qm})-q r(A_m)=o(m).
\]
The inequality follows by projecting the nested pair
$(P_q A)_{qm}\subseteq C_{qm}$. The last estimate uses
equality of generic ranks with $q$ fixed.

By \eqref{gradedgrowth}, $D_i^s$ contains $A$ and
has rank $\rho(A)$. Maximality gives $D_i^s=A$ and
therefore $D_{i,m}=A_m$ at every length. Hence
$C_{qm}\subseteq A_m^q=(P_q A)_{qm}$ in the string
coordinates. For any intervening length multiply by
a power of one homogeneous variable to reach a multiple
of $q$, then divide in the saturated family $P_q A$.
This gives $C=P_q A$ and proves \eqref{pullmax}.

\end{proof}\endgroup

By Lemma~\ref{maximalpullback}, finite flags of maximal
families can be pulled to
common levels in Section~\ref{realinterp} without changing the
normalized defect. The greatest representative is taken
before comparing defects on different levels. No continuity
of the defect in the generic metric is used.

\Needspace{4\baselineskip}\proofstep{Maximality of the interpolating steps}
Let $M$ be generated by $W_e$ of \eqref{polypres},
$e\ge1$. For $m\ge e$ the division at a point off
the nodes in Section~\ref{poly} gives
\[
            r(M_m)=r(W_e)+(m-e)r_e.
\]
This computation is valid for the formal equations:
write the polynomial as a sum of monomial multiples
with independent input variables in $W_e$, impose
vanishing of its value, and perform the scalar divisions
on these variables. This gives a solution proving membership
of the quotient in $M_{m-1}$ for $m>e$. Multiplication
in the opposite direction supplies the reverse inclusion.
It follows from \eqref{gradedgrowth} that $A=M^s$
has rank $r_e$ and finite defect.

Take $C=A^{\rm max}$. For $B=A,C$ and $m\ge e$ we have
\[
 M_m\subset B_m\cap W_m,\qquad
 r(B_m\cap W_m)\le r(W_e)+(m-e)r_e .
\]
For the second inequality divide the kernel of evaluation
at a spare point into $B_{m-1}\cap W_{m-1}$ and use
$r(\operatorname{ev}_x B_m)\le r_e$, stopping at $e$.
Thus $B_m\cap W_m=M_m$ for both choices of $B$.
In homogeneous coordinates put
\[
 H(X,Z)=\prod_i(X-a_i Z)^{2R_i},\qquad
 H_n=Z^{\max(0,e-n-2R)}H,\qquad d_n=\deg H_n .
\]
Multiplication by $H_n$ imposes all the jet conditions
and raises the length to at least $e$.

Thus for $n\ge1$
\begin{equation}\label{finitepreimage}
 C_n\subseteq H_n^{-1}(C_{n+d_n}\cap W_{n+d_n})
       =H_n^{-1}M_{n+d_n}\subseteq A_n\subseteq C_n .
\end{equation}
The penultimate inclusion is saturation by a product
of linear forms. This proves $A=C$ and computes each
coefficient space by a single inverse image. The zero step
is maximal since $r(B_m)\le m\rho(B)$. This proves
maximality of every interpolating step, including the
steps for lists pulled back by Frobenius. In particular it avoids any
general inference from equality of generic ranks
to equality of all finite coefficient spaces.

\subsection{Simultaneous jets and recovery of coefficients}
\sectionopening{Lemma~\ref{jetthreshold} determines when the jet image is the full product. Proposition~\ref{recovercoeff} recovers the maximal coefficient space from jets at one point.}

For a saturated family $A$ of positive generic rank $\rho$ write
\[
 b_j=r(A_j),\qquad
 \lambda(A)=\inf\{j\ge1:b_j-b_{j-1}=\rho\},
 \qquad \inf\varnothing=+\infty .
\]
Extend $b_j$ by zero for $j\le0$. Write $J_{x,h}(A_m)$
for the image in jets of length $h$ at $x$, in a chart
trivialized by a linear form nonzero there. We use
the coefficient of the local parameter to the given
power, also in positive characteristic.

\begin{lemma}\label{jetthreshold}
For distinct points $x$ prescribe lengths $h_x\ge1$
with sum $H>0$. Let $J$ be the simultaneous jet map
on $A_m$. Then $r(JA_m)=b_m-b_{m-H}$ and
\begin{equation}\label{jetfinalrank}
 r(JA_m)=H\rho\quad\Longleftrightarrow\quad
                         m\ge\lambda(A)+H-1 .
\end{equation}
When equality holds the image is the product of the
full jet spaces of $A$ at those points.
\end{lemma}
\begin{proof}
The kernel consists of multiples of the product of
the vanishing forms with multiplicities $h_x$.

For $m>H$ divide in the saturated family to obtain
$A_{m-H}$. For $m\le H$ the kernel is zero. This
uses ordinary scalar division on the finite coefficient
lists of Proposition~\ref{exactvectors}. The divisibility
test and multiplication by the product are allowed maps,
so the identity also holds before representation.
By Lemma~\ref{saturation} the successive increments
of $b_j$ increase to $\rho$, each being the rank of
evaluation at \emph{any} one point.

Consequently
\[
 H\rho-r(JA_m)
   =\sum_{j=m-H+1}^m\big(\rho-(b_j-b_{j-1})\big)
\]
vanishes precisely when $b_{m-H+1}-b_{m-H}=\rho$. At equality use inclusion in the
product and faithfulness of rank. This also gives the
claim when the threshold is infinite, since then no
finite length attains the limiting rank.
\end{proof}

For interpolating steps there is also a uniform
length at which the jet image is final. In fact if
$A$ is the saturation generated by $W_e$, $e\ge1$,
then for $h\ge1$
\begin{equation}\label{finitejetlength}
 J_{x,h}(A_m)=J_x(h)\qquad (m\ge e+h-1),\qquad
 D(A)=(e-1)r_e-r(A_{e-1}),
\end{equation}
where $A_0=0$ and $J_x(h)$ is the full jet space of $A$.
If $\rho=0$ this is immediate. Otherwise, more generally,
suppose a product $G$ of $d$ linear forms divides
every member of $W_e$ (allow $G=1$).

Then
\begin{equation}\label{stripjet}
 \lambda(A)\le e-d,\qquad
 D(A)=(e-d-1)r_e-r(A_{e-d-1}) .
\end{equation}
Indeed $G^{-1}W_e$ is an allowed subobject of
$A_{e-d}$ by saturation. At one spare point $x$
off the nodes and the zeros of $G$, for instance
over the infinite fields used here,
\[
 r(\operatorname{ev}_x A_{e-d})
 \ge r(\operatorname{ev}_x G^{-1}W_e)
 =r(\operatorname{ev}_x W_e)=r_e=\rho .
\]
Thus the increments already equal $\rho$ from
$e-d$ onwards.

This proves \eqref{stripjet}. A
possible $G$ is $\prod_i(X-a_iZ)^{d_i}$, with
$d_i$ the number of initial zero steps among the
successive Taylor constraints at $a_i$. Taking $G=1$
gives
\[
 r(A_m)-r(A_{m-1})=r_e\quad(m\ge e),\qquad
 r(J_{x,h}(A_m))=r(A_m)-r(A_{m-h})=h r_e
                          \quad(m\ge e+h-1).
\]
This proves both assertions by the jet rank formula
and the definition of the defect. For a list of points
the same bound holds with $h$ the sum of their jet
lengths, by division by the product of the vanishing
forms.

In particular the limit in \eqref{rr} for this
step is already attained for $m\ge e+2R$.
Equations \eqref{finitepreimage} and \eqref{finitejetlength}
use only finite systems at fixed $e,h,R$. They therefore
pass through the embeddings and rank limits of
Section~\ref{rankgraphs} even in the presence of atoms at
the integral weights, provided the input steps themselves
are transported. No convergence of defects of arbitrary
families is required.

For clarity, fix a step generated by $W_e$, with $e\ge1$,
and jets of lengths $h_x\ge1$ at distinct points, with $h=\sum_x h_x\ge1$. Put
$n=e+h-1$ and $H=\prod_i(X-a_iZ)^{2R_i}$ in a chart
containing the nodes.  In length $n+2R$ impose the single
coefficient identity
\[
 Hf=\sum_{j=0}^{h-1+2R}
       X^jZ^{h-1+2R-j}w_j,\qquad
       f\text{ of length }n,\quad w_j\in W_e .
\]
By \eqref{finitepreimage} the projection on $f$ is exactly
$A_n$. The prescribed Taylor map gives
\[
 A_n\longrightarrow\prod_x J_x(h_x;A).
\]
Its image has rank $h\rho(A)$ by Lemma~\ref{jetthreshold}
and \eqref{finitejetlength}, hence equals this product.
For $\rho(A)=0$ both sides are zero. The factors are the
jet spaces of $A$ inside the ambient coefficient spaces.
This includes evaluation at a node even when $W_e$ vanishes there.
For each $w_j$ introduce the permitted Taylor coefficients
as separate variables in the prescribed steps and equate
them to the scalar Taylor expressions.  If $U$ is the product
of all these steps and free coordinates, $C$ the matrix of
the equations and $T$ the output matrix, the rank is
\[
 r\big(T(U\cap\ker C)\big)
       =r\left(\begin{pmatrix} C\\ T\end{pmatrix}U\right)-r(CU).
\]
The two matrices use the same variables, including all
repetitions.  This calculation is made separately over each
field.  For an integral system, reducing its solution space
gives only an inclusion in the solution space of the reduced
equations.

\proofstep{Sharpness with two coefficient coordinates}
Let $s=e-d\ge1$, and take ordinary pairs of polynomials
with rank half the usual dimension. At one node $a_0$
require divisibility by $G=(X-a_0Z)^d$, omitting the
node if $d=0$. Use range $d$ there with zero steps
at positive weights and full steps at nonpositive
weights. At $2s-1$ other distinct finite points $a_i$
use range one and the sole restriction
\[
      f(a_i,1)\in\operatorname{span}\{(a_i^{s-1},1)\}.
\]
Writing $f=G(P,Q)$ in length $e$, we get
$P(X,1)-X^{s-1}Q(X,1)=0$ at these points.

The degree
is at most $2s-2$, so $Q(X,1)$ is constant and
\[
 W_e=\operatorname{span}\{G\cdot(X^{s-1},Z^{s-1})\},\qquad
 A_m=(X^{s-1},Z^{s-1})\,K[X,Z]_{m-s}.
\]
Here $K$ is the field and the subscript denotes
homogeneous degree, with negative degrees zero. For
the second identity first divide out $G$ by saturation.
The displayed family of multiples is saturated since
the two entries have no common nonconstant factor.

It follows that
\[
 b_m=\tfrac12(m-s+1)_+,\qquad
 \lambda(A)=s,\qquad D(A)=(s-1)/2.
\]
At $m=s+H-2$ the simultaneous image therefore has
rank $(H-1)/2$, short by $1/2$ for every choice of
distinct points and lengths. At the next length it
has rank $H/2$.

\Needspace{4\baselineskip}\proofstep{Recovering the coefficients from jets}
Lemma~\ref{jetthreshold} concerns the length of a source
producing prescribed jets. We now fix a candidate polynomial
and ask how many Taylor coefficients test its membership.
For a point $x$ and $m,h\ge1$ put
\[
 C_m(x,h;A)=\{f\text{ of length }m:
                 J_{x,h}f\in J_x(h;A)\}.
\]
The notation denotes an inverse image in the rank model.
Allow $h=0$ for the whole coefficient space. Changing the
trivialization at $x$ multiplies jets by a unit. This
preserves the full jet space of $A$, since it is stable
under multiplication by the local parameter and hence
by every truncated series.

Here the local parameter is fixed. A change of parameter
transports both the tested jet and the full jet space by the
same invertible substitution on the truncated series ring.
In particular their incidence is independent of these choices.

\begin{proposition}\label{recovercoeff}
For any saturated family and any one point $x$,
\begin{equation}\label{alljetmax}
          A_m^{\rm max}=\bigcap_{h\ge1} C_m(x,h;A).
\end{equation}
Suppose $A$ is the step generated by $W_e$, $e\ge1$,
and let $M$ be the sum of the numbers of Taylor functionals
at the nodes, omitting unrestricted terminal functionals.
Choose distinct points $x_j$ and orders $h_j$ of sum $h$.
The points may include any of the interpolation nodes.

Then
\begin{equation}\label{jetcoefficientbound}
 h\ge(m+M-e)_+ \quad\Longrightarrow\quad
 A_m=\bigcap_j C_m(x_j,h_j;A).
\end{equation}
In particular $M\le 2R$ suffices in the sense that one
may always take $h=(m+2R-e)_+$.
\end{proposition}
\begin{proof}
For \eqref{alljetmax} the right sides form a graded
system stable under scalar multiplication. Division by
a linear form nonzero at $x$ uses its inverse on jets.
For the vanishing form use the condition at $h+1$ and
divide by the local parameter, by the jet kernel
calculation after \eqref{genmod}. Thus the system is
saturated. It contains $A$ and has rank at most $\rho(A)$
by evaluation at $x$. Conversely the full jets of
$A^{\rm max}$ equal those of $A$ at every order.

For \eqref{jetcoefficientbound} choose a chart containing
all the indicated points. Write $H$ for the product of
the vanishing factors imposing the $M$ functionals and
$P=\prod_j(X-x_j)^{h_j}$. A candidate $f$ on the right
gives
\[
        Hf\in W_{e+h},\qquad \deg Hf\le e+h-1 .
\]
For $h>0$, Lemma~\ref{jetthreshold} and
\eqref{stripjet} with $G=1$ give the full product of
the prescribed jet spaces at length $e+h-1$ when
$\rho(A)>0$. Thus choose $g\in A_{e+h-1}$ with the
same simultaneous jets as $f$. For $\rho(A)=0$ the
full jets vanish and we take $g=0$.
Write $f=g+Pk$. Since $Hg\in A_{e+h-1+M}\cap W_{e+h-1+M}$,
the calculation preceding \eqref{finitepreimage} gives
\[
 Hg=\sum_\nu a_\nu w_\nu,\qquad w_\nu\in W_e,\qquad
 a_\nu=P b_\nu+c_\nu,\quad \deg c_\nu<h .
\]
Consequently
\begin{equation}\label{recoverydivision}
 Hf=\sum_\nu c_\nu w_\nu+P u,\qquad
                u=Hk+\sum_\nu b_\nu w_\nu .
\end{equation}
Every term defining $u$ satisfies the original conditions,
and the left side and first sum have degree $<e+h$.

Thus $\deg u<e$ and $u\in W_e$. This division of the
multipliers works even when $P$ and $H$ have common
factors. Dividing an arbitrary element of $W_{e+h}$ by
$P$ at such a point could lose a constraint.
It follows that $Hf$ is a sum of multiples of $W_e$,
hence $f\in A_m$ by saturation.

More explicitly, for $h>0$ use a single affine chart and
compare $f,g$ after padding to length $\max(m,e+h-1)$.
Adjoin $g$ subject to the jet equalities and the variables
$w_\nu$ in the displayed expression for $Hg$. Their joint
solution space projects onto the whole inverse image,
first by simultaneous interpolation and then by generation
of $A_{e+h-1+M}\cap W_{e+h-1+M}$. No linear choice of
solutions is needed. Writing $c_\nu^*$ for homogenization
to degree $h-1$ and $u^*$ for homogenization to degree
$e-1$, we obtain, with $H,P,f,w_\nu$ in homogeneous form,
\[
 Z^{e+h-m-M}Hf=\sum_\nu Zc_\nu^*w_\nu+P u^*.
\]
All multipliers on the right have degree $h$.
For $h>0$ choose the $a_\nu$ in advance as all monomials
of homogeneous degree $h-1+M$, absorbing the scalar
coefficients in the variables $w_\nu\in W_e$.
Division by $P$ then fixes $b_\nu,c_\nu$, so all the
equations on the coefficient variables are linear.
For $h=0$ the inequality $m+M\le e$ puts $Hf$ in $W_e$
after padding, without any auxiliary multipliers.
In either case divide first by the padding factors and
then by the linear factors of $H$ in the saturated family $A$.
The reverse containment is automatic.
\end{proof}

\proofstep{Sharpness and limits}
Take $n+1$ coefficient coordinates with rank divided by
$n+1$ and let $A$ be the kernel of the polynomial linear form
\[
             L=(1,X,\ldots,X^n),\qquad n\ge1 .
\]
Homogenize to degree $n$. At each of $n+2$ distinct
finite nodes $a$ impose only $L(a)f(a)=0$, using
weights one on the kernel and zero on the quotient.
Thus $M=n+2$. At length $e=2$ the scalar polynomial $Lf$
has degree at most $n+1$, so $W_2=A_2$. With $v_i$ the
coordinate vectors, $A$ is generated by
$Xv_{i-1}-Zv_i$ for $1\le i\le n$. Indeed their multiples
in length $m$ have ordinary dimension $n(m-1)$ by independence
over the rational function field.

The linear form maps onto all
scalar polynomials of length $n+m$, by the monomial basis,
leaving exactly that kernel dimension. The kernel is saturated.
Consequently
\[
 r(A_m)=\frac{n(m-1)}{n+1},\qquad
 \rho(A)=D(A)=\frac n{n+1},\qquad \lambda(A)=2 .
\]
At a finite point the indicated generators span the kernel
of the linear form on truncated series by the triangular unit minor.
The simultaneous test on $f$ is precisely $P\mid Lf$, of
ordinary codimension $\min(h,n+m)$. Thus
\[
 r\left(\bigcap_j C_m(x_j,h_j;A)\right)
       =m-\frac{\min(h,n+m)}{n+1}.
\]
The first sufficient order is $n+m=m+M-e$.

This example also distinguishes two limit operations.
As $n\to\infty$ over a fixed infinite field, the
coefficientwise ultraproduct of these maximal families
has ranks $m-1$ at length $m$. Its generic rank is one,
so its greatest representative is full at every length.
In particular bounded defect and even a fixed $\lambda$
do not suffice to commute maximalization with the limit.
Formula~\eqref{jetcoefficientbound} uses the bound for
the original Taylor constraints.

\subsection{The defect and jet losses in the completion}
\sectionopening{In this subsection, we identify the relaxed defect of Section~\ref{realinterp}
by tests at one point. In particular passage to that
completion does not decrease the defect of a finite
flag of maximal families.}

Work in a chart with the test point at zero, and
write $J_H(A)$ for the full jets there. In these
coordinates put $U_i=$ the first $i$ coefficient
copies in length $H$, with all later entries zero.
For $i,n\ge1$ and $H=i+n$ put
\[
 e_{i,n}(A)=i\rho(A)-r(J_H(A)\cap U_i).
\]
This is nonnegative by projection to the first $i$
coefficients and increases weakly in $n$ by truncation.
It also increases weakly in $i$ at fixed $n$. Indeed
on $J_{H+1}(A)\cap U_{i+1}$ the first coefficient
has rank at most $\rho(A)$ and its kernel, after
division by $X$, is $J_H(A)\cap U_i$. Consequently
for a maximal family Proposition~\ref{recovercoeff}
gives
\begin{equation}\label{doublejetdefect}
 \lim_{m\to\infty}e_{m,m}(A)
 =\sup_i\lim_{n\to\infty}e_{i,n}(A)
 =\sup_i(i\rho(A)-r(A_i))=D(A).
\end{equation}
For a step generated by $W_e$ the test at any point
equals $D(A)$ as soon as
$m\ge\max(e-1,M-e,1)$ by \eqref{jetcoefficientbound}
and \eqref{finitejetlength}.

At level $q=p^j$ take $a=qm$ and, for a finite flag
$\xi$, define
\begin{equation}\label{jetenergy}
 E_m(\xi)=q^{-1}\int_{\R}e_{a,a}(\xi(t))\,dt
        =-q^{-1}(J_{2a}\xi,1_{U_a}-\tfrac12)_0 .
\end{equation}
Here $1_{U_a}$ has weight one on $U_a$ and zero on
the quotient, and subtraction translates the weights.
The second equality follows by integrating the rank
of the intersection, since the total weight of the
jet flag is $2a$ times the original mean.

Fix $x$ and at level $q=p^j$ take $x^{1/q}$ in a
compatible affine coordinate, using the reciprocal chart at
infinity. Keep the original ranks on the coefficient powers.
At the next level group the $2pa$ coefficients by exponent
modulo $p$. By \eqref{pull} and \eqref{powerjet} the jet
space and initial subspace are respectively
$J_{2a}(A)^{\oplus p}$ and $U_a^{\oplus p}$ in these coordinates.
Thus
\[
 (pq)^{-1} e_{pa,pa}(P_pA)=q^{-1}e_{a,a}(A).
\]
Thus $E_m$ is independent of the level. To check continuity,
take two finite flags $\xi,\eta$ at a common level.
The image of a meet is contained in the meet of
the jet images. After translating both finite flags to
nonnegative weights, integration over their thresholds gives
\[
 (J_{2a}\xi,J_{2a}\eta)_0\ge 2a[\xi,\eta],
 \qquad \|J_{2a}\xi\|^2=2a\|\xi\|^2 .
\]
The means scale by $2a$, so removing the translations
preserves the inequality. Thus the jet distance is at most
$\sqrt{2a}\,d_*(\xi,\eta)$. On the $2a$ copies the test
$1_{U_a}-\tfrac12$ has norm $\sqrt{a/2}$, giving
$q^{-1}\sqrt{2a}\sqrt{a/2}=m$.
Hence on the metric completion
\begin{equation}\label{jetenergycontinuous}
       |E_m(\xi)-E_m(\eta)|\le m\,d_*(\xi,\eta).
\end{equation}

\begin{theorem}\label{intrinsicdefect}
For every family flag in the completion of
Section~\ref{realinterp}, including flags of infinite defect,
\[
                  D_\xi=\lim_{m\to\infty} E_m(\xi).
\]
The limit is increasing. The constant $m$ in
\eqref{jetenergycontinuous} is optimal.
\end{theorem}
\begin{proof}
Put $E=\sup_m E_m$. On finite flags of maximal families
at any level it is the normalized defect by
\eqref{doublejetdefect}. Continuity of the individual
tests gives $E(\xi)\le D_\xi$ by the definition of
relaxation. For the reverse inequality we construct
approximants whose defects are controlled by two tests.

Fix a finite flag $\alpha$ at level $q$ and an
integer $m\ge1$. For a step $A$ write $a=qm$,
$H=4a$ and
\[
 C_i=J_H(A)\cap U_i,\qquad c_i=r(C_i),\qquad
             0\le i\le H .
\]
Regard $C_i$ as polynomials of length $i$. Let $G$
be the maximal saturated family generated by $C_{2a}$
and put $\gamma=\rho(G)$. Then
\begin{equation}\label{jetenergyslope}
        \gamma=c_{2a}-c_{2a-1},\qquad
                   D(G)\le 2a\gamma-c_{2a}.
\end{equation}
Indeed $c_i-c_{i-1}$ is the rank of the leading
coefficient. These ranks increase because multiplication
by $X$ takes $C_i$ into $C_{i+1}$ for $i<H$.

For $i=2a$ write $M_s=\sum_{k=0}^s X^k C_i$ in
length $i+s$. For $s>0$ the kernel of the leading
coefficient on $M_s$ is $M_{s-1}$. Indeed if the last
summand has leading coefficient zero it belongs to
$X^s C_{i-1}\subseteq X^{s-1}C_i$. Therefore
$r(M_s)=c_i+s(c_i-c_{i-1})$. Apply
\eqref{gradedgrowth}. For all larger lengths these
multiples give the defect bound in
\eqref{jetenergyslope}.

For $a\le i\le3a$ monotonicity gives
\[
 e_{a,a}(A)\le i\rho(A)-c_i\le e_{3a,3a}(A).
\]
Bound the middle increment $\gamma$ below and above
by the average increments on $[a,2a]$ and $[2a,3a]$,
respectively. With $b(A)=e_{3a,3a}(A)-e_{a,a}(A)$,
\[
    a|\gamma-\rho(A)|\le b(A),\qquad
    D(G)\le e_{3a,3a}(A)+2b(A).
\]
The construction is monotone in $A$ and preserves
the two extreme steps. It defines a finite flag
$G_m\alpha$ of maximal families of finite defect.
Its defect at that level satisfies
\begin{equation}\label{jetrebuild}
 D^{(j)}_{G_m\alpha}\le 3 E_{3m}(\alpha)-2 E_m(\alpha).
\end{equation}

To check convergence compare to any fixed finite
flag $\beta$ of finite defect pulled to the same level.
Let $B$ be its step at the same threshold as $A$.
Embed $B_{2a}$ in $U_{2a}$ by appending $2a$ zeros.
Its image lies in $J_{4a}(B)$, so the rank lost on
intersection with $C_{2a}$ satisfies
\[
 \begin{aligned}
 r(B_{2a})-r(B_{2a}\cap C_{2a})
 &\le r(J_{4a}(B))-r(J_{4a}(B)\cap J_{4a}(A))\\
 &\le 4a\big(\rho(B)-\rho(A\cap B)\big).
 \end{aligned}
\]
The first inequality uses modularity and the second uses
$J_{4a}(A\cap B)\le J_{4a}(A)\cap J_{4a}(B)$.
Since $B_{2a}\cap C_{2a}\le (G\cap B)_{2a}$ and
$r(B_{2a})\ge 2a\rho(B)-D(B)$, we obtain
\[
 \rho(G\cap B)\ge \rho(B)-D(B)/(2a)
                      -2(\rho(B)-\rho(A\cap B)).
\]
Writing $\partial$ for generic rank distance gives
\[
 \partial(G,B)\le 3\partial(A,B)+(D(B)+b(A))/a .
\]

Indeed set $s=\rho(A)-\rho(A\cap B)$ and
$t=\rho(B)-\rho(A\cap B)$. Then
\[
 \partial(G,B)
 =\gamma-\rho(B)+2(\rho(B)-\rho(G\cap B))
 \le s+3t+\frac{D(B)+b(A)}a ,
\]
and $s+t=\partial(A,B)$.

For flags of range at most $R$ the integral of
the step distances is the mean absolute difference
of the joint weights. It lies between $d_*^2/(2R)$
and $d_*$. Integrating yields
\begin{equation}\label{jetrebuilddistance}
 \frac{d_*(G_m\alpha,\beta)^2}{2R}
 \le 3d_*(\alpha,\beta)+
  \frac{D^{(j)}_\beta+E_{3m}(\alpha)-E_m(\alpha)}{m}.
\end{equation}

Now suppose $E(\xi)<\infty$ and first take $\xi$
of bounded range. Take $R>0$ and suppose the weights of $\xi$ are in $[-R,R]$.
Choose $\alpha_m$ with $d_*(\alpha_m,\xi)\le m^{-2}$ whose
steps are actual maximal families on one level tending to infinity with $m$.  To do this,
first approximate within $1/(2m^2)$ by a clipped finite flag
at one level, then approximate its chain by the successive
joins described below, within $1/(2m^2)$ in the flag metric.
Thus every $C_i$ used to define $G_m\alpha_m$ is a subobject
of a finite coefficient power.
In \eqref{jetrebuilddistance} fix $\beta$ before
letting $m$ increase. Its normalized defect stays
fixed, while the two tests of $\alpha_m$ both tend
to $E(\xi)$ by \eqref{jetenergycontinuous}.

Finite flags
of finite defect are dense even if the initial levels
include all saturated families.
To see this, first approximate a finite chain
$B^1\le\cdots\le B^\ell$ in the completed generic lattice
by maximal families $A^i$ with
$\partial(A^i,B^i)<\varepsilon/\ell$.
Taking the greatest representatives of
$C^i=\bigvee_{k\le i}A^k$ restores the order and gives
\[
 \partial(C^i,B^i)
 \le\sum_{k\le i}\partial(A^k,B^k)<\varepsilon
\]
by \eqref{genmod} and contraction of joins in each argument.
Retain the extreme steps and the old weights. The integrated
distance estimate preceding \eqref{jetrebuilddistance}
then gives convergence in $d_*$. It remains to approximate
finite chains of actual maximal families by ones of finite defect.
Indeed replace each
step $B$ by the maximal family generated by $B_n$.
These replacements preserve order, have generic ranks
between $r(B_n)/n$ and $\rho(B)$ and have finite defect
by the monomial estimate in Section~\ref{maxfamily} applied
to finitely many coefficient images as follows.

For the
graded span $V$ of $B_n$, division at a point after
subtracting the values of the scalar multipliers gives
\[
 r(V_{n+k})=r(B_n)+k r(\operatorname{ev}_x B_n).
\]
Here a vanishing member of $B_n$ divides into $B_{n-1}$
by saturation. Use \eqref{gradedgrowth} and let $n$
increase for the finitely many steps.

After pullback we may take strictly increasing levels $j_m$
for $\alpha_m$. For $k=1,3$ we have
\[
 |E_{km}(\alpha_m)-E_{km}(\xi)|\le k/m .
\]
Thus for each fixed finite $\beta$ of finite defect in the
same range, \eqref{jetrebuilddistance} gives
\[
 \limsup_m d_*(G_m\alpha_m,\xi)
 \le \sqrt{6R\,d_*(\xi,\beta)}+d_*(\xi,\beta).
\]
Let $\beta$ tend to $\xi$. By \eqref{jetrebuild},
$\limsup_m D^{(j_m)}_{G_m\alpha_m}\le E(\xi)$.
On intervening levels $j_m\le j<j_{m+1}$ use
$P_{p^{j-j_m}}(G_m\alpha_m)$, preserving the normalized
defect and the distance to $\xi$ in the completion.
This proves the reverse inequality for bounded flags.
Clipping to $[-R,R]$ decreases each test weakly by
\eqref{jetenergy} and continuity. For positive integers
$R\to\infty$ choose approximants to these clippings on
strictly increasing levels, within $R^{-1}$ in distance and
with normalized defect at most $E(\xi)+R^{-1}$. Filling
the intervening levels as above proves the assertion since
the clippings converge to $\xi$ in $d_*$.

For sharpness take the line generated by $(1,X^m)$
with ranks divided by two. Give it weight $1/2$ and
the quotient weight $-1/2$. Its generic norm is $1/2$.
In length $2m$ any jet supported in the first half
has vanishing first component in the last $m$ places
and vanishing second component there as well. The
latter forces the first $m$ entries of the first
component to vanish. Thus $E_m=m/2$, attaining
\eqref{jetenergycontinuous} against the zero flag.
\end{proof}

Two consequences concern changes of model. An
isometric embedding of family spaces preserving the
jet flags and their intersections with the initial
coefficient copies preserves the full defect, also
after completion. Under a rank-preserving transport
of the jets for which these intersections can only
increase, the defect can only decrease. For a continuous
transport on the completion first pass to the limit in
\eqref{jetenergy} at fixed $m$, then take the supremum.
These assertions require transport
of the indicated jets. Equality of the original
interpolation norms alone does not supply it.

\begin{corollary}\label{windowinterpolant}
Write $B(z)$ for the real interpolant at fixed nodes and
$L(z)=\sum_i\|z_i\|$. For integral data let $w$ be the sum
of the widths of the weight intervals of the inputs.
Then $D_{B(z)}=E_m(B(z))$ at every point for
$m\ge\max(1,w-1)$. For bounded real inputs the same
holds for every positive integer $m\ge w$.

For arbitrary square integrable inputs set
$\delta=\sum_i\operatorname{dist}(z_i,z'_i)$. Then
\begin{align}
 |D_{B(z)}-D_{B(z')}|&\le
          2(L(z)+L(z'))\delta,\label{costcontinuous}\\
 0\le D_{B(z)}-E_m(B(z))&\le
          (4L(z)+m)\delta \label{costtails}
\end{align}
where in the second line $z'_i$ are the clippings to
$[-m/(2K),m/(2K)]$ for a list of length $K\ge1$.
\end{corollary}
\begin{proof}
At node $i$ with integral upper weight $u_i$ remove
the initial $R_i-u_i$ zero requirements in
\eqref{polypres} by dividing out the corresponding
power of the vanishing form.

The factors at other
nodes are units there and preserve the remaining
nested conditions. The new length is
$e'=e-\sum_i(R_i-u_i)$. This leaves the saturated
step unchanged by multiplication and division.
If $l_i$ is the lower weight, take $w_i=u_i-l_i$
and translate the weights of $z_i$ by $-l_i$ to get
$\widetilde z_i$. The remaining constraints are again
of the form \eqref{polypres}, since
\[
 \widetilde z_i(w_i-j)=z_i(u_i-j),\qquad
 \widetilde z_i(w_i-j)=\top\quad(j\ge w_i).
\]
Thus one can use the range $w_i$ and at most
$w=\sum_i w_i$ nontrivial functionals in all. The step is zero for
$e'\le0$ and full for $e'>w$, by taking the product
of the remaining vanishing factors. Otherwise
\[
                 \max(e'-1,w-e')\le w-1 .
\]
Apply \eqref{doublejetdefect} and the finite bounds
following it.

For real data approximate the intervals
from within on grids of denominator $q=p^j$, taking a
single nearest grid weight for a degenerate interval.
The integral widths then sum to at most $qw$ for all
sufficiently large $q$. Use the test of length $2qm$.

To justify passage to the limit use
$D_{B(z)}=\sum_i I_{v_i}(B(z);z_i)-\|B(z)\|^2$ from
Section~\ref{realinterp}. By \eqref{fourjet} and
Proposition~\ref{intervar} the difference of the sums
in absolute value is at most
\[
       d_*(B(z),B(z'))L(z)+\|B(z')\|\delta
               \le (L(z)+L(z'))\delta .
\]
The squared norms satisfy the same bound. This proves
\eqref{costcontinuous}, hence the real identity by
\eqref{jetenergycontinuous}. Apply it to the clipped list
and use both continuity bounds to get \eqref{costtails}.
For instance for fixed $K$ and uniformly integrable fourth
powers the latter error tends uniformly to zero since
$m\delta=o(1)$.
\end{proof}

\begin{lemma}\label{ultrafamily}
Take saturated families $A_i,B_i$ over a common field
in the rank models of Section~\ref{flagultra}, with
$D(A_i)+D(B_i)\le C$. Write $A,B$ for the coefficientwise
ultraproducts. Then
\[
 \rho(A\cap B)=\lim_{\mathcal U}\rho(A_i\cap B_i),\qquad
 J_x(h;A)=[J_x(h;A_i)]_{\mathcal U}\qquad(h\text{ fixed}).
\]
The generic distance between the two families is the limit
of the distances. For interpolating steps with fixed integral bounds,
nodes and length $e$, take the classes of the input
steps at every prescribed integer level. The coefficientwise
limit is already maximal and the defect passes to the limit.
\end{lemma}
\begin{proof}
The inverse image condition for each linear form passes
at fixed lengths.

By \eqref{genmod} and the defect inequality,
for $V_i=A_i,B_i,A_i\cap B_i$ we have
\[
  0\le \rho(V_i)-m^{-1}r((V_i)_m)\le C/m.
\]
Take the ultralimit before letting $m$ increase. This
gives the three generic ranks and the distance. The jet
space on the left is contained in the one on the right
by testing each coefficient length. Both ranks equal
$h\rho(A)$. For interpolants the step of the limit inputs
has just these same jets by \eqref{finitepreimage} and
\eqref{finitejetlength}. Alternatively compute its coefficients
directly by \eqref{jetcoefficientbound} with any one fixed
point. Both calculations use a uniform finite length at
each $m$. Its defect is given by \eqref{finitejetlength}.
\end{proof}

For example the generic distance between two real
interpolants on fixed lists of nodes passes to the
ultralimit under \eqref{uitail} on their inputs. At a
common grid level the steps have uniformly bounded
defects by \eqref{finitejetlength}. Apply the lemma to
each pair of steps and compute the distance by
\eqref{gridflag}.

To choose these grids for real inputs, first clip and
take a finite partition with cuts at continuity levels
of the limiting laws, then round its finitely many
weights on a common grid of denominator $q=p^j$.

Thus those integer steps after rescaling are the
classes used in the lemma, even if the rounded laws
have atoms. Use the nodes $v^{1/q}$ throughout this
calculation. Divide the interpolated weights by $q$
and the resulting integrated defect by a further $q$.
In the notation of Section~\ref{realinterp}, for integral
data $u$ on this grid the normalization reads
\[
 D^{(j)}_{q^{-1}\mathcal B(u)}=q^{-2}D_{\mathcal B(u)} .
\]
The two factors come respectively from the weight
integration and the level. Finally use the sum of
the input errors for each interpolant. The same
argument with \eqref{costcontinuous} proves convergence of
their individual defects under the same square tail
condition. At a fixed
integral twist the modified evaluation in
Section~\ref{planelimits} also uses only the finite jets in the
lemma and the two complementary flags.

Fix the level of the twist and an integral range bound
$R$ for its specified opposite pair. At a refinement by
$p^h$ use both flags multiplied by $p^h$ and jets of
length $2p^hR+1$. Hold $h$ fixed while forming the
ultraproduct. Take the classes of the given grade
projections, retaining their chosen complements.
Use their graphs in \eqref{graphdistance}.
The contraction of modified evaluation then permits
the input approximation to tend to zero.
No bound uniform in the twist is required here.

\begin{lemma}\label{finitejetlosses}
Let $A$ be a saturated family over $L$ with
generic rank $\rho$ and finite defect. Suppose the
coefficient pieces reduce by rank-preserving maps
respecting the two homogeneous shifts. Write
$B_m=R_\iota A_m$, $C=B^s$ and
$D_j(U)=j\rho-r(U_j)$, with $U_0=0$.
For distinct residue points $v$ prescribe arbitrary
lengths $h_v\ge1$, and set $H=\sum_v h_v$.
For $m\ge H$ put
\[
 o_{v,m}=h_v\rho-r(J_{v,h_v}(B_m)).
\]

Then
\begin{equation}\label{finitejetbudget}
 0\le D_{m-H}(C)+\sum_v o_{v,m}
                     \le D_m(A)\le D(A).
\end{equation}
If $A$ is generated by $W_e$ and $m\ge H+e-1$,
$o_{v,m}$ is exactly the rank drop of the jet map
on $A_m$ at any integral lift of $v$ in a chart
of good reduction.
\end{lemma}
\begin{proof}
The two shifts give stability under every residue
linear form by addition, even over a larger coefficient
field.

By \eqref{gradedgrowth} the saturation has
generic rank $\rho$. Thus $o_{v,m}\ge0$ for every $v,m$.
The combined map on $B_m$ has kernel contained in
the product of the vanishing forms to orders $h_v$
times $C_{m-H}$, by division in $C$. Its image has
rank at most the sum of the individual image ranks.
Consequently
\[
 r(A_m)=r(B_m)\le r(C_{m-H})+H\rho-\sum_v o_{v,m}.
\]
This proves \eqref{finitejetbudget}. For the final
claim the original jet map $T$ has image rank
$h_v\rho$ by \eqref{finitejetlength}. Its matrix
reduces to the jet matrix at $v$ in the chosen chart.
Thus the loss is
$r(TA_m)-r(\overline T B_m)=o_{v,m}$.
This computes the image of the reduced map, without
identifying it with the reduction of $TA_m$.
\end{proof}

For a finite list of integral input flags over the
word model, \eqref{finitepreimage} gives an actual
word at every length. The two shifts are integral
matrices. Their images of pure lifts lie in the
pure lifts of the next pieces, so the hypotheses
of Lemma~\ref{finitejetlosses} hold by
Section~\ref{fieldextension}. The same argument with a
Taylor functional $T$ and target step $U$ gives
\[
 R_\iota(A_m\cap T^{-1}U)
       \subset B_m\cap\overline T^{-1}R_\iota U .
\]
This is precisely the inclusion used in
Lemma~\ref{jetintersection}. Matrices integral only
at the given place may first be multiplied by a
common denominator outside its prime ideal. Such
a denominator is invertible on the selected
component at every precision.

To pass to Lemma~\ref{defectsum} let $m$ tend to infinity
with the $h_v$ fixed. In each chart use multiplication
by its trivializing form to see that the images in
$o_{v,m}$ increase to the unrepaired jets. The first
term increases to $D(C)$, and the right side tends
to $D(A)$. This proves the defect bound also for
unequal lengths. In particular the reduction uses
no interchange of saturation with a kernel, or of
the limit in coefficient length with a prime sum.

\subsection{Change of rank model and transport of evaluations}
\sectionopening{In this subsection, we bound the discrepancy \eqref{familytransport} between taking jets before and after a change of rank model.}

The same count controls the loss at all nodes of a weak
map, even if the lengths requested at them are different.
Use $\delta$ for the rank distance without dividing by
the jet length.

\begin{proposition}\label{weakjetbudget}
Let $\Psi$ be a weak map as in Section~\ref{weaklimit} between
two models over the same field. For a saturated family $A$
of finite defect put
\[
 M_m=\Psi(A_m),\qquad C=M^s,\qquad B=C^{\rm max}.
\]
Then $\rho(B)=\rho(A)$ and
\begin{equation}\label{defectdistance}
 \frac12\sum_x\sup_{h\ge1}
   \delta\big(\Psi J_x(h;A),J_x(h;B)\big)
       \le D(A)-D(C)\le D(A)-D(B).
\end{equation}

The sum is the supremum over finite sets of points.
If $\Psi$ is an embedding preserving all the finite
linear operations, then $C=M$ and
\[
      B_m=\Psi(A_m^{\rm max})\quad\text{for every }m.
\]
The last assertion also holds for infinite defect.
\end{proposition}
\begin{proof}
The two shift inclusions hold by the scalar image rule.
By \eqref{gradedgrowth} and preservation of ranks,
$\rho(C)=\rho(A)=:\rho$. At $x$ let $J_x^0(h)$ be
the join of all length $h$ images of $M_m$.

Then
\[
 J_x^0(h)\le\Psi J_x(h;A)\cap J_x(h;B),\qquad
 r(\Psi J_x(h;A))=r(J_x(h;B))=h\rho .
\]
Indeed the first inclusion into the transported space
holds at each finite length by applying the scalar jet
matrix, and the second follows from $M_m\le B_m$.
Thus the half distance is at most $h\rho-r(J_x^0(h))$.
The proof of Lemma~\ref{finitejetlosses} uses just the
two shift inclusions and the ranks of the pieces. For
any prescribed finite list of distinct $x$ and lengths
$h_x$ it gives, on sending the source length to infinity,
\[
       D(C)+\sum_x\big(h_x\rho-r(J_x^0(h_x))\big)\le D(A).
\]
Choose the lengths separately and use $C\le B$.

For an embedding the inverse image by each linear form
is preserved, so $M$ is saturated. The full jets are
increasing joins of finite images and are preserved
by rank continuity. Apply \eqref{alljetmax} at one
point. The inverse image at each fixed order is
preserved, as is their decreasing intersection in a
fixed power. This proves the coefficient assertion.
\end{proof}

\begin{corollary}\label{weakjointnodes}
For the integral data in \eqref{weakinterpol} assume
equality of the two squared norms. Write $A(e),A'(e)$
for the saturated families generated by $W_e,W'_e$.
For $1\le e\le2R$ put
\[
 d_e=r(A'(e)_{e-1})-r(A(e)_{e-1}).
\]
Then $d_e\ge0$ and
\[
             \sum_x d(\Psi Y_x,Y'_x)^2
                    \le4R\sum_{e=1}^{2R}d_e .
\]
In particular equality of the coefficient ranks at just
these lengths, in addition to equality of the norms,
suffices for all evaluations and all jets of these steps.
\end{corollary}
\begin{proof}
We have $\Psi W_e=W'_e$ by \eqref{weakinterpol}.

Thus the saturation of the transported pieces of $A(e)$
contains $A'(e)$. Their generic ranks agree since they
are $r(W_e)-r(W_{e-1})$ and $r(W'_e)-r(W'_{e-1})$.
By maximality of $A'(e)$ in \eqref{finitepreimage},
the two families are equal. Formula \eqref{finitejetlength}
now gives
\[
 D(A(e))-D(A'(e))=d_e .
\]
Use \eqref{defectdistance} at order one. The weight
differences are bounded in absolute value by $2R$, and
their first absolute moment is the sum of the rank
distances of the steps. Multiplication by $2R$ and
summation gives the claim. For $d_e=0$ use all orders
in \eqref{defectdistance}.
\end{proof}

\proofstep{Where the coefficient loss occurs}
In Corollary~\ref{weakjointnodes} fix $e$ and put
$M_m=\Psi(A(e)_m)$, $C=A'(e)$, $\rho=r_e$.
For the nodes $a_i$ of positive range let $h_i=2R_i$,
$H=\sum_i h_i=2R$. With $J^0_x(h)$ formed from $M$
as above, one has the exact finite formula
\begin{equation}\label{exactnodebudget}
 \begin{aligned}
 d_e
   &=\sum_i\big(h_i\rho-r(J_{a_i,h_i}(M_{e+H-1}))\big)\\
   &=\sum_x\sup_{h\ge1}\big(h\rho-r(J_x^0(h))\big).
 \end{aligned}
\end{equation}
Indeed let $P=\prod_i(X-a_i Z)^{h_i}$.

For $m\ge e+H-1$
one has
\[
                P C_{m-H}\le M_m\le C_m.
\]
For the first inclusion, multiplication places the
polynomial in $C_m\cap W'_m$, the space generated by
the degree $m-e$ multiples of $W'_e$ by the calculation
preceding \eqref{finitepreimage}. All these multiples
belong to $M_m$ since $W'_e=\Psi W_e$ and the two
shifts preserve $M$. Use $C_0=0$ if needed.
The kernel of the simultaneous jet map on $M_m$ is
therefore exactly $P C_{m-H}$ by division in $C$.
Its image has rank
\[
     r(M_m)-r(C_{m-H})=H\rho-d_e
\]
by \eqref{finitejetlength}, including at $m-H=e-1$.
These images increase by multiplication by $Z$ in
the finite charts, so they are constant from this
length on. Their join is $\prod_i J^0_{a_i}(h_i)$.
Indeed a scalar polynomial equal to one modulo one
of the prescribed powers and zero modulo the others
isolates that coordinate in the join.

This proves
the first equality. For any finite set of points and
orders the sum of the unrepaired deficiencies is at most
$d_e$ by the proof of Proposition~\ref{weakjetbudget}.
The displayed orders already attain it, proving the
second equality. In particular the unrepaired
deficiencies vanish off the nodes and stabilize at
each $a_i$ by order $2R_i$. Here we use monotonicity
under truncation as in Lemma~\ref{defectsum}.

\begin{proposition}\label{lossbynode}
Under the hypotheses of Corollary~\ref{weakjointnodes}
the kernel increase $\eta_{e,i}$ of Lemma~\ref{weaknode}
at the $i$th node satisfies
\[
 \eta_{e,i}=h_i\rho-r(J^0_{a_i}(h_i)),\qquad
 \sum_i\eta_{e,i}=d_e .
\]
At every $m\ge e+H-1$, imposing just a subset of the
nodes' conditions on $A(e)_m$ commutes with transport
to $M_m$.
\end{proposition}
\begin{proof}
Fix such an $m$. Write $L_i,L'_i$ for the two products
of the prescribed steps in \eqref{polypres} at $a_i$,
and $T_i$ for the jet matrix of length $h_i$. Put
\[
 \begin{aligned}
 F_i &= T_i(A(e)_m)\cap L_i, &
 F'_i &= T_i(M_m)\cap L'_i,\\
 q_i &= h_i\rho-r(F_i), &
 q'_i &= r(J^0_{a_i}(h_i))-r(F'_i).
 \end{aligned}
\]
Both simultaneous images before imposing conditions
are products, by Lemma~\ref{jetthreshold} and the proof
of \eqref{exactnodebudget}.

Thus imposing the conditions
at $i\in I$ introduces rank losses equal to $\sum_{i\in I}q_i$ and
$\sum_{i\in I}q'_i$, respectively. Indeed the simultaneous
kernel is unchanged, and in the product image each
constrained factor is replaced by $F_i$ or $F'_i$. The weak image rule
on the individual Taylor functionals gives inclusion of the
transported constrained space in the new one. In
particular $q'_i\le q_i$.

With all conditions imposed the two spaces are
precisely the multiples and sums from $W_e,W'_e$.
Indeed $M_m$ contains the latter multiples and is
contained in $C_m$. The ranks on both sides are
$r(W_e)+(m-e)\rho$. Hence the sums of the terms
are equal and $q'_i=q_i$ for each $i$. This proves
the assertion for every subset by equality of ranks.

Projecting the fully constrained images to $i$ gives
$F_i,F'_i$ by the product description. Since
$m-e\ge h_i-1$, the multipliers realize every scalar
jet of length $h_i$. Thus these projections are the
images of the first $h_i$ functionals in Lemma~\ref{nodeformula}
on the two sides. The domains have equal ranks, so
\[
 \eta_{e,i}=r(F_i)-r(F'_i)
           =h_i\rho-r(J^0_{a_i}(h_i)).
\]
Sum and use \eqref{exactnodebudget}.
\end{proof}

In the example after Lemma~\ref{weaknode}, in ordinary
dimensions, $A(2)$ consists of the multiples of
$Zv+Xw$ and $A'(2)$ of the multiples of $w$. Thus
$d_2=1$. At zero the two transported lines have rank
distance two, exhausting \eqref{defectdistance} already
at order one. An estimate by the difference of the
interpolation norms alone would miss this entire term.

\proofstep{Equality at several nodes with different orders}
Over an infinite field take $P(X)=\prod_i(X-a_i)^{t_i}$
with distinct $a_i$, $t_i\ge1$, and $k=\sum_i t_i$.
Use the line $Kv$ of weights $(t_i,0)$ at $a_i$, of
range $t_i$. At $k+1$ further distinct points $b$ use
$K(v+P(b)w)$ of weights $(1,0)$ and range one. Grade
along $Kv$ as before. For $fv+gw$ of length $j$ the
conditions are
\[
   P\mid g,\qquad g(b)=P(b)f(b)\quad\text{for all }b .
\]
After grading the second condition becomes $f(b)=0$.

For $j\le k+1$ the old conditions imply $g=Pf$ since
$g-Pf$ has degree at most $2k$ and is divisible by
$P\prod_b(X-b)$. At $j=k+1$ the $2k+1$ scalar
conditions are therefore independent and stay so
for every larger $j$. Consequently
\[
 \dim W_j=\dim W'_j=(j-k)_++(j-k-1)_+ .
\]
For $e=k+1$ the two generating vectors are $v+Pw$
and $Pw$ in the affine chart. The first is homogeneous
of degree $k$ after homogenization and its entries
have no common factor.

The second saturates to the
constant line $Kw$. Thus $d_e=k$. Every nonzero
multiple of the first has nonzero $w$ component, so
$M_m$ consists of $w$ times multiples of $P$ of
degree $<m$ in this chart. Modulo $(X-a_i)^h$ the
graded image of the first graph contains
$\ker(P)\,v$ and $\operatorname{im}(P)\,w$ as its
two summands, where $P$ acts by multiplication in
the truncated ring. Hence in ordinary dimensions
\[
 \tfrac12\delta(\Psi J_{a_i}(h;A(e)),J_{a_i}(h;C))
    =h-r(J^0_{a_i}(h))=\min(h,t_i).
\]
The sum in \eqref{defectdistance} attains $k$.
For $t_i>1$ evaluation alone sees just one unit of
the loss at that point.

\Needspace{4\baselineskip}\proofstep{Transport of the completed families}
Let $\Psi$ be a weak map as in Section~\ref{weaklimit}.
There is a canonical contraction $F$ on family spaces
from the source to the target. At each step $A$ use
the greatest representative of the saturation of
$M_m=\Psi(A_m)$. This construction preserves order
and generic rank by \eqref{gradedgrowth}. It takes a
meet into the meet, so generic rank distances contract.

It therefore respects equivalence and also contracts
the flag distance by the intersection formula.
It commutes with passing to a higher level. Indeed
in lengths $pm$ the transported pieces of the pullback
are the interleaved products of $p$ copies of $M_m$.
They lie in the pullback of the resulting greatest
representative, also at all intermediate lengths by
multiplication and division. Generic ranks agree and
\eqref{pullmax} gives equality after maximalization.

For the intermediate lengths let $n\le pm$, and multiply by
$Z^{pm-n}$. The weak image rule gives
\[
 Z^{pm-n}\Psi((P_pA)_n)
 \subseteq\Psi((P_pA)_{pm})\subseteq(P_p FA)_{pm}.
\]
Division in the saturated family $P_p FA$ gives the required
inclusion at $n$. We may choose the pole of the chart outside
any prescribed finite set, since the field is infinite.
An invertible scalar change of coordinates commutes with
$\Psi$ by applying the weak image rule to the map and its inverse.
This defines $F$ by continuity, preserving the
distribution of the weights.

For a pair of flags in any power of rank normalized to
one let $d_1$ be the first absolute moment of the
weight difference in the joint law. It is the integral
of the rank distances of the steps at a common threshold.
In particular it satisfies the triangle inequality and
is bounded by the usual distance. For $t>0$ in
$\mathbb Z[1/p]$ take a level $q=p^j$ such that $h=qt$
is an integer. Write $J_{x,t}\xi$ for the jet flag in
length $h$ at $x^{1/q}$, using rank divided by $h$.

On subsequent levels use the interleaved copies of
these flags as in \eqref{powerjet}, taking the metric
completion for fixed $t$. These inclusions are
isometric and commute with $\Psi$. The jet operation
is a contraction by \eqref{evalpair} and its jet
version. Put
\begin{equation}\label{familytransport}
 T_x(t;\xi)=\frac t2\,d_1\big(\Psi J_{x,t}\xi,J_{x,t}F\xi\big),
 \qquad T_x(\xi)=\sup_{t} T_x(t;\xi).
\end{equation}

The normalization by $h$ is inside $d_1$. In particular
for a finite flag at level $q$ the first expression is
\[
 q^{-1}\int_{\R}\left(
 h\rho(A)-r\big(\Psi J_y(h;A)\cap J_y(h;FA)\big)
                         \right)\,db,\qquad
        A=\xi(b),\quad y=x^{1/q},
\]
with ordinary ranks in the integrand.

\begin{theorem}\label{realjetbudget}
Suppose $D_\xi<\infty$. The functions $T_x(t;\xi)$
increase weakly with $t$ and satisfy
\begin{align}
 D_{F\xi}+\sum_x T_x(\xi)&\le D_\xi,\label{familytransportcost}\\
 I_x(\xi;b)-I_x(F\xi;\Psi b)&\le T_x(\xi)
                            \qquad\text{for every test }b .
                                                \label{familytransporttest}
\end{align}
In the second line $T_x(t;\xi)$ suffices when the
weights of $b$ lie in $[-t/2,t/2]$, using the
continuous extension of $T_x(t;\xi)$ to all $t>0$.

Let $Y=\mathcal B(z)$, $Y'=\mathcal B(\Psi z)$ for
real inputs at distinct $a_i$, and write
\[
 \Delta=\|Y'\|^2-\|Y\|^2,\qquad
 b_i=I_{a_i}(Y;z_i)-I_{a_i}(FY;\Psi z_i).
\]
Then
\begin{equation}\label{normjetremainder}
 0\le D_Y-D_{FY}-\sum_i b_i
    \le \tfrac12\big(\Delta-d_*(FY,Y')^2\big).
\end{equation}
If $\Delta=0$ then $FY=Y'$ and
\begin{equation}\label{normjetequality}
 D_Y-D_{Y'}=\sum_i b_i,\qquad
 T_{a_i}(Y)=b_i\ge0,\qquad T_x(Y)=0\quad(x\notin\{a_i\}).
\end{equation}

In particular equality of defects in this case is
equivalent to transport of all the indicated jet
flags at every point. At any point with $T_x(Y)=0$
the evaluation is transported as well.
\end{theorem}
\begin{proof}
Take finite flags first. Truncation from $h+1$ to
$h$ takes the intersection in the integrand into
the shorter intersection by the scalar image rule.
Its kernel has rank at most $\rho(A)$ since it is
contained in the kernel on the full target jets.

This proves monotonicity. Conversely the intersection
at $h+1$ contains a shifted copy of the one at $h$
by multiplication by the local parameter and the
scalar image rule. Thus for a finite flag the increase
per order in the integrand is at most one and
vanishes outside the weight interval.

This gives
a Lipschitz bound in $t$ by the width of that interval
on every finer grid. For general $\xi$ use the bound
$t\,d_*(\xi,\eta)$ on the change from $\xi$ to
$\eta$ in \eqref{familytransport}, uniform on compact
intervals of $t$. This gives the continuous extension.

Integrate \eqref{defectdistance}
with finitely many prescribed points and lengths and
divide by $q$. By Theorem~\ref{intrinsicdefect} the
defects on maximal representatives are the relaxed
ones. For fixed lengths in normalized units each
$T_x(t;\xi)$ is continuous, in fact $t$-Lipschitz.
For $D_\xi<\infty$, choose finite flags $\xi_n$ of finite
defect on strictly increasing levels with
$d_*(\xi_n,\xi)\le n^{-1}$ and normalized defects at most
$D_\xi+2/n$.  Indeed take a sequence in the defining
infimum with lower limit at most $D_\xi+1/n$ and take one
sufficiently late term on a level exceeding the preceding
one.  For a fixed finite list of points and lengths in
$\Z[1/p]$ all these lengths are integral in level units for
large $n$.  Pass to the lower limit on the left of the finite
inequality, using continuity of the finitely many tests and
lower semicontinuity of the defect. Finally take the supremum over finite sets and lengths.

For integral $qb$ with range $n=h/2$, apply $\Psi$
to the intersection defining the local functional.
It is contained in
$\Psi J_y(h;A)\cap W_n(\Psi(qb))$, using the product
rule. Replacing the first space by $J_y(h;FA)$ contributes
at most the codimension of their common part in
$\Psi J_y(h;A)$. The rank and mean subtractions on
the two sides coincide.

Integrating and dividing by
$q$ proves the stated bound by $T_x(t;\xi)$. Take
limits in the family and the test using \eqref{fourjet}
and approximation on finer grids in the same interval.
For an arbitrary $t$ take grid lengths of even numerator
decreasing to $t$.
Clipping and increasing $t$ proves
\eqref{familytransporttest} for arbitrary tests.

For the interpolant, the middle expression of
\eqref{normjetremainder} is
\[
 \mathcal L_{\Psi z}(FY)-\mathcal L_z(Y)
 \le [FY,Y']-\|Y\|^2
 =\tfrac12\big(\Delta-d_*(FY,Y')^2\big)
\]
by Lemma~\ref{crossfamily} and Section~\ref{realinterp}.
It is at least
\[
       \sum_{x\notin\{a_i\}} T_x(Y)
                  +\sum_i\big(T_{a_i}(Y)-b_i\big)\ge0 .
\]
This proves both assertions without any equality
hypothesis on the rounded lists.

Finally
\[
 \lim_{j\to\infty}\frac{2T_x(p^{-j};\xi)}{p^{-j}}
                 = d_1(\Psi\xi_x,(F\xi)_x).
\]
For a finite flag this holds with equality for
every sufficiently large $j$ by taking length one
on that level. Both sides before passage to the
limit are $2$-Lipschitz in $\xi$, so density gives
the formula. Vanishing of $d_1$ implies equality
by the joint law. This argument applies also in
the fixed-$t$ jet completions, either by clipping
or by uniform integrability of the squared weights
of a convergent sequence.
\end{proof}

\proofstep{Uniformity down to length zero}
For $Y=\mathcal B(z)$ on $K\ge1$ nodes include evaluation
as $J_{x,0}Y=Y_x$. Put
\[
  a_x(t)=d_1(\Psi J_{x,t}Y,J_{x,t}FY),\qquad
  a_x=\sup_{t\in\Z[1/p],\,t\ge0}a_x(t).
\]
Then
\begin{equation}\label{alljetloss}
 \sum_x a_x^2\le
       (16pK+8\|Y\|)(D_Y-D_{FY}).
\end{equation}
In particular the supremum over lengths is inside
the sum over points. The factor $t$ in
\eqref{familytransport} alone would give no estimate
at evaluation.

Fix $x$ and put $T=T_x(Y)$. For every $q=p^j$, $j\ge0$,
we claim
\begin{equation}\label{shortjetloss}
                   a_x\le 2K/q+2qT .
\end{equation}
For $t\ge1/q$ use $t a_x(t)\le2T$. For $t\le1/q$
first consider any finite family flag $U$ at level
$q$. The corresponding distance for $U$ is constant
on this whole interval. Indeed take a finer level
$q'=rq$ with $h=q't$ integral. For $0<h\le r$,
each step of the pulled back jet is the product of
$h$ copies of its evaluation at level $q$.

In the
local parameter $w$ the pullback substitutes $w^r$.
Multiplying pulled back sections by $1,w,\ldots,w^{h-1}$
therefore gives all $h$ copies, and their rank is
the full jet rank $h\rho$. At infinity use the
reciprocal parameter. The same holds for $FU$ at
level $q$, since maximalization commutes with the
pullback. The weak map preserves products and the
rank is divided by $h$. This proves the assertion,
including equality with the distance at zero.

Clip the inputs $z_i$ to a large bounded interval
and round their weights to the nearest multiple of
$1/q$. By \eqref{integralpull} the interpolant $U$
of these flags is at level $q$. By
Proposition~\ref{intervar} we can arrange
\[
                   d_*(Y,U)\le K/(2q)+\epsilon
\]
for every $\epsilon>0$. Replacing $Y$ by $U$ changes
each distance by at most $2d_*(Y,U)$ by contraction.
Compare at $t$ and at $1/q$ and let $\epsilon$
decrease to zero. This proves \eqref{shortjetloss}.

For $T=0$ let $q$ increase. If $a_x\le4T$ use
$a_x\le2\|Y\|$ to get $a_x^2\le8\|Y\|T$. Otherwise
take the largest power $q$ with $4qT\le a_x$. Then
\[
         q a_x\le 2K+2q^2T\le 2K+q a_x/2,\qquad
         a_x^2\le4pT\,q a_x\le16pKT .
\]
Summing over any finite set and using
\eqref{familytransportcost} proves \eqref{alljetloss}.

There is a corresponding bound in quadratic distance.
Let $\tau_R$ be the quadratic distance of the weights
of $Y$ from their clipping to $[-R,R]$. For all $x,t$,
\begin{equation}\label{jetmodulus}
 d\big(\Psi J_{x,t}Y,J_{x,t}Y'\big)
      \le 2\tau_R+\sqrt{2R\,a_x}+d_*(FY,Y') .
\end{equation}
Indeed the two flags defining $a_x(t)$ have the
weight distribution of $Y$. For their clipped weights
the squared difference is at most $2R$ times the
original absolute difference. Remove the clippings
by the triangle inequality and apply contraction to
$FY,Y'$.

Thus for a fixed list, even with changing
weak maps, if $\Delta$ and $D_Y-D_{FY}$ tend to zero,
the distances in \eqref{jetmodulus} tend to zero
uniformly in the point and the length. First keep $R$
fixed and use \eqref{normjetremainder}, then let $R$
increase. The same conclusion holds for varying lists
of bounded cardinality at fixed $p$ if their interpolants
converge in quadratic distance, since the clipping
errors then tend to zero uniformly as $R$ increases.

For a bounded list in \eqref{normjetequality} of
ranges $R_i$ one can thus stop at any admissible
$t_i\ge2R_i$. In particular for
integral data, integrating the order $2R_i$ jet
distances already gives the entire coefficient
loss, with the factor $1/2$ of \eqref{defectdistance}.
No term can be discarded in general, as the preceding
example with different orders shows.

The upper bound in \eqref{normjetremainder} is also
sharp. Use the example in Proposition~\ref{sharpeval}
with $K\ge3$, with ranks divided by two. The middle
step of $Y$ is generated by $v+Xw$ and has width $K-2$.
Its transported coefficient pieces generate the
constant line through $w$ after saturation. Hence the
weights of $FY$ in the basis $v,w$ are $(1,K-1)$ and
those of $Y'$ are $(0,K)$.

At every prescribed point
the line agrees with the upper input line, both
before and after transport. Here only the constant
Taylor coefficient is constrained. On the full step
and on the middle step its intersection with the
prescribed line has rank $1/2$. Thus
\[
 I_{a_i}(Y;z_i)=I_{a_i}(FY;\Psi z_i)
       =\tfrac12+\tfrac12(K-2)=\tfrac12(K-1),
 \qquad b_i=0 .
\]
Consequently
\[
 D_Y-D_{FY}=(K-2)/2
       =\tfrac12\big((K-1)-1\big)
       =\tfrac12\big(\Delta-d_*(FY,Y')^2\big).
\]
The entire difference occurs at the unprescribed
point zero, since the transported evaluation has
upper line through $v$ and $T_0(1;Y)=(K-2)/2$.

\begin{proposition}\label{finitejettests}
Use the notation of Theorem~\ref{realjetbudget} for
$K\ge1$ prescribed points. Write
\[
 M=\|Y\|,\quad M'=\|Y'\|,\quad d=d_*(FY,Y'),\quad
 L=D_Y-D_{FY}.
\]
At each $a_i$ take just one positive length
$t_i\in\Z[1/p]$. Put
\[
 \epsilon_i=\operatorname{dist}
       (\Psi J_{a_i,t_i}Y,J_{a_i,t_i}Y'),\qquad
 \tau_i=\operatorname{dist}(z_i,z_i^{[-t_i/2,t_i/2]}),
\]
where the superscript denotes clipping. Then
\begin{equation}\label{nodalfinitebound}
 \begin{aligned}
 d^2&\le\Delta\le(M+M')\min_i\epsilon_i,\\
 0\le L&\le \tfrac12(\Delta-d^2)+
   \sum_i\big(\tfrac12 t_i(\epsilon_i+d)+2M\tau_i\big),\\
 \big|D_Y-D_{Y'}-L\big|&\le\Delta+d\sum_i |z_i| .
 \end{aligned}
\end{equation}
In particular if all $\tau_i=\epsilon_i=0$, then
$\Psi$ transports all evaluations and all jets to those
of $Y'$, and $D_Y=D_{Y'}$.

More generally fix the original list in
Proposition~\ref{invariantgrades}. Take $z_i$ to be
images under a competitor $d_0$ of fixed listed coordinate
flags at fixed nodes, allowing repetitions of flags.
Let $\Psi$ be any subsequent composite as in
Proposition~\ref{weakwordloss}. As
$\Phi(d_0)\to\inf\Phi$, uniformly in those composites,
\begin{equation}\label{uniformpostgrade}
 |D_Y-D_{Y'}|+
 \sup_{x,\ t\in\Z[1/p],\ t\ge0}
       \operatorname{dist}(\Psi J_{x,t}Y,J_{x,t}Y')
                       \longrightarrow0 .
\end{equation}

Here $x$ runs through the entire projective line,
including the prescribed points, and $t=0$ means evaluation.
\end{proposition}
\begin{proof}
The two jet norms at $a_i$ are $M,M'$ by their
weight laws. Thus $M'-M\le\epsilon_i$, which gives
the first line by \eqref{normjetremainder}.
Use \eqref{familytransporttest} on the clipped test.
By \eqref{fourjet} with the zero family, restoring
$z_i$ contributes at most $M\tau_i$ on either side, since
$\|FY\|=M$.

Hence
\[
 b_i\le T_{a_i}(t_i;Y)+2M\tau_i
     \le\tfrac12 t_i(\epsilon_i+d)+2M\tau_i .
\]
In the last step use \eqref{familytransport}, the
first moment bound by the second, and contraction
of jets from $FY,Y'$ at the same length.
Sum and use \eqref{normjetremainder}. Finally
Lemma~\ref{crossfamily} gives
\[
 D_Y-D_{Y'}=\sum_i b_i+\Delta+
  \sum_i\big(I_{a_i}(FY;\Psi z_i)-I_{a_i}(Y';\Psi z_i)\big).
\]
The last sum has absolute value at most $d\sum_i|z_i|$
by \eqref{fourjet} with the zero test. This proves
\eqref{nodalfinitebound} and the exact assertion by
\eqref{normjetequality}.

For the uniform assertion first fix the $t_i$.
Approximate the original flags by clipping and
rounding on a common mesh $1/q$, $q$ a power of
$p$ with all $qt_i$ integral. These approximations
use only finitely many rational cuts. Use clipping endpoints in $q^{-1}\Z$ and round to the
nearest multiple of $1/q$, taking the larger one at a tie.
An interior upper step at $j/q$ is then the original upper
step at $(j-1/2)/q$.  All such cuts belong to the original
list of tests in Proposition~\ref{invariantgrades}.
Use the two matrices of Proposition~\ref{weakwordloss} for each required Taylor image,
including the matrices for all the repeated input cuts. Both weak maps
preserve each marginal law and carry the rounded
flags to the roundings of their images. Thus the two
approximation errors for each $\epsilon_i$ are
bounded by twice the sum of the initial distances,
by Proposition~\ref{intervar} and contraction of jets.

At fixed mesh and clipping, every step of each tested
jet is a finite linear expression in these cuts.
Indeed compute the finitely many $W_e$ of
\eqref{polypres}, use \eqref{finitepreimage} at
length $e+qt_i-1$ and take the Taylor image of
order $qt_i$ by \eqref{finitejetlength}. This also
works when the coefficient point is a root of a
prescribed linear form.
More explicitly, give every occurrence of a cut a separate
variable in that cut and give unrestricted variables the whole
object. For membership in $W_e$ equate each prescribed Taylor
coefficient to its cut variable. For the inverse image in
\eqref{finitepreimage} equate $H_m f$ to a sum of monomial
multiples of independent members of $W_e$. On the product $U$
of these domains write $A$ for all the equations and $B$ for
the required Taylor coefficients of $f$. The output is
$B(U\cap\ker A)$. The two tests are $A$ and $\binom A B$.
We apply Proposition~\ref{weakwordloss} once to the entire
subsequent composite, whose composition with $d_0$ is admissible.

With $u=\Phi(d_0)-\inf\Phi$ the rank distances of
the corresponding steps are $O(u)$, with a constant
depending on the finite tests only. The same is true
of their integrated rank distances, since the possible
levels are fixed. By \eqref{meanrankdist} the jet
distances are $O(\sqrt u)$ at this approximation.
Letting $u$ decrease to zero and then improving the
approximation gives $\epsilon_i\to0$ for every fixed
choice of lengths.

The norms $M,M'$ are bounded by $\sum_i|z_i|$.
Consequently $\Delta,d\to0$. Take the upper limit
for $L$ in \eqref{nodalfinitebound} before increasing
the $t_i$. The marginal laws are fixed, so
$\tau_i\to0$ and hence $L\to0$. This proves the
defect assertion. To apply \eqref{jetmodulus}
uniformly, approximate $Y$ by the interpolant of the
rounded inputs just used. Its weights lie in a fixed
bounded interval and the distance to $Y$ is uniformly
small. Thus the clipping errors for $Y$ tend uniformly
to zero. By \eqref{alljetloss} and \eqref{jetmodulus},
with $\tau_R(Y)$ denoting this error at radius $R$, the supremum in
\eqref{uniformpostgrade} is at most
\[
       2\tau_R(Y)+d+
       \big(4R^2(16pK+8M)L\big)^{1/4}.
\]
Take the upper limit and then increase $R$.
No coefficient estimate is required at a length
depending on the number of weak maps.
\end{proof}

\Needspace{4\baselineskip}\proofstep{Several new evaluations of the same family}

Let $Y=\mathcal B(z)$ for data at $K\ge2$ points and
write $M=\|Y\|$. Take a finite set $S$ of distinct
points off this list, with real numbers $\lambda_s\ge0$.
At $s\in S$ prescribe the additional test $\lambda_sY_s$.
Write $Z$ for the resulting interpolation and put
\[
 H=1+\sum_{s\in S}\lambda_s,\qquad
 R_s=\lambda_s M^2-I_s(Y;\lambda_s Y_s),\qquad
 R=\sum_{s\in S} R_s .
\]
Here $Y_s$ is always taken before adding \emph{any} tests.
By \eqref{twoev}, $R_s\ge0$.

\begin{proposition}\label{contactlist}
One has
\begin{align}
 d_*(Z,HY)^2+H^2 M^2-\|Z\|^2&\le 2H R,
       &\|Z\|&\le H M .\label{contactcost}
\end{align}
Moreover $Z=HY\iff R=0$. In particular
$Z=HY$ whenever $(K-2)\lambda_s\le1$ separately for
all $s$. There is no bound on their sum.

For a weak map $\Psi$ in Theorem~\ref{realjetbudget}
put $Y'=\mathcal B(\Psi z)$, $a=d_*(FY,Y')$,
$\Delta=\|Y'\|^2-M^2$ and $d_s=d(\Psi Y_s,Y'_s)$.
Then
\begin{equation}\label{sharedreal}
 \sum_{s\in S}\lambda_s(d_s-a)_+^2
 \le\sum_{s\in S}\lambda_s d(\Psi Y_s,(FY)_s)^2
 \le\Delta-a^2+2R .
\end{equation}
\end{proposition}
\begin{proof}
Proposition~\ref{intervar} gives $\|Z\|\le M+(H-1)M$.
Testing the enlarged problem on $Y$ gives
\[
            [Y,Z]\ge M^2+\sum_s I_s(Y;\lambda_sY_s)
                         =HM^2-R .
\]
Multiply by $2H$ and polarize to get \eqref{contactcost}.
If $R=0$ both nonnegative terms vanish. Conversely,
if $Z=HY$, the enlarged objective has value $H^2M^2$
at $HY$ and $HM^2-R$ at $Y$. Homogeneity in the
family gives $R=0$. The assertion on individual
coefficients follows from \eqref{offcontact}.

For transport, the two flags $(FY)_s,\Psi Y_s$ both
have norm $M$. Thus
\[
 \begin{aligned}
 \lambda_s M^2-R_s
 &\le I_s(FY;\lambda_s\Psi Y_s)+T_s(Y)\\
 &\le \lambda_s M^2
      -\tfrac12\lambda_s d(\Psi Y_s,(FY)_s)^2+T_s(Y).
 \end{aligned}
\]
Sum and use \eqref{familytransportcost},
\eqref{familytransporttest} and \eqref{normjetremainder}.
Indeed the sum of $T_s(Y)$ off the original nodes is
at most $(\Delta-a^2)/2$ since $b_i\le T_{a_i}(Y)$
at each original node. Evaluation contracts distances,
giving the first inequality of \eqref{sharedreal}.
\end{proof}

For $K>2$ use $\lambda_s=1/(K-2)$ to recover
\eqref{sharedoff} for weak maps on the real completion.
For $K=2$ let the coefficients increase without bound.
For $K>2$ the range of coefficients guaranteeing
$Z=HY$ for arbitrary data is sharp even for one
new point. In Proposition~\ref{sharpeval} take $s=0$.
At any other unprescribed finite $v\ne0$ the upper
line is different. Thus
\[
 M^2-(Y_v,Y_s)_0=(K-2)^2/2,\qquad D_Y=(K-2)/2
\]
by the middle step calculation after
Theorem~\ref{realjetbudget}. By \eqref{twoev},
$R_s\ge (K-2)((K-2)\lambda_s-1)/2$.

\begin{corollary}\label{arraycontactlist}
Use the hypotheses and notation of Lemma~\ref{digitseparatecontact}.
Suppose that $y$ is a sum of centered independent array terms on one
coordinate system as in Corollary~\ref{arraybackground}, independent
of the active pair. Put $Y=\mathcal Y$, take a finite set
$S\subseteq\mathbb P^1(\mathbb F_p)\setminus\mathcal N$ and put
\[
 \omega=\operatorname*{ess\,sup}_{i,u}G_i(u)/u\le K-2 .
\]
Then
\begin{equation}\label{arraycontactloss}
        R_s=\int_*G(\lambda_sG-u)_+ .
\end{equation}
Consequently $Z=HY$ if and only if
$\lambda_s\omega\le1$ for each $s$, including in
the presence of the independent arrays.

For every such finite set $S$ and every weak map as above,
\[
       \sum_{s\in S}(d_s-a)_+^2\le\omega(\Delta-a^2),
                \qquad d_s^2\le(1+\omega)\Delta .
\]
\end{corollary}
\begin{proof}
Realize the independent terms of $y$ on their own
block, using a common coordinate system. All the active flags
have steps in the closed system off this block,
by moving finite approximations as in the proof
of \eqref{arraycutrank}.

Lemma~\ref{digitseparatecontact} gives
$\mathcal Y_s=Z_s(A,C)\boxplus Ky$.
Since evaluation preserves the weight distribution,
\eqref{zgram} and independence give
\[
 \|\mathcal Y\|^2=\langle A,A\rangle+\langle C,C\rangle
                         +K^2|y|^2 .
\]
The interlacing $A_i\ge C_i\ge A_{i+1}$ permits the use
of Theorem~\ref{orderedjet} on $(\lambda_s A,\lambda_s C)$.

In \eqref{independentjetformula}
take $x_v=y$ at the $K$ nodes and $w=\lambda_s K y$.
At $s$ the active part of the test has arrays
$\lambda_s A,\lambda_s C$.
For the active pair alone take $y=0$. Theorem~\ref{orderedjet}
with $(f,g)=(\lambda_s A,\lambda_s C)$ gives the active term
\[
 2\lambda_s\langle A,C\rangle+\int_*G\min(\lambda_s G,u)
 =\lambda_s(\langle A,A\rangle+\langle C,C\rangle)
   -\int_*G(\lambda_sG-u)_+ .
\]
The remaining term in \eqref{independentjetformula} is
$(Ky,\lambda_s Ky)_0=\lambda_s K^2|y|^2$.
Subtracting their sum from $\lambda_s\|\mathcal Y\|^2$
gives \eqref{arraycontactloss}.

The integral vanishes
exactly when $\lambda_s\omega\le1$. For $\omega>0$
use $\lambda_s=1/\omega$ in \eqref{sharedreal} and
$d_s\le a+\sqrt{\omega(\Delta-a^2)}$.
For $\omega=0$ take arbitrarily large coefficients.
\end{proof}

\section{Local rays and their intersection degrees}\label{localrays}
\sectionopening{In this section, we derive the local geometry of Section~\ref{geometry} from
the shifted lengths of Sections~\ref{localmodel}--\ref{locquad}
and the pure lift. Work at an unramified prime
$\mathfrak p$ over $p$. Put $O=\top^\circ$ and
$P_U=U^\circ$, with the length on the $\mathfrak p$
component divided by $f_{\mathfrak p}$ as in
\eqref{fieldweights}. Write $M_s=p^{-s}M$, and let
$\nu(M)=[M:O]-[O:M]$ in this normalization. We
work on one coordinate, so $\nu(O_s)=s$. Here $O_s$
denotes a moving translate $p^{-s}O$. A fixed floor
of precision $s$ from Section~\ref{localmodel} is therefore
written $O_{-s}$ in this section.}

\subsection{Shifts on a component}
\sectionopening{In this subsection, we use the idempotents in \eqref{fieldweights}~(\S\ref{fieldextension}) to compute the lengths of shifts on a single component.}

Apply Corollary~\ref{placeprojection} to the compatible
idempotents in \eqref{fieldweights}, viewed as matrices
in the integral basis over $\Z_p$. The objects on one
component are taken stable under the local integers.
In fact stability under $\mathcal O$ implies this
stability by \eqref{matrixmove} at every floor and
\eqref{completeclength}. To approximate a component
lattice, complete it to a lattice by adjoining the
other unit components, clip between the two scalar
bounds and project back.

The error in $d_1$ tends to
zero by the lattice tails and \eqref{placelength}.
For the interval calculations it therefore suffices
to use bounded intervals $[O_{-a},O_a]$.
Shift the lower and upper bounds together into the
unit lattice, and take a precision large enough to
contain the interval. In the underlying rational
coordinates all shifted pure terms are stable under
$\mathcal O$ since shifts commute with integral maps.
Their meets and sums are stable as well.

The component
projector is given by an integral multiplication matrix
at that precision. It commutes with shifts between
such intervals by using the same representative at
a larger common precision. Thus projected lengths
are independent of the choice of interval and are
unchanged by simultaneous translation. The projected
order and dimensions satisfy the same modular laws
by the direct decomposition. For $s\ge0$,
\begin{equation}\label{componentpure}
 [P_U:p^sP_U]=s r_L(U),\qquad
 P_U\cap p^sO=p^sP_U .
\end{equation}
Indeed the first length is increasing and additive in
$s$ and has value $r_L(U)$ at one by
\eqref{scalarindex} and the component calculation.
The second identity descends from purity before
projection. For nested pure terms the quotient rule
follows by subtraction.

For \(U\) in a power with \(k\) coordinates, the same identities
hold with \(O^k\) in place of \(O\). Indeed the component projector
acts in each block of the integral basis, and
\eqref{scalarindex} applies to \(U\) in that power.
The volume of the shifted unit lattice in this power is \(ks\).
In particular the metric estimates below use one coordinate.
The inclusion \(p^vA\le A\) for \(v\ge0\) follows from
\eqref{completecshift} before applying the component projector.

Let $A\subset P_U$ be an integral image, write $P=P_U$,
and put $D(t)=[P:A+p^tP]$ for $t\ge0$. For $u,a\ge0$,
modularity and translation of the quotient interval give
\[
 \begin{aligned}
 D(u+a)-D(u)
  &=[p^uP:(A\cap p^uP)+p^{u+a}P]\\
  &=[P:(P\cap p^{-u}A)+p^aP].
 \end{aligned}
\]
The intersection in the last line is understood in the
translated interval. It increases with $u$ since
$p^vA\subset A$ for $v\ge0$. Thus $D$ has decreasing
increments, bounded between $0$ and $a\,r_L(U)$.
It is continuous and concave, with $D(0)=0$. Consequently
\[
 D(wa)\le wD(a)\quad(w\ge1),\qquad
 [A:p^mP]=m\,r_L(U)-D(m)\ge m[A:pP]\quad(m\ge1).
\]

\subsection{Segments of lattices}
\sectionopening{In this subsection, we construct the geodesic \eqref{localgeodesic} between two lattices and separate the contribution of their means.}

Use the finite-volume component of Section~\ref{localmodel} with
the normalized length just described. In a bounded interval
of the component one can equivalently use stable subobjects
supported on the component idempotent. Stability and support
are closed conditions in the dimension metric, preserved by
meets and sums. Their suprema are obtained by taking finite
sums with dimensions approaching the supremum of the finite
sum dimensions. Hence these intervals have the completeness
required in Section~\ref{flagcompletion}.

\begin{proposition}\label{intrinsiclocal}
The space
\[
       \mathcal X=\{X\text{ of finite volume}: D(X,O)<\infty\}
\]
with \eqref{energydef} is complete and CAT$(0)$. If
$O_{-R}\le X,Y\le O_R$ with $R>0$, their segment at
$0\le\theta\le1$ is
\begin{equation}\label{localgeodesic}
       Z(\theta)=\bigvee_{|t|\le 2R}
               \big(X_{\theta t}\cap Y_{-(1-\theta)t}\big).
\end{equation}
For arbitrary $X,Y\in\mathcal X$ one has
\begin{equation}\label{localcentering}
 d_1(X,Y)\le D(X,Y),\qquad
 D(X,Y_s)^2=D(X,Y)^2+2s(\nu(Y)-\nu(X))+s^2.
\end{equation}

In particular simultaneous translation gives an isometric
product of the zero-volume space and the real line.
\end{proposition}
\begin{proof}
For bounded $X,Y$ use $A_X(u)=(X_u\cap O_T)+O_{-T}$
and $A_Y$ as in Section~\ref{locquad}, now with the moving
convention for $O_t$. In their joint law of mass $2T$
the increasing weights $a,b$ satisfy $|a-b|\le 2R$,
since $A_X(u)\le A_Y(u+2R)$ and conversely. We have
\[
 \int |a-b|=\int_\R d_1(A_X(u),A_Y(u))\dd u,\qquad
 \frac1{2T}\int(a-b)^2\longrightarrow D(X,Y)^2 .
\]

The first integral divided by $2T$ tends to $d_1(X,Y)$
by removal of clipping on $|u|\le T-R$ and the bound
$2R$ on the remaining integrand of support length at
most $4R$. Thus Cauchy--Schwarz proves the first bound.
The triangle inequality follows from that for flags.
For the second identity, change variables in the two
integrals of \eqref{energydef}. The change in the square
is
\[
 2\int_0^s\big([Y:X_{-u}]-[X:Y_u]\big)\dd u
       =2\int_0^s(\nu(Y)-\nu(X)+u)\dd u .
\]

In \eqref{localgeodesic} the term at $t=0$ contains
$O_{-R}$ and every term lies in $O_R$ by the sign of $t$.
For $t>2R$ the second factor is contained in the first
and decreases, and for $t<-2R$ the analogous statement
holds for the first factor as $t$ decreases. Consequently
the join is unchanged if taken over $\R$.

Let $B$ be the flag of $(1-\theta)a+\theta b$.
We verify that
\[
                B(u)=Z(\theta)_u\qquad (|u|<T-4R).
\]
For finite increasing flags the step is the join of
$A_X(u+\theta t)\cap A_Y(u-(1-\theta)t)$ over all
$t$, by \eqref{gridflag}. Indeed a cell $(a,b)$ with
$(1-\theta)a+\theta b\le u$ occurs for $t=a-b$.
For the actual flags round the two weights upwards
to a mesh $\eta<R$. The formula for the rounded step
contains the unrounded join at $u-\eta$ and is contained
in the one at $u$.

For either unrounded join, $|t|>2R$
is redundant by the same inclusions after common clipping.
For $|t|\le2R$ both arguments are free of clipping.
Thus the bounds are $Z(\theta)_{u-\eta}$ and
$Z(\theta)_u$, at distance $\eta$ in $d_1$. At fixed $T>4R$ each endpoint moves by at most
$\eta\sqrt{2T}$ in flag distance. By the segment comparison
of Lemma~\ref{flagsegmentcomparison}, the same bound holds for
the interpolated flag $B_\eta$ relative to $B$. Thus
\[
 \int_{\mathbb R}d_1(B_\eta(u),B(u))\,\dd u
 \le \sqrt{2T}\,d(B_\eta,B)\le 2T\eta
\]
by \eqref{flaglayerdistance} at mass $2T$. On the interior
interval the preceding bounds also give
$d_1(B_\eta(u),Z(\theta)_u)\le\eta$. Letting $\eta$ tend to
zero proves equality almost everywhere there, hence everywhere
by one-sided continuity.

Both $B$ and $A_{Z(\theta)}$ have weights in $[-T-R,T+R]$.
Each of the two tails outside the interval of agreement
has mass at most $5R$, by the volume of $Z(\theta)_u$
above $O_{-T}$. In the joint law the indicators at every
interior rational threshold agree almost surely. Thus
the weights agree in the interior and can differ by at
most $5R$ on either tail. In particular
\[
             d(B,A_{Z(\theta)})^2\le 250R^3 .
\]
Divide distances by $\sqrt{2T}$ and let $T\to\infty$.
The segment distances and \eqref{flagcn} for these flags
give \eqref{localgeodesic} and the CAT$(0)$ inequality
for bounded lattices.

Finally let $\pi_R X=(X\cap O_R)+O_{-R}$. As in
Section~\ref{locquad}, clipping contracts every directed
integrand and tends to the identity in $d_1$. Fatou's lemma~\cite[2.18]{folland} and the bounded triangle inequality first give
$D(X,Y)\le D(X,O)+D(O,Y)$. Dominated convergence then
gives $D(\pi_R X,\pi_R Y)\to D(X,Y)$. This proves the
triangle inequality and the first bound in
\eqref{localcentering}. The same change of variables
gives the second.

For $t\ge0$
\[
 [X:(\pi_R X)_t]\le [X:O_{R+t}],\qquad
 [\pi_R X:X_t]\le [O_{-R}:X_t].
\]
For the first use $X\cap O_{R+t}\le X_t\cap O_{R+t}$,
and for the second use $X\le X_t$. Integration gives
the tail of \eqref{energydef} for $X,O$ from $R$ onwards.
Thus bounded lattices are dense. A $D$-Cauchy sequence
has a finite-volume limit $X$ in $d_1$. Fatou's lemma
first with $O$ and then with each member fixed gives
$X\in\mathcal X$ and convergence in $D$. The segments
extend by completion using the comparison inequality.
Taking $s=\nu(X)-\nu(Y)$ in \eqref{localcentering}
proves the product assertion.
\end{proof}

\subsection{Geodesic rays from square-integrable flags}

\sectionopening{By \eqref{localraycontract} the lattice map preserves distances on each ray. Proposition~\ref{flaglatticeray} extends this identity to square-integrable flags.}

For a finite flag $x$ put
\[
         M(x)=\bigvee_a (P_{x(a)})_a,\qquad
         \jmath(x)=M(x).
\]
Here $a$ runs through the weights of $x$.

\additionalresult
\begin{proposition}\label{flaglatticeray}
The map $\jmath$ extends uniquely to a contraction from
the square-integrable flags to $\mathcal X$. It commutes
with translations and satisfies
\[
 \nu(\jmath(x))=\operatorname{mean}(x),\qquad
 D(\jmath(tx),\jmath(ux))=|t-u|\,\|x\|\quad(t,u\ge0).
\]
\end{proposition}
\begin{proof}
For finite flags $\nu(M(x))=\operatorname{mean}(x)$
by \eqref{chainint}.
Writing $x\vee y$ for the pointwise join of steps,
we have
\[
 M(x)+M(y)\subset M(x\vee y),\qquad
 [M(x):M(y)]\le\int_{\R}
         \big(r(x(a))-r(x(a)\cap y(a))\big)\dd a.
\]
The inequality follows by subtracting $\nu(M(y))$
and using modularity.

For the two weights $f,g$
in the joint law of $x,y$, replace $y$ by $y+s$,
i.e.\ translate every weight by $s$. We obtain
\begin{equation}\label{localraycontract}
 [M(x):M(y)_s]\le\mathbb E(f-g-s)_+,\qquad
 D(M(x),M(y))^2\le\mathbb E(f-g)^2
\end{equation}
by integrating in both directions. Indeed the first
estimate and \eqref{energydef} give
\[
 D(M(x),M(y))^2
 \le 2\mathbb E\int_0^\infty
       \big((f-g-s)_++(g-f-s)_+\big)\dd s
 =\mathbb E(f-g)^2 .
\]
If $x,y$ use a common chain, the inclusion is equality
at every shift because each join of two steps is
one of them. Hence the second inequality is equality
for any two nonnegative multiples of the same flag.
Proposition~\ref{intrinsiclocal} gives a unique continuous
extension $\jmath$ to all square-integrable flags with values
in $\mathcal X$. It preserves the mean as volume and commutes
with translations. Approximating $x$ by finite flags gives the
distance identity for $tx,ux$.
\end{proof}\endgroup

The extension in Proposition~\ref{flaglatticeray} admits
an order description. The lattice $\jmath(x)$ is the
least finite-volume lattice
containing $(P_{x(a)})_a$ for every $a\in\R$. For a
fixed $a$, clip the weights at $\pm H$ with $H>|a|$
and round down on a finite grid containing $a$ and both
endpoints. This leaves the step at $a$ unchanged and
gives the desired containment by Lemma~\ref{mixedadd}
on passing to the limit in $d_1$. Conversely if $N$
contains all these objects, the image of each such
rounding lies in $N+O_{-H}$. Only the lowest step
requires the added floor.

Let the mesh tend to zero
and $H\to\infty$. Closedness of the order proves
$\jmath(x)\le N$.

For any allowed upper bound \(H\), put \(C=H\cap\jmath(x)\).
It has zero direction by Corollary~\ref{cylinderlength}.
Fix \(n\ge0\). The object \(C+O_{-n}\) is at finite distance
from \(O\), since it lies between \(O_{-n}\) and
\(\jmath(x)+O_{-n}\). In every downward rounding with clipping
height \(B\ge n\), all terms except the lowest are contained in
\(C\), and the lowest lies in \(O_{-n}\).
By closedness of the order, \(\jmath(x)\le C+O_{-n}\).
Separation at all floors gives \(\jmath(x)\le C\le H\). Thus the
least upper bound property for finite flags extends to
the full domain.

For fixed $s$ put $z=y+s$. Clip both flags at $\pm H$ and
round down on the same finite mesh containing the endpoints.
Every retained upper cut other than the bottom one is the
original upper cut at that threshold. Then the join
of the rounded flags is the same rounding of $x\vee z$, since
at every retained threshold both steps come from the same cut.
This join is square integrable, by
\[
 r(x(a)\vee z(a))\le r(x(a))+r(z(a)),\qquad
 1-r(x(a)\vee z(a))\le 1-r(x(a)).
\]
Use the first inequality for the positive tail and the second
for the negative tail. The rounded flags and their join therefore
converge in the flag metric. By \eqref{localcentering} their
images converge in $d_1$, where the sum is continuous.

For two signed generating observations the inclusion
is again equality by \eqref{stepjoins} on each pair
of steps, also after a shift of weights. Here take
finite monotone roundings with steps from the original
flags, then pass to the limit. This proves in particular
\[
 D(\jmath(tA),\jmath(tA^-))=2t\|A\|
\]
for the full observation and its specified opposite.
It supplies the local opposition used in
\eqref{boppone}--\eqref{bopptwo}. The same argument
with two positive observations proves \eqref{obsflat}.
Coordinate permutations preserve every length in
\eqref{energydef}, since they preserve the prime
functional on the generating equations and commute
with the component projections. They act on $\mathcal X$
by completion from the bounded lattices. They therefore act
isometrically, fixing the origin and carrying each
ray to the ray of the transported flag.

\subsection{The limit in the Busemann formula}
\sectionopening{In this subsection, we derive the integral formula \eqref{raydegree} for the Busemann function and extend it to unbounded flags.}

Let $N$ be bounded with $\nu(N)=0$. Fix $h>0$ with
$O_{-h}\subset N\subset O_h$ and put
\[
       c_N(U)=[P_U:p^hN]-h r(U).
\]
This is independent of any increase in $h$, since
$[ (P_U)_h:N]=[P_U:p^hN]$ and the increments above
$h$ are the full pure increments by \eqref{componentpure}.
It vanishes for $U=0,\top$. For any bounded $M$ we have
\begin{equation}\label{energychange}
 \frac{D(M,O)^2-D(M,N)^2}{2}
    =\int_{\R}\big([M_{-s}:O]-[M_{-s}:N]\big)\dd s .
\end{equation}
For positive $s$ this is simultaneous translation
in the first summands of \eqref{energydef}. For
negative $s$ reverse the two lengths using
$[B:C]-[C:B]=\nu(B)-\nu(C)$ and $\nu(N)=0$.

Set $M=M(Tx)$ for finite $x$, write $s=Tu$, and
divide by $T$. Outside the $h/T$ neighborhoods of
the weights, put $U=x(u)$. The terms of $M_{-Tu}$
from lower weights lie in $O_{-h}$, while the
remaining terms contain $(P_U)_h$ and lie in a
larger expansion of $P_U$. In the difference in
\eqref{energychange} the lower terms disappear and
the expansion above $h$ contributes equally to both
lengths. Thus the integrand equals $-c_N(U)$.
Everywhere its absolute value is bounded by
$[O:N]+[N:O]$.

Let $G$ be the sum of the terms of $M_{-Tu}$ of weight above
$u$. Outside the indicated intervals there exists $k\ge h$ with
\[
 (P_U)_h\le G\le(P_U)_k,\qquad
 G\cap B=(P_U)_h\cap B\quad(B=O,N).
\]
Indeed $(P_U)_k\cap O_h=(P_U)_h$ by \eqref{componentpure}.
The lower terms lie in both $B$. Hence
\[
 [M_{-Tu}:B]=[G:B]=[G:(P_U)_h]+[(P_U)_h:B].
\]
Subtracting for $B=O,N$ gives $-c_N(U)$. If there are $q$
distinct weights, the absolute error in the scaled integral is
at most $4qh\,d_1(O,N)/T$ by the directed triangle inequality.

The exceptional intervals have total
length tending to zero, so
\begin{equation}\label{raydegree}
                 b(x,N)=-\int_{\R} c_N(x(u))\dd u .
\end{equation}
Let $L'\subset O$ be a bounded lattice, $h=[O:L']$ and
$N=p^{-h}L'$. Then $\nu(N)=0$ and $N\le O_h$. For $k\ge h$
purity gives
\[
 (P_U)_k\cap N=(P_U)_h\cap N,\qquad
 [(P_U)_k:N]-k r(U)=[P_U:L']-h r(U).
\]
Thus one can use a larger two-sided bound in the proof of
\eqref{raydegree} and still compute $c_N$ at $h$, including
$h=0$.
In particular $L'=L(z,w)$ gives
$h=w(R-\operatorname{mean}(z))$ by \eqref{chainint}.
Translating the weights of $x$ does not change the
integral. This proves \eqref{localdegree} and the
step expression used in \eqref{indexlocal}.

\begin{lemma}\label{unboundeddegree}
For any $N\in\mathcal X$ of volume zero and every
square-integrable flag $x$, \eqref{raydegree} holds
with an absolutely convergent integral and
\[
 c_N(U)=\lim_{h\to\infty}
          \big([(P_U)_h:N]-h r(U)\big).
\]
As before, for arbitrary $x$ evaluate $b$ after subtracting
the mean of $x$. For two such tests $N,N'$ one has
\begin{equation}\label{abslocaldegree}
 \int_{\R}|c_N(x(u))-c_{N'}(x(u))|\dd u
          \le \|x-\operatorname{mean}(x)\|\,D(N,N').
\end{equation}
\end{lemma}
\begin{proof}
The directed length against $N$ is defined by
Lemma~\ref{mixedadd}. Its change on replacing $N$ by
$N'$ is bounded by $d_1(N,N')$, uniformly in $U,h$,
by the directed triangle inequality with a floor and
then passage to the limit. Approximate $N$ by bounded
centered lattices using Proposition~\ref{intrinsiclocal}.
The formula already proved for bounded lattices thus
gives existence of the limit, uniformly in $U$, and
the step formula for finite $x$ by continuity in $N$.

For bounded $N$ with bound $h$, the function $c_N$ is
$h$-Lipschitz for rank distance. Indeed for $U\le V$
the difference of image lengths modulo $p^hN$ is
between zero and $2h(r(V)-r(U))$ by projection from
precision $2h$. Subtract $h(r(V)-r(U))$, and pass
through the meet for arbitrary pairs. Since $c_N$
vanishes at both extremes, \eqref{flaglayerdistance}
proves absolute integrability and the formula by
approximation. Indeed for centered $x,y$ the quadrilateral
inequality at $\jmath(Tx),\jmath(Ty),O,N$ gives
\[
 |b(x,N)-b(y,N)|\le
 D(O,N)\limsup_{T\to\infty}T^{-1}D(\jmath(Tx),\jmath(Ty))
 \le D(O,N)d(x,y).
\]

For \eqref{abslocaldegree} take bounded tests and
a chain $0=U_0<\cdots<U_k=\top$. Write $\Delta_i$
for the difference from $U_{i-1}$ to $U_i$,
$m_i=\Delta_i r$ and $d_i=\Delta_i(c_{N'}-c_N)$.
For every $s\in\R$ we claim
\begin{equation}\label{localchaincontraction}
    \sum_i(d_i-sm_i)_+\le[N:N'_s],\qquad
    \sum_i d_i^2/m_i\le D(N,N')^2 .
\end{equation}
Indeed take $h$ large enough for $N,N'_s$ and
$L=N+N'_s$. Write $l_B(U)=[P_U:p^hB]$. Then
\[
 d_i-sm_i=\Delta_i l_{N'_s}-\Delta_i l_N,
 \qquad \Delta_i l_L\le
       \min(\Delta_i l_N,\Delta_i l_{N'_s}).
\]
The first identity uses $h-s$ in the definition for
$N'$. The second follows by projecting each successive
quotient to the quotient modulo $p^hL$. Hence the sum
of positive parts is at most
$l_{N'_s}(\top)-l_L(\top)=[N:N'_s]$. Integrate this
bound and its reverse for $s\ge0$ as in \eqref{energydef}.

Indeed, for \(P_i=P_{U_i}\), modularity gives
\(\Delta_i l_B=[P_i:P_{i-1}+p^hB]\).
Thus \((d_i-sm_i)_+\le\Delta_i(l_{N'_s}-l_L)\).
Interchanging \(N,N'\) replaces \(d_i\) by \(-d_i\).
Since the chain is strict, \(m_i>0\), and
\[
 2\int_0^\infty\big((d_i-sm_i)_++(-d_i-sm_i)_+\big)\dd s
       =d_i^2/m_i .
\]

For finite $x$ with this chain and descending weights
$a_i$, put $\bar a=\sum_i m_i a_i$. Since $\sum_i d_i=0$,
the difference of the two functions at $x(u)$ is, up to sign,
\[
       \sum_i d_i(\mathbf1_{u\le a_i}-\mathbf1_{u\le\bar a}).
\]
The integral of its absolute value is bounded by
$\sum_i |d_i|\,|a_i-\bar a|$. Cauchy--Schwarz and
\eqref{localchaincontraction} prove the claim. For bounded tests
the rank Lipschitz estimate extends this inequality
to all $x$. Now approximate arbitrary $N,N'$ by bounded
centered tests. The integral estimate gives $L^1$ convergence
for each $x$, and uniform convergence of the functions of
$U$ identifies the limits. The pairing passes to the limit
by its metric bound. The constant is attained with
$x$ centered, $N=\jmath(x)$ and $N'=O$, since the
absolute value of the signed integral is then $\|x\|^2$.
\end{proof}

In particular for arbitrary $L'\subset O$ with
$h=[O:L']<\infty$ and $N=p^{-h}L'\in\mathcal X$,
the inclusion $N\le O_h$ still gives
$(P_U)_k\cap N=(P_U)_h\cap N$ for $k\ge h$.
Thus Lemma~\ref{unboundeddegree} gives
$c_N(U)=[P_U:L']-h r(U)$ also in this case.

\section{A common height and the two residue spaces}\label{commonheight}
\sectionopening{In this section, we give conditions under which the two
residue spaces of Section~\ref{pairedobservations} arise from
a single height. We make the hypotheses on the rational
construction explicit.}

Fix the rational word construction, its designated signed
steps, and all its prime functionals. For this section
suppose that the simultaneous estimate \eqref{entropyheight}
and the hypotheses used to recover the pure lift hold for
these data. We describe the choices over $L$ that suffice
throughout the height argument. In particular no new choice
of a separating functional is made at a prime or after
prescribing a list of interpolation points.

\subsection{Conjugating the integral equations}
\sectionopening{In this subsection, we apply Theorem~\ref{weightedcut} to the conjugates of an integral system over $L$ to obtain a common height inequality.}

Use the pure terms of Lemma~\ref{pureonray} at all
thresholds. In Proposition~\ref{graphatdepth} use the
two-column equality with zero and \eqref{localvol}.
Applying \eqref{preindex} to $C$ and to
$\binom{C}{B}$ in \eqref{rowpresentation} gives the
ranks of both saturated images. Their difference gives
the rank of the constrained output, also for presentations
of intersections. Thus we have the same isometric pure
lift on all powers. For \eqref{coldefect} use
Proposition~\ref{directordered} with \eqref{liftlimit}
and the limiting argument of Proposition~\ref{orderedcols}.
The maximizing weights need not be fixed as the matrix
varies. The lift and the prime functionals are fixed.

Choose the height $h_\Q$ of Proposition~\ref{onedegree}
in the form of Theorem~\ref{weightedcut}, invariant under
the finite box permutations. For a word $U$ over $L$ use
the height
\begin{equation}\label{hregular}
          h_L(U)=\frac1{d^2}\sum_{\sigma\in G}h_\Q(e(\sigma U)).
\end{equation}
This is finite because restriction of scalars takes
words to words. It is additive on products, nonnegative,
and invariant under both the permutation and Galois
actions. For an extended rational word $B_L$ every
summand equals $d h_\Q(B)$, so in particular
the exact step allowance $b(r_L(U))$ is retained.

For an integral matrix $T$ the two local diagrams
of $[T]_\omega$ on $eU$ and $[\sigma T]_\omega$
on $e(\sigma U)$ are isomorphic. Indeed on the
two sides use the matrix of $\sigma$ on each
coordinate. It and its inverse are integral, so
the pure image inclusions are equalities by applying
the inverse. These isomorphisms preserve lengths
and carry the component at $\mathfrak p$ to the
one at $\sigma\mathfrak p$ by conjugation of
the projectors. Consequently
\[
 \frac1{d^2}\sum_{\sigma\in G}
       \mathcal L_\Q([\sigma T]_\omega,e(\sigma U))
 =\sum_{\mathfrak p}
       \frac{\log N\mathfrak p}{d}\ell_{\mathfrak p}(T,U)
 =:\mathcal L_L(T,U)
\]
by \eqref{fieldweights}. The formula includes ramified
terms. All series are finite in value by Section~\ref{degcert}.

Apply \eqref{matrixcut} over $\Q$ to every summand in
\eqref{hregular}, with $T$ of size $c$ by $a$, $n=a+c$
and $M$ the maximum of one and the houses of the entries.
Since $[\sigma T]_\omega$ has entries bounded by $C_L M$
and $r_\Q(e(\sigma TU))=d r_L(TU)$, this gives
\begin{equation}\label{commoncut}
 \begin{split}
 h_L(U\cap\ker T)+h_L(TU)+\mathcal L_L(T,U)
 &\le h_L(U)+r_L(TU)\log M\\
 &\quad+O_L(n\log(2dn)).
 \end{split}
\end{equation}
Here $n\ge1$. In particular the coefficient of $\log M$
is unchanged for both the injective and the noninjective
calculations. The zero flag has steps $0$ and $\top$.
Since $b(0)=b(1)=0$, nonnegativity and the step bound give
\[
 h_L(0^{\oplus n})=h_L(\top^{\oplus n})=0
\]
by additivity.

For a coordinate projection $P$ on a domain of $a$
coefficient copies we need the sharper bound
\begin{equation}\label{fieldprojection}
 h_L(U\cap\ker P)+h_L(PU)+\mathcal L_L(P,U)
                 \le h_L(U).
\end{equation}
Indeed on $e(\sigma U)$ the map is the projection
on the corresponding whole blocks of $d$ coordinates.
The remaining coordinates identify its kernel with
$e(\sigma(U\cap\ker P))$. Apply \eqref{freeprojection}
directly over $\Q$. The indices combine as above.
In particular every cut used in \eqref{bandlower}
can retain its local index with zero error.

For an arbitrary integral $T$ as in \eqref{commoncut}
let $s_j$ count the nonzero entries in output coordinate $j$ and
put $d_L(T)=\sum_j\log(1+d s_j)$. Choose $C_L\ge1$
so that the integer matrices $[\sigma T]_\omega$
admit one integer entry bound $R\le C_L M$.
Every rational coefficient vector in block $j$ has at most $d s_j$
nonzero entries. For each $\sigma$ let $A_{\sigma,i}$
be the sums of absolute values over columns of $[\sigma T]_\omega$.

Apply \eqref{weightedrowcost} to $e(\sigma U)$ and
average. The kernel commutes with restriction of scalars,
so with $\rho=r_L(TU)$ we obtain
\begin{equation}\label{fieldrowcost}
 \begin{aligned}
 &h_L(U\cap\ker T)+h_L(TU)+\mathcal L_L(T,U)-h_L(U)\\
 &\qquad\le\frac1{d^2}\sum_{\sigma\in G}
   \inf_{t>0}\left\{\sum_{i=1}^{dc}\log(1+t A_{\sigma,i})
                                      -d\rho\log t\right\}.
 \end{aligned}
\end{equation}
The same rational height works at every $t$ and every
$\sigma$. Taking $t=1/R$ throughout gives
\begin{equation}\label{sparsefield}
 h_L(U\cap\ker T)+h_L(TU)+\mathcal L_L(T,U)
     \le h_L(U)+\rho\log(C_L M)+d_L(T).
\end{equation}
For $L=\Q$ we may take $C_L=1$.
In particular the error for bounded coordinate supports is
linear in the number of coordinates.

At any selection of unramified residue embeddings,
\eqref{embedloss} gives
\[
 \sum_{\iota}\omega_\iota
     \big(r_L(TU)-r(\iota(T)R_\iota U)\big)
                  \le\mathcal L_L(T,U),
\]
since each component occurs at most $f_{\mathfrak p}$
times. Thus the same height works for every subset,
including those chosen after $T$ and $U$. The full
length also bounds the index in \eqref{indexlocal}.
Together with \eqref{raydegree} this justifies use of
one degree before and after the local correction.

For the correction in \eqref{indexlocal} take
$T=(1,-1)$ and $U=A\times B$. Then
\[
 TU=A+B,\qquad T(U^\circ)=A^\circ+B^\circ,\qquad
 \ell_{\mathfrak p}(T,U)
 =\ell_{\mathfrak p}\big((A+B)^\circ:A^\circ+B^\circ\big).
\]
Thus we retain the full local length in \eqref{commoncut}
before taking any reduction. At an unramified prime the selected
embeddings above $\mathfrak p$ have total weight at most
$\log N\mathfrak p/d$, so the corresponding weighted indices
are bounded by $\mathcal L_L(T,U)$.

Only the finite words are assigned a height here.
Approximations, finite sums and intersections, ordinary
Taylor constraints, and evaluation images of finite
coefficient spaces use this class. Limits of flags
are compared by the metric estimates, without extending
$h_L$ continuously in rank.

\subsection{An expanding map at all infinite places}
\sectionopening{In this subsection, we deduce a lower bound for the height of an image from \eqref{commoncut} and uniform expansion at every infinite place.}

\begin{lemma}\label{archexpansion}
Suppose \eqref{commoncut} and the scalar index formula
hold for the word model over $L$. Let $T$ be an integral
$c$ by $a$ matrix, $a\ge1$, $n=a+c$, with
\[
 \|\sigma(T)v\|_2\ge m_0\|v\|_2,\qquad m_0>0
\]
at every embedding, on the full coefficient space.
For any word $V$ in $a$ copies,
\[
 h_L(TV)\ge h_L(V)+r_L(V)\log m_0
       -\mathcal L_L(T,V)-O_L(n\log(2dn)).
\]
\end{lemma}
\begin{proof}
Fix an algebraic left inverse $C_0$ over $L$ by
inverting a nonsingular minor. At each embedding
let $C_\sigma$ be the inverse on the image of
$\sigma(T)$ extended by zero on its orthogonal
complement. Its operator norm is at most $1/m_0$,
and conjugate embeddings give conjugate matrices.
All left inverses over $L$ have the form
\[
 C=C_0+B(I-TC_0).
\]
Indeed a left inverse substituted for $B$ gives
itself, and every displayed matrix is a left inverse.
Use the same formula at each embedding with
$B_\sigma=C_\sigma$.

In an integral basis the
diagonal image of $L$ is dense in the product over
the infinite places, with one complex place per
conjugate pair. This follows from the real linear
isomorphism given by the basis and density of
$\Q^d$ in $\R^d$. Approximate all the $B_\sigma$
simultaneously, so that $\|\sigma(C)\|\le2/m_0$.

Choose an integer $q\ge m_0$ clearing denominators
and write $D=qC$. For each local component the
successive inclusions are
\[
 qV^\circ=DT(V^\circ)\subset D((TV)^\circ)
                                      \subset V^\circ .
\]
On $(TV)^\circ$ we have $TD=qI$ by the restricted
inverse image rule applied to $\ker(TD-qI)$.
Thus the closed kernel of $D$ on this object is zero,
since multiplication by $q$ is injective there.
Apply \eqref{closedexact} to $D$ on $(TV)^\circ$
with denominator $T(V^\circ)$. The first quotient
in the displayed chain therefore has length
$\ell_{\mathfrak p}(T,V)$, even when $q$ is a nonunit.

The second quotient has length
$\ell_{\mathfrak p}(D,TV)$. Thus
\[
 \mathcal L_L(D,TV)+\mathcal L_L(T,V)=r_L(V)\log q.
\]
Here the scalar index includes all ramified places.
Apply \eqref{commoncut} to $D$ on $TV$ with
$M=2q/m_0$. Its image is $V$ and its kernel there
is zero. With $\rho=r_L(V)$ this gives
\begin{align*}
 h_L(V)+\rho\log q-\mathcal L_L(T,V)
   &= h_L(V)+\mathcal L_L(D,TV)\\
   &\le h_L(TV)+\rho\log(2q/m_0)+O_L(n\log(2dn)).
\end{align*}
Cancel $\rho\log q$ and use $\rho\log 2\le a\log 2$.
\end{proof}
For instance $T=bI$ with $b$ a positive integer has
$m_0=b$, $TV=V$ and $\mathcal L_L(T,V)=\rho\log b$.

The expansion and the local index cancel. An integral
left inverse at every finite place instead forces
$T(V^\circ)=(TV)^\circ$, giving \eqref{lowexp} with
the stated allowance. For multiplication by $X-r$
one can also use the explicit matrix after
\eqref{matrixcut}.

\subsection{Testing a kernel at two precisions}
\sectionopening{In this subsection, we justify two uses of integral kernels in
\eqref{indexgain} and \eqref{relativeh}~(\S\ref{blocks}). It suffices to
work over $\Q$ after restriction of scalars, at each
rational prime $p$ before separating the components.
All the multipliers $r+j,M$ in those calculations are
rational integers. Write $U_m$ for the pure term of a
word $U$ at precision $m$, write $|\,\cdot\,|_p$ for
length, and denote truncation by $\pi_{ms}$ for $m\ge s$.}

\begin{lemma}\label{twoprecisionkernel}
For an integral matrix $T$ on $U$ put $K=U\cap\ker T$,
$R_m=\ker(T|_{U_m})$ and
$d_m(T,U)=m r(TU)-|TU_m|_p$, with $d_0=0$.
Then for integers $0\le s\le m$, with the depth-zero
quotient taken to be zero,
\begin{equation}\label{exactkernelgap}
 K_s\subseteq\pi_{ms}R_m,\qquad
 |\pi_{ms}R_m|_p-|K_s|_p=d_m(T,U)-d_{m-s}(T,U).
\end{equation}
In particular the excess tends to zero at each fixed $s$.
\end{lemma}
\begin{proof}
Purity gives $|R_m|_p=m r(K)+d_m(T,U)$ and the
inclusion. The part of $R_m$ killed by truncation
is the translate by $p^s$ of $R_{m-s}$, since the
corresponding assertion holds on $U_m$ and the
translation intertwines the two integral maps.
Subtract lengths to obtain \eqref{exactkernelgap}.
The saturation of $TU^\circ$ is $(TU)^\circ$, so
\eqref{incsat} gives $d_m(T,U)=o(m)$. Moreover
$d_m(T,U)$ is concave and nonnegative, hence nondecreasing,
and $d_0(T,U)=0$. Consequently
\[
 0\le d_m(T,U)-d_{m-s}(T,U)
 \le\frac{s}{m}d_m(T,U)\longrightarrow0
 \qquad(m\to\infty,\ s\ \text{fixed}).
\]
\end{proof}

\begin{proposition}\label{twoprecisionuses}
The pure word model gives the index lower bounds used in
\eqref{indexgain} and \eqref{relativeh} by finite truncations.
\end{proposition}
\begin{proof}
First use $V\subset V'$ in the relaxation of one node
and $T=T_r$. Set $s=\operatorname{ord}_p(r+j)$, ignoring
$s=0$. Since $TV=TV'$, at precision $m\ge s$,
\[
 d_m(T,V)-d_m(T,V')
 =|V'_m|_p-|V_m+\ker(T|_{V'_m})|_p .
\]
For $K=V'\cap\ker T$, the integral quotient map
$D_r$ followed by multiplication by $X+j$ takes $K$
into $V$. The other summand $-(r+j)JD_r$ vanishes
at precision $s$. Thus $K_s\subset V_s$ by the pure
image inclusion. Truncate the displayed quotient to
precision $s$ and use \eqref{exactkernelgap}. This gives
\[
 d_m(T,V)-d_m(T,V')
 \ge s(r(V')-r(V))-d_m(T,V')+d_{m-s}(T,V').
\]
Letting $m$ increase proves the required lower bound.

For the relative estimate we now take $V'\subseteq V$.
Set $Y=DV$, $Y'=DV'$,
$B(x,y)=Dx-My$ on $V\oplus Y'$ and $P(x,y)=x$
on its kernel $K$. Take $s=\operatorname{ord}_p M>0$.
Since $PK=V'$ and $DPK_s=0$, the image $PK_s$ lies in
$\ker(D_s|_{V'_s})$. Subtracting its length from
$s\,r(V')$ gives
\[
 d_s(P,K)\ge |DV'_s|_p .
\]
For $m\ge s$ restrict the quotient of $Y_m$ by the
image of $B$ to $Y'_m$ and truncate. With
$J_m=Y'_m\cap B(V_m\oplus Y'_m)$ this gives
\[
 d_m(B,V\oplus Y')\ge s r(Y')-|\pi_{ms}J_m|_p .
\]
Apply the lemma to $C(x,y,z)=Dx-My-z$ on
$U=V\oplus Y'\oplus Y'$. Its kernel at precision
$m$ projects onto $J_m$ in the last coordinate.

In the rational kernel the first coordinate lies
in $V'$ by injectivity of $D$. Thus at precision
$s$ the last projection of the pure kernel lies in
$DV'_s$, and
\[
 |\pi_{ms}J_m|_p\le |DV'_s|_p+d_m(C,U)-d_{m-s}(C,U).
\]
Pass to the limit and add the estimate for $P$.
The sum of the two local indices is at least $s r(V')$.
In both arguments sum with weights $\log p$ after
taking the local limit. Apply the result to each
conjugate in \eqref{hregular}, using
$r_\Q(eV')=d r_L(V')$. This gives exactly the terms
in $\log(r+j)$ and $\log M$, with ramification included.
\end{proof}

\proofstep{Reduction of an index to a pair of subspaces}
We give another calculation once the pure lift of $S$
has been constructed. It separates the part of the index
which requires arbitrarily deep quotients from a part of
bounded depth. For an integral matrix $T$ let $K$ be its
full rational kernel. Work over $\Q$ and write $V_j$ for
the image of $V^\circ$ modulo $p^j$ as in
Lemma~\ref{twoprecisionkernel}. Put
\[
 b_{p,j}(S,K)=|S_j\cap K_j|_p-jr(S\cap K),\qquad
 b_{p,0}=0 .
\]
Thus $b_{p,j}$ is the defect at depth $j$ of addition
on $S\times K$, by the dimension formula in both
models. In particular it increases to the index of
that addition.

Use Smith reduction~\cite[Theorem~2.1(4)]{stanley} to write $T$
as projection $\pi$ onto the nonzero Smith coordinates,
followed by $\Delta=\operatorname{diag}(a_1,\ldots,a_l)$
and adjoining zero coefficient vectors, with positive
$a_1\mid\cdots\mid a_l$.
These changes and their inverses act on the pure objects
and all their quotients. The case $T=0$ is immediate.
Otherwise put
\[
 H=\pi S,\qquad e_p=\operatorname{ord}_p a_l,\qquad
 C_p(S)=|H_{e_p}\cap\ker\Delta_{e_p}|_p ,
\]
with $C_p(S)=0$ for $e_p=0$.

The subscript on a
matrix denotes its action in the quotient.

\additionalresult
\begin{lemma}\label{smithdepthcomparison}
For $T\ne0$ and $m\ge e_p$,
\begin{equation}\label{kerneldepth}
 b_{p,m-e_p}(S,K)+C_p(S)
   \le d_m(T,S)\le b_{p,m}(S,K)+C_p(S).
\end{equation}
\end{lemma}
\begin{proof}
Set $A_m=\pi S_m\subseteq H_m$. Since
$\ker\pi_m=K_m$, rank-nullity gives
\[
 \begin{aligned}
 |H_m|_p-|A_m|_p&=b_{p,m}(S,K),\\
 d_m(T,S)&=b_{p,m}(S,K)+|A_m\cap\ker\Delta_m|_p .
 \end{aligned}
\]
Write $e=e_p$.

The kernel of $\Delta_m$ lies in the
last $e$ levels of the full power, since multiplication
by $p^e$ factors through $\Delta$ over $\Z_p$. Purity
identifies these levels of $H_m$ with $H_e$ by
multiplication by $p^{m-e}$. Consequently
$J=H_m\cap\ker\Delta_m$ has length $C_p(S)$, proving
the upper bound. Under truncation to $m-e$ the images
of $H_m$ and $A_m+J$ are $H_{m-e}$ and $A_{m-e}$.
Hence
\[
 b_{p,m-e}(S,K)\le |H_m|_p-|A_m+J|_p
   =b_{p,m}(S,K)-C_p(S)+|A_m\cap J|_p .
\]

This proves the lower bound. At $m=e=0$ both defects
and the correction are zero by convention.
\end{proof}\endgroup

For $T=(p^e,0)$ and the
line spanned by $(p^b,1)$ in a two-coordinate power,
$d_m=\min(m,b+e)$, $b_{p,j}=\min(j,b)$ and $C_p=e$.
Thus even for $m=e$ and $b,e>0$ one cannot replace
$m-e$ in the lower bound by $m-e+1$.

At fixed $p$, put $D_p(T,S)=\sup_m d_m(T,S)$.
By \eqref{exactkernelgap} the defects $d_m(T,S)$ are
nondecreasing in $m$, so the supremum is unchanged by
restricting to $m\ge e_p$. In Lemma~\ref{smithdepthcomparison},
$m-e_p$ then runs through all nonnegative integers. Thus
\begin{equation}\label{kernelindex}
 D_p(T,S)=\sup_j b_{p,j}(S,K)+C_p(S),\qquad
 0\le C_p(S)\le\sum_{i=1}^l\operatorname{ord}_p a_i .
\end{equation}
The last bound is the length of the full diagonal
kernel. Thus the correction has total weight at most
$\log(a_1\cdots a_l)$. In fact, with $\delta$ the
rational rank distance,
\[
 \sum_p(\log p)|C_p(S)-C_p(S')|
                      \le (\log a_l)\delta(S,S').
\]
Intersecting with a fixed kernel contracts length
distance.

The length distance at precision $e_p$ of
the two pure projections is at most
$e_p\delta(\pi S,\pi S')$, by including the reduction of $(\pi S\cap\pi S')^\circ$
in both reduced pure targets. Apply contraction
under $\pi$ and sum. This argument controls only the
Smith correction. The first term of \eqref{kernelindex}
retains the full difference between intersecting the
reductions and reducing the rational intersection.

For the evaluation $T_r$ of \eqref{indexgain}, the
constant coefficient gives an integral right inverse,
also after restriction of scalars. All $C_p$ vanish.
Write $S$ for the restriction of scalars of $W_e$ and
$S'$ for that of $W_{e-1}$. Since $r$ differs from
all prescribed nodes in characteristic zero, division
by $X-r$ gives $S\cap K=(X-r)S'$. Thus in rational
rank units the full index at $p$ is
\begin{equation}\label{evalkernelindex}
 \sup_{j\ge1}\big\{
 |S_j\cap\ker (T_r)_j|_p-j\operatorname{rk}(S')\big\}.
\end{equation}
The kernel in the quotient equals $K_j$ by the right
inverse, even if $r$ reduces to a prescribed node.
All summands in braces are nonnegative and increasing
in $j$. This calculation requires no division by the
difference of two nodes in a residue ring. Use
\eqref{fieldweights} for the normalization over $L$.

\proofstep{A finite depth for the full index contribution}
For the lower bound in \eqref{indexgain} even the
supremum in \eqref{evalkernelindex} can be avoided.
Fix any order of the $2KR$ linear factors of $P_*$
in that argument. Let $V_i$ be the restrictions of
scalars of the successive spaces $V_e(P)$, starting
with $V_0=S$ and ending with the restriction of
$\mathcal A_e$. Write $\delta_i=r_\Q(V_i)-r_\Q(V_{i-1})$.

If factor $i$ is $X+j_i$, put
\[
 s_{p,i}=\operatorname{ord}_p(r+j_i),\qquad
 M_p=\sum_i s_{p,i}=\operatorname{ord}_p P_*(r).
\]
In the first comparison of Proposition~\ref{twoprecisionuses}
cancel $d_m(T_r,V_i)$ before passing to the limit. This gives
\[
 d_m(T_r,V_{i-1})\ge s_{p,i}\delta_i+
                d_{m-s_{p,i}}(T_r,V_i)
                    \qquad (m\ge s_{p,i}).
\]
For $s_{p,i}=0$ use inclusion of the images and equality
of their rational ranks. Start at $m=M_p$ and subtract
$s_{p,i}$ at each step.

Since $d_0=0$ we get
\begin{align}
 \mathcal L(T_r,W_e)
 &\ge\frac1d\sum_{p\mid P_*(r)}(\log p)d_{M_p}(T_r,S)
 \ge\frac1d\sum_i\delta_i\log(r+j_i)\notag\\
 &\ge (\operatorname{rk}\mathcal A_e-d_e)\log r .
                                                    \label{finiteevalgain}
\end{align}
Here $d=[L:\Q]$. The same depths work for all
$1\le e\le2R'$ and all conjugates. Thus one may keep
only this finite part of the index in the height
comparison. The set of its primes is determined by
$r,K,R$ and is independent of the sampling condition.

Indeed, in the integral basis $\omega$, each $\tau\in G$ acts
on coefficients by a matrix $U_\tau\in{\rm GL}_d(\Z)$.
On a list of length $a$ write $U_{\tau,a}=I_a\otimes U_\tau$.
For a word $U$ over $L$ and an integral evaluation
matrix $T$ of size $b\times a$ one has
\[
 [\tau T]_\omega U_{\tau,a}=U_{\tau,b}[T]_\omega .
\]
The pure image inclusions for $U_{\tau,a}$ and its
inverse identify the two pure sources, and $U_{\tau,b}$
identifies their actual images at every depth. Hence
\[
 d_m([\tau T]_\omega,e(\tau U))=d_m([T]_\omega,eU),
 \qquad
 \frac1{d^2}\sum_{\tau\in G}d_m([\tau T]_\omega,e(\tau U))
 =\frac1d d_m([T]_\omega,eU).
\]
Here $U=W_e$ in \eqref{finiteevalgain}.
This holds also at ramified rational primes.

\proofstep{The index contribution at each Taylor order}
We specify how much of this bound is already
available at a smaller precision. All ranks in the
next calculation are over $\Q$ after restriction of
scalars. Put $\rho=d\rho_e$, and for $0\le h\le 2R$
let $L_{j,h}$ be the image modulo $(X+j)^h$ of
\[
        \sum_{a=0}^{h-1}(X+j)^a W_e .
\]
The summands have independent coefficients in $W_e$.
Write $\ell_{j,h}=r_\Q(L_{j,h})$, with $\ell_{j,0}=0$,
and define
\[
 c_{j,h}=\rho-\ell_{j,h}+\ell_{j,h-1}
                          \quad(1\le h\le 2R).
\]

For $P=\prod_j(X+j)^{b_j}$ dividing $P_*$ we have
\begin{equation}\label{jetlayerranks}
 r_\Q(V_e(P))-r_\Q(W_e)
     =\sum_j\sum_{h=1}^{b_j} c_{j,h},
 \qquad \rho\ge c_{j,1}\ge\cdots\ge c_{j,2R}\ge0 .
\end{equation}
Indeed put $b=\deg P$. The space $M_{e+b}$ from
\eqref{finitepieces} has rational rank
$r_\Q(W_e)+b\rho$ by the division argument preceding
\eqref{finitepreimage}. Its simultaneous image modulo
the factors $(X+j)^{b_j}$ is exactly $\prod_j L_{j,b_j}$.

For the reverse inclusion multiply each generator
by a scalar polynomial of degree less than $b$ with
the specified multiplier at its own node and zero
at the other nodes, by the Chinese remainder theorem.
The kernel is $P V_e(P)$ by saturation and
$M_{e+b}=\mathcal A_{e+b}\cap W_{e+b}$. The case
$b=0$ is immediate.

Subtraction gives the equality.
The increments are nonnegative by inclusion of the
successive $V_e(P)$. Truncation from $h$ to $h-1$
on $L_{j,h}$ is onto, and multiplication by $X+j$
embeds its kernel in that of the next truncation.
Thus $\ell_{j,h}-\ell_{j,h-1}$ increases with $h$.
All these operations are in characteristic zero.

The increment at each node also has a formula in terms
of the original jet conditions. In field rank units it is
\[
 \frac1d\sum_{h=1}^{2R}c_{j,h}
 = R\rho_e-I_{-j}(\mathcal A,z_j).
\]
Indeed take $m=e+2R'$. The simultaneous jet map on
$\mathcal A_m$ of order $2R$ at every node has kernel
$P_*\mathcal A_e$ and image of rank $2R'\rho_e$,
by the constant increments from length $e$ onwards.
Its image is therefore the product of the full jet spaces, as their ranks sum to
$2R'\rho_e$ by Lemma~\ref{jointjetconditions} and its proof.
Imposing the original coefficient conditions gives
\[
 \operatorname{jet}(\mathcal A_m\cap W_m)
 =\prod_j\big(J_{-j}(2R)\cap W_R(z_j)\big).
\]
On the left $\mathcal A_m\cap W_m=M_m$.
Its projection to the $j$th factor is $L_{j,2R}$
after restriction of scalars, since the multipliers
of degree at most $2R'$ contain all powers
$(X+j)^a$ for $0\le a<2R$. Hence
$\ell_{j,2R}/d=R\rho_e+I_{-j}(\mathcal A,z_j)$,
as claimed.

Now set $s_j=\operatorname{ord}_p(r+j)$. Form a list
$\gamma_1\ge\cdots\ge\gamma_{M_p}$ by taking each
$c_{j,h}$ exactly $s_j$ times. Then
\begin{equation}\label{jetlayerbound}
       d_m(T_r,S)\ge\sum_{a=1}^{\min(m,M_p)}\gamma_a
                                      \qquad(m\ge0).
\end{equation}
In fact insert the factors in decreasing order of
$c_{j,h}$, resolving ties at one node by increasing
$h$. This is an admissible order by \eqref{jetlayerranks}.
At a step $V\subset V'$ with factor $X+j$ and
increment $c_{j,h}$ the two precision comparison gives
\[
 d_m(T_r,V)\ge\min(m,s_j)c_{j,h}
                       +d_{(m-s_j)_+}(T_r,V').
\]

For $0<m<s_j$ repeat the truncation argument with
$m$ in place of $s_j$, since the kernel inclusion
at precision $s_j$ implies the one at $m$.
Iterate and discard the last nonnegative term.
This proves \eqref{jetlayerbound}. No other order
in this argument gives a larger bound, since the
entries counted in any order are an initial segment
of a permutation of the same list.

In particular only the positive entries need be
counted for the entire lower estimate. With
$b_j^+=\#\{h:c_{j,h}>0\}$, precision
$\sum_j s_j b_j^+$ suffices at $p$. The same order
of factors works at every prime and
\[
 \mathcal L(T_r,W_e)\ge
 \frac1d\sum_j(2R\rho-\ell_{j,2R})\log(r+j).
\]
Thus the coefficient of $\log r$ in the lower
bound \eqref{finiteevalgain} is the sum of the
individual jet deficiencies divided by $d$.

For a scalar example over $\Q$ prescribe initial zeros
of integral orders $0\le b_j\le 2R$ with $\sum_j b_j<2KR$,
and no further constraints. At $e=1+\sum_j b_j$ the primitive
generator is $\prod_j(X+j)^{b_j}$. At node $j$ the first
$b_j$ entries $c_{j,h}$ equal one and the others vanish.
Evaluation generates $p^{\sum_j s_j b_j}\Z_p$ locally, so
\[
 d_m=\min\Big\{m,\sum_j s_j b_j\Big\}
\]
and \eqref{jetlayerbound} is equality at every precision.
It can be strict with two coefficient coordinates.

Take $K=3$, $R=1$, $e=2$ and require the first
component to vanish at zero and the second at $-2$.
At $r=p=2$ the integral image is
$2\Z_2\oplus4\Z_2$. In ordinary dimensions the two
nodes contribute one positive increment each, both
equal to one. Thus the bound at $m=1$ is one, while
the actual deficit is two.

\proofstep{The two relative indices at finite depth}
Return to \eqref{relativeh} and use $Y=DV$, $Y'=DV'$,
$B(x,y)=Dx-My$ on $V\oplus Y'$, $K=\ker B$ on this
domain and $P(x,y)=x$ on $K$. In the notation of
Theorem~\ref{relativeshear} the extra index on taking
$U=Y'$ is nonnegative. We identify it in the calculation
with $B,P$ and specify depths for both maps.

Work first after restriction of scalars at $p$.
Let $e$ be the largest valuation of a Smith factor of
$D$ on the full domain and $s=\operatorname{ord}_p M$.
Suppress the restriction of scalars and put
\[
 A=D V^\circ,\qquad A'=D(V')^\circ,\qquad
 J_p^{\rm rel}=[Y^\circ:A+(Y')^\circ]_p .
\]
Since $D$ is injective, $A\cap(Y')^\circ=A'$ by
the pure inverse image rule. We claim
\begin{align}
 d_e(B,V\oplus Y')&=J_p^{\rm rel}+d_s(D,V'),\notag\\
 d_s(P,K)&=s r(V')-d_s(D,V'),\notag\\
 J_p^{\rm rel}&=d_e(D,V)-d_e(D,V')\ge0 .\label{relativefinite}
\end{align}
In fact $p^eY^\circ\subseteq A$.

To see this use a
left inverse of $D$ multiplied by $p^e$, integral
at $p$ by Smith reduction. It carries $Y^\circ$ into
$V^\circ$. Similarly $p^e(Y')^\circ\subseteq A'$.
In particular the indices of $B,D$ in
\eqref{relativefinite} are exhausted at depth $e$.
The image of $B$ is $A+p^s(Y')^\circ$. Insert
$A+(Y')^\circ$ in the index of this image. The
remaining quotient has length
\[
 [(Y')^\circ:A'+p^s(Y')^\circ]_p=d_s(D,V').
\]
Inserting the same intermediate term in $[Y^\circ:A]_p$
gives the last line of \eqref{relativefinite}.

Since $D$ is injective, the rational kernel defining $K$ is
unchanged on replacing $V$ by $V'$. At depth $n\ge s$ the
first projection of the solution space on $V'_n\times Y'_n$
is
\[
 \{x\in V'_n:Dx\in p^sY'_n\}
   =(\pi_{ns}|_{V'_n})^{-1}\ker(D_s|_{V'_s}).
\]
Here $MY'_n=p^sY'_n$ and purity gives
$\ker(\pi_{ns}|_{Y'_n})=p^sY'_n$.
Put $U=V'\oplus Y'$ and $R_n=\ker(B|_{U_n})$.
The first projection of $\pi_{ns}R_n$ is
$\ker(D_s|_{V'_s})$ by surjectivity of $V'_n\to V'_s$.
By \eqref{exactkernelgap} and contraction under projection,
\[
 0\le |\ker(D_s|_{V'_s})|_p-|PK_s|_p
 \le d_n(B,U)-d_{n-s}(B,U)=0\qquad(n\ge2s).
\]
Indeed $B(U^\circ)=A'+p^s(Y')^\circ$, whence
$d_j(B,U)=d_s(D,V')$ for $j\ge s$.
Faithfulness now gives $PK_s=\ker(D_s|_{V'_s})$.
The integral map
$x\mapsto(Mx,Dx)$ takes $(V')^\circ$ into $K^\circ$,
so $PK^\circ$ contains $M(V')^\circ=p^s(V')^\circ$.
Consequently
\[
 [(V')^\circ:PK^\circ]_p=d_s(P,K)
   =|DV'_s|_p=s\,r(V')-d_s(D,V').
\]
The formula holds also at $s=0$.
Summing with \eqref{fieldweights} gives
\begin{align*}
 \mathcal L_L(B,V\oplus Y')+\mathcal L_L(P,K)
 &=r_L(V')\log M+\mathcal L_L(D,V)-\mathcal L_L(D,V')\\
 &\ge r_L(V')\log M .
\end{align*}
Only primes dividing $M$ or one fixed nonzero
full column minor of the restricted matrix are needed. Any common
upper bound on the two depths suffices.

\additionalresult
\begin{lemma}[Determinant and integral inverse bound]\label{relativebandmatrix}
Let $D$ be the matrix of the map $(f,(c_{vi}))\mapsto
D_0 f+\sum_{v,i} c_{vi}\,l_v^i m_v^{3s_v-i}
\prod_{w\ne v}l_w^{3s_w}$ used just after \eqref{bandupper}. Write $[v,w]$ for the determinant of the two coefficient
vectors of $l_v,l_w$. Then, up to a unit of $\mathcal O_L$,
\begin{equation}\label{banddeterminant}
        \det D=\prod_{v<w}[v,w]^{5s_vs_w}.
\end{equation}
At a finite place let $b_{vw}=\operatorname{ord}_{\mathfrak p}
[v,w]$. A sufficient depth for the matrix at this place,
in uniformizer units, is
\begin{equation}\label{bandinverseorder}
 E_{\mathfrak p}=\max_v\left(
  3\sum_{w\ne v}s_w b_{vw}
           +(s_v-1)\max_{w\ne v} b_{vw}\right),
\end{equation}
where an empty maximum in the parentheses is zero.

\end{lemma}
\begin{proof}
To compute the determinant take the first $s_v$ coefficients
in $l_v,m_v$ at each point. As remaining coordinates use
the quotient left by successive divisions by $l_v^{s_v}$
in the chosen order. A single division retaining the
first $s_v$ coefficients is unimodular, by the change
of variables to $l_v,m_v$.

In these successive division
coordinates the jets of the original form have a block
triangular matrix. At $v$ its diagonal block is truncated
multiplication by $\prod_{w<v}l_w^{s_w}$ in the chart
$m_v=1$. The constant coefficient of $l_w$ in this chart
is $[v,w]$ up to a unit. Thus the change from the
successive remainders to the original jets has determinant
$\prod_{v<w}[v,w]^{s_vs_w}$ up to a unit.

On the columns of $D$ the jets at $v$ vanish except on
its own $c_{vi}$ columns, where the diagonal multiplier
is $\prod_{w\ne v}l_w^{3s_w}$ in the same chart.
The quotient on the $D_0 f$ columns is $f$ itself.
Thus the combined determinant has exponent $6s_vs_w$
on the pair $v,w$. Cancel the first determinant to
obtain \eqref{banddeterminant}.

For the inverse write $l_w=A_{vw}+B_{vw}l_v$ in this
chart. The coefficient of order $j$ in
$l_w^{-3s_w}$ is
\[
 (-1)^j\binom{3s_w+j-1}{j} B_{vw}^j A_{vw}^{-3s_w-j}.
\]
In a term of total order less than $s_v$ the additional
denominator has order at most $(s_v-1)\max_{w\ne v}b_{vw}$.
Thus multiplication by the uniformizer to the power
$E_{\mathfrak p}$ clears every recovered $c_{vi}$.
Subtract these columns. The remaining division by $D_0$
is integral by the successive divisions above.
This proves \eqref{bandinverseorder}.
\end{proof}\endgroup

By Lemma~\ref{relativebandmatrix}, over a rational
prime $p$ one can use
$\max_{\mathfrak p\mid p}\lceil E_{\mathfrak p}/
\operatorname{ord}_{\mathfrak p}p\rceil$
in place of $e$ in \eqref{relativefinite}.
The same depths work at every level of the chain
in \eqref{sandwichsteps}.

\subsection{Choosing several lifts at one finite precision}
\sectionopening{In this subsection, we use Newton interpolation to choose several lifts at one precision subject to the joint bound \eqref{jointliftloss}.}

Let $\mathcal B$ be the integral interpolation over $L$
of word flags of total range $R\ge1$, and work at an
unramified place. In this paragraph integrate over
$-R<b\le R$. Put $A=\mathcal B(b)$, $\rho_b=\rho(A)$,
$C(b)=(R_\iota A)^s$ with reduction degree by degree,
and
\[
 D_*=\int D(A)\,db,\qquad
 D_{*,j}=\int D_j(C(b))\,db,\qquad
 \mu_*=\int\rho_b\,db\le2R .
\]
Fix a finite list of distinct affine residue points $v$ in
the selected component, with lifts $u_v\in\mathcal O_L$.
Choose positive integers $h_v,a_v$ independently at these points.
All lengths below are taken in this same component.

Write $H=\sum_v h_v$, $m=2R+H$. We refine
Lemma~\ref{newton} by keeping the orders of the
individual Newton coefficients. Put
\begin{align*}
 w_j&=j+\operatorname{ord}_p(j!),&
 \bar w_v&=\frac1{h_v}\sum_{j<h_v}\min(a_v,w_j),\\
 k_v(t)&=\#\{0\le j<h_v:w_j+\lfloor a_vt\rfloor<a_v\},&
 H(t)&=\sum_v k_v(t)\qquad(0\le t<1).
\end{align*}
In particular $\bar w_v\le p(h_v-1)/(2(p-1))$ by
the factorial valuation formula.
Denote by $\Lambda_{s,m}$ the quantity in \eqref{loss}
using just length $m$ in place of the infimum.

\begin{lemma}\label{jointnewton}
There are choices $s_v=u_v+pi_v$, $0\le i_v<h_v$,
one lift for all steps at each point, such that
\begin{equation}\label{jointliftloss}
 \int_0^1 D_{*,m-H(t)}\,dt+\sum_v\frac{h_v}{a_v}
       \big(\Lambda_{s_v,m}(a_v)-\bar w_v\mu_*\big)_+
       \le D_* .
\end{equation}
\end{lemma}
\begin{proof}
Fix a step and a point $v$. Abbreviate $h=h_v$,
$a=a_v$ and use $T=X-u_v$. Divide by
$\prod_{i<h}(T-pi)$ as in Lemma~\ref{newton}.
Express the remainder in the monic basis
\[
             N_j(T)=\prod_{i<j}(T-pi),\quad 0\le j<h .
\]

This is an integral triangular change, the identity
modulo $p$. The first $k$ new coefficients of the
remainder therefore reduce to the $k$ Taylor functionals
of the original polynomial for every $1\le k\le h$.
Write their reduced image rank on $A_m$ as
$k\rho_b-o_{v,m}(k)$. Here $o_{v,m}(k)$ is the
loss of Lemma~\ref{finitejetlosses} at length $k$.

Let $L$ be the joint image of the integral coefficient
map in this basis. The evaluation matrix is
\[
       (N_j(pi))_{i,j<h}
          =\left(\binom{i}{j}\right)_{i,j<h}
                    \operatorname{diag}(p^j j!)_{j<h}.
\]
All coordinate images are first measured in the same
ambient unit lattice modulo $p^a$. This computes their
lengths in the respective pure targets $P_i$, since
$P_i\cap p^a O=p^a P_i$ by \eqref{componentpure}.
The triangular change of output coordinates acts on
the ambient power. It need not preserve $\prod_i P_i$.

The first matrix is unimodular. Thus the length of the
joint image modulo $p^a$ is the length of $L$ with
respective output precisions $b_j=(a-w_j)_+$. Indeed
the unit factors act invertibly and multiplication by
$p^{w_j}$ identifies the quotient of length $b_j$ with
the corresponding final layers for $w_j<a$.

For $0\le i\le a$ denote by $L(i)$ the image with
precisions $\min(i,b_j)$. Projection from $L(i+1)$
to $L(i)$ is onto. Its kernel contains the image
of $p^i L$ at the higher precisions. This image is
zero in positions $b_j\le i$ and on the remaining
positions is a translate of the reduced image of the
first $k=k_v(i/a)$ coefficients. Hence
\[
      \ell(L(i+1))-\ell(L(i))\ge k\rho_b-o_{v,m}(k)
                             \qquad(0\le i<a).
\]
Only the length in the selected component, normalized
as in \eqref{fieldweights}, occurs here. The reduction
rank is the one at $v$ by the same residue splitting
as in \eqref{embedloss}. This argument uses the actual
image, with no choice of basis for a subobject.

Sum in $i$ and use $\sum_{i<a} k_v(i/a)=\sum_{j<h}b_j$.
The sum of the individual evaluation lengths dominates
the joint length. Since each pure evaluation has
length $a\rho_b$ at this precision, we get
\[
 \sum_{i<h}\ell\big(E_{u_v+pi}^\circ:
       L_m(u_v+pi)+p^a E_{u_v+pi}^\circ\big)
 \le h\bar w_v\rho_b+a\int_0^1 o_{v,m}(k_v(t))\,dt .
\]
Integrate first and then minimize separately at each
$v$. The same lift works for the entire flag since
the minimum is taken after integration in $b$.
Multiply by $1/a_v$ and take the positive part after
moving the first error to the left.

For each $t$
apply \eqref{finitejetbudget} with lengths $k_v(t)$
and sum of lengths $H(t)$. Integration proves the claim.

Here the list of residues, their lifts $u_v$, the integers
$h_v,a_v$ and the coefficient length $m$ were fixed before
minimization. For each $v$ we minimize the integral over all
steps using a single index $i_v$. The right hand side of the
bound for this minimum depends only on the original reduced
coefficient spaces and the prescribed lengths. Hence the choices
can be made simultaneously. No compatibility of the minimizing
indices at different precisions is required.
\end{proof}
For example at $p=2$, $h=5$, $a=6$ the orders are
$0,1,3,4,7$ and the six initial segment lengths are
$4,4,3,2,2,1$. For a free scalar polynomial of
degree below five the joint image has length
$16$, exactly the sum of these six ranks. The
common denominator of order seven alone gives zero
as a lower bound at this precision.

The same proof works at every larger $m$. For one
point write $r=h_v$, $a=2(R_0+1)$, $R=KR_0$.
Take the infimum in \eqref{loss} and let $m$ increase
in the individual inequality before summing over $v$.
The minimum over the finite set of lifts commutes
with this limit. In the notation of \eqref{goodlift}
we may therefore use
\[
 \Lambda_s(a)\le 2KR_0\bar w_v+
       \frac{a}{r}\int_0^1 O_v(k_v(t))\,dt
 \le 2KR_0(r-1)+\frac{a}{r} O_v(r) .
\]
In particular this gives \eqref{goodlift}. In
Lemma~\ref{evloss} all integral jet
images used in the filtration test are available
in finite length by \eqref{finitejetlength}.
The successive images are quotients of the nested
pure terms modulo $p^w$ and hence have the claimed
length bounds by \eqref{componentpure}. Finally
\eqref{raydegree} gives \eqref{localdegree}, so the
same local model supplies the two comparisons in
Proposition~\ref{twolifts}.

\subsection{Cancellation of the Newton denominators}
\sectionopening{For the polynomial families used here one can remove
the term $\bar w_v\mu_*$ and the logarithmic loss in
\eqref{dyadicpair}~(\S\ref{nonsplit}). The point is to compare the joint
image with the individual images \emph{before} truncation.
An exact zero in one component then permits division by
a linear factor. An arbitrarily high congruence alone
would not justify the same division.}

Fix a step $A$ of an interpolation of integral word flags.
Use $B_j(L)$, $A_{j,u}(L)$, $E_u(L)$ and
$d_{j,u}(L,a)$ as in Lemma~\ref{dyadic}.
Here $L$ denotes a lattice and may be any of the
bounded lattices used there. After translation take
$L_0\subset L\subset p^{-b}L_0$ for an integer $b\ge0$.
Write
\[
 \rho=\rho(A),\quad \delta_k=k\rho-r(A_k),\quad
 \delta=D(A),\qquad
 \lambda_u(L,t)=\lim_{j\to\infty}d_{j,u}(L,t).
\]
Here $t$ is a nonnegative integer.
The sequence in the last limit decreases by inclusion of
the images, and $\lambda_u(L_0,t)=\lambda_u(A,t)$
in \eqref{loss}. For $h\ge1$ take $s_i=u+pi$,
$0\le i<h$, with $u$ an algebraic integer of the ground field. Put
\[
 w_i=i+v_p(i!),\quad W=w_{h-1},\quad
 q_i=w_i+w_{h-1-i}\le W,\qquad
 k_n=\#\{i<h:w_i+n<a\}.
\]
The inequality for $q_i$ uses the integral binomial
coefficient $\binom{h-1}{i}$.

\begin{theorem}\label{cancelnewton}
For $a\ge W$ integral one has
\begin{equation}\label{cancelnewtonbound}
 \sum_{i<h}\lambda_{s_i}(L,a-q_i)
       \le \sum_{0\le n<a}\delta_{k_n}\le a\delta .
\end{equation}
For $L=L_0$ the middle expression can be replaced by
$\sum_{0\le n<a}o_{\bar u}(A,k_n)$, with $o_{\bar u}(A,0)=0$.
\end{theorem}
\begin{proof}
The zero step is immediate. Abbreviate
\[
 P_i=E_{s_i}(L),\qquad P=\prod_i P_i,\qquad A_{j,i}=A_{j,s_i}(L).
\]

Write
$C_j\subset P$ for the image of $B_j(L)$ under the
joint evaluation. For $j$ large enough all the full
indices
\[
 d_{j,i}=[P_i:A_{j,i}],\qquad I_j=[P:C_j]
\]
are finite. In fact if the step is generated by $W_e$,
take $j\ge e+h-1$. Equations \eqref{finitepreimage}
and \eqref{finitejetlength} and Lemma~\ref{jetthreshold}
give word domains and surjectivity onto the rational
targets. Apply \eqref{commoncut} first with $L_0$.
Enlarging the source to $L$ only enlarges the image,
and the increase of the target length is at most
$bh\rho$ by \eqref{componentpure}.

Project successively to the first $i$ coordinates.
In the kernel of these coordinates the next image is
exactly
\[
 \left(\prod_{\nu<i}(s_i-s_\nu)\right) A_{j-i,i}
                  =p^{w_i}A_{j-i,i}.
\]
Indeed divide by the monic product of the first $i$
linear factors. The quotient is integral for $L$,
and belongs to the shorter family by saturation.
Conversely multiplication gives all such elements.
These are identities of closed images by
Lemma~\ref{integralvectors}, or by taking the closed
kernels before projection in \eqref{closedexact}.
Continue at the same unramified place. If the first $i$
evaluations of $f$ vanish, write $f=(X-s_0)g$ by the
integral division rule. For $0<\nu<i$ we have
$(s_\nu-s_0)g(s_\nu)=0$. The scalar $s_\nu-s_0=p\nu$
is nonzero and acts injectively on the closed lattice,
by translation into the unit lattice and
Lemma~\ref{integralvectors}. Thus the remaining
evaluations of $g$ vanish. Induction gives the stated
division, without cancelling any scalar at finite precision.
The unit factor acts invertibly. Write $P^{(i)}=\prod_{\nu<i}P_\nu$ and let $C_j^{(i)}$
be the projection of $C_j$ to these coordinates.
By \eqref{closedexact} for the projection which forgets
coordinate $i$,
\[
 [P^{(i+1)}:C_j^{(i+1)}]
 =[P^{(i)}:C_j^{(i)}]+[P_i:p^{w_i}A_{j-i,i}].
\]
Indeed the kernel on $C_j^{(i+1)}$ is obtained by
imposing the first $i$ exact zero equations before
taking the next evaluation. These are finite equations
on closed objects, as in Lemma~\ref{integralvectors}
after a common translation into the unit lattice.
Since $j-i\ge e$, each individual evaluation has full
rational image by \eqref{finitejetlength}. Its full
index is finite by \eqref{commoncut} and the same
bounded enlargement of lattices as above. Inserting
$p^{w_i}P_i$ in the last index therefore adds
$w_i\rho+d_{j-i,i}$ at this step. Consequently
\begin{equation}\label{fullnewtonindex}
                 I_j=\sum_{i<h}(w_i\rho+d_{j-i,i}).
\end{equation}
We used $[P_i:p^{w_i}P_i]=w_i\rho$, valid also
for $L$ by subtracting the same finite relative length
before and after translation from $L_0$.

Set $J=j-h+1$. Multiplying by
$\prod_{\nu\ne i}(X-s_\nu)$ isolates position $i$
with coefficient of valuation $q_i$. Thus
\[
            \prod_i p^{q_i}A_{J,i}\subseteq C_j .
\]
Write $I_j(a)=[P:C_j+p^aP]$. The omitted part of
the index satisfies
\begin{align*}
 I_j-I_j(a)
 &=[p^aP:p^aP\cap C_j]\\
 &\le \sum_{i<h}
 [p^{a-q_i}P_i:p^{a-q_i}P_i\cap A_{J,i}]\\
 &=\sum_{i<h}\big(d_{J,i}-d_{J,s_i}(L,a-q_i)\big).
\end{align*}
Indeed the intersection contains the product of the
intersections with $p^{q_i}A_{J,i}$. Translate both
terms of each quotient by $-q_i$ and use $q_i\le a$.
For each $i$ the two indices $d_{J,i}$ and $d_{j-i,i}$
decrease to the same finite limit. Subtraction from
\eqref{fullnewtonindex} and passage to the limit give
\begin{equation}\label{jointlowerindex}
 \rho\sum_{i<h}w_i+\sum_{i<h}\lambda_{s_i}(L,a-q_i)
                  \le\lim_{j\to\infty}I_j(a).
\end{equation}

For the other direction use the Newton matrix of
Lemma~\ref{jointnewton} at precision $a$. In layer
$n$ the active initial segment has length $k=k_n$. Its
reduced image has rank at least $r(A_k)$, since we
can restrict to $B_k(L)$ and the first $k$ Newton
coefficients then give an integral invertible change
of basis. In detail,
\[
 [B_k(L):pB_k(L)]=r(A_k),\qquad
 B_k(L)\cap(pL)^k=pB_k(L).
\]
The first identity follows by the same subtraction of
relative lengths, and the second by division in the
pure ambient term.

The same intersection identity for
$P_i$ allows the joint image to be measured modulo
$p^aL$ in each position. We obtain
\begin{align*}
 I_j(a)&\le ah\rho-\sum_{n<a}r(A_{k_n})
       =\rho\sum_{i<h}w_i+\sum_{n<a}\delta_{k_n}.
\end{align*}
For $L_0$ use the entire reduced initial segment image on
$A_j$ instead, of rank $k\rho-o_{\bar u,j}(k)$.
Let $j$ tend to infinity at fixed $a,h$. The first
term cancels exactly with that in \eqref{jointlowerindex},
giving both assertions.
\end{proof}

\begin{corollary}\label{constantlift}
For the filtered family and $t\ge1$ integral put
$c_p=p/(p-1)$. Some $s=u+pi$, $0\le i<h$, satisfies
\begin{equation}\label{constantliftloss}
 \Lambda_s(t)\le\frac{t+W}{h}O_{\bar u}(h)
               \le (c_p+t/h)O_{\bar u}(h).
\end{equation}
For $L_0\subset L\subset p^{-t}L_0$ the comparison of
the two residue classes satisfies
\begin{equation}\label{constantpair}
 \frac1h\sum_{i<h}
 \big(b(Y_{pi}^\circledast,n_L)-b(Y_{1+pi}^\circledast,n_L)\big)
                    \le 2(c_p+t/h)D .
\end{equation}
\end{corollary}
\begin{proof}
Use $a=t+W$ and monotonicity in precision.

For
\eqref{constantliftloss} integrate before minimizing
in $i$ and use $W\le c_p(h-1)$. For
\eqref{constantpair} subtract the lower estimate of
\eqref{latticeinc} at $1+pi$ from its upper estimate
at $pi$ with the same coefficient length $j\ge2$ and $a=t$
in both applications. In \eqref{cancelnewtonbound} use
$a=t+W$, so that $a-q_i\ge t$ for every $i$. The
common first difference disappears. Let $j$ tend to
infinity and apply \eqref{cancelnewtonbound} separately
with $(0,L)$ and $(1,L_0)$. The centering terms cancel
as in \eqref{dyadicpair}. Integrating proves the claim.
\end{proof}

\proofstep{Sharpness of the leading constants}
In dimension two over $\Q$ use rank $\dim/2$, the
standard $L_0$ and the vector polynomial
\[
             g(X)=(X-1,p^r X),\qquad r\ge1 .
\]
Use three distinct negative integer nodes, with
weight one on the corresponding lines and zero on
the quotients. A pair of polynomials of degree at
most one satisfying the three conditions is a scalar
multiple of $g$. Its determinant with $g$ has degree
at most two and three distinct zeros, and the entries
of $g$ are coprime.

Thus $W_1=0$ and $W_2=\langle g\rangle$.
Here $R=3$. Evaluation of a vector polynomial of degree
at most two at the three nodes is an isomorphism onto
the product of the three ambient spaces, by scalar
interpolation in each coordinate. The three prescribed
lines therefore give $\dim W_3=3$. With rank $\dim/2$,
the increments at lengths two and three are $1/2$ and
$1$, respectively. The evaluation weights are $2,1$.
The sole nonconstant step is generated by $g$ on
$1<b\le2$. It has $\rho=D=1/2$ by
\eqref{finitejetlength}. Its integral polynomials
are integral multiples of $g$ by monic division in
the first coordinate. The reduction loses exactly
the constant term at $1$, so $O_1(h)=1/2$ for $h\ge1$.

Take $L=p^{-2r}\Z_p\oplus\Z_p$, $h=p^r$ and write
$a_i=\min(r,v_p(pi))$ with $v_p(0)=+\infty$.
At $1+pi$ the loss for $L_0$ at precision $r$ is
$a_i/2$. To compute the two relative lengths, the
valuations of the content of $g(u)$ in the two
lattices are
\[
 \min(v_p(u-1),r+v_p(u)),\qquad
 r+\min(r+v_p(u-1),v_p(u)).
\]
Half their difference, second minus first, is
$d_L(E_u)$. Hence
$d_L(E_{pi})-d_L(E_{1+pi})=a_i$. Since
\[
 \frac1h\sum_{i<h}a_i=\sum_{j=0}^{r-1}p^{-j},
\]
the average individual loss divided by $O_1(h)$
tends to $c_p$ and the average difference of the
pairings divided by $D$ tends to $2c_p$. Here
$2r/h\to0$. The first assertion concerns the average
before minimization. The smallest loss in this example
is $1/2$ for every $r$.

\proofstep{Application to the two local comparisons}
For the two lifts in Proposition~\ref{twolifts}
use $h=2(R_0+1)$, with precision $h$, in \eqref{constantliftloss}.
Before the substitution of \eqref{goodlift} the
triangle inequality there gives
\[
 \operatorname{dist}(\jmath(y_t),\jmath(y_{t'}))^2
     \le 16R_0+24 O_v(h)/K
     \ll\beta^2 T_*^{-20}.
\]
Here the two points are the normalized centered
evaluations at the two specified lifts. We used
Proposition~\ref{ordbound}, $K\ge T_*^{60}$ and
$\beta\ge T_*^{200}$.

For the moving observation in \eqref{clipobs} use
the actual spread bound, so $t=\lceil\beta T^2/2+2\rceil$
suffices. Take $h=\lceil4\beta T^2\rceil$ in
\eqref{constantpair}, with $T=T_3$. All parameters
$pi,1+pi$ are in the range of \eqref{movinginterp}.
Since $p\ge5$ and $t/h\le1/4$, the average is at
most $3D$. Choose one pair, divide by $K\beta$ and
make the same replacements as in \eqref{moveshift}.
Lemma~\ref{diffpart} now gives
\begin{equation}\label{constantmove}
 \mathcal F(\pi)-\mathcal F(\pi')
       \le 15 E_i/p+\beta\mathcal T^{-50}.
\end{equation}
In particular the term $400m\log(\beta T_2)E_i/p$
of \eqref{cap} can be replaced by $30m E_i/p$.
This uses the word property for the original
interpolation at the moving place, before reduction.
The argument of Lemma~\ref{dyadic} remains available
without the finiteness of the full indices used in
\eqref{fullnewtonindex}.

\subsection{The generated cone inside the residue cone}
\sectionopening{In this subsection, we compare the cone generated by the observations with the full residue cone and bound the sum of the jet errors in \eqref{allprimesjets}.
Proposition~\ref{orderedapprox} gives the ordered approximation.}

Let $\mathcal D_p$ be the entire extended residue space of
Section~\ref{resfield} and $\mathcal C_p$ the rank closure
of the system generated by its signed observations
in all powers. Reductions of arbitrary rational words
are taken in $\mathcal D_p$. The density argument
of \eqref{boxparallel} in characteristic $p$ takes
place in $\mathcal C_p$. We explain how the two
calculations can be combined.

The inclusion of flag spaces is isometric by the joint
rank law, with closed convex image by \eqref{gridflag}
and completeness. It preserves all sums, pairings,
and interpolated evaluations of lists from the smaller
space. Indeed for integral data the spaces $W_e$
are given by finite linear systems. Their polynomial
multiples, saturation and evaluations use only these
operations and directed rank limits in fixed powers,
hence agree in both spaces.

We record a direct proof of the distance estimate for the
interpolants. Fix all but one input and denote the resulting
family flag by $B(z)$. Initially take integral weights.
By \eqref{polypres}, $z\le z'$ implies $B(z)\le B(z')$,
using common bounds on the weights. Increasing a bound $R_i$
by $k\ge0$ increases the length before truncation at zero by
$k$ and forces the first $k$ coefficients at that node to
vanish. Division by the corresponding power of the vanishing
form restores the old conditions, since at every other node
the multiplier is a unit. If the new length is at most $k$,
the piece is zero. Thus the saturated steps do not depend on
the choice of bounds. Increasing both $z$ and its bound by
an integer $s\ge0$ gives
$B(z+s)=B(z)+s$, since at the translated threshold the
length and all nontrivial conditions are unchanged.

Let $f,g$ be the joint weights of $B(z),B(z')$, and $u,v$
those of $z,z'$. Write $\mu$ for the mean. For the pointwise
meet of the input flags, monotonicity gives
\[
 B(z\wedge(z'+s))\le B(z)\wedge (B(z')+s).
\]
By \eqref{hilbert} the output mean is the sum of the input means.
Consequently
\[
 \begin{aligned}
 \mathbb E(f-g-s)_+
 &=\mu(B(z))-\mu(B(z)\wedge(B(z')+s))\\
 &\le \mu(z)-\mu(z\wedge(z'+s))
 =\mathbb E(u-v-s)_+ .
 \end{aligned}
\]
Use the reverse order as well and sum over integers $s\ge0$,
with coefficient one at zero and two elsewhere.
Since $a^2=|a|+2\sum_{s\ge1}(|a|-s)_+$ for $a\in\Z$,
we obtain $d_*(B(z),B(z'))\le d(z,z')$.
Varying the inputs successively proves the sum bound.
By \eqref{integralpull} we may compare two rounded lists
at a common level and divide by its power of $p$.
This proves convergence and independence of the roundings.
The same calculation applies in either residue space.

For real data pass to the
same sequence of rounded lists. This argument applies
also to the jets and defects of the resulting integral
families since their actual coefficient pieces agree.
More generally Proposition~\ref{weakjetbudget} proves
that this inclusion preserves the greatest representative
of every saturated family, including families of infinite
defect. It suffices to take the inverse images of all jets
at a single point inside each fixed coefficient space.

For arbitrary flags in the completed family space, each
test \eqref{jetenergy} is preserved first on finite
flags and then by continuity. Theorem~\ref{intrinsicdefect}
therefore identifies the two relaxed defects even when
the ambient approximating sequences are unrestricted.

Let $H$ be any group of coordinate symmetries preserving
both spaces. For $x$ in the smaller flag cone, projection
to the $H$-fixed cone is the same in the two spaces.
Indeed the nearest point in the larger fixed cone can
be projected back to the smaller flag cone.

Its image
is fixed by uniqueness and is no farther from $x$.
Uniqueness again proves the assertion. Similarly, a
finite weighted mean minimizing a sum of squared
distances to points of the smaller space belongs to
that space, by the projection inequality.

For the application to reduction we use the same coordinate
permutations on the global and residue powers. Indeed a permutation
and its inverse preserve the integral ambient lattice. By purity they
carry the lift of each step to the lift of its translate, whence
$R_\iota(gw)=gR_\iota(w)$, first for finite flags and then by
continuity for all flags.
For permutations of the finite experiment the corresponding
action on the local powers is the simultaneous substitution
constructed after \eqref{experimentinvariance}. The two stacked
lengths there are preserved for the same permutation, so passage
to pure lifts and then to their first residue layer commutes
with this action as well.

In particular
if a flag $x$ has zero invariant projection in the
generated model, then
\[
                    (x,R_\iota w)_0\le0
      \qquad(w\text{ invariant in the global cone}),
\]
because $R_\iota w$ is invariant in the entire residue space.
This supplies the invariant test used after \eqref{invline}.
In the case of a single original step and a reduction
on a disjoint block, \eqref{retainedreduction} gives
the exact intersection rank in this larger residue space.

The same argument permits the fixed projections in
Section~\ref{sampleproj} on generated flags to be used
in distance comparisons with arbitrary reductions.
It does not require the reduction of a kernel to be
the kernel of the reduced matrix.

\begin{proposition}\label{orderedapprox}
Fix a finite list $\mathcal W$ of rational presentations
\eqref{rowpresentation}, writing $C_S,B_S,W_S$ for
the constraint, output and joint matrices of $S$.
Put $c_*=\sum_{S\in\mathcal W}(c(C_S)+c(W_S))$
with the allowances of Proposition~\ref{stackedlift}.
At $p$ allow a finite list of input flags $z_i$ of
weight intervals of widths $w_i$ in the extended residue space $\mathcal D_p$.
Take finite flags with thresholds on a common grid $p^{-j}\Z$,
and assume that each step is given by a linear system
with at most $b$ occurrences of reductions of members
of $\mathcal W$. The matrices over $\overline{\mathbb F}_p$
and the distinct interpolation points may depend on $p$.

Using the projections of the initial local steps at
precision $2k-1$ one can form flags $\widetilde z_i$
by finite equations so that, for $Y=\mathcal B(z)$,
$\widetilde Y=\mathcal B(\widetilde z)$ and
$\sum_i w_i\le w$,
\begin{equation}\label{allprimesjets}
 \sum_p(\log p)\sup_{z,x,t}
       d(J_{x,t}Y,J_{x,t}\widetilde Y)^2
           \le b w^2 c_*/k .
\end{equation}
The supremum includes all the indicated lists and node
choices, all $x\in\mathbb P^1(\overline{\mathbb F}_p)$
and $t\in\Z[1/p]_{\ge0}$, with evaluation at $t=0$.
At positive length normalize the rank as in \eqref{familytransport}.
\end{proposition}
\begin{proof}
Use \eqref{graphslice} with $m=1$, $s=v=k-1$.

Let $e_p$ be the maximum distance in rank between
an output and its prescribed reduction, or zero for
the empty list. Then $\sum_p e_p\log p\le c_*/k$.
Extension of scalars preserves this bound since each
finite extension repeats the subspace in a field basis
and divides the rank by the degree.

By the auxiliary variable
calculation of Section~\ref{rankgraphs}, substituting
these outputs changes each step by at most $b e_p$.
A variable constrained just once may occur in any
number of scalar equations. Distinct solutions to
membership are counted separately.

\proofstep{Restoring the order}
The new steps need not be nested. List them on equal
intervals in order of increasing threshold. Insert
each entry into the already ordered tail, comparing
the carried entry $A$ with the next entry $B$,
writing down $A+B$ and carrying $A\cap B$.
Write down the last carry.

This gives a decreasing
list since the new carry and the rest of the tail are
below the entry just written, so their joins are too. A decreasing list is
unchanged. For two lists use the same sequence of
comparisons. With $\partial$ the rank distance one has
\begin{equation}\label{meetinsert}
 \partial(A+B,C+D)+\partial(A\cap B,C\cap D)
              \le\partial(A,C)+\partial(B,D).
\end{equation}
Indeed $(A\cap C)+(B\cap D)\le(A+B)\cap(C+D)$
and the intersection of the two summands on the
left is $(A\cap B)\cap(C\cap D)$. Apply the dimension
formula twice. No distributivity is required.

Using the original flag for comparison gives
\[
 \int\partial(z_i(a),\widetilde z_i(a))\,\dd a\le w_i b e_p,\qquad
 d(z_i,\widetilde z_i)^2\le w_i^2 b e_p .
\]
For the second inequality use the joint distribution
and $|u-v|^2\le w_i|u-v|$ on the common weight
interval. The tails are unchanged. Proposition~\ref{intervar} and the normalized jet
contraction preceding \eqref{familytransport} now give
\[
  d(J_{x,t}Y,J_{x,t}\widetilde Y)
         \le\sum_i d(z_i,\widetilde z_i)\le w\sqrt{b e_p}.
\]
This proves \eqref{allprimesjets}. In particular neither
the number of grid levels nor the length of the jet
enters the error.

\proofstep{The equations at a prescribed point}
At an integral level one can compute the jet itself
by a finite system. Use a chart containing the nodes
and $x$, put $h=2R_i$ if $x=a_i$ and $h=0$ otherwise,
and let $d\ge1$ be the integral jet length. On
$W_e^{h+d}$ form the Taylor functionals $T_j$ of
Lemma~\ref{nodeformula} at $x$, using terms through
$h+d-1$. The jet of this step is
\begin{equation}\label{prescribedjetrows}
 (T_h,\ldots,T_{h+d-1})
       \left(W_e^{h+d}\cap\bigcap_{j<h}\ker T_j\right).
\end{equation}
Indeed divide the indicated polynomial sum by
$(X-x)^h$ in the saturated family.

Conversely, in
the proof of Lemma~\ref{nodeformula} replace the
multiplier away from $x$ by $P Q$, where
\[
 P=\prod_{a_i\ne x}(X-a_i)^{2R_i},\qquad
                  PQ\equiv1\pmod{(X-x)^d}.
\]
Put $T=X-x$ and $R=\sum_iR_i$. Since $P(x)\ne0$, choose $Q$
of degree less than $d$ with $PQ\equiv1\bmod T^d$.
For a representative $F$ of length $n$ in the saturated family,
$T^hPQF$ has degree less than $n+2R+d-1$. In any length
$m\ge\max(e,n+2R+d-1)$ it lies in the family and satisfies
all the nodal conditions by the factors of $T^hP$. Hence the
generation assertion of Lemma~\ref{nodeformula} expresses it
as a sum of multiples of $W_e$. Reducing the multipliers modulo
$T^{h+d}$ preserves the first $h$ zero coefficients and the
next $d$ coefficients, which are those of $F$ at $x$ through
order $d-1$. Conversely the sum in \eqref{prescribedjetrows}
has length at most $e+h+d-1$ and division by $T^h$ places
the quotient in the family at length $e+d-1$ by saturation.

This uses Taylor coefficients, so it is valid in every
characteristic. At a finer grid use the corresponding
Frobenius pullback and point. In particular the
equations at $x=a_i$ include the initial $h$ zeros.
\end{proof}

For fixed $p$ and input flags in $\mathcal C_p$, one also
obtains finite approximations \emph{inside} $\mathcal C_p$
by using the signed generators themselves. Round and clip the input flags,
approximate the resulting finite list of steps by
finite systems in the generators and apply
\eqref{meetinsert}. Thus the same list of approximating
flags works at all points and all lengths.

Equations
\eqref{prescribedjetrows} are preserved under inclusion
in $\mathcal D_p$, and the contraction estimate passes
them to the limits in the sense of equality of the
resulting jets. The approximations by arbitrary rational
words in \eqref{allprimesjets} were made in $\mathcal D_p$.
This distinction avoids assuming that a division by
$p$ in a longer interval is a scalar operation in
$\mathcal C_p$.

We next treat limits in characteristic zero. The
rank approximations need not have bounded height.
When they do, all primes can be retained in the
inequalities on the limit.

\begin{proposition}\label{closedheight}
Assume the pure lift rules on the rational rank
completion and the word height of
Theorem~\ref{weightedcut}, with \eqref{balancedheight}
and Theorem~\ref{entropymerge}. The rational height can
be chosen lower semicontinuous in rank distance, with
values in $[0,\infty]$ on the completion. It is finite
on words and on limits of sequences of words of bounded
height. It is additive on products and retains the
symmetries and the step bound.

For inputs of finite
height the inequalities \eqref{freeprojection},
\eqref{weightedrowcost} and \eqref{sumprice} hold with
the entire sums over primes. The lower bound
\eqref{balancedheight} still holds on words.
The corresponding field height \eqref{hregular} has
the same continuity and finiteness properties, with
\eqref{commoncut}, \eqref{fieldprojection} and
\eqref{fieldrowcost} on its finite domain.
If the rational word height also satisfies the inequality
of Lemma~\ref{rationalrelative}, as does the height
chosen there, the resulting rational and field heights
retain that inequality for all inputs of finite height.
Over the field take a common $R\ge1$ bounding the sum of
absolute values in each output coordinate of every
$[\sigma D]_\omega$.
\end{proposition}
\begin{proof}
Write $\delta$ for rank distance and $h$ for the
given rational height. At a fixed prime and depth
$j\ge1$ put
\[
 D_{p,j}(T,S)=j\,r(TS)-|T S^\circ_j|_p ,
\]
where $T$ is integral and $S^\circ_j$ denotes the
projection of the pure lift.

For $U\le S$ the two
increments
\[
 j(r(TS)-r(TU)),\qquad |T S^\circ_j|_p-|T U^\circ_j|_p
\]
both lie in $[0,j(r(S)-r(U))]$. For the second
use the surjection from $S^\circ_j/U^\circ_j$
and purity. Subtract and use $U=S\cap S'$ to get
\begin{equation}\label{depthvariation}
 |D_{p,j}(T,S)-D_{p,j}(T,S')|\le j\delta(S,S').
\end{equation}
The factor $j$ is attained for $T=p^j$, $S=\mathbf1$,
$S'=0$. For a finite set $P$ and prescribed depths
$j_p$ the corresponding sum has Lipschitz constant
$\sum_{p\in P}j_p\log p$.

Since $T S^\circ\le(TS)^\circ$,
\[
 \mathcal L(T,S)=\sup_{P,(j_p)}
                 \sum_{p\in P}(\log p)D_{p,j_p}(T,S)
\]
by the definition of relative length at increasing
depth. This proves lower semicontinuity without a
tail estimate uniform in $S$.

On each fixed set of coordinates put
\begin{equation}\label{heightenvelope}
 \bar h(S)=\sup_{\epsilon>0}\inf
       \{h(W): W\text{ a word},\ \delta(W,S)<\epsilon\}.
\end{equation}
This is lower semicontinuous by the triangle inequality.
On words we use only $\bar h(W)\le h(W)$ at this
stage, so in particular the step allowance holds. For every sequence of words
$W_n\to S$ one has $\bar h(S)\le\liminf_n h(W_n)$.
If $\bar h(S)<\infty$ one may attain this limit by
choosing $W_n$ within $1/n$ of the infimum for
$\epsilon=1/n$. The symmetries act by isometries and
preserve words in both directions.

For such a sequence attaining the limit, the kernels
$W_n\cap\ker T$ and images $TW_n$ converge to the
corresponding objects for $S$, by nonexpansion.
Use \eqref{weightedrowcost} at a fixed $t>0$ and
keep just $P,(j_p)$ in its index. Passing to the
lower limit gives
\[
 \begin{aligned}
 &\bar h(S\cap\ker T)+\bar h(TS)
      +\sum_{p\in P}(\log p)D_{p,j_p}(T,S)\\
 &\qquad\le\bar h(S)+\sum_i\log(1+tR_i)-r(TS)\log t .
 \end{aligned}
\]
Take the supremum over the finite sums and then the
infimum over $t$.

For a projection use
\eqref{freeprojection} in exactly this calculation
without any coordinate term. Projecting $S\times S'$ onto
$S$ therefore gives
$\bar h(S)+\bar h(S')\le\bar h(S\times S')$
whenever the right side is finite. Conversely take
products of two sequences attaining the individual
finite heights. This gives equality, including
infinite values. The same two sequences give
\eqref{sumprice}, since sum and intersection are
continuous in rank distance, the entropy term is
continuous even at a zero rank difference, and the
index uses the fixed addition map on the product.

To retain the relative estimate, fix an integral matrix $D$
over $\Q$ and $R,t$ as in Lemma~\ref{rationalrelative}.
For inputs $V,U$ of finite $\bar h$ choose words $V_n,U_n$
converging to them with $h(V_n)\to\bar h(V)$ and
$h(U_n)\to\bar h(U)$. Then
\[
 K_n=V_n\cap D^{-1}U_n\to K,\qquad
 Y_n=DV_n+U_n\to Y .
\]
Indeed the inverse image contracts rank distance by rank
subtraction on the image of $D$. For the fixed matrix
$(D,I_a)$ the index on $V_n\oplus U_n$ has lower limit
at least $J$, by \eqref{depthvariation}. Taking the lower
limit of the relative estimate for the words therefore gives
\[
 \bar h(K)+\bar h(Y)+J
 \le\bar h(V)+\bar h(U)+(a-r(U))\log(1+tR)
                          -(r(Y)-r(U))\log t .
\]
The argument keeps $t$ fixed even when the limiting rank
difference is an endpoint.

For \eqref{balancedheight} fix the list size,
coordinates and weights. In computing $D_*$ of
\eqref{columnscore} we can restrict to procedures
ending with a complete set of identity columns.
Indeed increase all existing column weights $b_i$
by $\epsilon>0$. The old columns now use at most
$\e^{-\epsilon}\e^{-a_j}$ of the allowance in coordinate $j$.
Append the $j$th identity column at weight
$a_j-\log(1-\e^{-\epsilon})$ for each $j$.

These columns fit within the remaining allowance and give full
image for every choice of the input subobjects.
At the given input the original image was already full,
so the appended columns have zero rank increment and zero
loss.

The score decreases by exactly $\epsilon\sum_i d_i$,
which tends to zero. Such a procedure now works
for every input on the same coordinates. Its score
is lower semicontinuous. All the ranks are continuous,
and the $i$th index is that of $(x,y)\mapsto x+v_i y$
on $W_{i-1}\times\mathbf1$, to which \eqref{depthvariation}
applies.

Thus $D_*$ and $H(X)=\sup_m D_*(mX)/m$
are lower semicontinuous on lists of words. Use
sequences attaining the heights of the finitely many
entries of $X$. For the resulting lists $X_n$,
\[
 H(X)\le\liminf_n H(X_n)\le
 \lim_n\sum_{(W,a)\in X_n}h(W)
        =\sum_{(S,a)\in X}\bar h(S).
\]

Finally use $\bar h$ in \eqref{hregular}. Restriction
of scalars multiplies rank distance by $d$, and
conjugation preserves it. This gives lower
semicontinuity of the finite average. On its finite
domain apply the rational estimates just proved to
each $e(\sigma S)$. Use the projectors in \eqref{fieldweights} at each
fixed prime. Rational depth $j$ gives the cofinal
local depths $e_{\mathfrak p}j$, with $e_{\mathfrak p}$
the ramification index.

Taking suprema therefore
retains every local length. The calculation of
\eqref{fieldrowcost} and the projection argument
are unchanged. For the relative estimate apply the rational
inequality to $e(\sigma V),e(\sigma U)$ with matrix
$[\sigma D]_\omega$ and the same $t,R$ for every $\sigma$.
Sum over $G$ and divide by $d^2$, using \eqref{fieldweights}
for the index. This proves the field assertions.
\end{proof}

With this choice, the heights of the generating steps
in \eqref{linearentropy} are measurable functions of the
threshold. Indeed the steps are left continuous in rank
distance and the height is lower semicontinuous. No
claim of finite height on every point of the completion
is needed.

\begin{corollary}\label{completecharge}
Use the height of Proposition~\ref{closedheight} and the
finite family of local tests of \eqref{indexlocal}.
Let $x,y$ be square integrable flags of mass one with
$H(x),H(y)<\infty$. Put
\[
 D=\mathfrak d(x,y),\qquad \sigma=|x|+|y|,\qquad
 u_\iota=r_\iota x\boxplus r_\iota y,\quad
 v_\iota=r_\iota(x\boxplus y).
\]
Sum over all unramified residue embeddings away from the
rational primes of the tests.

Then
\begin{equation}\label{completeprice}
 H_\nu(x\boxplus y)+\frac12\sum_\iota\omega_\iota
       \mathfrak d(u_\iota,v_\iota)
 \le H_\nu(x)+H_\nu(y)+O(D\log(\e\sigma/D)),
\end{equation}
with zero error for $D=0$. For bounded weights of widths
$a\le b$ one may instead use $C(a,b)$ of \eqref{widthprice}.
At each embedding one may replace
$\mathfrak d(u_\iota,v_\iota)/2$ by
\begin{equation}\label{placetest}
 \frac{|(u_\iota,Z_\iota)_0-(v_\iota,Z_\iota)_0|}{l_\iota}
\end{equation}
for any flag $Z_\iota$ of width at most $l_\iota>0$.
\end{corollary}
\begin{proof}
First fix finitely many additional embeddings.

For finite
flags with steps of finite height, \eqref{sumprice} follows
by applying Proposition~\ref{closedheight} to the restrictions
of scalars of the conjugates, as in \eqref{fieldweights}.
In particular each comparison again has outputs of finite
height. The quotient calculation of \eqref{indexlocal}
uses only the pure lifts, and \eqref{embedloss} holds on
the completion. Thus the proofs of Theorems~\ref{meshfree}
and~\ref{momentmerge} apply to these flags, taking $c=0$
in the latter.

By \eqref{flaglayerdistance} the function $\mathfrak d$ is
continuous for the flag metric. Moreover $H$ is lower
semicontinuous. Indeed pass to a subsequence attaining the
lower limit of the heights with summable distances to the
limit flag. Then the rank distances of the steps are summable
almost everywhere. Apply Proposition~\ref{closedheight} and
Fatou's lemma. The same conclusion for $H_\nu$ follows from
\eqref{lipschitz}.

Clip $x$ to $[-n,n]$, obtaining $X$, and for $0<u<1$ put
$q_u(t)=\eta\lfloor t/\eta+u\rfloor$, $\eta>0$. Since the
extreme steps have height zero,
\[
 \int_0^1 H(q_u(X))\dd u
 =\eta\sum_{j\in\mathbb Z}\int_0^1
       h_L(X((j-u)\eta))\dd u=H(X)\le H(x).
\]
Choose a shift with height at most $H(x)$. Every step of
the rounded flag has finite height. As $n\to\infty$ and
$\eta\to0$, the distance to $x$ tends to zero by square
integrability, so the heights converge to $H(x)$ and the
modified heights to $H_\nu(x)$. Do the same for $y$.

Reduction preserves rank and order, hence contracts the
flag metric by the two-flag law. Addition is continuous
by \eqref{flagcn}. Pass to the lower limit for the output
and to the limit for the finitely many discrepancies.
Here $0\le D\le\sigma$, so the error bound extends
continuously to $D=0$. For the other bound each width
increases by at most $\eta$ and $C$ is increasing in
both arguments. Take the supremum over the finite sets.

Finally write $U=u_\iota$, $V=v_\iota$, $Z=Z_\iota$,
with the weights of $Z$ in $[b,b+l_\iota]$. For fixed $s$
and $A=U(t)$, $B=V(t)$, $I=A\cap B$, modularity gives
\[
 r(I)-r(B)\le r(A\cap Z(s))-r(B\cap Z(s))
                   \le r(A)-r(I).
\]
The two outer terms integrate in $t$ to
$-\mathfrak d(U,V)/2$ and $\mathfrak d(U,V)/2$,
respectively, since the means of $U,V$ coincide.
Integrating the middle term in $t$ and then in
$b<s<b+l_\iota$ gives $(U,Z)_0-(V,Z)_0$.
Indeed in each of the two joint laws use
$t\mapsto 1_{\{f\ge t\}}-1_{\{0\ge t\}}$ for the first
weight $f$ and subtract $b$ from the second weight.
The integrals are absolutely convergent by the first
moment bound. This proves \eqref{placetest} without
requiring a common grid for three flags.
\end{proof}

\section{Simultaneous choices in the arithmetic construction}\label{jointchoices}
\sectionopening{In this section, we specify the simultaneous choices needed for \eqref{hregular}. In
particular the finite set of primes used in the entropy
estimate is allowed to vary after the global rank law
has been fixed. This point affects both the truncations
in Section~\ref{degsteps} and the comparison at the auxiliary
primes. The argument here is a compatibility statement
conditional on the tensor estimates and rank constructions
in the indicated sections.}

\subsection{The choice of valuation and the common degree}
\sectionopening{In this subsection, we choose a single plane valuation. Proposition~\ref{primitiveloss} bounds the sum of its local losses, and Proposition~\ref{oneprimesupport} gives common supporting weights for the matrix estimates.}

Take for $\mathcal K$ the entire family of homogeneous
Euclidean plane valuations for the unrestricted order
of Section~\ref{ambient}. The cubic order enters the argument
for \eqref{crossingineq} only. Given that inequality,
Proposition~\ref{fourpoints} and Sections~\ref{segments}--\ref{flatplane}
give nonemptiness of $\mathcal K$. For the specific constants
of Theorem~\ref{allcross} the separation is also given explicitly
in Corollary~\ref{planeunrestricted}. Fix one pointwise
minimal $F$ by the compactness argument there.
Every $G\in\mathcal K$ has the same value on diagonal
products by Section~\ref{perimeter}.

The contraction estimate
of Sections~\ref{conext}--\ref{concaps} is applied separately
to the varying $G$. The test for the near extremal
square in Section~\ref{rigidsq} returns a member of the
\emph{whole} family, so that the Liouville estimate
proved there with Input~\ref{modsquare} is applicable
to this $F$. Only $F$ occurs in the infima
\eqref{localinf}.

To clarify the uniformity, for a given $T$ and
$\epsilon>0$ the open sets
\[
     \{G:G(l)>F(l)+1/j\},\qquad
     j\ge1,\quad l\text{ a test on the unit disk},
\]
cover the compact set $\{G:G(T)\le F(T)-\epsilon\}$
by minimality and rescaling. A finite subcover gives
the list $L_0$ and a common $\delta$ in
Input~\ref{liouinput}. More explicitly, if the subcover is indexed by
$(l_i,j_i)_{1\le i\le r}$, take $L_0=\{l_i\}$ and
$\delta=\min_i j_i^{-1}$. If $r=0$ take $\delta=1$. Then
\[
 G\in\mathcal K,\quad G(l)\le F(l)+\delta\quad(l\in L_0)
 \quad\Longrightarrow\quad G(T)>F(T)-\epsilon .
\]
The tests and $\delta$ may depend on $T$. They precede the
choice of the size of the box of copies. Thus the constant multiplying $Nn$ in
\eqref{lioumod} is already fixed when the ratio of
boundary size to volume is made small. Applying the
congruence argument and Proposition~\ref{pvalconseq}
now gives the fibre estimate for the same $F$
and every finite set of primes. In particular diagonal
products used as auxiliaries at different primes can
be multiplied before the estimate, as required in
that proposition.

\additionalresult
\begin{proposition}[Prime losses of a primitive tensor]\label{primitiveloss}
Assume Input~\ref{crossing} and choose $F$ as above.
For every nonzero rational tensor $T$
at a finite list of positions $y$ with $g(y)>0$, write
\[
           T=aT_0,\qquad a\in\Q^\times,\qquad
           T_0\text{ integral and primitive}.
\]
Primitivity here means that the gcd of its coefficients
is one.

For the values in \eqref{localinf} one has
\begin{equation}\label{primitiveprime}
 \begin{aligned}
 0&\le F(T)-F_p(T)-v_p(a),\\
 \sum_p\log p\,\big(F(T)-F_p(T)-v_p(a)\big)
    &\le\log\sum_x|T_0(x)|.
 \end{aligned}
\end{equation}
In particular the uncorrected series is absolutely
convergent, with
\[
 \log|a|\le\sum_p(\log p)(F(T)-F_p(T))
             \le\log\sum_x|T(x)|.
\]
\end{proposition}
\begin{proof}
Take $A_v$ to be the entire alphabet and $B_v$
a singleton in \eqref{causalheight}. The successive
conditionals of $|T_0|/\sum_x|T_0(x)|$ give
$h=\log\sum_x|T_0(x)|$. The copy condition has $c=0$
for every $G$. Keep just one common copy of each leg
by summing out all other copies. This gives $T_0$
with all positions translated by the same vector,
so the ordinary restriction inequality suffices.
In the proof of Proposition~\ref{pvalconseq} we can
therefore take $B=u=0$. Its hypotheses follow in order
from Section~\ref{perimeter}, Sections~\ref{conext}--\ref{concaps},
Section~\ref{sqgeom}, Section~\ref{rigidsq} and
Proposition~\ref{lioucong}.

Since $v_p(T_0)=0$, Proposition~\ref{pvalconseq} gives
$F_p(T_0)\le F(T_0)$. For every finite prime set $P$,
using all auxiliary diagonals in a single product gives
\[
 0\le\sum_{p\in P}(\log p)\big(F(T_0)-F_p(T_0)\big)
            \le h .
\]
Take the supremum over $P$. Rational scaling gives
$F(aT_0)=F(T_0)$, whereas \eqref{localinf} gives
$F_p(aT_0)=F_p(T_0)-v_p(a)$. Thus
\[
 F(T)-F_p(T)=F(T_0)-F_p(T_0)+v_p(a),\qquad
 \sum_p v_p(a)\log p=\log|a|.
\]
The correction has finite support, and
$h+\log|a|=\log\sum_x|T(x)|$. This proves both bounds.
\end{proof}\endgroup

For the coefficient in the entropy estimate one needs
the stronger fibre version. With the distinguished index
first, condition on its value $z$ and use the probabilities
of the remaining coordinates under the absolute coefficient
measure on that fibre. This gives
\[
 h=\log\max_z\sum_{w:w_*=z}|U(w)|,\qquad B=h_* .
\]
The improvement over Proposition~\ref{primitiveloss} comes from
\eqref{chainminor}, which permits $c=h_*-u$ instead
of zero. Thus the same local values satisfy
\eqref{fibreloss} with the sum over all primes by
nonnegativity. No uniform tail estimate over a varying
family of tensors follows from this argument. We use
only finite prime sets when changing the box.

\Needspace{4\baselineskip}\proofstep{The finite box and the common limit}
For each finite binary box and list of breakpoints
use this $F$ in \eqref{rankN} and \eqref{valsup}.
Fix the ultrafilter in $j$ once and for all, then the
one in $L$. For the second limit the comparison
\eqref{globaltype} gives the integral of the ranks
constructed with the first filter. The consistency
of that integral across boxes uses \eqref{boxcover}.

Proposition~\ref{typeentropy} and Section~\ref{pstruct}
supply the hypotheses of Proposition~\ref{addprimes}
on each finite system. We record why the resulting
functions can be chosen simultaneously.

\additionalresult
\begin{proposition}[Common supporting weights at all primes]\label{oneprimesupport}
Fix the global rank integral $J$ above. The finite systems
of Proposition~\ref{addprimes} yield additive $J_p$ on the
union, preserving the equalities and weak inequalities among
finitely many fixed test values that hold on every sufficiently
large system. For a fixed test $a=(V,x,\beta)$ with
$V$ an admissible integral matrix of size $r\times k$, put
\[
 C_V=\sum_j\log\sum_i|V_{ji}|.
\]
Then at every prime
\begin{equation}\label{primecompact}
 J(V,x,\beta)-C_V/\log p
 \le J_p(V,x,\beta)\le J(V,x,\beta).
\end{equation}
There is one matrix $w$ supported on $V$, with $w_{ji}\ge0$
and $\sum_i w_{ji}=1$, such that
\begin{align*}
 J(V,x,\beta')-J(a)&\ge\sum_{j,i}w_{ji}(\beta'_i-\beta_i)
                                      &&(\beta'\in\R^k),\\
 \sum_p(\log p)(J(a)-J_p(a))&\le E_V(w)\le C_V .
\end{align*}
These inequalities persist under common pointwise limits of
the global and local functions, with a possibly new $w$.
\end{proposition}
\begin{proof}
For a fixed test on a finite system with prime set $P$,
choose a maximizer of $E_V$ on $\mathcal W(a)$ as in
Proposition~\ref{addprimes}. For every output $j$, Jensen's
inequality gives
\[
 \sum_{i:w_{ji}>0} w_{ji}\log\frac{|V_{ji}|}{w_{ji}}
 \le\log\sum_{i:w_{ji}>0}|V_{ji}|
 \le\log\sum_i|V_{ji}|.
\]
For each $j$ some $|V_{ji}|=1$ by admissibility. Hence
$C_V\ge0$. Apply Proposition~\ref{addprimes} to
\eqref{rawprime}. Its conclusion gives $J_\ell\le q_\ell\le J$
for each $\ell\in P$ and bounds the total loss by
$R(a)=E_V(w)$. Hence for $p\in P$
\[
 0\le(\log p)(J(a)-J_p(a))
 \le\sum_{q\in P}(\log q)(J(a)-J_q(a))
 \le E_V(w)\le C_V .
\]
This proves \eqref{primecompact} independently of the
box, the breakpoints and the other primes.

Order triples of finite boxes, breakpoint sets and prime
sets by inclusion. Choose one ultrafilter containing every
upper tail. For a test at $p$, take the limit of its finite
values on the tail containing the data. The interval in
\eqref{primecompact} is compact. Every fixed additivity
identity and comparison holds on a common tail for its
finitely many arguments and passes to the limit. Thus all
the $J_p$ are defined before \eqref{precision}.

For a fixed $a$, take the limit along the same ultrafilter
of the chosen matrices in the compact product of the probability
simplices. For every fixed $\beta'$ and finite prime set $Q$
the supporting inequality at $\beta'$ and the entropy bound
for $Q$ hold together on a tail, since $Q\subseteq P$ there
and the omitted losses are nonnegative. The weights were
chosen before $\beta'$ and $Q$. Thus their limit $w$ supports
all shifts and satisfies
\[
 \sup_{Q\ \mathrm{finite}}\sum_{p\in Q}(\log p)(J(a)-J_p(a))
 \le E_V(w)
\]
by continuity of $-t\log t$ at zero.

For subsequent pointwise limits, extend the filter of
convergence to an ultrafilter. The scalar limits are
unchanged. Take the limit of the supporting matrices as
above, first testing each fixed shift and finite prime sum.
The argument also allows an error tending to zero in these
inequalities. Taking the supremum over the prime sets last
proves the assertion.
\end{proof}\endgroup

\Needspace{4\baselineskip}\proofstep{From these functions to one degree}
The matrix estimate permits postponing the local
lattice construction until the last step.
For the remainder of the construction choose the prime
functions by the two averages in Theorem~\ref{freshfactors},
on the binary grids.
On an enlarged binary box the permutations and the common
independent factors preserve $J$ at every shift.  Thus
$\mathcal W(a)$ and $R(a)$ are unchanged.  The averaged
functions satisfy \eqref{primecompact}, and the error of the
common factor identity, summed with weights $\log p$,
is at most $2R(a)/N$ for $N$ fresh copies of each requested
factor.  Pass to one cofinal limit for all the data.
For dyadic breakpoints the same choice is furnished by
Theorem~\ref{primesequence}.  The finite intervals used to
prove \eqref{primeconvex} need not be identified with the
local spaces constructed after replication.

\begin{enumerate}
\item For the binary partition filtrations, apply
Proposition~\ref{directcolumns} to the additive prime
functions. The global two-column law gives the
continuity estimate in Section~\ref{binarylift}.
\item Decode all finite uniform alphabets and then
take the common positive translations of
Section~\ref{signed}. Use the same translation parameter
for every column of a test, including the additional
columns of a block comparison.

The global ranks are
recovered by \eqref{recoverstep}. The prime values
decrease to their limits in \eqref{signedlimit} by
\eqref{primeconvex}. Thus the same integral $a\to\infty$
works for every matrix and prime.
Apply Proposition~\ref{oneprimesupport} at each passage.
The same matrix estimate on the signed partition filtrations
now gives \eqref{removeblocks}.
\item Apply the same $T_n$ to all columns and use
the same filter in Section~\ref{replica} for all primes.

The marginal second moments stay fixed. The joint
law for arbitrary pairs now follows from
Lemma~\ref{gaussall}. The prime functions retain
\eqref{primecompact} and the supporting weights
by Proposition~\ref{oneprimesupport}. Keep the replication
identity \eqref{reptest} on this last system.
\item Apply Proposition~\ref{finiteflagquad} to these
last prime functions. The common-factor identity and
the cube argument of Proposition~\ref{allprimecube}
give the two-column equality. At each precision
recover the step images and graph ranks by
Theorem~\ref{finiteraygraph}. Construct the local
spaces for the same functions by \eqref{precision}.
Use Proposition~\ref{graphatdepth} for the entropy
bound and Section~\ref{ranklift} for the lift of rational words.

The integral image estimate \eqref{preindex} holds
before the extension to words. Theorem~\ref{finiteorder}
now gives \eqref{coldefect} using these same intervals,
so Section~\ref{degsteps} gives Input~\ref{elstep}.
\end{enumerate}
Choose the height in the strengthened form of
Theorem~\ref{weightedcut}, using \eqref{coldefect} on
these same pure lifts. Thus \eqref{freeprojection} and
\eqref{weightedrowcost} hold simultaneously. The choice
of this rational height and its extension \eqref{hregular}
may therefore be made before choosing
the sampling primes, the interpolation nodes or the
cutoffs in the height comparison. The continuity
estimates apply to the functions themselves, so
there are no intermediate local spaces to identify.

In making the choice of $h_\Q$ we impose at the same time
the additional rational comparisons and invariances in
the proof of Proposition~\ref{commonfield}.  This uses the
same pure lifts and their indices, before any extension
of scalars or selection of sampling primes.

\proofstep{A comparison at two shifts}
We give a direct passage from the fibre estimate
\eqref{fibreloss} to the degree. In the preceding argument
one chooses the supporting masses before constructing the
lattices. For the degree it suffices to compare two values
of the global integral. The change of shifts can be of
fixed size even when a step is an atom.

For $a=(V,x,\beta)$ with $r$ output coordinates put
\[
 L_V(u)=\sum_{j=1}^r\log\sum_i|V_{ji}|\e^{-u_i}.
\]
We retain the global rank integral, the comparisons of
Section~\ref{pstruct} and the symmetries used above.
In the passage to the height we shall use only
\begin{equation}\label{fibreshift}
 \sum_{p\in P}\log p\,(J(a)-J_p(a))
 \le J(V,x,\beta+u)-J(a)+L_V(u)
\end{equation}
for every finite $P$ and every $u$, in place of the
supporting inequality and entropy bound in
\eqref{entropyheight}. For example, with $V=(1,1)$,
zero partition filtrations and shifts $(b,0)$, $b>0$, the infimum
on the right is $\log(1+\e^{-b})$. Indeed we can put
$u_2=0$ and the minimum occurs at $u_1=-b$.
The only supporting masses at the original shifts are
$(1,0)$, with entropy zero. Thus at an individual test
the two bounds can differ.

For the functions already chosen one can also deduce
\eqref{fibreshift} directly.  For $s_i=\sum_j w_{ji}$,
the logarithmic sum inequality and the supporting inequality give
\[
 E_V(w)\le L_V(u)+s\cdot u
          \le L_V(u)+J(V,x,\beta+u)-J(V,x,\beta).
\]
We give a second derivation requiring only the fibre estimate.

To prove \eqref{fibreshift} first take the preliminary
values $q_p$. In the proof of Proposition~\ref{typeentropy}
keep the restriction $U$ chosen at $\beta$, its degree
$n$ and its output and column frequencies $\alpha,\gamma$.
In every term of the sum $Z$ in that proof the column
$i$ occurs $n\gamma_i$ times. Consequently
\begin{equation}\label{fibreproduct}
 Z\exp(-n\gamma\cdot u)
 \le\prod_{s=1}^n\sum_i|V_{a_s i}|\e^{-u_i}.
\end{equation}

We have summed over all column words on the right.
The estimate holds for every output word of the prescribed
type. Since the same $U$ is allowed at $\beta+u$,
\[
 r\gamma\cdot u\le
 A_F(\beta+u)-A_F(\beta)+r/L .
\]
Apply \eqref{fibreloss} as there. For $P$ fixed we obtain
\[
 \begin{aligned}
 \sum_{p\in P}\log p\,\big(A_F(\beta)-A_{F_p}(\beta)\big)
 &\le A_F(\beta+u)-A_F(\beta)\\
 &\quad+r\sum_j\alpha_j\log\sum_i|V_{ji}|\e^{-u_i}
       +O_P(1/L).
 \end{aligned}
\]
The zero shift change bounds the losses at each fixed
prime. Take the common limit in \eqref{globaltype},
using $r\alpha_j\to1$ by \eqref{chainmajor} and
\eqref{typeest}. This proves the preliminary inequality.

Let $R_1(a)$ be the infimum of the right side of
\eqref{fibreshift} over $u$. Then
\[
 0\le R_1(a)\le L_V(0),\qquad
 R_1(a+a')=R_1(a)+R_1(a').
\]
Indeed the two blocks have independent shift variables.
On an identity matrix $R_1=0$. Hence the proof of
Proposition~\ref{addprimes} applies with $R_1$ in place
of $R$. This gives additive prime values satisfying
\eqref{fibreshift}. Permutations and common independent
extensions preserve $R_1$ since they preserve $J$ at
both shifts.

Thus the averages of
Theorem~\ref{freshfactors} obey the same bound.
To pass through decoding, translation and replication
fix $u,P$ and pass to the limit in \eqref{fibreshift}
itself. The two tests use exactly the same partition filtrations.
For the two-column equality use Proposition~\ref{prepair}
with the bound $\log 2/\log p$ from $u=0$ and
Proposition~\ref{finiteflagquad}. Here
$J_p(x,y;t)\ge\max(0,t)$ follows by keeping just one
column, and continuity follows from monotonicity and
common translation. These are the volume comparisons
needed in that cube argument.

In fact, the proof of Proposition~\ref{prepair} uses
the one-output estimate for $t\ge0$ only in the form
\[
  0\le H(x,y;t)-H_p(x,y;t)
       \le 2\log 2/\log p\le 2 .
\]
This follows by applying \eqref{fibreshift} at $u=0$
to the two orders of the columns. The fourth moment
argument and \eqref{pcube} therefore still give
$d_p(x,y)=d(x,y)$, and continuity gives equality
of the individual two-column values at every shift.

We first recover \eqref{preindex} before lifting
general words. In the graph test \eqref{graphcancellation}
write $U_i=F_{x_i}(b_i)$ and change only the first
$k$ shifts, by fixed amounts $u_i$. As $\xi\to\infty$ at fixed $m$, the integral
over $(-m,0]$ changes by $o(1)$ and the change above
zero tends to $\sum_i r(U_i)u_i$. Indeed on the bounded
interval the change of each input rank tends to zero
by continuity of the nonconstant Gaussian law.

For
a constant marginal use the convention of
Theorem~\ref{finiteraygraph}. Above zero subtract
the two positive parts and use the bound $|u_i|$.
Thus the contribution of the first $k$ coordinates to the
upper bound can be reduced to
\[
 \sum_i\inf_{z\in\R}\{r(U_i)z+\log(1+\e^{-z})\}
                 =\sum_i b(r(U_i)).
\]
At ranks zero and one use $z\to+\infty$ and $z\to-\infty$,
respectively, after taking the limit in $\xi$.
The remaining coordinates give the second term of
\eqref{preindex}. The sign follows from $J_p\le J$.
This supplies the graph estimate for the rank lift.

Finally use $V=[I_r\mid v_1\ \cdots\ v_n]$ and the
ordered test of Proposition~\ref{orderedcols}. Take $n\ge1$, the case of no extra columns being
immediate. Denote its shifts by $\beta_\xi=(-\xi b_j,-im)$ and put
$s=(r(U_j),d_i)$ in the same order. Put $H=(n+1)m$ and
write $e_\xi(h)=\sum_j e_j(h)$ as in Theorem~\ref{finiteorder},
where
\[
 f_j(t)=r(F_{x_j}(b_j+t/\xi)),\qquad
 e_j(h)=\int_{-h}^0(f_j(t)-f_j(0))\dd t .
\]

For every $u$ with $\max u-\min u\le m$ one has
\begin{equation}\label{ordshift}
 -e_\xi(nm)\le J(\beta_\xi+u)-J(\beta_\xi)-s\cdot u
               \le e_\xi(H)-e_\xi(nm).
\end{equation}
Indeed $\sum_k s_k=r$, so a common translation permits
$0\le u_k\le m$. Above zero only the identity columns
contribute. Their integrated increment is
\[
 \sum_j\int_{-u_j}^0 f_j(t)\dd t
        =\sum_j r(U_j)u_j+\sum_j e_j(u_j).
\]
Below $-nm$ both ranks are full.

On $(-nm,0]$ let $X,Y$
be the original and shifted products of identity steps,
and $B,C$ the corresponding sums of the other columns.
Then $U=S_0\subseteq X\subseteq Y$ and $B\subseteq C$.
For $g=r(Y+C)-r(X+B)$ and $d(t)=r(U+C)-r(U+B)$,
\[
       -\big(r(X)-r(U)\big)\le g-d(t)\le r(Y)-r(X).
\]
The lower bound uses $U+C\subseteq Y+C$. For the upper
bound insert $X+C$ and use submodularity first for the
increase from $X$ to $Y$, then for the addition of $C$
to $X+B\supseteq U+B$.

The intervals
$(-im,-im+u_{r+i}]$ are disjoint. On the $i$th interval
$d(t)=d_i$ and off their union $d(t)=0$. Moreover
\[
 \int_{-nm}^0(r(Y)-r(X))\dd t
 =\sum_j\big(e_j(nm+u_j)-e_j(nm)-e_j(u_j)\big).
\]
The terms at $u_j$ cancel in the upper bound and are
nonnegative in the lower bound. This proves \eqref{ordshift},
including a constant partition filtration at its jump.

Both endpoints can occur. Take $V=(1,1)$, zero partition filtrations
and shifts $(-a,-m)$ with $a>0$. Then $J=\max(-a,-m)$,
$s=(0,1)$ and $e_\xi(h)=(h-a)_+$. For $0<a<m$ the
change $u=(0,m)$ gives error $a-m=-e_\xi(m)$. For
$m<a<2m$ the change $u=(m,0)$ gives error
$2m-a=e_\xi(2m)-e_\xi(m)$.

Append the floor at $-H$ only for the lower
bound on the loss. It leaves $J$ unchanged and can
only increase $J_p$. Put $W_P=\sum_{p\in P}\log p$.
Here we use only the inclusions proving \eqref{orderedsqueeze}
and the dimension comparison \eqref{layererror}, both
preceding the application of \eqref{entropyheight} in
Theorem~\ref{finiteorder}.  If primes denote the tests with
the appended floor, then
\[
 T_p(m)\le [D:L]_p\le J'-J'_p+e_\xi(H)
                   \le J-J_p+e_\xi(H).
\] Apply \eqref{fibreshift}
to the original test and then \eqref{ordshift} to obtain
\begin{equation}\label{finiteprice}
 \sum_{p\in P}(\log p)T_p(m)
 \le s\cdot u+L_V(u)+(1+W_P)e_\xi(H)-e_\xi(nm).
\end{equation}
At fixed $P,m$ let $\xi\to\infty$. For each fixed $u$
with $\max u-\min u\le m$, left continuity gives
\begin{equation}\label{orderedprice}
 \sum_{p\in P}\log p\sum_i
 [P_i:P_{i-1}+V_i+p^m\Lambda]_p
 \le s\cdot u+L_V(u).
\end{equation}

In particular one may exhaust the primes by increasing
finite sets $P_m$ and choose $\xi_m\ge m$ so that
$(1+W_{P_m})e_{\xi_m}((n+1)m)\le1/m$. This choice works
for the entire box $0\le u_k\le m$. Each fixed $u$ belongs
to these boxes eventually after translation, which leaves
$s\cdot u+L_V(u)$ unchanged. Every fixed finite prime set
and depth is eventually dominated, so \eqref{finiteprice}
gives the full sum bound before any infimum in $u$.

For the height, take $u_{r+i}$ equal to the column
weight $b_i$ in \eqref{columnscore}, writing $a_j$ for
the coordinate weights there. The coordinate constraint gives
\[
 \inf_{u_j}\left\{r(U_j)u_j+
  \log\left(\e^{-u_j}+\sum_i|v_{ji}|\e^{-b_i}\right)\right\}
 \le b(r(U_j))-(1-r(U_j))a_j
\]
by putting $u_j=a_j+z$ and using the preceding
binary entropy infimum. This is precisely the step
bound for \eqref{columnscore}, including any auxiliary
steps. Hence the construction of Theorem~\ref{weightedcut}
gives both \eqref{freeprojection} and \eqref{weightedrowcost}
on the same words with these very indices.

One can also recover \eqref{coldefect} itself. Denote
the full sum of indices in \eqref{orderedprice} by $D_0$.
It is finite by $u=0$. The set of pairs
\[
 \left(\Big(\sum_j w_{ji}\Big)_i,z\right),
 \qquad z\le E_V(w),
\]
with $w$ in the probability simplices with prescribed supports is closed and
convex by compactness and concavity. Its support in
direction $(-u,1)$ is $L_V(u)$ by coordinate normalization.
Thus $(s,D_0)$ belongs to it by \eqref{orderedprice}
and separation. Indeed a strictly separating direction
must have last coordinate nonnegative, and if zero,
one may increase it slightly since the entropy is
bounded above. This recovers the allocation after the
indices have been computed.

\subsection{Transport and simultaneous rank identities}\label{experimenttransport}\label{jointidentities}
\sectionopening{In this subsection, we transport the observation systems under permutations and establish the simultaneous rank identities of Proposition~\ref{commonranks}.}

We make explicit the action required in Sections~\ref{proveoperations}
and~\ref{sampleproj}. This also identifies which negative
observations can be moved by matching fibres. Use a countable
product with infinitely many copies of every finite uniform
alphabet of size at least two. For each finite subproduct
$\Omega_I$ let $G_I=\operatorname{Sym}(\Omega_I)$, embedded
in $G_J$ for $J\supset I$ by leaving the added coordinates
unchanged.

Write $\mathfrak G=\bigcup_I G_I$. In particular
each finite subset of $\mathfrak G$ lies in a finite subgroup.
For a tuple $U$ on $I$ the stabilizer on $J$ is
\[
       \mathfrak G_{U,J}=\prod_u\operatorname{Sym}
                         \{\omega\in\Omega_J:U(\omega)=u\}.
\]
Exhaustion by $J$ gives the full stabilizer in $\mathfrak G$.
Two finite tuples with the same joint law are conjugate by
one element of $\mathfrak G$ since on the union of their
supports the corresponding fibres have equal cardinalities.
If one entry of the two tuples is identical, this element
belongs to the stabilizer of that entry.

Here the tuple includes every shared variable, with its
specified repetitions. Two matchings $g,g'$ of the same
tuple $U$ to $U'$ satisfy $(g')^{-1}g\in\mathfrak G_U$.
Thus $gz=g'z$ for a point $z$ fixed over $U$.
For a specified product opposite we include the complement
in the tuple to be matched. An independent refinement is
included in that complement before transporting it.
When observations at different depths are reductions of
one observation, we match the latter once and take all
the prescribed reductions of its image.

For a signed partition filtration extend to the common box \emph{before}
applying a permutation. More precisely, on $I\sqcup K$
the relation at $t$ is the product of $x(t)$ on $I$ with
equality on $K$ for $t\le0$, and with the universal relation
on $K$ for $t>0$. This extension is transitive and commutes
with $G_I$. Thus transport of every relation by $g\in G_J$
defines a group action independent of further enlargement.

For $\beta$ fixed we have
\begin{equation}\label{experimentinvariance}
 f(V,(g x_i)_i,\beta)=f(V,(x_i)_i,\beta),\qquad f=J,J_p .
\end{equation}
Indeed on the common box the positive translation uses
the same equality partition and so commutes with $g$.
Use Proposition~\ref{uniformaction} on the common
box for all the translated partition filtrations at once, then
\eqref{signedlimit}.
For the replication \eqref{divweights} act diagonally by $g$.
More explicitly, denote by $\iota_c$ the identification of the common
box with copy $c$ in $T_n$, and set
$g_n=\prod_c\iota_c g\iota_c^{-1}$ on the disjoint copies.
Denote the signed integrals before replication by
$J^0,J_p^0$ and their limits by $J^*,J_p^*$. For
$f^0=J^0,J_p^0$ we have
\[
 f^0(V,T_n(gx),\beta)
 = f^0(V,g_n T_n x,\beta)
 = f^0(V,T_n x,\beta).
\]
These equalities hold for each $n$, with the same $g_n$ on every
occurrence. The first uses the extension by zero on unused
coordinates, and the second uses the signed identity on the
finite product. Taking the common limit proves the assertion
for $J^*,J_p^*$.

\proofstep{Transport of the generated systems}
We now apply the numerical identity \eqref{experimentinvariance}
to the equations defining the rational and local spaces.

For rational words, \eqref{recoverstep} and
\eqref{rowpresentation} show that substitution of the new
generators preserves the ranks of words, meets and joins.
It thus descends through distance zero and extends to the
completion. For local lattice words use \eqref{precision}
and the equalities for $J_p$. For the equations $A$ and output $B$
on a common list of tags $l$, with respective precisions $d,e$,
the length of the projected solution space is
\[
 R\left((d,e),l,\binom A B\right)-R(d,l,A).
\]
Indeed projection of the combined image onto the first group
of outputs has this solution image as kernel, as in
\eqref{presdimension}. Both terms are finite. Apply the same
calculation to sums of two presentations.

Thus the same substitution
preserves their distance and commutes with the shift.
The maps on completions obey the group law by density.
Taking saturated images, the pure lifts and the reductions
is equivariant since the approximating equations and their
rank limits are equivariant.

\proofstep{Transport of the degree}
The following consequences for the field and degree are understood
after making the invariant choice in Theorem~\ref{weightedcut}
and Proposition~\ref{commonfield}. Only the action on the matrix
tests and their generated systems is needed to construct the lifts.
Restriction of scalars and the
matrices $B_\iota$ of \eqref{fieldred} act on coefficient
coordinates only. Consequently
\[
 R_\iota(gU)=gR_\iota(U),\qquad h_L(gU)=h_L(U),\qquad
 g(\sigma U)=\sigma(gU).
\]

For the middle equality use the invariant degree in
\eqref{hregular}. In particular an approximation chosen
before the primes can be copied with a single permutation
for all primes. Couplings of the residues may be made
separately at each prime after this operation.

Use the left action on observations given by
$g[A]=[A\circ g^{-1}]$.  In the independent coordinates
$(U,V,K)$, with the first two letters taken modulo $D$,
put $W=U+V$ and
\[
 g(U,V,K)=(U-V,V,K),\qquad
 g^{-1}(U,V,K)=(U+V,V,K).
\]
Thus $g[U]=[W]$.  The same permutation transports the
whole approximant, fixing the auxiliary coordinates $K$.
The additions that follow use the two signed pairs of the
original coordinate system.

In fact on a larger
box $(U,K)$ the relations of $[U]^-$ at $-1<t\le0$
are equality of $K$, since the $U$ coordinate has already
become trivial. In flag notation this is
\[
               [U]^-=[K]\boxplus[(U,K)]^- .
\]
Indeed on the chain consisting of the trivial observation,
$K$ and $(U,K)$ the weights of $[K]$ on the two successive
entropy intervals are $(1,0)$ and those of $[(U,K)]^-$ are
$(-1,-1)$. Their sum $(0,-1)$ gives precisely $[U]^-$ in
this decomposition.  This argument takes place on the
original box before further extension. A permutation fixing $U$ can change this
opposite by changing $K$. A change of the $K$ coordinate
alone preserves it. To compare two coordinate systems with the same
first coordinate one must therefore transport the other
coordinates as well, or project as in \eqref{cutextension}.

For the simultaneous splitting of several independent
variables take the product of the triangular permutations,
and use all the opposite pairs in the original product
decomposition. This gives the required joint choice in
\eqref{splitidentity} and the cancellation following it.

\Needspace{4\baselineskip}\proofstep{The simultaneous rank identities}
We first establish the rank and length identities.
The interpolation estimates over the resulting spaces
will be treated separately.

\begin{proposition}[Simultaneous ranks and pure lifts]\label{commonranks}
Assume the binary matrix realization of Input~\ref{taginput}
and the disjoint product rules of Section~\ref{boxprod}.
For every finite binary box, finite positive dyadic breakpoint
list and finite set of primes assume the hypotheses of
Proposition~\ref{addprimes}, including \eqref{rawprime}, with
the same global integral $J$ and with arbitrary shifts.
Assume on each such system the comparisons of
Theorem~\ref{freshfactors} in every appended block.
No consistency of the preliminary prime functions under
enlargement of the system is required.

For the nonnegative binary flags assume the following form of
the common-chain law. On a fixed finite box let all partitions
of $x_1,\ldots,x_m$ belong to one chain. For every finite list
$(i_j,t_j)_{j=1}^k$, with repetitions allowed, and every
expression $P$ formed with $\vee,\wedge$, require
\[
 r\big(P((\mathcal F x_{i_j})(t_j):1\le j\le k)\big)
 =
 \Pr\big(P(\{G_{i_j}\ge t_j\}:1\le j\le k)\big).
\]
On the right $\vee,\wedge$ mean union and intersection,
and $G$ is centered Gaussian with covariance
$C_{ih}=\int\lambda_{x_i}\lambda_{x_h}\dd s$,
where the functions are evaluated at $s$.
The case of two cuts gives \eqref{normalrank}.
For its verification in the Euclidean realization see
Sections~\ref{gausstags} and~\ref{eumodel}.

There is a single generated rational rank space with signed flags
$F_x$ admitting, simultaneously for all primes $p$, pure lifts
and reductions $\bar F_x=R_pF_x$ with the following properties.
\begin{enumerate}
\item Both spaces have mass one. Their two-flag laws are centered
Gaussian with the same covariance, given on a common chain by
\eqref{normalrank}. For $a,\xi\ge0$ on a fixed box $I$ with full observation
flag $E_I$, one has
\[
 F_{\xi x}=\xi F_x,\qquad F_{x^{[a]}}=F_x\boxplus aE_I.
\]
On disjoint boxes $F_{x\boxplus y}=F_x\boxplus F_y$.
The same identities hold after reduction. Translation on
the same box by the same nonnegative weight preserves
the distance of any two original flags on that box.
For the signed rational flags on one common chain,
the finite expression identity holds with $F$ in place of
$\mathcal F$. At finite primes we use only the two-flag
assertion of this item.

\item For every list in \eqref{reptest} substitute all its
occurrences simultaneously, using the same bijection
for every occurrence on a given copy of a box.
This preserves ranks of finite systems of equations on
these steps, including their projected solution spaces,
over $\Q$ and over each $\overline{\mathbb F}_p$.
At finite precision on the pure lifts take integral equations
and integral output maps, allowing the standard changes of
precision of Lemma~\ref{standardprecision}. Substitute every
occurrence of the generators, including those in a presented
denominator. The standard precision subobjects remain fixed.
The lengths of the resulting images and quotients are preserved.
The rational space also satisfies \eqref{indarray} for
the two closures generated separately on disjoint boxes.
\item The pure lifts preserve products and intersections
with inverse images of integral matrices. They satisfy
\eqref{stepjoins}, \eqref{coldefect} and \eqref{windowloss}.
The reductions preserve ranks and products, commute with
the renamings of finite boxes in \eqref{experimentinvariance},
and satisfy \eqref{frobregular}.
\end{enumerate}
\end{proposition}
\begin{proof}
The two-flag statement concerns pairs of the designated
generators. For example let $X,Y$ be independent uniform
bits, $Z=X+Y\bmod 2$ and $T=(X,Y)$. Then
\[
 [X]\boxplus[Y]=[T]=[X]\boxplus[Z],\qquad
 d([Y],[Z])^2=2\log 2.
\]
Thus these sums cannot all be represented by ordinary
addition on one probability space. For a list of unrelated
filtrations we compare the ranks of the two matrices in
\eqref{rowpresentation} by \eqref{recoverstep}.

Fix a binary realization of the matrix ranks and denote its
column integral by $J$.
Write $J_{\rm bin}=J$ for the integral of this realization,
$J^+$ for its limit under decoding and $J^0$ for the
signed integral in \eqref{signedlimit}. Use the same
superscripts for the prime functions selected below.
The functions used for the final rational and local
constructions are
\[
 (J^*,J_p^*)(V,x,\beta)
 =\lim_{n\to\mathcal U}(J^0,J_p^0)(V,T_nx,\beta).
\]
The same $\mathcal U$ is used for every arity, every
matrix, every shift and every prime. We shall identify
the rational integral with $J^*$ on all admissible tests.

The preliminary bounds in the hypothesis are
\eqref{rawprime} for this $J$, including all changes of shifts.
On each enlarged finite box apply
Proposition~\ref{addprimes} with the same $J$ and the whole
selected set of primes.

In particular each comparison is
available with every appended block on that box, as required by
\eqref{primecontext}. 
We first verify the two invariance properties of $J$ required by
Theorem~\ref{freshfactors}. A permutation $\tau$ of a binary
box acts on balanced words by
\[
 (\omega_1,\ldots,\omega_M)\longmapsto
 (\tau\omega_1,\ldots,\tau\omega_M).
\]
Transport each partition by $\tau$.
In \eqref{tagtensor} the words and the partition
classes are permuted, the blank letters are fixed, and the
positions and weights are unchanged. Thus the full count
restrictions correspond in both directions, giving equal
values in \eqref{rankN}. This applies simultaneously to all
tags in any finite presentation, including the dilations used
in \eqref{cuttag}.

The rank formula \eqref{presdimension}
and continuity for decreasing meets in a finite interval
give equal ranks on the cuts, hence equal integrals at all
shifts. For the common independent factor use \eqref{indarray}
on the input and its kernel, restricted throughout to
nonnegative flags. For each output step, intersect the
column image with the independent step. The rank is the
difference of the ranks for the input and its kernel,
both multiplied by the rank of the independent step.
The finite grid calculation of \eqref{boxgridlaw} thus
applies to the output and the independent flag. Take
finite truncations and refine the grid, using integrability
of both weights.  If $\mu_A$
is the original output law and $\mu_y$ the law of that
tag, then for every choice of shifts
\[
 J(a^{(y)})=r\int t\,\dd(\mu_A*\mu_y)(t)
           =r\int t\,\dd\mu_A(t)=J(a).
\]
Here $\mu_y$ is centered.

In detail, put $U(t)=\prod_i(\mathcal F x_i)(t-\beta_i)$,
$Z(t)=VU(t)$ and $D(q)=(\mathcal F y)(q)$. Then
\[
 V(U(t)\odot D(q))=Z(t)\odot D(q).
\]
Indeed the inclusion follows from linearity, and
\eqref{indarray} gives the dimension of the left side as
\[
 \bigl(r(U(t))-r(U(t)\cap\ker V)\bigr)r(D(q))
       =r(Z(t))r(D(q)).
\]
For the extended columns take the joins over $t+q\ge u$
in this identity. Finite joins commute with the column
image, and increasing joins follow by rank continuity.
By \eqref{indweights} the result is the output at level
$u$ for the extended test. Its normalized law, when the
output arity is positive, is therefore the convolution in
\eqref{boxgridlaw}. The positive tail is bounded by the
sum of the input tails and the negative tail by the sum
of the lower tails at the designated basis columns.
For zero outputs both integrals vanish.

On each dyadic grid use the two finite averages in the
proof of Theorem~\ref{freshfactors}.  Both transformations
preserve $J$ at every shift, hence preserve $\mathcal W(a)$
and $R(a)$.  This gives \eqref{primecompact} for the
averages.  The common factor error at stage $m$ in
Theorem~\ref{primesequence} is at most $2C_V/m$ in the
sum of absolute differences weighted by $\log p$.
Use the single subsequence of Theorem~\ref{primesequence}
for all matrices, shifts and primes. We may equally take
an ultrafilter containing its tails. In particular when a
permutation or an independent extension acts only on $a$,
the identity in the presence of any further test $u$ follows
from additivity,
\[
 J_p(a'+u)-J_p(a+u)=J_p(a')-J_p(a)=0.
\]
Only the columns of $a$ have to be independent of the
extension. No assumption on the support of $u$ is needed.

Here $a+u$ denotes a direct sum. If extra columns have the
same output space, include them in $a$ and adjoin the factor
to every column of the enlarged matrix, on coordinates
disjoint from their union of supports.

Use Sections~\ref{binarylift}--\ref{signed} for
Input~\ref{prelimreal}. In a comparison with an appended
block translate every column on the union of the supports
by the same $a$. Restricting the translated test back to a
smaller box removes a common independent factor from its
columns.

Thus the limit in \eqref{signedlimit} is independent
of the enlargements. For a fixed matrix and shifts, take
\eqref{entropyheight} first on each finite set of primes
and pass to the limit as above. Proposition~\ref{directcolumns}
applied to the signed pairs now gives \eqref{removeblocks}
before any local pure lift is chosen.

\proofstep{The signed rational flags}
Write $F_x^0$ for the signed flags before taking weighted copies,
and $E_I^0$ for the flag of the full observation on $I$.
Compute a common-chain law on the box $I$ on which the
partitions are comparable. On this box choose $b\ge0$ making
the entire list $x_i^{[b]}$ nonnegative. At each binary depth
their positive readings and the decoded full observation are on
one chain.

Apply the common-chain hypothesis to this list, with
the decoded full observation included. The successive
entropy intervals give a simultaneous choice of Gaussian
coordinates. Only the finite expressions in cuts on
this particular chain are needed.
For the decoding limit, index the successive intervals by
the original chain, allowing zero increments, and couple
all depths $k$ by the same independent standard normals $N_l$.
For the positive readings and the decoded full observation,
write $s_{il}$ for the coefficient on interval $l$ and
$d_{kl}$ for its entropy increment at depth $k$. Then
\[
 G_{ki}=\sum_l s_{il}\sqrt{d_{kl}}N_l,\qquad
 \mathbb E|G_{ki}-G_i|^2
 =\sum_l s_{il}^2(\sqrt{d_{kl}}-\sqrt{d_l})^2\longrightarrow0 .
\]
The interval from the decoded full observation to binary
equality has coefficient zero throughout. If $G_i=0$
almost surely, all its coefficients on strict refinements
vanish, so $G_{ki}=0$ as well. Otherwise $\Pr(G_i=t)=0$ for each $t$. Hence every fixed finite expression
has the asserted limiting rank. In particular this argument
compares the whole list on one probability space without
assuming that the covariance matrix is invertible.

In particular the same
$G_H$ occurs in every column of the quotient calculation.
In the successive quotients of \eqref{gradedidentity} the
corrected weights on a mesh $\pi$ are
$G_i-b\lfloor G_H\rfloor_\pi$. They differ from $G_i-bG_H$
by at most $b|\pi|$. To check the ranks at thresholds
$t_i$, put $Z_i=G_i-bG_H$ and
$Z_i^\pi=G_i-b\lfloor G_H\rfloor_\pi$. Then
\[
 \{Z_i\ge t_i\ \forall i\}
 \subseteq\{Z_i^\pi\ge t_i\ \forall i\}
 \subseteq\{Z_i\ge t_i-b|\pi|\ \forall i\}.
\]
The middle probability is the intersection rank on the
mesh by Section~\ref{signed}. The outer probabilities tend
to the same limit by continuity from above. Indeed, writing
$\sigma_i^2=\mathbb E Z_i^2$, the excess is at most
\[
 \frac{b|\pi|}{\sqrt{2\pi}}\sum_{i:\sigma_i>0}\sigma_i^{-1}
\]
by the union bound once $b|\pi|$ is smaller than each
strictly positive threshold of a constant coordinate.
This includes singular joint laws and retains the entire
step of a constant coordinate at zero.
Hence the limiting covariance is
\[
 \mathbb E((G_i-bG_H)(G_j-bG_H))
 =\int_0^{\log|\Omega_I|}
       (\lambda_{x_i^{[b]}}-b)(\lambda_{x_j^{[b]}}-b)\dd h
 =\int_0^{\log|\Omega_I|}\lambda_{x_i}\lambda_{x_j}\dd h .
\]
At zero variance use the zero flag, including its full step at
zero, as in Section~\ref{signed}. The independence of the
limiting integrals from the box, followed by \eqref{recoverstep}
and \eqref{rowpresentation}, transports the resulting step ranks
to the common system. This order matters since extending signed
filtrations to a larger box can destroy comparability.

For three centered flags $X,Y,W$, suppose the pairwise moments
satisfy
\[
 \begin{gathered}
 c=(X,Y)_0,\qquad \|W\|^2=\|X\|^2+2c+\|Y\|^2,\\
 (W,X)_0=\|X\|^2+c,\qquad (W,Y)_0=\|Y\|^2+c .
 \end{gathered}
\]
Then $d(W/2,X)^2=d(W/2,Y)^2=d(X,Y)^2/4$ by expansion.
The midpoint inequality \eqref{flagmid}, extended by clipping
as after \eqref{signedmetric}, gives
\[
 d\big(W/2,(X\boxplus Y)/2\big)^2
 \le \tfrac12 d(W/2,X)^2+\tfrac12 d(W/2,Y)^2
                           -\tfrac14 d(X,Y)^2=0 .
\]
Thus $W=X\boxplus Y$. For $X=F_x^0$, $Y=aE_I^0$ and
$W=F_{x^{[a]}}^0$, $a\ge0$, the moment identities follow
from the three functions $\lambda_x,a,\lambda_x+a$ on $I$.
For $X=F_x^0$, $Y=F_y^0$ on disjoint boxes and
$W=F_{x\boxplus y}^0$, they follow with $c=0$ from
\eqref{signedmetric} by setting the unused arguments equal
to zero. Also $d(F_{\xi x}^0,\xi F_x^0)=0$ for $\xi>0$
by the functions $\xi\lambda_x,\lambda_x$.
For unrelated $x,y$ on $I$, simultaneous translation by $a$
preserves distance by replacing $b$ by $b+a$ in the distance
limit preceding \eqref{signedmetric}.

\proofstep{One family of copies for all presentations}
For each $n$ partition the countably many coordinates of each
alphabet size into infinite sets indexed by $(d,k)$ in
\eqref{divweights}. Map the coordinates of that size bijectively
onto each corresponding set. On any finite list each injection
restricts to a renaming, and its restriction to a smaller
support is unchanged. This defines $T_n$ simultaneously for
all finite supports. In particular the images of two disjoint
supports remain disjoint even after taking all the copies.

Use the rank ultraproduct of Section~\ref{replica} with the
same ultrafilter for every arity and test, and take the closed
system generated by the steps $[(F^0_{T_nx}(t))_n]$.
It contains the full step of the zero flag and thus has mass
one.

Before replication the two-box quotient calculation
\eqref{doublesection}--\eqref{chainboxmeet}, followed by
\eqref{recoverstep} on the two presentations and their
array, gives \eqref{indarray}. Thus all occurrences of the
two systems use the same signed integral, including the
equations and the maps to their images. See also Theorem~\ref{relativeindependent}.
Consequently \eqref{boxgridlaw} convolves the pair laws of
the copies. For any $x,y$ let $\Sigma(x,y)$ be the covariance
matrix for $F_x^0,F_y^0$. The covariance after the finite
replication is
\[
            \sum_{d,k} w_{d,k}^2\Sigma(x,y)=\Sigma(x,y).
\]
As in Lemma~\ref{gaussall}, let $\mu$ be their original two-flag law.
Using one renaming of the union of the supports in each
copy, \eqref{boxgridlaw} gives, for $z\in\R^2$,
\[
 \widehat\mu_n(z)
 =\prod_{d,k}\widehat\mu(w_{d,k}z).
\]
The factors here correspond to copies of the pair.
In particular the entries of a pair have not been
separated. Put $c_z=z^{\mathsf T}\Sigma(x,y)z/2$. Since
$\log\widehat\mu(uz)=-c_z u^2+u^2\epsilon_z(u)$ near
zero with $\epsilon_z(u)\to0$, the error in the sum
of these logarithms is at most
$\sup_{0<u\le\max w_{d,k}}|\epsilon_z(u)|$. By L\'evy's continuity
theorem~\cite[Theorem~3.10.5]{durrett}, the limiting pair law
is $N(0,\Sigma(x,y))$. The covariance
of this law is the initial pairing by construction,
without passing an unbounded function through weak
convergence. A constant coordinate has its whole step
at zero in every copy. Remove that coordinate before
using continuity of the remaining upper rectangle.
Thus all the preceding pairwise moment
identities hold in the final system. Applying the midpoint
argument there gives both addition and translation. In
particular no common translation on the copied box is needed
when the individual translations are $a w_{d,k}$.

For a finite list on one chain the same conclusion holds
jointly. Indeed on the successive quotients, finite sums
and intersections of the corrected cuts correspond to
unions and intersections of their events within each
interval of $G_H$. This follows by deleting the cells
above the upper endpoint, as in Section~\ref{signed}.
Indeed take a finite family of cuts including $H(u),H(v)$.
Replace each expression $D$ by its event $E_D$ in the
common-chain law. If two such events agree up to null sets,
the ranks of the two expressions and of their meet coincide,
so the expressions coincide by faithfulness. Hence the
distributive identities for these events hold in the lattice
generated by the chosen cuts. On the interval $H(u)/H(v)$
the operation
\[
 D\longmapsto ((D\cap H(u))+H(v))/H(v)
\]
therefore respects both sums and intersections on this lattice.
Its rank is $\Pr(E_D\cap\{u\le G_H<v\})$. For a corrected
cut apply this identity with its threshold translated by
$b u$ on the interval $[u,v)$. Summing over intervals
gives the joint expression for the rounded weights. The
omitted intervals in a finite truncation have total mass
bounded by the omitted marginal mass of $G_H$.

For a finite expression $P$ in sums and intersections, the
event of $P$ is increasing in each constituent event.
Replacing $Z_i$ by $Z_i^\pi$ can change it only on
\[
 \bigcup_i\{t_i-b|\pi|\le Z_i<t_i\}.
\]
The probability tends to zero, even for singular covariance.
In particular, if $Z_i=0$ almost surely and $t_i=0$,
the strict upper inequality excludes the atom at zero. Consequently
the signed cuts on the original chain still have this
property by \eqref{recoverstep} and \eqref{rowpresentation}.

On a finite mesh in copy $c$ write $D_{c,j}$ for the
intersection at a tuple $j$ of cuts, ordered by increasing
subobjects and including the full step in each coordinate.
Put $D_{c,j}^-=\bigvee_{h<j}D_{c,h}$. By the expression
identity in that copy,
\[
 p_{c,j}=r(D_{c,j})-r(D_{c,j}^-)
        =\Pr\{\text{the cell in copy $c$ is }j\}.
\]
Now order the tuples $J=(j_c)_c$ by a linear extension
of their product order. On adjoining $\bigcap_cD_{c,j_c}$,
the preceding join contains each face obtained by replacing
one $D_{c,j_c}$ by $D_{c,j_c}^-$. To see this, distribute the
intersection with the remaining factors over the defining join
using the rank product for disjoint boxes.
Abbreviate the last factor and its lower face by
$D,D^-$, and write $A$ for the intersection in the other
factors and $A^-$ for the sum of its lower faces.
For a fixed object in one box, intersection with it
preserves sums in the other box. Indeed this follows by
subtracting the rank of the intersection from the sum of
the two ranks and applying \eqref{indarray}.
Consequently the preceding join contains
$(A^-\cap D)+(A\cap D^-)$. The intersection of these
two terms is $A^-\cap D^-$. Hence the rank left in
$A\cap D$ after removing these faces is
\[
 (r(A)-r(A^-))(r(D)-r(D^-)).
\]
Induction gives the product of the single-copy increments.
Thus the increment in \eqref{boxgridlaw} is at most
$\prod_c p_{c,j_c}$. These upper bounds
sum to one and the last join is the full space. Hence
each bound is attained. Any lower set can be placed first
in a linear extension, so its rank is its product measure.
Every coordinate sum and every intersection of its upper
cuts is represented by a lower set in this product grid.
The event for $\bigcap_c D_{c,j_c}$ is the lower rectangle
ending at $J$. Removing all strict lower rectangles leaves
just cell $J$. If $L(A)$ denotes the join for a lower set $A$ in
the product grid and $\mu$ the product of the cell laws,
then $L(A\cup B)=L(A)\vee L(B)$ and
\[
 r(L(A)\wedge L(B))
 =\mu(A)+\mu(B)-\mu(A\cup B)
 =r(L(A\cap B)).
\]
The inclusion $L(A\cap B)\le L(A)\wedge L(B)$ is therefore
an equality.

For fixed $n$ remove the truncation and refine the mesh.
The sums converge in quadratic distance, so their cuts
converge in rank distance at each nonconstant marginal
by Section~\ref{binarylift}. A constant coordinate can
be kept zero on every mesh. The resulting joint law is
that of $\sum_{d,k}w_{d,k}G^{(d,k)}$ for independent copies
of one Gaussian vector $G$. It equals the law of $G$ since
$\sum_{d,k}w_{d,k}^2=1$. This argument precedes the
ultralimit and requires no comparability on the enlarged box.

To check the integral in all arities, take an admissible
$V$ with $r$ outputs, choose a set $B$ of its standard
basis columns and put
\[
 Q_n(t)=r\left(\sum_i v_i F^0_{T_nx_i}(t-\beta_i)\right),
 \qquad Q(t)=\lim_{n\to\mathcal U}Q_n(t).
\]
Here $r(\cdot)$ denotes rank. The latter function is the
output rank of the displayed ultraproduct, since the
column image is a finite presentation. If $G_i$ has the
centered normal law of the $i$th marginal, unchanged by
$T_n$, then for $A>0$
\[
 \int_A^\infty Q_n(t)\,\dd t
 \le\sum_i\mathbb E(G_i+\beta_i-A)_+,\qquad
 \int_{-\infty}^{-A}(r-Q_n(t))\,\dd t
 \le\sum_{i\in B}\mathbb E(-A-\beta_i-G_i)_+ .
\]
The first bound uses all the columns, and the second
uses only the designated basis. On $[-A,A]$ the upper
and lower sums for the decreasing $Q_n$ differ by at
most $r$ times the mesh width. Taking the ultralimit of
these finite sums, refining the mesh and then letting
$A\to\infty$ gives
\[
 \int_{\R}(Q(t)-r\mathbf1_{\{t<0\}})\,\dd t
       =J^*(V,x,\beta).
\]
This includes every matrix obtained by adjoining further
columns. Only now take left derivatives. Apply \eqref{recoverstep} to the tests with an
appended identity and \eqref{rowpresentation} to the
equation and output matrices. The same calculation for
the sum of any two presentations determines their rank
distance. Thus the whole generated system, in every
arity, realizes the chosen $J^*$.

For finite presentations $S,T$ on disjoint supports, of
arities $r,s$ respectively, let $S_n,T_n'$ be the presentations
on the copied steps. The defining intersection of the array
conditions is itself a finite presentation. Hence
\[
 \dim(S\odot T)=\lim_{n\to\mathcal U}\dim(S_n\odot T_n')
 =\lim_{n\to\mathcal U}(\dim S_n)(\dim T_n')
 =\dim S\dim T .
\]
With $\delta$ the rank distance, intersection with a fixed
condition is nonexpanding, so
\[
 \delta(S\odot T,S'\odot T')
        \le s\delta(S,S')+r\delta(T,T').
\]
This extends the identity to the two generated closures.

Here the two closures are taken separately, using only
steps supported on the corresponding box in each case.
For each $n$ the three presentations of $S,T,S\odot T$
use the same coordinate injections. This applies also to
the repeated occurrences of a step in the equations
defining the two array conditions.

This completes the rational assertions about the laws of
the cuts. At a prime we first prove equality of the two
column integrals by \eqref{pcube}. We then construct
the pure steps and the lifts of presentations using
\eqref{preindex}. Only after these constructions will we
apply Theorem~\ref{intervalkernels} to $(1,1)$ and deduce
the two-flag law on reduction from \eqref{stepjoins}.

For each prime use \eqref{precision} with the replicated
$J_p^*$ and the same rational step model realizing $J^*$.
Indeed if $y$ is supported off the common box of the $x_i$,
then $T_n y$ is supported off the union of the copied boxes
for the $x_i$, and
\[
 T_n(x_i\boxplus y)=T_n x_i\boxplus T_n y .
\]
The common factor identity thus holds before taking the
ultralimit, for both orders of a pair and every shift $t$.
It passes to $H_p$ in Input~\ref{pairrules}. The comparisons
in Section~\ref{pstruct} pass to the same limit since the
substitution respects repeated arguments, block sums and
the zero filtration.

For a permutation $\tau$ of the original box let
$\tau_n$ act by the conjugate of $\tau$ on each of the
disjoint copies and fix the remaining coordinates. Then
$T_n(\tau x)=\tau_n(T_n x)$. Permutation invariance of
$J_p^0$ applied to both orders of the copied pair passes
to the limit and gives $H_p(\tau x,\tau y;t)=H_p(x,y;t)$.

By Proposition~\ref{oneprimesupport} the limiting functions
satisfy \eqref{entropyheight}. Here we use \eqref{localvol}
in the form proved at the end of Section~\ref{localmodel},
by adjoining identity columns and then removing their
common lower bound. This calculation precedes the choice of pure lifts.
The preceding pair laws and common factor identity, together
with Section~\ref{locquad}, now give Input~\ref{pairrules}.
Apply Lemma~\ref{pairexact}, and then Lemma~\ref{pureonray}
using the saturated subobjects of Section~\ref{satproof}.
This fixes $P_x(b)$ for every generator and cut before
any equation on the generators is prescribed.

Indeed, apply Proposition~\ref{graphatdepth} to a product
$U$ of generating steps, their local product $P$, and
an integral matrix $V$. With $C$ the right side of
\eqref{preindex}, independent of the depth $m$, we have
\[
 0\le r(VU)-\frac{\ell_m(VP)}m
       \le \frac{C}{m\log p}.
\]
Thus \eqref{satlimit} gives $r(\widehat{VP})=r(VU)$ at
each prime. In fact for $k$ inputs, $r$ outputs and entries
$|V_{ji}|\le H$ we have
\[
 \sup_{p,V,U}\left|r(VU)-\frac{\ell_m(VP)}m\right|
 \le\frac{k\log2+r\log(1+kH)}{m\log2}.
\]
The lifts in $P$ were fixed on the rays. Varying $k,r,H$
after taking this limit gives the identity for all integral
matrices on that family. The full generator $F_0(0)$ lifts
to $O$ by \eqref{rayrep} and purity.
Here is a direct construction on all presentations using
only these ranks. In \eqref{rowpresentation} write $P$ for the product of the generating
lifts and put
\[
 S=B(U\cap\ker C),\qquad W=\binom C B,\qquad
 K=P\cap\ker C,\qquad H=\widehat{BK}.
\]
In each arity write $E_m=\Lambda/p^m\Lambda$,
$E_0=0$, $\pi_{n,0}=0$. At depth zero all images and
kernels in this quotient are zero and have length zero.
Put $R_n=\ker(C|_{P_n})$.
For $0\le m\le n$ purity gives
$P_n\cap\ker\pi_{n,m}=p^mP_{n-m}$.
The restriction of $C$ to these last layers is the
translate of its action at precision $n-m$. Thus
\[
 \ker(\pi_{n,m}|_{R_n})=p^mR_{n-m},\qquad
 |\pi_{n,m}R_n|_p
 =m r(P)-\big(\ell_n(CP)-\ell_{n-m}(CP)\big).
\]
Here $p^m$ denotes translation of the interval, also
for real $m$. For fixed $m>0$ the projected kernels
decrease to $K_m$ by Section~\ref{satproof}. Applying
\eqref{incsat} with shift $n-m$ and letting $n\to\infty$
gives
\[
 |K_m|_p=m\big(r(P)-r(\widehat{CP})\big).
\]
Hence $K$ is pure and $r(K)=r(P)-r(\widehat{CP})$.
This calculation holds for every pure domain and
integral matrix. For the present product
$r(\widehat{CP})=r(CU)$ by \eqref{preindex}.
Write $d_n(V)=n r(VU)-|VP_n|_p$ and $X_n=BR_n$. In particular $d_0(V)=0$. By \eqref{incsat} and
\eqref{preindex} the function $n\mapsto d_n(V)$
is nonnegative, increasing and bounded by
$c(V)/\log p$ with $c(V)$ as in
Proposition~\ref{stackedlift}. Then
\[
 \begin{aligned}
 |R_n|_p-|K_n|_p&=d_n(C),\\
 |X_n|_p&=|WP_n|_p-|CP_n|_p
       =n r(S)+d_n(C)-d_n(W),\\
 0\le |X_n|_p-|BK_n|_p&\le d_n(C).
 \end{aligned}
\]
Thus \eqref{incsat} gives $r(H)=r(S)$. Since
$BK_n\le X_n\cap H_n$, it follows that
\[
 [X_n:H_n]_p\le d_n(C),\qquad
 [H_n:X_n]_p\le d_n(W).
\]

In particular the meet of two pure subobjects $A,B$ of
the same unit lattice is pure. Apply the kernel formula
just proved to the difference on $A\oplus B$. Its closed
kernel is the diagonal copy of $A\cap B$. Projection to
the first coordinate on this kernel is injective at each
precision, so the image has linear lengths as well.
This reasoning projects the closed kernel and does not
identify it with the kernel after reduction.

For two presentations use their product and equate the
outputs. The resulting closed image lies in both closed
images, so its saturation lies in $H\cap H'$. At precision
$n$, imposing all equations and retaining the output at
this same precision gives exactly $X_n\cap X'_n$. Write $C''$ for the constraints of this joint
presentation and $H''$ for its saturated output.
Since $H''_n\le H_n\cap H'_n$, contraction of directed
length under intersection gives
\[
 0\le |H_n\cap H'_n|_p-n r(S\cap S')
 \le d_n(W)+d_n(W')+d_n(C'').
\]
Indeed compare first with $X_n\cap X'_n$, then with
$H''_n$. The right side is bounded independently of $n$
by \eqref{preindex}.
The closed meet is pure and projects inside this intersection.
Thus $r(H\cap H')\le r(S\cap S')$, proving equality with the
lift of the product presentation. This proves independence
of presentation and preservation of meets and rank distance.
Products are preserved since a common division parameter
suffices for a finite product of saturations.

For an integral matrix $T$ and a pure target $D$, let
$A=\Gamma_T\cap(\Lambda_{\rm src}\times D)$.
The graph is pure, since its projection onto the source
is an isomorphism at every precision. Thus $A$ is pure
by the meet calculation. Its projection to the source
is injective at every precision, so $T^{-1}D$ in the
unit lattice has linear lengths and is pure.
Indeed, write $\Gamma_n$ for the projected graph at depth
$n$. The first coordinate is injective on $\Gamma_n$.
At fixed $t>0$,
\[
 A_t=\bigwedge_{n\ge t}
    \pi_{n,t}\big(\Gamma_n\cap
          ((\Lambda_{\rm src})_n\times D_n)\big)
    \le \Gamma_t .
\]
On the interval of subobjects of $\Gamma_t$ the first coordinate
projection is an order isomorphism onto the interval of subobjects
of $(\Lambda_{\rm src})_t$, with inverse induced by $x\mapsto(x,Tx)$.
It therefore preserves the indicated meet.
Thus the projected inverse image has length
$|A_t|_p=t\,r(A)$, even when the kernel of the reduced
equation at $t$ is larger than the projection of its
closed kernel.

Taking $D=\widehat{TBK}$ shows
$BK\le T^{-1}D$, whence $H\le T^{-1}D$ by minimality of
saturation. Since $BK\le H$, we obtain
$\widehat{TH}=\widehat{TBK}$.

Replace $B$ by $TB$ in the calculation of $|X_n|_p$ and put
$W_T=\binom C{TB}$. Then
\[
 \begin{aligned}
 |TB R_n|_p&=n r(TS)+d_n(C)-d_n(W_T),\\
 0\le |TB R_n|_p-|TB K_n|_p&\le |R_n|_p-|K_n|_p=d_n(C).
 \end{aligned}
\]
\[
 n r(TS)-d_n(W_T)\le |TBK_n|_p\le |TH_n|_p
 \le |(\widehat{TBK})_n|_p=n r(TS).
\]
The upper bound uses $\widehat{TH}=\widehat{TBK}$.
Thus taking the supremum over integer $n$
and summing with weights $\log p$ bounds the index of $T$
by the constant in \eqref{preindex} for $\binom C{TB}$ on
the original product. This bound uses no height.

Indeed for any finite set $P$ of primes the quantities
$d_n\bigl(\binom C{TB}\bigr)$ increase at each prime with $n$.
Thus the sum of their suprema on $P$, weighted by $\log p$,
is the limit of the sums at a common integer depth and is at
most $c\bigl(\binom C{TB}\bigr)$. Now take the supremum over $P$.

The graph of $T$ on the unit lattice is the lift of the
rational graph. Indeed its presentation with free source has
integral image $\Gamma_T$, already pure.
Intersect it with the product of source and target lifts.
Projection to the source has zero kernel at every
precision on this intersection. Its image therefore
has linear lengths and is pure. The image and meet
identities just proved give
\[
 (S\cap T^{-1}V)^\circ=S^\circ\cap T^{-1}V^\circ .
\]
For two pure objects put $z_n=|H_n\cap H'_n|_p$
at integer depths $n\ge0$. The kernel calculation
for the difference map on $H\oplus H'$ shows that
$z_n-z_{n-1}$ is the length of the projection of
$H_n\cap H'_n$ to depth one. These lengths decrease to
$r(H\cap H')$. Thus $z_n/n$ decreases to the same limit.
For any $t>0$, projection of the closed meet into
$H_t\cap H'_t$ gives
\[
 \frac{\delta_p(H_t,H'_t)}{t}\le \delta(H,H')
 =\sup_{n\in\N,\ n\ge1}\frac{\delta_p(H_n,H'_n)}n .
\]
For a rank Cauchy sequence of words, take limits
at each prime and precision. Projection is continuous,
and linearity of the lengths passes to the limit. The purity criterion following \eqref{incsat} applies.
The Cauchy bound on a tail is independent of the
prime and the normalized depth. Fixing one word
in this tail, pass to the limit in the other variable
at each prime and integer depth, then take the supremum.
This proves convergence in pure rank distance uniformly
over the primes.

Rank-nullity for the difference map gives
$r(\widehat{A+B})+r(A\cap B)=r(A)+r(B)$
for pure $A,B$. Thus meeting a fixed pure object
contracts rank distance. For integral $T$, rank-nullity
on $A$ and $A\cap B$ gives
\[
 r(\widehat{TA})-r(\widehat{T(A\cap B)})
 \le r(A)-r(A\cap B).
\]
The subtracted image lies in both saturated images.
Applying the same bound with $A,B$ interchanged proves
contraction for saturated images. The graph description
then gives continuity of restricted inverse images.

To compare with Proposition~\ref{stackedlift}, put
$E=\widehat{WP}$ and let $T$ be projection onto the
$C$ coordinates. Since $CP\le TE\le\widehat{CP}$,
the kernel of $T$ on $E$ is pure of rank
$r(WU)-r(CU)=r(S)$. It contains $0\oplus BK$ and hence
$0\oplus H$. Equality of pure ranks identifies the
two constructions. In particular \eqref{graphsliceerror}
holds for this lift with the same two depths at all
primes before the degree is chosen.

For \eqref{coldefect} use Theorem~\ref{finiteorder}
with the finite graph argument of
Theorem~\ref{finiteraygraph}, or
Proposition~\ref{directordered} in the completion.
The calculation in Lemma~\ref{pureonray} gives the
limit at every fixed precision. The identification
$F_x(b)^\circ=P_x(b)$ above therefore gives
\eqref{liftlimit}. Alternatively, both
\eqref{liftlimit} and \eqref{liftdefect} follow from
Proposition~\ref{localfromsteps}, so that
Proposition~\ref{orderedcols} applies.
For each fixed product of generating steps and ordered
family of columns ending in the full space, a maximizer
in \eqref{coldefect} bounds the entire sum over primes.
The allocation may depend on this family. The functions
$J,J_p$ and the pure lifts have already been fixed in all
arities. In particular every finite enlargement by auxiliary
steps uses the same objects, and the bound for
\eqref{columnscore} on an initial list of steps is
independent of the enlargement. The argument takes no
limit uniformly over the sizes of the matrices.

At depth one the same construction gives
\[
 \begin{aligned}
 r(R_p(S))&=r(S),\\
 r(R_p(TS))-r(\bar T R_p(S))
   &=\big[(TS)^\circ:T S^\circ+p(TS)^\circ\big]_p
   \le\big[(TS)^\circ:T S^\circ\big]_p .
 \end{aligned}
\]
Indeed $(TS)^\circ\cap p\Lambda=p(TS)^\circ$.
For example $T=pI$ on a nonzero $S$ gives zero image
after reduction and loss $r(S)$, even though the saturated
image is $S^\circ$.

For \eqref{frobregular} restrict a residue test to a
finite field of definition as in Section~\ref{fieldextension}.
In the regular representation the Frobenius matrix
fixes the product of copies of the descended input as
a subspace, and conjugates the test to its coefficientwise
$p$th power.

The output ranks agree before division by
the extension degree. This uses only invertibility of
Frobenius. Neither this calculation nor \eqref{preindex}
excludes $p=2,3,5$. In particular the comparison of a
pair in Lemma~\ref{pairexact} needs only
$\log2/\log p\le1$. The separate condition of
unramifiedness in Section~\ref{resfield} is used when
splitting the full coefficient space over a number field.

In Proposition~\ref{purestepsum} the test $(1,1)$ has
zero loss at every dilation and all shifts by
Lemma~\ref{pairexact}. Thus \eqref{stepjoins} applies to
each pair of generating steps. In particular, let $U,V$ be steps of the two flags and put
$\bar U=R_p(U)$, $\bar V=R_p(V)$. Reducing the pure sum in
\eqref{stepjoins} gives $R_p(U+V)=\bar U+\bar V$. Hence
\[
 \begin{aligned}
 r(\bar U\cap\bar V)
 &=r(\bar U)+r(\bar V)-r(\bar U+\bar V)\\
 &=r(U)+r(V)-r(U+V)=r(U\cap V).
 \end{aligned}
\]
Since $R_p(U\cap V)\le\bar U\cap\bar V$, faithfulness gives equality.
For two finite chains, \eqref{twogridpure} now identifies the
grids and their ranks. Thus for finite roundings of a pair, reduction
commutes with adding the two weights on the grid. Pass
to the original flags by clipping and refining the mesh.

For $m>0$ write $P=P_{p,m}$ for the projection
$S\mapsto(S^\circ)_m$ and normalize the length on
the target by $r_m=|\cdot|_p/m$. By purity this map
is increasing and rank preserving. On nested pairs
it preserves the rank distance, so it carries
left-continuous flags to left-continuous flags with
the same marginal laws. For two square-integrable
flags put
\[
 E(s,t)=r_m(PX(s)\cap PY(t))-r(X(s)\cap Y(t))\ge0 .
\]
Then
\[
 d(X,Y)^2-d(PX,PY)^2=2\int_{\R^2} E(s,t)\,\dd s\,\dd t.
\]
Indeed clip both weights to $[-A,A]$, add $A$ and
integrate the joint upper tails on the square.
The marginal terms cancel. Let $A$ increase, using
quadratic convergence for the clipped weights and
monotone convergence on the right.

In particular $P$ is nonexpanding. Apply \eqref{flagcn}
to $PX,PY$ with third point $P((X\boxplus Y)/2)$.
Since $P$ commutes with nonnegative dilation,
\[
 d(P(X\boxplus Y),PX\boxplus PY)^2
 \le d(X,Y)^2-d(PX,PY)^2 .
\]
For two original observations \eqref{stepjoins}
gives $E(s,t)=0$ at every depth by the preceding
dimension calculation. Thus the sum is preserved at
every depth, including $P_{p,1}=R_p$ over the prime
field. Extension of the residue field preserves these
identities by the regular representation.

For the second assertion let $M$ be a rational matrix with
$r$ output coordinates. Choose positive integers $d_i$
clearing its columns separately. Since $d_i F_{x_i}(u)=F_{x_i}(u)$
as rational subspaces, we have
\[
 Q(t)=\dim\sum_i M_i F_{x_i}(b_i+t)
     =\dim\sum_i (d_i M_i) F_{x_i}(b_i+t),
\]
where $M_i$ denotes column $i$. Use \eqref{reptest} for
the integral columns $d_i M_i$ with shifts $-b_i$ and append
the plain identity $I_r$ with common shift $c$. This gives
equality of \eqref{recoverstep} for all $c$ before and after
substitution. Write $G(c)$ for this common value. For $h>0$,
\[
 Q(0)\le r-\frac{G(0)-G(-h)}{h}
       =\frac1h\int_{-h}^0 Q(t)\dd t\le Q(-h).
\]
In fact $0\le Q(-h)-Q(0)\le
\sum_i r(F_{x_i}(b_i-h))-\sum_i r(F_{x_i}(b_i))$,
by changing one input at a time. Left continuity makes this
bound tend to zero, also when a cut carries an atom. Applying
the squeeze on each list gives equality of the ranks at zero.

For $U=\prod_i F_{x_i}(b_i)$ and
$S=B(U\cap\ker C)$ in \eqref{rowpresentation}, projection
onto the first block gives
\[
       \dim S=\dim\left(\binom C B U\right)-\dim(CU).
\]
Apply the column calculation to the two matrices separately,
using the same copied list of variables. Repeated steps use
the same renaming, and unrestricted variables use the full
step of the zero flag. This proves the assertion for arbitrary
finite systems over $\Q$, including projections that eliminate
auxiliary variables. Applying the formula also to the sum of
two presentations shows that the substitution preserves rank
distance and descends through equality at distance zero.

For the prime tests let $x_i=\mathop{\boxplus}_j x_{ij}$
and let $x'_i$ denote its replacement in \eqref{reptest}.
For any $\xi>0$ the substitution takes $\xi x_i$ to
$\xi x'_i$ by dilating every $x_{ij}$ by $\xi$.
The integral matrix $M$ is unchanged. Write $l,l'$ for
the two lists of tags $(\xi x_i,-\xi b_i)$ and
$(\xi x'_i,-\xi b_i)$, allowing additional zero partition
filtrations at arbitrary shifts. By \eqref{precision}
and Proposition~\ref{simrep},
\[
 R(d,l,M)=R(d,l',M)\qquad
              \text{for all output precisions }d .
\]
Indeed the appended identity columns have zero partition
filtrations with the same shifts $-d_j$ on both sides.
The same assertion holds for a finite list of different
dilations, since \eqref{reptest} uses the same renaming
for every entry on a given box.

More explicitly, at depth $n$ use a standard variable
$w\in O$ and a variable $u$ with tag $(\xi x,-\xi b)$.
Impose $u-w\equiv0\pmod{O_n}$ and retain $w$ modulo
$O_n$. This gives the intersection of the two images at
precision $n$, hence $D_{\xi,n}$ by the standard interval
identification. For several such variables use the direct
sum of the equations, adjoining the integral graph
equations before taking the output. Each shorter
congruence can be read at the greatest precision by
Lemma~\ref{standardprecision}. Consequently the lengths
of these presentations and their sums are determined by
\eqref{precision} on the same substituted list.

Apply \eqref{presdimension} to these mixed precisions.
All equations for projections and shifts have the same
lengths on both sides. At fixed depth $m>0$ first let
$\xi\to\infty$ in the two tests of \eqref{replicasteps},
replacing precision one by $m$. Write
\[
 A_\xi=p^{\xi b}N_p(\xi x),\qquad D_{\xi,m}=((A_\xi\cap O)+p^mO)/p^mO.
\]
By Lemma~\ref{pureonray} the projection $P_m$ of
$F_x(b)^\circ$ lies in $D_{\xi,m}$. Subtracting the length
$m\Pr(G\ge b)$ in the volume formula of that lemma gives
\[
 \delta_p(D_{\xi,m},P_m)=
 \mathbb E\big[(m-\xi(b-G))_+\,\mathbf1_{G<b}\big],
 \qquad G=\|x\|Z .
\]
For $\|x\|>0$ the Gaussian density bounds this by
\[
 \frac1{\|x\|\sqrt{2\pi}}\int_0^{m/\xi}(m-\xi t)\dd t
 =\frac{m^2}{2\xi\|x\|\sqrt{2\pi}} .
\]
For $\|x\|=0$ the error is $(m-\xi b)_+\mathbf1_{b>0}$.
In particular the atom at $b=0$ contributes zero.

For a word \eqref{rowpresentation} at integral depth
$m\ge1$, take $s=v=(k-1)m$ in \eqref{graphslice}
and call its output $Q_{p,k,m}$.
To express the division in \eqref{graphslice} by integral
equations, put $n=s+m+v$ and introduce a standard variable
$w\in O^{r_B}$, where $r_B$ is the number of outputs of $B$.
Use
\[
 Cz\equiv0\pmod{O_n},\qquad
 Bz-p^s w\equiv0\pmod{O_n},
 \qquad\text{output }w\bmod O_m .
\]
Here $s=(k-1)m$ is an integer. Multiplication by $p^s$
identifies $O/O_{n-s}$ with $O_s/O_n$ by the
multiplication rule of Section~\ref{localmodel}.
Thus a solution exists precisely when the second output
is in $O_s/O_n$, and $w$ is then determined modulo
$O_{n-s}$, hence modulo $O_m$. With $P_{i,n}$ replaced by
$D_{i,\xi,n}$ these are finite tests of \eqref{precision}
by adjoining the equations for $D_{i,\xi,n}$ above.
By \eqref{graphsliceerror},
\[
 \delta_p(Q_{p,k,m},(S^\circ)_m)
       \le\frac{c(C)+c(W)}{k\log p},\qquad W=\binom C B .
\]
Here are both directed bounds. Use the preceding notation
$X_n=BR_n$, $R_n=\ker(C|_{P_n})$, $H=\widehat{BK}$,
and denote by $D_{s,v}$ the output in \eqref{graphslice}. Take $m>0$, $s,v\ge0$, $h=s+m$ and $n=h+v$.
For $0\le j\le n$ put $l(j)=|\pi_{n,j}X_n|_p$,
with $l(0)=0$. The full inverse image of $X_n$
in the unit lattice has length $l(j)$ at each
$j\le n$. Thus $l$ is convex by \eqref{incsat}.
In the kernel of $WP_n\to WP_j$, projection onto
the first coordinates has image containing
$p^jCP_{n-j}$ by restriction to $p^jP_{n-j}$.
Its kernel is $0\oplus(X_n\cap\ker\pi_{n,j})$,
of length $l(n)-l(j)$. Since $WP_n\to WP_j$ is
surjective, subtraction gives
\[
 l(n)-l(j)\le (n-j)r(S)+d_{n-j}(C)-d_n(W)+d_j(W).
\]
Using the expression for $l(n)$ and monotonicity of $d_j$
we obtain
\[
 l(h)\ge h r(S)-d_h(W),\qquad
 l(n)-l(s)\le(n-s)r(S)+d_{n-s}(C).
\]
The kernel of $\pi_{n,h}X_n\to\pi_{n,s}X_n$
is the translation by $s$ of $D_{s,v}$. Hence
\[
 \frac{l(h)}h\le\frac{|D_{s,v}|_p}{m}
     =\frac{l(h)-l(s)}m
     \le\frac{l(n)-l(s)}{n-s}.
\]
In particular $|D_{s,v}|_p$ lies between
\[
 m r(S)-\frac m{s+m}d_{s+m}(W),\qquad
 m r(S)+\frac m{v+m}d_{v+m}(C).
\]
For $t\ge0$ the inclusion $p^tR_n\le R_{n+t}$
gives $D_{s,v}\le D_{s+t,v}$ by translating the
selected interval. Projection gives
$D_{s,v+t}\le D_{s,v}$. For fixed $s$ we have
\[
 p^sD_{s,v}=B(\pi_{n,h}R_n)\cap\ker\pi_{h,s}.
\]
Indeed divisibility is tested already at depth $s$.
At the fixed depth $h$ image and intersection are
continuous, and $\pi_{n,h}R_n$ decreases to $K_h$.
Therefore
\[
 \bigwedge_{v\ge0}D_{s,v}=(BK)^{(s)}_m,\qquad
 \bigvee_{s\ge0}\bigwedge_{v\ge0}D_{s,v}=H_m
\]
by \eqref{incsat} and saturation. Thus the lower bound passes to the common
part of $D_{s,v}$ and $H_m$ by increasing $v$. Likewise
$\bigvee_{a\ge s}D_{a,v}$ contains both $D_{s,v}$ and
$H_m$ and satisfies the upper bound. Subtraction gives
\[
 [H_m:D_{s,v}]_p\le\frac m{s+m}d_{s+m}(W),\qquad
 [D_{s,v}:H_m]_p\le\frac m{v+m}d_{v+m}(C).
\]
Apply \eqref{preindex} at the two indicated depths.

Put $n=(2k-1)m$ and $\xi=n^3$. In \eqref{graphslice}
replace each input $P_{i,n}$ by $D_{i,\xi,n}$ and call the
result $Q'_{p,k,m}$. The lengths of the excesses add on a
product. Intersecting with the same congruences and taking
an image cannot increase the excess, and division by $p^s$
identifies intervals of equal length. Thus
\[
 \delta_p(Q'_{p,k,m},(S^\circ)_m)
 \le \frac{c(C)+c(W)}{k\log p}
    +\frac1{2n\sqrt{2\pi}}\sum_{i:\|x_i\|>0}\frac1{\|x_i\|}
    +\sum_{\substack{\|x_i\|=0\\b_i>0}}(n-n^3b_i)_+ .
\]
Indeed the last sum is the exact contribution of the
constant inputs before imposing the equations. Since
$n\ge k$, the constant terms vanish as soon as
$k^2b_i\ge1$ for every positive cut of a constant flag.
The bound is $O(1/k)$ uniformly in $m\ge1$ and $p$ on
any fixed finite list, including its substituted list.
Only the estimate for $Q_{p,k,m}$ in \eqref{graphsliceerror}
is summed over the primes.

In the estimate summed over primes only the two fixed
matrices $C$ and $\binom C B$ enter \eqref{preindex}.
The matrix involving $p^s$ expresses a congruence at
one prime and is used only for equality of the two
presentation lengths there. In particular no bound
uniform in the coefficients of that matrix is required.
For equality at a fixed depth one could also let $\xi$
tend to infinity at fixed $k$ before letting $k$ tend
to infinity. The choice $\xi=n^3$ gives the stated
bound simultaneously at all positive integral depths.

All estimates with a division by the depth use $m>0$.
At depth zero the quotient and the selected output
are zero. A congruence on integral variables at that
depth is vacuous. At any greater precision the full
inverse image of the zero quotient is the entire
unit object in that interval.

More generally take finitely many occurrences $S_j$ at
depths $m_j>0$ with integral equations on the product
and output modulo a prescribed standard precision.
For occurrence $j$ use $M_j=\lceil m_j\rceil$ in the
preceding approximation and project to $m_j$.
Read all the congruences at a common larger precision
by Lemma~\ref{standardprecision}. In particular an output
at the shorter precision is compared by adding its full
standard kernel, never by picking representatives.
For example, at a common depth $M\ge m_j$ an unknown
constrained by $A_j\le O^{r_j}/p^{m_j}O^{r_j}$ ranges over
$\pi_{M,m_j}^{-1}A_j$. For any two such constraints
\[
 \delta_p(\pi_{M,m_j}^{-1}A_j,\pi_{M,m_j}^{-1}A'_j)
       =\delta_p(A_j,A'_j),
\]
since the two inverse images and their meet contain the
same kernel of length $r_j(M-m_j)$. When two readings
come from one unknown, use one variable at the largest
depth and its projections. A map on the smaller quotient
itself must annihilate the corresponding kernel in the
output quotient. Otherwise the image refers to the full
inverse image just described.

A translation of a presented interval by $t\in\R$ is made
on its entire presentation, before identifying its output
with any other variable. Replace each variable height $h$
by $h-t$ and each precision $d$ by $d+t$, including the
standard variables and the equations. The simultaneous
shift rule for \eqref{precision} preserves both lengths
in the stacked difference. The translated tags still
undergo the prescribed substitution. Thus this use of
translation requires no matrix entry $p^t$ for nonintegral $t$.

Denote the exact and approximate outputs by $Y,Y_k$.
For one constant $C$ depending on the presentations,
\[
 \delta_p(Y_k,Y)
 \le \sum_j\delta_p(Q'_{p,k,M_j}(S_j),(S_j^\circ)_{M_j})
 \le C/k.
\]
Indeed the distance on products adds. Intersecting
with the fixed relations, applying the output map and
passing to the quotient are contractions, first for
nested inputs by modularity and then for arbitrary
inputs by passing through their meet. A repeated
unknown is represented by one variable, or equivalently
by imposing the diagonal. All the finite tests on the
right use the same substitution, even though the
dilations $((2k-1)M_j)^3$ may differ. Taking the limit
preserves the lengths of the outputs and their sums.

Here the closure on the source side is taken in the
system generated by the lists allowed in \eqref{reptest},
using the same copying rule throughout. If two words in
that system represent the same source object, applying
the rank identities also to their sum proves that their
images have rank distance zero. This defines the substitution
on the generated system and hence on its rank completion.

For inputs in the rank closure take limits of word
presentations at fixed precisions. Indeed replacing
$S_j$ by a word $T_j$ contributes at most
$m_j\delta(S_j,T_j)$ to the length distance.
The sum of these bounds tends to zero on every fixed
finite list of precisions, uniformly in the prime.
The absolute $O(1/k)$ estimate for varying precisions
above concerns the fixed word presentations.

For an output taken modulo a further presented subobject
$D$, include its presentation in the same substitution.
The relative length is $|Y+D|_p-|D|_p$ in the common
bounded interval, and both terms are preserved by the
preceding argument. A denominator left unchanged must
itself be invariant under the substitution.
For example, let $U,U'$ be the zero cuts of independent
copies of a uniform bit. At depth one their ranks are
$1/2$ and their intersection has rank $1/4$ by
\eqref{indarray} and \eqref{stepjoins}. The image of
$U$ modulo $U$ has rank zero, whereas that of $U'$
modulo the unchanged $U$ has rank $1/4$.

This proves compatibility
for pure lifts without assuming that reduction commutes
with kernels. At depth one apply the presentation formula
over $\mathbb F_p$ to the reduced steps. For a finite
system over $\overline{\mathbb F}_p$ take a single
finite field of definition for all its matrices and use
\eqref{regularmodel}, repeating each step in every basis
coordinate and dividing the rank by the extension degree.

We can prescribe a bijection of the joint alphabets
for each copy. First construct copies with the original
coordinate sizes and let $K$ contain these and the
desired target boxes. Denote by $I$ the union of the
first copies and by $I'$ the union of the target boxes.
The prescribed bijections give a product bijection
$\phi:\Omega_I\to\Omega_{I'}$ because the boxes within
each family are disjoint. Since
\[
 |\Omega_{K\setminus I}|=|\Omega_K|/|\Omega_I|
       =|\Omega_K|/|\Omega_{I'}|=|\Omega_{K\setminus I'}|,
\]
choose any bijection $\psi$ of the two complements.
In the two product decompositions of $\Omega_K$ the map
$(u,v)\mapsto(\phi(u),\psi(v))$ is a permutation.
It carries both the equality relation of each copied
block and equality on its complement to their target
relations. Hence it transports the signed paths at
nonpositive levels as well as the positive observations.
Apply \eqref{experimentinvariance} to this permutation
on the entire list. This also covers a one-point
alphabet by omitting its trivial coordinate. All these verifications precede
the spectral decomposition. In particular the proof
of \eqref{replicasteps} uses no spectral weight function.
\end{proof}

\subsection{The same sampled opposite at every place}\label{oneopposite}
\sectionopening{In this subsection, we specialize this action to Section~\ref{pairedobservations}.
Assume the signed rank laws and pure lifts used in
Section~\ref{listopposite} and the weight function and jet rules of
Section~\ref{sampleproj}. We verify the common choice in
Input~\ref{coupleinput} and the admissibility of the
observation steps used in \eqref{nearflag}.}

\additionalresult
\begin{lemma}[Gluing finite rational distributions]\label{rationalmarginals}
Suppose finitely many rational probability tables
$(a^{(s)}_{ij})_{i,j}$ have the same first marginal $c_i$.
There is a joint rational distribution of $I$ and the
variables $J_s$ with these tables as its $(I,J_s)$
marginals and with the $J_s$ conditionally independent
given $I$. It can be realized with $I$ unchanged by
adjoining one independent finite uniform coordinate.
\end{lemma}
\begin{proof}
On a fibre with $c_i>0$ put
\[
 \Pr(I=i,\ J_s=j_s\ \text{for all }s)
   =c_i\prod_s\frac{a^{(s)}_{ij_s}}{c_i}.
\]
Give the other fibres mass zero. Each conditional factor
sums to one, so summing over all but the $s$th variable
gives $a^{(s)}_{ij_s}$. Let $D$ clear the denominators of
all products of conditional factors. On each positive
fibre assign to $(j_s)_s$ exactly
$D\prod_s(a^{(s)}_{ij_s}/c_i)$ of the $D$ letters of a
new independent uniform coordinate. The assigned counts
sum to $D$ on every such fibre.
\end{proof}\endgroup

Take $\mathcal I$ itself as a single uniform coordinate
$I$ and specify $O_0=[I]^-$ in this product decomposition.
The matched masses in \eqref{injectionbox} and the
residual marginals are rational. On the residual part
use the conditional product of Lemma~\ref{rationalmarginals}
over the common pair, after normalization if the remaining
mass is positive.

For the successive extractions,
first adjoin two independent lists of repair digits, one
for $W$ and one for $W'$, with separate digits for the
different primes. Use the same complete-period rule on
both representatives.
Keep these coordinates, denoted by $D_0,D_1$, throughout.

More explicitly, condition on the common class and write
$W=R+YJ$ by division in each box coordinate,
with $R$ uniform in the given class in $\mathcal B_Y$ and
$J$ independent uniform in $\mathcal B_{N'}$, where $YN'$
is the side length.
In a unit coordinate of $J$ use the actual residue on the first
$p^n\lfloor N'/p^n\rfloor$ letters and a fresh uniform residue
on the remainder. Use the same rule independently for $W'$.
Since $p>Y$, multiplication by $Y$ preserves uniformity modulo
$p^n$. Put $b_p=\bar B_p\bar H_0^{-1}\bmod p^n$.
At each prime set
\[
 E=X_p(W,D_0),\qquad
 F=b_p\big(X'_p(W',D_1)-X_p(W,D_0)\big).
\]
For each $p,h$ use the law of the just constructed
$(I,E,F)$ as the first marginal in the redistribution
following \eqref{injectionbox}. Indeed start with the
matched product record conditionally on $I$, independently
of the repair coordinates given $I$. Its active pair
$(E^*,F^*)$ agrees with $(E,F)$ except on mass at most
$O_L(S^{-200})+2p^n/N'$. Retain the law on agreement.
The two residual marginals have the same image $\lambda$
on pairs, since both initial pair laws were uniform. Couple
their restrictions at each $z$ of positive mass by
$\mu_z\otimes\nu_z/\lambda(z)$. The resulting conditional
law of the record given $(I,E,F)$ is therefore defined on
every fibre of positive probability for the repaired pair.
Pull it back to $(I,D_0,D_1)$ and multiply these conditional
laws over the finite list of $p,h$. By
Lemma~\ref{rationalmarginals} one additional independent
uniform coordinate realizes this product. This preserves
every required joint law with $(I,E,F)$. In particular, the exchange of $W,W'$ and of
$D_0,D_1$ exchanges the two repaired residues exactly.
Conditionally on $(W,D_0)$ the second repaired residue
at each prime is uniform, by uniformity in each class.
All coordinates adjoined to $I$ belong to the complement
used for $O_0$.

For each record take also an independent uniform digit
$D_{p,h}\in\{0,\ldots,p-1\}$ in the complement of $I$,
as in the construction following \eqref{injectionbox}.
Using $0\le F<p^n$, put $V=F+p^nD_{p,h}$.
Then $U,V,R_0,R_1$ have the required product law and
$U+jpV\equiv U+jpF\pmod{p^{n+1}}$ for both sheets.
The digit $D_{p,h}$ is not part of $\mathcal B$.

For the stronger interchange below, instead adjoin for each
$p$ a uniform digit $d_p$ independent of the entire preceding
experiment and of the other new digits. Use this same digit
for all $h$ at $p$, and put
\[
 V=a(F)+p^nd_p\bmod p^{n+1},
 \qquad -p^n/2<a(F)<p^n/2,\quad a(F)\equiv F\bmod p^n .
\]
For each fixed $p,h$, conditionally on all the uncompleted
records this is uniform on the $p$ lifts of $F$. Hence the
required product law for that pair and the value of $U+jpV$
are unchanged. The completed lifts for distinct $h$ at $p$
now coincide. Since $p$ is odd, $a(-F)=-a(F)$, so sending
$d_p$ to $-d_p$ in the interchange negates $V$ exactly.

When the exchange of representatives is not required,
one may instead proceed as follows. At a fixed $p$ glue the resulting
tables over $(I,E,F)$, then glue the tables for the
different primes over $I$. For each pair and prime
the joint law with $I$ is unchanged. Realize this final
conditional distribution by one additional uniform
coordinate as in the lemma. The complement for $O_0$
includes the entire new coordinate, even when its letters
are assigned differently in different fibres of $I$.

Let $A_a=[L_a]$ for the integral observation of node
$a$. It is a partition of $I$ and need not be uniform.
For $g\in\mathfrak G$ fixing $I$ pointwise as a random
variable, the calculation on generators in
Section~\ref{listopposite} and \eqref{experimentinvariance}
give, simultaneously at the chosen places,
\begin{equation}\label{sampletransport}
 R_{\iota_p}A_a=[L_a]_p,\qquad
 R_{\iota_p}(gO_0)=g[I]^-_p,\qquad gA_a=A_a .
\end{equation}

In fact at a continuity threshold $b$ each generating
step extends from a rational word $D_b$. Its restriction
of scalars is $D_b^d$, its height is at most
$b_{\rm ent}(r(D_b))$ by \eqref{hregular}, where
$b_{\rm ent}$ denotes binary entropy, and its pure
lift reduces to the corresponding residue step.
This applies also to $gO_0$, a signed generator on
the enlarged box. For nonzero variance every finite
threshold is a continuity threshold by \eqref{normalrank}.

For zero variance use the zero flag. Clipping and
monotone rounding select a finite chain of these
same steps, with the bottom and top added if needed.
They commute with reduction, including recentering
since the step ranks agree. The mesh estimate following
\eqref{linearentropy} therefore applies uniformly in
$a,g,p$.

We specify the group using just the finite tables
and the precision $S$. Include every shifted partner,
when $h+u_p$ lies outside the original parameter
box. For each pair at each prime write $\mathcal B$
for its uniform observation \eqref{injectionbox}.

As a product its two active coordinates are
$U\bmod p^n,F$, and its auxiliary coordinates are
the highest digit of $U$ and $R_0,R_1$. Adjoin
$l=\lceil S^{200}\rceil$ independent copies of
each such alphabet, with product law over the list
and independent of the old experiment. This gives
one finite uniform box $T$. In its original decomposition
$T=(I,K)$ take
\[
 O_0=[K]\boxplus[T]^-,\qquad
 G=\prod_{i\in\mathcal I}\operatorname{Sym}(I^{-1}(i)).
\]
The earlier complement is extended by all the new
coordinates. No bound on $\log|T|$ is imposed here.
The variances used for the height of $gO_0$ equal
$\log|\mathcal I|$ for every $g\in G$.

Give $(j,h,g)$ the product of its three uniform laws.
All tables in this construction form a finite family at
the chosen precision.  The common variables are retained
in each gluing.  In particular the two sheets of a pair
use one coupling, and at a given prime the shared tuple
$(I,E,F)$ is retained before the different primes are
joined over $I$.  Only the indicated joint marginals
enter the ensuing expectations.

At a fixed prime and for a fixed pair the parametrization
of each $I$ fibre by the transformed $K$ is a uniform
bijection, independently on different fibres. By
Lemma~\ref{matchedcomplements} couple these bijections
to those for $\mathcal B$ on $T$. This uses
$|\mathcal I|\ge|\operatorname{range}\mathcal B|$.
The resulting opposite on $\mathcal B$ has precisely
the law of the full fibre group in
Theorem~\ref{allcomplements}.

Use the same bijections
for the two sheets. For simultaneous comparisons
apply Lemma~\ref{rationalmarginals} over $g$ to the
finite permutation couplings of Lemma~\ref{matchedcomplements}.
Both the law of $g$ and each joint law with $g$ are
unchanged. The group acts on the opposite in the
datum while the residue flags are held fixed.
It need not preserve $U,V,R_0,R_1$.

This last gluing is a probability law on a finite list
of permutations of the already fixed box $T$. It does not
enlarge $T$ or change its fibre groups. For each draw take
one $g$ with the uniform law on $G$, independently of the
sheet and translation parameters. Conditionally on $g$ use
the coupled product permutation for each comparison, once
for both sheets. Repeat the entire draw independently
for the $k$ samples. Only the original permutations enter
the rational data.

If $\pi_{p,h}$ denotes the coupling of the two permutation
laws for the pair $(p,h)$, the simultaneous law, independently
of the sheet and translation parameters, is
\[
 |G|^{-1}\prod_{p,h}\pi_{p,h}(g_{p,h}\mid g).
\]
Summing over every auxiliary permutation but one recovers
its prescribed joint law with $g$. The underlying alphabet
$T$ is fixed throughout.

For this application write the product in the coordinates
\[
 (E,F)=((U-\tilde vF)\bmod p^n,F),\qquad
 R=(\lfloor U/p^n\rfloor,R_0,R_1),
\]
using the representative $0\le U<p^{n+1}$. This triangular
change of the two lower coordinates preserves the product
law and leaves the upper digit independent. For the group estimate take the active coordinates
$(E+\tilde v F,F)$ and the same independent $R$.
This is a bijective change of the lower pair, with the
distinguished direction of $x$ as its first coordinate.

In particular $G_{\mathcal B}$ fixes $x$, whereas $G$ need
not do so. We compare the two averages by coupling only
the opposites, and use the orbit of $x\boxplus eO_{\mathcal B}$
only for $G_{\mathcal B}$.

Write \(H_e^{\mathcal B}(x)\) for the average with the product
observation, and \(\xi=C_e(x)\). For \(y=x\boxplus e O_{\mathcal B}\)
put \(Q=\Pi_{G_{\mathcal B}}y\). The barycenter of the finite orbit is \(Q\).
By concavity of the jet, its Lipschitz estimate and
\eqref{sharpgroupcut},
\[
 \begin{aligned}
 H_e^{\mathcal B}(x)-I_v(W;t\xi)
 &\le I_v(W;tQ)-I_v(W;t\xi)\\
 &\le t\|W\|\,e
 \sqrt{\frac{\log|\operatorname{range}\mathcal B|}{l+1}}
 \ll_L t\|W\| S^{-199/2}.
 \end{aligned}
\]
The matching error in
\eqref{complementdistance} involves just the two
observation sizes. It is $O_L(S^{-99})$ in distance
since $\nu\ll_L S^{-200}$ and both logarithms are
$O_L(S)$. The shift on the second sheet has total
variation error $O_L(S^{-200})$. The bound for a test
of norm zero is automatic. This constructs a common probability space and one group
preserving $I$. In particular this construction uses only
the two marginal couplings and the finite group estimate
of Section~\ref{sampleproj}. The estimate on a pair with
distinct nodes is applied after these choices.

\proofstep{Selection for one update}
For the actual $k$ draws use independent copies of
the original product law. Now impose the numerical
bounds of Proposition~\ref{iterationcost}. Apply
Proposition~\ref{finitepaired} with the realization
just constructed. Write $\xi$ for the list, $D_p(\xi)$
for the nonnegative quantity inside the expectation
in \eqref{twolifterror}, and $\omega_p$ for the
normalized sampling weights.

More precisely, at \(p\) set
\[
 D_p(\xi)=
 \begin{cases}
 \operatorname{dist}(\lambda^{-1}W_o,Z_o(A,C))^2,
       &\xi\in\mathcal A_p,\\
 0,&\xi\notin\mathcal A_p .
 \end{cases}
\]
Here the interpolant in the first line is formed only on
\(\mathcal A_p\). We use the strengthened estimate
\(\mathbb E D_p\ll_L S^{-56}\) at the end of the statement
of Proposition~\ref{finitepaired}.

By the collision bound and \eqref{pairedrate} followed
by evaluation, with the spare nodes off the support
except possibly for zero, we obtain
\[
 \begin{aligned}
 \Pr_\xi(\mathcal A_p^c)
    &\le \big(\tbinom k2+k\big)(H')^{-d}\ll_L S^{-200},\\
 \mathbb E_\xi\sum_p\omega_p
   (1_{\mathcal A_p^c}+D_p(\xi))
    &=\sum_p\omega_p\big(\Pr_\xi(\mathcal A_p^c)
                   +\mathbb E_\xi D_p(\xi)\big)\ll_L S^{-56}.
 \end{aligned}
\]
The first line uses $H'\ge S^{200}(1+\lambda)^2/2$
and $k\le\lambda$.

Choose a list attaining at most the average. Then
\[
 \sum_{\substack{p:\ \xi\notin\mathcal A_p\\
                 \text{or }D_p(\xi)>S^{-36}}}\omega_p
 \le S^{36}\sum_p\omega_p
       \big(1_{\mathcal A_p^c}(\xi)+D_p(\xi)\big)
 \ll_L S^{-20}.
\] In particular some
prime sees distinct nodes, hence they were distinct
over the field.
The list selected from this estimate specifies actual
global flags $g_jO_0$. Equation~\eqref{sampletransport}
concerns the individual summands. For their sums with
the approximant one still uses \eqref{sumred}, with
the exceptional primes estimated after fixing $\xi$.

\subsection{Field data from the tensor estimate}\label{fieldbounds}
\sectionopening{We first record the constants for a fixed field
\(L\). In the estimates for observations and evaluations below
we use the degree constructed in Proposition~\ref{commonfield}.
These applications play no role in choosing it.}

First fix an integral basis $\omega$ and all its Galois
translates. Write $|a|_\infty$ for the largest absolute
coordinate in one of these bases. Inverting the embedding
matrix and using the triangle inequality gives
\[
 |a|_\infty\ll_L\operatorname{house}(a)
       \ll_L\sum_j |a_j| .
\]
The constants are uniform in this finite list. For every
nonzero integral ideal $\mathfrak a$ put $D=N\mathfrak a$.
Two elements with coordinates in
$\{0,\ldots,\lfloor D^{1/d}\rfloor\}$ agree modulo
$\mathfrak a$ and are distinct since the box has more
than $D$ points. Their difference $\pi$ satisfies
\[
 (\pi)=\mathfrak a\mathfrak m,\qquad
 D\le |N_{L/\Q}\pi|=D\,N\mathfrak m\le C_L D,\qquad
 D^{1/d}\ll_L|\sigma\pi|\ll_L D^{1/d}.
\]

For the lower bound divide by the other $d-1$ upper
bounds. Taking $m_0=\lceil C_L\rceil!$ gives
$m_0\mathcal O_L\subset\mathfrak m$ for every ideal
by the order of the quotient. Subtract from any
$x\in\mathcal O_L$ a combination of the $\pi\omega_j$
with integer coefficients, rounding its coordinates
in that basis over $\R$. The remainder represents $x$
modulo $\mathfrak a$ and has house $O_L(D^{1/d})$.
We may therefore use this $m_0$ from the outset in
Proposition~\ref{cluster}.

The remaining estimates are as follows.
\begin{enumerate}
\item Apply \eqref{linearentropy}
on the sampled, clipped rational chain. Its steps are
extended rational steps, so that the factor $d$ from
restriction of scalars cancels in \eqref{hregular}.
The sum inequality is \eqref{jointbox}.
For the choice of Proposition~\ref{closedheight} one can
also use Corollary~\ref{completecharge}. For weights
in $[-R,R]$, $R>0$, take $Z_\iota=u_\iota$ and
$l_\iota=4R$ in \eqref{placetest}.

The two means agree,
so centering leaves the difference unchanged. This gives
\eqref{jointbox} with absolute values in the sum and
error at most $20R$.
\item For ordinary evaluation and reduction use
\eqref{ordinaryevalcost}, \eqref{uniformW} and
Lemma~\ref{spec}. At the nodes $-j$, $0\le j<K$, use \eqref{sumheight}
and the jet bound for \eqref{evheight}. In each application of
Lemma~\ref{rootstep} the evaluation point is
$r=\lfloor\sqrt{D_{\rm out}}\rfloor$. The primes dividing
$\prod_j(r+j)$ contribute to \eqref{finiteevalgain} before
we omit them in the specialization comparison.

For evaluation at zero under \eqref{sandwichsteps}, apply
Proposition~\ref{blockheight}. At a finite integral node,
\eqref{nodeledger} gives the bound needed in
Section~\ref{sharpfinish}. In particular the single error
$\sum_e(\delta_e+\Delta_e)$ is chosen before comparing
the residue flags. For the comparison of reductions,
\eqref{alljetcost} also permits a projective point
specializing to a node different from its lift, with
one error independent of the point and the jet length.
\item Fix the finite list
$T_j$ used with \eqref{projcoord} once.

By
Section~\ref{experimenttransport} it can be moved off any
prescribed coordinates without changing any of the
finitely many step heights in that proof. Thus the
constant in the correction is independent of the
coordinates and of $\nu$. Choose the competing points
in \eqref{quasimin} in the same rational word model.
The comparison point
is fixed before all the disjoint additions.
\end{enumerate}
Choose the common constant to dominate these finitely
many bounds and $100,d,m_0$. This order of choices is
possible because the model and its invariant degree
are fixed for $L$ before the asymptotic parameters.
No uniformity in the field is required.

\begin{proposition}[Extension of the degree and reduction over the field]\label{commonfield}
Under the hypotheses of Proposition~\ref{commonranks}, fix the
rational realization constructed there, including its pure
lifts in every power at every prime. There is one rational
height \(h_\Q\) such that for every finite Galois extension
\(L/\Q\) of degree \(d\), with a fixed integral basis, the
generated \(L\)-space admits simultaneously
\begin{enumerate}
\item a nonnegative additive height on words, invariant
under the Galois group, permutations of coefficient
coordinates and finite box permutations,
with step allowance $b(r)$ on extended generators and
with \eqref{commoncut} and \eqref{fieldprojection}
including all finite places,
\item the invariant splitting \eqref{projcoord} and
\eqref{invline} on the completed flag space,
\item at each unramified residue embedding the reduction
and local rays with \eqref{obsflat}, \eqref{simopp}
and \eqref{boppone}--\eqref{bopptwo} for the specified
full observation and its opposite. In \eqref{simopp} use the
bracketed sums of Section~\ref{listopposite}. For
\eqref{boppone}--\eqref{bopptwo} take $y$ centered and $n$ any local
point of volume zero. For any $x$ with
$(x,u)_0+(x,u^-)_0=0$ use its centered representative
$x_0=x-\operatorname{mean}(x)$ in both inequalities. Fix the product
decomposition specifying the opposite before reduction
and transport it as a whole under a permutation.
\end{enumerate}
We may take the same $h_\Q$ in \eqref{weightedrowcost},
\eqref{freeprojection}, \eqref{balancedheight},
\eqref{sumprice} and Lemma~\ref{rationalrelative}.
Its lower semicontinuous extension agrees with it on words.
For each $L$ use \eqref{hregular} and \eqref{fieldred}.
In \eqref{allcopyheight} the replication number is common
to the entire supporting box. In \eqref{reptest} the ranks
and local indices allow distinct replication numbers on
the indicated disjoint blocks.

In particular, let $S$ be a word and let $C\in M_n(\mathcal O_L)$
act on the copy index of $S^{\oplus n}$. For $\det C\ne0$, 
\begin{equation}\label{copydetindex}
 \mathcal L_L(C,S^{\oplus n})
       =\frac{r_L(S)}d\log|N_{L/\Q}(\det C)|.
\end{equation}
\end{proposition}
\begin{proof}
Keep the rational rank, the integral lifts and all the
local indices of Proposition~\ref{commonranks} fixed.
We choose the rational height only once. In
Theorem~\ref{weightedcut} use \eqref{coldefect} on products
of the designated steps. Recall that, for an integral $g$,
the map on the pure graph of $g$ over $S$ projects onto
$gS^\circ$. In the first procedure of \eqref{cutcontexts}
the actual projected images increase from $gS^\circ$ to
$(gS)^\circ$. By \eqref{closedexact} their successive
indices telescope to the index of the given arrow.
This is the origin of $\mathcal L_\Q(g,S)$ in
\eqref{shearcontexts}. In particular the projection comparison
itself has no coordinate error.

Before extending scalars, impose the inequalities of
Lemma~\ref{rationalrelative} together with \eqref{balancedheight}.
For $D=I_n$ take $R=1$, $a=n-r(U)$ and $b=r(U+V)-r(U)$.
Then $0\le b\le a$ and the error is
\[
 a\log(1+t)-b\log t,\qquad t>0 .
\]
Its infimum is $\mathcal E(a,b)$, attained at $t=b/(a-b)$
if $0<b<a$. For $b=0<a$ let $t\downarrow0$, and for
$b=a>0$ let $t\to\infty$. If $a=0$ the error is identically
zero. Interchanging $U,V$ gives the second bound in
\eqref{sumprice} for the same height over $\Q$.

The bound \eqref{matrixindexbound} needed in this comparison
also follows directly from \eqref{preindex}. Indeed take
increasing integer depths on each finite set of primes and
then the supremum over these sets. For $K=U\cap\ker A$,
projection of the joint image at depth $j$ onto the first
block gives
\[
 d_j(B,K)\le d_j\left(\binom A B,U\right)
\]
by \eqref{presentationloss}. Neither estimate uses a height.
For the equality of indices under copying, use the first
calculation in the proof of Proposition~\ref{copyheightlaw}.
For \(S=B(U\cap\ker A)\), at fixed \(p,m\) the two
approximating images in \eqref{precisionword} have equal
length by Lemma~\ref{mixedwindows}. By \eqref{worduniform}
the difference between the lengths of the two actual images
at depth \(m\) is at most
\[
 \frac{m(E_0+E_1)}{s+m},\qquad
 (\log p)E_i\le C(A,U_i)+C\left(\binom A B,U_i\right).
\]
The latter estimate uses \eqref{matrixindexbound} on products
of steps. Letting \(s\to\infty\) and then taking the supremum
over \(m\) gives the equality before the height is chosen.

Here we clear denominators in $A$ and multiply all outputs
of $B$ by one nonzero integer to clear their denominators.
Neither operation changes the rational word.
For the index of $T$ on that word apply $T$ to both
approximating images at depth $m$. Passage to the image
does not increase the length of a quotient. The pure target
length is $m\,r_\Q(TS)$ on both sides, by the joint rank
identity for $A$ and $\binom A{TB}$.

More generally retain a presented denominator $D$ in the
target at depth $m$. For approximants $Q,Q'$ to $S_m,D$,
respectively, the following estimate controls the quotient.
Write $\lambda(X,D)=|X+D|_p-|D|_p=|X|_p-|X\cap D|_p$.
Use the first formula to vary $X$ and the second to vary $D$.
By contraction of sums, intersections and integral images,
\[
 |\lambda(TS_m,D)-\lambda(TQ,Q')|
   \le \delta_p(S_m,Q)+\delta_p(D,Q').
\]
Thus for finitely many such relations we may perform the
substitution in all their variables and denominators together
and then let $s$ increase at fixed $m$. This calculation uses
the same equations in both systems, including any fixed
representative of a component projector modulo $p^m$.

Use only the rational part of Proposition~\ref{closedheight}
and the argument through the minimality conclusion following
\eqref{copyenvelope} in Proposition~\ref{copyheightlaw}.
The lower semicontinuous extension then agrees with the chosen
height on words. The height equality \eqref{allcopyheight}
uses one multiplicity on the entire supporting box.
We defer the field extensions of these arguments until after
the computation of \eqref{scalarindex} on the rational powers.

In that argument include $h(\tau S)=h(S)$ for permutations
$\tau$ of the coefficient coordinates among the closed
conditions. Indeed permuting the entries of every added
column on the block $S$ preserves the score \eqref{columnscore}
in every context. The coordinate permutation and its inverse
are integral, so they transport both terms of every local
index $L_i$ onto the corresponding terms. The coordinate
bounds are merely permuted. Taking suprema, also on repeated
lists, gives
\[
 H(X+(S,a))=H(X+(\tau S,a))
\]
for every $X,a$. This gives both comparisons of value zero
in the argument following \eqref{scoreexchange}, with empty
auxiliary list. Copying commutes with $\tau$, and
the envelope \eqref{heightenvelope} preserves this equality
since $\tau$ acts by an isometry on words.
In particular Lemma~\ref{mixedwindows} uses no height in
comparing the integral quotients. The group of box
permutations is locally finite since a finite list acts
on one finite refinement. The local indices are unchanged
by this group by transport of the pure lifts.

In the finite average following Theorem~\ref{weightedcut},
take the values of \eqref{columnscore} from
Proposition~\ref{commonranks}. For each map $g$ and
word $S$ the index contribution in \eqref{shearcontexts} may first
be taken to be
\[
 \sum_{p\in P}(\log p)[(gS)^\circ:gS^\circ]_p
 +r(gS)\log t-\sum_j\log(1+tR_j)
\]
for any finite $P$ and any $t>0$. Use the corresponding
projection indices with no additional coordinate term.

The closed conditions
include every choice of $P$ and $t$, and the same word
can occur as an output in one comparison and an input
in another. Taking the supremum over $P$ and then over
$t$ thus gives \eqref{weightedrowcost} together with
\eqref{freeprojection} for this one rational height.
Equivalently take the scores at increasing depths
after Theorem~\ref{weightedcut}. For a prescribed depth
$s$ replace the local index in this expression by
\[
 s\,r(gS)-\ell_s(gS^\circ).
\]
These are the same pure objects as in
Theorem~\ref{finiteorder}.

For fixed $s\ge1$ the $m$ terms of the average and its
endpoint use $Q_i(X)=2^{-i}D_{\mathcal P,is}(2^iX)$,
$0\le i\le m$. Thus the losses in the scores are truncated
at depths at most $ms$. A procedure with $N$ columns at
positive spacing $is$ uses ambient precision $(N+1)is$
in Theorem~\ref{finiteorder}. The proof of the projection
inequality may also use higher auxiliary precisions.
Only the depths of the losses are bounded uniformly here.
The supremum over finite prime sets can be taken after the
choice of height.

For an injective integral matrix $B$ on a nonzero domain,
take $t=(\max_{ij}|B_{ij}|)^{-1}$ in \eqref{weightedrowcost}.
This gives \eqref{injheight} for the chosen height, since
$tR_j$ is at most the number of nonzero entries in coordinate
$j$. Thus \eqref{houselocal} and Proposition~\ref{localscalar}
apply before forming any field average.

For an $L$-word $S$ the rational lift at $p$ is $(eS)^\circ$,
stable under multiplication by $\mathcal O_L$ by the integral
image inclusion. For an integral $T$ the index compares
\[
 [T]_\omega(eS)^\circ\ \subseteq\ (e(TS))^\circ .
\]
Use the actual image on the left. Let $a,c$ be the
source and target dimensions of $T$ over $L$.
Write $D_{\sigma,a}$ for the direct sum of $a$ copies
of the integral matrix of $\sigma$ in the basis $\omega$.
Then
\[
 [\sigma T]_\omega D_{\sigma,a}=D_{\sigma,c}[T]_\omega,
 \qquad
 D_{\sigma,a}(eS)^\circ=(e(\sigma S))^\circ .
\]
The latter equality follows by applying the integral
image inclusion in both directions. Hence at each rational
prime the index of the conjugate arrow equals that of the
original arrow. The rational degree is the same function
on all these words. In particular, with $K=S\cap\ker T$,
\[
 e(\sigma K)=e(\sigma S)\cap\ker[\sigma T]_\omega,\qquad
 e(\sigma(TS))=[\sigma T]_\omega e(\sigma S).
\]
Thus averaging the rational inequalities with multiplier
$d^{-2}$ averages all three height terms as in
\eqref{hregular} and divides the common rational index
by $d$.
By \eqref{fieldweights},
\[
 \frac{1}{d^2}\sum_{\sigma\in G}
   \mathcal L_\Q([\sigma T]_\omega,e(\sigma S))
   =\sum_{\mathfrak p}\frac{\log N\mathfrak p}{d}
                         \ell_{\mathfrak p}(T,S).
\]
For a finite set $\mathcal E$ of residue embeddings put
$\Delta_\iota(T,S)=r_L(TS)-r(\iota(T)R_\iota(S))$ and
$n_{\mathfrak p}=\#\{\iota\in\mathcal E:\ker\iota=\mathfrak p\}$.
By Proposition~\ref{ramifiedlayer},
\[
 \sum_{\iota\in\mathcal E}\omega_\iota\Delta_\iota(T,S)
 =\sum_{\mathfrak p}\frac{n_{\mathfrak p}\log p}{d}
       r_*\big(P(TS)/(TP(S)+\pi P(TS))\big)
 \le\mathcal L_L(T,S),
\]
since $n_{\mathfrak p}\le f_{\mathfrak p}$. Thus the same
degree controls every subset of embeddings.

Use \eqref{hregular} with the fixed $h_\Q$ above.
Let the integral matrix $T$ have $a$ input and $c$ output coordinates, let
$M$ be the maximum of one and the houses of its entries
and $s_j$ the size of the support of its $j$th output.
Choose a common upper bound $R\le C_LM$, $R\ge1$,
for all entries of the integral matrices $[\sigma T]_\omega$.
Each expanded output in block $j$ has at most $ds_j$
nonzero entries. Write $\rho=r_L(TS)$. Using $t=1/R$
in \eqref{weightedrowcost} for each conjugate gives
\[
\begin{aligned}
 &h_L(S\cap\ker T)+h_L(TS)+\mathcal L_L(T,S)-h_L(S)\\
 &\quad\le \frac1{d^2}\sum_{\sigma\in G}
       \left(d\rho\log R+d\sum_{j=1}^c\log(1+ds_j)\right)\\
 &\quad\le \rho\log M+\rho\log C_L+\sum_{j=1}^c\log(1+ds_j).
\end{aligned}
\]
This implies \eqref{commoncut}. For a coordinate projection
use \eqref{freeprojection} on the corresponding whole
blocks of $d$ coordinates, giving \eqref{fieldprojection}
with zero error. For an extended rational step $B_L$,
\[
 h_L(B_L)=d^{-2}\sum_{\sigma\in G}d h_\Q(B)
         =h_\Q(B)\le b(r_L(B_L)).
\]
The action of $G$ permutes the summands of the height,
and the two remaining permutation actions preserve each one.

To check \eqref{copydetindex},
fix $\mathfrak p$. The localization $\mathcal O_{L,\mathfrak p}$
is a discrete valuation ring by \cite[Proposition~3.6]{milne}.
Apply Smith reduction to $C$ over this ring~\cite[Theorem~2.1(4)]{stanley}.
Write $D_1CD_2=\operatorname{diag}(\pi^{b_1},\ldots,\pi^{b_n})$,
where $\pi$ is a local uniformizer and both $D_i$ are invertible
over $\mathcal O_{L,\mathfrak p}$. For each precision, denominators
outside $\mathfrak p$ act by units on that component. Thus $D_2$
preserves the source and $D_1$ identifies the two image quotients.
The target is the full product of the components of $P_S$ since
$C$ is invertible over $L$.

Write \(P=P(S)\) on the chosen component.
At integer depth \(m\ge1\) for the rational prime \(p\), write
\(p=u\pi^{e_{\mathfrak p}}\) with \(u\) a local unit. Since
multiplication by \(u\) preserves \(P\), we have
\(p^mP=\pi^{me_{\mathfrak p}}P\).
By \eqref{uniformizerpure} the normalized loss is
\[
 \sum_{i=1}^n r_*\big(P/(\pi^{b_i}P+p^mP)\big)
   =r_L(S)\sum_{i=1}^n\min\{b_i,me_{\mathfrak p}\}.
\]
The summand for \(b_i=0\) is zero. For
\(me_{\mathfrak p}\ge\max_i b_i\) this is
\(r_L(S)\operatorname{ord}_{\mathfrak p}(\det C)\).
This is $\ell_{\mathfrak p}(C,S^{\oplus n})$,
with the lengths divided by $f_{\mathfrak p}$.
Summing with weights $\log N\mathfrak p/d$ gives the
formula, including at ramified primes.

We check the index comparison under \eqref{reptest} separately
at each $\mathfrak p\mid p$. Let $S_0,S_1$ be the original and
substituted words over $L$, and put $W_i=eS_i$.
Restriction turns a common presentation into two rational
presentations with identical coefficient matrices. Clear their
denominators as above. Fix $m\ge1$ and let $E_m$ represent the
$\mathfrak p$-idempotent of $\mathcal O_L/p^m\mathcal O_L$
on every output block in the integral basis. For any integral
$T$ put $D_m=E_m[T]_\omega$ at precision $m$.
In \eqref{precisionword} for $W_i$ denote the output by $Q_i$.
Lemma~\ref{mixedwindows} gives
\[
 |D_m Q_0|_p=|D_m Q_1|_p .
\]
By \eqref{worduniform}, for each $i$,
\[
 \bigl||D_mQ_i|_p-|D_m(W_i)^\circ_m|_p\bigr|
 \le \delta_p(Q_i,(W_i)^\circ_m)
 \le \frac{m E_i}{s+m},
\]
where $E_i$ is the sum of the two presentation defects
in the proof of Proposition~\ref{copyheightlaw}.
Let $s\to\infty$ with $m$ fixed. The projected pure targets
both have length $f_{\mathfrak p}e_{\mathfrak p}m\,r_L(TS_0)$
by \eqref{uniformizerpure} and the joint rank identity.
Subtract the equal image lengths, divide by $f_{\mathfrak p}$
and let $m\to\infty$. This gives
\[
 \ell_{\mathfrak p}(T,S_0)=\ell_{\mathfrak p}(T,S_1).
\]
Here the multiplicities may differ on the disjoint blocks.
For a common multiplicity $q$ we also have
$e(\sigma S_1)=(e(\sigma S_0))^{\langle q\rangle}$
up to a box permutation. Thus \eqref{hregular} and
\eqref{allcopyheight} give $h_L(S_1)=h_L(S_0)$.

Next apply \eqref{indarray} of Proposition~\ref{commonranks}
to the rational restrictions in Lemma~\ref{galoisarrayrank}. This gives
\eqref{galsum} on disjoint finite supports. Density follows
separately from \eqref{recoverregular} and the approximation
following Lemma~\ref{galoisarrayrank}. For invariant $V$ and arbitrary $U$, take words $U_n,V_n$
converging to $U,V$ in rank distance $\delta$. Choose a box
permutation $g_n$ moving the support of $V_n$ off that of $U_n$.
Since $g_nV=V$ and $g_n\sigma=\sigma g_n$,
\[
 \delta(\sigma g_n V_n,\sigma V)=\delta(V_n,V).
\]
Now \eqref{galsum} for the two words gives
\[
 \sum_{\sigma\in G}r_L(U\cap\sigma V)
 =\lim_{n\to\infty}\sum_{\sigma\in G}r_L(U_n\cap\sigma g_nV_n)
 =d\,r_L(U)r_L(V).
\]
The stability conditions in \eqref{regularmodel} are closed,
so the rank metric is complete. Lemma~\ref{invdecomp}
and the component means in \eqref{projcoord} now give the
second assertion without assigning heights to the invariant
summands.

More explicitly, let $A_1,\ldots,A_k$ be the atoms of
Lemma~\ref{invdecomp}, $r_i=r_L(A_i)$, and let $\mu_i(w)$
be the mean of $w$ on $A_i$ for normalized rank $r_L/r_i$.
An invariant flag $v$ is constant of weight $a_i$ there.
The flag $v^-$ of weights $-a_i$ is invariant and
\[
 v\boxplus v^-=0,\qquad
 (w,v)_0=\sum_i r_i a_i\mu_i(w)=-(w,v^-)_0 .
\]
If $w$ is centered then $\sum_i r_i\mu_i(w)=0$.
The minimizing component means in \eqref{projcoord}
therefore also give the projection in the centered space.

Finally the two generating steps in \eqref{stepjoins}
extend by taking $d$ copies. Projection to any local
factor preserves this equality of sums, since the
projector preserves both summands at every precision.
Write $L_b=p^bL_0$ for a fixed floor. For a finite set
of translations and any prescribed output floor $L_b$ use
\[
 (p^tP)+L_b=p^t(P+L_{b-t})
\]
by \eqref{completecshift}. Here $p^t$ denotes the
translation of intervals for real $t$. Enclose the
finitely many representatives with these floors adjoined,
and their translates, between $L_c$ and $L_d$ with $c<d$.
On this interval take the same representative of the
component idempotent modulo $p^j$ for an integer $j>d-c$.
It commutes with translation by the matrix rule for
translated presentations. As this holds at every output
floor, compatibility gives the identity on the closed
objects. The precision may depend on the translations
and the floor.

At an unramified place use \eqref{componentpure} and
Proposition~\ref{intrinsiclocal}. Obtain $x,y$ by clipping nonnegative multiples of two generating
flags to a bounded interval and rounding weights down on a finite
mesh containing both endpoints. Each nontrivial upper cut is
then an upper cut of the original flag. The other cuts are
$0$ and $\top$, which are also designated steps. For every
$s\in\R$ put $z=y+s$. On the union of their weight sets,
\eqref{stepjoins} gives
\[
 P_{x(a)+z(a)}=P_{x(a)}+P_{z(a)},\qquad
 M(x\vee z)=M(x)+M(z).
\]
Indeed one may insert the other weights in either join
defining $M$, since the extra terms are contained in the
terms at the next higher weights, or vanish. Translation
preserves sums. Subtracting $\nu(M(z))$ gives
\[
 [M(x):M(y)_s]=\mathbb E(f-g-s)_+
\]
for the joint weights $f,g$ of $x,y$. Integrate in both
directions as in \eqref{localraycontract}. This gives equality
of the distances even when the two flags use different
chains. Pass to the limit by Proposition~\ref{flaglatticeray}.
This proves \eqref{obsflat} and gives distance $2t\|A\|$
between the rays at time $t$ for the full pair $A,A^-$.

Fix the product decomposition defining $A^-$. The
cancellations following Lemma~\ref{framecuts} use only
Proposition~\ref{commonranks} and apply on this decomposition,
also after extension by \eqref{regularmodel}. Thus the
argument of \eqref{boxparallel} in Section~\ref{listopposite}
uses this very opposite on the given box. On a disjoint
box \eqref{galsum} gives the product rank against either
signed step since all its conjugates coincide.

For a flag
fixed over the disjoint box, move the auxiliary coordinates
of its finite approximations off the support of $A,A^-$
while fixing that box. Their distances to the flag are
unchanged. Passing to the limit gives zero pairing with
each sign, since both signs have mean zero. For a bracketed
sum $J$ the two pairings have nonnegative sum by
\eqref{super} applied successively to its summands. Applying
\eqref{super} to $A\boxplus A^-=0$ gives the reverse
inequality.

We compare the pairings in the full residue space of
\eqref{frobregular}. In particular $R_\iota J$ need not be
presented by a word in the reduced generators. Only the two
signed observations are identified with their original residue
flags by \eqref{fieldred}.

By \eqref{fieldred} both signed generators reduce to
their original residue flags, since $B_\iota$ has a nonzero
entry. For $J$ as above, \eqref{embedloss} and order
preservation give
\[
 0\le (R_\iota J,R_\iota A^\pm)_0-(J,A^\pm)_0 .
\]
Indeed for every pair of steps \(U,V\),
\[
 r(R_\iota U\cap R_\iota V)
 \ge r(R_\iota(U\cap V))=r_L(U\cap V).
\]
For bounded flags integrate this inequality after translating
both weight ranges into \([0,\infty)\). The terms from
translation cancel by equality of the means. Clipping and
passage to the limit in quadratic distance give the same
pairing inequality for square-integrable flags.

The two differences sum to at most zero by \eqref{super}
and opposition in the residue space. This proves
\eqref{simopp} without reducing the individual additions
in $J$. Since $u,u^-$ are centered, we have
\[
 (x_0,u^\pm)_0=(x,u^\pm)_0,\qquad
 (x\boxplus u)-\operatorname{mean}(x\boxplus u)=x_0\boxplus u .
\]
The second identity follows by translating all weights of $x$
by the same constant and using additivity of the mean.
Lemma~\ref{oppositeraypair} now gives
\eqref{boppone}--\eqref{bopptwo} with volume-zero local tests.

Under a permutation $g$
the entire argument applies to $gA,gA^-$, even when
$gA=A$ and $gA^-\ne A^-$. The action in
\eqref{experimentinvariance} commutes with the integral
component projections and with \eqref{fieldred}.
None of these operations changes the height chosen in
the first assertion.
\end{proof}

\additionalresult
\begin{lemma}[Uniform convergence for arbitrary shifts]\label{unboundedshifts}
Let $X$ be a nonempty set and let $f_j,f\colon X\times\R^k\to\R$.
Suppose that for every $R>0$,
\[
 \eta_j(R)=\sup_{x\in X,\,\|\beta\|_\infty\le R}
              |f_j(x,\beta)-f(x,\beta)|\longrightarrow0 .
\]
For $T>0$ suppose there are maps $\beta\mapsto\widehat\beta$
and $\beta\mapsto D(\beta)$, independent of $j$, such that
$\|\widehat\beta\|_\infty\le R_T$ and
\[
 \left|f(x,\beta)-f(x,\widehat\beta)-D(\beta)\right|\le E_T,
 \qquad E_T\to0\quad(T\to\infty).
\]
Each of the following conditions suffices for uniform convergence
on $X\times\R^k$.
\begin{enumerate}
\item The same estimate holds for every $f_j$.
\item $f_j\ge f$ and $f_j(x,\beta)-f_j(x,\widehat\beta)\le D(\beta)$.
\end{enumerate}
\end{lemma}
\begin{proof}
In the first case subtract the two increments to obtain
$\|f_j-f\|_\infty\le\eta_j(R_T)+2E_T$.
In the second case
\[
 0\le f_j(x,\beta)-f(x,\beta)
 \le f_j(x,\widehat\beta)-f(x,\widehat\beta)+E_T
 \le\eta_j(R_T)+E_T .
\]
Take the upper limit in $j$ at fixed $T$, then let $T\to\infty$.
\end{proof}\endgroup

\begin{proposition}[From the crossing inequality to the common rational model]\label{crossmodel}
Under Input~\ref{crossing} the hypotheses of
Proposition~\ref{commonranks} hold, hence so do the conclusions
of Proposition~\ref{commonfield}. One replicated family $J^*,(J_p^*)_p$ works in all arities
and for every finite Galois extension $L/\Q$.
The ranks recovered by \eqref{recoverstep} and the lengths
of the images of the pure step lifts satisfy \eqref{preindex}.
Here the lengths are obtained from \eqref{precision} by the
graph calculation and ray limit of Proposition~\ref{graphatdepth}.
The estimate holds
for every integral matrix on a product of generating steps,
also after adjoining any finite list of integral columns. Both substitutions
\eqref{experimentinvariance} and \eqref{reptest} preserve
these numerical tests on their respective domains.
\end{proposition}
\begin{proof}
Choose the minimal valuation in Section~\ref{jointchoices}
using Input~\ref{crossing}. We verify that the two
applications of the planar rules, to rank and to index,
can use precisely this valuation.

Fix the whole family of Corollary~\ref{compactplanes}
and one of its pointwise minimal members $F$.
The reflected valuation below is used only for the
transposed matrix calculation.  The global and prime
values in \eqref{valsup} always use this original $F$
and its infima \eqref{localinf}, respectively.
The order of the choices will be the word limit,
the limit in the vertical scale, additive selection
on each enlarged finite system, the two finite averages,
decoding, common translation and finally replication.
On each enlarged finite system we use one selection
simultaneously in all arities. For a joint comparison we
first put all its arguments on one box, and use the same
copies, translations and decodings for repeated arguments.
The preliminary choices on different systems need not
agree. The limiting functions use one sequence for every
fixed finite list, as proved in \eqref{replicadiagonal}.

\emph{Rank.} Fix one free ultrafilter $\mathcal U$ on
positive integers. Here the ordinary tags of
Input~\ref{taginput} use nonnegative partition filtrations
on finite binary boxes, as in Section~\ref{types}. The
signed extension is made only after choosing the prime
functionals. The bounds in Section~\ref{taglaws} give
\eqref{rankN} for every finite list, with \eqref{tagblock}.

First identify these numerical ranks across boxes.
For a box $I$ write $N^I$ for the limit with this
$\mathcal U$. If $I\subset J$, extend the tags by the
trivial positive observations on $J\setminus I$. Apply
\eqref{boxcover} and \eqref{prodtag} with second matrix
$(1)$ and two plain tags of height zero. Since the
second factor has rank one,
\[
               N^J(b,a,V)=N^I(b,a,V).
\]
Explicitly take $A=\Omega_{I,j}\times\Omega_{J\setminus I,j}$
and $B=\Omega_{J,j}\subset A$, identifying a joint word with
its two projections. For $V\ne0$ the extra factor on $A$
is a diagonal on $\Omega_{J\setminus I,j}$ at the two endpoints.
It adds $\log|\Omega_{J\setminus I,j}|$ to the unnormalized
value in \eqref{prodtag}. On $B$ the old partitions still
have the same proportions, so the constants $c_j$ are unchanged.
Equation~\eqref{boxcover} gives
\[
 0\le(v_A-\log|A|)-(v_B-\log|B|)
 \le (g-1)\log(|A|/|B|)=O(\sigma\log M).
\]
This tends to zero. For $V=0$ both ranks vanish. For
incomparable supports apply the equality twice in their union.

The finitely many $j$ for which a specified box has
no balanced words can be discarded. Thus every matrix
identity on finitely many lists is tested on their
union of supports. Apply Section~\ref{tagsystems} once
to the resulting ranks. Its auxiliary ultrafilter on
finite sets of tags leaves each prescribed matrix
rank unchanged on the tail containing its tags.

For any finite list on a common chain apply
Section~\ref{eumodel} with all its distinct partitions,
including the trivial partition and equality. In the
auxiliary system of signed vectors the log of the
one-entry rank is
\[
 c-d+\lim_{j\to\mathcal U}
 \sum_l\frac{(\xi_l-\zeta_l)^2\log n_l}
 {M d_l(1+\sqrt{1+(u_l-w_l)^2})}
 =c-d+\tfrac12|\xi-\zeta|^2 .
\]

To see the normalization, write $Y_0,\ldots,Y_q$ for
the successive distinct partitions from the trivial
partition to equality. With
$d_l=H(Y_l)-H(Y_{l-1})$ the fibre counts satisfy
\[
 \prod_l n_l=\exp(h_j),\qquad
 \log n_l=Md_l+O_\Omega(\log M),\qquad
 c_j(x)=\frac{\sigma}{2}\sum_l s_l(x)\log n_l .
\]
Here
\[
 s_l(x)=\operatorname{length}\{t>0:x(t)
                     \text{ refines }Y_l\},
\]
including equality. Thus a word observed as $Y_a$ contributes
to each of the first $a$ coordinates. Use a common numbering
of every fibre throughout the list. Then
$\xi_l(x)=s_l(x)\sqrt{d_l}$ and $u_l=\sigma s_l(x)$
on an ordinary column. For a single pair the displacement
of the full words adds $\rho\log\prod_l n_l$ to the
diagonal value and its negative to the weights.
For a nonzero matrix with $p$ inputs and $p'$ outputs,
the comparison of offsets in Section~\ref{eumodel} gives
\[
 0\le v_\rho-v_0\le
 \rho\bigl(\log(1+p)+\log(1+p')\bigr).
\]
Together with the estimate for separating equal sectors
this tends to zero for each fixed matrix. The empty
tuple gives the plain tag.

For each such chain the same word decomposition at $j$
compares its dilations on both sides of every fixed matrix.
Only the nonnegative rays are needed in the ordinary tags.
For a finite $A\subset[0,\infty)$ containing zero put
\[
 S_{x,A}(c,b)=\bigcap_{a\in A} U_{a x}(c-ab)
                           \quad\text{modulo }K .
\]
In this formula each column is taken modulo $K$ before
intersection. Give the variables $u_a$ the tags $(ax,c-ab)$.
With every output read modulo $K$, set
\[
 H_Au=(u_a-u_0)_{a\in A\setminus\{0\}},\qquad P_Au=u_0 .
\]
Writing $N(M)$ for the rank with these input tags and plain
output tags of height zero, \eqref{presdimension} gives
\[
 \dim S_{x,A}(c,b)=N\binom{H_A}{P_A}-N(H_A).
\]
For a sum of column images use $\bigoplus_i H_{A_i}$ for the
equations and $(u_i)_i\mapsto\sum_i v_iP_{A_i}u_i$ for the
output. Thus \eqref{presdimension} transfers all finite systems on
these cuts. As $A$ increases under inclusion,
\[
 \Delta(S_{x,A}(c,b),S_x(c,b))
       =\dim S_{x,A}(c,b)-\dim S_x(c,b)\longrightarrow0
\]
inside $B(c)$. For finitely many cuts take the union of
their approximating sets. Passing to the limit as in
Section~\ref{tagtransfer} gives \eqref{normalrank} for the
closed upper cuts, including the full step at level zero
on a zero ray. This needs no uniform convergence of
the word estimates in the dilation parameter.

For one ray with vector $e$, \eqref{taggauss} with the
plain output gives
\[
 \dim U_{a x}(h)=\exp(h+a^2|e|^2/2).
\]
In each finite intersection containing the dilation zero,
a change of $c$ from zero to $c$ translates all the input
heights in both ranks of \eqref{presdimension} by $c$.
Passing to the decreasing meet gives
\[
 \dim S_x(c,b)=\e^c\dim S_x(0,b)
             =\e^c\Pr(Z_x\ge b).
\]
Here $S_x(c,b)=\bigcap_{s<b}S_x(c,s)$ by inclusion and
continuity of dimension, since $\Pr(Z_x\ge s)\downarrow\Pr(Z_x\ge b)$ as $s\uparrow b$. When $e=0$, the cut is therefore
$B(c)$ for $b\le0$ and zero for $b>0$.

\proofstep{Finite expressions on a common chain}
We verify the additional hypothesis of Proposition~\ref{commonranks}
for this realization. Write $G_i=\langle\xi(x_i),Z\rangle$,
where the coordinates of $Z$ on the successive entropy intervals
are independent standard normals. Thus
\[
 \mathbb E G_iG_j=\langle\xi(x_i),\xi(x_j)\rangle
              =\int\lambda_{x_i}\lambda_{x_j}\dd s .
\]
For each occurrence of a cut take a finite set $A$ of
nonnegative dilations containing zero. Use independent
variables $u_a$ in the columns $(a x,-at)$, impose
$u_a-u_0=0$ modulo $K$ and output $u_0$ modulo $K$.
For two such presentations with outputs $v,w$, use both
sets of equations on disjoint variables. For a join output
$v+w$. For a meet impose $v-w=0$ modulo $K$ and output $v$.
Thus both ranks in \eqref{presdimension} involve only
the indicated rays and the plain output tag at zero.

By Section~\ref{eumodel} these two ranks agree separately
with those for $a\xi(x)$. In both systems the finite meets
decrease to the required cuts inside $B(0)$. Each join or
meet changes rank distance by at most the sum of the changes
of its arguments. The total error is therefore bounded by
the sum over the occurrences of the cuts and tends to zero.

In the Euclidean interval choose thresholds regular
for the finitely many directions. For each threshold
\eqref{raycover} and \eqref{raysep} split the interval
into two complementary parts. By the simultaneous
splitting in Section~\ref{gausstags}, every intersection
of the earlier parts splits under the next cut.
The resulting cell dimensions add to one. Consequently
a join of cells has the sum of their dimensions, and
the meet of two such joins consists of their common cells
by modularity. This applies inductively to the specified
expression, including repeated occurrences of a cut.
The mass of each selected cell is given by the joint
law of Section~\ref{gausstags}. In particular it uses
the same vector $Z$ throughout this list. No assertion
about a common scalar realization on unrelated chains
is required. For arbitrary
thresholds take regular $t_{j,n}\uparrow t_j$. The error
on either side is at most
\[
 \sum_j\Pr\{t_{j,n}\le G_{i_j}<t_j\}\longrightarrow0.
\]
This also retains every atom at the threshold.

For clarity, the splitting assertion here is stronger than the
formula for two cuts. If $P,Q$ are the complementary parts of
a regular cut on $H$, the map
\[
 [0,P]\times[0,Q]\longrightarrow[0,H],\qquad (A,B)\longmapsto A+B
\]
preserves joins. Its inverse on the image is intersection with
$P,Q$. The componentwise meet lies in the ambient meet and has
the same dimension by modularity. The image is closed in rank
distance. Thus the simultaneous splittings of
Section~\ref{gausstags} apply also to every earlier cell,
including a cell defined by repeated cuts.

For different chains the decompositions
may differ, but they compare to the same ordinary ranks
\eqref{rankN} along $\mathcal U$. For simultaneous cuts
on unrelated rays use Section~\ref{omitted} with the reflected
valuation. Reflection is used to form the extra columns
only. After reflection back, the old lists still have
their original ranks. In applying the block argument of
Section~\ref{taglaws} here, the bit value on each side is at most
$\pi R\log 2$ by successive uses of \eqref{copyup}
starting with the endpoint.

The perimeter increments
telescope, even when the number of slots grows. The
radius tends to zero in the last limit of Section~\ref{omitted}.
Consequently \eqref{specialstrip} gives \eqref{cutstrip}
for the original ranks. More explicitly, the new
columns and the cuts agree modulo $K$ on each ray
of positive variance by \eqref{cuttests} and
Section~\ref{recognize}.

For a zero ray the cut at
$b-\beta_i$ is $B(c)$ if $b\le\beta_i$ and zero
otherwise. Use a plain column in the first case and
omit the column in the second. For the sum of their images
and for its join with $B(c')^r$, replacing the cuts by
$S_{x_i,A}(c,b-\beta_i)$ incurs rank error at most
\[
 \sum_i\Delta\big(S_{x_i,A}(c,b-\beta_i),
                         S_{x_i}(c,b-\beta_i)\big).
\]
This follows by contraction under the column maps and
joins. For finite $A$, \eqref{presdimension} writes each of
these ranks as a difference of two ordinary tagged matrix
ranks. Both terms are unchanged by the comparison on the
original tags. Passing to the decreasing meets for each
column makes the displayed bound tend to zero in both
realizations.
Indeed, adjoining $B(c')^r$ in a finite presentation amounts
to appending $r$ plain variables of height $c'$ with output
matrix $I_r$ and zero equation columns. Thus the comparison
of finite presentations also preserves this enlarged sum.
Simultaneous translation of the input heights, first for finite
meets and then in the limit, gives $\dim Y(b,c)=\e^c f(b)$.
For $c'\le c$ the intersection calculation preceding
\eqref{specialstrip}, translated by $-c'$, gives
\[
 \dim(Y(b,c)\cap B(c')^r)=\e^{c'}f(b).
\]
By modularity,
\[
 \dim(Y(b,c)+B(c')^r)=\e^c f(b)+r\e^{c'}-\e^{c'}f(b).
\]
This proves Input~\ref{taginput}, hence
\eqref{tagexp} and \eqref{uniformglobaltype} by
Section~\ref{taglink}.

For the passage to $B(0)/B(-h)$ let $q_h$ be the
quotient map and put $S_i=S_{x_i}(0,t_i)$. On this chain
\eqref{cutstrip} with $b=0$, $\beta_i=-t_i$ gives
\[
 \frac{\dim\sum_i v_i q_h(S_i)}{1-\e^{-h}}
       =\dim\sum_i v_iS_i
\]
for every rational column matrix, also with repeated inputs.
Apply the two tests in \eqref{presdimension} to the step
images in the quotient and to the original steps.
Their normalized expression ranks agree for every $h>0$.
In particular no commutation of intersections with a
quotient map is needed.

For \eqref{indarray} repeat the strip argument for the
reflected valuation.
More precisely, for $G=F$ or $F^R$ construct the omitted
coordinate test for $G^R$ at threshold $-b_i$, with
$b_i=b-\beta_i$. Reflection about height $1/2$ takes it
to a column for $G$. On ordinary lists one has
\[
 N_{G^R}(\mathbf d,\mathbf a,V)=N_G(\mathbf a^-,\mathbf d^-,V^{\mathsf t}),
\]
where the superscript negates the height parameters.
Indeed the weight $-d-c_j(y)$ becomes the column weight
at parameter $-d$, and $h-c_j(x)$ becomes the output
weight at parameter $-h$. This is an identity before
the word limit, using the same alphabet on both sides.
For a positive variance ray the lower mass and upper
test bounds after reflection are consequently
\[
 \e^c\Pr(Z_i<-b_i)=\e^c\Pr(Z_i\ge b_i),\qquad
 \e^{c-yb_i}\quad(y\ge0).
\]
We use separate enlargements for the two calculations.
Only the ordinary matrix ranks in the displayed
transposition are compared between them.

In particular the reflected calculation changes neither
the column integral $J$ of the original ranks nor the choice
of $F$ in Proposition~\ref{lioucong}. No minimality of $F^R$
is required. The two strip identities concern ordinary
ranks and do not identify the auxiliary columns.

In each orientation the comparison
\eqref{boxcover} for the two chains of a disjoint pair
gives the three directions in Theorem~\ref{outputmgf}.
That theorem now gives the product for two images.
Use \eqref{verticalstrict} for a single presentation and
the transposition of ordinary tests in
Theorem~\ref{integratedkernel} to obtain \eqref{indarray}
for all presentations. The assertion about arrays at
different heights in Proposition~\ref{verticalrestriction}
can then be applied.

For a second derivation of \eqref{cutstrip} on unrelated
rays, fix the ordinary list and apply
Theorem~\ref{twoblocktransfer} to the reflected columns
with parameters $c$ and to their concatenation with
the plain identity at $c'$. The tests used there have
partition filtration $yx_i$ with $y$ fixed during the word limit.
The large term $\mathcal N(RU)$ thus uses only the
single-ray calculation above and block additivity.

We may send $\Xi$ to infinity simultaneously on these
lists, at any two fixed heights. At each fixed number
of copies the block errors still tend to zero, so
the power argument gives \eqref{cutstrip} in the
ordinary system. This order needs no identification
of the auxiliary columns across different heights
prior to the numerical comparison.

\emph{Index.} Use the whole family $\mathcal K$ of
Section~\ref{jointchoices} in Proposition~\ref{lioucong}.
Use Sections~\ref{conext}--\ref{concaps} for Input~\ref{contractinput}
and Sections~\ref{rigidsq}--\ref{sqgeom} for Input~\ref{liouinput}.
This gives Input~\ref{congbound} for the very $F$
used in \eqref{rankN}. Proposition~\ref{pvalconseq}
supplies \eqref{fibreloss} and the tensor operations
following it. In particular $F_p\le F$ on nonzero
integral tensors by the single-term decomposition.
Together with Proposition~\ref{chainsufficient} these
are exactly Input~\ref{chainprime}.

In Inputs~\ref{chainprime} and~\ref{congbound} it suffices
to quantify over the full family $\mathcal K$ of homogeneous
Euclidean planar valuations for $\preceq_{\rm a}$. Use the same pointwise minimal $F$ as above. Each $G\in\mathcal K$
satisfies \eqref{jointconv} and \eqref{planardiag}, by
Proposition~\ref{diagonalperimeter} and the Euclidean
segment property. In particular the same copy coefficient
must work for every $G\in\mathcal K$ in the indicated
neighbourhood and every finite nonempty list of translations.

For a chain tensor $U$ put
$H_z=\sum_{w:w_*=z}|U(w)|$. Read $z$ first as an unrestricted
index and on each nonzero fibre use the successive conditional
probabilities of $|U(w)|/H_z$. Then \eqref{causalheight}
holds with $h=\log\max_z H_z$ and $B=h_*$. Use $c=h_*-u$.

Here and in this application of Lemma~\ref{congex} put $T=U$,
with its active alphabets. Thus $B-c=u\ge0$. For every
$n\ge1$ and $G\in\mathcal K$,
\[
 G(T^{\otimes n})\ge F(T^{\otimes n})-1
   \quad\Longrightarrow\quad G(T)\ge F(T)-1/n.
\]
Since copying commutes with powers, the same neighbourhood
therefore admits the coefficient $nc$ for $T^{\otimes n}$.
For the bound on $b_p(T)$ fix a finite $P$, $0<\kappa<1$
and $\eta>g(y)\log4/\kappa$. For every sufficiently large
$n$, Lemma~\ref{congex} gives the approximants and depths
for $T^{\otimes n}$ simultaneously at the primes in $P$.
The copy coefficient and unrestricted logarithmic size
are $nc$ and $nB$, respectively, and we take
$R=\lceil\exp(n(B-c))\rceil$ when $c\le B$.

Apply Proposition~\ref{lioucong} with these data fixed.
In its contradiction argument choose the box size after
the moduli and the Liouville constant. For this box one
may use \eqref{uniformcopy} and \eqref{allcontractions}
in place of the finite subcover, enlarging the common
power only after fixing the list of contractions.
This proves the bound for the given $n$. Divide by $n$
and take the limits of Proposition~\ref{pvalconseq} with
$P$ fixed. For fixed $P$ and $\epsilon>0$ choose the approximating
diagonals $D_p$ in \eqref{localinf} with error at most
$\epsilon/(1+\sum_{q\in P}\log q)$. Put $D=\bigotimes_{p\in P}D_p$.
Apply the bound just proved for $b_p$ to the single tensor
$T\otimes D$, fixing $D$ before choosing the common power
in this application. The difference $B-c$ and the bound $h$
are unchanged. As in Proposition~\ref{pvalconseq},
\[
 F(T)-F_p(T)
 \le F(T\otimes D)-b_p(T\otimes D)
             +\frac{\epsilon}{1+\sum_{q\in P}\log q}.
\]
Sum with weights $\log p$ and let $\epsilon\downarrow0$.
For the diagonal, sum and power rules repeat the
argument of Section~\ref{pval} starting at the estimate
for $b_p$. Thus this route uses the same $F$ and
\eqref{localinf} without a separate modular approximation
to the chain tensor before constructing the box.

The auxiliary ultrafilter on finite sets of tags in
Section~\ref{tagsystems} has already served to realize the
numerical ranks. We now use a separate ultrafilter on the
positive integers for the vertical scale. Likewise the filter
in Section~\ref{replica} acts on the replication index only.
Each of these choices is common to all matrices in its domain.

To make the common limit explicit, denote the vertical
scale temporarily by $l$ and fix a second free ultrafilter
$\mathcal V$. Use
\[
 A\in\mathcal W
 \quad\Longleftrightarrow\quad
 \{l:\{j:(l,j)\in A\}\in\mathcal U\}\in\mathcal V .
\]
This filter contains all simultaneous conditions
$l\ge l_0,\ j\ge j_0(l)$, with arbitrary finite
$j_0(l)$. For a fixed box and breakpoint list the inner limit of
$A_F$ is computed with the very $\mathcal U$ that defines
\eqref{rankN}. By \eqref{uniformglobaltype} its outer
limit is therefore the column integral $J$ of that rank
realization.

Indeed, for an admissible test with $r>0$ let $X$
have closed upper tail $f(b)/r$ in \eqref{cutstrip}.
Equations \eqref{innerN} and \eqref{tagexp} give
\[
 \lim_{j\to\mathcal U}A_F
   =rl\log(N_{1/l}/r)
   =rl\log\mathbb E\exp(X/l),\qquad J=r\mathbb EX.
\]
The basis and column estimates in
Proposition~\ref{uniformrankintegral} bound
$\mathbb E((X-\mathbb EX)^2\exp(|X-\mathbb EX|))$
uniformly on compact sets of shifts. Thus the inner
limit differs from $J$ by $O(l^{-1})$ there.
For each fixed $l$ the inner convergence is uniform
on these compact sets by the $r$-Lipschitz bound.
In particular the word cutoff may depend on $l$.

Proposition~\ref{typeentropy} gives $q_p\le J$ and the
joint lower bound in \eqref{rawprime} on every finite prime
set. We verify subadditivity on each fixed box and breakpoint
list, using the same $\mathcal W$ for every prime and test.
Write $q_p(a)=\lim_{\mathcal W} A_{F_p}(a)$, with
$q_p(0)=0$ for the empty test. Permuting the output and input
indices permutes the types in \eqref{testtensor}.
By \eqref{pblock} the error in the upper bound for
$A_{F_p}(a+b)-A_{F_p}(a)-A_{F_p}(b)$ is
$O_{a,b,p}(\sigma+l^{-1})$, so $q_p$ is subadditive.

Fix an admissible appended block $u$ on the same
box and breakpoint list. Write $r>0$ for the output
dimension of $a$ and $k'$ for the input dimension
of $a'$ in Lemma~\ref{integralcolumncomparison}.
For the comparison $a\mapsto a'$ let $s,k_u$
be the output and input dimensions of $u$. Applying
that estimate to $P\oplus I_s,Q\oplus I_{k_u}$ gives
\[
 A_{F_p}(a'+u)-A_{F_p}(a+u)
 \le (r+s)\sigma\max(E\cup\{0\})\log(k'+k_u).
\]
The right side tends to zero with $j$ at each fixed $l$.
For a block upper triangular test $a_{\rm tr}$ and its
block diagonal part $a_{\rm diag}$, both admissible,
take the counts of any nonzero type of $a_{\rm diag}+u$.
The first block has equally many output and input
positions. Since the lower left block vanishes, every
first-block input already uses a first-block output.
No upper right entry can occur and the appended block
is unchanged. Thus the triangular supremum includes
all these types, giving
\[
 q_p(a_{\rm diag}+u)\le q_p(a_{\rm tr}+u).
\]
For multiplication of column $i$ by $p$ and increase
of $\beta_i$ by one, assume both tests are admissible.
Keep a basis of standard columns in each of the two tests.
For a fixed type with $n_i$ occurrences of the changed column,
also after appending $u$, we have
\[
 F_p(p^{n_i}U)+w(U)+n_i=F_p(U)+w(U).
\]
Indeed, in \eqref{localinf} multiplication by a rational scalar
transports decompositions in both directions, and on the
$m$th power its valuation is multiplied by $m$.
The same diagonal factors are available on either side.
Thus both contextual inequalities hold at equality for the
suprema. They pass through \eqref{primecontext} and both
averages of Theorem~\ref{freshfactors}, since the change
leaves all partition filtrations fixed. In \eqref{precision}
the appended identity columns are kept throughout.

Finally let $a_c$ add $c$ to all shifts of $a$.
For $r,s>0$ put $t=r+s$ and
$v=b_1/(b_1+b_2)$ in \eqref{sectorexp}. On the common
set of indices for the two blocks, $g=l+O(\sigma)$ and
$v=r/t+O(l^{-1})$. Thus
\[
 A_F(a_c+u)-A_F(a+u)
 =tg\log(1+v(\e^{c/g}-1))
 =rc+O((|c|+c^2)/l).
\]
Indeed the second derivative in $c$ lies in $[0,t/(4g)]$.
For bounded $c$, \eqref{sectorshift} gives
\[
 \sum_p(\log p)\big|
 (A_{F_p}(a_c+u)-A_{F_p}(a+u))-
 (A_F(a_c+u)-A_F(a+u))\big|\ll |c|/l .
\]
Since $\log p\ge\log2$, the local increments tend to $rc$
uniformly in $p$ for this fixed appended block.
With $s=0$ the shift is exact,
since the unused columns have count zero. A block
with no outputs contributes zero to a diagonal sum.
For example the matrix comparison gives
\[
 \forall u,\qquad q_p(a'+u)\le q_p(a+u).
\]
The error before passage to the limit may depend on
$u$. The filter and the resulting functions $q_p$
are fixed independently of $u$. This is the order of quantifiers in
\eqref{primecontext}. No equality
of the preliminary prime values across different boxes
or breakpoint lists is needed.

In particular consider a fixed nonempty test
with shifts in a compact set $K_0$. On a set in
$\mathcal W$ one has simultaneously for all primes
\begin{equation}\label{uniformrawprime}
 \sup_{\beta\in K_0}
 |A_{F_p}(\beta)-J(V,x,\beta)|
 \le \frac{C}{l}+\frac{C_V+C/l}{\log p}.
\end{equation}
Indeed \eqref{uniformglobaltype} bounds the global
error by $C/l$ there. It gives a common lower bound
for $A_F$ since $J$ is Lipschitz.

The constants in
\eqref{finiteprimeall} are uniform on $K_0$ since
the shift term per unit degree is bounded by
$\sup_{\beta\in K_0}\|\beta\|_\infty$. Intersect the sets of word indices for
\eqref{uniformglobaltype} and \eqref{rowimprovement}
at each sufficiently large $l$. For each $\beta\in K_0$
choose a maximizing sequence at the given word index and $l$,
and take a subsequential limit $\pi$ as in the proof of
Proposition~\ref{uniformprimematrix}. This choice may depend
on $\beta$ and precedes the choice of any finite set of primes.
Use its output margin $\alpha$ in \eqref{rowimprovement}
and put $w_{ai}=\pi_{ai}/\alpha_a$. On this common set,
\[
 \begin{aligned}
 \sum_p(\log p)(A_F-A_{F_p})
 &\le E_V(w)+O_{K_0}(l^{-1})\\
 &\le C_V+O_{K_0}(l^{-1}),
 \end{aligned}
\]
by the estimate following Proposition~\ref{rowcapacities}.
The weights may depend on $\beta$, but are chosen
before the prime. Keeping one nonnegative summand
and using the global error gives \eqref{uniformrawprime}.
In fact, writing $a_\beta=(V,x,\beta)$, we have
\[
 \lim_{(l,j)\to\mathcal W}\sup_{p\ {\rm prime},\,\beta\in K_0}
     |A_{F_p}(\beta)-q_p(a_\beta)|=0 ,
\]
where $p$ runs through the primes. For fixed $p$, taking
the limit in \eqref{uniformrawprime} gives
\[
 0\le J(a_\beta)-q_p(a_\beta)\le C_V/\log p.
\]
Thus for $P\ge2$, on the same set in $\mathcal W$,
\[
 \sup_{p>P,\,\beta\in K_0}|A_{F_p}(\beta)-q_p(a_\beta)|
 \le C/l+(2C_V+C/l)/\log P .
\]
For $p\le P$ use a finite $\delta$-net of $K_0$.
By \eqref{valsup}, both functions of $\beta$ are
$r$-Lipschitz for the maximum norm, so the error off
the net is at most the error on it plus $2r\delta$.
Take the filter limit first, then $\delta\downarrow0$
and $P\to\infty$.

For fixed primes one
retains the joint inequality of \eqref{finiteprimeall}
by taking limits on finite sets before taking their
supremum. The final passage in \eqref{primecompact} takes
place after these limits. This supplies the remaining
hypotheses without choosing a field or any interpolation
data.

There is a shorter choice if only the final prime
functionals are needed. Use \eqref{pblock}, the
triangular estimate, the compensated multiplication
and \eqref{finitecolumnmap} with the shift calculation
of Section~\ref{pstruct}. These use no comparison between
jointly and separately balanced words at a prime.

The global system has the common partition filtration identity by
Theorem~\ref{outputmgf}, and its alphabet symmetry follows
by relabeling in \eqref{testtensor}. Apply
Theorem~\ref{freshfactors} before Section~\ref{binarylift}.
In this order \eqref{pcover} and \eqref{primefirstorder}
are unnecessary. The averaged values supply all
the matrix rules and \eqref{primecompact}. Use these
same values throughout the subsequent constructions,
including the shifts of the identity columns in
\eqref{precision}.

In the proof of Lemma~\ref{translatedprime} we use
\eqref{precision} on the nonnegative system only.
The intervals used for the pure lifts will be constructed anew
from $J_p^*$ after replication. We compare numerical tests
through the intervening limits.

For \eqref{replicadiagonal} it suffices to apply
Proposition~\ref{addprimes} directly to the limiting $q_p$
on each enlarged grid for its finite set of primes.
The two finite averages and the subsequence of
Theorem~\ref{primesequence} use these additive values.
The following finite approximations to the preliminary
values give an alternative choice. No convergence of the
sums of errors with weights $\log p$ is needed here.

In this last averaging argument one can use
Theorem~\ref{primesequence}. We detail how to synchronize
its preliminary tests with the two limits. Retain every
finite binary box on the countable coordinate set with
every finite dyadic breakpoint list, keeping different
lists as distinct tests.

For these data one sequence
$(l_n,j_n)$, with both indices tending to infinity,
recovers the raw functions $J,q_p$ on all shifts.
Indeed enumerate the matrices, grid partition filtrations, rational
shifts and primes, including the global tests. At step
$n$ choose $l_n,j_n\ge n$ in the intersection of the
first $n$ conditions of agreement within $1/n$ with
their $\mathcal W$-limits.

This intersection belongs to
$\mathcal W$. Only finite matrices up to reindexing are
needed, since permutations of outputs and inputs give bijections
on types. Use the $r$-Lipschitz bound in the shifts
for each supremum to obtain uniform convergence on every
compact shift set for each fixed test shape and prime.

One can include also, for each shape and each integral
shift bound, the sets in \eqref{uniformrawprime} and
the sets where \eqref{finiteprimeall} has a uniform
error constant. On each such set the sum over all
primes of the raw nonnegative losses with weights
$\log p$ is uniformly bounded by the coordinate estimate
and \eqref{finiteprimeall}. The tail argument of
Theorem~\ref{primesequence} therefore applies to the raw
losses as well, on every fixed grid.

All appended matrix comparisons on these grids hold
for the resulting limits, since they are the same
$\mathcal W$-values. The sequence of finite averages
of Theorem~\ref{primesequence} is taken \emph{after}
these limits and before lifting to other alphabets.
Only the additive averages require extension from
dyadic to arbitrary levels. No continuity in the
partition filtrations of an individual raw prime supremum is used.

Here the same sequence works for every fixed real shift vector,
with uniform convergence on compact sets of shifts. For example,
take $V=I_2$, trivial filtrations and shifts $(t,0)$. The type
using only the first column gives
\[
 A_{F_p}(t,0)\ge 2t-2l\log 2,\qquad q_p(t,0)=t.
\]
The first inequality uses the equality tensor on the two
endpoint word alphabets. The second follows from
\eqref{rawprime} with $R=0$. Thus convergence of the raw
values cannot be uniform on the entire shift space.
The all-shift error in \eqref{fixedtypeerror} compares two
values at the same $j,l$. We use \eqref{shiftloss} only
after additive selection.

In particular the tail argument above gives convergence of the
sums of absolute differences of the losses for weights
$\theta_p=o(\log p)$, $\theta_p\ge0$. For $\theta_p=\log p$
we need only the inequality on each finite set followed by
the supremum over these sets.

Alternatively take the degree $d=l_n^3$ in every test
at $(l_n,j_n)$. By \eqref{fixedtypeerror} the error
for each fixed shape tends to zero uniformly in the
prime and the shifts. At this fixed stage, with $j_n$ large enough for the first
$n$ boxes, use the version of \eqref{factorialuniform} for
$\widehat C_{p,l}$ proved after \eqref{boundedintlimit}.
Choose one factorial index, larger than the preceding one,
so that for each of the first $n$ shapes the sum over
primes of $\log p$ times the supremum over shifts of the
absolute error relative to $A_{F_p,d}$ is at most $1/n$.

Using \eqref{boundedintcost} at this step requires
only finitely many evaluations of $F$ for the local
values on these shapes. By \eqref{boundedintlimit}
only finitely many primes can have a positive loss.
The global maximum and these local values still obey
\eqref{fixedtypeloss}. Thus the same sequence supplies
the global integrals and every preliminary prime limit,
with the support chosen before selecting any primes.
All matrix comparisons used in the averaging are taken
on the resulting limits.

\proofstep{Additive choices from the same finite lists}
There is a direct way to include the additive selection
in this approximation. We give the details on a fixed
enlarged binary box in Theorem~\ref{freshfactors}, before
averaging over its permutations and the independent
copies. Use a finite nonempty prime set $P$, put
$\lambda_p=\log p$, $W=\sum_{p\in P}\lambda_p$ and write
$\|z\|_P=\sum_{p\in P}\lambda_p|z_p|$.
We use the preliminary estimates \eqref{rawprime} and
the comparisons in every appended block proved above.

On each enlarged grid choose the initial additive family
by the following construction, before passing to any
subsequence of grids. In particular we do not prescribe
an arbitrary solution of Proposition~\ref{addprimes}
and then seek to approximate that solution.
For a finite family of tests in the initial box first include
all arguments of every requested comparison and addition.
For the two averages also include, on the enlarged box,
\[
          \tau\big(a^{(Y_m)}\big)
\]
for each such argument $a$, every summation index $m$,
and every permutation $\tau$ of the enlarged alphabet.
For an endpoint comparison include also the corresponding
index with $m_j=N$ in the notation of
Theorem~\ref{freshfactors}. Use the same $m,\tau$ on
both sides of a matrix comparison. These transformations
commute with block sum, preserve every required equality of
filtrations, and leave shifts and coefficients unchanged.
The transformed list is finite and is fixed before choosing
the accuracy parameters below.

Fix a finite list $a_i$ of tests on this box, including
the arguments in a finite list of additions, comparisons
\eqref{primecontext} and changes of shifts to be tested.
Include both arguments $a,a'$ of each requested supporting
inequality in the list and all primes occurring in the
comparisons in $P$ before choosing any approximation parameters. For $r$ outputs put
\[
 C_V=\sum_{b=1}^r\log\left(\sum_i |V_{bi}|\right),
 \qquad C_0=1+\sum_i C_{V_i}.
\]
Each inner sum is at least one by admissibility. For
$0<\epsilon<1$ take integers
\[
 n\ge 6C_0/\epsilon,\qquad N=6n\lceil\log_2 n\rceil .
\]
Use as candidates all laws $\mu$ of
$v=\sum_i(m_i+X_i)a_i$ in the proof of
Proposition~\ref{jointaverages}, allowing every subset
$I$ and every nonnegative integral $m$ with
$\sum_i m_i\le nNC_0$. This is a finite family with
rational probabilities. Include the tests $v,v+a_i$
for all these candidates in the list of evaluations.
This last enlargement does not change $C_0$ or $n$.

Here $m$ bounds the deterministic part of the counts.
In the minimization of Proposition~\ref{jointaverages}
the value at $m=0$ is at most $N\sum_iR(a_i)$.
Since the remaining term is nonnegative, a minimizing
choice satisfies
\[
 \sum_i m_i\le nN\sum_iR(a_i)\le nNC_0 .
\]
The independent counts $X_i$ are included separately
with their full ranges $0\le X_i\le2N$.

Write $G$ for the degree $L^3$ global maximum and $Q_p$
for the same maximum with \eqref{boundedintcost} used
at $p$. Give the empty test value zero. By
\eqref{globaltype}, \eqref{fixedtypeerror} and
\eqref{factorialuniform} one can take common indices
$L,j$ and then a common factorial index so that on the
entire enlarged list
\begin{equation}\label{additivegridinput}
       |G-J|\le\epsilon/(1+W),\qquad
       \|Q-q\|_P\le\epsilon,\qquad Q_p\le G .
\end{equation}
Here the first two estimates mean approximation to
the specified limits. First take simultaneous conditions
on $L,j$ in the iterated filter, and then use finitely
many convergences at these fixed parameters. The last
inequality holds by the one-term list.

For each candidate compute
\begin{equation}\label{additivegridvalue}
 K_p(a)=\min\left\{Q_p(a),\
      \mathbb E_\mu\big(Q_p(v+a)-Q_p(v)\big)\right\}.
\end{equation}
We claim that some one candidate satisfies all the
following tests. For each $a$ use one matrix $w_a$ on
the support of $V$, with nonnegative entries and
$\sum_i(w_a)_{ji}=1$ for each output $j$. Put
$(s_a)_i=\sum_j(w_a)_{ji}$.
For $a'=(V,x,\beta')$ and for the requested additions
and comparisons the tests are
\begin{equation}\label{additivegridtest}
 \begin{aligned}
 \|K(a+b)-K(a)-K(b)\|_P&\le10\epsilon,\\
 \lambda_p(K_p(a)-K_p(b)-c)&\le6\epsilon,\\
 s_a\cdot(\beta'-\beta)&\le G(a')-G(a)+3\epsilon,\\
 \sum_{p\in P}\lambda_p(G(a)-K_p(a))&\le E_V(w_a)+6\epsilon .
 \end{aligned}
\end{equation}
In the second line the premise is the comparison of
\eqref{primecontext} for $a,b,c,p$. All these tests
use only the finite values and the indicated data
once the comparisons have been specified.

To prove existence, apply Proposition~\ref{jointaverages}
to the original list with $q_p=J$ outside $P$. This
change respects the preliminary bounds since the losses
are nonnegative. Since $R(a_i)\le C_{V_i}$, the law
given by that proof is among our candidates. Put
$b_p(a)=\mathbb E_\mu(q_p(v+a)-q_p(v))$. The proposition
gives the first line with error $\epsilon$ for $b$,
the second with zero error, and the last with $J,b$
and error $\epsilon$ on taking a maximizer in
$\mathcal W(a)$. Moreover $b_p(a)\le q_p(a)$ by
subadditivity. Consequently
\[
 \begin{aligned}
 \|K(a)-b(a)\|_P
 &\le\|Q(a)-q(a)\|_P\\
 &\quad+\mathbb E_\mu\big(\|Q(v+a)-q(v+a)\|_P
                                +\|Q(v)-q(v)\|_P\big)
 \le3\epsilon.
 \end{aligned}
\]
This uses the same law at every prime.

For the addition test the error is at most
$\epsilon+3(3\epsilon)=10\epsilon$, since $a,b,a+b$ were all
included. For the comparison at a single $p$, each weighted
coordinate error is at most the full norm, giving $6\epsilon$.
For the supporting inequality the two global errors contribute
at most $2\epsilon/(1+W)$. Finally,
\[
 \begin{aligned}
 \sum_{p\in P}\lambda_p(G(a)-K_p(a))
 &\le \sum_{p\in P}\lambda_p(J(a)-b_p(a))
       +W|G(a)-J(a)|+\|K(a)-b(a)\|_P\\
 &\le E_V(w_a)+\epsilon+\frac{W\epsilon}{1+W}+3\epsilon
 \le E_V(w_a)+5\epsilon .
 \end{aligned}
\]
By continuity on the compact probability simplices the
maximizing matrices may be rounded to a sufficiently
fine rational grid, preserving their support restrictions
and, for each output $j$, the equality $\sum_i(w_a)_{ji}=1$.
Indeed, round the allowed entries down to multiples of $1/M$
and add the deficit to one allowed entry for each $j$.

The sum of absolute changes for that $j$ is at most twice
the number of inputs divided by $M$. For sufficiently large $M$
the error is at most $\epsilon$ in each
of the last two lines. Thus the choice can itself
be made among finitely many possibilities.

Direct these finite choices by increasing lists and
decreasing $\epsilon$, requiring the evaluated data
to approach the fixed limits as in \eqref{additivegridinput}.
Every selected value satisfies
\[
 G(a)-(C_V+6\epsilon)/\lambda_p
          \le K_p(a)\le Q_p(a)\le G(a)
\]
by nonnegativity of each loss. 
Take one ultrafilter containing all tails of the directed
set of feasible choices on this enlarged grid, including
the prescribed approximations in \eqref{additivegridinput}.
Take the limits of the allocation matrices along this ultrafilter as well.
For any finite set of tests, primes in $P$ and tolerance,
the conditions that all corresponding entries approximate
their limits within that tolerance belong to this same
ultrafilter. They can therefore be imposed together with
any given finite list of comparisons and any smaller
upper bound on $\epsilon$. On this enlarged grid with its fixed set $P$, write
$b_p^{\rm sel}(a)=\lim K_p(a)$ for the common limiting
choice. The quantities $b_p(a)$ used to bound the error
of a single law in \eqref{additivegridtest} may vary with
the law. It is $b_p^{\rm sel}$ that we use in the two
averages and in \eqref{tensorvaluetable}.
We obtain additive values
bounded above by $q_p$ satisfying \eqref{primecontext}
and \eqref{entropyheight}, since every fixed shift
inequality holds eventually to vanishing error.
For identity tests $C_V=0$. This proves that these
values can serve as the initial $b_p$ in the enlarged
box of Theorem~\ref{freshfactors}. Its two finite averages
can equally be taken before this last limit by including
their finitely many arguments. Exact additivity here
is a conclusion at the limit.

Here \eqref{primecontext} applies to $b_p^{\rm sel}$ on the
enlarged box. For a comparison in Theorem~\ref{freshfactors}
put $Ta=\tau(a^{(Y_m)})$. The transformed tests $Ta,Tb$
satisfy the same matrix hypotheses. The comparison on the
enlarged box therefore gives
\[
 q_p(Ta+u)\le q_p(Tb+u)+c
 \qquad\text{for every appended block }u,
\]
including blocks outside the image of $T$. Apply
\eqref{primecontext} to $Ta,Tb$ and average the resulting
inequality for $b_p^{\rm sel}$. This requires no permutation
invariance of $q_p$.

After decoding, \eqref{primeconvex} gives ordinary
limits in \eqref{signedlimit}. This also applies to
the appended comparisons, taking the translation
on the full box before restricting to a subbox.

Return for the moment to a fixed binary box, a fixed $V$
and bounded nonnegative levels. Write $R_{p,m}$ for the
numerical expression in \eqref{precision} with $B_{p,m}$
on the rounded lists, and $R_p$ for its value with the
limiting binary $J_p$ of Theorem~\ref{primesequence}.
Outside the selected prime set at stage $m$ we use the
global value only for this numerical comparison.
By \eqref{shiftloss} applied to $[V,I_r]$ and
Theorem~\ref{primesequence},
\begin{equation}\label{allrowdepths}
 \sup_{p,x,h,d}
 \big|R_{p,m}(d,(x_m,h),V)-R_p(d,(x,h),V)\big|
                      \longrightarrow0 .
\end{equation}
The heights and precisions may depend on $m,p$.
For example the rank of an output $Xu$ at precision $e$
subject to $Au=0$ at precisions $d$ is the difference
of the tests for $\left(\begin{smallmatrix}A\\X\end{smallmatrix}\right)$ and $A$, with the
corresponding coordinate precisions. Thus any fixed finite
list of these presentations uses the same subsequence,
also when the depths increase. No comparison of the
ambient spaces at two different primes is involved.

\proofstep{One sequence through replication}
We show that the numerical matrix values after
Section~\ref{replica} can all be obtained along a
single sequence of nonnegative binary tests. Start with
the additive averages of Theorem~\ref{primesequence}.
This assertion concerns the passage from those averages
to the replicated functions. It requires no countability
assumption on the allowed real shifts.

Use a countable supply of coordinates of each finite
cardinality, identifying other finite boxes by renaming.
Fix the choices in Sections~\ref{binarylift},
\ref{signed} and~\ref{replica}, including the limit
defining $f^*$ there. There are replication indices
$n_j\to\infty$, common translations $a_j\to\infty$,
decoding depths $k_j\to\infty$ and binary grid indices
$m_j\to\infty$ with the following property. On a
given finite box let $z_j(x)$ be obtained by
\[
 x\ \longmapsto\ T_{n_j}x\
 \longmapsto\ (T_{n_j}x)^{[a_j]}\
 \longmapsto\ \text{pullback at depth } k_j\
 \longmapsto\ \text{rounding on grid }m_j .
\]
Use the whole replicated box at the second arrow,
including for a zero column partition filtration.

For each fixed
admissible integral $V$, finite box and bound on the
absolute values of the original levels, we have
\begin{equation}\label{replicadiagonal}
 \begin{split}
 \sup_{x,\beta}\big|J(V,z_j(x),\beta)-J^*(V,x,\beta)\big|
       &\longrightarrow0,\\
 \sup_{p,x,\beta}
   \big|B_{p,m_j}(V,z_j(x),\beta)-J_p^*(V,x,\beta)\big|
       &\longrightarrow0 .
 \end{split}
\end{equation}
Here $\beta$ is unrestricted. Each test is used only
from the stage where all the indicated operations are
defined.

First pass from the signed functions to the replicated
ones. In the filter defining $f^*$ choose an increasing
sequence of indices by testing the first $j$ entries of
an enumeration to accuracy $1/j$. Enumerate rational
levels, rational shifts, all finite boxes and matrices,
and all primes as well as the global place.

For any one
partition chain, changing its levels by at most $\eta$
contributes at most $\eta\sqrt{\log|\Omega_I|}$ in distance.
This bound is unchanged by $T_n$, by \eqref{boxgridlaw}
and $\sum w_{d,k}^2=1$. Thus Proposition~\ref{directcolumns}
and the shift estimate give convergence on compact sets
by finite nets. There are only finitely many chains on
the fixed box. The coordinate bound in \eqref{entropyheight}
gives uniformity in $p$, since both prime losses are
at most $C_V/\log p$, with
$C_V=\sum_b\log\sum_i|V_{bi}|$.

The proof of \eqref{shiftloss} uses just the matrix
comparisons on all shifts, the basis columns, the
global integral and the marginal second moments.
It therefore applies to the signed functions at
$T_n x$. Their second moments are independent of $n$.
Pass to the pointwise limit in \eqref{shiftloss} at
$\beta$ and $\widehat\beta$ to obtain the same estimate for $f^*$.
For a fixed ordering of the shifts, \eqref{capshifts} gives
\[
 \|\widehat\beta\|_\infty\le(k-1)(2T+c_V).
\]
Use Lemma~\ref{unboundedshifts}(1), taking $X$ to index the
bounded filtrations and the global and finite places. The
second moments are uniformly bounded on this set by the
level bound and the size of the original box. There are only
finitely many orderings of the $k$ columns.

Next hold the replication index fixed. Write $f_a$
for the value on translating the replicated list by
$a$, and $f_\infty$ for its signed value. These may
be either the global or the prime functions. By
\eqref{primeconvex} and \eqref{signedlimit} we have
$f_a\downarrow f_\infty$. The same finite net argument
applies on bounded shifts. Indeed the common translation
cancels from the difference of the two entropy functions
on each chain. Here the replication index is fixed. Take the nets on the
entire replicated box $I'$ and allow all chains there within
the given level bound. For two readings $z,z'$ of any one
such chain with corresponding levels at distance at most
$\eta$, their common translation satisfies
\[
 \|\lambda_{z^{[a]}}-\lambda_{(z')^{[a]}}\|_2
 =\|\lambda_z-\lambda_{z'}\|_2
 \le\eta\sqrt{\log|\Omega_{I'}|}.
\]
The choice of the net can therefore depend on $I'$ and is
independent of $a$. This does not require that the weighted
copies of two comparable paths remain comparable.
For each fixed test the convergence is
also uniform over the primes. Temporarily denote the
replicated list $T_n x$ by $x$ itself. Then
\[
 0\le J_p(V,y(a),\beta)-J_p(V,x,\beta)
 \le J(V,y(a),\beta)-J(V,x,\beta)+C_V/\log p
\]
by \eqref{primecompact} and \eqref{signedlimit}, where
$y_i(a)=x_i^{[a]}$ on the replicated box. First discard
the tail by this estimate, then use monotonicity for
the finitely many remaining primes. The variance of an individual translated
column, however, need not stay bounded.

To treat arbitrary shifts we use the one-sided estimate
\[
          f_a(\beta)-f_a(\widehat\beta)\le D_V(\beta).
\]
For the global integral, raising the first $i$ shifts by
$s\ge0$ contributes at most $sr_i$. Discard the other columns
when bounding the increase at each level, then integrate
the change of the first $i$ columns alone, of total
rank $r_i$.

For the prime comparison write $f$ for the functional at fixed
$a$ and write the first $i$ columns
as $MA$, where the columns of the integral matrix $M$
are a basis of their saturated span of rank $d=r_i$.
Write $B$ for the remaining columns. For any list $U$
write $U[s]$ for the same columns and tags with every
shift raised by $s\ge0$. Let $E_q$ be the standard
basis in $q$ coordinates with zero tags and shifts $-H$.
Put $C=(A,E_d)$ and $X=(MA,B,E_r)$.

Form the direct sum of $X$ and $C[s]$ in coordinates
$(x,z)$ of dimensions $r,d$. Apply the integral shear
$(x,z)\mapsto(x+Mz,z)$. Retain every column of $X$
and the raised columns from $A[s]$. Also form pure
$z$-columns of $C$ at their original shifts. For $A$
subtract the corresponding column of $MA$ from the raised
column, and for $E_d$ subtract $ME_d$ using $E_r$.
Use one simultaneous change on the left and right as in
\eqref{finitecolumnmap},
since the two paths in each subtraction agree and the
target shift is no greater than either source shift.
In the order $(z,x)$ the resulting matrix has the form
\[
 \begin{pmatrix}
 C & A & 0 & 0\\
 0 & MA & B & X
 \end{pmatrix},
\]
where the second group has the raised shifts and the
standalone group $B$ may be copied from $X$.
It contains the standard basis in both blocks.
The triangular comparison and then deletion in the
second diagonal block give
\[
 f(C)+f((MA)[s],B)\le f(X)+f(C[s])=f(X)+f(C)+ds.
\]
The same inequality for $d=0$ follows by duplicating
zero columns at arbitrary shifts using zero coefficients.
For each standard column of the translated list let $b_j$
and $y_j(a)$ be its shift and path. The additional columns
of $E_r$ still have zero tags. By the single-column
comparison used in \eqref{shiftloss},
\[
 0\le f(X)-f(MA,B)
 \le \sum_{j=1}^r\mathbb E(-H-b_j-G_{y_j(a)})_+
 \longrightarrow0 .
\]
Here the translating parameter is fixed before $H\to\infty$.
Thus the increase is at most $sr_i$. Open the capped
gaps successively and translate by $\beta_k$ to obtain
the claimed upper bound.
Consequently
\begin{equation}\label{translationcap}
 0\le f_a(\beta)-f_\infty(\beta)
 \le f_a(\widehat\beta)-f_\infty(\widehat\beta)
               +\frac1{2T}\sum_i\mathbb E G_{x_i}^2 .
\end{equation}
This is Lemma~\ref{unboundedshifts}(2) with $f=f_\infty$.
The error involves only the second moments before translation.
In particular the order of limits is
\[
 \limsup_{a\to\infty}\sup_{x,\beta,\,\mathrm{place}}
     |f_a(\beta)-f_\infty(\beta)|
 \le \frac{1}{2T}\sup_x\sum_i\mathbb E G_{x_i}^2
 \xrightarrow[T\to\infty]{}0 .
\]

Finally enumerate the triples consisting of a finite
box, a matrix and a positive integral level bound.
At $n_j$ choose $a_j\ge j$ for the first $j$ triples
to accuracy $1/j$, then $k_j\ge j$ by \eqref{decodeerror}
to the same accuracy. Use the same copied coordinates
and the same decodings on every occurrence.

At this stage the binary boxes are finite and their new levels
are bounded, with a bound depending on $j$. Apply
Theorem~\ref{primesequence} on these boxes and use the rounding
estimate at the global place. A single $m_j\ge j$ on the given
subsequence makes the last error at most $1/j$ for every
one of the first $j$ triples.

Let $\mathcal E_{i,j}$ denote the larger of the two suprema in
\eqref{replicadiagonal} for triple $i$ at stage $j$, and let
$\rho_{i,j}$ be the corresponding error from replication alone.
The choices of $a_j,k_j,m_j$ give
\[
 \max_{i\in I}\mathcal E_{i,j}
 \le \max_{i\in I}\rho_{i,j}+\frac3j\longrightarrow0
 \qquad (I\subset\N_{\ge1}\text{ finite, nonempty},\ j\ge\max I).
\]
In particular one may include a matrix, its enlargement by
identity columns and its enlargement by any fixed finite list
of integral columns in the same $I$.

These suprema do not assert convergence with weight
$\log p$ summed over all primes. Indeed for a fixed matrix
the estimate on two nonnegative deficit families gives only
\[
 \sum_{p>P}\theta_p |d_{p,j}-d_p|
 \le 2C_V\sup_{p>P}\frac{\theta_p}{\log p},
\]
where $d_{p,j},d_p$ denote the respective global values
less the local values and $\theta_p\ge0$. For the full
weight we retain finite prime sets until obtaining a
summable majorant for the particular indices in question.

Append identity columns to a matrix of
steps as in \eqref{recoverstep}. Write $L_j(c)$ for
the resulting global value at stage $j$, and $L(c)$
for its limit. The appended partition filtrations are $z_j(0)$.
If the first error in \eqref{replicadiagonal} is
bounded by $\epsilon_j$ at both $0$ and $-h$, then
Lemma~\ref{cutderivative} gives, for $h>0$,
\[
 \left|r-\frac{L_j(0)-L_j(-h)}h-Q(0)\right|
 \le\frac{2\epsilon_j}h+Q(-h)-Q(0).
\]
Take $j\to\infty$ first and then $h\downarrow0$,
using left continuity even at a full constant step.
At a prime take the second limit in
\eqref{replicadiagonal} with the same appended partition filtrations
and shifts $-d$, adding $\sum d_k$ as in
\eqref{precision}. This computes the final numerical
test. The translated identity columns at a finite
stage need not be the ordinary floors of that stage.
Neither calculation identifies the underlying spaces
at different stages.

\proofstep{Finite tensor values for all the coordinate precisions}
We give a version of \eqref{replicadiagonal} in which
only finitely many values of the chosen $F$ are used
at each stage. Take the initial $b_p$ on each enlarged
grid to be a common cluster point of \eqref{additivegridvalue}
as above. Make this choice before the two averages
of Theorem~\ref{freshfactors} and keep it throughout.
At stage $j$ write $P_j$ for the finite set of primes
of grid $m_j$.

For the first $j$ triples let
\[
  G_j(a)=J(V,z_j(x),\beta),\qquad
  K_{p,j}(a)=B_{p,m_j}(V,z_j(x),\beta),\qquad
  a=(V,x,\beta).
\]
Take $K_{p,j}=G_j$ outside $P_j$. There are functions
$\widetilde G_j,\widetilde K_{p,j}$ obtained from one
finite table, with the same convention outside $P_j$,
such that, for $d_{p,j}=G_j-K_{p,j}$ and
$\widetilde d_{p,j}=\widetilde G_j-\widetilde K_{p,j}$,
\begin{equation}\label{tensorvaluetable}
 \begin{gathered}
  \widetilde d_{p,j}\ge0,\qquad
  \sup_a|\widetilde G_j(a)-G_j(a)|
    +\sum_p(\log p)\sup_a|\widetilde d_{p,j}(a)-d_{p,j}(a)|
       \le 2^{-j}.
 \end{gathered}
\end{equation}
Each supremum includes all real shifts and the whole
indicated range of weight functions. The table records values
at finitely many shifts. We specify the common correction
for all other shifts.

Put
\[
 W_j=\sum_{p\in P_j}\log p,\qquad \delta=2^{-j}/(3+6W_j).
\]
The rounded lists $z_j(x)$
form a finite set. Give the empty test value zero.
For the other tests choose $T$ so the right side of
\eqref{shiftloss} is at most $\delta$ for every such
list. For each matrix and each ordering of the columns,
the shifts $\widehat\beta$ in \eqref{capshifts} now
lie in a bounded box.

On this box use a finite rational
net of mesh at most $\delta/(1+r)$ in the maximum norm,
where $r$ is the number of output coordinates. Choose a nearest point
$b$ to $\widehat\beta$ by a fixed tie rule.

Include the finite list of tests at all net points,
with all permutations and all extensions by $Y_m$
in the two averages. By the choice of the cluster
point, one choice satisfying \eqref{additivegridtest}
approximates
the initial $b_p$ on this entire list at every $p\in P_j$
within $\delta$.

We can require the global error
in \eqref{additivegridinput} to be at most $\delta$
there as well. In particular the indices $L,j'$ in
that construction, the factorial index and the law
in \eqref{additivegridvalue} are common to the list.
Equations \eqref{boundedintlist} and \eqref{boundedintcost}
use only finitely many evaluations of $F$ for these
data.

Apply the same two averages to $G$ and $K_p$
of that construction. At the net points the errors
are still at most $\delta$ by the invariance of $J$
and the definition of $B_{p,m_j}$. The local entries
are bounded above by the global ones since $K_p\le Q_p\le G$.

For either exact function $f=G_j,K_{p,j}$, suppress
the other arguments and denote the corresponding
table entry at $b$ by $v$. Return $v+D_V(\beta)$.
Then
\[
 |v+D_V(\beta)-f(\beta)|
 \le |v-f(b)|+|f(b)-f(\widehat\beta)|
     +|f(\widehat\beta)+D_V(\beta)-f(\beta)|
 \le 3\delta .
\]
The middle estimate uses the shift Lipschitz bound
for the exact grid function. Thus no regularity of
the finite choices in \eqref{additivegridvalue} is
required. In the difference the correction cancels
and the error is at most $6\delta$ at each retained
prime. This proves \eqref{tensorvaluetable}. The
assertion is existential. The choice of the entries
uses the limits, and additivity is required only of
the exact functions.

For existence of exact additive functions alone one can
alternatively apply Theorem~\ref{finiteprimechoice} on
each fixed box and breakpoint list. We retain the common
limiting choice above whenever using \eqref{tensorvaluetable}.
Give every test with no outputs value zero. For $r>0$
the additive values to which we apply the two filters are
\[
 \lim_{l\to\mathcal V}\lim_{j\to\mathcal U}
        g(y)\big(B_p(a)-r\big)
\]
in the notation of that theorem.
On this fixed enlarged box let $\widetilde J_p$ denote
the displayed limit.  Since
\[
 g(\mathsf b_p(a)-r)
 =rg\left(\exp\left(
 \frac{A_p(a)/r+(L-g)\log r}{g}\right)-1\right)
 \longrightarrow q_p(a),
\]
we have $\widetilde J_p\le q_p$.  Theorem~\ref{finiteprimechoice}
gives additivity, the matrix comparisons and the joint
entropy bound. Thus these functions can serve as the
initial additive functions in the two finite averages
of Theorem~\ref{freshfactors}.  Use Theorem~\ref{primesequence}
after those averages. The selection may depend on the
enlarged box and breakpoint list.

\proofstep{The same rational data for every field}
Use the selection of Theorem~\ref{primesequence} throughout.
The preceding argument verifies the hypotheses of
Proposition~\ref{commonranks} on every binary box.
After decoding, translation and replication, take
\eqref{precision} for the resulting functions in every
arity. To verify the assertion about enlarged lists, take
an integral matrix $V=(v_i)$ with $r$ outputs, $U=\prod_i F_{x_i}(b_i)$
and $P$ for the product of the corresponding pure lifts.
Use the final replicated functions in both formulas
\[
 \begin{aligned}
 G(c)&=J^*([V,I_r],(x,0),(-b,c\mathbf1)),\\
 R(d,l,V)&=J_p^*([V,I_r],(x,0),(h,-d))+\sum_j d_j ,
 \qquad l=((x_i,h_i))_i .
 \end{aligned}
\]
The first gives $r(VU)=r-G'_-(0)$ by \eqref{recoverstep}.
In particular, if $U\cap\ker A$ is mapped by $B$, put
$W=\binom A B$, and denote the two functions in the first line
by $G_A,G_W$. For $b_0$ output coordinates of $B$,
\[
 r\big(B(U\cap\ker A)\big)
 =r(WU)-r(AU)=b_0-(G_W)'_-(0)+(G_A)'_-(0).
\]
The difference uses one input product $U$. The functions are
compared for all $c$ before differentiation, as the finite
approximation in \eqref{replicadiagonal} need not preserve
derivatives. The second line gives the finite tests for the variable images
with tags $(\xi x_i,-\xi b_i)$. Intersect with the unit
lattice before taking the image modulo $p^m$ and let
$\xi\to\infty$ as in Proposition~\ref{graphatdepth}.

As in Theorem~\ref{finiteraygraph}, on a constant ray we
may replace a cut at zero by $-1$ in the entire calculation,
including the definition of $C_\xi$. If it is left at zero,
the upper intersection in the unit quotient is the whole
quotient for every $\xi$, and the global cut is full on
$[-m,0]$ in the integral below.

Put $A_{\xi,i}=p^{\xi b_i}N_p(\xi x_i)$,
$A_\xi=\prod_i A_{\xi,i}$ and
$C_\xi=\sum_i\mathbb E(\xi(G_i-b_i))_+$, where
$G_i$ has the marginal law of $F_{x_i}$. Use the test
\[
 W_{\xi,m}=\begin{pmatrix}I_k&I_k&0\\0&-V&I_r\end{pmatrix},
 \qquad
 ((\xi x,0,0),(-\xi b,0,-m\mathbf1)).
\]
It already contains a full identity block. In
\eqref{precision} take the common precision $m$.
The additional floors are redundant since $V$ is integral.
Let $\overline A_{\xi,i}$ denote the variable image at
precision $m$ and put
\[
 E=O_0/O_m,\qquad P_{\xi,0}=\prod_i(E\cap\overline A_{\xi,i}).
\]
The graph image has length $J_p^*(W_{\xi,m})+(k+r)m$.
Its projection to the first $k$ coordinates has length
$km+C_\xi$ by the two-column equality against zero.
In the kernel the graph variable $\bar z\in E^k$ satisfies
$\bar z=-\bar a$, so the possible last coordinates are
exactly $-V\bar z=V\bar a$ for $\bar a\in P_{\xi,0}$.
Changing a representative by $O_m^k$ has no effect because
$V$ is integral. Since $O_m\subseteq O_0$, modularity
identifies $E\cap\overline A_{\xi,i}$ with the image of
$O_0\cap A_{\xi,i}$. Thus
\[
 |VP_{\xi,0}|_p=J_p^*(W_{\xi,m})-C_\xi+rm.
\]
It follows that
\[
 \begin{aligned}
 \ell_m(VP)
 &=\lim_{\xi\to\infty}
       \big(J_p^*(W_{\xi,m})-C_\xi+rm\big),\\
 m\,r(VU)-\ell_m(VP)
 &=\lim_{\xi\to\infty}
       \big(J^*(W_{\xi,m})-J_p^*(W_{\xi,m})\big).
 \end{aligned}
\]
Indeed the global expression after the same subtraction
and addition is
$\int_{-m}^0 r(V\prod_i F_{x_i}(b_i+t/\xi))\,\dd t$
by \eqref{graphcancellation}. The local limit uses
the decreasing upper images in the fixed quotient.
The matrix and the individual ray lifts are fixed
before this limit. The argument applies to an enlarged
matrix with its whole enlarged list of steps.

The intersection is essential. For $V=(1)$, $x=0$, $b=-1$
and $\xi=m=1$, the step is full but the variable lattice is
$O_{-1}$. Equation~\eqref{precision} gives
\[
 R(1,((0,1)),V)=J_p([1,1],(0,0),(1,-1))+1=2 .
\]
Indeed $O_{-1}+O_1=O_{-1}$. Using this value directly would
give defect $1-2=-1$. The image of $O_{-1}\cap O_0$ modulo
$O_1$ has length one and hence defect zero.

For the replicated functions Proposition~\ref{oneprimesupport}
gives \eqref{entropyheight}. In Section~\ref{localmodel}
the removal of the output floor proves \eqref{localvol}
before any pure lift is chosen. Indeed, if $D$ denotes the
designated basis columns, the increment on adjoining
the identity at shift $-e$ is at most
\[
 \sum_{i\in D}\mathbb E(-e-h_i-G_{x_i})_+\longrightarrow0.
\]
For the numerical assertion we only need the finite
intervals. Proposition~\ref{finiteflagquad} and the cube
argument following it give two-column equality at every
shift. Apply Theorem~\ref{finiteraygraph} with $H_a=m$
and $c=0$. At each fixed $\xi$ this gives the two identities
in \eqref{graphcancellation}. Integrating the ranks and
passing to the decreasing upper images gives the two limits above.
No lift of the rational image $VU$ is used. In this application
replace $b_i=0$ by $-1$ whenever $\|x_i\|=0$.
This changes neither the step nor its pure lift.
The replacement concerns the supporting inequalities,
since the shift derivative at a constant cut of level
zero need not be unique.

For $\|x_i\|=0$ and $b_i=0$ replace $b_i$ by $-1$
in the graph and in $C_\xi$. Both the original and the new
step are full, as are their pure images at every depth by
\eqref{rayrep}. On $[-m,0]$ the corresponding global cut
is full in both cases. By \eqref{graphcancellation} this
replacement adds $\xi$ to each of $J^*(W_{\xi,m})$,
$J_p^*(W_{\xi,m})$ and $C_\xi$ per changed column.
In particular it preserves the difference of the graph
values. It removes the ambiguity of the supporting slope
at a constant cut of level zero.

Put $u_i=r(F_{x_i}(b_i))$. For each $\xi$ take one
supporting matrix for this graph by
Proposition~\ref{oneprimesupport} applied to the exact
replicated functions. Its entries may depend on $\xi$.
Use its $i$th variable column sum $s_i$ for both changes
of shift by $\pm1$ and for the entropy bound on every
finite set of primes. The calculation in the proof of
Proposition~\ref{graphatdepth} gives
\[
 |s_i-u_i|\le\frac{m+1/2}{\xi\sqrt{2\pi}\|x_i\|}
                  \quad(\|x_i\|>0),\qquad
 s_i=u_i\quad(\|x_i\|=0,\ \xi|b_i|>m+1).
\]
The first $k$ output coordinates have contributions
$b(s_i)$, and the last $r$ are bounded by the logarithms
of the sums of the absolute coefficients. Let
$\xi\to\infty$ at fixed $m$, then take the supremum over
the finite prime sets. This gives
\[
 0\le\sum_p(\log p)\big(m(r-G'_-(0))-\ell_m(VP)\big)
 \le \sum_i b(u_i)+
          \sum_j\log\left(1+\sum_i|V_{ji}|\right).
\]
Each summand on the left is nonnegative. The argument
applies to the entire enlarged matrix.
For \eqref{experimentinvariance} extend the entire
list to the common box before applying the permutation.
For \eqref{reptest} take the stated decomposition on
disjoint boxes simultaneously for the entire list,
including the enlarged columns. Use the same copies
for each occurrence. Both substitutions commute with
positive dilation and fix the zero filtrations and
the shifts of all graph and identity columns. Thus
the two graph values agree for every $\xi,m$, and
the rank integrals agree for every $c$, before
differentiation or passage to the ray limit.
This applies to both matrices in \eqref{rowpresentation}.

\proofstep{One sequence for the rank and the defects at all depths}
For fixed $V,U,P$ put
\[
 d_p(m)=m\,r(VU)-\ell_m(VP),\qquad D_p=\sup_{m>0}d_p(m).
\]
Since $\widehat{VP}$ is pure of rank $r(VU)$, $d_p(m)$
is the length of the quotient of the two images of
$\widehat{VP}$ and $VP$ at depth $m$. Truncation maps
the larger-depth quotient onto the smaller one. Thus
$d_p(m)\uparrow D_p$, and \eqref{preindex} gives
$\sum_p(\log p)D_p<\infty$ by monotone convergence.

Enumerate the triples of a matrix, a finite box and a
positive integer level bound in \eqref{replicadiagonal}.
At stage $N\ge2$ let $I_N$ contain the enumeration
indices of the first $N$ triples with their level
bounds multiplied by $N^4$. Choose $j(N)>j(N-1)$
with $j(N)\ge\max(I_N\cup\{N\})$. By
\eqref{replicadiagonal} we may require both errors
on $I_N$ to be at most $N^{-4}/2$. We may also
require $2^{-j(N)}(1+1/\log2)\le N^{-4}/2$.
Then \eqref{tensorvaluetable} permits the use of its
finite table for both numerical values with final
errors at most $N^{-4}$. Indeed for $p$ in that table
the error in its prime value is bounded by the
global error plus the error in the difference,
and outside the table the two values coincide.

For any fixed list include both shapes $[V,I_r]$
and $W_{\xi,m}$ in the enumeration, with the original
box and a bound on the absolute values of its levels.
The entries of $W_{\xi,m}$ are independent of $\xi,m$.
Only its levels and shifts change. Enlarging the level
bound by $N^4$ covers $\xi=N^4$, while
\eqref{replicadiagonal} imposes no restriction on the
shifts. Thus the same $j(N)$ is valid at every
$t=\min(m,N)$ for this list once both shapes have occurred.

Every zero partition filtration in the graph has
argument $z_{j(N)}(0)$ in this evaluation. The
finite graph estimate is applied to $J^*,J_p^*$,
where the corresponding arguments are zero.
Write $G_N,K_{p,N}$ for these finite table values
with all columns transformed by $z_{j(N)}$.

For every fixed list choose the integer bound larger than all its original levels, shifts and their absolute values, and at least two. This covers the dilations below, also with the
identity and graph columns. Move every zero-variance cut
to $-1$ or $1$ according as its step is full or zero.

Put $t=\min(m,N)$. In Theorem~\ref{finiteraygraph}
take common depth $t$, $H_a=t$ for every $a$, and
$\xi=N^4$. Its test $W_0$ at offset $c=0$ is precisely
$W_{N^4,t}$ above. Write
\[
 L_x=\sum_{i:\|x_i\|>0}\frac1{\sqrt{2\pi}\|x_i\|},
 \qquad b_{p,N}(m)=
 \big(G_N(W_0)-K_{p,N}(W_0)-N^{-1}\big)_+ .
\]
The theorem and the two approximation bounds give
\[
 |G_N(W_0)-K_{p,N}(W_0)-d_p(t)|
 \le 2N^{-4}+\frac{t^2L_x}{2N^4}\le N^{-1}
\]
eventually for this list, uniformly in $p,m$. Hence
\[
 0\le d_p(m)-b_{p,N}(m)
 \le D_p-d_p(N)+\min(D_p,2/N).
\]
The upper bound follows by separating $d_p(m)-d_p(t)$
from $d_p(t)-b_{p,N}(m)$. Consequently
\[
 \sum_p(\log p)\sup_{m>0}|b_{p,N}(m)-d_p(m)|\longrightarrow0
\]
by domination by $2D_p$. The subtraction is made
before summing over primes.

For the same stages let $G_N(c)$ denote the binary
approximation to $G(c)$ above. With $h=N^{-2}$,
Lemma~\ref{cutderivative} and the marginal density bounds give
\[
 \left|r-\frac{G_N(0)-G_N(-h)}h-r(VU)\right|
 \le 2N^{-4}/h+hL_x .
\]
Indeed the change of the image rank is at most the sum
of the changes of the input ranks. Thus multiplying this
rank approximation by $m\le N$ and subtracting $b_{p,N}(m)$
recovers $\ell_m(VP)$ with error at most $(4+L_x)/N$,
uniformly in $p$. All these conclusions hold on the
same sequence for each fixed finite family of presentations.

\proofstep{Choice of the height on these data}

We now use the exact finite quotients defined by
$J_p^*$, with the pure lift rules of Proposition~\ref{commonranks}.
The numerical approximations at a finite stage are no longer
needed. Theorem~\ref{finiteorder} gives \eqref{coldefect}
on these quotients. Thus the rational choice of height
in the proof of Proposition~\ref{commonfield}, including
Lemma~\ref{rationalrelative} and Proposition~\ref{closedheight},
uses only these data. For the invariance under copies in
Proposition~\ref{copyheightlaw} we can compare indices
before choosing a height. For $S=B(U\cap\ker A)$ and
$W=\binom A B$, apply \eqref{matrixindexbound} to $A,W$
on the product $U$. By \eqref{graphbudget}, for integers
$m\ge1$ and $s\ge0$,
\[
 (\log p)\delta_p(Q,S_m)
 \le \sum_{\ell\ {\rm prime}}(\log\ell)\delta_\ell(Q,S_m)
 \le \frac{m}{s+m}\big(C(A,U)+C(W,U)\big)
 \longrightarrow0\qquad(s\to\infty).
\]
Here the quotient in each summand is taken at its own prime.
Let $i=0,1$ distinguish the two lists. For any integral
matrix $T$ append $T$ to the output of \eqref{precisionword}.
Lemma~\ref{mixedwindows} gives
$|TQ_{0,s,m}|_p=|TQ_{1,s,m}|_p$.
As an integral image contracts length distance,
\[
 \big||T(S_0^\circ)_m|_p-|T(S_1^\circ)_m|_p\big|
 \le\sum_{i=0}^1\delta_p(Q_{i,s,m},(S_i^\circ)_m)
 \longrightarrow0
 \qquad(s\to\infty).
\]
The ranks of $TS_i$ agree by the two tests for $A$ and
$\binom A{TB}$. Subtract the image lengths from $m r(TS_i)$
and take the supremum over positive integer $m$, cofinal
among all depths. This gives equality of the local indices.

Now let $L/\Q$ be finite Galois of degree $d$ and choose
an integral basis $\omega$. For a word $S$ over $L$ and
an integral matrix $T$ the rational data just fixed give
\[
 \begin{aligned}
 r_L(S)&=d^{-1}r_\Q(eS),\\
 h_L(S)&=d^{-2}\sum_{\sigma\in G}h_\Q(e(\sigma S)),\\
 \mathcal L_L(T,S)
   &=\frac1d\mathcal L_\Q([T]_\omega,eS)
    =\sum_{\mathfrak p}\frac{\log N\mathfrak p}{d}
                      \ell_{\mathfrak p}(T,S).
 \end{aligned}
\]
Indeed Section~\ref{fieldextension} realizes each $eS$
in a finite rational power. The indices in the conjugate
summands agree by integral change of basis, giving the
last line by \eqref{fieldweights}. The reductions are
\eqref{fieldred} on the same powers. This proves the
assertion for every $L$ by Proposition~\ref{commonfield}.
The constants in \eqref{commoncut} may depend on $L$.
\end{proof}

\subsection{The residue construction and uniform estimates on a grid}
\label{scalarconstruction}
\label{fieldassembly}
\sectionopening{In this subsection, we pass from the scalar interpolation of Proposition~\ref{commonscalar} to uniform estimates for residue classes modulo higher powers of $p$.}

We separate the scalar conclusion from
the passage to residues modulo higher powers.

\begin{proposition}[Residue flags for one scalar]\label{commonscalar}
Assume the hypotheses of Proposition~\ref{commonranks}.
Use the interpolation calculus of
Sections~\ref{poly}, \ref{variation}, \ref{realinterp}
and \ref{maxfamily} on the linear rank models
of Section~\ref{rankgraphs}. For every uniform $\mathbb F_p$-valued
variable $E$ on a finite box there is a common family of centered flags
$X_\gamma(E)\in\mathcal C_p$, indexed by bounded measurable
$\gamma:[1,p)\to[0,\infty)$, with the following properties.
\begin{enumerate}
\item The assignment is equivariant and, for fixed $E$,
\[
 X_1(E)=[E],\qquad X_{\gamma+\eta}(E)=X_\gamma(E)\boxplus X_\eta(E).
\]

For independent scalars the simultaneous
weight laws are given by \eqref{scalarjoint}.
\item The two-direction interpolation is that of
Input~\ref{twores}. This includes evaluations at
the original nodes, with the prescribed saturation.
\end{enumerate}
The same identities hold in $\mathcal D_p$ for
these flags. The interpolation in the second assertion
uses points of $\mathbb P^1(\mathbb F_p)$.
\end{proposition}
\begin{proof}
Fix $p$ and the signed model of Proposition~\ref{commonranks}.
For scalar variables the notation in Input~\ref{twores} means
\(\Gamma_p(\gamma,E)=X_\gamma(E)\).
We prove its evaluation formula below for \(p\ge7\) and
\(3\le k\le p+1\).
For any finite list of presentations in the descended generators
choose a common field of definition $\mathbb F_{p^f}$ for all
their matrices. Use the regular representation of
Section~\ref{fieldextension} on $f$ copies of each descended step
and divide ranks by $f$. A tower basis repeats every rank
calculation with the relative multiplicity, including the two
ranks whose difference gives the rank of a projected solution
space. Pass to the generated closed space by approximation
in rank distance.
This step uses no splitting hypothesis on $p$ in a number field.

For a finite list of vectors and covectors take one box
containing their supports.  The finite changes of basis act
by permutations of this box.  Use \eqref{initflag} with the
opposite of the full observation transported by the same
permutation.  The two-flag law at $p$ is used for the original
generators.  The simultaneous law of the recovered components
will follow from Proposition~\ref{frameconditioning}.
We specify
the order of the extensions in the proof since the
projection onto a graded piece and the embedding of
a model have different effects on interpolation.

The successive sections of a finite grading and their
direct sum satisfy the rank rules of Section~\ref{rankgraphs}.
The weak maps of Section~\ref{gradelimit} on them therefore
satisfy \eqref{weakgain} and \eqref{weakinterpol}.
In Section~\ref{planelimits} the fixed coordinate flags have
constant distributions after their introduction.
Thus \eqref{uitail} holds for each, and Section~\ref{flagultra}
applies to their finite sums, the integral interpolants
at each fixed precision and their real limits.

For a center take the uniform finite averages in
Section~\ref{planelimits} first. In particular the minimal
realization, the plane comparison and successive
adjustments there take place in the same class of
models. Apply Proposition~\ref{stableadjustments}
with $X^0$ the initial system in $\mathcal C_p$.
Write the maps in its proof as
\[
 \mathcal C_p\xrightarrow{d_0}\mathcal A_0
 \ \xleftarrow{\ \iota\ }\mathcal G_0
 \ \xrightarrow{\ j\ }\widehat{\bigcup_n\mathcal G_n},
 \qquad \iota X=d_0X^0 ,
\]
where $X$ denotes the generating system of $\mathcal G_0$.
Only $\iota,j$ are used as embeddings.

Here Input~\ref{planeinput} is applied anew to each minimized
finite list. Equations \eqref{planechain} and \eqref{planedistance}
give the adjustment after the vector flags have been completed
to a system by Lemma~\ref{vectorflagpair} and the grading
following it. If $Y$ is a member at stage $n$, then its
interpolation norm is unchanged under every subsequent
embedding by \eqref{exactold}. Thus the countable construction
in Proposition~\ref{stableadjustments} supplies the collection
of Input~\ref{adjustmentinput} for $jX$. It requires no
equality of interpolation norms across $d_0$.

Section~\ref{orderspectrum} now gives the resolution of $jX$. Equivalently retain just
the adjustments of the rational multiples, using
\eqref{orderfold} and \eqref{foldloss} to compare
each pair before taking the completion.

For either embedding $i$, at a given integral level
use the functionals $T_k$ of Lemma~\ref{nodeformula} in a chart
containing the chosen node. Then
\[
 U_e=W_e^{h+1}\cap\bigcap_{k<h}\ker T_k,\qquad
 iW_e=W'_e,\quad iU_e=U'_e,\quad i(T_h U_e)=T_h U'_e .
\]
Indeed the defining conditions for $W_e$, the kernel
and its last image are finite linear operations.
Pass to real flags by continuity. Thus the image of
$j$ contains all the evaluations at scales $1,5/4$.
Lemma~\ref{twoscales} recovers all signed directions
there. Averaging in the second coordinate as in
Section~\ref{recoverflags} recovers both basis components.
Pull back along $j$ and include by $\iota$ to obtain
the resolution of $d_0 X^0$ in $\mathcal A_0$.

Now \eqref{replicasteps} and the finite presentation
argument of Section~\ref{resrep} yield \eqref{unitmatch}
for $X^0$.
In this application each initial covector is the translate
of its kernel observation by the negative full observation
on the same box.  Use one column in \eqref{reptest} for all
signed generators on a given subsequence, with the same
renaming at every occurrence.  If a presentation on a disjoint
block is to remain fixed, put all its generators in one
further column of multiplicity one.  The equation matrix,
the matrix with the output equations adjoined, and the
presentations of their sums then use the same substitutions.
At depth one the two ranks in \eqref{replicasteps} agree
separately before taking the dilation limit.  Therefore
\eqref{unitmatch} preserves rank distances and all the finite
operations in the two generated systems.  In particular the
normalized replicated initial system has the same interpolation
norm as the initial one. Apply Proposition~\ref{earlymeasure} to
$d_0$, or use \eqref{onereplicanorm} and
\eqref{chordmass} with just one replication degree.
Thus \eqref{logmeasure} holds in the target
and all positive scales are regular. This use of
replication is specific to the initial scalar system.
In particular \eqref{uniformearlier} applies at each
successive lift for this map.

For all earlier scales
$s\le R$ one can take $C_0=pR$, since
$P_s\le ps X^0$ and $r_s<ps$.
For $d_0$ the kernel identity need not follow from
equality of norms, by Lemma~\ref{weaknode} and its example.
Use Proposition~\ref{weakresolution} instead. Its lifts
at regular scales and their half-open differences give
the resolution in $\mathcal C_p$ with the same measure.
Writing $g=|(p+1)\gamma-2r_\gamma|$, we now have
\[
 d_0\big((\mathcal B_{X^0_\gamma})_s\big)
 =d_0\big((X^0_g)_s\big)
 =\big((d_0X^0)_g\big)_s
 =\big(\mathcal B_{(d_0X^0)_\gamma}\big)_s .
\]

The outer equalities use \eqref{absoluteeval} separately
in the two models. The middle equality uses transport
of the coordinate flags in \eqref{weakprofiles}. No arbitrary
node kernel is transported through $d_0$ in this argument.

\proofstep{Identifying the two lists of approximants}
More explicitly take the common extension in the proof
of Proposition~\ref{weakresolution}. In its source the
lifted system has already been resolved by the regular
adjustments. The unit directions and their two evaluations
in Lemma~\ref{twoscales} are images under the source
embedding of the corresponding flags in $\mathcal C_p$,
by the calculation with $T_h$. Therefore every finite
expression in \eqref{scalarvertices} can be formed in
$\mathcal C_p$ itself.

The same holds on the target side.
For each $n$ the two expressions for a mesh direction
in the extension have weight functions $\gamma_n$ in their
respective resolutions. Hence the extended weak map
takes the first to the second by the weight function identity
in that extension. The coordinate averages are in
common split coordinate systems whose opposite pairs have opposite
images, so their sums are preserved as well. Commutation
with the embeddings and target injectivity give
\[
       d_0 f_n^{\,0}=f_n,\qquad d_0 h_n^{\,0}=h_n
\]
in the initial target, where the superscript denotes
the expressions in $\mathcal C_p$.

This compares the
values of the expressions without commuting a weak
map through the individual polynomial kernels.
By \eqref{scalarhatbound} the same $n$ works for all
interval endpoints on both sides. Taking the limit
gives the basis components for $1_I,u1_I$ in the
original models. Interval step functions are dense
in $L^2(\dd u/u)$, so the isometry for weight functions and
contraction give the assertion for all bounded
nonnegative weight functions.

We now have \eqref{logmeasure} also in the source.
The remaining argument
of Section~\ref{resrep} gives \eqref{repgeneral}, including
equivariance under the entire stabilizer of $E$.
Apply Proposition~\ref{frameconditioning} with
$S=\top$ to get \eqref{scalarjoint} for the whole
scalar basis. Alternatively \eqref{framedrecursion}
gives this law directly and \eqref{rankbessel} gives
the restriction to an outside expression once its
stability follows from \eqref{oneprod}.
For a joint uniform tuple in a finite box, pass to
a common refinement with the standard coordinates.

Corresponding fibres of the two tuple maps have the
same cardinality. Bijections on these fibres give one
permutation carrying all coordinates at once, hence
also every linear form in them. Two choices differ
by a permutation fixing the tuple, so equivariance
under the stabilizers gives the same flags.

Choose both directions of each basis in the same plane.
We verify the hypotheses of the representation calculation on
the generated residue powers. Only the scalar joint law with
trivial conditioning is needed here.

Fix a measurable cell $U$ in $[1,p)$ and use the weight
function $u1_U(u)$. Extend a basis $i,j$ of the plane by the unchanged
outside coordinates, and write $f_i,f_j,h_i,h_j$ for its vector
and dual flags for $u1_U$. The shear relations, permutations and
rescalings show that $f_i\boxplus f_j$ and $h_i\boxplus h_j$
are unchanged by every change of basis in the plane. They are
opposites since the two coordinate pairs split one another.
In these coordinates $i^\perp$ is spanned by the dual of $j$, so
\[
 V=f_i\boxplus f_j,\qquad V^-=h_i\boxplus h_j,\qquad
 D_i^U=\tfrac12(f_i\boxplus h_j).
\]
Adding weights on the joint splitting gives
$D_i^U\boxplus V/2=f_i$ and $f_i\boxplus V^-/2=D_i^U$.

The centered directions $L_s=D_s^U$ are pairwise
opposite by \eqref{centerpair}. The orthogonal summand
calculation after \eqref{adjsmooth} gives
\[
 \|B_{\mathbb P^1(\mathbb F_p)}\|^2
   =\frac{(p-1)^2}{2}\int_U u^2\,\dd m
   =(p-1)^2 |L_s|^2 .
\]
This gives \eqref{allnorm}, so \eqref{subsetvalue}
gives \eqref{fixedtriple}
before invoking any representation. More precisely
the action of a change of basis on the coordinate
plane carries both the vector and the annihilator
in the definition of the centered direction.

Hence
for $p\ge3$ the four-point test of
Proposition~\ref{fourpencil} is equivalent here.
By Proposition~\ref{pencilextension} the evaluated
triple extends the same pencil to the algebraic
closure. We use its restriction to the prime field
in the following scalar calculation. For a disjoint
cell all pairings with either sign of any of these
directions vanish by the disjoint supports in the
weight function integral and the basis identities. Hence every
step of each background is stable under the corresponding
projections by Section~\ref{boxsplitres}.

For a fixed opposite pair write $\mu$ for the law of its
first weight $x$. At continuity levels $s<t$ the nested
projections satisfy $e_s e_t=e_t e_s=e_t$, so
\[
 \operatorname{rk}(e_s-e_t)=\mu([s,t)).
\]
Their rank limits as $s\uparrow c$ and $t\downarrow c$
are $e_{\ge c}$ and $e_{>c}$, with respective errors
$\mu([s,c))$ and $\mu((c,t))$. Their difference is
the projection of rank $\mu(\{c\})$ at the atom.
Every one of these projections preserves each background
step $A$, since $[eA:A]\le\operatorname{rk}(e-e_n)$
whenever $e_n A\le A$.
For finite unions $I,J$ of intervals the projections
commute and their difference has rank $\mu(I\triangle J)$.
Indeed a common subdivision writes this difference as a
sum of disjoint projections with coefficients $1$ or $-1$.
The rank limit is therefore independent of the approximating
sets, and remains idempotent by continuity of composition.
Approximation in $\mu$-measure gives the same invariance
for all Borel spectral projections.

We apply Proposition~\ref{twocopyties} to prove
Input~\ref{reprinput}, using
\[
 |L_s|^2=\tfrac12\int_U u^2\,\dd m<\infty,\qquad L_s=D_s^U .
\]
For a background step $A$ use $A\otimes \overline{\mathbb F}_p^2$ on the two copies
over the residue field. On a tie the complementary
projections of \eqref{tiedcut} act on the copy factor along
the two specified lines, so they too preserve this doubled
step. In particular the three pairs among $0,1,\infty$ give
the grade projections and the two projections of
\eqref{twocomplements} on the doubled space. Hence $U(a),V(b)$
and their inverses preserve $A\otimes \overline{\mathbb F}_p^2$ by the column
construction. Since they preserve $O_N$ as well, they preserve
$\big((A\otimes \overline{\mathbb F}_p^2)+O_N\big)/O_N$ in the quotient.
Doubling with halved ranks preserves the coefficient
equations and their evaluated images. For $D=p^j$ use
the quotient of \eqref{tiedmesh} with $N=D^2$. Its kernel
has rank tending to zero. The same bounded action works
for the whole pencil, with invariant images of the doubled
background steps. In particular
\[
 \max_{s\in\mathbb P^1(\mathbb F_p)}
 d(\pi_j L_s,\widehat L_s)
 \le 3/(2D)+2E_j\longrightarrow0 .
\]
For each fixed expression commute its operations past
$\pi_j$ on the original arguments by \eqref{quotienttail},
using two nodes for addition. Then replace the images
by their approximants using Proposition~\ref{intervar}.
Distances converge by clipping as in the proof preceding
Proposition~\ref{quotientwidth}. Thus this construction
supplies the bounded actions and all the required limits
without using a Gaussian weight law.
Applying \eqref{onecellout} on successive cells and
Lemma~\ref{celldistance} proves
the second assertion. The inclusion into $\mathcal D_p$
preserves all these evaluations by the generated
space argument in Section~\ref{commonheight}.

\proofstep{Transport at a proper subset of the nodes}
One can also compare the entire saturated families
through $d_0$. The formula \eqref{spectraljettransport}
concerns the centered pencil on all the nodes. Here
take any $\mathcal N$ in Input~\ref{twores}, put
$k=|\mathcal N|$, and let $Y$ be the interpolant
of the uncentered vector flags of weight function $\gamma$.
For $\omega=\gamma/u$ simple, use the cells $U$
of constancy with values $\omega_U$.

Let $\Delta_U$
and $\nu_U$ be the normalized score and degree for
the constant list $\omega_U$ on $\mathcal N$. Then
\begin{equation}\label{subsetdefect}
 \begin{aligned}
 \|Y\|^2&=\frac12\sum_U(k^2\omega_U^2+\Delta_U^2)
                                     \int_U u^2\,\dd m,\\
 D_Y&=\sum_U\Delta_U\nu_U\int_U u^2\,\dd m .
 \end{aligned}
\end{equation}
Indeed on $U$ write $V_U$ for the equal pair of
vector flags of weight function $u1_U$.

It is independent
of the basis by the shear identities. In the basis
of any two distinct directions the sum $V_U$
and the centered difference are in the same flat.
Thus $V_U$ splits along this opposite pair. All
terms on other cells split along it as well by the
disjoint support calculation above.

Consequently
in removing the centered term of $U$ one may include
$\omega_U V_U/2$ with the remaining backgrounds.
Addition of these backgrounds respects the splitting
by the step formula and closure. The original input
is recovered by adding back the centered term:
at a given node use one basis beginning with its
direction on all the cells.

Apply \eqref{cellmapdegree} successively in the
original model. On the cell $U$ one has
$\sigma_U^2=\tfrac12\int_U u^2\,\dd m$.
At the end the input at every node is the same
flag $\boxplus_U\omega_U V_U/2$. Its interpolant
is constant with value $k$ times this flag, by
splitting along its steps in \eqref{polypres}.
It has defect zero and gives exactly the first
term of the norm formula.

The calculation applies also to the resolved target
of $d_0$. It uses only the opposite pairs, the
evaluated triple and the stability of the background
steps, by Proposition~\ref{twocopyties}. These follow
there from \eqref{centerpair}, \eqref{subsetvalue}
and the same basis calculation. In particular the
target need not realize a second Gaussian system.

The two expressions in \eqref{subsetdefect} agree
on the two sides. Approximate $\gamma/u$ in
$L^2(u^2\,\dd m)$ by nonnegative simple functions
on the same partitions. Proposition~\ref{intervar}
and \eqref{costcontinuous} give equality of the two
norms and of the two defects in the limit. Writing
$Y'$ for the interpolant in the target, we obtain
from Theorem~\ref{realjetbudget}
\begin{equation}\label{subsettransport}
 d_0Y_x=Y'_x,\qquad d_0J_{x,t}Y=J_{x,t}Y'
 \quad(x\in\mathbb P^1(\overline{\mathbb F}_p),\
                     0<t\in\mathbb Z[1/p]).
\end{equation}

The input flags here correspond by the vector
component of \eqref{weakprofiles}. For $x\in\mathcal N$
the first identity already concerns $Y_x^{\rm mod}$
of Lemma~\ref{nodeformula}. In the notation of
\eqref{rawtwist} this is $\mathcal J_0Y$ since the simultaneous
image at twist zero takes the constant coefficient,
and the final grading has one summand. Transport
of $\mathcal J_CY$ for a nonconstant twist would
require a separate argument.
\end{proof}

\begin{lemma}[Contact at distinct residue directions]\label{digitseparatecontact}
Let $p\ge7$, $n\ge1$ and $3\le K\le p+1$.
Let $\mathcal N\subseteq\mathbb P^1(\mathbb F_p)$ have
$K$ elements and put $\epsilon=1/K$. Use the bounded
nonnegative measurable arrays $a,c$ of Section~\ref{varydigit},
extended by zero at $n$, with
\[
 a_i\ge c_i\ge a_{i+1},\qquad
 d_i=a_i-c_i\in\{0\}\cup[2\epsilon u,u].
\]
Let $\mathcal Y$ interpolate $z_v=Z_v(a,c)\boxplus y$
for $v\in\mathcal N$. Here $y$ is fixed over an observation independent of the
joint observation of the two active coordinates, all on
one common refinement in the original residue model.
Use \eqref{zgram}, \eqref{arrayshear}, \eqref{arraycross},
the independent product \eqref{indregroup}, the single-block
evaluation \eqref{singlevar} and the ordinary bound
\eqref{upperdigits}. Assume the variational and continuity
rules of Lemma~\ref{crossfamily} and Proposition~\ref{intervar},
the concavity and translation rule of Lemma~\ref{translatejet},
and the evaluation bounds \eqref{twoev} and \eqref{evalpair}.

Then for every $s\in\mathbb P^1(\mathbb F_p)$,
\[
 \mathcal Y_s=Z_s(A,C)\boxplus Ky,\qquad
 A_i=Ka_i-u1_{a_i>c_i},\quad C_i=Kc_i+u1_{a_i>c_i}.
\]
At a prescribed point the value on the left is the saturated
evaluation. For simple ratios $d_i/u$ each family $F$ with
positive coefficient in \eqref{commonarray}, including the
constant terms, satisfies
\begin{equation}\label{digitindividualcontact}
 \mathcal L_z(F)=[F,\mathcal Y]=(F_s,\mathcal Y_s)_0 .
\end{equation}
\end{lemma}
\begin{proof}
Write
\[
 d_i=a_i-c_i,\qquad h_i=u1_{d_i>0},\qquad G_i=A_i-C_i.
\]

The gap assumption gives
\[
 G_i=Kd_i-2h_i\ge0,\qquad
 A_i\ge C_i\ge Ka_{i+1}\ge A_{i+1}.
\]
Thus the predicted pair interlaces, and its value at a given
direction is independent of the lift. The coefficients are
\[
 \gamma_i=\frac{G_i}{1-2\epsilon},\qquad
 \varphi_i=C_i-\epsilon\gamma_i-\sum_{j>i}\gamma_j .
\]
Here $d_i\le u\implies 0\le\epsilon\gamma_i\le h_i$.
Extending by zero at $n$ and using $c_i\ge a_{i+1}$ gives
\[
 \varphi_i-\varphi_{i+1}
 \ge (h_i-\epsilon\gamma_i)+(h_{i+1}-\epsilon\gamma_{i+1})\ge0 .
\]
Thus the equal array is admissible. On a cell $U$ of
constancy of all the ratios write $\gamma_i=\gamma_{i,U}u$.

If $d_i=2\epsilon u$ then $G_i=0$, so this layer
requires no varying block on $U$.
Fix $s\in\mathbb P^1(\mathbb F_p)$, possibly a member of
$\mathcal N$. Work in the original residue space. We
use the ordinary grading only for \eqref{upperdigits}.
For a finite partition as in \eqref{commonarray}, put
\[
 H_s=Z_s(A,C)\boxplus Ky,\qquad
 N=|H_s|^2=\langle A,A\rangle+\langle C,C\rangle+K^2|y|^2 .
\]
Test separately with the following families, writing
$\lambda_F$ for their coefficients.
\[
 \begin{array}{c|ccc}
 F&\underline{Z_0(\varphi,\varphi)}
     &\underline{Ky}&\mathcal J_{m,U}\\ \hline
 \lambda_F&1&1&\gamma_{m,U}.
 \end{array}
\]
Omit zero coefficients.

When working in $\mathcal D_p$, realize the observation
fixing $y$ on a separate block by matching the joint fibres
as in the proof of \eqref{indregroup}. In any one of the
bases used below, \eqref{ambientcutzero} against every
step of $y$, followed by clipping and integration, gives
\[
                 (Z,y)_0=0
\]
for each array sum $Z$ in that basis. Here take the cone of all
bounded nonnegative decreasing arrays in the fixed coordinates,
without imposing the upper bound on the gaps. It is stable
under addition. Apply \eqref{conemetric} to this cone
and the ray of $y$. In particular the norm and
regrouping rules with $y$ hold separately in each basis.
For the varying test $F=\mathcal J_{m,U}$ write $b_w$
for the inputs of $KF$ as in Input~\ref{unitdigit}.
Then \eqref{constantjet} gives
\[
 [F,\underline y]\ge K^{-1}\sum_{w\in\mathcal N}(b_w,y)_0=0.
\]
This argument uses no common splitting of the directions
at different nodes.
For the upper bound \eqref{upperdigits} in this setting
apply \eqref{externalupper} with $y_v=y$ for all $v$.
The background interpolant is the constant family on
$Ky$, and $M_i=K(a_i+c_i)$, $G_i^*=G_i$.

In the flag space at $s$
the sum of the $\lambda_F F_s$ is $H_s$. Indeed by
\eqref{singlevar}, after division by $K$, the block at
$m$ has both weights $w_U=u1_U$ before $m$, the pair
$((1-\epsilon)w_U,\epsilon w_U)$ at $m$ and zero
thereafter. Hence at digit $i$ the two weights are
\[
 \varphi_i+\sum_{m>i}\gamma_m+(1-\epsilon)\gamma_i=A_i,
 \qquad
 \varphi_i+\sum_{m>i}\gamma_m+\epsilon\gamma_i=C_i .
\]
Only addition in this coordinate system and the independent
summand $Ky$ have been used.

For every retained $F$ we claim
\[
 (F_s,H_s)_0\le\mathcal L_z(F)
       \le [F,\mathcal Y]\le(F_s,\mathcal Y_s)_0 .
\]
The last two inequalities are Lemma~\ref{crossfamily}
and \eqref{evalpair}. For the equal array the first two quantities both equal
$\langle\varphi,K(a+c)\rangle$, since $A+C=K(a+c)$.
For $\underline{Ky}$ they both equal $K^2|y|^2$ by
independence. For $F=\mathcal J_{m,U}$ the first quantity is
\[
 \sum_{i<m}\langle A_i+C_i,w_U\rangle+
       \langle(1-\epsilon)A_m+\epsilon C_m,w_U\rangle .
\]

Here $G_m>0$ on $U$, so $d_m=\theta u$ there with
$2\epsilon<\theta\le1$. To verify the first inequality for this one family,
put $\kappa_U=\langle w_U,w_U\rangle$. The interpolation
identity for $KF$ gives
$\sum_v I_v(F;b_v)-D_F=K\|F\|^2$. Also
\[
 \|F\|^2=(2m+1-2\epsilon+2\epsilon^2)\kappa_U,\qquad
 I_v(F;b_v)\le(2m+1-\epsilon)\kappa_U .
\]
By concavity from zero on each ray,
\begin{align*}
 \sum_v I_v(F;\theta b_v)-D_F
 &\ge K\|F\|^2-(1-\theta)K(2m+1-\epsilon)\kappa_U\\
 &=\big(K\theta(2m+1-\epsilon)-(1-2\epsilon)\big)\kappa_U .
\end{align*}

On $U$ remove $\theta w_U$ from both arrays before
layer $m$ and from the first array at layer $m$.
The new entries at $m$ both equal $c_m$ there. When $m>0$
the smaller preceding entry satisfies
$c_{m-1}-\theta u\ge a_m-\theta u=c_m$.
Thus the residual pair $R_v$ is admissible and
$z_v=\theta b_v\boxplus R_v\boxplus y$ in this basis.
For every $w\in\mathcal N$, including $w=v$,
\[
 (R_v,b_w)_0=
 \sum_{i<m}\langle a_i+c_i-2\theta w_U,w_U\rangle
       +\langle c_m,w_U\rangle .
\]
Indeed the earlier entries of $b_w$ agree on the two
directions and the residual entries at $m$ agree on $U$.
Use \eqref{shiftjet} and the constant test \eqref{constantjet}
at each $v$.

The pairing with the independent term contributes
at least zero. Adding the residual bounds cancels
$2mK\theta\kappa_U$. The first inequality follows since
\[
 (1-\epsilon)A_m+\epsilon C_m
 =Kc_m+\big(K\theta(1-\epsilon)-(1-2\epsilon)\big)u,
 \qquad u\in U .
\]
Only this restriction enters the pairing with $w_U$.
Thus by \eqref{super} in the flag space,
\[
 N=\sum_F\lambda_F(F_s,H_s)_0
 \le\sum_F\lambda_F\mathcal L_z(F)
 \le (H_s,\mathcal Y_s)_0 .
\]
Since $A+C=K(a+c)$ and $A-C=G$, the right side
of \eqref{upperdigits} equals $N$. Therefore
\[
 d(\mathcal Y_s,H_s)^2
 =|\mathcal Y_s|^2+N-2(H_s,\mathcal Y_s)_0\le0 .
\]

In particular equality holds separately in all three
inequalities for every retained test. More generally
an error $\eta$ in the summed lower bound and an excess
$\delta$ in the squared norm give
$d(\mathcal Y_s,H_s)^2\le2\eta+\delta$.
The argument includes $N=0$.
This proves \eqref{digitindividualcontact}, since
each retained coefficient is strictly positive.
For general ratios partition the range of the bounded vector
$(a_i/u,c_i/u)_{i<n}$ into boxes of diameter at most $\eta$.
Refine their inverse images by the sets $d_i=0$.

On each cell of positive measure choose one attained
vector satisfying all order
and gap inequalities, and multiply its entries by $u$.
This preserves the support of each transfer almost everywhere.
Each entry changes by at most $\eta u$, so its squared
$L^2(\dd u/u)$ error is at most $\eta^2\int_1^p u\,\dd u$.
The same bound with factor $K^2$ applies to $A_i,C_i$.
Use \eqref{zgram} and Proposition~\ref{intervar} and let
$\eta\downarrow0$. This proves the evaluation identity
uniformly in $s$.

\end{proof}

\begin{proposition}[Interpolation of arrays and independent jets]\label{commonarrays}
Under the hypotheses of Proposition~\ref{commonscalar},
let $p\ge7$, $n\ge1$ and $3\le K\le p+1$. Use the
full box splittings of Section~\ref{boxsplitres} and the
grading and limit operations of Sections~\ref{evalgrade}
and \ref{flagultra} on the signed systems.
Then the flags $Z(a;L)$ in $\mathcal C_p$ for decreasing
bounded nonnegative measurable arrays satisfy Input~\ref{unitdigit}
and, when a further direction is available,
Input~\ref{indjets}.

For $P=p$ and the data of
Section~\ref{secondprime} the sum of these flags on the
specified variables satisfies Input~\ref{resinterp}.
In fact the last loss in \eqref{residueextra} can be
omitted. More precisely,
\begin{equation}\label{sharperjetloss}
 \frac{\|\mathcal Y^+\|^2-\|\mathcal Y\|^2}{2}
 \ge t\int_* C+\int_*G\min(t,u)+Kt\sum_{\alpha\in A} M_\alpha .
\end{equation}
The evaluation identities and norm bounds hold also
after inclusion in $\mathcal D_p$.

For arrays in one
coordinate system, Corollary~\ref{arraybackground} and
Proposition~\ref{independentjets} allow background
flags in $\mathcal D_p$ fixed over a disjoint block.
For changing directions and arbitrary background flags
fixed over that disjoint block one has the upper
bound \eqref{externalupper}.
\end{proposition}
\begin{proof}
We first describe the use of the array laws in the ambient
space, taking the interval construction of
Sections~\ref{digitlift}--\ref{intervalcomp} as given.
Below we recall the order of the gradings in that construction.

For the background assertion in $\mathcal D_p$ take $S$ fixed
over the disjoint block.  By \eqref{layerproduct} at depth one,
followed by restriction of scalars, each original signed
step $U$ off that block satisfies
\[
 r(S\cap U^{\oplus k})=r(S)r(U)
 \qquad(S\text{ of arity }k).
\]
Indeed, after approximating $S$ by a finite presentation,
exchange the active block with a fresh copy outside that
presentation.  This fixes $S$ and preserves the error.
Thus both signs of the original observations have zero
pairing with $1_S$.  The construction preceding
\eqref{ambientcutzero} and the integral there extend the
equality of ranks to the lattice of the array cuts in one
coordinate system.  Apply \eqref{mixedword} in this system
before forming the Taylor images. For changing directions first pass to the ordinary digit
grading on the active block, as in \eqref{externalupper}.
The outside steps split along both signs of every initial
digit cut by \eqref{layerproduct}. At a given node the
active array and the outside term have zero pairing before
and after this grading, by \eqref{ambientcutzero} in the
basis at that node. Thus their sum passes to the graded
model. There \eqref{weightedcarry} leaves separate scalar
pairs, and one may remove their centered terms by
\eqref{cellmapdegree}. The remaining equal pairs have
a common coordinate system, to which \eqref{mixedword}
applies. Now specialize to $y_v=y$, $a_v=a$, $c_v=c$ with
$a_i\ge c_i\ge a_{i+1}$ and
$d_i=a_i-c_i\in\{0\}\cup[2u/K,u]$ as in
Section~\ref{varydigit}. Then
$M_i=K(a_i+c_i)$ and
$G_i^*=Kd_i-2u\mathbf1_{d_i>0}$ in \eqref{externalupper}.
The outside contribution is
$K^2|y|^2$. The active contribution is
\[
 \frac12\sum_i\int_1^p
 \big(K^2(a_i+c_i)^2+(Kd_i-2u1_{d_i>0})^2\big)
 \,\frac{\dd u}{u},
\]
by \eqref{rootscores} on the positive strata and the zero
score off them. Grading cannot decrease the norm. This
gives \eqref{upperdigits} for the original family.

We describe how to use successive gradings
without assuming the existence of a simultaneous
splitting for different intervals. Fix one interval
and a length $j$ satisfying \eqref{digitIH}. In the
grading by $V_d$ take differences against the common
flag before passing to the limit in $d$. The resulting
vector and covector system of Section~\ref{digitlift} has
the scalar basis rules. By Proposition~\ref{prefixenergy}
one can first determine the auxiliary measure from
\eqref{compareordinary}, \eqref{prefixcontacts} and the
plane norm comparison.

In particular the prescribed
jet values for the constant weight function in this comparison
are preserved at each finite $d$ by \eqref{gradejetvalues}.
After lifting the weight functions apply
Proposition~\ref{twocopyties} inside the generated
system with the other spectral cells as backgrounds.
Each cell uses \eqref{subsetvalue} before the doubling.
More explicitly, first fix a simple approximation
to the weight function divided by $u$.

Keep the initial digit length $j$ fixed. At approximation
index $b$ use $D=p^b$ and $N=D^2$ in \eqref{tiedmesh}
for each cell of the finite partition, in its own doubled
system. For each of the finitely many background lists
the right side of \eqref{tieerror} tends to zero as
$b\to\infty$.
For the two fixed outputs, distances of their doubled images
in the quotient tend to the original distance. Indeed, first
clip at a fixed bound and use the vanishing rank in
\eqref{tiedmesh}, then remove the clipping by contraction.
Thus \eqref{tieerror} gives equality before taking the quotient.
Remove the cells there successively as in
\eqref{bginterp}, then pass to the weight function limit by
Proposition~\ref{intervar}. No quotient for one cell
is applied to the output quotient for another.
Use \eqref{prefixsplit} and \eqref{evaltranslate} for
the old initial blocks in \eqref{tentpair} and
\eqref{cellerror}.

For \eqref{splittrip} one can use
Proposition~\ref{pointcomp} and the ordinary grading
for all external data. This requires no scalar
Gaussian law in the auxiliary model.
In particular the auxiliary
system does not require a second arithmetic
realization. In the ordinary grading use
\eqref{weightedcarry} with $r=2$ for each basis.
The evaluation in \eqref{tentpair} is at $6$, outside
$\{0,2,3\}$ since $p\ge7$.

Hence equality of norms
identifies this output by \eqref{offequal}. Alternatively Proposition~\ref{towerjets}
gives this identification and all jet flags already
for the fixed initial block, using equality of the two
defects in \eqref{towerdefect}. The two projection bounds
\eqref{capupper}, \eqref{clipupper} and the matching
pairing bounds in Section~\ref{twogrades} now give
\eqref{digitlimit}, closing the induction from $j=0$.

Return to the original cone before comparing two
intervals. Equation~\eqref{intervalorder} gives the
lower bound in \eqref{intergram} by subdivision,
while the upper bound uses only the common ordinary
grading. Thus \eqref{zgram} gives one extension for
all weight functions in each fixed basis. For the
interlacing pair in \eqref{redistribution}, changing
$\tilde s$ by $pr$ adds $pr e_1$ to $e_0+\tilde s e_1$.
Equation~\eqref{arrayshear} with $\lambda=1$ applies
because $B_0(i+1,u)\le B_1(i,u)$. Equivalently, for
$n>1$ all the lifts in \eqref{liftcenter} at $h=1$
have $D=0$.

For $n=1$ there is only one residue lift. By \eqref{singlevar} and
\eqref{familycrosslower} we may evaluate the families
in \eqref{commonarray} term by term. The common
grading for \eqref{upperdigits} is the ordinary one,
including the unchanged independent term as proved
after \eqref{weightedcarry}. This verifies both
bounds in Section~\ref{varydigit} for the original nodes,
with no condition on the location of the evaluation
relative to those nodes.

For Input~\ref{indjets} take $s\notin\mathcal N$ and hence
$K\le p$.  Realize $W$ on a fresh block, transporting its
full opposite with its product coordinates.  The common
translation at the $K$ nodes gives $K\widehat J$ and
\eqref{jetconstantshift} leaves the test $z(b)$ unchanged.
The two shifts of a basis at each node are absorbed by
$h[W]$ since all entries of $b_v$ are at most $h$.
Apply \eqref{contactsecond} with $\eta=\widehat J$, and then
the shear comparison following \eqref{jetdiscard} with
$x(L)=\theta x_1$, $R(L)=z(b)$ and $z'=\theta x_2$.
Its order hypothesis is $\theta u\le b$ on $U$.
The observation bounds follow from \eqref{scalaranyobs}
on the joint uniform variable.  No application of
\eqref{contactsecond} at a prescribed node is needed.

\proofstep{Separate tests at a prescribed point}
We can now apply Lemma~\ref{digitseparatecontact} with
the single-block evaluations of \eqref{singlevar} and
the ordinary upper bound just verified. In particular
\eqref{residuecurve} holds also at the prescribed nodes.
Indeed with $a=B_0$, $c=B_1$ and $h$ as in
Input~\ref{resinterp} the lemma gives
\[
 A=KB'_0,\qquad C=KB'_1,\qquad
 A_i\ge C_i\ge KB_0(i+1,u)\ge A_{i+1},
\]
extending by zero at $n$. The remaining coordinates
give the fixed independent term $Ky$. Thus the
output also permits any lift. Compare it with the
unmodified array in the same basis, using $(e_1,e_0)$
at infinity. By \eqref{zgram} and \eqref{ressize},
\[
 d(\mathcal Y_s,K\Gamma(B,\mathbf e_s))^2
 =2K^2\int_* h^2
 \le 2U^2 n\log p\le 2U^2 T ,
\]
since $u\le U$ wherever $h>0$. This gives in particular
the asserted bound at infinity.
For the comparison of jets fix $s\in\mathbb P^1(\mathbb F_p)$.
We retain the notation $H_s,N,F,\lambda_F$ of that lemma.
For simple ratios we have
\[
 \sum_F\lambda_F[F,\mathcal Y]=N=|\mathcal Y_s|^2 .
\]

In the graded defect calculation one may first take all
the ratios $a_i/u,c_i/u$ simple. If only $d_i/u$ are
simple, refine their common partition by boxes of diameter
$\eta$ for the remaining ratios and use an attained vector
in each nonnull cell. All $d_i/u$ stay unchanged on this
refinement. Thus $G_i$ and the defect
$\int_*uG$ are unchanged, and all interlacing inequalities
persist. The ordinary pairings and the defects converge by
\eqref{zgram}, Proposition~\ref{intervar} and
\eqref{costcontinuous}. For arbitrary bounded ratios first partition by the zero
sets of all differences and choose the vectors on a common
set of full measure where the inequalities hold. With
coordinate errors at most $\eta$ in the ratios we have
\[
 |G_i^\eta-G_i|\le2K\eta u,\qquad
 \left|\int_*u(G^\eta-G)\right|
 \le 2Kn\eta\int_1^p u\,\dd u .
\]
This tends to zero at fixed $p,n,K$.

At this stage one may use \eqref{targetdigitdefect}
in the ordinary grading. Both lists of evaluations
just computed give the displayed pairings there.
Thus \eqref{targetcontact} gives \eqref{arraydefect}
and \eqref{carryalljets} before treating the extra
observation. Alternatively \eqref{nodeweights}
and \eqref{nodesumsqueeze} prove transport from
the ordinary two-direction pairings on the blocks,
using the equality of the two norms for the sum.

In the first argument one may also take the supremum
over all points and lengths before removing the
partition. Indeed for each partition the right side of
\eqref{targetcontact} vanishes. Hence \eqref{alljetloss}
and \eqref{jetmodulus} apply with $a_x=0$ and $FY=Y'$.

Replacing the partition data by the limiting inputs
changes the two jet flags in \eqref{jetmodulus} by at
most the sum of the input distances on each side,
uniformly by Proposition~\ref{intervar} and contraction.
For clarity put $B_p^2=\int_1^p u\,\dd u$ and choose the
same attained values in the finite partition for every
input and its graded image.  For the approximation with
diameter $\eta$, write $z_v^\eta,\mathcal Y^\eta$ for the
inputs and interpolant, and $(\mathcal Y')^\eta$ for the
interpolant of the graded inputs.  Keep the independent term
fixed.  Then
\[
 \max_v d(z_v^\eta,z_v)\le\sqrt{2n}\,B_p\eta,\qquad
 d_*(\mathcal Y^\eta,\mathcal Y),
 \ d_*((\mathcal Y')^\eta,\mathcal Y')
 \le K\sqrt{2n}\,B_p\eta .
\]
Since the jet flags agree under grading at each finite
partition, the triangle inequality gives
\[
 \sup_{x,t}
 d(\Psi J_{x,t}\mathcal Y,J_{x,t}\mathcal Y')
 \le 2K\sqrt{2n}\,B_p\eta ,
\]
where $t=0$ denotes evaluation and $t>0$ ranges over
$\mathbb Z[1/p]$.  The bound uses the $K$ original inputs,
independently of the number of cells.  Here $p$ is fixed.

We retain a separate argument for the
lower estimate in the original space, since the
comparison of jet functionals under grading gives
an upper estimate.

\proofstep{Separate tests at every jet length}
Keep the simple ratios and the same $s$, including
$s\in\mathcal N$. We claim that for every real test $z'$
\[
 I_s(\mathcal Y;z')\ge\sum_F\lambda_F I_s(F;z').
\]
We prove this in the original jet spaces. Take
$t>0$ in $\Z[1/p]$ and write
\[
 U_F=J_{s,t}F,\qquad V=J_{s,t}\mathcal Y,\qquad
             \mathcal T(X)=\sum_F\lambda_F(U_F,X)_0.
\]
The jet map preserves norms and increases pairings
by the argument of \eqref{jetsumcontact}. Therefore
\[
         |V|^2\le N,\qquad
         \mathcal T(V)\ge\sum_F\lambda_F[F,\mathcal Y]\ge N.
\]

We show that $2\mathcal T(X)\le N+|X|^2$ for every $X$.
At a common level $q=p^j$ with $h=qt$ integral
use lengths divided by $h$. Write $X_i$ for the
flag in coefficient $i$ obtained by imposing zero
coefficients below $i$ before projecting. Then
\[
 |X|^2=\frac1h\sum_{i<h}|X_i|^2,\qquad
 (U_F,X)_0\le\frac1h\sum_{i<h}(F_s,X_i)_0 .
\]
Indeed let $C_i(A)$ denote projection of
$A\cap\{x_0=\cdots=x_{i-1}=0\}$ onto coefficient $i$.
With rank $r$ in the initial units,
\[
 r(A)=\sum_{i<h}r(C_i(A)),\qquad
 r(A\cap B)\le\sum_{i<h}r(C_i(A)\cap C_i(B)).
\]
Apply the first formula to the separate steps and the second
to their intersections. Translate each bounded flag by a
constant to make it nonnegative. After integration and
division by $h$ the terms from these translations agree
on the two sides by the first formula. Remove the translations
and then the clipping.

For a saturated step $A$ put $J_b=J_{s^{1/q}}(b;A)$ in
the local parameter $T$, with $J_0=0$. For $0\le i<h$,
\[
 T^iJ_{h-i}\subseteq
 \ker(J_h\longrightarrow J_i),\qquad
 r(T^iJ_{h-i})=(h-i)\rho(A).
\]
The inclusion follows by multiplication by the vanishing
form in each finite length, followed by the directed join.
Truncation maps $J_h$ onto $J_i$ and $r(J_b)=b\rho(A)$
by Lemma~\ref{saturation}. Hence the inclusion is equality.
Taking coefficient $i$ gives
$C_i(J_h)=J_1$, in the identification of $J_1$ with
evaluation. In particular $C_i((U_F)(a))=F_s(a)$ at every
step of a finite family. At infinity use the reciprocal chart.

Consequently
\[
 2\mathcal T(X)\le\frac2h\sum_{i<h}(H_s,X_i)_0
       \le N+|X|^2 .
\]
For completed families approximate the finite list
and the test at a common level. In replacing the
approximating evaluations $F_s'$ by $F_s$ the error
in the bound for $\mathcal T(X)$ is at most
$|X|\sum_F\lambda_F d(F_s',F_s)$ by Cauchy's inequality.
Thus the bound passes to the completion even though
the number of leading images may increase.

Apply this bound to $V\boxplus rX$ with $r>0$.
By \eqref{super} and the norm formula,
\begin{align*}
 2N+2r\mathcal T(X)&\le 2\mathcal T(V\boxplus rX)\\
 &\le N+|V|^2+2r(V,X)_0+r^2|X|^2.
\end{align*}
Divide by $2r$ after cancellation and let $r\downarrow0$.
This gives $\mathcal T(X)\le(V,X)_0$ for every jet flag.
More generally, if $\mathcal T(V)\ge N-\eta$ and $|V|^2\le
N+\delta$ with $\eta,\delta\ge0$, the same argument
gives
\[
 \mathcal T(X)-(V,X)_0\le
 \inf_{r>0}\frac{\delta+2\eta+r^2|X|^2}{2r}
 =|X|\sqrt{\delta+2\eta}.
\]
For a test $z'$ with $qz'$ integral, $q$ a power of $p$,
choose $n\ge1$ with $(qz')(-n)=\top$ and $(qz')(n+1)=\bot$.
Take
\[
       t=2n/q,\qquad X=1_{W_n(qz')}-\tfrac12 .
\]
Multiply $\mathcal T(X)\le(V,X)_0$ by $t$ and apply
\eqref{finitejetpairing} to every summand at this same length.
The shift is the fixed half in that formula.  For arbitrary
real tests pass to the limit by \eqref{fourjet}, with the
finite list of families and coefficients still fixed.

\proofstep{Comparing the jets of all blocks at once}
The same leading coefficient estimate gives a direct
comparison under the weak map. We keep $s$ fixed and use
$P,Q,R$ of \eqref{nodesumsqueeze}, allowing $t=0$ by
evaluation. Write $U$ for a summand family, so that
$F$ still denotes the induced map on families. Suppose
\[
 \left|\mathop{\boxplus}_U\lambda_U P(U)\right|^2=N,\qquad
 \|\mathcal Y\|^2\le N\le\sum_U\lambda_U[U,\mathcal Y],
 \qquad \lambda_U\ge0.
\]

The sum in the first condition is taken in the common
graded coordinate system. Then
\begin{equation}\label{jointjetcontact}
 d(Q(\mathcal Y),R(\mathcal Y))^2
 \le 2\|\mathcal Y\|\sum_U\lambda_U d(Q(U),R(U)).
\end{equation}
Indeed put
\[
 V'=Q(\mathcal Y),\qquad W=R(\mathcal Y),\qquad \mathcal S(X)=\sum_U\lambda_U(Q(U),X)_0.
\]
Apply the
leading coefficient estimate to the families $FU$,
whose evaluations at $s$ are $P(U)$. At $t=0$ use
\eqref{super} directly.

Thus
\[
 2\mathcal S(X)\le N+|X|^2,\qquad
 \mathcal S(V')\ge\sum_U\lambda_U[U,\mathcal Y]\ge N
\]
by contraction and preservation of norms under $Q$.
The preceding perturbation at $V'$ now gives
\[
 \begin{aligned}
 (V',W)_0&\ge\mathcal S(W)\\
 &\ge\sum_U\lambda_U\big((R(U),W)_0
                          -|W|d(Q(U),R(U))\big)\\
 &\ge N-\|\mathcal Y\|\sum_U\lambda_U d(Q(U),R(U)),
 \end{aligned}
\]
where the last line uses contraction and preservation
of norms under $R$.

This proves \eqref{jointjetcontact}.
For approximate equalities put
$E(X)=N+|X|^2-2\mathcal S(X)$. Applying $E\ge0$ at the
midpoint and using \eqref{super} gives, without any
contact assumption,
\[
              d(V',W)^2\le 2E(V')+2E(W).
\]

For the separate tests above the lower bound on the sum
of $[U,\mathcal Y]$ was proved at $s$ in the original
space. For each block use \eqref{nodeblocktransport}
and \eqref{weightedcarry} to compute $P(U)$, and for
the constants use products. Their graded sum has the
same two arrays and the same independent term as $H_s$,
hence squared norm $N$.

Every term on the right of
\eqref{jointjetcontact} vanishes. This proves the jet
identity at every prescribed point without assuming
that $Q$ or $R$ preserves a sum of families. For uniformly
bounded $\|\mathcal Y\|$ it suffices in an approximation
that the weighted sum of errors tend to zero.

\proofstep{The additional observation}
Now let $t$ denote the observation weight. Refine each
cell so that $u$ varies
by a factor at most $1+\delta$. Use the individual
estimate \eqref{digitblockgain}, then the claim with
$z'=t[Z]$. Summing with \eqref{commonarray} and
letting $\delta\downarrow0$ gives \eqref{exactextralower}
even at an old node. Approximation of the ratios uses
\eqref{fourjet} on the left and bounded convergence
on the right. The preceding estimate for $I_s$ uses only an observation
with the stated factorizations and a coefficient $t\ge0$.
In particular the test with $Z=L_s$, no further observed
indices and $t=p$ is permitted whether or not $s$ is a
prescribed point or $p\le U$.  It imposes no new datum on
the interpolant.  For $v\ne s$ we obtain
\[
 p\int_* C+\int_* uG
 \le I_s(\mathcal Y;p[L_s])
 \le D_{\mathcal Y}+(\mathcal Y_v,p[L_s])_0
 =D_{\mathcal Y}+p\int_* C .
\] Thus $D_{\mathcal Y}\ge\int_*uG$. Conversely
\[
 D_{\mathcal Y}\le
 \sum_{v\in\mathcal N}(\mathcal Y_v,z_v)_0-N
   =\int_*uG .
\]
Indeed, with $h$ as in Input~\ref{resinterp},
\[
 Ka_i-A_i=Kh(i,u),\qquad Kc_i-C_i=-Kh(i,u),\qquad
 Kh(i,u)G_i=uG_i .
\]
Hence every prescribed jet attains its evaluation
bound. This proves \eqref{arraydefect} without
identifying a sum of families with $\mathcal Y$.

For the jet flags themselves take two distinct
rational directions $s_1,s_2$. Use $p[L_{s_i}]$ in
\eqref{twowitness} and evaluate the graded family at
a node different from $s_i$. Its pairing with the
graded test is $p\int_* C$ by \eqref{weightedcarry}
and \eqref{rootscores}. Thus both right sides vanish.
By equality in \eqref{upperdigits}, \(\Delta=0\) and
\(F\mathcal Y=\mathcal Y'\) by \eqref{normjetremainder}.
Put \(L=D_{\mathcal Y}-D_{F\mathcal Y}\).
By \eqref{twowitness}, \(L\le T_{s_i}(\mathcal Y)\) for
\(i=1,2\). Since \(s_1\ne s_2\), \eqref{familytransportcost} gives
\[
 0\le 2L\le T_{s_1}(\mathcal Y)+T_{s_2}(\mathcal Y)\le L.
\]
Thus \(L=0\). Together with equality in \eqref{upperdigits},
\eqref{normjetequality} gives \eqref{carryalljets},
even if the prescribed nodes exhaust the rational
line. The jet comparison in the original space was
made before this use of the weak map.

Alternatively use the identity of families proved in
Section~\ref{varydigit} with \eqref{familycrosslower}.
Use Lemma~\ref{fullblockline} with the indicator of
the given list, then Theorem~\ref{exactblock}. The
contact calculation in the grading by the initial block was required
at just one point for the full line in each small interval.
By Theorem~\ref{twodirections} and the second proof
of Corollary~\ref{digitjets} all jets survive the
ordinary grading.

For the additional observation take
$s$ off the nodes as in Input~\ref{resinterp}.
Use Lemma~\ref{prefixjetone} with one fresh variable
for each block before refining the partition. The same
variable may be reused since the conclusion involves
only the original flags. In Corollary~\ref{losslessjet}
use the direct proof for an extra point. The original
objective already adds exactly on the family sum
before adding this point. The lower bound and
\eqref{augmentedstrong} give \eqref{sharperjetloss}
in the original cone independently of jet transport.

\proofstep{Testing the enlarged interpolation one family at a time}
We can prove \eqref{sharperjetloss} without the identity
of families just used. Write $s$ for the added point,
$z^+$ for the enlarged list, and fix any
$v\in\mathbb P^1(\mathbb F_p)$ at which to evaluate.
In particular $v$ may be an old node. For every
individual test $F$ above we have
\[
 \mathcal L_z(F)+I_s(F;t[Z])
  =\mathcal L_{z^+}(F)
  \le [F,\mathcal Y^+]\le (F_v,\mathcal Y^+_v)_0 .
\]
Here the first equality uses $s\notin\mathcal N$.
The inequalities are Lemma~\ref{crossfamily} and
\eqref{evalpair}, both in the original space.

In fact let $(E_j)_j$ be any finite measurable
partition of $(1,p)$ and use one more index $*$ for
the independent part. Write $\int_{*,E}$ for $\int_*$
restricted to $u\in E$. Define
\begin{align*}
 H_{v,j}&=Z_v(1_{E_j}A,1_{E_j}C),&
 H_{v,*}&=Ky,\\
 N_j&=\int_{*,E_j}(A^2+C^2),&
 N_*&=K^2|y|^2,\\
 R_j&=\int_{*,E_j}\big(tC+G\min(t,u)\big),&
 R_*&=Kt\sum_{\alpha\in A_{\rm obs}}M_\alpha ,
\end{align*}
where $A_{\rm obs}$ denotes the set of observed indices
called $A$ in Input~\ref{resinterp}.
Multiplication by $1_{E_j}$ preserves the interlacing of
$A,C$ since the same set is used at every digit. In all
tests at $s$ use the actual lift $L$ in the given
factorization of $Z$. Independence of the evaluated
flag from the lift imposes no such invariance on $Z$.

We claim
\[
              (H_{v,j},\mathcal Y^+_v)_0\ge N_j+R_j
                  \qquad\text{for every }j,\text{ including }* .
\]
For $*$ this is the constant test, by independence
at the old nodes and the observed factors at $s$.
Indeed write $y_\alpha=Z(B_\alpha;e_\alpha)$ for
$\alpha\ne0,1$. For each $\alpha\in A_{\rm obs}$ use
$[Z]=[e_\alpha]\boxplus[Z'_\alpha]$. Then
\[
 (y_\alpha,[Z])_0\ge
 (y_\alpha,[e_\alpha])_0+(y_\alpha,[Z'_\alpha])_0
 = M_\alpha
\]
by \eqref{zgram} and independence. The other pairings
are nonnegative by \eqref{shearpositive}. Hence
$(Ky,t[Z])_0\ge R_* $ by \eqref{super}.
The same calculation on $L$ applies to the first
coordinate of the equal pair, in the basis at $s$.
No joint choice of the complements is required.

For the other indices first take simple ratios and
refine inside each $E_j$ until $h/(1+\delta)\le u\le h$
on every cell $U$, with $h$ depending on $U$.
Use the common constant test restricted to $E_j$
and the tests $\mathcal J_{m,U}$ with $U\subset E_j$.
Multiply the preceding inequalities by their
coefficients in \eqref{commonarray}.

By \eqref{super}
the sum of their right sides is at most
$(H_{v,j},\mathcal Y^+_v)_0$. The original objectives
contribute at least $N_j$ by the same calculation
as for $H_v$, since different cells are orthogonal.
For the new jets the common term contributes at least
$t\int_{*,E_j}\varphi$. Lemma~\ref{digitblockobservation} gives at least
\[
 \frac{\gamma_{m,U}}{1+\delta}\int_U
 \big((m+\epsilon)t+(1-2\epsilon)\min(t,u)\big)\dd u
\]
for each remaining term. Their sum together with
the common term is at least $R_j/(1+\delta)$ by
\eqref{commonarray}. Send $\delta$ to zero.

For general
ratios approximate inside each $E_j$, separating the
zero strata as above. The added datum stays fixed.
Proposition~\ref{intervar} on the enlarged list and
\eqref{zgram} give convergence of the pairing, and
bounded convergence gives the two integrals.

For any $w_j\ge0$ sum the $w_jH_{v,j}$ in their
common coordinate system, including the independent part, and
denote the result by $H(w)$. Then
\[
 |H(w)|^2=\sum_j w_j^2N_j,\qquad
 (H(w),\mathcal Y^+_v)_0\ge\sum_jw_j(N_j+R_j).
\]
Using $\|\mathcal Y\|^2\le\sum_j N_j$ from
\eqref{upperdigits} and expanding the squared distance,
we obtain
\[
 \|\mathcal Y^+\|^2-\|\mathcal Y\|^2
 \ge d(H(w),\mathcal Y^+_v)^2+
       \sum_j\big(2w_j R_j-(w_j-1)^2N_j\big).
\]
Taking $w_j=1$ gives \eqref{sharperjetloss}.
The pairing bound gives $N_j=0\implies R_j=0$.
Taking $w_j=1+R_j/N_j$ on the remaining indices
even gives
\begin{equation}\label{cellwisegain}
 \frac{\|\mathcal Y^+\|^2-\|\mathcal Y\|^2}{2}
 \ge \sum_j R_j+\frac12\sum_{N_j>0}\frac{R_j^2}{N_j}.
\end{equation}
The weights are chosen after both limits. This proof
uses the jet of each individual test only.

Finally all finite
interpolation kernels and evaluations on these inputs
pass through the inclusion of Section~\ref{commonheight},
then so do their metric limits. No identification of
the two ambient fixed cones is needed.
\end{proof}

\par{Here is a way of separating the use of the field
construction from the estimates on arrays. In this
subsection use the sizes of Sections~\ref{finalsizes}
and~\ref{powercheck} and the weight functions satisfying
\eqref{costs}. The local tests $\nu$ always use
the observations in \eqref{digits}.}

We first deduce the approximation assertions from
\eqref{roughrect} and Input~\ref{threecost}.
Proposition~\ref{samecosts} supplies both estimates, with
the parameters of Section~\ref{powercheck}, before the
choice of any of the points $J_a(X)$. Its successive
polynomial operations use the finite flags of
Lemma~\ref{finitecostflags}.

\begin{lemma}[Simultaneous approximation of partial sums]\label{onegridchoice}
Use the hypotheses of Proposition~\ref{commonarrays}
and Proposition~\ref{commonfield}. Suppose the rectangle
estimate \eqref{roughrect} holds in this model with the
parameters in Section~\ref{singlearray}. Put $D=T^{2c_*}$
as in Section~\ref{powercheck}. The choices $J_a(X)$ there
can be made once, equivariantly and with zero projection,
with the following simultaneous property.

Fix a collection of parenthesized sums with at most $D$
leaves altogether. Write
\[
 x_v=\lambda_vJ_{a_v}(X_v),\quad 0\le\lambda_v\le1
 \quad\text{at a leaf as in \eqref{gridexp}},\qquad
 x_v=x_u\boxplus x_w
\]
at a sum with arguments $x_u,x_w$. The variables $X_v$
need not be independent. At a split sample prime $P$ let $z_v$ be
the corresponding sum with the same parentheses and
coefficients on the residue flags. We also allow centered observations and the specified
opposites of full observations, in each case of norm at
most $D$. Fix the product coordinates defining each opposite
before choosing the prime and use its actual reduction.
Outside probability
$O_L(D^{-250})$, simultaneously for every choice of
admissible residues at tolerance $D^{-804}$,
\begin{align}
 d(r_P x_v,z_v)&\le D^{-218},\notag\\
 |d(x_v,x_w)-d(z_v,z_w)|&\le 3D^{-218}
                                   \quad\text{for all }v,w .
 \label{onetree}
\end{align}
For any $t\le D$ with $n_i\log(2Y)\le t$ at every
array leaf of depth $n_i$,
with $t$ sufficiently large, one may replace the
tolerance by $t^{-804}$ and add $8D t^{-400}$ to
the two bounds on the same event.
\end{lemma}
\begin{proof}
Use \eqref{rawgrid} and the two projections of
Section~\ref{singlearray}.

The required residue distance
estimate there follows from \eqref{arrayshear} and
\eqref{shearentropy}, and the invariant opposite from
Proposition~\ref{commonfield}. In Lemma~\ref{stabilizerpoint} the exceptional prime
may depend on the chosen stabilizer element. The resulting bound on orbit diameter
is in the original space and uniform. Thus choose
$J_a(X)$ on each orbit before specifying any trees.
For a scaled leaf scale its approximant too. At
tolerance $D^{-240000}$ the residue error of a leaf
is at most $16D^{-240}$ off probability $2D^{-258}$.

For each observation of either sign take
$G=D^{82}$ in the clipping calculation after
\eqref{meshadd}, with $\sigma=D$. Rounding on mesh
$G^{-3}$ and centering gives a finite approximation
within $3D^{-246}$ of height $O_L(D)$ and range
$O(D\log D)$ by \eqref{linearentropy}. Its reduction
is within the same distance of the prescribed local
observation at every sample prime by nonexpansion
and the signed chain rule.

For each finite approximant $A$ put $\eta=D^{-230}$ and use
$q_u(t)=\eta\lfloor t/\eta+u\rfloor$, $0<u<1$. Do this
after scaling each leaf, so that all resulting meshes have
the same spacing even for real coefficients. Since
\[
 \int_0^1 H(q_u(A))\,\dd u
 =\eta\sum_{j\in\Z}\int_0^1 h_L(A((j-u)\eta))\,\dd u=H(A),
\]
one may choose a shift separately at each leaf without
increasing its height. Recenter after rounding. This adds
at most $\eta$ to the distance from a centered target.
The meshes may have different translates in \eqref{meshadd}.
Form the prescribed sums $y_v$. By \eqref{meshadd},
the bounds preceding \eqref{rawgrid} and
Section~\ref{powercheck},
\[
 d(x_v,y_v)\le 3D^{-229},\qquad
 R(y_v),H(y_v)\le\mathcal G^4 .
\]
For all pairs of the fewer than $2D$ vertices require
$D_P(y_v,y_w)\le D^{-440}$ in \eqref{directloss}.
The additional exceptional probability is at most
\[
 O_L(D^{442}\mathcal G^8/\Lambda)=o(D^{-250}).
\]
For each binary operation \eqref{sumred} now contributes
at most $D^{-220}$. By contraction, replacing
$r_P y_v$ by the sum of its reduced leaves contributes at
most $D^{-219}$. For distances the loss from passing
from $y_v,y_w$ to their reductions is at most
$D^{-220}$ by taking square roots.

At each array leaf, by the modulus estimate the prescribed reduction of the
uniform input at depth $n_i$ admits a coupling with a
uniform residue with disagreement at most
$P^{n_i}/q\le D^{-250000}/8$.
Adjoin this coupling conditionally on the input, keeping
the prescribed joint law by a common finite refinement.
The estimates above hold for every fine residue on this
refinement by the simultaneous substitution property.
For another admissible choice
at tolerance $t^{-804}$, the entropy of the difference
is at most
\[
 h_2(2t^{-804})+2t^{-804}n_i\log P\le t^{-801}.
\]
Thus changing this leaf contributes at most $4t^{-400}$
by \eqref{shearentropy}. More precisely, write $m_v$
for the number of leaves below $v$, counting a leaf
itself once. The sum of the approximation errors of
the rounded leaves is at most $3m_v D^{-230}$. With
$m_v-1$ binary additions, we have
\begin{equation}\label{treebudget}
 \begin{split}
 d(r_P y_v,z_v)&\le (m_v-1)D^{-220}
       +m_v(3D^{-230}+16D^{-240}+4t^{-400}),\\
 d(r_P x_v,z_v)&\le d(r_P y_v,z_v)+3m_vD^{-230}.
 \end{split}
\end{equation}
For two vertices, first replace $x_v,x_w$ by $y_v,y_w$
in the original space. This gives
\[
 \begin{aligned}
 |d(x_v,x_w)-d(z_v,z_w)|
 &\le 3(m_v+m_w)D^{-230}+D^{-220}\\
 &\quad+d(r_Py_v,z_v)+d(r_Py_w,z_w).
 \end{aligned}
\]
Here the middle error bounds the loss of distance for
the rounded pair. Taking
$t=D$ gives \eqref{onetree}. Replacing $D$ by $t$
in the tolerance therefore contributes at most
$4(m_v+m_w)t^{-400}$ for the pair.
Existence of a jointly independent
tuple, when needed for \eqref{coneisom}, is a separate
consequence of independent coupling on disjoint inputs.
\end{proof}

\proofstep{Changing the accuracy of the individual inputs}
There is a useful local form of \eqref{onetree}. In
particular $D$ can exceed $t^{400}$, so a bound with
$8Dt^{-400}$ alone would not justify the comparisons
at precision $t$ below. Take the two subtrees at $v,w$
on the same event. Count a shared leaf twice. For
each array leaf $i$ let $\lambda_i$ be its coefficient,
$E_i$ its uniform residue and $\delta_i$ the probability
of disagreement with the prescribed input residue.
Keep the observations unchanged. Put
\[
 W=\sum_i\lambda_i,\qquad
 \bar\delta=D^{-240000}+W^{-1}\sum_i\lambda_i\delta_i,
 \qquad \max_i n_i\log(2Y)\le t\le D.
\]

The expression for $\bar\delta$ is used only for $W>0$,
and the maximum over an empty list is taken to be zero.
For $W>0$, $\bar\delta\le1/2$, we have
\begin{equation}\label{localtreeerror}
 \big|d(x_v,x_w)-d(z_v,z_w)\big|
 \le 3D^{-218}+4W\sqrt{h_2(\bar\delta)+t\bar\delta}.
\end{equation}
For $W=0$ omit the second term. The bound for
$d(r_P x_v,z_v)$ uses just the leaves at $v$ and
$D^{-218}$ in the first term.

Indeed, couple a fine uniform residue $E_i^0$ at each
leaf on an extension conditional on its input, preserving
the given joint law. With $p_i=\Pr(E_i\ne E_i^0)$,
\[
 \sum_i\lambda_i p_i\le W\bar\delta,\qquad
 \mathsf H(E_i-E_i^0)\le h_2(p_i)+t p_i .
\]
Apply \eqref{onetree} to the fine residues. Contraction
at each vertex and \eqref{shearentropy} bound the
additional error by $4\sum_i\lambda_i\sqrt{h_2(p_i)+t p_i}$.
For $W>0$ apply Jensen's inequality on $[0,1]$ to
$u\mapsto\sqrt{h_2(u)+tu}$ with weights $\lambda_i/W$.
Only the weighted mean of the $p_i$ must be at most
$\bar\delta\le1/2$, where monotonicity gives
\eqref{localtreeerror}. This argument imposes no
independence among the $E_i$.

In particular if each subtree has at most $t$ leaves
and the weighted average of the $\delta_i$ is at most
$t^{-a}$, $a=80$ or $804$, then for large $t$
\[
 h_2(\bar\delta)+t\bar\delta\le4t^{1-a},\qquad
 4W\sqrt{h_2(\bar\delta)+t\bar\delta}
                  \le16t^{(3-a)/2}.
\]
The resulting pair errors are $o(t^{-30})$ and
$o(t^{-198})$, respectively. This applies before
restoring the external scale of the sum. In particular
the coarser wrap estimates of Section~\ref{auxcompare}
must still be used in the separate residue comparisons
there.

\Needspace{4\baselineskip}\proofstep{One exceptional set for every weight function on a grid}
An estimate uniform in the values of the weight functions is
possible at a slightly lower precision. It also permits
the indices of the input variables and the parentheses
to vary after the prime is chosen.

\begin{theorem}[Uniform comparison on prescribed grids]\label{uniformgrid}
In Lemma~\ref{onegridchoice} prescribe a set $\mathcal A$
of at most $D$ tuples (modulus, automorphism, depth, grid).
There is an exceptional set $\mathcal E$ of sample primes with
$\Pr(\mathcal E)\le2D^{-255}$. For $P\notin\mathcal E$ and
sufficiently large $t$, take a parenthesized sum $x$ of
$r$ terms $\lambda_iJ_{a_i}(X_i)$ with data in $\mathcal A$.
Writing $n_i$ for the depth and $m_i$ for the number of
cells at the $i$th term, assume
\[
 r\le t,\quad t^2\le D,\quad
 n_i\log(2Y)\le t,\quad 0\le\lambda_i\le1,\quad
 ((\forall i,\ m_i\le t)\ \text{ or }\ t^4\le D).
\]
Allow all weight functions in \eqref{gridexp}.

Group the leaves using the same input and residue
coordinate, writing $a$ for the list of summed weight functions
on those coordinates. On a repeated coordinate of different depths take one
uniform residue at the greatest depth used there and
its reductions at the smaller depths. Extend the shorter
weight arrays by zero. The formula for $Z_j$ before
\eqref{zgram} identifies the corresponding residue flags
with those for the shorter projections. Require the stated
tolerance at every occurrence. Independence is required
only between distinct coordinates. Require that at primes of total
probability at least $D^{-200}$ one can choose a jointly
independent residue tuple for the distinct coordinates
at tolerance $t^{-804}$. Then at the given nonexceptional
prime $P$, for every such jointly independent tuple $E$,
\begin{equation}\label{uniformgridbound}
               d(r_Px,\Gamma_P(a,E))\le t^{-197}.
\end{equation}

The global inputs need not be independent. Repeated
leaves assigned the same coordinate use the same residue.
\end{theorem}
\begin{proof}
For each $A\in\mathcal A$ and each of its at most $D^2$
rectangles $R=J_j((x_l,y_l])$, fix a representative input $X$.
By \eqref{rawgrid} and the two projections applied to $J_R(X)$,
the exceptional sets $\mathcal E_{A,R}$ satisfy
\[
 \Pr(\mathcal E)\le \sum_{A,R}\Pr(\mathcal E_{A,R})
 \le 2|\mathcal A|D^2D^{-258}\le2D^{-255},
 \qquad \mathcal E=\bigcup_{A,R}\mathcal E_{A,R}.
\]
Transport on the
entire experiment extends the bounds to every realization
of $X$, since the inequality holds for every admissible
residue and the point is equivariant. Changing tolerance
as in \eqref{treebudget}, on the remaining primes we have
\begin{equation}\label{uniformatoms}
 d(r_P J_R(X),\Gamma_P(R,E_i))
       \le16D^{-240}+4t^{-400}.
\end{equation}
Only these rectangle tests enter the exceptional set.

Write $a=\sum_j c_j R_j$ with each rectangle placed on
its specified coordinate, allowing repeated rectangles. By
telescoping down the layers in \eqref{gridexp},
\[
            c_j\ge0,\qquad\sum_j c_j\le tD .
\]
In fact only this last bound may depend on the number
of cells. We first give the argument for at most $t$
cells per leaf, when $\sum_j c_j\le t^2$.
Write $X_j^*=J_{R_j}(X)$ on the corresponding input.
We claim the global estimates
\begin{align}
 \big|\|x\|^2-\|a\|_{\log}^2\big|&\ll t^{-397},\notag\\
 \big|(x,X_j^*)_0-\langle a,R_j\rangle_{\log}\big|
                                     &\ll t^{-397} .\label{gridglobal}
\end{align}

Choose $J_0=0$ using the zero approximant and omit
zero summands. If no terms remain, both sides of the
comparison are zero. Otherwise each nonzero rectangle
test below uses a coordinate already in the sum, with
the same residue at the same depth.
For each comparison apply Lemma~\ref{onegridchoice}
to the sum, one additional rectangle on its original
coordinate and the zero point. The zero point may be
represented by that rectangle with coefficient zero.
There are at most $t+2\le D$ leaves for large $t$.

Use the same residue on all repetitions of a coordinate.
Thus \eqref{onetree} compares the two norms as well as the
distance needed for polarization. Its exceptional
probability is $O_L(D^{-250})$, so use a prime with
an independent tuple satisfying the hypothesis and
with the comparison valid.

This prime may depend on
the entire sum and the test. By \eqref{treebudget}
the distance error is $O(D^{-218}+(t+1)t^{-400})
=O(t^{-399})$. The residue sum lies in the array flat.
All intervals lie inside $(1,Y]$, so all the inner
products in this flat are independent of the prime.
In detail, let $B$ be any one of the test rectangles,
on its prescribed coordinate. At a comparison prime with
the required product tuple the three distances between
$x,J_B$ and $0$ differ from the corresponding distances
between $a,B$ and $0$ in the logarithmic norm by at most
$C(D^{-218}+(t+2)t^{-400})$. The latter three distances
are at most $2t^{3/2}$. Since $D\ge t^2$, the error after squaring is $O(t^{-399+3/2})$. Polarization thus proves the
two estimates in \eqref{gridglobal}. These are inequalities
of real numbers independent of the comparison prime, so
one may use a different such prime for each $B$.

The comparison prime and the specified prime play
different roles. For the former, the available mass is
at least $D^{-200}-O_L(D^{-250})>0$ for each fixed sum
and test. At the latter we prove the estimate for
every admissible product tuple that exists there.
In applications the required tuples are supplied
separately at each sample prime.

At the specified $P$ write $z_j=\Gamma_P(R_j,E_i)$
on its coordinate. Reduction increases pairings.
Using \eqref{uniformatoms}, \eqref{gridglobal} and
the fixed-input array law gives
\begin{align*}
 (r_Px,z_j)_0&\ge (x,X_j^*)_0-
             \|x\|(16D^{-240}+4t^{-400})
       \ge\langle a,R_j\rangle_{\log}-O(t^{-397}),\\
 (r_Px,\Gamma_P(a,E))_0
    &\ge\sum_j c_j(r_Px,z_j)_0
       \ge\|a\|_{\log}^2-O(t^{-395}).
\end{align*}
The second line uses superadditivity and only
nonnegative coefficients. By norm preservation,
\[
 d(r_Px,\Gamma_P(a,E))^2
 =\|x\|^2+\|a\|_{\log}^2-2(r_Px,\Gamma_P(a,E))_0
 \ll t^{-395}.
\]
For large $t$ this gives \eqref{uniformgridbound}.

For the second alternative first use the same argument
for a single leaf with at most $D$ cells, taking
tolerance $D^{-804}$ throughout. Such a residue exists
at every prime. Apply \eqref{onetree} to the leaf, one
rectangle on its own coordinate and a zero multiple of
that rectangle. Only three leaves are required.
In \eqref{gridglobal} the distance
error is now $O(D^{-218})$ and the norms are
$O(\sqrt D)$, giving $O(D^{-217})$ in both lines.
The comparison at $P$ uses \eqref{uniformatoms}
at the finer tolerance with error $O(D^{-240})$.
Since the coefficients sum to at most $D$, this gives
distance $O(D^{-108})$ for the whole leaf. Consequently
at tolerance $t^{-804}$ all single weight functions satisfy
\[
 d(r_P J_a(X),\Gamma_P(a,E_i))
       \ll D^{-108}+t^{-400}\ll t^{-400}
             \qquad(t^4\le D)
\]
by \eqref{shearentropy}. Repeat the proof of
\eqref{gridglobal} and the comparison at $P$ with
the entire unscaled leaf weight functions as tests in place
of rectangles. There are at most $t$ of them and
the coefficients are at most one. This proves the
second alternative on exactly the same event.
\end{proof}

\proofstep{The square root in the comparison}
Even on the positive quadrant, knowledge of the two
generators under a homogeneous norm-preserving contraction
need only control their sum to square-root accuracy.
Take $0<z<1$ and put
\[
 u=(1,0,0),\qquad v=\frac{(1-z^2,2z,0)}{1+z^2},
              \qquad w=(1,z,\sqrt{1-z^2}).
\]
Map $(a,b)$ to
\begin{equation}\label{gridfold}
       R(a,b)=(a-b)_+u+(b-a)_+v+\min(a,b)w .
\end{equation}

Since $\|w\|^2=2$ and $(w,u)=(w,v)=1$, each half
is mapped by a linear isometry. The formulas agree
on the diagonal, so splitting a segment at its crossing
proves nonexpansion. Relative to $(a,b,0)$ the errors
at $(1,0),(0,1),(1,1)$ respectively are
\[
             0,\qquad\frac{\sqrt2(1-z)}{\sqrt{1+z^2}},
                      \qquad\sqrt{2(1-z)} .
\]
Letting $z$ increase to one rules out any exponent
above $1/2$ using these metric properties alone.
For the arithmetic reduction the additional height
control on a prescribed sum gives the stronger
individual estimate \eqref{onetree}.

\begin{corollary}[Integral flags on the same set of primes]\label{gridintegral}
With the hypotheses of Theorem~\ref{uniformgrid} and
$\beta\le\alpha_0\le\beta t$, $\beta\ge t^{1000}$,
there is for each sum an integral word flag $z$ of
range $\le3\beta t^6$ and height $\le\alpha_0\mathcal G^4$
such that throughout the same event
\[
        d(r_P z,\alpha_0\Gamma_P(a,E))\le\beta t^{-190}
\]
for all the indicated tuples. The flag can be fixed
before choosing $P$.
\end{corollary}
\begin{proof}
Use the rational approximation $y$ from the proof of
Lemma~\ref{onegridchoice}, with $d(x,y)\le3D^{-229}$.
Clip at $t^4$ and recenter.

By \eqref{arraygaussian}
the target has standard deviation at most $t^{3/2}$.
Its clipping error is at most
$2t^{3/2}\exp(-t^5/4)$ by the tail estimate of
Section~\ref{heightaddition}. Comparison after reduction
by contraction contributes the original distance plus this
tail. Reduction preserves the weights of the finite flag, so it
commutes with clipping and centering. The symmetrically
clipped Gaussian has mean zero. Nonnegativity of the step
heights gives $H(C_{t^4}y)\le H(y)$, and subtraction of
the mean leaves this height unchanged.
Multiply by $\alpha_0$ and round on the unit mesh.
More precisely, choose $0<u<1$ for the whole scaled flag
so that $s\mapsto\lfloor s+u\rfloor$ does not increase
its height, by the averaging identity in the proof of
Lemma~\ref{onegridchoice}. We retain these integral weights
without further centering. The range
is at most $2\alpha_0t^4+1$ and the error at most
\[
  1+\alpha_0(t^{-197}+3D^{-229}
                       +2t^{3/2}\exp(-t^5/4)).
\]

This suffices. In particular, when the negative nodes
of \eqref{zires} use only changes of variables on
the prescribed grids, this argument needs no union
bound over those nodes. Distinctness after reduction
and the specialization of polynomial spaces are
separate conditions.
\end{proof}

\begin{proposition}[Digit estimates for the normalized points]\label{samegrid}
With the hypotheses of Lemma~\ref{onegridchoice} and
the sizes of Section~\ref{powercheck}, take the normalized
input arrays of Sections~\ref{arrays} and \ref{rescost}.
For this choice of points the following hold.
\begin{enumerate}
\item Apply Input~\ref{threecost} at the identity for the
$A$ family and at $c$ for the $B$ family, in the height
system and on the weighted sample of Lemma~\ref{onegridchoice}.
Then the two one-copy targets satisfy Lemma~\ref{globaldistance}.
\item Equations \eqref{digitsfirst}, \eqref{digitssecond}
hold, and the independent auxiliary sum has the
approximation of Section~\ref{finalsizes}.
\end{enumerate}
\end{proposition}
\begin{proof}
We keep the height of Proposition~\ref{commonfield}, all its
reductions and the choice of the place above each
$P\in\mathcal S$ fixed. For each modulus, automorphism and
array, choose the point on a representative input before
specifying the sums in which it will occur. Transport to
other inputs of the same law is by permutations of the
underlying finite boxes. In particular a change of
automorphism is a separate application of the rectangle
estimate. In each application of Input~\ref{threecost}
the automorphism is constant throughout the family.
No assertion about equivariance under a change of the place
above $P$ is needed.

The exact arrays have height at most one in the
weight function variable and the grid and modulus bounds
of Sections~\ref{finalsizes} and \ref{powercheck} apply.

The original approximations before rounding in
Lemma~\ref{onegridchoice} have range and height below
$\mathcal G$ and error at most $14D^{-240}<e_0$.
More precisely, use Lemma~\ref{translatedheightmesh} at
mesh $e_0/8$ on the centered approximants, choosing a
height-nonincreasing shift separately on each orbit.
Recenter and form the prescribed sum $X$.
With $F=k(\mathcal G+2)$ all its partial sums, also those
formed after reduction, have range at most $F$. Their
heights before reduction are bounded by $I_0$ by
\eqref{meshadd}, enlarging the field constant once.
Write $X_P$ for the sum of the reductions of the rounded
leaves. Then \eqref{meanrankdist} and \eqref{treeheightloss}
give
\[
 \Pr\{d(r_PX,X_P)>e_0/4\}
 \le\frac{64d F(I_0-H(X))}{e_0^2\Lambda}\le e_0/4 .
\]
At the leaves rounding and centering contribute at most $e_0/4$
in addition to the approximation error $e_0$. By contraction
these errors add over at most $k$ leaves and are covered
by $20ke_0$. For \eqref{redloss} use
$f_0(P)=D_P/(8R)$ in \eqref{directloss}. Identity \eqref{coneisom} follows by \eqref{zgram} and the independent product.
Thus the good prime in Lemma~\ref{globaldistance}
can be chosen after the approximating point. Nothing
requires this prime to work for every copy.

\proofstep{A common set of primes for the two height bounds}
We give a second proof of the distance bound, keeping
the exceptional set independent of the approximating flags.
Write $C=A,B$ for the two exact arrays and $\mathcal J_C$
for their sums. Apply Lemma~\ref{onegridchoice} to both
trees at once. We may include all their conjugates since
$2dk\le 2dT\le D$. Denote the resulting set of good
primes by $\mathcal S_0$, and put
\[
 w_P=\frac{\log P}{\Lambda},\qquad
 h_0=\sum_{P\in\mathcal S_0}w_P=1-O_L(D^{-250}).
\]

The admissible systems in this application exist. Write
$T_{\rm b}$ for $T$ of Section~\ref{scales}. Thus
$D=T_{\rm b}^{2c_*}$ and $e_0=D^{-1}$. In particular
\[
 \beta^{-1}\le\tau\le D^{-c_*}\le D^{-240000}
                  \le\min(D^{-804},S^{-20}).
\]
Here $S=m^{40c}\le D$. Also,
for either length $n$ and each of the original box sizes
$Q_i=Q(n_i)$ or $Q_*$, Section~\ref{scales} gives
\[
 \frac{P^n}{Q_i}
 \le\frac{(2Y)^{2m}}{W_0}
 \le\beta^{-1}\le\tau\le\min(D^{-804},S^{-20}).
\]
Thus at each $P$ we may use Lemma~\ref{jointcoupling}
within each array. No independence between the arrays
is used.

Fix $C$ and let $x$ be the finite approximation at
the root constructed in Lemma~\ref{onegridchoice}.
Put $\delta=3D^{-229}$, so that
$d(x,\mathcal J_C)\le\delta$.
For any $y,f$ establishing the height bound of $\widetilde C$ in
Proposition~\ref{arraycost}, put
\[
 b_C=\|\widetilde C-C\|_{\log}+D^{-218}.
\]
By \eqref{coneisom} and \eqref{onetree}, on $\mathcal S_0$
we have
\begin{align*}
 d(r_Py,r_Px)&\le f(P)+b_C+\delta,\\
 \big(d(y,\mathcal J_C)-b_C-2\delta-f(P)\big)_+^2
 &\le\big(d(y,x)-d(r_Py,r_Px)\big)^2\le D_P(y,x).
\end{align*}
Both finite flags have range and height at most
$\mathcal G^4$.

Hence \eqref{directloss} gives
\[
 \sum_{P\in\mathcal S_0}w_P D_P(y,x)
 \ll_L\mathcal G^8/\Lambda .
\]
Averaging the preceding distance bound and applying
Cauchy's inequality we obtain
\[
 d(y,\mathcal J_C)
 \le b_C+2\delta+\frac{e_*}{h_0}
          +O_L\left(\frac{\mathcal G^4}{\sqrt{h_0\Lambda}}\right)
 =o(\epsilon\sqrt{k})
\]
by Proposition~\ref{arraysclose} and
$\Lambda\ge\mathcal G^{1000}$. This holds for every
such $y$, with its original height bound. Neither $x$ nor
$\mathcal S_0$ depends on the chosen pair.

\proofstep{Comparison on the entire sample}
In fact one can make the comparison for both height bounds
using every $P\in\mathcal S$ with its original weight.
Here is the estimate for a general sum. Write $X$ for
the sum of finite flags in Proposition~\ref{treeheight},
$X_P$ for the sum formed after reduction and $I$ for
the right side of \eqref{treeheightloss}. Take a finite
flag $y$ in the same space. Suppose the weights of
$X,X_P,y$ lie in $[-R,R]$.

For the law $w_P$ above,
\begin{equation}\label{costmean}
 \mathbb E_P\big(d(X,y)-d(X_P,r_Py)\big)^2
   \le \frac{8dR}{\Lambda}\big(I+H(y)+2C_LR\big).
\end{equation}
Indeed, with $a_P=d(r_PX,X_P)$ and
$b_P=d(X,y)-d(r_PX,r_Py)\ge0$, we have
\[
 \begin{aligned}
 \Lambda\,\mathbb E_P a_P^2
  &\le 2R\sum_P(\log P)\mathfrak d(r_PX,X_P)
                 \le4dR\big(I-H(X)\big),\\
 \Lambda\,\mathbb E_P b_P^2
  &\le\sum_P(\log P)D_P(X,y)
                 \le4dR\big(H(X)+H(y)+2C_LR\big).
 \end{aligned}
\]
The first line uses \eqref{meanrankdist} and
\eqref{treeheightloss}, the second \eqref{directloss}.
The absolute difference in \eqref{costmean} is at
most $a_P+b_P$. On adding the bounds the two
occurrences of $H(X)$ cancel.

For the application, let $x_i$ be the centered finite
sum on mesh $D^{-600}$ used in \eqref{rawgrid} for the
$i$th input of $C$. Centering allows a translate of
the mesh. We first show that for any choice, at each
$P$, of a residue $E_i$ admissible at tolerance
$D^{-240000}$,
\begin{equation}\label{gridleafmean}
 \mathbb E_P d(r_P x_i,\Gamma_P(C_i,E_i))\ll_L D^{-498}.
\end{equation}
There are at most $D^2$ rectangle terms.

The means
of their original error bounds sum to at most
$D^{-498}$, and the total rounding and centering
error is at most $2D^{-598}$. After reduction the
target terms add in the array flat. It remains to
bound the distance between reducing the sum and
adding the reductions.

After scaling, round each centered approximant on mesh
$D^{-600}$ with a height-nonincreasing shift as in
Lemma~\ref{translatedheightmesh}. Recenter and add.

In the first line of the
preceding calculation use the tree for $x_i$.
By the bounds preceding \eqref{rawgrid} its inputs
have total height at most $MD^{1000002}$, and all
ranges are at most $R_*=D^{36004}$, also for sums
formed after reduction, by the sum of leaf ranges.

Thus
\[
 I\le MD^{1000002}+O_L(D^2 R_*\log D)
           \le H_*=MD^{1000010}.
\]
Here $M$ is the upper endpoint bound of
Section~\ref{singlearray}. By Cauchy's inequality
the remaining mean distance is at most
$\sqrt{4d R_*H_*/\Lambda}\ll_L D^{-500}$, since
$\Lambda\ge MD^{1037621}$. Here we use the majorants in \eqref{roughrect} with
$T=D^{500}$, each of mean at most $D^{-500}$ and valid
for every admissible residue at tolerance $D^{-240000}$.
Moreover
\[
 \frac{R_*H_*}{\Lambda}
 \le D^{36004+1000010-1037621}=D^{-1607}.
\]
Thus the bound on the whole sample uses the original
mean estimates before discarding any primes. This proves
\eqref{gridleafmean}. The bound holds also after
transport of the representative to any member
of its orbit, by equivariance of reduction.

Use these transported $x_i$ as the leaves of $X$,
with the parentheses of $\mathcal J_C$. By the
two projections of Section~\ref{singlearray},
\[
 d(X,\mathcal J_C)\le14kD^{-240}.
\]
Use the full chain
\[
 P^n/Q_i\le\beta^{-1}\le\tau\le D^{-c_*},
 \qquad c_*>5\cdot10^6 .
\]
The first two inequalities supply the required coupling
tolerance, while the last one gives the finer power bounds
on the error. Hence the original
independent inputs admit jointly independent residues
at tolerance $\tau$ for every $P$. This same tuple is
admissible both at the precision $D^{-240000}$ of
\eqref{gridleafmean} and at $S^{-20}$ for $y$. With this one tuple on
both sides of \eqref{coneisom} we can compare the two distances.

More explicitly, retain the full digit record and the
coordinates of the two chosen flags. For each $P$ adjoin
the residue tables conditionally on the digit record,
using fresh coordinates for their random choices.
For each list the table is a product over its original
inputs. All shorter depths use the projections of the
same residues. Thus the two comparisons for a fixed
list use one tuple, and the bound defining $\mathcal C$
applies regardless of the extra coordinates of the flags.
We average the distance majorants themselves, using the
second moment estimate only for \eqref{costmean}.
Thus
\[
 \mathbb E_P d(X_P,r_P y)
 \le \|\widetilde C-C\|_{\log}+e_*+O_L(kD^{-498}).
\]
Here $\widetilde C$ and $y$ are as in the preceding
argument. If the approximations use extra coordinates,
take the joint refinement over the original inputs
before this comparison.

All leaf heights and ranges are at most $\mathcal G$.
Take $R=2k\mathcal G$ also covering $y$.
Equation~\eqref{treeheightloss} uses the same mesh
throughout, and
\[
 I\le k\mathcal G+O_L(kR\log(2RD^{600}))
             \ll_L\mathcal G^4 ,
\]
since $k\le D\le\mathcal G$. Applying \eqref{costmean}
and Cauchy's inequality gives, for $C=A,B$,
\begin{equation}\label{bothcostmean}
 d(y,\mathcal J_C)
 \le \|\widetilde C-C\|_{\log}+e_*+
     O_L\left(kD^{-240}+\frac{\mathcal G^3}{\sqrt\Lambda}\right)
 =o(\epsilon\sqrt k).
\end{equation}
We give a single coupling for the two lists and for
\eqref{digitsfirst}--\eqref{digitssecond}. Put $n=2m$.
Retain all the digits in \eqref{digits} and the coordinates
of both approximating flags. At $P\in\mathcal S$ write
$\pi_P:\mathcal O_L\to\Z/P^n\Z$ for the chosen reduction.
Since $P$ splits completely, the map
\[
 \mathcal O_L/P^n\mathcal O_L
 \longrightarrow\prod_{\sigma\in G}\Z/P^n\Z,\qquad
 u\longmapsto(\pi_P(\sigma u))_\sigma
\]
is an isomorphism. Indeed the conjugates of the chosen
prime run once through all primes above $P$, and the
completion at each of them is $\Q_P$.

Couple each integral basis coordinate of $x_1$ to a uniform
residue modulo $P^n$ by the complete blocks in the proof
of Lemma~\ref{jointcoupling}. Use fresh independent
coordinates for all these choices. Applying the displayed
isomorphism gives a product uniform tuple $E=(E_\sigma)_\sigma$
independent of $(x_0,x_2,x_3)$, with
\[
 \Pr\{E\ne(\pi_P(\sigma x_1))_\sigma\}
 \le\frac{dP^n}{M_i}
 \le\frac{d(2Y)^n}{(2Y(\beta D)^{c_*})^{n+2}}
 \le\beta^{-1}\le\tau.
\]
Here $M_i\ge N_0\ge W_0$ and the last two bounds hold
uniformly for large $m$.
Define
\[
 \begin{aligned}
 E^0_\sigma&=m_1 E_\sigma+
         \pi_P\big(\sigma(x_0+m_1 M_i x_2)\big),\\
 E^+_\sigma&=E^0_\sigma+
         \pi_P\big(\sigma(Q(n_i)x_3)\big).
 \end{aligned}
\]
On the same event of agreement these are precisely the
reductions of the conjugates of $X_0$ and $X$.
Since $P\nmid m_1$, each tuple is product uniform
conditionally on $(x_0,x_2,x_3)$.

Perform this construction independently over the original
inputs, using one tuple on every repeated occurrence.
Use $E^0_1\bmod P$ for $A$ and $E^+_c$ for $B$.
Each list has the required product law and the tolerance
is at most $\min(D^{-240000},S^{-20})$. The two lists
need not be independent of one another. At every shorter
depth take the corresponding projection. The estimates
defining $\mathcal C$ therefore apply to these same
residues, with
\[
 \sum_{P\in\mathcal S}w_P\bigl(f_A(P)+f_B(P)\bigr)
 \le e_{*,A}+e_{*,B}.
\]
Thus \eqref{bothcostmean} holds with the original weights.
All added choices are conditional on the original digits
with independent auxiliary coordinates. The original flags
are unchanged on the enlarged box, and a permutation
matching the joint fibres preserves their heights.

For \eqref{digitsfirst}, $E^0_c$ is independent of
$V_1=x_3$ and the difference $E^+_c-E^0_c$ is a function
of $V_1$. Equation~\eqref{absorb} gives equality after
adjoining $[V_1]$. For \eqref{digitssecond}, use
$V_2=(x_2,x_0)$. The tuple $m_1E$ is independent of $V_2$
and the difference $E^0-m_1E$ is a function of $V_2$.
If $c=1$, extend the $A$ function by zero and add its
disjoint part to the $B$ function on the same coordinate.
If $c\ne1$, the two coordinates $1,c$ are independent.
By \eqref{jointabsorb} and invariance under multiplication
by a unit we obtain equality with just one copy of $[V_2]$.

The two comparisons together use $O_L(1)$ leaves.
Both observations have squared norm at most $d\log Q_*\le T_2$.
Choose a prime outside the exceptional set of \eqref{onetree}
for these trees. Both distances in the original space are
at most $3D^{-218}\ll T_3^{-99}$ since $T_3\le D$.

Count the conjugate terms separately. Put $\mathcal T=T_2$.
There are at most $\mathcal T^4$ such leaves for large $m$.
For each one choose a prime satisfying \eqref{rawgrid}.
Its residue flag has variance at most $n\log P\le\mathcal T$
by \eqref{arraygaussian} for one coordinate. For its
Gaussian weight $Z$,
\[
 \mathbb E(|Z|-\mathcal T^3)_+^2
 \le \mathcal T^{-600}\mathbb E|Z|^{202}
 \ll\mathcal T^{-499}.
\]
Reduction preserves the rank law of the finite approximant.
Thus the clipping error in distance is
$O(D^{-240}+\mathcal T^{-499/2})$ per leaf.
Apply Lemma~\ref{translatedheightmesh} with spacing
$\mathcal T^{-40}$ after clipping and recenter.
Summing the errors gives $O(\mathcal T^{-36})$.
The range is $O(\mathcal T^7)$ and \eqref{meshadd} gives
the height in Section~\ref{finalsizes}. This argument
does not require a joint Gaussian law for dependent leaves.
\end{proof}

\subsection{Fixed-place comparisons and polynomial estimates}
\sectionopening{In this subsection, we verify \eqref{interpolmatch}~(\S\ref{lifts}) at each fixed place and derive polynomial bounds for the simultaneous evaluations.}

\begin{proposition}[Interpolation at a fixed place]\label{sameinterpolation}
Retain the hypotheses of Proposition~\ref{samegrid}
on the grid construction. Use the polynomial family
rules of Sections~\ref{poly}, \ref{variation} and
\ref{maxfamily}, with the local length and degree
rules of Proposition~\ref{commonfield}. Then
Input~\ref{interpol} and \eqref{interpolmatch} apply
to the following changes with nonempty active difference,
with the indicated local precision \(T_*\) and scale
\(\alpha_0\). A change with identically zero active
pair may be omitted. In that case the unscaled targets
agree, so the required distance inequality is immediate
without a choice of endpoints.
\[
\begin{array}{c|cc}
 &T_*&\alpha_0\\ \hline
 \text{split rectangle of Section~\ref{dependenttail}}
       &T_0'&\beta\\
 \text{triangular pair of Section~\ref{auxcompare}}
       &t^3&\beta t^3\\
 \text{translation of Section~\ref{nonsplit}}
       &T_3&\beta
\end{array}
\]
Here the interpolation data can depend on the change
and on the place.

The underlying normalized points
of Lemma~\ref{onegridchoice} are kept fixed.
For the last comparison put $x_0=0$, $x_1=cb$, and denote the
two unscaled global points by $U_0,U'_1$, respectively. The
same family satisfies the stronger estimate
\[
 \max\{d(y_{x_0},\beta U_0),d(y_{x_1},\beta U'_1)\}
       \le\beta T_3^{-9}
\]
in the global space. In \eqref{interpolmatch} and the approximation
hypotheses we index an evaluation by the pair consisting of its
parameter and its prescribed target. In particular $x_0=x_1$ is allowed.

\end{proposition}
\begin{proof}
In this proof write $T=T_*$ and use $D$ for
the common precision in Lemma~\ref{onegridchoice}.
For clarity write $D_{\rm r}=n_i+1$ for the number of
rectangles in the first line, so that $D$ in the recursion
for that line means $D_{\rm r}$. In \eqref{rectangles} one has
\[
 h\le h_r\le J_i<2h,\qquad h\le I<J_i .
\]
Indeed $t_i=n_i$ up to $j_0$, $R_i<vj_0$ and
$E_i\le bM<R_i$ for large $m$. Hence
$\max(0,h_r-h)<\min(h_r,I)$ and the final rectangle
$[I,J_i)$ is nonempty as well. In the second line equality
of the two active arrays implies
$B_{0,r+1}=B_{1,r}=B_{0,r}$ for all $r$, so both vanish
by finite support. In the last line the second array is zero.

Distinguish the fixed rational prime $p$ (or $q$ in
the split calculation) from the sampled prime $P$.
For either set of fixed places in Section~\ref{heights}
and also for $q$, the residue degree $f$ satisfies
\[
 p^f\le (4Z_*)^d\le T_{\rm b},\qquad
 T_{\rm b}\le T,\quad T^4\le D,\quad
 \beta\ge T^{1000},\quad \tau\le T^{-910},
\]
where $T_{\rm b}$ denotes the original $T$ of
Section~\ref{scales}. The same bounds hold at the
precision $T_3$ used below. The depths are at most $2m$,
so $n\log P\le 2m\log(2Y)\le T_{\rm b}$.
Choose the $K=\lceil T^{60}\rceil$ nodes among
$-1,\ldots,-(K+2)$ avoiding the two evaluation
parameters as in Section~\ref{secondprime}.
We check which uniform tuples are used at a sample
prime $P$.

In the first line write $D_{\rm r}$ for the length denoted
by $D$ in Section~\ref{dependenttail}. From the independent
couplings there put $E_{D_{\rm r},\sigma}=e_{D_{\rm r},\sigma}$
and, in descending order,
\[
 E_{i,\sigma}=e_{i,\sigma}+\sigma(b_i)E_{i+1,\sigma}
       \quad(k<i<D_{\rm r}),\qquad
 E_{i,\sigma}=e_{i,\sigma}\quad(i\le k).
\]
The inverse subtracts $\sigma(b_i)E_{i+1,\sigma}$. This
supplies one admissible tuple for the current list by the
coupling and wrap bounds in Section~\ref{dependenttail}. At the last line of the table append \(Z\) with
the zero array to \((X,\mathbf X_-)\) and use \(Z\)
as the successor of \(X\).
Only the joint law and the size and disagreement hypotheses
in Input~\ref{translate} enter this construction. In the middle line
take $c_2\ge3000$ in Section~\ref{singleplace}, before
choosing $c_0$. The active coordinates are $U_i,Y_i$.
They are independent of all other pairs, including
the already translated pairs $(U_j^-,Y_j)$, since
the translations are conditional permutations. Use
the full conjugate coupling on each independent
coordinate.

Indeed in the middle line $t=T_1$, $T=t^3$ and
$Q_i/\Omega_i\ge v_1\ge T_{\rm b}^{c_0}$. Take
$c_0>20(c_2+179)$ in addition to the lower bounds
in Sections~\ref{singleplace} and \ref{splitcost}.
Then $D_i'=\lfloor Q_i/t^{c_2+128}\rfloor\ge t^{50}\Omega_i$,
and $M_i'=\lfloor Q_i/t^{42}\rfloor$, $h'=\lceil t^{41}\rceil$
give
\[
 M_i'/(D_i'(h')^2)\ge t^{c_2+4}/8\ge t^{3000}.
\]
The error from reducing the actual translate to the
box is $O_L(t^{1-3000})=o(T^{-910})$, and the
node translations have error
$O_L((K+2)t^{-3000})=o(T^{-910})$.
Use $Y_i$ as the later observation and all inactive
pairs as the earlier observation. At infinity the
former recovers the successor residues.

At a finite
lift the sheared variable and the latter observation
recover the first and the inactive residues, up to
the same coupling errors. Together with the later observation $Y_i$ they determine
the original full box. Indeed, for fixed $Y_i$ the shear
of $U_i$ is a translation modulo its original modulus,
with inverse given by subtraction.
The bounds on sizes,
gaps and endpoints are those after
Proposition~\ref{auxfour}. If the active pair has
zero weight the comparison is immediate.

For the split rectangle the ratio $U$ of
Section~\ref{dependenttail} is at least $T^{1000}$.
Including the original conjugate couplings, the errors
at a node are $O_L(T\cdot T^{-920}+(T+K+2)/U)$.
For the last line, $\Gamma\ge(\beta T_2)^3$ gives
$O_L((K+2+p)/\Gamma)$ for the node and test wraps.
At the actual multiplier of Input~\ref{translate} use
the given disagreement $\le\tau/4$ instead, retaining
the dummy residue through the shear. This argument
does not require independence of $X'$ and $Z$.

Now let $E$ be any admissible tuple for the current list.
In the next estimate denote the active input and its successor
by $X,U_1$ and their residue entries by $E_{0,\sigma},E_{1,\sigma}$,
respectively. In the first case these entries are
$E_{k,\sigma},E_{k+1,\sigma}$ of the preceding recursion.
Let $X_b$ be the representative after applying the multiplier
$b$ before conjugation. At each conjugate the union bound gives
\[
 \Pr\{E_{0,\sigma}+\sigma(b)E_{1,\sigma}
             \ne \sigma(X_b)\bmod P^n\}
 \le 2T^{-910}+\Pr\{X_b\ne X+bU_1\}.
\]
The right side is below $T^{-804}$ at the nodes and below
$T^{-900}$ at the finite tests and the two actual evaluations.
At infinity the original later variables determine all later
representatives. At a finite test we read the displayed sum
from $X_b$ up to this error and read the earlier entries from
the earlier observations. We make the nondistinguished changes
of basis once for that test as after Lemma~\ref{resnumerical}.
For the complete endpoint tests, the earlier inputs and
the sheared coordinate, together with the later inputs,
recover the original full box by subtraction in the active
coordinate. In the dependent case the later inputs here
are the original variables, not merely their recursive images.
We retain this full box and its specified opposite also
when some groups are omitted from a test. Such a test
need only recover its selected entries. For the actual
translation target $X'$ we use the given disagreement
bound, with no assertion of invertibility from $(X',Z)$.
All residue laws are taken before conditioning on agreement.

Thus the original couplings and the additional errors
satisfy the recovery bounds of Input~\ref{appinterp}.
We retain the same tuple, since \eqref{recoveryextra} uses
only the conditional entropy of the selected entries given
the observation. We estimate this entropy directly.
The observed variables $Z_j$ have log cardinality at
most $2T$ by the tail bound of Section~\ref{dependenttail},
the bound $2kt\le t^3$ in the middle line and the list
bound $T_2^4 T_2\le T_3$ in the last. The recovered
tuple $V_j$ has $\log|\operatorname{im} V_j|\le T^2$ and
the union of at most $T$ entry errors has probability
at most $T^{-899}$. Hence
\[
 c_j\le h_2(T^{-899})+T^{-897}<T^{-70}/16 .
\]
This verifies the individual endpoint bound even
for a test at which some unchanged groups are omitted.

The tuple
to be used at a node is obtained by a shear of the
original residue tuple. Only the distinguished
component changes the resulting flag, by
\eqref{arrayshear}. For the nodes and actual evaluations
apply Lemma~\ref{onegridchoice} to each normalized sum,
with at most $T$ leaves. In \eqref{treebudget} set
$t=T$, $m_v\le T\le D$. For each normalized sum,
\[
 d(r_P y_v,z_v)\le T^{-219}+3T^{-229}
                   +16T^{-239}+4T^{-399}\le T^{-218}.
\]

This estimate concerns the finite approximant itself.
Multiplication by $\alpha_0$ gives an error below
$e_1=100\alpha_0 T^{-199}$ before clipping. The
exceptional probability for a fixed sum is
$O_L(D^{-250})$, and for all $K$ nodes together it is
$O_L(KD^{-250})=O_L(T^{-190})$. The sums may have
different exceptional sets. The event for each sum
is uniform in its admissible residue tuple. In the
triangular line the normalized terms have coefficient
$s_i/(\beta T)\le1$ on the original points, including
the inactive terms with their respective coefficients.
The zero entries may simply be omitted.

There is also a common event for the construction
of \emph{all} the node data in any one line of the
table for a fixed change. Indeed $T^4\le D$ by
Section~\ref{powercheck}. The negative node translations
preserve the moduli, depths, automorphisms and
grids of the at most $T$ input components.
At each sample prime $P$ fix the original product tuple
$E$. For each node $a_i$ the shear $E^{(i)}$ is uniform
on the product since the triangular map is bijective.
Its distinct coordinates are independent. Different
nodes may share coordinates. The wrap bounds give
tolerance $T^{-804}$ at each node even for dependent
integral representatives in the tail.

For each individual sum the primes admitting the
required tuple thus have probability one. All $K$
changes use the same set $\mathcal A$ of at most $T$
prescribed grids. Apply Theorem~\ref{uniformgrid} and
Corollary~\ref{gridintegral} with $t=T$. Writing $a^{(i)}$
for the normalized weight list, choose the flags $z_i$
before specialization. Then
\[
 \Pr_P\left(\exists i,\ \exists E^{(i)}\text{ admissible}:
 d(r_Pz_i,\alpha_0\Gamma_P(a^{(i)},E^{(i)}))
       >\beta T^{-190}\right)\le 2D^{-255}.
\]
Thus \eqref{zires} holds simultaneously at all nodes.
For any admissible original tuple at tolerance
$T^{-910}$ its node shear is admissible at tolerance
$T^{-804}$ by the wrap bounds. Equality of the
nondistinguished pairs and \eqref{arrayshear}
identify its target. This gives an alternative
choice of the integral data with the same required
range. The polynomial specialization estimates
below still follow the choice of that list.

In the first construction apply \eqref{arraygaussian} at
one good prime for each finite approximant. The distribution
of its weights is preserved by reduction. Hence clipping,
centering and rounding as in Section~\ref{secondprime} give
a fixed integral datum with error at most
\[
 3e_1+O(\alpha_0T^{-299})+1\le\beta T^{-190}
\]
at every good prime for that datum. In the simultaneous
construction Corollary~\ref{gridintegral} already includes
these operations. Fix the resulting list once and for all
before computing its polynomial heights or specializing it.
For $A=t[Z]$ or $A=\beta F^-$ take respectively
$\sigma^2=2Tt^2$ or $4T\beta^2$. Indeed the two independent
observations together determine the full observation.
The signed Gaussian rank law gives
\[
 L_0=\lceil4(1+\sigma^2)\rceil,\qquad
 d(A,C_{L_0}A)^2\le3\sigma^4/L_0^2<1/4 .
\]
Round down on the unit mesh for the observation test and on
the mesh $1/8$ for the opposite, centering the latter.
The errors are below $3$ and $1$ respectively. The ranges
are $O(L_0+1)$, and the step bound $\log 2$ gives the same
order for the heights. These finite word flags are fixed
before specialization. The signed chain rule and nonexpansion
give the same errors after reduction, also at the fixed place.
For each residue component $E_\alpha$ at a node apply
Section~\ref{sampleproj} with the original full observation
as a factor of the refined product. Thus
\[
 (\Gamma_{B_\alpha}(E_\alpha),r_P F^-)_0
       \ge -\int_* B_\alpha .
\]
Only the positive observation of the refined product is
computed by completing $E_\alpha$ to uniform coordinates.
The opposite is kept fixed. Superadditivity gives the
required bound $-M_{\rm tot}$.

The number of leaves, $D$, $\mathcal G$
and the grid bounds are polynomial in $\beta T$ by
Section~\ref{powercheck}. All evaluation parameters have
logarithmic house polynomial in those same variables,
even for the multiplier in Input~\ref{translate}.
For each such list, with $B$ as in \eqref{uniformW},
\[
 h(W_e)+\frac1d\sum_{P\ {\rm good}}(\log P)\Delta_e(P)
 \le B,\qquad 1\le e\le 2R ,
\]
since we retain just the chosen embedding above each split
prime. For the linear constraints the same inequality holds
with the sum over \emph{all} sampled primes, as shown in the proof
of Proposition~\ref{commonpolynomial}. At a collision we keep the
Taylor conditions in separate factors.
For the original list both required evaluation points
are integral and off the nodes over $L$. By
Proposition~\ref{commonpolynomial} the evaluations $Y_x$
are finite word flags. Put $w=(Y_x/K)^\circledast$ and let
$M=\max(1,\operatorname{house}(x))$. By \eqref{ordinaryevalcost},
\[
 \operatorname{range}(w)\le 2R/K,\qquad
 H(w)=K^{-1}H(Y_x)
 \le K^{-1}\left(\sum_i H(z_i)+
       C_L R^2\log(2HM(R+1))\right).
\]
Indeed the weights before centering lie in $[-R/K,R/K]$
and their mean belongs to this same interval. Thus we may
take $w'=w$ in Proposition~\ref{alljets}. With each finite
comparison pair fixed before choosing a good prime, use
\eqref{directloss} and \eqref{redloss} with a common range
large enough for the centered flags. These estimates give
Input~\ref{matrixheight}.
Apply \eqref{eventcost}
to the original finite list. For the augmented list
we need only the comparison of squared norms. In
particular, when the added point is infinity we do
not need a change of affine chart.

Indeed, let $R_+$ be the augmented total range and
$B_+$ the bound in \eqref{uniformW} with the same
height formula and the maximum house of the finite
nodes. At infinity the Taylor map reads the coefficients
in reverse order, with entries zero and one. Thus the
rectangular constraint argument of \eqref{uniformW}
gives, for $1\le e\le2R_+$,
\[
 \sum_{P\ {\rm good}}(\log P)\Delta_e^+(P)\le d B_+ .
\]
Here good means distinct reductions of the augmented
nodes. The identity \eqref{specnorm} uses only the
coefficient ranks, so
\[
 \sum_{P\ {\rm good}}\frac{\log P}{\Lambda}
  \big(\|(Y^+)^P\|^2-\|Y^+\|^2\big)
 \le 4dR_+ B_+/\Lambda .
\]
There are no collisions with infinity. For a finite
additional node $x$ discard the primes dividing
$\prod_i\mathrm N_{L/\Q}(x-a_i)$ as in \eqref{goodinterp}.
These estimates apply separately for each test,
without changing any of the $z_i$.

The exponents in the resulting
polynomial bounds precede the choice of $a_0$.
The normalized target errors after multiplication by
$\alpha_0$ are at most $\beta T^{-20}$, as allowed
in Input~\ref{appinterp}. This verifies the remaining
hypotheses of Proposition~\ref{alljets} by
Proposition~\ref{commonarrays}. In particular all
endpoint tests concern the same family over the field.
For the return to the field at either required
evaluation one may instead apply
Proposition~\ref{mixedrows} with the approximation
to $Q(x)$ given by the normalized sum. Its height bound uses
the same input heights by \eqref{sparsefield}.
Indeed, for each such pair $(x,Q)$ the estimate immediately
before applying $\jmath$ in Proposition~\ref{alljets} gives
\[
 d(y_x,Q)\le (1+2UT)/K+e_*+3+3\beta T^{-20}
             \le\beta T^{-9}.
\]
The primes for the two distance comparisons may differ. Neither
choice changes the family or its saturated reduction at $\iota$.
\end{proof}

\begin{lemma}[Moving the interpolation points]\label{samemoves}
Under the hypotheses of Proposition~\ref{sameinterpolation},
with the local jet and pullback rules of Section~\ref{swapsection},
the same normalized points satisfy \eqref{movinginterp}
and the two-list hypotheses preceding \eqref{swapmass}.
\end{lemma}
\begin{proof}
Write $R=T_2$, $T=T_3=R^{30}$. Each list has at
most $R^4$ components with individual log cardinalities
at most $R$. At the split sample prime couple the
full tuple at every input independently. Thus the
probability of any coupling failure is at most
$dR^4 T^{-920}$. Take this tuple also for the inputs
whose weight functions are zero. With a fixed set of negative
nodes perform the following comparisons.

For \eqref{movinginterp} the scale is $\beta$.
For the two actual input boxes in a move the ratio
of side lengths is at least $\Gamma$. Each parameter
$0\le u\le8p\beta T^2$ therefore gives error at most
$8dp\beta T^2/\Gamma$ on replacing the shear in
the box by the integral shear. Together with the
initial coupling this is below $T^{-804}$.

Apply \eqref{treebudget} with local parameter $t=T$ and
at most $R^4$ leaves. The change of tolerance contributes
at most $4R^4T^{-400}$, and the remaining terms for the
unrounded normalized sum are $O(D^{-218})$. In particular
\[
 \beta\big(O(D^{-218})+4R^4T^{-400}\big)
          \le \beta T^{-20}.
\]
Use the degree and evaluation comparisons of
Proposition~\ref{alljets} as in
Proposition~\ref{sameinterpolation}. These use
\eqref{redistribution} without any division by a margin.
This gives \eqref{movinginterp}. The resulting
inequality is in the field metric for each $u$.
Thus the integer chosen by \eqref{dyadicpair} may
depend on the family, even though the sample prime
used in a comparison may depend on the integer.

Even when no layer drops in a move, the two active arrays
can coincide without vanishing. In this case $d_r=0$ for
every $r$, so $D_1=0$ and $B'=B$ in \eqref{residuecurve}.
By \eqref{arrayshear} with $\lambda=0$ the exact residue
flag is unchanged at every shear, so
$\|\mathcal Y\|^2=K^2M_2^{\rm sq}$ and
$\mathcal Y_s=K\Gamma(B,\mathbf e_s)$.
Apply the norm comparison proving \eqref{jetdegree} and the
final distance comparison of Proposition~\ref{alljets}
directly. Neither uses an endpoint test or \eqref{margin}.
Thus \eqref{movinginterp} holds also in this case, without
assuming equality of the corresponding global points.

For \eqref{sep} the two scales are $\beta,l$,
both in $[\beta,\beta T]$. In each list take the
normalized point itself. The distinguished difference
when nonzero equals the scale, which is at most the
variable on its support. Use the lifts $b_v$ in
Section~\ref{nonsplit}. Write $s_v^{\mathcal D},s_v^{\mathcal E}$ for the two
parameters. Since $v=\iota(c b_v)=\iota(b_v)^p$,
\[
 (s_v^{\mathcal D},s_v^{\mathcal E})
 =(\iota(\sigma b_v),\iota(c b_v))
 =\begin{cases}
    (v^{p^{f-1}},v)&\sigma=1,\\
    (v,v)&\sigma=c .
  \end{cases}
\]
Each coordinate permutes the residue field.

The displayed Frobenius formula is at the fixed place
$\iota$. At a split sample prime we reduce the field
coefficients $\sigma(b_v)$ and $c(b_v)$ in its chosen
embedding. No Frobenius relation between these two sample
residues is required.

At the fixed place, each list therefore gives all $p^f$
distinct points required in Proposition~\ref{ordbound}.
In applying \eqref{margin}, the number of points is
$q_0=p^f$. Write $Q=p^{f-1}$ for the pullback exponent.
Then \eqref{sep} gives $h/l\le p/2$ and
$h'/l'\le Q$, the latter by $l\le l'$ in the first case
and $h\le l'$ in the second. Thus both ratios are at most
$q_0(1-1/T)$.

All finite shears have discrepancy $O_L(p/\Gamma)$
in addition to the original coupling. The complete
tuple remains uniform after a shear. The observation
of $X_v$ recovers the first distinguished entry
to this precision.

With $X_{\rm rest}$ adjoined
it recovers also the unchanged groups and, for each
other conjugate of $X$, its sheared entry. At infinity
the observation of $Y$ recovers the successor group.
The same construction works after deleting the
unchanged groups from the test, using the smaller
set $A$ in \eqref{residueextra}.

For the evaluation at infinity of $\mathcal E$ use
the tuple obtained by interchanging the distinguished
entries. In the expression for the original field
point place the indicator on the actual $Y$ box
and zero on $X$. The resulting normalized point
reduces after approximation to the switched array
by \eqref{onetree}. In particular the point for
this comparison is exactly the one used to define
$u'$.

To check its height comparison, use the
reversed evaluation functional at infinity in
\eqref{ordinaryevalcost}, of house one. The error
in returning to the field metric is bounded as for
the finite evaluations in Proposition~\ref{alljets}.
This supplies the global approximation used in
\eqref{atInfinity} before estimating the saturation
loss at infinity. It does not presuppose any bound
on $O_\infty(r)$.

For \eqref{atInfinity} include also the augmentation at
infinity by the integral approximation to $l'[Y]$.
Here $1\le l'\le\beta T^2$, the first entry after interchange
is recovered from $Y$, and no unchanged groups are required.
Here the recovery error is at most $dR^4T^{-920}\le T^{-900}$
by the original coupling, since the interchange involves no
change of representatives. Hence the estimate following
Lemma~\ref{unifexact} applies to this observation with
$A=\varnothing$.

Since the difference is supported on $u\ge l'$ and the
successor has weight zero, the term $L_{\varnothing}(l')$
in \eqref{extraest} is $l'l m'_X$. The estimate over the
field therefore precedes the bound on $O_\infty(r)$.
The latter is used only to pass to the saturated family.

Finally, all tests on these fixed families can be
sampled separately, retaining the same original
nodes and data. The two signs of the full observation
use the original product coordinates in
\eqref{simopp}. The array norms and masses in
Section~\ref{listmass} follow from \eqref{onetree} and
\eqref{zgram}. In particular the $O(T^{-198})$
error in norm needed there holds even for the
entire list, since the tolerance change contributes
at most $4R^4 T^{-400}$. Lemma~\ref{movemass}
therefore gives \eqref{swapmass} and the required
cancellation.
\end{proof}

\proofstep{A simultaneous choice of the auxiliary prime}
In the preceding proofs the prime for the distance
comparison could be chosen after the two points. Here
we verify a stronger order of choices, including the
integer in the dyadic argument. The fixed place and
the sampled split prime play different roles.

\Needspace{8\baselineskip}

\begin{proposition}[One split prime for all comparisons]\label{placeevent}
Use the hypotheses of Proposition~\ref{sameinterpolation}
and Lemma~\ref{samemoves}, and the word estimates
of Proposition~\ref{commonpolynomial}. Fix finitely many
changes as there, with at most $D$ distinct choices
of modulus, automorphism, depth and grid, where $D$
is as in Section~\ref{powercheck}. Write $t$ for the local
precision of each change and require $t^4\le D$.
Allow polynomially many changes, evaluations and
observation tests in $\beta D$, with fixed exponents
before the choice of $a_0$. Use the size, support and
coupling bounds of the respective changes.

One may fix the field data first and use one split
prime $P$ throughout the specialization, endpoint and
distance comparisons of Proposition~\ref{alljets}
for these changes. For a move this includes both lists
of \eqref{sep}, the switched evaluation at infinity
and all the integers of \eqref{movinginterp}. It suffices
to include the two ends of the high test interval and
the right end of the low test interval for the observation
bounds \eqref{lowmass} and \eqref{himass}.
\end{proposition}
\begin{proof}
For each change start with the original uniforms and
the joint conjugate coupling. At a prime $P$ one can
use one such coupling throughout that change.

For a
finite multiplier $b$ update the entire tuple by
\[
     e_{X,\sigma}\longmapsto
        e_{X,\sigma}+\sigma(b)e_{Y,\sigma}
                  \pmod {P^n}\qquad(\sigma\in G).
\]
The map is bijective. For the dependent tail first
apply the triangular bijection of Section~\ref{dependenttail}.
For \eqref{sep} the multiplier is $b_v$ in both lists,
with $\sigma$ on the first distinguished entry and
$c$ on the second. At infinity for the compensating
list interchange the active entries and use the
actual modulus of $Y$.

For a translation in
Input~\ref{translate} discard the dummy entry only
after the shear. In each case the wrap and coupling
bounds give admissibility at tolerance $t^{-804}$
at every sample prime. These are marginal error bounds
for each comparison. We do not condition on all the
equalities of representatives, which could change
the uniform law.

Let $\mathcal A_{\rm grid}$ be the set of specifications
in Theorem~\ref{uniformgrid} for all node sums and actual targets. This includes the
modulus \(M_k\) when the split recursion changes the
modulus \(L_k\), the new modulus \(h'\) in
Input~\ref{translate}, and the \(Y\) modulus at the
switched evaluation. The number is at most \(D\) by
hypothesis. Varying \(u\) in \eqref{movinginterp}
only permutes the input at the same modulus. Each sum
has at most \(t\) leaves and \(n_i\log(2Y)\le t\).
The inequality \(t^4\le D\) permits arbitrary cell
counts within the prescribed grids. At every sample
prime the construction just given supplies a jointly
uniform tuple for that sum at tolerance \(t^{-804}\).
Thus the existence condition of Theorem~\ref{uniformgrid}
holds with probability one for each sum separately.

Apply Theorem~\ref{uniformgrid} and
Corollary~\ref{gridintegral} once to the prescribed grid
choices. In particular the exceptional probability
$2D^{-255}$ occurs only once, even for different realizations
of an input. Fix the integral node data given by the
corollary. For each actual evaluation the scaled global
target satisfies the residue comparison with error
\[
       \alpha_0 t^{-197}\le \beta t^{-196}
                    \le\beta t^{-20}.
\]
Use the actual tuple just constructed. For a finite
multiplier, at every
nondistinguished pair the two arrays agree, so
\eqref{arrayshear} with $\lambda=0$ permits the
entire shear. At the distinguished pair the multiplier
has the specified residue modulo $P$, and changing
its lift uses $\lambda=1$ by \eqref{redistribution}.
For the one-layer translation the next weight is
zero, so the same inequality holds with the dummy
coordinate.

At infinity use the swapped basis directly.
This identifies the residue point while retaining the
actual tuple for the observations. An approximation to
the target in the field metric is obtained by scaling
the finite sum from Lemma~\ref{onegridchoice}, with
error $\le3\alpha_0D^{-229}$.
Fix also the rounded observation tests and approximations
to the scaled opposites, using throughout this proof the
clipping levels and meshes specified below. For the
compensating list include the separate test $l'[Y]$ at
infinity as well as the switched evaluation.

Let $\mathcal B$ consist of the original interpolation
lists and $\mathcal A$ of those augmented by a test.
For each family include the complete tests in \eqref{jetlow}
and, separately, the tests retaining only the indicated groups
in \eqref{lowmass} and \eqref{himass}. For the second list
include also the augmentation at infinity by the rounded
approximation to $l'W$ in \eqref{atInfinity}. The comparison
with the switched point uses instead the pair consisting of
the centered ordinary evaluation at infinity and the finite
approximation to the scaled point on the $Y$ box.
The first of these comparisons needs the augmented norm
estimate and the second the ordinary distance estimate.
Both are fixed before choosing the split prime. The bound
for $O_\infty(r)$ will be obtained at the fixed place from
the finite tests, without using the desired contact at infinity.

For a list $J$ denote its number of nodes, total range,
bound for the houses of the finite nodes and bound
in \eqref{uniformW} by $k_J,R_J,H_J,B_J$, all enlarged
to at least one. Let $\mathcal P$ contain the finite
pairs used to return to the field metric. These
include each node datum with the approximation to
$\beta F^-$, and each centered $Y_x/K$ with the
approximation to $Q(x)$, centered as well.

The former
flag in this last pair is finite by the integral
construction, with height bounded by
\eqref{ordinaryevalcost} after scaling and centering.
Write $r_{uv}$ for a common range bound in a pair.
Put
\begin{align*}
 C_1&=\sum_{J\in\mathcal B\cup\mathcal A}
                   k_J^2\log(2H_J),\\
 C_2&=\sum_{J\in\mathcal B}R_J^3 B_J
              +\sum_{J\in\mathcal A}R_J B_J,\\
 C_3&=\sum_{(u,v)\in\mathcal P}
       r_{uv}\big(H(u)+H(v)+2C_L r_{uv}\big).
\end{align*}

The total exceptional probability is at most
\begin{equation}\label{placeeventcost}
       2D^{-255}+O_L\big((C_1+C_2+C_3)/\Lambda\big).
\end{equation}
Indeed for each original list use Lemma~\ref{oneevent}
at unit tolerance. For each augmented list only the
squared norm comparison is needed. The sum of its
nonnegative increases weighted by $\log P$ is at most
$4dR_J B_J$ off collisions by \eqref{specnorm} and
\eqref{uniformW}. At an added point at infinity the
constraint on the reversed coefficients is a coordinate
projection, with no collision or increase of house.
The finite collisions contribute $O_L(C_1)$ before normalization.
For the last sum use \eqref{directloss} at threshold
one for squared distance loss.

To check the order of choices put $F=\beta D$.
For the observation tests and scaled opposites take
the clipping level of Section~\ref{heightaddition} with
$G=F$ and $\sigma=2\beta D^2\sqrt{D}$. It is $O(F^4)$.
Round the tests on mesh one and the approximants to the
scaled opposites on mesh $1/4$, with errors below $3$
and $1$ respectively, also after reduction.
Then $K\ll D^{60}$, $R_J\ll F^{70}$ by the node range
bound and the observation approximations, and
$\log(2H_J)\ll_L F^2$.

The node heights are bounded by
$\beta D\mathcal G^4$ and the observation heights by
$O_L(1+\beta D^2\sqrt{2D})$ by \eqref{linearentropy}.
The evaluations have logarithmic house $O_L(F^2)$,
even in Input~\ref{translate}. Equations \eqref{uniformW}
and \eqref{ordinaryevalcost} therefore bound $B_J$ and
the individual heights in $C_3$ by
$O_L(F^{150}(1+\mathcal G^4))$. The individual ranges
are polynomial as well, since interpolation has range
at most the total input range and the finite sums have
range at most $\beta D\mathcal G^4$.

In particular the range of integers for
one move has size at most $1+8p\beta t^2$, and varying
the integer introduces no further grid choice. Their
logarithmic houses enter \eqref{ordinaryevalcost}.
In particular fix $A'$ with $C_1+C_2+C_3\ll_L F^{A'}$
using the prescribed bound on the number of tests.
Write $T_{\rm b}$ for the original $T$ and $s$ for the
exponent of $\beta$ in Section~\ref{scales}. Require also
\[
 a_0>2c_*^2(d+1)+(s+2c_*)A'+1 .
\]
Indeed $\Lambda\gg_L T_{\rm b}^{a_0-2c_*^2(d+1)}$
and $F=T_{\rm b}^{s+2c_*}$. Only after fixing $a_0$
do we take $\ell$ large enough to absorb $\log(2Y)$.
Thus \eqref{placeeventcost} is $o(1)$. Outside this exceptional set use
Proposition~\ref{alljets} simultaneously for the fixed
lists. At an evaluation $x$ of an original list let $\iota_P$
be the chosen embedding above the sample prime and set
$v=\bar x$ there. The first and third terms of
\eqref{threejets} at length one give
\[
 d(r_PY_x,Y^P_v)^2\le E_{\iota_P}^*\le1 .
\]
If \(v=\bar a_i\), the right-hand comparison uses
\(\delta_{e,i}\) in place of \(\Delta_{e-1}\).
Both evaluations at a prescribed point are taken
after saturation. By \eqref{residuecurve} and
\eqref{curvedist} the exact array estimate also holds
there. The same distance comparison therefore applies
whether or not \(v\) is a node. In the augmented norm
comparison the added node must still have distinct
reduction from every original node.

Finally $s\mapsto I_v(\Xi;sZ)$ is concave for each
observation $Z$ by the jet argument in
Lemma~\ref{swupper}, and vanishes at zero. Subtracting
$D_\Xi$ preserves concavity. For $0\le s\le l_0$
the lower bound is affine with nonpositive value at
zero, and for $h_0\le s\le\beta t^2$ it is again
affine. Interpolating the stated endpoint bounds gives
the entire two intervals. The separate estimate of
$O_\infty(r)$ still uses \eqref{offcor} at the fixed
place. This comes after the selection of $P$.
\end{proof}

\begin{proposition}[The two height inequalities]\label{assembleheights}
Assume Input~\ref{crossing}. In the model of
Propositions~\ref{crossmodel} and~\ref{commonfield}
fix the height \eqref{hregular} and the local maps.
Use the scales of Sections~\ref{heights} and~\ref{powercheck},
the common digits \eqref{digits} and the local images
$\nu_\iota$ of the weighted individual observations on
$\mathcal P_1$ and of $a_2F_*$ on $\mathcal P_2$.
Assume the one-copy bounds
\[
 U_A=U\le\sum_i R_i\left(\log N_0+\frac{n_i+1}{d}\log q+O(\ell)\right)
      +O(ka\ell^b),\qquad U_B=V\ll ka\ell^b .
\]
For one equivariant choice of the centered array points,
fixed over their inputs and with zero invariant projection,
assume the following estimates.
\begin{enumerate}
\item For $j=A,B$ the one-copy target has a centered
finite word approximant of range at most $2m^{120c}$,
height at most $U_j$ and distance at most $\epsilon\sqrt k$,
as in Lemmas~\ref{globaldistance} and~\ref{finitecostflags}.
Use Input~\ref{singlecopy} for these same targets, with
one equivariant auxiliary rule for each list and place.
\item Use \eqref{digitsfirst} and \eqref{digitssecond}
for the same targets and the middle points.

For the
centered auxiliary sum $S$ on the independent positions it suffices that it be
fixed over its own input block in the completed cone.
\item Assume the first-place bound \eqref{cap} for
the prescribed sum of the middle points, auxiliary
points and extra digit observation, and assume
\eqref{singlepair} for each middle point.
Writing $Y$ for the middle sum, assume
\[
 |S|\le T_2^4,\qquad |Y|\le T_2^3 .
\]
\end{enumerate}
Then Input~\ref{heightinput} holds. The approximations
in the first assertion need only be made for one copy
at a time.
\end{proposition}
\begin{proof}
Use Proposition~\ref{crossmodel} and fix the height
of Proposition~\ref{commonfield}. First, for a centered
extended rational observation $A$ one has
\[
     (\Pi A)_i=r_i^{-1}(A,e_{A_i})_0=0 .
\]
Indeed $A$ is Galois fixed and the group acts transitively
on the $A_i$ in Lemma~\ref{invdecomp}.

Thus
\[
 (A,e_{A_i})_0=(A,e_{A_j})_0\quad(i,j),\qquad
 \sum_i(A,e_{A_i})_0=\operatorname{mean}(A)=0
\]
by the component decomposition in \eqref{projcoord}. This applies
also to a nonuniform observation and does not require
the observed letters to be independent. Thus the observation sums have projection zero by
\eqref{projcoord}. For the target sums use the assumed
vanishing of the projection of each centered array point
and additivity of its component means.
For each original local test
$\nu_\iota=\jmath_\iota(u_\iota)$ we likewise have
$\Pi u_\iota=0$, whence
\[
 b_\iota(S,\nu_\iota)\ge(S,u_\iota)_0
       =(\Pi S,\Pi u_\iota)_0=0
\]
by \eqref{metricbound} and \eqref{exactdisjoint}.

On disjoint input blocks the zero-projection cones
form a metric product by \eqref{exactdisjoint} and
\eqref{conemetric}. This applies to flags fixed over
a block by the approximation argument in Section~\ref{fixedproj}.
For a finite flag $y_l$ with $|\Pi y_l|\le\delta$,
translate it by $-\Pi y_l$ in the component splitting.

This preserves its stabilizer and its distance to
a target of zero projection can only decrease.

Indeed for $\Pi J_l=0$, componentwise translation gives
\[
 d(y_l\boxplus(-\Pi y_l),J_l)^2
   =d(y_l,J_l)^2-|\Pi y_l|^2 .
\]
The translated point is still fixed over the same block,
since every component translation is invariant.
This calculation uses the completed cone. The finite word
correction for the height estimate is supplied separately
by Lemma~\ref{contractprojection}.
Restoring the translations contributes at most $N\delta$
by the triangle inequality. This proves
\eqref{producterror}. For a function of an observation,
the two partitions form a chain, so \eqref{normalrank}
gives the entropy pairing of Section~\ref{geometry}.

Indeed, for independent observations $A_i$ on the prescribed
blocks put $Z=[(A_i)_i]$ and $W=\boxplus_i[A_i]$. By the
chain calculation and \eqref{super},
\[
 (Z,W)_0\ge\sum_i(Z,[A_i])_0
   =\sum_i\mathsf H(A_i)=|Z|^2=|W|^2 .
\]
The last equality uses the orthogonal product just established.
Thus $d(Z,W)=0$, also when some observations are constant.
This proves the joint observation identity before the application
of the local ray inequality.
Lemma~\ref{digitsproof} now gives \eqref{lowerdigit}
and the required bound for $r_\nu$.

We use Theorem~\ref{linearcopies} for the two roots in
\eqref{debit} and \eqref{completedlower}.
For a given list fix the tests $\nu'_\iota=\jmath(X_\iota)$
of \eqref{jointgain} after the projection corrections.
Each $X_\iota$ is centered and square integrable.
For centered finite approximations to $X_\iota$ the step
formula \eqref{raydegree} identifies the pairing with
the integral of the step function in \eqref{indexlocal}.
Pass to $X_\iota$ by the Lipschitz bound in the second
argument on each finite list of steps. Both sets of test embeddings are unramified. For $\mathcal P_2$
this follows from $p>Z_*>|\operatorname{disc}(L)|$ for large $m$.
For each $\mathfrak p\mid p$ put
$c_{\mathfrak p}=\ell_{\mathfrak p}((1,1),U\oplus V)$.
In \eqref{fieldweights} the truncation at $p^j$ on this
component is at $\pi^{e_{\mathfrak p}j}$, and its length is
divided by $f_{\mathfrak p}$. For any one of the systems of
tests used here, with embedding set $E$, we have
\[
 \sum_{\iota\in E}\omega_\iota c_{\ker\iota}
 \le \sum_{\mathfrak p}\frac{f_{\mathfrak p}\log p}{d}
              c_{\mathfrak p}
 =\mathcal D(U,V).
\]
Indeed there are at most $f_{\mathfrak p}$ selected embeddings
above $\mathfrak p$. A ramified component contributes only
on the right. Thus \eqref{indexlocal} absorbs the local
modification in \eqref{sumprice} for each system separately. In particular \eqref{widthprice}
and \eqref{closecost} apply to $H_{\nu'}$ throughout
the addition, with the same word height as for $H_\nu$.
The modified height has \eqref{boxheight} by
\eqref{indexlocal}, \eqref{raydegree} and \eqref{commoncut}.
In this application
the additional points $r_\iota$ may depend on the list
and on the place. The comparison with $\nu'_\iota$
in \eqref{jointgain} ends before the two lists are
combined. Both estimates are for the original $\nu$.
The two choices of approximants may use separate
additional coordinates, keeping all the digits fixed.

For the additions below we need the sharper inequality
\eqref{sumprice}. The choice in Proposition~\ref{commonfield}
imposes Lemma~\ref{rationalrelative} on the rational height.
Take $D=I$, $R=1$. With $a=n-u$ and $b=w-u$ we have
\[
 \inf_{t>0}\{a\log(1+t)-b\log t\}=\mathcal E(a,b).
\]
For $0<b<a$ take $t=b/(a-b)$. For $b=0$ let $t\downarrow0$,
and for $b=a>0$ let $t\to\infty$. Exchange the inputs. Restriction of scalars multiplies both arguments
of $\mathcal E$ by $d$, so its homogeneity and the average
in \eqref{hregular} preserve the coefficient one.
At a test place use \eqref{raydegree} and \eqref{indexlocal}.
The weighted sum of the losses there is bounded by the
index in \eqref{sumprice}. Thus Theorem~\ref{momentmerge}
applies to $H$, $H_\nu$ and $H-B_2$ with the same ordinary
height, where $B_2$ is the contribution from $\mathcal P_2$.

Write $V$ for all the extra digits. The metric product calculation after
\eqref{digitssecond} gives
\[
 \widehat y=Y\boxplus[V],\qquad
 Y_*=\widehat y\boxplus S,\qquad
 \operatorname{dist}\big(
  (p_A\boxplus(p_B\boxplus\Phi_1))\boxplus\Phi_2,
  \widehat y\big)\le T_2^{-5}\sqrt{kN}.
\]
Here $p_A,p_B$ are the sums of the unapproximated
targets. The same product calculation after
\eqref{singlepair} gives \eqref{pair}, since
the extra digits are independent of the middle
vectors and of $S$.

Let $I$ contain both lists and the extra digits, disjoint
from the positions of $S$. Put
\[
 P_I=\{x:x\text{ is fixed over }I,\ \Pi x=0\},
 \qquad Q_S=\{tS:t\ge0\}.
\]
Equivariance, \eqref{projcoord} and addition on a ray
give stability of the two cones under $\boxplus$.
By \eqref{exactdisjoint},
$(x,tS)_0=t(\Pi x,\Pi S)_0=0$ for $x\in P_I$.
Apply \eqref{conemetric} to $(\widehat y,S)$ and each
of $(0,0),(F_*,0)$. Since $\widehat y,F_*\in P_I$,
the norm identity and polarization give
\[
 |Y_*|^2=|\widehat y|^2+|S|^2,\qquad
 (Y_*,F_*)_0=(\widehat y,F_*)_0 .
\]
Neither identity requires an opposite of $S$.

\proofstep{The independent sum in the completed cone}
We derive a lower bound in which $S$ occurs only through
its norm and the three pairings. No quantitative approximation
of $S$ or $\rho F_*$ is needed. Put
\[
 \begin{aligned}
 Q(X)&=B_1(X)+\sum_{\mathcal P_2}\omega_\iota a_2
       \left((X,F_*)_0+\frac{|X|^2}{2\rho}\right),\\
 M&=|S|+|\Phi_1|+|\Phi_2|+\rho|F_*|.
 \end{aligned}
\]
Write $E_0$ for the bound on the distance to $\widehat y$
above. For any two centered finite word flags $u_A,u_B$ put
$e_j=d(u_j,p_j)$. There is a constant $K_L$ independent
of the tests and the points such that
\begin{equation}\label{completedlower}
 \begin{split}
 B_\nu(S)+B_\nu(\Phi_1)+B_\nu(\Phi_2)
 \le{}&Q(Y_*)+E_0r_\nu+K_L M\\
      &+\sum_{j=A,B}
        \big(H_\nu(u_j)+r_\nu e_j+K_L|u_j|\big).
 \end{split}
\end{equation}

Let $I$ contain the joint input of both lists, including
the digits, and let $J$ be the independent input of $S$.
Use their product realization. If given as independent
uniform variables on a larger box, number the points of
each joint fibre, all of which have the same cardinality,
and transport the whole system by this identification.
Move the union of the supports of $u_A,u_B$ outside $I$
to a fresh copy disjoint from $I\cup J$ by one coordinate
permutation $g$ fixing $I$. Thus $gp_j=p_j$ and
$g\nu_\iota=\nu_\iota$ for all $j,\iota$. Equivariance of
reduction and invariance of the ordinary height give
\[
 d(gu_j,p_j)=e_j,\qquad H_\nu(gu_j)=H_\nu(u_j).
\]
The two approximants may be dependent. Retain the
notation $u_j$ for their translates.

For $h>0$ fix $0<\delta\le h/8$. For each
$X\in\{\Phi_1,\Phi_2,\rho F_*\}$ clip the weights to
$[-M_0\delta,M_0\delta]$ with one positive integer $M_0$
large enough that all three errors in second moment norm
are at most $h/2$. Round down to $\delta\Z$ and subtract
the mean. As $X$ is centered, the resulting flag $X'$ satisfies
\[
 d(X',X)\le h/2+\delta<h.
\]
Before centering, its nontrivial steps are original steps at
$j\delta$, $-M_0<j\le M_0$. Centering preserves height.
The mesh estimate following \eqref{linearentropy} gives
$H(X')\le C_{\rm G}|X|+2\delta\log2$. Thus the resulting
flags $\phi_1,\phi_2,f$ on the first block satisfy, since
$6\delta\log2\le h$,
\[
 H(\phi_1)+H(\phi_2)+H(f)
 \le C_{\rm G}\big(|\Phi_1|+|\Phi_2|+\rho|F_*|\big)+h .
\]
Here the three flags come from individual partitions.
Their Gaussian weight laws have the indicated standard
deviations. The tails tend to zero in second moment
and centering contracts the error.

By density choose a centered finite word flag $S_h$
within $h$ of $S$. Centering is allowed by the
orthogonal splitting of the mean. Move its additional
coordinates off all five finite supports by fixing
the second block. This preserves the error since $S$
is fixed over that block. In particular $|S_h|\le |S|+h$.
There is no bound required on $H(S_h)$.

Put
\[
 v=(u_A\boxplus(u_B\boxplus\phi_1))\boxplus\phi_2,\qquad U_h=S_h\boxplus v.
\]
Theorem~\ref{momentmerge}
at the three additions gives
\[
 H_\nu(v)\le\sum_j H_\nu(u_j)+\sum_i H_\nu(\phi_i)
                 +O_L(M+|u_A|+|u_B|+h).
\]
In \eqref{lastcorrection} take $S_h,v,f$ and use
Corollary~\ref{momentcorrection}.

For the particular height of Proposition~\ref{closedheight}
one can see the cancellation directly. Set
$B=|S_h|+|v|+|f|$. Choose the correction $\phi$ of
Section~\ref{fixedproj} for $v\boxplus f$, avoiding
all three supports, and put $z=(v\boxplus f)\boxplus\phi$.
Then
\[
 \Pi z=0,\qquad H(\phi)+|\phi|+|z|\ll_L B .
\]
When $u_A,u_B$ are the roots of Theorem~\ref{linearcopies},
one may take $\phi=0$. Indeed $\Pi u_A=\Pi u_B=0$.
The three centered rounded observations are Galois fixed,
so their component means vanish as above. Hence
$\Pi(v\boxplus f)=0$ by \eqref{projcoord}. In this case
the product of the zero-projection cone off the support
of $S_h$ and the ray of $S_h$ gives directly
$S_h\boxplus z=U_h\boxplus f$.

Start with $z_0=z$ and take successive midpoints $z_{j+1}$
of $z_j$ and a disjoint copy $z'_j$, keeping all copies
off the support of $S_h$. Put $X_j=S_h\boxplus z_j$.
As in Theorem~\ref{onecorrection},
\[
 d(X_j,S_h)\le 2^{-j/2}|z|,\qquad
 H(X_{j+1})-H(X_j)\le C_L B(1+j)2^{-j/2}
\]
by Theorem~\ref{momentmerge}. Indeed the midpoint
of $X_j$ and its copy fixing $S_h$ is $X_{j+1}$
by \eqref{conemetric} on the zero-projection cone
off $S_h$ and the ray of $S_h$. The two heights agree, the
distance is at most $2^{1-j/2}|z|$ and the sum of the
two norms is $O_L(B)$. Indeed with \(D_j=\mathfrak d(X_j,X'_j)\),
\(\sigma_j=|X_j|+|X'_j|\), choose \(C\) so that
\(D_j\le CB2^{-j/2}\) and \(\sigma_j\le CB\).
For \(B>0\), monotonicity of \(u\log(\e CB/u)\)
on \((0,CB]\) gives
\[
 D_j\log(\e\sigma_j/D_j)
 \le CB2^{-j/2}(1+j\log(2)/2),
\]
with value zero for \(D_j=0\). For \(B=0\) there
is nothing to prove. Summing this convergent series and using lower semicontinuity
as in the proof of Corollary~\ref{completecharge}, we obtain
\[
 H(S_h)\le\liminf_j H(X_j)
         \le H(S_h\boxplus z)+O_L(B).
\]
For fixed $h$ all steps have the same coefficient power, though
their box supports may grow. By \eqref{flaglayerdistance},
\[
 \sum_{j\ge0}\int_{\mathbb R}
   \partial(X_j(t),S_h(t))\,dt
 \le |z|\sum_{j\ge0}2^{-j/2}<\infty .
\]
Hence the steps converge in rank for almost every $t$.
By Proposition~\ref{commonfield} the chosen height agrees on
words with the lower semicontinuous extension of
Proposition~\ref{closedheight}. Fatou's lemma gives
\[
 \int h_L(S_h(t))\,dt
 \le\int\liminf_j h_L(X_j(t))\,dt
 \le\liminf_j H(X_j).
\]

By \eqref{mixedsupport},
$S_h\boxplus z=(U_h\boxplus f)\boxplus\phi$.
Use Theorem~\ref{momentmerge} on the three additions
with all the tests, then with $\mathcal P_2$ alone,
then with none.
More explicitly, the two estimates with nonempty sets
of tests are
\[
\begin{aligned}
 H(U_h)&\le H(S_h)-B_\nu(S_h)+H_\nu(v)
                +B_1(U_h)+B_2(U_h)+O_L(B),\\
 H(U_h\boxplus f)&\le H(U_h)-B_2(U_h)+H(f)
             -B_2(f)+B_2(U_h\boxplus f)+O_L(B).
\end{aligned}
\]
The last ordinary addition contributes $H(\phi)+O_L(B)=O_L(B)$.
The terms $B_2(U_h)$ cancel before passing to a limit.
Cancelling $H(S_h)$ gives
\[
 B_\nu(S_h)\le H_\nu(v)+H(f)
       +B_1(U_h)+B_2(U_h\boxplus f)-B_2(f)+O_L(B).
\]

We have
\[
 d(U_h,Y_*)\le E_0+e_A+e_B+3h .
\]
Write $r_j$ for the contribution of $\mathcal P_j$ to
$r_\nu$, $D_h=d(U_h,Y_*)$ and
$Q_h=B_1(U_h)+B_2(U_h\boxplus f)-B_2(f)$.
By \eqref{lipschitz} and \eqref{rhodiff},
\[
 \begin{aligned}
 Q_h&\le Q(Y_*)+(r_1+r_2)D_h+2hr_2,\\
 B_\nu(S_h)+\sum_i B_\nu(\phi_i)
 &\ge B_\nu(S)+\sum_i B_\nu(\Phi_i)-3hr_\nu .
 \end{aligned}
\]
The total pairing error is at most
$(E_0+e_A+e_B+8h)r_\nu$. Substitute these bounds
and let $h\downarrow0$ at fixed
tests. This proves \eqref{completedlower}. In particular
the limit uses no continuity of the ordinary height.

The infima over $u_A$ and $u_B$ can be taken separately.
More precisely, for a centered point $p$ put
\[
 D_\nu(p)=\inf_u\{H_\nu(u)+r_\nu d(u,p)+K_L|u|\},
\]
where $u$ runs over all centered finite word flags.
Then $-r_\nu |p|\le D_\nu(p)\le r_\nu|p|$ by
Lemma~\ref{pairlemma}, nonnegativity of $H$ and the
zero competitor. The triangle inequality gives
$|D_\nu(p)-D_\nu(q)|\le r_\nu d(p,q)$. Thus in
\eqref{completedlower} one can replace the last sum by
$D_\nu(p_A)+D_\nu(p_B)$, first fixing $u_B$ and then
taking the second infimum. Only the ordinary height
and the original tests must agree in these two problems.

\proofstep{Application to the two lists}
Use the centered finite word flags of the first hypothesis.
In the grid application take the approximants of
Proposition~\ref{arraycost} used in Lemma~\ref{globaldistance}.
By Lemma~\ref{finitecostflags} their steps are words.
Clipping, rounding and centering preserve this property,
and addition uses finite joins of intersections.
The prime in Lemma~\ref{globaldistance} estimates the
distance of the flag already chosen.

For copy $l$ retain the full digit block $I_l$ in
\eqref{digits}, including $x_3$ for list $A$.
By Lemma~\ref{coarsedigitpartition}, for both lists
\[
 T_{\iota,l}=\mathop{\boxplus}_i s_{i,\iota}
                     [C_i(\mathsf X_{i,l},R'_{i,l})],
 \qquad
 \jmath\Big(\mathop{\boxplus}_l T_{\iota,l}\Big)=\nu_\iota .
\]
Let $I_l$ include the full digit record of copy $l$ and
let $J$ contain the independent positions used for $S$ at
\emph{all} the places. Write $I=\bigcup_l I_l$.
For each list and copy, keep $I_l$ fixed and move every
other coordinate of the approximant to fresh factors off
$I\cup J$ and off all factors already used. This preserves
its ordinary height and distance to the target fixed over
$I_l$. No modified height is used in this move.
Apply Lemma~\ref{contractprojection} with $\lambda=1$,
requiring the added coordinates to avoid the same sets.
Thus the corrected approximants for distinct copies have
disjoint supports and both lists avoid $J$. The two lists
at a given copy still use the same digits.
Only now choose the auxiliary variable for each list and
place on a fresh factor, shared by all copies of that list.
It enters the modified test alone. In particular both roots
are supported off $J$ before any test is changed.

For each copy use the centered finite word approximant
in the first hypothesis. In the grid application these
are obtained from Proposition~\ref{arraycost} and
Lemmas~\ref{globaldistance} and~\ref{finitecostflags}.
The prime used to bound a distance may depend on the
two points already chosen. Thus use
Theorem~\ref{linearcopies} with $R=2m^{120c}$
and $e=\epsilon\sqrt k$. For the resulting flags $y_j$
we have
\[
 d(y_j,p_j)\le\sqrt N e,\qquad |y_j|\le\sqrt N(\zeta+e).
\]
Since $B_\nu(S)\ge0$
by disjointness and \eqref{metricbound}, the lower
estimate \eqref{lowerheight} follows from
\eqref{completedlower} with error
\[
 (2\sqrt N e+E_0)r_\nu+
 K_L\big(M+2\sqrt N(\zeta+e)\big).
\]
Indeed $kNz\le2T_2$ and each of the three unscaled
observations has variance at most $kNz$. Thus
\[
 M\le T_2^4+(2+\rho)\sqrt{2T_2}\ll T_2^{11},\qquad
 \sqrt N(\zeta+e)\ll T_2.
\]
Here $\rho\le2T_2^{10}$ and $\zeta=2k\sqrt{T_1}$.
By Lemma~\ref{digitsproof} and $T_2^{-5}\le\epsilon$,
\[
 (2\sqrt N e+E_0)r_\nu\le
 3Nk\epsilon\sqrt z\,\mathcal M .
\]
Since $T_2^{120}\le D=T^{2c_*}\le\beta$
by Section~\ref{powercheck},
these bounds imply the asserted estimate for $\mathcal E'$.
The height estimate in
\eqref{linearcopycost} gives \eqref{debit} as detailed
below. This proves all four assertions with no choice
of a mesh for $S$.

We record two variants for the grid application, where $S$
is the particular sum $S_{\rm aux}$ of Section~\ref{finalsizes}.
Neither variant is needed for an arbitrary $S$ satisfying
the hypotheses of this proposition. For both variants let
$S_0=w-\operatorname{mean}(w)$ be the centered finite word flag
constructed there, before rounding to the common mesh.
It is supported off the other flags and satisfies
\[
 d(S_0,S)\le\delta_0,\qquad R(S_0)\ll_L T_2^7,\qquad
 H(S_0)\le\mathcal G .
\]
Enlarge the common height bound to include $\mathcal G$ before
choosing $\delta$. Use the rounded flag of Section~\ref{geometry}
as the initial competitor in Proposition~\ref{lowerIndependent}.
In this application the common bound $B$ covers the height
of the resulting $y$ as well as that of $S_0$. Use
Lemma~\ref{heightmeshrule} on $S_0$ without recentering the
rounded competitor. Its range increases by at most $\delta$
and its height does not increase. Take $R_0$ of
Section~\ref{geometry} for the range parameter in
Proposition~\ref{lowerIndependent}.

The estimate \eqref{completedlower} uses none of these
quantitative assumptions on $S_0$.
Use the clipped observations of Section~\ref{finalsizes}
for $\Phi_1,\Phi_2,\rho F_*$. Apply the addition rule
successively to $(y_B,\Phi_1)$, $(y_A,v'_1)$ and
$(v'_2,\Phi_2)$, where $v'_i$ denotes the $i$th output. The resulting $y$
is within $E'=2E+30\delta_0+T_2^{-5}\sqrt{kN}$ of
$\widehat y$. In Section~\ref{geometry} take $\xi=\delta_0$.

The support choices after
\eqref{mixedsupport} and the projection correction
there give $y_1,f_1$ before the perturbation of $S$.
Apply Proposition~\ref{lowerIndependent} with
$\kappa=\xi$ on their joint support. The competitor
$y_1\boxplus f_1$ has projection norm at most
$6\delta\le\xi/(B+3)$. Equation~\eqref{mixedsupport}
permits precisely the regrouping in Lemma~\ref{twice}.
Also $B_\nu(S)\ge0$ by \eqref{metricbound} and
disjointness.

This proves \eqref{lowerheight} with
the errors computed in Section~\ref{heights}. Increasing
$B$ as above contributes only a logarithm since
$\log\mathcal G=O(\log T)$. This verifies all four
assertions on the same observations.

Alternatively, one can omit the perturbation on a
prescribed mesh and both separate projection corrections
in this last comparison. Use Theorem~\ref{linearcopies}
with $R=2S^3$ (using the numerical precision) and
$e=\epsilon\sqrt k$ to obtain \eqref{debit} with
distance at most $\epsilon\sqrt{kN}$. Apply
Corollary~\ref{onelower} to these two sums and the
other approximants before rounding them to $\delta$.
The separations of support after
\eqref{mixedsupport} apply before the correction.
By Section~\ref{finalsizes} one may take
\[
 R\ll_L N(m^{120c}+1)+T_2^{14},\qquad b_\Phi+b_F\ll_L T_2^{11}.
\]
These terms are absorbed by $\beta$ in the indicated
order of choices. Using the estimate of Lemma~\ref{digitsproof}
for $r_\nu$ in \eqref{oneallowance} gives
\eqref{lowerheight} directly. This argument needs no
upper bound on $H(S_0)$ beyond finiteness.

\proofstep{Returning both estimates to the same observations}
We give the error before division by $N$ for
\eqref{completedlower} and for the last argument.
For $j=1,2$ put
\[
 (A_j,B_j,D_j)=
 \sum_{\iota\in\mathcal P_j}\omega_\iota\sum_i
 \big(L_i^A(p,s_{i,\iota}),L_i^B(p,s_{i,\iota}),
       s_{i,\iota}h_i\big),\qquad
 C=\sum_{\iota\in\mathcal P_1}\omega_\iota
       \sum_i s_{i,\iota}\log p .
\] Put
\[
 n_*=\sqrt N,\qquad e=\epsilon\sqrt k,\qquad
 P_*=\sqrt{kz}\,\mathcal M,\qquad
 W=\frac{k\beta}{2T_1}\sum_\iota\omega_\iota .
\]
Throughout this calculation $S=m^{40c}$ and
$\zeta=2k\sqrt{T_1}$ is the norm bound in
Input~\ref{singlecopy}. We have
\begin{equation}\label{sharedreturn}
 \zeta+e\le n_*e,\qquad
 \sum_\iota\omega_\iota\rho_\iota\le10P_*,
 \qquad r_\nu\le n_*P_* .
\end{equation}
Indeed $1+2m^2\sqrt{kT_1}\le 1+2T_1^3\le n_*$
since $m,k\le T_1$ and $N\ge T_1^9$. The other
two inequalities follow from \eqref{singleb} and
Lemma~\ref{digitsproof}.

Fix the original digit variables and the tests $\nu_\iota$.
Use the product realization $I,J$ of \eqref{completedlower}
with the independent input of $S$ on $J$.
For each list choose the finite approximants and move their extra
coordinates to private factors outside $I\cup J$.
Make the projection corrections of Theorem~\ref{linearcopies}
on further fresh factors, still disjoint from $J$.  Take the union of the resulting
finite supports for the two lists.  On fresh factors independent
of this union realize one auxiliary input for each list and
place, shared by all $N$ copies of that list at that place.
The two roots $y_A,y_B$ are formed from the corrected flags
alone.  For each list use its fixed modified tests throughout
the additions and return to $\nu$ by \eqref{linearcopycost}.
Use these same two roots in \eqref{completedlower}.

For these roots the permutation in the proof of
\eqref{completedlower} can be taken to be the identity.
In fact, with $v$ as there and $u_A=y_A$, $u_B=y_B$,
\[
 \Pi v=\Pi f=0,\qquad
 S_h\boxplus(v\boxplus f)=(S_h\boxplus v)\boxplus f .
\]
The first assertion follows from \eqref{projcoord} and
the vanishing of the component means of the centered
rounded observations. The second follows from
\eqref{conemetric} on the zero-projection cone off
$S_h$ and the ray generated by $S_h$.
Thus the only limiting flags in this application are
the approximations of $S,\Phi_1,\Phi_2,\rho F_*$ and
the disjoint copies used in the ordinary height estimate.
The two roots, the observation partitions and all original
local tests remain fixed.

For $j=A,B$ write $G_A=A_1+A_2$, $G_B=B_1+B_2$.
Use $\nu'_j$ for the observation with the auxiliary
variable for list $j$ shared by all $N$ copies.
The last two estimates in the proof of
Theorem~\ref{linearcopies} give
\begin{align*}
 H_{\nu'_j}(y_j)
 &\le N(U_j-G_j+W)+O_L(NS^3)
           +Ne\sum_\iota\omega_\iota\rho_\iota,\\
 H_\nu(y_j)-H_{\nu'_j}(y_j)
 &\le n_*(\zeta+e)\sum_\iota\omega_\iota\rho_\iota .
\end{align*}
Thus each return contributes at most $10NeP_*$, in addition
to the same allowance for approximating the copies.
The two different $\nu'_j$ have now disappeared.
In particular, separately for \(j=A,B\),
\[
 H_\nu(y_j)\le N(U_j-G_j)+NW+20NeP_*+O_L(NS^3).
\]
Here \(NS^3\le\beta\) and
\[
 NW+20NeP_*
 =Nk\sum_\iota\omega_\iota
   \left(\frac{\beta}{2T_1}
           +20\epsilon s_\iota^*\sqrt z\right).
\]
Since \(C_0\ge1\), this is \eqref{debit} for the same
two flags that enter \eqref{completedlower}.

For these very $y_A,y_B$ take $E=n_*e$. In
\eqref{completedlower} the distance term is at most
$(2E+E_0)r_\nu\le3NeP_*$. In \eqref{oneallowance}
the same bound follows from $E_0+8\delta_0\le n_*e$
for large $m$.

With $C,D_1,D_2$ as above set
\[
\begin{aligned}
 e_1&=\sum_{\mathcal P_1}\omega_\iota
 \left[N\sum_i\left(3\eta s_{i,\iota}
       +400m\log(\beta T_2)E_i/p\right)+\beta/T_2\right],\\
 e_2&=\sum_{\mathcal P_2}\omega_\iota a_2
       \left(kN/T_2+T_2^9/(2\rho)\right).
\end{aligned}
\]
Since $s_{i,\iota}=a_2$ on $\mathcal P_2$,
\eqref{cap} and \eqref{pair} give
$Q(Y_*)\le N(C+D_1+D_2)+e_1+e_2$.
Subtract $N(D_1+D_2)$ by \eqref{lowerdigit}.
Since $NS^3+T_2^{14}\le\beta$,
we obtain
\begin{equation}\label{bothreturns}
 \begin{split}
 N(G_A+G_B-C)
 &\le N(U+V+2W+43eP_*)+e_1+e_2+O_L(\beta),\\
 eP_*&=k\epsilon\sqrt z\,\mathcal M .
 \end{split}
\end{equation}
Indeed, writing $b_*=\sum_\iota\omega_\iota\rho_\iota$,
the full contribution of approximation and return is
\[
 2\big(Ne+n_*(\zeta+e)\big)b_*+(2n_*e+E_0)r_\nu
 \le 4Ne\cdot10P_*+3n_*e\cdot n_*P_*=43NeP_*.
\]
In particular the comparison
uses one $\mathcal M$ for both lists. Neither auxiliary
observation enters the cancellation of the digit terms.
\end{proof}

\begin{proposition}[Heights of polynomial constraints]\label{commonpolynomial}
In the word model of Proposition~\ref{crossmodel} the
estimates \eqref{evheight}, \eqref{uniformW},
\eqref{ordinaryevalcost}, \eqref{nodeledger},
\eqref{alljetcost} and Proposition~\ref{blockheight}
hold for finite integral word flags with the respective
node and range conditions there. The height in each is
\eqref{hregular}. For \eqref{alljetcost} the good
embeddings may be restricted after the flags are chosen.
\end{proposition}
\begin{proof}
All Taylor constraints are inverse images of products
of steps. Intersecting them gives $W_e$.

In the
representations of Proposition~\ref{exactvectors} this
is ordinary vector-valued interpolation. By
Lemma~\ref{vectorscalar} the scalar matrices give the
same containment tests on the original vectors after
extension. At the integral places use
Lemma~\ref{integralvectors} for intersections and
images, and \eqref{vectorsat} for saturation. By
\eqref{finitepreimage} each required saturated coefficient
space is again a word.

Apply \eqref{finitejetlength} to the interpolation over the
field, and separately to interpolation computed anew on the
reduced inputs when their nodes remain distinct. For the
reduction of an image over the field we use only the forward
integral image inclusion. At the fixed place first saturate the family of reduced
coefficient spaces and then evaluate it at $v$, giving
$H_v=(\overline{\mathcal B})_v$ as in Section~\ref{jets}.
We do not use the length bound for the integral images
in \eqref{loss}.

Use \eqref{commoncut} on the rectangular constraint map
and \eqref{fieldprojection} on its kernel. The local
drops are bounded by the component indices as in
\eqref{embedloss}, giving \eqref{uniformW}. At a node
apply the same cut to the two successive maps of
Lemma~\ref{nodeformula}, giving \eqref{nodeledger}.
The common subobjects in \eqref{threejets} now give
\eqref{alljetcost} with one majorant before the choice
of point or jet length. No sum of separate exceptional
sets over these choices is taken.

For Input~\ref{matrixheight} we can retain all sampled
primes in the estimate for the rectangular matrix itself.
In fact, write $V=\top^{\oplus e}\times C$ and
$\mathcal T_e(f,c)=M_e f-c$. Even at a collision keep
the Taylor conditions in separate factors of $C$. Since
the source ranks agree, the rank loss is
\[
 r\bigl(\ker(\overline{\mathcal T}_e|_{r_PV})\bigr)
       -r_L\bigl(\ker(\mathcal T_e|_V)\bigr).
\]
By \eqref{embedloss} its sum with weights $\log P$
is at most $d\mathcal L_L(\mathcal T_e,V)\le dB$.
This also applies to an augmented list, with its own $R,B$,
using the reversed coefficients for a node at infinity.
Only at distinct reductions do we interpret these kernels
as the constraints for the specialized interpolation.
There \eqref{specnorm} follows by summation of the rank
increments alone, with no evaluation at the added node.

For the ordinary evaluation use Lemma~\ref{archexpansion}
on multiplication by the vanishing linear form, with
the inverse norm bound of \eqref{leftinverseheight}.
In length $e-1>0$ the inverse there has at most $e^2$
entries of absolute value at most one, so $m_0=1/e$
suffices. At every finite place at least one end
coefficient is a unit by primitivity or monicity.
Hence the local index term is zero, and the loss
$r_L(V)\log e$ is absorbed by the stated error.

For the coefficient of $\log r$ in the evaluation bound use
$m_0=r/(2e)$ for multiplication by $X-r$ on $e-1$
coefficients, $e>1$, as in the proof of
Proposition~\ref{saturatedevaluationheight}. Monic division
is an integral left inverse, so this multiplication has
zero local index. For the evaluation map use instead
Proposition~\ref{twoprecisionuses} along \eqref{finitepieces}.
For the saturation $\mathcal A^{(e)}$ of $W_e$ put
$b_e=\operatorname{rk}\mathcal A^{(e)}_e$.
The evaluation index contributes at least
$\sum_{P\to (X+j)P}\Delta\operatorname{rk}\log(r+j)
\ge (b_e-d_e)\log r$ by Lemma~\ref{gainindexlemma}.
Subtracting this and the kernel contribution, the coefficient is
\[
 (e-1)\rho_e-d_{e-1}-(b_e-d_e)
 =e\rho_e-b_e=D(\mathcal A^{(e)}).
\]
For $e=1$ the kernel term is zero. Summing gives
\eqref{sumheight}, and the Taylor constraint bound and
\eqref{interenergy} give the claimed height bound.
Finally the second application of
Proposition~\ref{twoprecisionuses} gives the index term
of \eqref{relativeh}. Alternatively use the exact
finite depths in \eqref{relativefinite} and
\eqref{bandinverseorder}. Use \eqref{commoncut} for $B$
and \eqref{fieldprojection} for $P$ there.

This supplies
\eqref{bandupper}, while the bisections in
\eqref{bandlower} use only \eqref{fieldprojection}.
Alternatively Corollary~\ref{bandentropy} gives the
stronger bound with logarithmic dependence on $m$.
This uses the same height and bypasses the comparison
of the two indices for $B$ and $P$ in \eqref{relativeh}.
The auxiliary chain in \eqref{sandwichsteps} enters
only by inclusions and ranks. In particular none of
these estimates requires passage to a limit of heights.
\end{proof}

\subsection{The two height bounds and the finite prime sum}
\sectionopening{In this subsection, we combine the two height bounds to deduce the finite prime sum estimate of Proposition~\ref{gridtofinite}.}

\begin{lemma}[Finite word flags in the height estimates]\label{finitecostflags}
In the constructions of Sections~\ref{proveoperations},
\ref{iteratecost} and \ref{sharpfinish}, starting with
zero and the signed observations of
Proposition~\ref{commonranks}, every flag to which a
polynomial height inequality is applied can be taken
with finitely many steps, all words.
\end{lemma}
\begin{proof}
For an observation first clip the weights as in
\eqref{nearflag}. With mesh $\eta$ and $0<u<1$ put
$q_u(t)=\eta\lfloor t/\eta+u\rfloor$.

For a clipped
flag $A$ the step of $q_u(A)$ at $j\eta$ is
$A((j-u)\eta)$. For a finite word flag
\[
 \int_0^1 H(q_u(A))\,du
 =\eta\sum_{j\in\Z}\int_0^1 h_L(A((j-u)\eta))\,du
 =\int_{\R}h_L(A(t))\,dt .
\]
For a finite word flag the integrand is a step function.
For an observation it suffices instead to integrate
the measurable majorant $b(r(A(t)))$ of the step
height. Thus in the latter case use the same formula
with this majorant on both sides, without requiring
measurability of the chosen height on an infinite chain.

There is a shift with height bound at most the respective
bound. Every sampled step of an observation belongs to
the designated system. All distances to the unrounded
clipped flag are at most $\eta$ before centering. The
rounding choice precedes the permutations in
\eqref{clipsharp}, which preserve the height bound.

Clipping, constant translation, positive scaling and
centering preserve the finite list of steps up to
omissions and the two extreme steps. A midpoint or
sum uses only the finite joins of intersections in
\eqref{gridflag}. In particular the conditional
averages for discarding a group use finitely many
such joins, since the copy count is a power of two.

Changing the input by a permutation takes a word to
a word after a common finite refinement. For the
polynomial operation use \eqref{finitepreimage} and
\eqref{finitejetlength}. In the paired observation
construction the coordinates can be taken to be
$l_v=X-a_vZ$, $m_v=Z$ since the sampled $a_v$ are
integral and nonzero. They have determinant one and
house at most $Y^2$ in the notation of
Section~\ref{pairedobservations}, with homogeneous
variables $X,Z$. Thus the block bound applies to
these actual coordinates.

Induct on the finite sequence of operations at fixed
precision. The initial pair is zero. Each update uses
rounded observations, one finite interpolation and
the midpoint with a permutation of the result.
The subsequent changes of modulus and the iteration
starting at \eqref{tentbase} use only the same operations
and finite groupings. The projections of residue targets
in \eqref{splitidentity} enter distance comparisons only.
In particular they are never substituted as coefficient
steps in the rational interpolation.
\end{proof}

\proofstep{The height bound for a prescribed rounding shift}
We next estimate the height uniformly in the rounding
shift. For a signed observation $X$ with
weight law $N(0,\sigma^2)$ take any $\delta>0$, $\theta\in\R$
and $a\ge0$. Round down to $\theta+\delta\Z$, then clip
to $[-a,a]$, obtaining $Y$. Thus at $-a<t\le a$,
\[
       Y(t)=X\left(\theta+\delta\left\lceil
                       \frac{t-\theta}{\delta}\right\rceil\right)
\]
and the other steps are full or zero. These are finitely
many word steps. With $\Phi,\phi$ the standard normal
distribution function and density, put
\[
 c_G=\int_\R b(\Phi(s))\dd s <\frac{\pi}{\sqrt3}.
\]

The strict inequality follows from Lemma~\ref{quantileentropy}
since the normal law is not logistic. In either the
rational model or any extension with \eqref{hregular},
\begin{equation}\label{shiftedobsprice}
 H(Y)\le \min\left\{2a\log 2,\quad c_G\sigma+
      \min\left(\delta\log 2,\frac{c_G\delta^2}{8\sigma}\right)
                                             \right\}
                    \qquad(\sigma>0).
\end{equation}
At $\sigma=0$ the height vanishes. In particular
$H(Y)\le 2(\sigma+\delta)$.

Indeed for a weight $V$ set $\mathcal B(V)=\int b(F_V(t))\dd t$
using its distribution function. The step allowance gives
$H(Y)\le\mathcal B(Y)$, since changing the endpoint convention
affects only atoms. Clipping restricts this integral to
$[-a,a]$. Write $Q$ for the quantile of $X$ and
$q(v)=\theta+\delta\lfloor(v-\theta)/\delta\rfloor$.
Then $q(Q)$ is the rounded quantile almost everywhere,
so \eqref{logitbound} gives
\[
 \mathcal B(q(X))-\mathcal B(X)
 =\int_0^1(q(Q(u))-Q(u))\log\frac u{1-u}\dd u
 \le\delta\int_0^{1/2}\log\frac{1-u}u\dd u=\delta\log2 .
\]
This last bound applies to any square-integrable law.
It also gives $c_G\sigma+\delta\log 2$ for the opposite
order of clipping and rounding.

For the finer error set $g(s)=b(\Phi(s))$ and
$L(s)=\log(\Phi(s)/(1-\Phi(s)))$. Then
\[
 \begin{aligned}
 g''(s)&=s\phi(s)L(s)-\frac{\phi(s)^2}{\Phi(s)(1-\Phi(s))},\\
 \int_\R s\phi(s)L(s)\dd s
   &=c_G=\int_\R\frac{\phi(s)^2}{\Phi(s)(1-\Phi(s))}\dd s .
 \end{aligned}
\]
The first integral is \eqref{logitbound} before applying
Cauchy--Schwarz. Integrate by parts with $-\phi'=s\phi$
for the second. The boundary terms vanish since
$1-\Phi(s)\ge\phi(s+1)$ for $s\ge0$ by integrating over
$[s,s+1]$, and likewise at the other end. Both terms
of the difference are nonnegative.

Put $h=\delta/\sigma$ and $s_j=(\theta+j\delta)/\sigma$.
The rounded entropy integral is $\delta\sum_j g(s_j)$.
On $[s_j,s_{j+1}]$ the trapezoidal sum minus the integral
of $g$ equals
\[
  \int_{s_j}^{s_{j+1}}\frac{(s-s_j)(s_{j+1}-s)}2\,g''(s)\dd s.
\]
The multiplier lies in $[0,h^2/8]$, so the sum of
the errors has absolute value at most $c_Gh^2/8$.
Multiplication by $\sigma$ proves \eqref{shiftedobsprice}.
In the scalar majorant the coefficient $c_G$ is forced
as $\delta\to0$ and $a\to\infty$. Indeed, the quantile after
rounding and clipping differs from $Q$ in $L^2(0,1)$ by at most
$\delta+\|(|Q|-a)_+\|_2$. Thus \eqref{logitbound} gives
convergence of the entropy integral in the joint limit.
The coefficient
$\log 2$ of the linear error is forced as
$\sigma\downarrow0$ with $\theta=0$, $a\ge\delta$ and
$\delta$ fixed, since the entire interval $(-\delta,0]$
uses the median step. These sharpness assertions concern
the entropy majorant alone.

\begin{proposition}[One height and one prime sample]\label{samecosts}
Use Proposition~\ref{crossmodel} under Input~\ref{crossing}
and the structural hypotheses of
Propositions~\ref{commonscalar} and \ref{commonarrays}.

Take the scales of Section~\ref{powercheck} and the individual
grids of Sections~\ref{singlearray} and~\ref{finalsizes}.
In particular every nonempty interval used below satisfies
$\beta\le x<y\le\beta D^2$, where $D=T'$.
Fix the automorphism and the cluster of Proposition~\ref{cluster},
including one place above each sample prime.
Then \eqref{roughrect} on the
individual grids and Input~\ref{threecost} on the
grouped weight functions use the same choice of height and
prime sample.
\end{proposition}
\begin{proof}
We check the order of the constructions. The word
height is fixed by Proposition~\ref{commonfield}.

By Lemma~\ref{finitecostflags} the integral inputs
throughout are available in the domain of
Proposition~\ref{commonpolynomial}.
For each of the precisions below, use $S'$ to denote
the parameter called $S$ in Proposition~\ref{iterationcost}.
This section uses three values:
\[
\begin{array}{c|c|c}
 \text{application}& S' & \text{depth in the iteration}\\ \hline
 \text{inner arrays and initial tent}&m^{40c}&2m,\ 13\\
 \text{rectangles for }B_i^0 &(m^{40})^{24}&n'\\
 \text{rectangles for }J_a(X)&(D^{500})^{24}&n'
\end{array}
\]
The two values of $n'$ refer to the construction after
\eqref{rectapprox} with $T=m^{40},D^{500}$ respectively.

The assumptions on $Y,\zeta,\Lambda$ concern one
cluster throughout. Indeed $(S')^{400}\le D^{4800000}$
by Section~\ref{powercheck}, and in the last two lines
\[
 \lambda_i\ll Ny(S')^{60},\qquad
 N\ll T^3,\quad n'\ll T^6,\quad
 \log Q_1,\ n'\log(2Y)\le T^{12}.
\]
The first line has $\lambda=\lambda_l$ or $8x_j$,
bounded by fixed multiples of $mw+a$. Its moduli
have logarithms $O(m\ell^2)$, including the initial
modulus $Q_2$ of Section~\ref{sharpfinish}. The exponents
needed to dominate these sizes are fixed before $a_0$.

\proofstep{One bound for the numbers of nodes}
Here and below $D=T'$ of Section~\ref{scales}. For the
individual grids the final modulus $q$ may be only
$16Y^nD^{250000}$. At $P\in\mathcal S$ we have
\[
 P^n\le Y^n\exp(nD^{-c_*})\le 2Y^n,
 \qquad q\ge 8P^n(D^{500})^{500}.
\]
This is used only for the last lowering, after projection
to $n$ digits. At depth $n'$ retain the full factor
$(2Y)^{n'}$ in $Q_0,Q_1$ of Section~\ref{rectprofiles}.
For the last two lines write $T_0=m^{40}$ or $D^{500}$,
so $S'=T_0^{24}$. In both cases
\[
 j\le n\le D,\qquad \beta\le x<y\le\beta D^2,\qquad x\ge T_0^{4000}.
\]
In particular
\[
 N=(4j+2)^3\le216\min(D,T_0)^3,\qquad
 8Ny(S')^{60}/x\le k\le11Ny(S')^{60}/x.
\]
Thus
\[
 t_U\ge 2x/(11N(S')^{60})\ge(S')^{60},\qquad t_H=4Nt_U,\qquad t_L\ge x.
\]
Also $\max_i\lambda_i\le22Ny(S')^{60}$.

In the first line $k_0\le D$, $m^{40c}\le D$ and
$a\le\beta D$. In the tent construction $j_0/2\le x_j\le a$,
$k'=\lceil(S')^{60}\rceil$ and $t=8x_j/k'\ge4(S')^{61}$
since $x_j\ge(S')^{121}$. The depth is $13=2\cdot4+5$.
For the inner arrays use $k_0$ and $t=\lambda_l/k_0$.
Here $\lambda_l\gg w$ and $\beta\ge(vS'k_0)^{2c}$
give $t\ge(S')^{60}$. Since $l\le\lfloor m/4\rfloor-1$,
\[
 2(l+5)+5\le 2\lfloor m/4\rfloor+13\le 2m
\]
for large $m$. In the two rectangle constructions the
auxiliary depth is $n'=\max(n,2B+5)$ before projection.
Consequently in all three lines, for $m$ sufficiently large,
\begin{equation}\label{uniformnodes}
 \begin{gathered}
 S'\le D^{12000},\qquad (S')^{60}\le k\le D^{720006},
 \qquad 1+\lambda\le\beta D^{720006}\le\beta^2,\\
 \lambda^3\le\beta^6\le\mathcal G,\qquad
 (S')^{400}(1+\lambda)^2\le\beta^5\le Y^{1/d}.
 \end{gathered}
\end{equation}
Indeed
\[
 D^{4800000}\le\beta,\qquad Y^{1/d}\ge\mathcal G^{1000}.
\]
For the inner arrays $N_l\ll m^2\log m$ and
$\log Q_*^+\ll m\ell^2$, and for the tent $N=1$ and
$\log Q_2=O(\ell)$ since $\log b_2=O(\ell)$.
For the rectangles $N,n',\log Q_1,n'\log(2Y)\le
T_0^{12}=\sqrt{S'}$ eventually. Thus all three lines
satisfy the square-root bounds of
Proposition~\ref{iterationcost}. They also have
\[
 \mathcal G\ge(S')^{50},\qquad \Lambda\ge\mathcal G^{1000},\qquad \zeta=D^{-c_*}\le(S')^{-400}.
\]
Take $L_0=\max\{2,\log\mathcal G,\log(2Y),\log S'\}$.
For fixed $L,B$ this is $O_{L,B}(\log S')$ and is at
most $(S')^{1/4}$ for all sufficiently large $m$.
In particular, with $s=S'$,
\[
 \sigma L_0\ll_L s^{1/2},\qquad
 N\lambda(1+\log q_0)L_0^5
 \ll_L s^{9/4}\mathcal G^{1/3}=o(\mathcal G).
\]
Here $\sigma^2=2d\log D_{\rm box}+2\ll_L\sqrt s$.
The threshold in these estimates may depend on $B$.

At any such precision, use \eqref{samplefix},
\eqref{splitidentity} and the cancellation in
Section~\ref{boxsplitres} for the splitting operation of
Section~\ref{proveoperations}. In the residue model one
can use Theorem~\ref{exactsplit} directly with
$r=1$, $c_i=\theta$ and $g_i=S'$ before changing
back to the two full boxes. Use \eqref{sampletransport}
for the positive observations and the transported
opposites.

In particular the order is to fix all
couplings, choose the finite group in Section~\ref{oneopposite},
then sample the nodes and the group elements. At each
prime the two possible observations in a pair use
the same group element.

For the unpaired observations
use the total variation bound in
Proposition~\ref{finitepaired}. The product of the
full fibre groups in Section~\ref{oneopposite} gives
\eqref{pairedrate} on this probability space.
In particular, with $H'=\lfloor Y^{1/d}(S')^{-200}\rfloor$,
\[
 k\rho(1+\lambda)\le
 \frac{k(1+\lambda)}{H'}
 \le 2(S')^{-200}\frac{k}{1+\lambda}
 \le 2(S')^{-200}.
\]
The excluded directions can be chosen outside the
support except possibly for zero. Proposition~\ref{iterationcost}
selects one list over the field for each update.
The list may depend on the entire weighted sample and its local
tests. Once selected it defines one flag over the field. We reduce
this same flag at all the chosen places and compare with arbitrary
admissible residues only after its construction.

\proofstep{Distinctness at all the primes}
In fact the list at each update can be chosen to have
distinct nonzero reductions at \emph{every} prime of
$\mathcal S$. Write the nodes as
\[
 a_i=m_0h_i+\epsilon_i H_0,\qquad \epsilon_i\in\{0,1\}.
\]
In the fixed integral basis let $z_i$ be the first
coordinate of $h_i$. Choose
\[
 U=\lceil C_L\zeta Y^{1/d}\rceil
\]
to dominate all the coordinates of every $u_p$ in absolute
value.

On the original law of the independent samples require
the event
\[
 \mathcal D=\{ U<z_i\le H'-U\ \text{for all }i,\quad
                    |z_i-z_j|>2U\ \text{for }i\ne j\}.
\]
Since $\zeta=D^{-c_*}$ and $\zeta Y^{1/d}\ge1$,
\begin{align}
 \Pr(\mathcal D^c)
 &\le \frac{2kU+\binom{k}{2}(4U+1)}{H'}
 \ll_L k^2\zeta(S')^{200}\notag\\
 &\le D^{2\cdot720006+200\cdot12000-c_*}
 \le D^{-1159988}=o((S')^{-56}).\label{allnodeseparation}
\end{align}
For the pair term fix $z_i$ and count the possible $z_j$.
At $\mathfrak P$ above $p$ the node $a_i$ is congruent to
$m_0(h_i-\epsilon_i u_p)$.

On $\mathcal D$ the vectors
$h_i-\epsilon_i u_p$ have positive, pairwise distinct
first coordinates. Their coordinates are $O_L(H')$.
Each vector and each pairwise difference therefore has
nonzero absolute norm $\ll_L (H')^d<p$. As $p\nmid m_0$
and $\bar B_p$ is a unit, the normalized nodes are
distinct and nonzero. Set aside zero and the unused
directions as above.

In particular at this component
all $b_{vw}$ in \eqref{bandinverseorder} vanish for
the polynomial matrix of the update. The index $J_p^{\rm rel}$
in \eqref{relativefinite} has zero contribution from
this component. Other components above the same
rational prime are still included in the height.

To keep the error estimate, fix the preceding iterate
and average on the original law, including the group
elements. Write $\mathcal A_p$ for the event in
Proposition~\ref{finitepaired} at $p$. Since
$\mathcal D\subseteq\mathcal A_p$ for every $p$, the
conditional mean on $\mathcal D$ of
\[
 \sum_{p\in\mathcal S}\frac{\log p}{\Lambda}
   \operatorname{dist}\big(\lambda^{-1}W_o^{\rm loc}(p),
                                   Z_o(A,C)\big)^2
\]
is $\ll_L(S')^{-56}/\Pr(\mathcal D)$ by
\eqref{pairedrate} and evaluation. Choose a list attaining
at most this mean. Independence was used before conditioning.
The next update starts with the original law and the
same prime weights. Thus the choice requires no deletion
of primes even when the depth changes. The bounds for
reduction of the interpolant and for rounding still apply
in mean over this fixed sample.

\proofstep{A coupling preserved by the interchange}
We give the details of a choice that works throughout
one iteration of $N$ steps. Write $D_{\rm box}=YN'$
for the side length in Section~\ref{pairedobservations},
and $b_p=\bar B_p\bar H_0^{-1}$ modulo $p^n$.
Use $B_p=(H_0+m_0u_p)/p$ in the chosen completion
$L_{\mathfrak P}=\Q_p$ and reduce it to the required precision.
It is a unit by Proposition~\ref{cluster}. Conditional
on a class modulo $\mathfrak a$, write each representative
as $R+YJ$, with $R$ uniform in the class in $\mathcal B_Y$
and $J$ independent uniform in $\mathcal B_{N'}$.
For $W$ and $W'$ use independent copies of these data
in the same class.

At each $p$ choose a coordinate of
$J$ with unit coefficient after reduction. On its first
$p^n\lfloor N'/p^n\rfloor$ values take the actual residue,
and on the rest an independent uniform residue. Apply
this same rule to both representatives, using independent
extra coordinates for the two and for the different $p$.

Call the results $X_p,X'_p$. Each is uniform conditionally
on the class, even after fixing its $R$ and its other
coordinates of $J$. The two are independent given the
class. Thus
\begin{equation}\label{swappair}
 \begin{gathered}
 E_p=X_p,\qquad F_p=b_p(X'_p-X_p),\\
 (E_p,F_p)\ \longmapsto\
            (E_p+b_p^{-1}F_p,-F_p)
 \end{gathered}
\end{equation}
gives independent uniform inputs and their exact
transformation on interchanging the two representatives
with their extra coordinates.

The probability of a
disagreement with the two desired residues is at most
$2p^n/N'\le 2(2Y)^{-6}(S')^{-20}=O((S')^{-200})$.
Use this pair in the redistribution following
\eqref{injectionbox}. Indeed it has the required product
law, and the union bound with the error for the matched
part gives the same order of disagreement. Number the
additional conditional tables by independent uniform
coordinates and leave these coordinates unchanged under
the interchange. Only the action on the pair in
\eqref{swappair} is required.

This extension of the interchange suffices when only the pair
in \eqref{swappair} is prescribed. For equivariance of all the
records we use instead the extension below, which has exactly
the same action on this pair. In either construction form the
full fibre group after adjoining the auxiliary coordinates.

\proofstep{One agreement set for all the tables}
In fact one can keep \eqref{swappair} and make the
agreements in \eqref{injectionbox} hold on a single
subset of $\mathcal I$ for every $p\in\mathcal S$ and
every $h$ at this precision. We give the construction,
which also allows the two indices to be interchanged.
Use $D_{\rm box}=YN'$ as above and write $\mathcal H$ for the original parameter box.
For each $p$ use the tables indexed by
\[
  \mathcal H_p=\mathcal H\cup(-\mathcal H-u_p),
  \qquad (p,h)\longmapsto(p,-h-u_p).
\]
This is an involution of the disjoint union of the indexed
sets. The coordinates of both $h$ and $h+u_p$ are
$O_L(H')$ on $\mathcal H_p$, uniformly in $p$.

For a sufficiently large field constant $c$ put
\begin{equation}\label{oneinterior}
 \begin{aligned}
 b&=\lceil cD_{\rm box}(S')^{-200}\rceil,\\
 \mathcal I_0&=\{(W,W')\in\mathcal I:
      b\le W_i,W'_i<D_{\rm box}-b\text{ for every }i\},\\
 \Pr(\mathcal I\setminus\mathcal I_0)
     &\le4d b/D_{\rm box}\ll_L(S')^{-200}.
 \end{aligned}
\end{equation}
Only the two uniform marginals are used here.
Both displacements $L_0-W,L_1-W'$ have coordinates
bounded by $b/2$ by the bound on $Z$ in
Section~\ref{pairedobservations}. Also
\[
 Yp^n,\ p^{n+1}\le (2Y)^{n+1}\le b/2
\]
by the choice of $N'$ and $Y$.

Thus every coordinate
of $J$ in $W=R+YJ$ lies in a complete period of the
rule defining $X_p$, and similarly for $W'$. Hence on
$\mathcal I_0$ both residues in \eqref{swappair} are
the actual ones simultaneously at all the primes.

For each $p$ shorten the side of $\mathcal B_{D_{\rm box}}$
in a unit coordinate to
$p^{n+1}\lfloor D_{\rm box}/p^{n+1}\rfloor$.
Both $L_0,L_1$ belong to this smaller box on
$\mathcal I_0$, at every parameter considered above.
Each fibre modulo $p^{n+1}$ there has size
\[
 D_{\rm box}^{d-1}\lfloor D_{\rm box}/p^{n+1}\rfloor
       \le r_0=\lfloor D_{\rm box}^d/p^{n+1}\rfloor .
\]
Use the same injective numbering into $1,\ldots,r_0$
on both sheets, fixed on each fibre before choosing $h$.
With $U=\overline{L_0}$ and $R_j$ the number of $L_j$,
we obtain, on this one set, injections
\[
 I\longmapsto (U,F_p,R_0,R_1),\qquad
 L_j\longmapsto (U+jpF_p,R_j).
\]
For the first, read both integral observations and
recover $W'-W$ from $L_1-L_0$, then $W$.

We must complete each table without changing any of
the pairs already chosen. Write $\pi_h$ for the map
from its $M=p^{2n+1}r_0^2$ records to the pair
$(U-\tilde v F\bmod p^n,F)$. Give a record $r$ mass
$c_h(r)=1/|\mathcal I|$ if used on $\mathcal I_0$
and zero otherwise. Since $M\le|\mathcal I|$, for
every fixed pair $z$ we have
\begin{equation}\label{residualtable}
 \begin{aligned}
 d_h(r)&=M^{-1}-c_h(r)\ge0,\\
 \sum_{\pi_h r=z}d_h(r)
   &=p^{-2n}-\Pr(\mathcal I_0,\ (E_p,F_p)=z)\\
   &=\Pr(\mathcal I\setminus\mathcal I_0,\ (E_p,F_p)=z)
      =:\eta_p(z).
 \end{aligned}
\end{equation}
Indeed $\pi_h$ has equal fibres and on $\mathcal I_0$
the record projects to the prescribed pair.

On the
complement with pair $z$ choose $r$ in its fibre with
probability $d_h(r)/\eta_p(z)$. A zero denominator
requires no choice and all the deficits there vanish.
Each record now has mass $1/M$. Make these choices
independently conditional on the old experiment over
all $p,h$. Adjoin an independent last digit to $F_p$
to obtain $V$. At each $p,h$ the four coordinates
$U,V,R_0,R_1$ have the required product law.
In particular no union bound over $p$ or $h$ occurs.

Finally interchange the representatives and send $h$
to $h^*$. Then $Z$ changes sign and the two integral
observations are exchanged. The corresponding map on
records is
\begin{equation}\label{sheetinvolution}
 (U,F,R_0,R_1)\longmapsto(U+pF,-F,R_1,R_0).
\end{equation}
It induces \eqref{swappair} since
$p+\tilde v(h^*)+\tilde v(h)=b_p^{-1}\bmod p^n$.
The set $\mathcal I_0$ is invariant, so the used masses
and hence all the conditional laws in \eqref{residualtable}
correspond under this involution. Use $V\mapsto -V$
on the completed digit. The product of the conditional
laws is preserved even at a fixed parameter $h=h^*$.

Here is an explicit permutation of a uniform extension.
Let $\omega$ include the representatives and all the
coordinates used to form the pairs \eqref{swappair}, and
let $\sigma$ exchange the two lists of these data. Let
$\tau$ act on the tuple of records by $h\leftrightarrow h^*$
at each $p$ and \eqref{sheetinvolution} on the corresponding
entries. Thus $\sigma^2=\tau^2=1$. Write $\mu_\omega$
for the conditional product law of the records. The
calculation above gives
\[
           \mu_{\sigma\omega}(\tau r)=\mu_\omega(r)
\]
for every full tuple $r$, including those of mass zero.

Choose independent uniform indices $l$ to realize this
law by $R(\omega,l)$, clearing the finitely many
denominators. Adjoin one independent fair bit $e$
for the whole tuple. Put
\[
 \begin{aligned}
 \widetilde R(\omega,l,e)&=
 \begin{cases}
   R(\omega,l),&e=0,\\
   \tau R(\sigma\omega,l),&e=1,
 \end{cases}
 &
 \iota(\omega,l,e)&=(\sigma\omega,l,1-e).
 \end{aligned}
\]
Then
\[
 \iota^2=1,\qquad \widetilde R\circ\iota=\tau\widetilde R.
\]

For fixed $\omega$ and either bit the law is $\mu_\omega$,
since for $e=1$ the fraction of indices giving $r$ is
$\mu_{\sigma\omega}(\tau r)$. Hence all the projections
to the old pairs agree exactly and the prescribed records
on $\mathcal I_0$ are unchanged. This construction also
covers $h=h^*$ and fixed points of $\sigma$.
For the last digit use the representative $a(F_p)$
in $(-p^n/2,p^n/2)$. All the primes here are odd.
With $d_p$ independent uniform modulo $p$, take
\[
 V=a(F_p)+p^n d_p\bmod p^{n+1},\qquad d_p\longmapsto-d_p .
\]

As $a(-F_p)=-a(F_p)$ this sends $V$ to $-V$.
In the product $T=(I,K)$ of Section~\ref{oneopposite}
the resulting interchange has the form
$(i,k)\mapsto(s i,u k)$. Indeed $s$ exchanges $W,W'$,
and $u$ exchanges their auxiliary residue coordinates,
fixes $l$, flips $e$ and negates the last digits.
Extend it by the identity on all fresh copies. In
particular $[K]\boxplus[T]^-$ is fixed, and for
$g=(g_i)_i$ in the full fibre group the conjugate acts
on fibre $i$ by $u g_{s^{-1} i}u^{-1}$.

This permutes
the uniform choices of $g$. An individual $g$ need
not be fixed.
This permutation can be chosen before the group in
Section~\ref{oneopposite}. The probabilities above
concern the full experiment, without conditioning the
iteration on $\mathcal I_0$.

In the old target the two weight functions agree.
Apply \eqref{arrayshear} with $\lambda=0$ and
$r=b_p^{-1}$ to $E_p,F_p$, then use unit invariance
on the second coordinate. Thus \eqref{swappair}
preserves the old target. For the new target, apply
\eqref{pairmid} to $E_p,b_p^{-1}F_p$. When the second
component is to be discarded, keep $W$ and all its
extra coordinates and sample the second representative
repeatedly in the common class. Given what was kept,
the $X'_{p,i}$ at fixed $p$ are independent uniforms.
Translation by $-X_p$ followed by multiplication by
$b_p$ preserves this product law. Thus the $F_{p,i}$
are independent of the retained residue and of one
another, as required in Section~\ref{proveoperations}.

\proofstep{One error bound for all the iterates}
For $\|v\|_{2,\mathcal S}^2=\sum_{p\in\mathcal S}
(\log p)v(p)^2/\Lambda$, let $f_i(p)$ be the distance
at the fixed pair \eqref{swappair} after $i$ updates,
including the midpoint, with $f_0=0$. We claim
\begin{equation}\label{alliterateerror}
 \left\|\max_{0\le i\le N} f_i\right\|_{2,\mathcal S}
                      \ll_L N(S')^{-28}.
\end{equation}
In this estimate the choice of the list at an update
may depend on all earlier ones.

Write $a_i(p)$ for
the local distance in the conditional mean above and
$c_i(p)=d(r_pF_o,F_o^p)/\lambda$ in the notation of
Proposition~\ref{iterationcost}. For the selected list,
\[
 \|a_i\|_{2,\mathcal S}\ll_L(S')^{-28},\qquad
 \|c_i\|_{2,\mathcal S}^2\ll_L(S')^3\mathcal G/\Lambda
\]
by \eqref{pairedrate} and the band estimate in that
proof. All primes have distinct reductions of the nodes
and zero.

To justify the use of $B_*\le\mathcal G$ independently of
the distance estimate, put $s=S'$, $A=\lambda(1+\log q_0)L_0^5$.
Write $h_i$ for the height after the $i$th midpoint and clipping,
with $h_0=0$. For every permitted list the two additions and
translated rounding give $\sum_j H(z_j)\le\lambda(h_i+O_L(s^4))$.
With $\rho_0=\lceil t(2R_0+4)+1\rceil$ and reference flag $ty$,
\eqref{nearflag} and \eqref{blockcor} give
\[
 \begin{aligned}
 \lambda^{-1} H(F_o)
 &\le h_i+O_L\big(s^4+\lambda(\rho_0/t)^2\log(2Y^2)
       +(s^3+4\rho_0/t)\log(24k\rho_0)\big)\\
 &\le h_i+O_L(A),
 \end{aligned}
\]
since $\rho_0/t\ll_L\sigma L_0$ and $\sigma^2\ll_L1+\log q_0$.
Clipping, centering and translated rounding preserve this upper
bound. The resulting endpoint and its permuted copy have equal
heights and ranges at most $2s^3$. By \eqref{meshadd} the
height of their midpoint exceeds that of one endpoint by at most
$O_L(s^3\log s)$. Thus
\[
 h_{i+1}\le h_i+C_L A,\qquad
 \max_{i\le N}h_i\le C_L N A\ll_L s^{9/4}\mathcal G^{1/3}
 =o(\mathcal G).
\]
This proves the required bound at each step by induction.

At a fixed step write $Y$ for the
preceding flag rounded at mesh $\mathcal G^{-3}$ and $A_j,B_j$ for the rounded,
clipped observations $[L_j],\theta O_j$ of
\eqref{nearflag}, all recentered. Form the two sums
in the order of \eqref{sampledatum}. Put
\[
 e_j(p)=\sqrt{D_p(Y,A_j)}
       +\sqrt{D_p(Y\boxplus A_j,B_j)},\qquad
 \bar e_i(p)=\frac1k\sum_{j=1}^k e_j(p).
\]
The ranges of these inputs and of $Y\boxplus A_j$
are $O_L(s^3)$ since $\log\mathcal G\ll\log s$.
Their heights are $O_L(\mathcal G)$ by \eqref{meshadd}
and $B_*\le\mathcal G$. Hence \eqref{directloss} gives
\[
 \|\bar e_i\|_{2,\mathcal S}^2
 \le\frac1k\sum_j\|e_j\|_{2,\mathcal S}^2
 \ll_L s^3\mathcal G/\Lambda .
\]
For each $p$ the reduction error of the two sums is
at most $e_j(p)$ by \eqref{sumred} and contraction.
The clipping and mesh errors for the observations
are $O_L(\mathcal G^{-2})$ at every prime by
\eqref{sampletransport} and the Gaussian tail estimate preceding \eqref{nearflag}. Thus the distance of the
reduction of $z_j$ from the actual local datum is at most
\[
 t(f_{i-1}(p)+e_j(p))+O_L(t\mathcal G^{-2}+1).
\]
Apply Proposition~\ref{intervar} and divide by $\lambda=kt$.
After centering and clipping, the error before the
midpoint is bounded by
\[
 f_{i-1}(p)+a_i(p)+c_i(p)+\bar e_i(p)
       +O_L(\mathcal G^{-2}+1/t+s^{-98}).
\]
This inequality holds for every prime of the sample.
Round this endpoint once at mesh $s^{-32}$ with a
shift not increasing height and recenter it. This changes the distance by $O(s^{-32})$. Use its
permuted copy for the other endpoint. By \eqref{swappair}
the two distances to the respective targets agree.
By \eqref{meshadd} the midpoint counts the height once
with an additional $O_L(s^3\log s)$. Its reduction
error has squared norm $O_L(s^3\mathcal G/\Lambda)$
by \eqref{directloss} and \eqref{sumred}.
By convexity, \eqref{pairmid} and clipping again,
\[
 f_i\le f_{i-1}+g_i,\qquad g_i\ge0,\qquad
 \|g_i\|_{2,\mathcal S}\ll_L
 s^{-28}+\sqrt{s^3\mathcal G/\Lambda}\ll_L s^{-28}.
\]

Take the norm of $\sum_{i=1}^N g_i$ to obtain
\eqref{alliterateerror}. At this point we need only the fixed pair \eqref{swappair}.
In the unscaled coordinates let $E'_p,F'_p$ be any product
uniform pair agreeing with the prescribed reductions of
$W,W'-W$, respectively, up to probability $s^{-20}$ in
each coordinate. The pair $E_p,b_p^{-1}F_p$ has disagreement
at most $2p^n/N'$ with these prescribed reductions. Hence
the two pairs disagree in each coordinate with probability
at most $s^{-20}+2p^n/N'$. The entropy argument of
\eqref{couplingcharge} and invariance under the unit $b_p$
give an additional distance $O_L(s^{-17/2})$, uniformly
in the stage. This argument uses no box law for $W'-W$.
We apply the definition of $\mathcal C$ to a full uniform
box only after retaining the first component. Thus the maximum in
\eqref{alliterateerror} plus $O_L((S')^{-7})$ is a
single majorant for all the tuples and stages before
discarding the second component. Its first moment is
$O_L(N(S')^{-28}+(S')^{-7})$. No independence of
errors at successive stages is used.
For the subsequent second-moment comparison we retain
\eqref{alliterateerror} at the fixed pair itself. The larger
$O_L((S')^{-7})$ allowance applies only to the preceding
first-moment assertion. All comparisons of another residue pair
are made on a common refinement preserving the joint law of
the rational word and every shared coordinate.

\proofstep{One list chosen before the iteration}
In fact \eqref{alliterateerror} holds with a single
list of nodes, observations and group elements used
at all $N$ steps. We give a simultaneous version.
Fix the field, automorphism, sample and couplings.
Use $R$ applications with the same $S',n,q_0,k$
and hence the same parameter box and group. Allow
the subtraction, $t$ and the number $N_r\ge1$ of
updates to depend on $1\le r\le R$. Impose the
preceding size conditions on each application.

Let $\xi$ denote the list of $k$ draws with its
original law. Write $a_{ri}(p,\xi)$ for the local
distance at step $i$ defined above using the exact
preceding weight function of application $r$. On $\mathcal D$
all these distances are defined. In particular their
definition involves neither the preceding rational
approximant nor its reduction. The weight functions are
given by the recurrence of Lemma~\ref{iteration}
before sampling.

Thus for each $r,i$ we may apply
\eqref{pairedrate} on the original law, restrict
to $\mathcal D$ and sum over the fixed primes.
It follows that
\begin{equation}\label{onelistcost}
 \mathbb E\left[
   \sum_{r=1}^R\frac1{N_r}\sum_{i=1}^{N_r}
              \|a_{ri}(\cdot,\xi)\|_{2,\mathcal S}^2
                   \ \middle|\ \mathcal D\right]
 \ll_L \frac{R(S')^{-56}}{\Pr(\mathcal D)} .
\end{equation}
Fix one list attaining at most this mean.

By
\eqref{allnodeseparation}, $\Pr(\mathcal D)\ge1/2$
eventually. For every $r$ we then have
\[
 \left\|\sum_{i=1}^{N_r} a_{ri}(\cdot,\xi)\right\|_{2,\mathcal S}^2
 \le N_r\sum_{i=1}^{N_r}
                    \|a_{ri}(\cdot,\xi)\|_{2,\mathcal S}^2
 \ll_L R N_r^2(S')^{-56}.
\]
This uses Cauchy at each prime. A simultaneous
bound by the separate means at each step would
not follow. For example two losses $(0,2)$ and
$(2,0)$ on two equiprobable lists both have mean
one and no list makes both at most one.

With $\xi$ fixed construct the rational approximants
in order. The height estimates are deterministic.
At each step \eqref{nearflag} applies to the actual
preceding flag and this fixed list. The band and
midpoint estimates also apply to these particular
flags. Thus the same recursion for the distances,
with the $a_{ri}$ summed as above, gives
\begin{equation}\label{onelistiterate}
 \left\|\max_{0\le i\le N_r} f_{ri}\right\|_{2,\mathcal S}
             \ll_L \sqrt R\,N_r(S')^{-28}.
\end{equation}
For $R\le S'$ this remains within the required
$O_L(N_r/S')$ even after allowing for arbitrary
admissible tuples. The induction on the height bound uses
$N_r\le\sqrt{S'}$ as before.

For a rectangle the three choices $H,U,L$ have
the same $n',Q_1,k$ and use $R=3$. For the inner
arrays at fixed automorphism and fixed $\alpha$ use
$2\le l\le B_0$, $n=2m$, $q_0=Q_*^+$, $k=k_0$.
Here $R=B_0-1\le m$ and $N_r=N_l$. In both cases
the couplings of \eqref{swappair} and the group in
Section~\ref{oneopposite} use only the common box,
the parameter set, the primes and the precision.

The three values of $t$ in the first case, and
the varying $t$ and $e$ in the second, change the
weights on the same observations. Different boxes
may still use different lists with the same prime
weights and word height.

In the update apply \eqref{nearflag} to $y$, multiply by $t$
and round at mesh one. Then apply \eqref{blockcor} with
reference flag $ty$, range $t(S')^3$ and width $\lceil\rho_0\rceil$.
The previous height contribution after normalization is
$ktH(y)/\lambda=H(y)$, and the previous error
contribution is $kt f(p)/\lambda=f(p)$.
In taking the midpoint use \eqref{arrayshear} for
\eqref{pairmid}. More explicitly, in the unscaled
coordinate system use $h=0$ and mass $1/2$ at each of $0,1$
in \eqref{liftcentererror}. Unit invariance removes
the sign on the second coordinate.

Since $A\ge C$,
the two midpoint arrays both equal $(A+C)/2$.
The two errors before taking the midpoint are equal
by \eqref{swappair} and invariance of distance, so
their average has the original bound at each prime.
The clipping in Section~\ref{proveoperations}
compares directly with the reduced target. Hence the
two multipliers remain one. This verifies the inputs
to Proposition~\ref{iterationcost} without using
the equivariant $J_a(X)$ later constructed from
rectangles.

\proofstep{Returning all iterates to the prescribed modulus}
We verify that the same assertion about the sample
persists when the second residue is discarded and
the modulus is lowered. Put $s=S'$, $D_0=D_{\rm box}$,
$R\le s$ and $\max_r N_r\le\sqrt s$. Write $y_{ri}$
for the paired approximants just constructed, and
$\gamma_{ri}$ here for their single component weight functions
after the midpoint. For any uniform input $V$ of
modulus $q_0$ we obtain rational flags $x_{ri}$ of
range at most $s^3$ with
\begin{align}
 H(x_{ri})&\le H(y_{ri})+O_L(s^3(\log s)^2),\notag\\
 d(r_px_{ri},Z_{\gamma_{ri}}(J_p))&\le b(p)
       \quad(1\le r\le R,\ 0\le i\le N_r),\notag\\
 \|b\|_{2,\mathcal S}&\ll_L s^{-17/2}.
                                           \label{retainedcost}
\end{align}
Here $J_p$ runs through all uniform residues admissible
for $V$ at tolerance $s^{-20}$. The flags are chosen
before these residues.

Take a fresh uniform $U$ of modulus $D_0$ and realize
$W=[U+V]_{D_0}$. Conditional translation identifies
the product on $U,V$ with the product on $W,V$.
Retain $W$ and the independent coordinates used for
all $X_p$ in \eqref{swappair}. Write the rest of the
old experiment as one uniform coordinate over this
retained block.

Indeed the number of choices of $W'$
in the class of $W$ is constant, and each of the
remaining tables was realized using an independent
uniform coordinate. Take $M=2^h$ copies of this remaining
block, $s^{22}\le M<2s^{22}$. Use the same copies
for all $r,i$, transporting each entire flag by
permuting blocks. This preserves the height and
acts on every reduction by Section~\ref{experimenttransport}.

At fixed $p$ the $M$ second residues $F_{p,j}$ are
independent uniform conditionally on the retained
block by the construction of \eqref{swappair}.
Consequently they and $X_p$ have product law.
Indeed, write $\mathcal A$ for the retained information and
$R_p$ for the finite space of residues.  For any $a_j\in R_p$,
\[
 \Pr\Bigl(\bigcap_{j=1}^M\{F_{p,j}=a_j\}\,\Bigm|\,\mathcal A\Bigr)
 =\prod_{j=1}^M\Pr(F_{p,j}=a_j\mid\mathcal A)=|R_p|^{-M}.
\]
Multiplying by $\mathbf 1_{\{X_p=a\}}$ and integrating gives
the joint probability $|R_p|^{-M-1}$.  We do not condition on
the approximating word, which may use the discarded coordinates.

In the balanced binary mean of the $M$ target pairs
the component at $X_p$ is unchanged. The remaining
component has squared norm
\[
 \frac1{M^2}\sum_{j=1}^M\|Z_{\gamma_{ri}}(F_{p,j})\|^2
                    \le s^4/M .
\]
Indeed the independent coordinates give an isometric
product by \eqref{conemetric} and \eqref{indregroup};
midpoints in this product are coordinatewise.
The distance from the mean of the reduced copies
to the retained component is at most
$f_{ri}(p)+s^{-9}$ by convexity. This argument
uses independence of the target residues only.

We use $f_{ri}$ at the fixed pair \eqref{swappair} throughout
the averaging. The weaker comparison for arbitrary pairs after
\eqref{alliterateerror} is not charged here. Only after the
comparison with the retained component do we change the residue.

Round $y_{ri}$ once at mesh $\delta=s^{-16}$ with
a shift not increasing height, and recenter.
Scale its copies by $1/M$ and add in a balanced
tree. Append the two terms
\[
                       s[U],\qquad s[U]^-
\]
in this order, using the clipped observations of
\eqref{striporder} rounded at mesh $\delta/M$.
The opposite is taken in the coordinate system of $U,V$ with
all auxiliary coordinates in the complement.
These are precisely the nonzero additions for
$P=1$, $s_0=0$, $s_1=s$ in Theorem~\ref{topstrips},
since $D_0\ge q_0s^{20}$. Use its residue calculation
with $X_p$ on $W$.

It has disagreement probability
at most $p^n/N'$ there. For the calculation in
\eqref{striporder} take fresh couplings of $U,V$ to
their respective residues $E,F$ and quotient coordinates.
The wrap in $W$ has probability at most $d q_0/D_0$.
Hence
\[
 \Pr(X_p\ne E+F)\le p^n/N'+d q_0/D_0+2s^{-20}/4
                    \ll_L s^{-20}.
\]
By \eqref{couplingcharge} the error of replacement is
$O_L(s^{-17/2})$, using $n\log p\le s$. Match the
opposite on the $U$ block with the same outside
coordinates as in Theorem~\ref{topstrips}. The height of each added
flag is $O_L(s^{3/2}+1)$ by \eqref{linearentropy}. Thus after the additions in
the residue space the error against $Z_{\gamma_{ri}}(J_p)$
is bounded by
\[
 f_{ri}(p)+s^{-9}+O_L(s^{-17/2}).
\]
The last term includes the wrap, the changes of
both signs, rounding, and the change to any $J_p$
by \eqref{couplingcharge}. The replacements are made
after comparison with the retained component, so no
independence of the discarded residues from the new
complements is required.

For the whole tree write $Z$ for the rational result,
$Z_p$ for the result formed after reduction, and
$e_{ri}(p)=d(r_pZ,Z_p)$. Take $R_0=4s^3$, bounding
all ranges for large $s$. At level $j+1$ of the
balanced part each summand has range at most $2^j R_0/M$.
Taking this as $R_v$ for both immediate successors gives
\[
 \sum_{v\text{ at level }j+1}R_v
           = 2^{h-j-1}\frac{2^jR_0}{M}=R_0/2 .
\]
Center both rounded observations, which can only decrease their
distances to the centered targets. Each leaf may use its own
translate of the mesh by \eqref{meshadd}. To apply the common
mesh estimate, subtract the translations at the leaves on both
sides of reduction. At each vertex the translation to be restored
is the sum over the leaves below it. This preserves height and
integrated rank distance. After restoration all intermediate
flags are centered and both laws at the root are supported in
$[-R_0,R_0]$. Consequently
\[
 \sum_{p\in\mathcal S}(\log p)\mathfrak d(r_pZ,Z_p)
 \ge \frac{\Lambda}{2R_0}\|e_{ri}\|_{2,\mathcal S}^2,
 \qquad
 \sum_v R_v\log(2R_vM/\delta)
 \ll R_0(1+h)\log(2R_0M/\delta).
\]

The logarithms in \eqref{treeheightloss} are
$O(\log s)$ even on the mesh $\delta/M$.

Thus by
\eqref{meanrankdist} and \eqref{treeheightloss}
\begin{equation}\label{retainedtree}
 H(Z)+\frac{\Lambda}{4d R_0}\|e_{ri}\|_{2,\mathcal S}^2
       \le H(y_{ri})+O_L(s^3(\log s)^2).
\end{equation}
Clip at $s^3/2$ and recenter to obtain $x_{ri}$.
Write $C$ for this operation and $G=Z_{\gamma_{ri}}(J_p)$.
Reduction commutes with changing the weights in this way.
By contraction and \eqref{arraygaussian},
\[
 d(r_px_{ri},G)\le d(Cr_pZ,CG)+d(CG,G)
                 \le d(r_pZ,G)+O(s^{-98}).
\]
Only the target $G$ needs the Gaussian tail estimate.
The height cannot increase.
We can take $x_{r0}=0$. For the other indices,
\[
 \begin{aligned}
 \|\max_{r,i} e_{ri}\|_{2,\mathcal S}^2
 &\le\sum_{r,i}\|e_{ri}\|_{2,\mathcal S}^2
          \ll_L s^{3/2}s^3\mathcal G/\Lambda,\\
 \|\max_{r,i} f_{ri}\|_{2,\mathcal S}
 &\ll_L R(\max_r N_r)s^{-28}
 \end{aligned}
\]
by \eqref{retainedtree} and \eqref{onelistiterate}.
Indeed the first maximum has norm
$O_L(s^{9/4}\sqrt{\mathcal G/\Lambda})$. For the second use
\[
 \|\max_{r,i} f_{ri}\|_{2,\mathcal S}
 \le\left(\sum_r\|\max_i f_{ri}\|_{2,\mathcal S}^2\right)^{1/2}
 \ll_L R(\max_r N_r)s^{-28}\le s^{-53/2}.
\]
Both bounds are $O_L(s^{-17/2})$ since
$\Lambda\ge\mathcal G^{1000}$ and $\mathcal G\ge s^{50}$.
Adding the two maxima and the uniform errors proves
\eqref{retainedcost}. In particular taking an
individual height bound requires no new choice of primes.

The last two lines now give \eqref{roughrect} by
Section~\ref{rectprofiles}. In reducing depth at $Q_0$
project the coupled tuple first, then compare with
any admissible tuple at depth $n$. The reduction of
the modulus comes last. In the middle line
$(m^{40})^{24}\le m^{40c}$, so enlarging the allowed
range and restricting the tolerance preserves the
estimate. The first line gives the middle estimate of
Input~\ref{elementarycost} and the first iterate used
to form $U$ in Section~\ref{sharpfinish}.

For each $x_j$ we start the proof of
Proposition~\ref{sharpchain} with the finite word flag
constructed in \eqref{tentbase}. At every lowering and
every square-root step retain the flag obtained at the
preceding step. By Lemma~\ref{finitecostflags} all the
integral coefficient steps are words in the same model.
The residue projections are used only in the distance
estimates. Thus the height comparisons are required only
for these constructed flags.

It remains to check the coefficient of the large
modulus. Use the three-node calculation only to obtain
\eqref{tentbase}. At each subsequent change from
$D_0=rb_2$ to modulus $D_{\rm out}$, the local
index in \eqref{indexgain} is for the original
word height. One can also compute it by
\eqref{evalkernelindex}. The finite depths in
\eqref{finiteevalgain} suffice for the entire lower
bound, including when the evaluation meets a node
after reduction.

For this index the finite sum ranges over all primes dividing
$P_*(r)=\prod_{j=0}^{K-1}(r+j)^{2R}$, with depths
$\operatorname{ord}_p P_*(r)$. It is a lower bound for the
index in the original height. The weighted sample $\mathcal S$
is unchanged and is used for the distance estimates.

By \eqref{sumheight} this gives
\eqref{evheight}. Equivalently use \eqref{jetlayerbound}
up to the last positive entry at each prime. The
orders in \eqref{jetlayerranks} refer to the same
integral inputs before any change of modulus.
For the same data use
\eqref{clipsharp}, \eqref{twooutputs} for the
initial tent and the general two-direction rule at
the later nodes, including their saturated evaluations.
The independent copies after \eqref{clipsharp} in
Section~\ref{sharpfinish} average the error with total
coefficient one.

Thus by Lemma~\ref{rootstep}
the new excess over $J(g)\log D_{\rm out}/x$
is bounded by the old excess plus
\[
 \frac{J(f)}x\log b_2+
 \frac{J(g)}x\log\frac{r^2}{D_{\rm out}}+
 O_L(xL_1^{12}) .
\]
The second term is nonpositive. This gives the first
estimate of Input~\ref{elementarycost} by
Proposition~\ref{sharpchain}. Use Lemma~\ref{splitcostlemma} at each prescribed enlarged
modulus. For each of the three families form its grouped
sum as in Section~\ref{proveoperations}, restoring the range
once at the end of that grouping. For the second list take
all three grouped bounds on the same tuple at $Q_*$.
For every jointly admissible residue tuple the three
majorants then add, projecting to the first digit for the
reversed $V$ terms. The cap at one on the sum of the three
arrays is the split at threshold one with the excess
discarded, as in Proposition~\ref{elementarytothree}.
Clipping and centering the approximants only restore their
range. This proves
Input~\ref{threecost} by Proposition~\ref{elementarytothree}.
Only the first line needs the sharp coefficient.
\end{proof}

\begin{proposition}[The finite prime sum from the grid estimates]\label{gridtofinite}
Fix $L$. Assume Input~\ref{crossing}. In the systems
of Proposition~\ref{crossmodel} suppose the following
rules apply.
\begin{enumerate}
\item Use the complete flag, subquotient, polynomial
interpolation, local degree, grading and limit rules
specified in Propositions~\ref{commonscalar},
\ref{commonarrays}, \ref{sameinterpolation} and
Lemma~\ref{samemoves}, including the local comparisons
of Sections~\ref{jets}--\ref{poly}.
\item Use \eqref{roughrect} on the individual grids
of Section~\ref{singlearray} and Input~\ref{threecost}
on the grouped weight functions of Section~\ref{arrays}, for the
same word height and the same sample of primes.
\end{enumerate}
Then Input~\ref{finite} follows with exponent $2b+8$.
\end{proposition}
\begin{proof}
Choose the parameters as in Section~\ref{powercheck} and
the weight functions of Proposition~\ref{sample}.

For the application fix the height of Proposition~\ref{commonfield} and the sample
of Section~\ref{powercheck}.  With these data fixed, the iteration in
Proposition~\ref{samecosts} depends on the residue weight
functions and requires no choice of the final orbit representatives.
It gives both
\eqref{roughrect} for the individual grids and
Input~\ref{threecost} for the grouped arrays.  Use the former in
Lemma~\ref{onegridchoice} and the latter in
Proposition~\ref{arraycost}.  Having fixed both rational
approximants, apply Lemma~\ref{globaldistance} separately to them.
The prime used for either distance comparison plays no part in
choosing the local tests in \eqref{digits}.

Proposition~\ref{arraycost} gives \eqref{costs}.
Use the orbit choices of Lemma~\ref{onegridchoice}
throughout. Proposition~\ref{samegrid} supplies the
one-copy approximations and the two digit estimates.
For $S$ we use its independence, the local estimates
and the norm bound proved below.
The use of \eqref{completedlower} does not require the
quantitative approximation to $S$ in Section~\ref{finalsizes}.
We check the remaining
comparisons in Proposition~\ref{assembleheights}.

\emph{One copy.} Put $t=T_1$ and use the tolerance
$t^{-80}$ in Section~\ref{auxcompare}. In the last step
of Lemma~\ref{onegridchoice} this contributes at most
\[
 4\sqrt{h_2(2t^{-80})+2t^{-79}}=o(t^{-30})
\]
per leaf. Use this for the individual comparisons of
Proposition~\ref{auxfour} before multiplication by
$s_i$. The observation leaves there have norms at most
$2t$ and the scaled global opposite is the one in the
original product. Equations \eqref{absorb} and
\eqref{resrules} hold by Section~\ref{sampleproj}.

The bound just obtained is local to each leaf. More
explicitly, for a pair of trees with at most $t$ leaves
each, \eqref{localtreeerror} gives an additional error
$O(t^{(3-80)/2})$ at tolerance $t^{-80}$, before restoring
the scalar factors. Thus no factor $D$ occurs in this
estimate. This supplies the four comparisons and the norm bounds.

For each use of \eqref{smallshift} include both sums
$J_a(X')\boxplus[V]$ and $J_a(X)\boxplus[V]$
in Lemma~\ref{onegridchoice}. For the positive correlation
include $J_b(X)$ and $J_a(U_0)\boxplus[Z]$.
In all these comparisons we first use \eqref{localtreeerror}
at tolerance $\tau'=t^{-80}$ for each original argument.
Choose the coupling of $X$ with its uniform residue $E$
by a kernel depending only on $X$, using a fresh independent
coordinate. Then $E$ is independent of $V$.
On this same refinement couple $X'$ with $E'$.
The discrepancy with $E+\overline{f(V)}$ now has probability
at most $\theta+2\tau'$. Hence
\[
 d(\Gamma_a(E'),\Gamma_a(E+\overline{f(V)}))
 \le4\Psi(\theta+2\tau').
\]
By \eqref{absorb} the latter translate disappears in the
sum with $[V]$. For the positive correlation take $U_0,Z$
in place of $X,V$ and use the same argument for the residue
of $X$. This second replacement takes place entirely after
reduction. The original points stay fixed, although the good
sample prime may depend on the comparison.

For the triangular pair apply the middle case of
Proposition~\ref{sameinterpolation} with $T_*=t^3$.
On each original array point the coefficient before scaling
back is $s_i/(\beta T_*)$. Thus the overall scale is
$\alpha_0=\beta T_*$, while the range in \eqref{twoliftbound}
is still $R_0\le3\beta T_*^6$. In the original coordinates
the multipliers are $0,-\sigma^{-1}(\pi)$, so the evaluation
parameters are $0,-\pi$. Both reduce to zero at $\iota$.
For $r=\lceil\beta/T_*^{10}\rceil$,
Propositions~\ref{ordbound}, \ref{contactproof}
and~\ref{twolifts} give
\[
 d(\jmath(y_0),\jmath(y_{-\pi}))^2
 \ll \beta T_*^6+\beta^2 T_*^{-4}
   +\frac{\beta T_*^6\,\beta^2 T_*^{40}}
          {(\beta/T_*^{10})T_*^{60}}
 \ll\beta^2 T_*^{-4}.
\]
The two errors in \eqref{interpolmatch} add at most
$2\beta T_*^{-9}$ to the distance. Thus each change contributes
at most $\beta/T_*$ for large $t$. Summation gives
\eqref{auxpi}.
All terms of $r$ are
fixed over $G'$ by their definitions, and have
zero projection by \eqref{projcoord}. The auxiliary
realizations are related by permutations matching
the joint fibres. Proposition~\ref{auxstep} now gives
Input~\ref{singlecopy} with the asserted uniformity.

For a fixed list and place the construction gives a
single function of the auxiliary input. A permutation
matching the joint fibres transports the entire product
description, including the complement used for each
opposite. The local inequality is consequently valid
on every such realization. In Theorem~\ref{linearcopies}
one first corrects the $N$ finite approximants on their
respective blocks and only then chooses the one auxiliary
input independent of all these blocks. The return to
$\nu_\iota$ precedes the addition of the two inequalities.

For clarity, let $G'$ be this common auxiliary input.
For each $\ell$ separately adjoin a fresh $Y_{0,\ell}$
and apply the calculation to $(X_\ell,R'_\ell,G',Y_{0,\ell})$.
The other independent blocks are left unchanged in the
complement.  Transport the two signs together in each
change of product coordinates.  On returning to the original
coordinates the auxiliary point is in every case
\[
 (E(U)\boxplus F(D'[V+H']_{(h')^2}+L'))\boxplus s_0[G'] .
\]
Thus the same $r_\iota$ occurs in all the one-copy tests.
For fixed $\ell$ take $x=u_\ell$ and
$y=T_{\iota,\ell}\boxplus r_\iota$ in \eqref{positivepair}.
Use only the original digit observations $A_{i,l}$ of the
copies $l\ne\ell$ on the remaining disjoint input blocks.
Omit observations of entropy zero. The first coefficient vector
is zero and the second has entries
$s_{i,\iota}\sqrt{\mathsf H(A_{i,l})}$. Both $x$ and $y$
are fixed over the complementary input. Hence, as in
\eqref{jointgain},
\[
 b_\iota(u_\ell,\nu'_\iota)
 =b_\iota\bigl(u_\ell,\jmath(T_{\iota,\ell}\boxplus r_\iota)\bigr)
 \ge \gamma_\iota-e\rho_\iota .
\]
Here $e$ is the one-copy distance bound. Hence all the
additions use one modified test $\nu'_\iota$.
The temporary variables of distinct calculations need
not be independent, since $\lfloor Y_\ell/D'\rfloor=V$
in every copy.

We detail the choice of opposites in applying
Proposition~\ref{auxstep}. A full observation is
unchanged by a permutation of its values. The opposite
used in \eqref{simopp} also specifies a complement.
We keep each such choice until its two uses are complete.

First work in the product coordinates $(Z,U,Y,W)$ of
Section~\ref{singleplace}, with the independent $R'$ understood.
Fix $A^-=[W]^-$ in these coordinates. In particular
$X=[Z+U-A_\pi Y]_{Q_i}$ in each block, and $J(X)$
is fixed over the complement of $W$. Thus $J(X)$ pairs
to zero with both signs and
$(J(X)\boxplus A)\boxplus A^-=J(X)$ by
Section~\ref{boxsplitres} and \eqref{simopp}. The change
$\mathfrak s$ fixes $A=[W]$. In
\[
 b(J\boxplus A;P_0)=b(\mathfrak s J\boxplus A;P_1)
\]
the permutation acts on both arguments, taking $P_0$
to $P_1$ and fixing $A$. This equality does not assert
that $\mathfrak s$ fixes $A^-$. After \eqref{auxtrans} we
are back at $J\boxplus A$ in the first argument.
Use the original $A^-$ both for cancellation and for
\eqref{auxopp}. Although $Y^+$ uses $W$, the subbox
bound in Section~\ref{sampleproj} applies to this specified
opposite with any admissible residue of $Y^+$.

Next use $(G',Z,Y_0)$, a product since for fixed
$G',Y_0$ the map from $X$ to $Z$ is a permutation.
Choose the opposite for $G'$ in this product.
Write $B=E(U)\boxplus F(Y^\circ)$, $C=s_0[G']$.
The point $B$ is fixed over $G'$ and $m(Z)$ over
its complement, so \eqref{simopp} applies to
$P_2=B\boxplus m(Z)$ for this pair. For the test
point $J$ in \eqref{bopptwo} we need only
$(J,C)_0=0$, which follows from independence of
$X,G'$ in the original variables.

The identity used
after that inequality follows without general
associativity of $\boxplus$.
\[
 \begin{aligned}
 P_2\boxplus C
   &=(m(Z)\boxplus C)\boxplus B\\
   &=(m(Z')\boxplus C)\boxplus B
     =m(Z')\boxplus(B\boxplus C).
 \end{aligned}
\]
For the outer equalities take $D=Z,Z'$ in turn.
The flag $m(D)$ is centered and fixed by $G=\Gal(L/\Q)$.
For every permutation-invariant flag $v$, \eqref{galsum}
therefore gives
\[
 d\,(m(D),v)_0=\sum_{\sigma\in G}(m(D),\sigma v)_0=0,
 \qquad \Pi m(D)=0 .
\]
Since $D$ is independent of $G'$, one permutation
identifies the pair with copies on disjoint boxes by matching
the joint fibres. Thus \eqref{exactdisjoint} makes the ray of $m(D)$ orthogonal to the cone of flags
fixed over $G'$. Hence \eqref{conemetric} gives
\eqref{indregroup} for $m(D),B,C$ in the number field model.
The middle equality uses $Z'=Z+\kappa'(G')$ and
$s_i\le s_0$ at every retained level. There is no
further use of the opposite for $G'$.

Finally $(X,Y')$ in Lemma~\ref{boxcode} is obtained
from $(X,Y_0)$ by permutations conditional on $X$.
Use the product $(X,Y',G',R')$ for removing the
$Y_i'$ in \eqref{removeind}. Both the test point
and the other summands there are fixed over the
complement of the removed variable. This also shows
why these three choices are permitted without any
invariance of a negative observation under a change
of its complement.

\emph{Split place.} The first line of
Proposition~\ref{sameinterpolation} gives
\eqref{qrectstep} by the calculation following
\eqref{interpolmatch}. Put $t=T_0'$ and denote the ambient precision in
\eqref{localtreeerror} by $D_*$. For both groupings of
the large tuple take the same triangular residue tuple of
Section~\ref{dependenttail}. For the small lists first
couple the product residue tuple to the first list, then
use that tuple for the second. The residue sums agree.
Writing $r$ for $D$ in Proposition~\ref{qaverage}, the total coefficient
of array leaves is at most $2rd\le2T_0$, and
$n\log(2Y)\le t$ at every such leaf.
The original residue errors and the wrap probabilities
give disagreement at most $t^{-910}+2rd/U\le2t^{-910}$
per leaf for $U\ge t^{1000}$. Hence \eqref{localtreeerror}
bounds the distance in either comparison by
\[
 3D_*^{-218}+8T_0\sqrt{h_2(3t^{-910})+3t^{-909}}
     =o(t^{-100}).
\]
For the change from $M_i$ to $M_0$ use the strengthened
$SU/M_i\le t^{-100}$ of Section~\ref{dependenttail}.

Here $S=U^{2r}$ is the multiplier in the recursion
at the split place, with $r=n_i+1$. In particular
$S\ge U$. This choice leaves the auxiliary sum of
Section~\ref{heights} unchanged.
Indeed, take $a=20001$ in the choice of $U$.
In the lower bound for $M_i/(S^2R')$ following
\eqref{qsizes}, use $\beta T'\ge T_0$ and
$c_*\ge c_F+4(a+1)+2002$, increasing $c_*$ before
choosing the powers of $T$ if necessary. Then
\[
 \frac{M_i}{S^2R'}\ge
 2Y^2 T_0^{c_*(2m+2)-c_F-4(a+1)(2m+1)}
 \ge T_0^{2000}.
\]
Since $S\ge U$ and $R'\ge1$, we obtain
$SU/M_i\le T_0^{-2000}=t^{-100}$.

The additional disagreement is at most $d t^{-100}$.
Replacing $3t^{-910}$ by $(d+2)t^{-100}$ in the bound
for $\bar\delta$ gives $O_L(t^{-49})$, since
$T_0=t^{1/20}$ and $h_2(x)\ll x\log(1/x)$ near zero.
Take $e'=t^{-2}=(T_0')^{-2}$ in both stability estimates.
In particular the first two errors are within $20e'$, so
Proposition~\ref{qtriangular} supplies \eqref{qbig}
and \eqref{qsmall}. The bounds \eqref{qnorm} and
\eqref{qstable} follow in the same comparison as
in Section~\ref{dependenttail}. The signed observation
rules of Proposition~\ref{commonfield} allow
Proposition~\ref{qaverage}, giving \eqref{singlepair}
after return to the original modulus.

\emph{Frobenius places.} At $c\ne1$ the last line of
Proposition~\ref{sameinterpolation} and
Lemma~\ref{directred} give Input~\ref{translate}
by Proposition~\ref{kerneltranslate}. Use it in
the resampling at infinity in Section~\ref{swapsection}.
Lemma~\ref{samemoves} and Proposition~\ref{swapdone}
give \eqref{swap}, hence the correlation by
Proposition~\ref{correlation}. For the earlier
moves use \eqref{movinginterp} of that lemma.

The observation in \eqref{clipobs} has fourth moment
$3|z|^4$ by the joint signed law on independent
coordinates. The lattice for its rounded weights
is the one in Section~\ref{localrays}. Thus \eqref{dyadicpair}
and Lemma~\ref{diffpart} give \eqref{onestep}.
For $c=1$ omit both sequences of moves.
In both cases apply \eqref{localtreeerror} as in the proof of
\eqref{neartranslate}, retaining the same observation of the shift
variables in both sums.  For $t=T_3$ the error is at most
$3D^{-218}+16t^{-801/2}=o(t^{-100})$, since $D\ge t$.

The translated sums agree
on the residue side by \eqref{jointabsorb}.
Return to the prescribed place by nonexpansion and
the preserved distances to the observation, using
\eqref{simopp}. With \eqref{redfirst} and the product
calculation of Section~\ref{obsfinish} this supplies the
hypotheses of Proposition~\ref{transfers}. In
particular \eqref{cap} uses the original digit record.
For the middle and auxiliary sums one can use the
individual bounds before comparing the reductions.
Write $R=T_2$, $T_{\rm b}=T=m^{D_{\rm exp}}$, where
$D_{\rm exp}$ is the exponent chosen in Section~\ref{scales},
and retain $D=T'$ for the approximation precision. Put $n=2m$.
Each middle vector has at most $d$ components. For each
of the at most $dZ$ places there are $2n+1$ further vectors
per copy. Since $Z(2n+1)\le m^{4B+4}(4m+1)\le T_{\rm b}$,
$k\le T_{\rm b}$ and $N\le 2R/T_{\rm b}^2$, the total
number of components is bounded by
\[
 d kN\big(1+dZ(2n+1)\big)\ll_L R.
\]
Apply \eqref{normJ} separately to each normalized component
with the precision of Section~\ref{listmass}. Its norm is
at most $\sqrt{n\log Y}+o(1)\le 2\sqrt R$ for large $m$.
Here $Y$ inside the logarithm is the endpoint of the prime
interval. Thus $|x\boxplus y|\le|x|+|y|$ at every addition gives
\[
 |Y|+|S|\ll_L R^{3/2},
 \qquad |Y|\le R^3,\quad |S|\le R^4.
\]
The prime used to estimate a component may depend on that
component, since the points were fixed in Lemma~\ref{onegridchoice}.

The same count applies to the compensating sum $\mathcal U$,
which has at most one extra layer per copy. Thus
\[
 |\mathcal Y|\le |Y|+|S|\ll_L R^{3/2},\qquad
 |\mathcal U|\ll_L R^{3/2}.
\]
In particular the two bounds by $R^3$ used in
Section~\ref{obsfinish} hold before reduction and hence
also at the prescribed place. The stronger bound for the
combined list is needed in \eqref{reducecone}.

Write $V$ for the extra digit record. The input blocks
of $Y,[V],S$ are independent. On the first two take
the cones of points fixed over their respective blocks
with zero projection. Their product consists of
zero-projection points fixed over the joint block by
\eqref{projcoord}. It is orthogonal to the ray of $S$
by \eqref{exactdisjoint}. Applying \eqref{conemetric}
twice, the image of $(Y,[V],S)$ is therefore
\[
 (Y\boxplus S)\boxplus[V]
     =(Y\boxplus[V])\boxplus S=Y_* .
\]
In particular \eqref{cap} and \eqref{pair} hold for
the very point used in \eqref{completedlower}.

For clarity, the common choices for the comparison precede the choice
of the Frobenius element. Use $P$ the least power of two at least
$m^6$, $k=P^2$, $k_0=\lceil m^{b+2}\rceil$ and $y_0=1/(2k_0)$.
Use the law of Section~\ref{primitivecost} for both roundings in
Lemma~\ref{roundends}. For each $\alpha$ these give
\[
 0.8M\le E_\alpha\le1.3M,\qquad
 0.8a\le R_\alpha\le1.3a,\qquad
 y_0\le j_0/(r_\alpha w).
\]
Indeed before rounding the ratios to $M$ and $a$ lie in
$[\exp(-1/20-2m^{-40}),\exp(1/20+m^{-40})]$ and rounding
increases either ratio by at most a factor $\exp(\eta)$. In particular
$R_\alpha<vj_0$ and $t_i(vj_0)=0$ even though $t_i(R_i)=1$.
Use Proposition~\ref{sample} with precisely these endpoints.
Then $n_{(\alpha,j)}=T_{\tau_j}(y_0)$ is independent of $\alpha$,
as required in Proposition~\ref{arraycost}.

Keep the sample and $N_0$ of Proposition~\ref{commonq} and all
digits of \eqref{digits} fixed. For every $c$ use the identity
on the first list and $c$ on the second. By
Lemma~\ref{coarsedigitpartition} both lists give the same
partitions at the selected places, including the digit $x_3$
retained separately on the first list. The temporary tests in
Theorem~\ref{linearcopies} have been removed in
\eqref{linearcopycost} before the two estimates are added.
Thus \eqref{completedlower} uses the same two approximants
and the same $\nu$ as \eqref{debit}. The constants can be taken
uniformly over the finite group $G$.

Proposition~\ref{assembleheights} now gives
Input~\ref{heightinput}. Proposition~\ref{combine} gives
\eqref{globalineq} for the same $U,V$ as in
Proposition~\ref{arraycost}. Together with
\eqref{logq} and Proposition~\ref{sample}, this proves
the required global comparison. Apply Proposition~\ref{globaltofinite}. The height exponent
$b$ and the mesh exponent $b'$ are fixed before $B$
by Section~\ref{powercheck}. In particular $A=b+b'+3$
and the error exponent $2b+8$ are independent of $B$.
For fixed $B,m,q$, the choice
\[
 v=\exp\!\left(\eta\left\lfloor
        \eta^{-1}\log(q(1-5/m))\right\rfloor\right)
\]
in Section~\ref{scales} precedes the choice of $c$.
In fact, uniformly for $m^{2A-1}\le q\le m^{2B}$,
\[
 1-6/m\le (1-5/m)(1-\eta)\le v/q
       \le 1-5/m< 1-1/T_0'.
\]
The last inequality is the strict separation used in
the rectangle estimate following \eqref{interlace}. The exponent $D$ in $T=m^D$ is chosen
using $B$ as in Section~\ref{scales}. Both
$J\eta\le\log(8m^{b+2+2B})$ and
$k=P_{\rm lev}^2<4m^{12}$ for the number $P_{\rm lev}$ of levels give bounds
independent of $q$ and $c$.

By Proposition~\ref{commonq} the two heights use the same
sample $(\mathcal S,(\log P/\Lambda)_{P\in\mathcal S})$
and the same $N_0$. The point at each array leaf is fixed
before the comparison by Lemma~\ref{onegridchoice}. The
sample prime used to prove an individual distance inequality
may depend on the two points, since the resulting inequality
is in the original metric. Thus there is no intersection of
exceptional sets over the possible $q$.

Write $N_{\rm err}=2b+8$ to distinguish this exponent
from the number of copies. For fixed $L,B$ all the
preceding bounds hold with a common threshold $m_{L,B}$
and a constant $C_{L,B}$, taking maxima over the finite
group $G$. Thus for every $m\ge m_{L,B}$ and each
$q\in\mathcal Q_L\cap[m^{2A-1},m^{2B}]$, the $v$ above
satisfies
\[
 \max_{c\in G}\sum_{p\le(qm^2)^2}a_c(p)\log p\,
 (K_{m^2}(p)-K_{vm^2}(p))
 \le \frac4d\log q+C_{L,B}\frac{(\log m)^{N_{\rm err}}}{m}.
\]
The approximants in this deduction may depend on $c$. This proves \eqref{mainbound}.
\end{proof}

\subsection{Realization of integral images and local indices}
\sectionopening{In this subsection we recover the pure lifts of
Section~\ref{ranklift} from finite congruences. We compute the
index of each integral image in its saturation and compare these
indices under the simultaneous substitutions of \eqref{reptest}.
These comparisons will be used with the height estimates in
Proposition~\ref{gridtofinite}.}

\begin{lemma}[Integral relations at different precisions]\label{mixedwindows}
Use the integral quotients and pure lifts of
Proposition~\ref{commonranks} at one prime. In particular
the upper rays of Theorem~\ref{finiteraygraph} give the pure
generators, and the same rational presentations and complete
finite intervals are used throughout. Apply one substitution
to the union of the lists, including all repetitions and
auxiliary variables. Equality of the tests
\eqref{precision} under a substitution fixing the zero
partition filtration and commuting with dilations and
translations of the tags implies equality
of lengths of arbitrary finite diagrams of integral
relations on the corresponding pure steps. This includes
diagrams with different precisions on different outputs.
\end{lemma}
\begin{proof}

Here translation of a tag means $(x,h)\mapsto(x,h+t)$.
It does not change the partition filtration $x$.
First consider a list of intervals $O_{a_i}/O_{e_i}$,
with repetitions allowed.

Choose $E\ge\max_i e_i$.
In the power at precision $E$ take the section
\[
 D/B,\qquad D=\prod_i O_{a_i}/O_E,\qquad
 B=\prod_i O_{e_i}/O_E .
\]
Here the products are of the individual quotients.
By \eqref{prectower} an output $X_i u$ in the $i$th
interval is represented by a variable $z_i$ of tag
$(0,-a_i)$ with
\[
 z_i-X_i u=v_i\pmod {O_E},\qquad v_i\in O_{e_i}.
\]
An equation at $d\le E$ has the same form with $z_i=0$
and $v_i\in O_d$. Increase $E$ to cover all the equations.
Use a single $z_i$ at every occurrence of the same
unknown, with separate error variables for separate
congruences.

After elimination of the error variables each lifted
relation contains the denominator on every argument.
Indeed, replacing $z_i$ by $z_i+w_i$, $w_i\in O_{e_i}$,
changes the error in the displayed equation by $w_i$.
For a map descending to the quotients, input changes
in the denominator give output changes in the denominator.

For a relation presented by auxiliary variables take
the full preimage on its external coordinates first,
using one such error variable for each coordinate.
For instance
the fibre product over an intermediate interval requires
equality there, so two lifts can be made equal at $E$
by adding their difference in the denominator to one
of them. Eliminating that coordinate therefore gives
the full preimage of the composite.

Write $A$ for the resulting constraints and $Z$ for
selection of the retained variables, indexed by $I$.
With $l$ the enlarged tag list and $E$ repeated on
all output coordinates, the length of the resulting subspace in the section is
\[
 R\left(E,l,\binom A Z\right)-R(E,l,A)
             -\sum_{i\in I}(E-e_i).
\]
Indeed \eqref{presdimension} gives the first difference
and the retained denominator has the displayed length.
Increasing $E$ by $t$ increases the first difference by
$|I|t$ by the full preimage rule.

Count each external variable once in $I$, regardless
of its multiplicity in the equations. If two output
coordinates are required to coincide in a quotient, the equality
is imposed in that quotient, with an error in its denominator.
Indeed the full preimage of the diagonal in $(O_a/O_e)^2$
at depth $E$ consists of pairs $z_1,z_2$ with
$z_1-z_2\in O_e/O_E$. Its length is
$(E-a)+(E-e)$, which becomes $e-a$ after subtracting
$2(E-e)$. Imposing literal equality at $E$ would instead
require retaining just one coordinate.

In particular there
is no correction for an eliminated variable. This also
applies to the sum of two lifted relations, so the
identification preserves distance. Coordinate projections,
diagonals and changes of representatives thus agree on
the generated intervals and on their completions.

The dimension is modular and faithful by
Section~\ref{tagsystems}. At this stage the coefficients are
integral. On a bounded interval choose $k$ with
$k\ge E-\min_i a_i$ to reduce $p$-adic coefficients
modulo $p^k$ whenever the map descends to the section.
Field operations in characteristic $p$ are used on
sections killed by $p$.

A coefficient matrix $M$ on representatives defines a map of the
sections $D/B\to D'/B'$ when $MD\le D'$ and $MB\le B'$.
More generally a relation is pulled back along both quotient
maps before it is composed with any other relation.
For a condition on the translate of a pure step in $O_a/O_e$,
first approximate the step at depth $e-a$ in $O/O_{e-a}$.
Translate its entire presentation, including the auxiliary
equations, by $a$. This changes $(x,h)$ to $(x,h-a)$ and
$d$ to $d+a$. The shift rule for \eqref{precision} preserves
each length. The translated presentation may now be used as
one of the factors in the common calculation at $E$.

For a generating step at fixed depth $m>0$ take the intersection
of the image of $(\xi x,-\xi b)$ with $O/O_m$, as in
\eqref{replicasteps} with precision $m$ in place of one.
In the notation of the proof of Theorem~\ref{finiteraygraph},
\[
 P_{\xi,m}\le P_m\le P_{\xi,0},\qquad
 \delta_p(P_{\xi,0},P_m)
 \le |P_{\xi,0}|_p-|P_{\xi,m}|_p\longrightarrow0 .
\]
For a constant full step take the cut $-1$, and for a constant
zero step take $1$. Thus the convergence in the finite quotient
is in both directed lengths. In particular it implies
\eqref{liftlimit}.

For the original constant flag at a fixed cut $b$, the upper
image is full for $b\le0$ and zero for $\xi b\ge m$ if $b>0$,
since $N_p(0)=O$. Thus moving a constant cut to the indicated representative
does not change this limit.

For a kernel on closed
integral objects use the decreasing limit of the
projected solutions at increasing precision, keeping
the retained $e_i$ fixed. For saturation take the
increasing limit in \eqref{incsat}. In particular, let $\Phi_{a,e}$ denote the identification
on the generated subobjects of $O_a^r/O_e^r$. For $t\in\R$
one has
\[
 \Phi_{a+t,e+t}(p^t D)=p^t\Phi_{a,e}(D).
\]
Indeed on a presentation replace every $(x,h)$ by
$(x,h-t)$ and every precision $d$ by $d+t$, including
the precisions of auxiliary equations. Both orders
give the same presentation by \eqref{prectower}.
Both sides are isometries on the generated intervals,
so the equality passes to their completions. In particular
the division in \eqref{incsat} is translation of the
interval $[s,s+m]$ onto $[0,m]$. These operations give the lift
of a rational word by Section~\ref{ranklift}. Finally for
pure objects $P,Q$ one has
\[
 \delta(P_m,Q_m)\le m\,\delta(P,Q)
\]
by projecting their closed intersection. Thus the
identification extends to the pure lifts of the rank
closure as well. All compositions agree on finite
presentations and hence on this closure.
\end{proof}

\proofstep{Recovering the pure lift from a block of consecutive digits}
We give a construction that starts with the lifts of the
\emph{generators} alone. In particular, when testing two
presentations for equality it does not assume an interpretation
of a rational image as a saturated integral image.

\begin{theorem}[Recovering pure lifts from consecutive digits]\label{middledigits}
Use the rational presentations \eqref{rowpresentation} and
the complete finite quotients of Section~\ref{localmodel}. At one
prime let the generating steps have pure lifts, with the full step lifting to the full
object.
For every finite list of generating steps, with repetitions
allowed, let $U$ be their product and $U_j$ the product
of their lifts at precision $j$. For every such list and
every integral matrix $V$ on its coordinates suppose
\begin{equation}\label{digitinput}
 d_j(V)=j\,r(VU)-|VU_j|_p\ge0,\qquad d_j(V)=o(j).
\end{equation}

Here and below $|\cdot|_p$ denotes length. These hypotheses
follow from Proposition~\ref{graphatdepth}. For a presentation
$S=B(U\cap\ker A)$ put $W=\binom A B$. Fix $m\ge1$ and
take $s,t\ge0$, all integers. With $n=s+m+t$ form
\begin{align*}
 X_n&=B(U_n\cap\ker A),\\
 D^m_{s,t}&=\{y\bmod p^m:\ p^s y=Bz\bmod p^{s+m},\
                      z\in U_n,\ Az=0\bmod p^n\}.
\end{align*}
Thus $X_n$ uses equations and output both at $n$. There
is a pure lift $P(S)$, independent of the presentation,
whose projection $P_m(S)$ is the limit of $D^m_{s,t}$ as
$s,t\to\infty$ independently. More precisely, with
$[D:E]_p=|D|_p-|D\cap E|_p$,
\begin{equation}\label{digitbounds}
 \begin{aligned}
 [P_m(S):D^m_{s,t}]_p&\le\frac{m}{s+m}d_{s+m}(W),\\
 [D^m_{s,t}:P_m(S)]_p&\le\frac{m}{t+m}d_{t+m}(A).
 \end{aligned}
\end{equation}
The lift preserves rank, products, closed intersections
and restricted inverse images under integral matrices.
An integral image has the prescribed lift as its saturation.
These rules extend to the rank closure.
\end{theorem}
\begin{proof}
Put $r=r(S)=r(WU)-r(AU)$ and write $l(j)$ for the
length of the projection of $X_n$ to precision $j$,
$0\le j\le n$.

Thus
\[
 l(n)=nr+d_n(A)-d_n(W),\qquad
 |D^m_{s,t}|_p=l(s+m)-l(s).
\]
The increments of $l$ are nondecreasing. Indeed the
$j$th layer, read in the first residue space by removing
its initial zero digits, lies in the next layer by
multiplication by $p$. The same argument on $VU_j$,
whose projections are compatible, shows that $d_j(V)$
is concave. It is nondecreasing since a negative
increment would contradict its nonnegativity at large $j$.

For $0\le j\le n$ the kernel of $WU_n\to WU_j$ has
length $|WU_n|_p-|WU_j|_p$. Under first-block projection
its image contains $p^j AU_{n-j}$, using purity of
the inputs. Its kernel under that projection is exactly
the part of $X_n$ vanishing to precision $j$. Therefore
\[
 \begin{aligned}
 l(n)-l(j)&\le |WU_n|_p-|WU_j|_p-|AU_{n-j}|_p\\
 &=(n-j)r+d_{n-j}(A)-d_n(W)+d_j(W),\\
 l(j)&\ge jr-d_j(W)+d_n(A)-d_{n-j}(A).
 \end{aligned}
\]
Compare the average increment on the selected $m$ digits
with the averages on $[0,s+m]$ and $[s,n]$. We obtain
\begin{equation}\label{digitlength}
 mr-\frac{m\,d_{s+m}(W)}{s+m}
 \le |D^m_{s,t}|_p
 \le mr+\frac{m\,d_{t+m}(A)}{t+m}.
\end{equation}

Increasing $s$ enlarges $D^m_{s,t}$ by using $pz$.
Increasing $t$ shrinks it by projection. Fix $m$
and write $D_{s,t}(\sigma)$ for the block from the
presentation $\sigma=(U,A,B)$ of $S$. Put
\[
 \alpha_\sigma(s)=\frac{m\,d_{s+m}(W)}{s+m},\qquad
 \beta_\sigma(t)=\frac{m\,d_{t+m}(A)}{t+m}.
\]
For another presentation $\tau$ of $S'$ in the same
output space we claim
\begin{equation}\label{differentmargins}
 [D_{s,t}(\sigma):D_{a,b}(\tau)]_p
 \le m\big(r(S)-r(S\cap S')\big)+\beta_\sigma(t)+\alpha_\tau(a).
\end{equation}
In particular the loss is uniform in $s,b$.

First take the same presentation on both sides.
Use the two objects
\[
 L=D_{a,\max(t,b)}(\sigma),\qquad
 H=D_{\max(s,a),t}(\sigma).
\]
The first block lies in $H$, the second contains $L$,
and $L\le H$. Thus the loss is at most
$|H|_p-|L|_p\le\beta_\sigma(t)+\alpha_\sigma(a)$ by
modularity and \eqref{digitlength}.

In general use the presentation $\pi$ of $S\cap S'$
on the product of the two input lists. Impose both
systems of equations and equality of the two outputs,
then retain the first output. Thus
\[
 D_{u,v}(\pi)\le D_{u,v}(\sigma)\cap D_{u,v}(\tau).
\]
Only this inclusion is needed. In comparing the first
block with $D_{u,v}(\tau)$ take
\[
 H=D_{\max(s,u),t}(\sigma),\qquad L=D_{u,\max(t,v)}(\pi).
\]
This gives
\[
 [D_{s,t}(\sigma):D_{u,v}(\tau)]_p
 \le m\big(r(S)-r(S\cap S')\big)+\beta_\sigma(t)+\alpha_\pi(u).
\]
Add the loss from $D_{u,v}(\tau)$ to $D_{a,b}(\tau)$,
at most $\beta_\tau(v)+\alpha_\tau(a)$ by the first
case. The directed triangle inequality follows from
modularity applied to the two successive intersections.
Let $u,v$ tend to infinity in this upper bound and
use \eqref{digitinput} also for $\pi$. This proves
\eqref{differentmargins}.

With $\tau=\sigma$ both directed losses between
diagonal blocks tend to zero. Completeness gives a
limit $P_m(S)$ of length $mr(S)$ by \eqref{digitlength}.
Let one block tend to this limit, first on the left
and then on the right, to obtain \eqref{digitbounds}.
This proves convergence as the two margins tend to
infinity independently. Taking limits on both sides
of \eqref{differentmargins} gives
\[
 [P_m(S):P_m(S')]_p\le m\big(r(S)-r(S\cap S')\big).
\]
Thus $S\le S'$ implies inclusion, and $S=S'$ gives
independence of presentation. Products commute with
the construction already on the blocks.

Both errors in \eqref{differentmargins} are necessary.
On a full integral line take $(A,B)=(p^{t+m},1)$
and $(A',B')=(0,0)$. The two rational images vanish.
The first congruence allows every $z$ divisible by
$p^s$, so the first block is full and the second zero.
The loss is $\beta_\sigma(t)=m$, with $\alpha_\tau(a)=0$.
Conversely take $(A,B)=(0,1)$ and $(A',B')=(0,p^{a+m})$.
The rational images are full and again the two blocks
are full and zero. Here $\alpha_\tau(a)=m$ and
$\beta_\sigma(t)=0$.

For $0<j<m$, projection to the first $j$ digits gives
$D^j_{s,t+m-j}$. Restricting to zero on these digits
and removing them gives $D^{m-j}_{s+j,t}$. Both operations
are continuous at fixed precision. Consequently the
$P_m(S)$ form a closed object with the prescribed
translation of every projection kernel. Its lengths are
$mr$ at integral depths. Set $P_0(S)=0$. For $u\ge0$ choose an integer $N\ge\max(1,u)$
and put $P_u(S)=\pi_{N,u}P_N(S)$. For $N'\ge N$,
\[
 \pi_{N',u}P_{N'}(S)
 =\pi_{N,u}\pi_{N',N}P_{N'}(S)=\pi_{N,u}P_N(S).
\]
Using this same $N$ for $0\le v\le u$ gives
$\pi_{u,v}P_u(S)=P_v(S)$. Thus \eqref{incsat} applies at
all real depths. By \eqref{incsat} the length
$\ell_u$ is convex in $u$. For $j\le u\le j+1$ the
chord on $[j,j+1]$ gives $\ell_u\le ur$, while the
slope on $[j+1,j+2]$ gives
$\ell_{j+1}-\ell_u\le(j+1-u)r$. Thus $\ell_u=ur$
at every real depth $u\ge0$, proving purity. For a single
generator with its identity presentation the operation
just returns the given pure lift.

For equality of closed intersections one must still
exclude an excess visible at all precisions. Setting
$s=t=0$ in \eqref{digitbounds} gives
\[
 \delta_p(P_n(S),X_n(S))\le d_n(W)+d_n(A)=o(n),
\]
where $\delta_p$ is the sum of the directed losses.
Thus $|P_n(S)\cap P_n(S')|_p=n\,r(S\cap S')+o(n)$,
since intersection contracts distance in each argument.
Indeed for $S,S'$ use the product presentation with equality
of the outputs. Its depth-$n$ image is exactly
$X_n(S)\cap X_n(S')$, as both the equations and the
outputs are taken at $n$.

Applying the formula for $l(n)$
to this presentation gives $n\,r(S\cap S')+o(n)$.
The closed intersection is pure by the division
criterion, so its rank is at most $r(S\cap S')$.
It contains the lift of $S\cap S'$, proving equality.
The argument concerns the closed intersection, and
does not assert equality of its projections with the
intersections at individual depths.

For an integral matrix $T$, multiplication of the output congruence by $T$ gives
\[
 T D^m_{s,t}(U,A,B)\subseteq D^m_{s,t}(U,A,TB).
\]
Pass to the limit at fixed $m$. Furthermore
$TX_n=TB(U_n\cap\ker A)$, so
\[
 \big||TP_n(S)|_p-|TX_n|_p\big|
 \le\delta_p(P_n(S),X_n(S))=o(n),\qquad
 |TX_n|_p=n r(TS)+d_n(A)-d_n\binom A{TB}.
\]
Thus the saturation of $TP(S)$ is contained in $P(TS)$
and has its rank by \eqref{incsat}. Purity and strictness
of length at every depth give equality.
For a restricted inverse
image, the graph of $T$ on the full power lifts to its
integral graph by the identity coordinate. Intersect
it with the product of the source lift and the target
lift. Write $G$ for this closed graph intersection and $\pi_1$ for
projection to the source. On the graph of an integral matrix,
vanishing of the first coordinate modulo $p^a$ implies vanishing
of the second at the same depth. Hence for every $a\ge0$,
\[
 \pi_1(G)\cap p^a\Lambda_{\rm src}
 =\pi_1\bigl(G\cap p^a(\Lambda_{\rm src}\times\Lambda_{\rm tgt})\bigr)
 =p^a\pi_1(G),
\]
by purity of $G$. Thus the ordinary projection is already pure.

Finally the closed meet formula makes the lift an
isometry for rank distance. Projection to precision $m$
contributes at most $m$ times this distance by projecting
the closed meet. Hence a Cauchy sequence of words gives
a limit at every precision. Compatibility, purity and
the length formula pass to this limit.
Here is a direct check of convergence in rank. For two
pure objects $P,Q$, put $Z_n=P_n\cap Q_n$, $z_n=|Z_n|_p$.

For $n\ge m$ the kernel of projection on $Z_n$ to
precision $m$ is $p^m Z_{n-m}$ by purity of both
inputs. The projected objects decrease with $n$, whence
\[
 |(P\cap Q)_m|_p=\lim_{n\to\infty}(z_n-z_{n-m}).
\]
Taking $m=1$ shows that the successive increments of $z_n$ decrease to $r(P\cap Q)$. Indeed, let $Y_m=\lim_{n\to\infty}\pi_{n,m}Z_n$.
For $k\le m$ continuity gives $\pi_{m,k}Y_m=Y_k$.
This family lies in both $P$ and $Q$, and every common
closed subobject has its $m$th term in every
$\pi_{n,m}Z_n$. Thus $Y_m=(P\cap Q)_m$. In particular,
with $z_0=0$,
\[
 \frac{z_n}{n}=\frac1n\sum_{j=1}^n(z_j-z_{j-1})
 \downarrow r(P\cap Q),\qquad
 \frac{\delta_p(P_n,Q_n)}n=r(P)+r(Q)-2\frac{z_n}{n}.
\] Consequently
\[
 \delta(P,Q)=\sup_{n\ge1}\frac{\delta_p(P_n,Q_n)}n
             =\lim_{n\to\infty}\frac{\delta_p(P_n,Q_n)}n .
\]
The uniform Cauchy bound in this formula passes to the
componentwise limit, proving convergence in rank.

For a map $T$ on $P$, the same kernel computation applies
to $Z_n=P_n\cap\ker T$ and gives
$r(P\cap\ker T)=r(P)-r(\widehat{TP})$ by rank-nullity
at precision $n$. Use the difference map for the
dimension identity. On a nested pair, a meet with a fixed
object or a saturated image can therefore only decrease
the rank difference. For a restricted inverse image
apply the graph formula above. Passing through the meet
of two arbitrary inputs gives continuity and proves the
assertion on the closure.
\end{proof}

\proofstep{Uniqueness of the lift on the generated system}
Fix the lifts of the generators. Let $L$ be any rank-preserving
pure lift agreeing there, preserving products and restricted
inverse images and satisfying $VL(S)\subseteq L(VS)$ for
integral $V$. For $K=U\cap\ker A$, $S=BK$, we have
\[
 L(K)=P(U)\cap\ker A=P(K),\qquad BP(K)\subseteq L(S).
\]
Purity gives $\widehat{BP(K)}\subseteq L(S)$. By the kernel
calculation above,
\[
 r(\widehat{BP(K)})=r(K)-r(K\cap\ker B)=r(S)=r(L(S)).
\]
The two projections at depth $m$ are nested and have equal
length $mr(S)$. Faithfulness gives $L(S)=\widehat{BP(K)}=P(S)$.
The inverse image rule with $V=I$ gives preservation of meets.
Hence $L$ is an isometry for the rank distance on pure objects,
and equality extends to the generated closure. In particular
Proposition~\ref{stackedlift} and the consecutive digits give
the same pure objects at each prime.

For all primes together, use \eqref{preindex} in
\eqref{digitbounds}. The weighted sums of the two errors
are at most $mC(W,U)/(s+m)$ and $mC(A,U)/(t+m)$,
respectively, where $C(V,U)$ denotes the right side of
\eqref{preindex}. In particular the limits commute with
any substitution preserving the finite diagrams on
generating steps, by applying the substitution to each
block first. This verifies the passage to the pure words
in Lemma~\ref{mixedwindows} directly from the rank
estimates on products of steps.

\proofstep{The index before choosing the height}
For a word $S=BK$, $K=U\cap\ker A$, and an integral
map $T$, set $W_T=\binom A{TB}$. Write
\[
 R_m=\ker(A|_{U_m}),\qquad K_m=P_m(K),\qquad
 D_{p,m}(T,S)=[P_m(TS):TP_m(S)]_p .
\]
Write $d_m(V,U)$ for the defect in \eqref{digitinput}.
Every term here uses the same prime and the same depth.
In particular $K_m\le R_m$, and purity gives
\[
 \begin{aligned}
 |R_m|_p-|K_m|_p&=d_m(A,U),\\
 |TB R_m|_p&=|W_TU_m|_p-|AU_m|_p\\
           &=m r(TS)+d_m(A,U)-d_m(W_T,U).
 \end{aligned}
\]
The first identity uses rank-nullity on $U_m$, the
second the projection of the joint image onto its first
coordinates. Since
\[
 TBK_m\le TP_m(S)\le P_m(TS),\qquad
 |TB R_m|_p-|TBK_m|_p\le d_m(A,U),
\]
we obtain
\[
 0\le D_{p,m}(T,S)
   =m r(TS)-|TP_m(S)|_p
   \le d_m(W_T,U).
\]
Here $TP_m(S)$ is the ordinary image of the projection
of the fixed pure lift, before saturation. By
\eqref{completeclength} the left-hand defect increases
to $[(TS)^\circ:TS^\circ]_p$. Apply \eqref{preindex}
to $W_T$ and use monotone convergence to get
\[
 \sum_p(\log p)[(TS)^\circ:TS^\circ]_p
 \le C(W_T,U).
\]
Thus the indices of the integral maps on words are
finite in the required weighted sum before any choice
of a height. For the field version apply this calculation
to $eS$ and $[T]_\omega$ before using \eqref{fieldweights}.

\proofstep{A common depth for finitely many primes}
For the construction of the lift one can obtain
\eqref{digitinput} without computing any supporting slope.
Keep the compatible pure steps and put
\[
 d_{p,n}=n\,r(VU)-|VU_n|_p,\qquad
 C_0(V)=k\log 2+\sum_j\log\left(1+\sum_i|V_{ji}|\right)
\]
for a matrix with $k$ columns. It suffices that for
each finite set $P$ of primes and $\eta>0$ there be
arbitrarily large $n$ and numbers $g_p$ such that
\begin{equation}\label{sparsedepths}
 g_p\ge0,\qquad |d_{p,n}-g_p|\le\eta\quad(p\in P),
 \qquad \sum_{p\in P}(\log p)g_p\le C_0(V).
\end{equation}
Indeed $d_{p,0}=0$ and $d_{p,n}$ is concave in $n$
by the layer inclusions. A negative increment would
force $d_{p,n}\to-\infty$, contradicting
\eqref{sparsedepths} with $P=\{p\}$ and $\eta=1$.

Thus for every $j$ and every such $n\ge j$,
\[
 0\le\sum_{p\in P}(\log p)d_{p,j}
 \le C_0(V)+\eta\sum_{p\in P}\log p .
\]
Let $\eta$ decrease to zero before enlarging $P$.
This gives \eqref{digitinput} with
$0\le d_{p,j}\le C_0(V)/\log p$ uniformly in $j$.

For \eqref{sparsedepths} retag constant steps by cuts
$-1,1$ for full and zero respectively. In
Theorem~\ref{finiteraygraph} take $m=n$, all $H_a=n$,
$c=0$ and $\xi=n^3$. For $g_p=J(W_0)-J_p(W_0)$ the
comparison there gives
\[
 |d_{p,n}-g_p|\le
 \frac1{2n\sqrt{2\pi}}\sum_{\|x_i\|>0}\|x_i\|^{-1}.
\]
Use $J_p\le J$ for the sign. In \eqref{entropyheight}
Jensen's inequality contributes at most $\log 2$ on each
of the first $k$ coordinates and at most
$\log(1+\sum_i|V_{ji}|)$ on output coordinate $j$.
The error allowed there can be sent to zero at
fixed $W_0,P$ since $g_p$ is independent of the
supporting weights. This gives \eqref{sparsedepths}
even on any prescribed unbounded sequence of depths.
A finite list of matrices and steps can use the same
$n$ by taking the maximum of the finitely many error
constants.

In particular, writing $\tau=(U',A',B')$,
$W'=\binom{A'}{B'}$, \eqref{differentmargins} gives
\[
 \begin{aligned}
 &\sum_p(\log p)\big(
 [D_{s,t}(\sigma):D_{a,b}(\tau)]_p
       -m(r(S)-r(S\cap S'))\big)_+\\
 &\hspace{40mm}\le
       \frac{mC_0(A)}{t+m}+\frac{mC_0(W')}{a+m}.
 \end{aligned}
\]
The positive part is taken at each prime before
summation. For $S\le S'$ this bounds the full directed
loss. In general the rational rank difference has
to be removed before summing.

\par{Here is a quantitative version of the passage to a pure
lift in Lemma~\ref{mixedwindows}. It allows us to recover
each fixed quotient from tests of the form \eqref{precision}
with one common dilation and one precision, uniformly in
the prime. We work with the rank and pure lift laws of
Proposition~\ref{commonranks}.}

Write a rational word in the form \eqref{rowpresentation},
\[
 U=\prod_{i=1}^k F_{x_i}(b_i),\qquad
 K=U\cap\ker A,\qquad S=BK ,
\]
where $A,B$ are integral. At a fixed prime write $U_j,K_j,S_j$
for the projections of their pure lifts at precision $j$.
Write $|X|_p$ for length, $[X:Y]_p=|X|_p-|X\cap Y|_p$
in a quotient and $\delta_p$ for the sum of the two directed
losses. Use the defects $d_j(T,V)$ of
Lemma~\ref{twoprecisionkernel}, and put
\[
 D_p(T,V)=\sup_j d_j(T,V)=[(TV)^\circ:TV^\circ]_p .
\]
For integers $m\ge1$, $s\ge0$ set $h=s+m$, $n=2s+m$.
Consider the output at precision $m$ of the single system
\begin{equation}\label{precisionword}
 Q=\{y\bmod p^m:\ z\in U_n,\ Az=0\bmod p^n,\
                     Bz=p^s y\bmod p^h\}.
\end{equation}
As usual $z$ is eliminated. One may lift $y$ to precision
$n$ and use an error variable in $O_h$ in the last equation.

\begin{proposition}[Directed errors for a single presentation]\label{wordwindow}
The two directed losses satisfy
\begin{align}
 [Q:S_m]_p&\le d_h(A,U)-d_s(A,U),\notag\\
 [S_m:Q]_p&\le d_h(B,K)-d_s(B,K).\label{twowordloss}
\end{align}
In particular
\begin{equation}\label{worduniform}
 \delta_p(Q,S_m)\le
 \frac{m}{s+m}\big(D_p(A,U)+D_p(B,K)\big).
\end{equation}
The factor $m/(s+m)$ is optimal even on free modules
of rank two.
\end{proposition}
\begin{proof}
Let $R=\ker(A|_{U_n})$, $Z_j=\pi_{nj}R$ for $0\le j\le h$,
using the zero quotient at $j=0$.

Then $K_j\le Z_j$. In the
output coordinates write $\Lambda$ for the unit lattice.
For $X\le U_h$ put
\[
 \mathcal T(X)=p^{-s}\big(BX\cap(p^s\Lambda/p^h\Lambda)\big)
                    \subseteq\Lambda/p^m\Lambda .
\]
Here $p^{-s}$ identifies the two quotients. Thus
$Q=\mathcal T(Z_h)$ and $Q_0=\mathcal T(K_h)$ lies
in both $Q$ and $S_m$, by purity of $S^\circ$. Projecting
$BK_h$ to precision $s$ gives
\[
 |Q_0|_p=|BK_h|_p-|BK_s|_p
          =m r(S)-d_h(B,K)+d_s(B,K).
\]
This proves the second inequality.

For the first put
\[
 W=Z_h/K_h,\qquad Y=Z_h\cap B^{-1}(p^s\Lambda/p^h\Lambda).
\]
The map $z\mapsto p^{-s}Bz$ on $Y$ induces a surjection
\[
            Y/(Y\cap K_h)\longrightarrow Q/Q_0 .
\]
The source embeds in $W$ and the target is killed by
$p^m$. On any subobject $W'$ of $W$ the length of
$W'/p^mW'$ equals that of the kernel of $p^m$ on $W'$.
This kernel lies in the corresponding kernel on $W$.
Consequently
\[
      [Q:S_m]_p\le |Q/Q_0|_p\le |W|_p-|p^mW|_p .
\]
Multiplication by $p^m$ at precision $h$ is projection
to $s$ followed by translation into the last $s$ layers.
Purity gives $K_h\cap(p^m\Lambda_U/p^h\Lambda_U)=p^mK_h$
in the input lattice $\Lambda_U$.

In fact the image of $p^m$ on $Z_h/K_h$ is
\[
 \frac{p^m Z_h}{p^m Z_h\cap K_h}
 =\frac{p^m Z_h}{p^m K_h}\simeq \frac{Z_s}{K_s},
\]
where the isomorphism sends $p^m z+p^m K_h$ to
$\pi_{hs}z+K_s$ for $z\in Z_h$. Indeed $\pi_{hs}Z_h=Z_s$
and $\pi_{hs}K_h=K_s$. Also $p^m(z-k)=0$ at depth $h$
if and only if $\pi_{hs}(z-k)=0$ at depth $s$.
Thus projection is applied to $z$ before multiplication
by $p^m$, or equivalently one translates the last $s$
layers back by $m$.

Thus
$|p^mW|_p=|Z_s|_p-|K_s|_p$. By \eqref{exactkernelgap},
\[
 |W|_p-|p^m W|_p
   =\big(d_n(A,U)-d_{n-h}(A,U)\big)
       -\big(d_n(A,U)-d_{n-s}(A,U)\big)
   =d_h(A,U)-d_s(A,U).
\]
Finally $j\mapsto d_j(T,V)$ is concave by \eqref{incsat}
applied to $TV^\circ$, and $d_0=0$. Hence
$d_h-d_s\le(m/h)d_h$, proving \eqref{worduniform}.

For equality take
\[
 U^\circ=\Z_p^2,\qquad A(x,y)=p^h x,\qquad B(x,y)=(x,p^h y).
\]
Then $Q$ is the
first axis at precision $m$, since $x$ ranges over the
multiples of $p^s$. The pure output $S_m$ is the second
axis. Both losses are $m$ and both total defects are $h$.
\end{proof}

Use $C(T,U)$ from Section~\ref{stepindexbound}, so the entropy of
the input coordinates is $\sum_i b(r(U_i))$. Write
$W=\binom A B$. Before choosing any invariant height we get
\begin{equation}\label{graphbudget}
 \sum_p(\log p)\delta_p(Q,S_m)
 \le\frac{m}{s+m}\big(C(A,U)+C(W,U)\big).
\end{equation}
Indeed project $WU^\circ\le(WU)^\circ$ onto the first
block. The two kernels are $BK^\circ$ and $(BK)^\circ$
in the second block. Hence $D_p(B,K)\le D_p(W,U)$ by
\eqref{closedexact}. Apply \eqref{matrixindexbound} to
$A,W$ in \eqref{worduniform}. At $s=0$ this recovers
the distance estimate of \eqref{presentationloss}.

\begin{proposition}[Summing the errors over primes]\label{depthsum}
For the same $A,B,U$ use $Q_{s,m}$ for the output of
\eqref{precisionword}. In the model of
Theorem~\ref{weightedcut} put
\[
 \begin{aligned}
 E_{p,j}&=d_j(A,U)+d_j(B,K),&
 E_j&=\sum_p(\log p)E_{p,j},\\
 E_\infty&=\mathcal L(A,U)+\mathcal L(B,K),&
 H&=\sum_i b(r(U_i))+C_A(r(AU))+C_B(r(S)).
 \end{aligned}
\]
The last two terms are the optimized ones in
\eqref{weightedrowcost}. Then
\begin{align}
 E_\infty+h(AU)+h(S)+h(K\cap\ker B)&\le H,
                         \label{twocutprice}\\
 \sum_{s\ge0}\sum_p(\log p)\delta_p(Q_{s,m},S_m)
 &\le mE_\infty-\sum_{j=0}^{m-1}E_j .\label{allsurplus}
\end{align}
Moreover for fixed inputs and matrices,
\begin{equation}\label{uniformdepthtail}
 \lim_{s\to\infty}\sup_{m\ge1}\frac{s+m}m
 \sum_p(\log p)\delta_p(Q_{s,m},S_m)=0 .
\end{equation}
All depths here are integers.
\end{proposition}
\begin{proof}
Use the same height twice, first on $A$ with domain
$U$ and then on $B$ with domain $K$.

The intermediate
$h(K)$ cancels. Apply the step bound on $U$.
By monotone convergence $E_j\uparrow E_\infty$.
For any $m\ge1$ and $s\ge0$, \eqref{twowordloss}
bounds the inner sum of \eqref{allsurplus} by
$E_{s+m}-E_s$. Thus through $s=N-1$ the bound is
\[
       \sum_{j=0}^{m-1}(E_{N+j}-E_j).
\]
Let $N$ increase. For the uniform assertion take
$u=\lfloor s/2\rfloor$. Concavity gives
\[
 E_{s+m}-E_s
 \le\frac{m}{s+m-u}(E_{s+m}-E_u)
 \le\frac{2m}{s+m}(E_\infty-E_u).
\]

This tends to zero after the indicated normalization.
For a bound valid also on varying inputs take $u=0$
in the first inequality, obtaining $mH/(s+m)$.
Here $H\le C(W,U)$ by taking $t=1$ in both infima,
so the term $C(A,U)$ in \eqref{graphbudget} can be omitted. The earlier estimate does not
require a chosen height.

For sharpness fix a prime $p$ and take the full input
on two coordinates,
\[
 A(x,y)=p^a x,\qquad B(x,y)=(x,p^b y),\qquad a,b\ge0.
\]
The pure output is the second axis. The first output
has length $\min(m,(a-s)_+)$, since $x$ is divisible
by $p^s$ and $p^a x=0\bmod p^{2s+m}$. The second
axis loses exactly $\min(m,(b-s)_+)$ by division
after imposing divisibility by $p^s$. These are the
two increments in \eqref{twowordloss}. At other primes
both losses vanish. Thus \eqref{allsurplus} is exact
for all $m$ at once. With $m$ fixed and $a=b=s+m$
the normalized loss in \eqref{uniformdepthtail} before
taking the limit equals $E_\infty=2(s+m)\log p$.
Consequently the little-oh improvement relative to $E_\infty$
cannot be uniform in the matrices.
\end{proof}

In the numerical formulas below we retain the common system
of Proposition~\ref{commonranks}, in particular the upper
ray images of Theorem~\ref{finiteraygraph} at every precision
and the rational integral \eqref{recoverstep}. The graph
estimate \eqref{graphbudget} is used on the actual pure steps.
For a constant marginal at cut zero the upper image and the
pure step are both full.

To use only numerical tests, replace each factor of $U_n$
by the image in $O/O_n$ of
\[
          O\cap p^{\xi b_i}N_p(\xi x_i).
\]
Denote the resulting output by $Q_\xi$. By modularity this
input is the intersection of the two tagged images at
precision $n$, as in \eqref{replicasteps}. It contains
the original factor. For $G_i$ of law
$\mathcal N(0,\|x_i\|^2)$ the excess length is
\[
 \mathbb E\!\left[
  1_{\{b_i-n/\xi<G_i<b_i\}}\big(n-\xi(b_i-G_i)\big)\right]
 \le\frac{n^2}{2\xi\sqrt{2\pi}\|x_i\|}
                  \qquad(\|x_i\|>0).
\]

This is the ray calculation preceding \eqref{rayrep}
with the limiting length subtracted, followed by integration
against the maximum density. For $\|x_i\|=0$ the excess
vanishes once $\xi b_i\ge n$ if $b_i>0$, and always if
$b_i\le0$. Equations and projection contract the loss.
For fixed $m$, take $\xi=n^3$ to obtain, for large $s$,
\begin{equation}\label{uniformpresentation}
 \sup_p\delta_p(Q_{n^3},S_m)
 \le \frac{m\big(C(A,U)+C(W,U)\big)}{(s+m)\log 2}
   +\frac1{2n\sqrt{2\pi}}\sum_{i:\|x_i\|>0}\frac1{\|x_i\|}.
\end{equation}
The assertion with the approximated inputs is uniform in
$p$. The weighted sum in \eqref{graphbudget} uses the
actual pure inputs.

For any finite diagram on words, lift all its outputs
first to one integral precision $m$ above the desired
quotients. Use \eqref{precisionword} for each occurrence,
with the same $s$ and $\xi$. By the calculation with auxiliary variables
of Section~\ref{rankgraphs} the error in the resulting length
is at most the sum of \eqref{uniformpresentation} over
these occurrences.

For an occurrence in $O_a/O_e$ take $m\ge e-a$, project
the approximation to depth $e-a$ and translate its complete
presentation by $a$. These operations do not increase the
error. Raise the common precision to dominate all translated
auxiliary equations by adjoining the error variables of
Lemma~\ref{mixedwindows}. This changes neither the retained
quotient nor its error.

Each approximating length is a
difference of two numerical ranks with the denominator
correction of Lemma~\ref{mixedwindows}. In particular a
substitution preserving these ranks gives identical lengths
on the pure words by a single limit $s\to\infty$.

\begin{lemma}[Error from approximating the input steps]\label{raywindow}
Let $U^+_j$ denote the approximating product at precision
$j$ with the same dilation $\xi$ at all precisions. Put
\[
 e_i(j)=\mathbb E\!\left[
 1_{\{G_i<b_i\}}\big(j-\xi(b_i-G_i)\big)_+\right].
\]
Then
\begin{equation}\label{raywindowbound}
 0\le |Q_\xi|_p-|Q|_p
 \le\sum_i\big(e_i(n)-e_i(n-m)\big)
 \le\frac{m(2n-m)}{2\xi\sqrt{2\pi}}
       \sum_{i:\|x_i\|>0}\frac1{\|x_i\|},
\end{equation}
where the last inequality assumes $\xi b_i\ge n$ for
the positive cuts of zero variance.

In particular $\xi=n^2$
suffices for an $O(1/n)$ error at fixed $m$.
\end{lemma}
\begin{proof}
Let $W'=U_n^+/U_n$. In $U_n^+$ impose the first
congruence of \eqref{precisionword} and $Bz=0\bmod p^s$,
obtaining $Y$. The homomorphism $z\mapsto p^{-s}Bz\bmod p^m$
induces a surjection from $Y/(Y\cap U_n)\le W'$ onto
$Q_\xi/Q$. As in \eqref{twowordloss} this contributes at most
$|W'|_p-|p^mW'|_p$. The two lengths are
\[
 |W'|_p=\sum_i e_i(n),\qquad
 |p^mW'|_p=|U^+_{n-m}|_p-|U_{n-m}|_p=\sum_i e_i(n-m).
\]
Indeed $U_n^+$ projects onto $U^+_{n-m}$ since the ray
is fixed, and $U_n$ is the projection of a pure object.
For $\sigma_i=\|x_i\|>0$ integrate the Gaussian density
$f_i$ to get
\[
 e_i(n)-e_i(n-m)=\frac1\xi\int_0^n
       \min(m,n-t) f_i(b_i-t/\xi)\,dt .
\]
Use $f_i\le 1/(\sigma_i\sqrt{2\pi})$.

For sharpness at a given prime and precision take a
single nonconstant ray at cut zero in the $x$ coordinate
and the full $y$ coordinate. Take
\[
 A(x,y)=x-p^s y,\qquad B(x,y)=y.
\]
The equations require $x=p^{2s}u\bmod p^n$ for retained
output $u\bmod p^m$, and conversely $y=p^s u$ works.
Thus the output length is the input length in the $x$
coordinate at $n$ minus that at $2s=n-m$. The middle
bound in \eqref{raywindowbound} is attained. As
$n/\xi\to0$ the density in the integral tends uniformly
to its maximum, so the final constant is sharp as well.
\end{proof}

\Needspace{4\baselineskip}\proofstep{A finite approximation to the sum of local indices}
Keep the presentation of $S$ fixed and let $T$ be an
integral matrix on the output coordinates. Present $TS$
using $A,TB$ on the same $U$. For an integer $N\ge2$ take
\[
     m=N,\qquad s=N^2,\qquad n=2N^2+N,\qquad \xi=N^5 .
\]
For $R=S,TS$ denote the corresponding $Q_\xi$ at $p$
by $\widetilde R_{p,N}$. Define
\[
 c_{p,N}=
 \begin{cases}
 (|\widetilde{TS}_{p,N}|_p-|T\widetilde S_{p,N}|_p)_+,
      &p\le N,\\
 0,&p>N .
 \end{cases}
\]
Both lengths use just the numerical ranks at precision
$n$ by Lemma~\ref{mixedwindows}. The second uses the
image under $T$ after eliminating the input variables.

\begin{proposition}[Convergence of the weighted local losses]\label{globalwindow}
Assume \eqref{graphbudget} and \eqref{preindex} for all
enlarged matrices and the finite ray identities in the proof of
Theorem~\ref{finiteraygraph}, on the same pure generators.
For each fixed presentation and $T$,
\begin{align}
 \sum_{p\le N}(\log p)|c_{p,N}-d_N(T,S)|&\ll_{A,B,U,T} N^{-1},
        \label{truncatedwindow}\\
 \lim_{N\to\infty}\sum_p(\log p)|c_{p,N}-D_p(T,S)|&=0 .
        \label{wholewindow}
\end{align}
\end{proposition}
\begin{proof}
For $R=S,TS$ apply \eqref{graphbudget} to the pure
inputs and \eqref{raywindowbound} to their approximations.
The Chebyshev bound~\cite[Theorem~9]{rosser} gives
\[
 \sum_{p\le N}(\log p)\delta_p(\widetilde R_{p,N},R_N)
 \ll_{A,B,U,T}
 \frac{m}{s+m}+\frac{mn}{\xi}\sum_{p\le N}\log p
 \ll N^{-1}.
\]

Now $d_N(T,S)=|(TS)_N|_p-|TS_N|_p\ge0$. Length,
image under $T$ and positive part are contractions in
their respective distances. This proves
\eqref{truncatedwindow} without any inclusion between the
two approximating outputs. Also
\[
 TBK^\circ\le TS^\circ\le (TS)^\circ,\qquad
 \sum_p(\log p)D_p(T,S)\le C\left(\binom A{TB},U\right)
\]
by \eqref{presentationloss}. Hence
$1_{\{p\le N\}}d_N(T,S)\uparrow D_p(T,S)$ in weighted
$\ell^1$ by monotone convergence.

This proves
\eqref{wholewindow}. The rate in \eqref{truncatedwindow}
concerns only the truncated defects. The prime cutoff
is important here since the raw excess of a nonconstant
ray at fixed precision and dilation is positive and
independent of $p$.
\end{proof}

\proofstep{One presentation and no truncation in the primes}
There is an alternative that uses only the approximation to $S$.
In the preceding construction one in fact has
$T\widetilde S_{p,N}\subseteq\widetilde{TS}_{p,N}$,
since the same $z$ works on multiplying the output equation by
$T$. We now replace the second space by a number computed over
$\Q$. Put $W=\binom A B$ and
\[
 C_0=k\log2+\sum_j\log\left(1+\sum_i|W_{ji}|\right).
\]

For the rational calculation only, retag each zero-variance
factor by the zero flag at cut $-1$ or $1$ according as the
original step was full or zero. This does not change $U$.
Let $U(t)$ increase all the resulting cuts by $t$ and put
\[
 R_\epsilon=\epsilon^{-1}\int_0^\epsilon
       r\big(TB(U(t)\cap\ker A)\big)\,\dd t,\qquad 0<\epsilon<1.
\]
If $J_V(c)$ denotes \eqref{recoverstep} for $V$ with $r_V$
output coordinates and these tags, write
\[
 D_\epsilon(V)=r_V-\frac{J_V(\epsilon)-J_V(0)}\epsilon .
\]

By subtracting the ranks with and without the output,
\begin{equation}\label{rankbelow}
 R_\epsilon=D_\epsilon\left(\binom A{TB}\right)-D_\epsilon(A),
 \qquad
 0\le r(TS)-R_\epsilon\le
 \frac{\epsilon}{2\sqrt{2\pi}}\sum_{i:\|x_i\|>0}\frac1{\|x_i\|}.
\end{equation}
Indeed the loss at $t$ is at most $r(U)-r(U(t))$ by
intersection and projection. Integrate the marginal density
bound. The retagging prevents loss of a full atom at zero.

\begin{theorem}[The total index from one presentation]\label{oneindex}
Use the hypotheses of Proposition~\ref{globalwindow}.
With $Q_\xi$ computed for $A,B$ at the prime in question
and at the original cuts, put
\[
 a_p=\big(mR_\epsilon-|TQ_\xi|_p\big)_+ .
\]
As $s,m\to\infty$, $m\epsilon\to0$ and
$m(2s+m)/\xi\to0$ we have
\begin{equation}\label{noindexcut}
     \sum_p(\log p)|a_p-D_p(T,S)|\longrightarrow0 .
\end{equation}
In particular one may take $m=s=N$, $\epsilon=N^{-2}$
and $\xi=N^3$ for $N\ge2$. Furthermore
\begin{equation}\label{indexsup}
 \sum_p(\log p)D_p(T,S)
  =\sup_{P,m,s,\xi,\epsilon}
        \left(\sum_{p\in P}(\log p)a_p-\frac{m C_0}{s+m}\right).
\end{equation}

Here $P$ is finite, $m,\xi$ are positive integers, $s$ is
a nonnegative integer and $0<\epsilon<1$ is rational.
All parameters are common to the primes in $P$.
\end{theorem}
\begin{proof}
Write $\Delta_p(V,F)=d_{s+m}(V,F)-d_s(V,F)$ at this prime.
Set $\rho_\xi=\sum_i(e_i(n)-e_i(n-m))$ as in
Lemma~\ref{raywindow}. Then
\begin{equation}\label{oneloss}
 -m(r(TS)-R_\epsilon)-\Delta_p(A,U)-\rho_\xi
 \ \le\ a_p-d_m(T,S)\ \le\ \Delta_p(B,K).
\end{equation}

In fact $Q\subseteq Q_\xi$ and the excess is at most
$\rho_\xi$. By \eqref{twowordloss} and contraction under $T$,
\[
 [TQ_\xi:TS_m]_p\le \Delta_p(A,U)+\rho_\xi,\qquad
 [TS_m:TQ_\xi]_p\le\Delta_p(B,K).
\]
Subtract $d_m(T,S)=m r(TS)-|TS_m|_p$ before taking
positive part. This proves \eqref{oneloss} since $d_m\ge0$.

Each increment is bounded by the tail beyond $s$ of its
convergent sequence. Since $n=2s+m$ and $mn/\xi\to0$,
we have $n/\xi\to0$. Thus $\xi b_i\ge n$ eventually
for every positive cut of zero variance in the original list.
By \eqref{rankbelow} and \eqref{raywindowbound},
\[
 m(r(TS)-R_\epsilon)\ll_U m\epsilon,\qquad
 \rho_\xi\ll_U m(2s+m)/\xi .
\]
Both tend to zero, giving pointwise convergence. For domination only the upper estimate
is needed. Uniformly in all parameters
\[
     0\le a_p\le D_p(T,S)+D_p(B,K).
\]
For $S=BK$ the inclusion $TBK^\circ\subseteq TS^\circ$ gives
\[
 D_p(T,S)\le [(TBK)^\circ:TBK^\circ]_p.
\]
For $C=TB$ and $C=B$, \eqref{presentationloss} gives
\[
 0\le d_j(C,K)\le d_j\left(\binom A C,U\right).
\]
For each of the two matrices on the right, \eqref{preindex}
bounds the sum with weights $\log p$ uniformly in $j$.
Since $d_j(C,K)\uparrow D_p(C,K)$, monotone convergence
gives summability for both terms. This proves \eqref{noindexcut}. The ray error
occurs only in the lower estimate and is never summed over
all primes.

For any finite $P$ use concavity as in
Proposition~\ref{wordwindow} to obtain
\[
 \sum_{p\in P}(\log p)\,\Delta_p(B,K)
 \le \frac{m}{s+m}\sum_p(\log p)D_p(B,K)
 \le \frac{m C_0}{s+m}.
\]
This gives one inequality of \eqref{indexsup}. For the
reverse, take $m=N$, $s=N^2$, $\xi=N^4$, $\epsilon=N^{-2}$
on a fixed $P$, let $N\to\infty$, then increase $P$.
\end{proof}

Thus an upper bound on the total index of this word is
equivalent to the same bound on every expression on the
right of \eqref{indexsup}. For each prime there is only
one output to measure. In Lemma~\ref{mixedwindows} retain
$Ty$ in place of $y$, using a new output equation at $m$.
The rank subtraction then computes $|TQ_\xi|_p$ directly.
In particular all these comparisons involve finitely many
global and local matrix values. No rate for the tail of the
true indices follows from this equivalence.

\proofstep{The index from the prime functionals alone}
There is a second way to avoid a cutoff. It uses two
values of the same matrix, interchanging two precisions.
No global rank or previously selected height occurs in
the formula for the approximants.

Keep $K=U\cap\ker A$, $S=BK$, $h=s+m$, $n=2s+m$.
Give a zero-variance input the zero partition filtration and cut
$-1$ or $1$ according as its step is full or zero.
For $\xi\ge n$ put
\[
 M(C)=
 \begin{pmatrix}
 I&I&0&0\\
 0&-C&I&0\\
 0&-TB&0&I
 \end{pmatrix},
 \qquad M=M(A)\oplus M\left(\binom A B\right).
\]
Use the following column tags (partition filtration, shift), repeating
a precision on all output coordinates of its indicated group:
\[
 \begin{array}{c|cccc}
  &1&2&3&4\\ \hline
 M(A)&(\xi x_i,-\xi b_i-n)&(0,0)&(0,-n)&(0,-d_-)\\
 M(\binom A B)&(\xi x_i,-\xi b_i)&(0,0)&
             (0,-n),(0,-s)&(0,-d_+)
 \end{array}
\]
Denote the values of $J_p,J$ by $F_p(d_-,d_+),F(d_-,d_+)$
respectively, and put
\[
        c_p^*=\big(F_p(h,s)-F_p(s,h)\big)_+ .
\]

\begin{theorem}[Interchanging the two precisions]\label{indexexchange}
Under the hypotheses of Proposition~\ref{globalwindow},
$c_p^*$ increases weakly with $\xi$ at fixed $m,s$.
One has $F(h,s)\le F(s,h)$ and
\begin{equation}\label{exchangeconvergence}
 \sum_p(\log p)\left|c_p^*-D_p(T,S)\right|
     \longrightarrow0
 \qquad\left(m,s\to\infty,\quad mn/\xi\to0\right).
\end{equation}
For $W=\binom A B$ put
$C_* = 2k\log2+\sum_{V=A,W}\sum_j\log(1+\sum_i|V_{ji}|)$,
where the two matrices are counted with multiplicity.

Then
\begin{equation}\label{exchangesup}
 \mathcal L(T,S)=
 \sup_{P,m,s,\xi}\left\{\sum_{p\in P}(\log p)c_p^*
                          -\frac{m C_*}{s+m}\right\}.
\end{equation}
Here $P$ ranges over finite prime sets, $m\ge1$, $s\ge0$,
$\xi\ge n$ are integers, and neither the matrix nor the
shifts depend on the prime.
\end{theorem}
\begin{proof}
Write $L_i(\xi)=p^{\xi b_i}N_p(\xi x_i)$. At precision
$n$ let $U^-$ and $U^+$ be the products of the images of
\[
           O\cap p^n L_i(\xi),\qquad O\cap L_i(\xi)
\]
respectively.

We have
\begin{equation}\label{exchangesandwich}
                   U^-\le U_n\le U^+ .
\end{equation}
In the notation of the proof of Theorem~\ref{finiteraygraph}, at depth $n$
our two factors are $P_{\xi,n}$ and $P_{\xi,0}$.
For $\eta\ge\xi$ we have
\[
 P_{\xi,n}\le P_{\eta,n}\le P_{\eta,0}\le P_{\xi,0}.
\]
The middle two terms tend to the same projected pure step
as $\eta\to\infty$. Here the constant factors have already
been moved to cuts $\pm1$. Taking products gives
\eqref{exchangesandwich} and the opposite monotonicities
of the two inputs.

Write $Q^-(TB),Q^+(B)$ for \eqref{precisionword} with
the indicated inputs and output matrices. We claim
\begin{equation}\label{exchangeoutputs}
       F_p(h,s)-F_p(s,h)=|Q^-(TB)|_p-|TQ^+(B)|_p .
\end{equation}
The two blocks of $M$ have disjoint output coordinates.
At precision $n$ their joint image is the direct product
of their images, and the floor dimensions add. Hence the
local value is the sum of the two block values. The same
additivity holds pointwise in the global rank integral.

Apply the graph calculation of Theorem~\ref{finiteraygraph}
at depth $n$ with $V=\binom C{TB}$. Use $c=n$ in the first
block and $c=0$ in the second. Let $H$ list the output
precisions of the two lower groups in the block, including
$d$ on the last $q$ coordinates. Since $0\le H_a\le n$,
the value of this block is
\[
 \sum_i\mathbb E(\xi(G_i-b_i)-c)_+
   +\ell_H(VP_{\xi,c})-\sum_a H_a .
\]
Here $P_{\xi,c}$ denotes the product of the corresponding
intersections in $O/O_n$. Thus changing $d$ from $s$ to $h$ subtracts $mq$ in
addition to the increment of the image length.

On increasing $d$ from $s$
to $h$ the length increment is the length of
\[
  p^{-s}TBz\bmod p^m,\quad
  Az=0\bmod p^n,\quad TBz=0\bmod p^s ,
\]
with $Bz=0\bmod p^s$ also imposed in the second block.
Indeed this is the kernel of projection to the old
image. In that block the extra condition implies the
one on $TBz$ and gives exactly $TQ^+(B)$. The changes
in the sums of the precisions cancel. This proves
\eqref{exchangeoutputs} and the monotonicity assertion.

In the global integral the change in each block is
confined to $-h<t\le-s$. There the first-coordinate
graph is present and the identity on the $A$ output coordinates is
absent. The identity on the $B$ output coordinates of the second
block is present. Thus the change on increasing $d$
is the integral of
\[
 r\big(TB(V_\pm(t)\cap\ker A)\big)-\#\{\text{output coordinates of }TB\},
\]
where
\[
 V_\pm(t)=\prod_i F_{x_i}(b_i+(t+c_\pm)/\xi),
 \quad c_-=n,\quad c_+=0 .
\]
Since $V_-(t)\le V_+(t)$, the first increment is no larger
than the second.

To see the increment, divide out the $B$ identity
coordinates when they occur. With $a$ in the first
tagged product $V_\pm(t)$ and $z$ unrestricted, the
image without the last identity has coordinates $(a+z,-Az,-TBz)$. Projection to
the first two coordinates has kernel of rank
$r(TB(V_\pm(t)\cap\ker A))$, since $z=-a$ there.
Adjoining the last identity replaces this kernel by the
entire last block. Increasing its precision removes that
identity. The two constant terms therefore cancel, and
\[
 F(h,s)-F(s,h)
 =\int_{-h}^{-s}
 \left(r(TB(V_-(t)\cap\ker A))
      -r(TB(V_+(t)\cap\ker A))\right)\,\dd t\le0 .
\]

In particular $c_p^*\le F(s,h)-F_p(s,h)$, so the
supporting entropy estimate at just one of the two
lists bounds all finite weighted sums of $c_p^*$.

Put $\Delta_p(V,X)=d_{s+m}(V,X)-d_s(V,X)$.
As in Lemma~\ref{raywindow}, changing from the pure
input to $U^+$ enlarges the second output by at most
\[
 R=\frac{m(2n-m)}{2\xi\sqrt{2\pi}}
                        \sum_{i:\|x_i\|>0}\frac1{\|x_i\|}.
\]
Changing to $U^-$ shrinks the first output by at most
the same amount. Indeed the loss is a quotient of a
subobject of $Z=U_n/U^-$, killed by $p^m$. Hence its
length is bounded by
\[
 |Z|_p-|p^m Z|_p=m r(U)-|\pi_m U^-|_p
\]
since $p^m U_n$ is the kernel of projection $\pi_m$
by purity. By the ray formula preceding \eqref{rayrep}
the difference on coordinate $i$ is
\[
 \mathbb E\left[1_{\{G_i\ge b_i\}}
               \min\{m,(n-\xi(G_i-b_i))_+\}\right].
\]
It vanishes on the retagged constants. Otherwise integrate
against the maximum Gaussian density and use
$\int_0^n\min(m,n-t)\,\dd t=m(2n-m)/2$.

Subtract $d_m(T,S)=|(TS)_m|_p-|TS_m|_p$ in
\eqref{exchangeoutputs}. Apply \eqref{twowordloss}
with $TB$ and $B$, respectively. Since $d_m(T,S)\ge0$,
taking the positive part gives
\begin{equation}\label{exchangedirected}
 \begin{aligned}
 -\Delta_p(A,U)-\Delta_p(TB,K)-2R
 &\le c_p^*-d_m(T,S)\\
 &\le\Delta_p(A,U)+\Delta_p(B,K).
 \end{aligned}
\end{equation}
Each increment is at most the tail of the corresponding
finite defect beyond $s$. This gives pointwise convergence.
The upper bound contains no $R$ and gives the summable
majorant $D_p(T,S)+D_p(A,U)+D_p(B,K)$ with weight
$\log p$ by \eqref{presentationloss} and \eqref{preindex}.
Dominated convergence proves \eqref{exchangeconvergence}.

Finally the weighted sum of the upper errors is at
most $m C_* /(s+m)$ by the proof of \eqref{graphbudget}
and $b(u)\le\log2$. This gives the upper bound in
\eqref{exchangesup}. Take $m=N$, $s=N^2$, $\xi=N^4$
for $N\ge3$ and then exhaust the primes for the reverse
bound.
\end{proof}

\proofstep{The full prime sum from the binary tests}
Use the choices of Proposition~\ref{crossmodel} and
the hypotheses of Theorem~\ref{indexexchange}. The
sequence in \eqref{replicadiagonal} can be chosen to
recover also the sum of the indices, with its original
weights $\log p$.

Indeed put $m=s=i$, $h=2i$, $n=3i$, $\xi=4i^3$ and
$\epsilon_i=i^{-2}$. Enumerate all triples consisting of
a finite box, an admissible integral matrix and a positive
integral level bound $l$. At step $i$ retain the first
$i$ triples, replacing each bound $l$ by $4i^3 l$.
Choose one increasing subsequence $j(i)$ in
\eqref{replicadiagonal} with both errors at most
$\epsilon_i$ for these enlarged ranges. At this step
the ranges are fixed before choosing $j(i)$.

The bound concerns the levels of the filtrations alone.
The shifts, including $-\xi b_i-n$, are unrestricted in
\eqref{replicadiagonal}. We may impose the earlier bounds
for the numerical ranks and defects at the same stage,
by taking the union of the finite lists before choosing
$j(i)$. Transform every zero column filtration as well,
using $z_{j(i)}(0)$. The graph identities are applied to
the limiting functionals $J^*,J_p^*$.

Thus the
subsequence works eventually for every fixed word and
map in the theorem, including all real cuts. In the
two tests defining $c_p^*$ use the corresponding
binary values $B_{p,m_{j(i)}}$, with every partition filtration
transformed by $z_{j(i)}$. Denote the results by
$F_{p,i}^{\,0}(d_-,d_+)$ and set
\begin{equation}\label{binaryindex}
 b_{p,i}=\big(F_{p,i}^{\,0}(2i,i)-F_{p,i}^{\,0}(i,2i)
                       -2\epsilon_i\big)_+ .
\end{equation}

For all sufficiently large $i$ and every prime,
\[
        (c_p^*-4\epsilon_i)_+\le b_{p,i}\le c_p^* .
\]
The subtraction precedes the positive part. Writing
$D_p=D_p(T,S)$ gives
\[
 |b_{p,i}-D_p|\le |c_p^*-D_p|+\min(D_p,4\epsilon_i).
\]
For the upper deviation use $b_{p,i}\le c_p^*$.
For the lower deviation use both $D_p-b_{p,i}\le D_p$
and $D_p-b_{p,i}\le D_p-c_p^*+4\epsilon_i$. Hence
\begin{equation}\label{binaryindexlimit}
 \lim_{i\to\infty}\sum_p(\log p)|b_{p,i}-D_p(T,S)|=0
\end{equation}
by \eqref{exchangeconvergence} and dominated convergence
for the second term.

In fact $b_{p,i}$ is constant
outside the finite prime set of its grid, where
$B_{p,m_{j(i)}}=J$. This constant must be zero since
the weighted sum of $c_p^*$ is finite. Thus the sums
are finite from that stage on. This argument
uses no convergence of the raw losses in the norm
with weights $\log p$. The same subsequence applies
to every member of a fixed finite family, before
subtracting any of its indices.

\proofstep{How much of a prime functional determines the operations}
For the next comparison fix a rational prime $p$.
Consider two systems satisfying the hypotheses of
Theorem~\ref{indexexchange} with given corresponding lists
of signed partition filtrations. Repetitions are allowed and zero
corresponds to zero. In both systems use \eqref{localvol} for the indicated matrices
and the pure generators of Lemma~\ref{pureonray}, with the
presentation and index bounds of \eqref{graphbudget}.
The correspondence of the lists includes all repeated
occurrences and all appended zero filtrations.
Use the following restricted tests.
\[
 [I_r,G],\quad G_{ij}\in\{0,1\},\qquad
 (x,\beta)=
 \begin{cases}
 (N!\,x_i,\beta_i)&\text{on the identity columns},\\
 (0,0)&\text{on all other columns},
 \end{cases}
 \qquad \beta_i\in\Z .
\]
Here the $x_i$ are drawn from the corresponding lists or
are zero, and $N!\,x_i$ dilates the levels. For fixed $G$
and fixed partition filtrations suppose the two values of $J_p$
differ by $o(1)$ as $N\to\infty$ for every sequence
of the integer shifts.

\begin{theorem}[Reconstruction from the tests at one prime]\label{oneplacewords}
These tests at $p$ determine the ranks of all rational
words in the given steps and the indices $D_p(T,S)$
of all integral matrices on them. Over a common number
field $L$ with the construction of Section~\ref{fieldextension}
they determine the ranks of the extended words, each
$\ell_{\mathfrak p}(T,S)$ for $\mathfrak p\mid p$,
and the lengths of all finite systems of congruences
on the pure words, including projections modulo different
integral powers of the uniformizer. The substitutions thus
induce isometries of the generated systems in each of these
quotients, including at ramified primes. For arbitrary real
precision endpoints we use the full hypothesis of
Lemma~\ref{mixedwindows}.
\end{theorem}
\begin{proof}
Start with nonzero rational cuts $b_i$ in the presentation
of $S$. Use $m=s=N$, $\xi=N!$ in
Theorem~\ref{indexexchange}. All shifts are eventually
integral. Leave even the constant partition filtrations at the given
cuts. For these constant partition filtrations $\xi |b_i|\ge n$
eventually, so their inner and outer inputs both agree
with the true quotient. Thus the same convergence applies.

In either block of the two tests, bring the identity
columns to the front. The result has the form
$[I,G_0+H]$ where $G_0$ is the identity on the first
group of output coordinates and zero elsewhere, and $H$ has zero
first group. The last columns have tag $(0,0)$.
Write
\[
 H=-BC^{-1}D
\]
with $B,C,D$ zero-one matrices, $C$ unimodular, and
$B$ zero on the first group of output coordinates. Here these letters
denote temporary matrices.

For each signed unit of
$H_{ij}$ use one separate diagonal block of $C$, with
the indicated coefficient vector of $B$ and column of $D$ on this
block, all other entries there being zero:
\[
 \begin{array}{c|ccc}
  &C&B_i&D_j\\ \hline
 -1&(1)&(1)&(1)\\
 +1&\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)
     &(1,0)&(0,1)^{\mathsf t}
 \end{array}
\]
Replace the test by
\[
 \begin{pmatrix} I&0&G_0&B\\0&I&D&C\end{pmatrix},
\]
giving the new identity columns tag $(0,-n)$ and the
last columns tag $(0,0)$. Subtract $BC^{-1}$ times
the bottom coefficient vectors from the top.

For original identity
input $u$, the new identity input $e\in p^n O$ in
each coordinate and integral variables $z,v$, the
resulting output is
\[
     \big(u+(G_0+H)z-BC^{-1}e,\ e+Dz+Cv\big).
\]
The correction to $u$ vanishes on the first group.
Elsewhere it lies in $p^n O$, contained in the identity
input since all these precisions are at most $n$.
As $v$ varies, the lower output runs over the full unit
lattice independently of the upper output, by unimodularity of $C$.
First truncate only the lattices in the first group to bounded
intervals. The shear and its inverse are integral and preserve
the ambient lattice at every common precision, hence preserve
volume. Since the coefficient of $e$ in the first group is zero,
the equality holds for every such truncation.
Let the intervals exhaust the rays in the volume metric of
Section~\ref{localmodel}. The remaining unit factor has volume
zero, giving the equality for the original tests.

Apply this comparison to both choices of precisions.
Here $n=3N$ and $mn/\xi=3N^2/N!\to0$.
For each of the two orders of the precisions the binary
matrix is fixed, and all varying shifts are eventually
integral. Thus the two values of $c_p^*$ differ by $o(1)$.
In \eqref{exchangedirected} all three defect increments
tend to zero at this fixed prime, since they are tails of
bounded increasing sequences. This gives equality of the
limiting indices even though $m/(s+m)=1/2$.
To recover the rank itself take $T=pI$:
\begin{equation}\label{rankbyindex}
            D_p(pI,S)=[S^\circ:pS^\circ]_p=r(S).
\end{equation}
This also gives all distances by using intersections
of words.

For $L$ use the integral basis of Section~\ref{fieldextension}.
By restriction of scalars $eS$ is a rational word and
$r_L(S)=r(eS)/[L:\Q]$. Fix $\mathfrak p\mid p$ and
choose $\pi\in\mathcal O_L$ of order one there and
order zero at the other primes over $p$. For $j\ge1$
form the integral matrix $G_j=(T,\pi^j I)$ on
$S\oplus TS$. With $P$ denoting the component at
$\mathfrak p$, put
\begin{equation}\label{onecomponentindex}
 \begin{aligned}
 d_{\mathfrak p,j}(T,S)
 &=r_*\big(P(TS)/(TP(S)+\pi^jP(TS))\big)\\
 &=\frac1{f_{\mathfrak p}}
      D_p([G_j]_\omega,e(S\oplus TS)).
 \end{aligned}
\end{equation}
Indeed the image over $L$ is $TS$.

In the decomposition
of \eqref{fieldweights} every other component is full
because $\pi$ is a unit there. At the chosen component
the actual image is the denominator displayed above.
This proves the formula at every $j$, with
$d_{\mathfrak p,j}\uparrow\ell_{\mathfrak p}(T,S)$.
By \eqref{uniformizerpure} the length of the image of
$T$ on $P_j(S)$ is precisely
\[
                 j r_L(TS)-d_{\mathfrak p,j}(T,S).
\]
Finally put all unknowns, including auxiliary variables, in a
product of the indicated pure words. Use a common
precision $j$ at least every precision in the diagram.
Represent each local coefficient by an element of
$\mathcal O_L$ modulo $\mathfrak p^j$. Multiply each
equation and each retained output of precision $i$
by $\pi^{j-i}$ and read it at $j$.

On the component lattice $D$ the map
\[
 D/\pi^iD\longrightarrow D/\pi^jD,\qquad
 x\longmapsto\pi^{j-i}x
\]
is an injection preserving length. Indeed multiplication by
$\pi^{j-i}$ has zero closed kernel, since a sufficiently
large power of $p$ factors through it. Its inverse image of
$\pi^jD$ is therefore $\pi^iD$. Apply \eqref{closedexact}
to the numerator and denominator of any subquotient,
then divide by $f_{\mathfrak p}$.
For the resulting equation matrix $E$
and output matrix $Z$, subtract the length for $E$
from that for $\binom E Z$ on the same product.
The difference is the length of the retained image of
the solution object.

Unrestricted variables use the
full word. To impose membership modulo a smaller power,
introduce a variable in the indicated pure word and
equate the two expressions at that precision. Each
variable shared by several conditions is lifted just
once as in Lemma~\ref{mixedwindows}.

This calculation
also applies to sums by using disjoint auxiliary variable lists.
It gives all distances and therefore passes to the
generated completions. For arbitrary real cuts take
increasing sequences of nonzero rational cuts from
below. Left continuity gives convergence of the steps,
and the pure projections contract rank distance up
to the factor $j$ by \eqref{uniformizerpure}. Thus
all fixed quotient identities and ranks persist. Take
the supremum over $j$ only after this passage to obtain
the full indices.
\end{proof}

For permutations in \eqref{experimentinvariance} and
the lists in \eqref{reptest}, the restricted tests agree
exactly at every $N$. Indeed the common dilation commutes
with both substitutions and the added columns use only
zero partition filtrations. This gives a separate verification of
the rank and length transport in Proposition~\ref{commonranks}
for the words in those lists.

To compare equations over
a finite extension of the residue field, repeat the
first layer and apply restriction of scalars there.
For an embedding above $\mathfrak p$ use
Proposition~\ref{ramifiedlayer} and the corresponding
coordinate projection after this extension.

\proofstep{A height unchanged by simultaneous copies}
Theorem~\ref{oneindex} computes the index of the integral
image before saturation. We use that calculation to compare
heights before any choice of field. On a finite box replace
each signed partition filtration $x$ by
\[
        x^{\langle q\rangle}
         =\mathop{\boxplus}_{h=1}^q q^{-1/2}x^{(h)},
          \qquad q\in\N,\quad q\ge1 ,
\]
on $q$ independent copies of the box, using the same
numbering for the entire experiment. Write $S^{\langle
q\rangle}$ for this substitution on the generators of a
word, leaving the matrices and thresholds unchanged.

\begin{proposition}[A common height under simultaneous replication]\label{copyheightlaw}
On the generated models of Proposition~\ref{commonranks},
assume the hypotheses of Theorem~\ref{weightedcut}.
Its height may be chosen invariant under all finite box permutations
and satisfying
\begin{equation}\label{allcopyheight}
       h_\Q(S^{\langle q\rangle})=h_\Q(S)
                         \qquad(S\text{ a word},\ q\ge1).
\end{equation}
The regular heights \eqref{hregular} inherit both invariances over
every finite Galois extension of $\Q$. Under the hypotheses of
Proposition~\ref{closedheight}, the same height may satisfy
\eqref{allcopyheight}, \eqref{balancedheight}, \eqref{sumprice}
and the inequality of Lemma~\ref{rationalrelative} simultaneously.

For words given
on the decomposed lists of \eqref{reptest}, all individual
local indices are preserved even with the different $q_j$
allowed there.
\end{proposition}
\begin{proof}
First fix a list as in \eqref{reptest} and a presentation
$S=B(U\cap\ker A)$. The rational matrix ranks agree
by \eqref{recoverstep} and hence so do the ranks of
words and their intersections. In particular two equal
words on this list give equal words on the new list.

The substitutions respect all the operations on words,
since they act on the generators in the equations with
auxiliary variables. Write $i=0,1$ for the original and
substituted lists, $K_i=U_i\cap\ker A$, $S_i=BK_i$.
Fix $p,m$ and let $Q_{i,s,m}$ be \eqref{precisionword}.
Appending an integral matrix $T$ is a finite relation
on the same steps. By Lemma~\ref{mixedwindows} and
\eqref{precision}, \eqref{reptest},
\[
 |TQ_{0,s,m}|_p=|TQ_{1,s,m}|_p .
\]
Put $E_i=D_p(A,U_i)+D_p(B,K_i)$ and $W=\binom A B$.
Projection of the image of $W$ onto its first
component gives $D_p(B,K_i)\le D_p(W,U_i)$ as in
\eqref{graphbudget}. Hence \eqref{matrixindexbound} gives
\[
  (\log p)E_i\le C(A,U_i)+C(W,U_i).
\]
This bound uses only the ranks of the input steps and
the two integer matrices. In particular it precedes the
choice of a height. Since images do not increase distance,
\eqref{worduniform} gives
\[
 \big||T(S_0)_m|_p-|T(S_1)_m|_p\big|
 \le\sum_{i=0}^1\delta_p(Q_{i,s,m},(S_i)_m)
 \le\frac{m(E_0+E_1)}{s+m}\longrightarrow0 .
\]
As $r(TS_0)=r(TS_1)$, the defects $d_m(T,S_i)$ agree
at every $m$. Taking the supremum gives
$D_p(T,S_0)=D_p(T,S_1)$.
This calculation requires no invariance of a chosen height.

Now use a single $q$ and view the union of the supports
of any finite list of words as one box. Enlargement
by unused coordinates commutes with copying, by the
zero extension rule of Section~\ref{experimenttransport}.
Any two choices of copies agree up to a finite box
permutation on the enlarged lists. On the union of the two
supports write the two product decompositions as
$\Omega^q\times Z$ and $\Omega^q\times Z'$, where $\Omega$
is the original box. Since $|Z|=|Z'|$, fix a bijection
$\psi:Z\to Z'$ and use
\[
             (\omega,z)\longmapsto(\omega,\psi(z)).
\]
Independence of $\psi$ from $\omega$ preserves equality
on the unused coordinates at levels $t\le0$. At $t>0$
their relation is universal. Thus the same permutation
carries every signed generator to its prescribed copy.
Consequently for any box-invariant height $h$ in
Theorem~\ref{weightedcut} the function
\[
                (P_qh)(S)=h(S^{\langle q\rangle})
\]
is defined independently of the presentation and
numbering.

It is invariant under box permutations since
one may perform a permutation on every copy. Ranks,
indices, products and the step allowances are preserved.
Thus $P_qh$ satisfies the same inequalities as $h$.
Applying the construction twice and reordering the
paired indices gives
\[
                     P_qP_rh=P_{qr}h,\qquad P_1h=h .
\]

For a presentation $S=B(U\cap\ker A)$ put
\[
 C_0(S)=C(A,U)+\sum_j\log\Big(1+\sum_i|B_{ji}|\Big).
\]
The two applications of \eqref{weightedrowcost} at $t=1$
cancel the height of $U\cap\ker A$ and give
$0\le(P_qh)(S)\le C_0(S)$. The right hand side uses
only the original step ranks and the two matrices.

For a finite set $F$ of
rational primes and $N\ge1$ form
\[
 H_{F,N}=\frac1{N^{|F|}}
     \sum_{0\le j_l<N,\ l\in F} P_{\prod_{l\in F}l^{j_l}}h .
\]
For $l\in F$ cancellation of all but the two end faces
gives $|(P_l H_{F,N})(S)-H_{F,N}(S)|\le C_0(S)/N$.
Take a cluster point in the product of the indicated
closed intervals as $F$ increases and $N\to\infty$.
Every inequality holds at the limit, and the action
of $P_l$ on each value is evaluation at a single word.
The limit is therefore fixed by each $P_l$ and hence
by every $P_q$.

\proofstep{A common choice with the rank completion}
Assume now the hypotheses of Proposition~\ref{closedheight}.
Let $\mathcal H$ consist of the nonnegative additive
heights on rational words invariant under box permutations
and satisfying the step bound, \eqref{freeprojection},
\eqref{weightedrowcost}, \eqref{balancedheight},
\eqref{sumprice} and the rational inequality of
Lemma~\ref{rationalrelative}. The construction of this lemma
gives a member of $\mathcal H$. Indeed for the estimate
\eqref{sumprice} take $D=I$ and $R=1$, optimize in $t$ and
interchange the two summands.

The kernel identifies with
their intersection and the index is that of addition.
Include also invariance under permutations of coefficient
coordinates. These equations hold for the initial height by
permuting the entries of each added column on the relevant
block in \eqref{columnscore}. The equations persist under
$P_q$ and under \eqref{heightenvelope}.
The space $\mathcal H$ is compact and convex in the product
of the intervals $[0,C_0(S)]$ just obtained. Indeed
each condition is closed and affine in finitely many
values, with the ranks and indices already fixed.

Each $P_q$ preserves $\mathcal H$. For \eqref{sumprice}
use the integral addition map on the product, and for
Lemma~\ref{rationalrelative} use $(D,I_a)$ on the product,
since copying commutes with forming $K$ and $Y$. For
\eqref{balancedheight} copy a whole procedure in
\eqref{columnscore}, including its auxiliary steps,
on the union of their supports and those of the input.
All the rank increments and all the local indices of
the addition maps stay unchanged, as do the coordinate bounds.
Fix one simultaneous copy of the input list. For each
procedure enlarge its support to include all the auxiliary
steps. Align the copied input with the fixed copy by the
product permutation above, applied on this enlarged box.
Transport the entire procedure by this one permutation.
Hence the supremum on the copied list is bounded below
by every score on the original list. In the sum of the
individual heights we can then use any representative of
each copied word by box invariance.
Writing $X^{\langle q\rangle}$ for the copied list,
we obtain
\[
 D_*(X^{\langle q\rangle})\ge D_*(X),\qquad
 H(X^{\langle q\rangle})\ge H(X)
\]
by applying the same argument to every multiple of $X$.
This is the direction needed for the lower bound.

By the preceding averages the compact set
\[
 \mathcal K=\{h\in\mathcal H:P_qh\le h\ \text{for all }q\ge1\}
\]
is nonempty. Choose $h$ minimal in the pointwise order.
Indeed the closed lower sets of the members of a chain
have the finite intersection property in $\mathcal K$,
so every chain has a lower bound there. Since
$P_r P_q h=P_q P_r h\le P_q h$, we have
$P_q h\in\mathcal K$. Minimality gives $P_qh=h$.

Let $\bar h$ be \eqref{heightenvelope} for this $h$ and
write $k$ for its restriction to words. By
Proposition~\ref{closedheight}, $k\in\mathcal H$ and
$k\le h$. To prove $P_q k\le k$, fix a word $S$ and
choose words $W_n$ with $\delta(W_n,S)\to0$ and
$h(W_n)\to k(S)$. For each $n$ copy $W_n,S$ together
on their common box. Regard the extra coordinates of $W_n$
as unused by $S$. Apply the product permutation just constructed
to align the copy of $S$ with the one fixed in $P_q k$. The resulting
copy $W'_n$ satisfies
\[
 \delta(W'_n,S^{\langle q\rangle})=\delta(W_n,S),
 \qquad h(W'_n)=h(W_n).
\]
The first equality uses the rank of the intersection
on the joint list. Consequently
\begin{equation}\label{copyenvelope}
 k(S^{\langle q\rangle})\le\liminf_n h(W'_n)=k(S).
\end{equation}
Thus $k\in\mathcal K$ and minimality gives $k=h$.
In particular the extension to the rank completion
retains all the prescribed equalities on words.

The equality under copying has been obtained on words.
The preceding lower limit argument alone would only give
one inequality, since the approximants of a copied object
need not themselves be copies.

Finally restriction of scalars and conjugation use fixed
matrices on the coefficient indices, so
$e(\sigma(S^{\langle q\rangle}))=(e(\sigma S))^{\langle q\rangle}$
with common indices. Apply \eqref{allcopyheight} to each
term of \eqref{hregular}. The assertion on individual
indices also passes to the local components by retaining
their projectors at each finite precision, as in
Section~\ref{commonheight} and Lemma~\ref{mixedwindows}.
\end{proof}

For words $S_1,\ldots,S_k$ and arbitrary integers $q_i\ge1$,
additivity and \eqref{allcopyheight} give
\[
 h_\Q\left(\bigoplus_i S_i^{\langle q_i\rangle}\right)
 =\sum_i h_\Q(S_i^{\langle q_i\rangle})
 =\sum_i h_\Q(S_i).
\]
The same formula holds over $L$ by \eqref{hregular}.
Within each $S_i$ every occurrence of the same generator
must use the same copies. For a word involving several
blocks, \eqref{allcopyheight} uses a single multiplicity
on their union. With distinct multiplicities on the
disjoint blocks of \eqref{reptest} we use only the rank
and index comparisons for the resulting mixed words.

\begin{proposition}[Replication with a fixed independent block]\label{fixedcopy}
In the setting of Proposition~\ref{commonranks}
perform \eqref{reptest} with arbitrary multiplicities
$q_j$. Allow an additional unchanged block $U$ disjoint
from all old and new copied coordinates. Work either
in the generated space over $L$ of
Proposition~\ref{commonfield} or in $\mathcal C_p$.
Let $\mathcal F_U$ be the cone fixed by all finite
permutations on the complement of $U$ alone.

For
corresponding flags $x,x'$ in the closures of the
two generated lists one has
\begin{equation}\label{retainedprojection}
 d(x,w)=d(x',w)\quad(w\in\mathcal F_U),\qquad
       P_C x=P_C x'
\end{equation}
for projection onto any nonempty closed convex
subset $C\subset\mathcal F_U$. In particular the
conclusion holds for the smaller cone fixed by
all permutations preserving the values on $U$.
For the empty retained block the invariant projections
are identical.

In the field model this gives
\[
           \Pi x=\Pi x',\qquad
           r_L(S\cap A_i)=r_L(S'\cap A_i)
\]
for corresponding subobjects $S,S'$ of the unit
and every component of Lemma~\ref{invdecomp}.
\end{proposition}
\begin{proof}
First use a finite list of word steps in the two
models. The rank of any fixed system of linear
equations and auxiliary variables is unchanged under the
substitution. Over $L$ this follows by expanding
every coefficient in a field basis and using
\eqref{recoverstep} on the rational presentations,
dividing ranks by the field degree.

In the residue
case use \eqref{replicasteps} and the finite scalar
extensions there. One can append arbitrary words
on $U$ together with any further fresh coordinates
as one more factor of multiplicity one. In fact
use the whole union of their supports and $U$ for
this factor, extending by zero. Arbitrary overlap
within this extra factor is allowed.

Take any additional objects fixed by the indicated
permutations in their respective powers. Approximate
them in rank by finite words. Move all the coordinates
of these words outside $U$ to a block disjoint from
both lists by a permutation acting independently of
$U$. The approximation errors do not change. Include
these words in the extra factor just described.

By the rank distance bounds for finite systems the
equality passes to the limit with the prescribed
objects, including in tests of intersections. Next
pass to the closures of the two corresponding lists
by the same bounds. Thus the equality is valid for
every finite joint rank test with these fixed objects.

For a fixed flag $w$ its cuts are fixed objects.
Use the two-flag grid and then clipping and mesh
approximation to obtain the distance equality.
Minimization on the same $C$ proves the projection
identity. In $\mathcal C_p$ the projections onto
the two indicated fixed cones also agree with the
projections in $\mathcal D_p$ by Section~\ref{commonheight}.

This last assertion uses only the inclusion of
the generated space. No approximation by signed
words of an arbitrary object of $\mathcal D_p$ was
used. Finally take the additional objects to be
the $A_i$ in the field case.
\end{proof}

\proofstep{Parameters from the entire residue space}
For the realization by \eqref{precision}, we give
the following version with parameters. Keep the same
block $U$ and let $H$ be the group acting on its complement
alone. In each of finitely many tests $\lambda$, choose
a prime $p$, a bounded integral interval at $p$ or the
extended residue space $\mathcal D_p$, and two corresponding
lists as in \eqref{reptest}.

One may also use pure lifts
at fixed precision and reductions of words on the lists.
Adjoin to both sides the \emph{same} tuple $A_\lambda$
of parameters in the indicated powers of the ambient
interval or residue space.

All the factors being replicated and their copies are off
$U$. A retained factor on $U$ has multiplicity one and
is included in the same unchanged block as the moved
parameters. Any further tagged data in a test belong to
the corresponding lists or are counted among the parameters.
The coefficient matrices in the two tests are the same.

On the joint block containing $U$ use multiplicity one
and the identity renaming on both sides. In particular a
factor meeting $U$ is retained with the same coordinates,
even in a test in which the other factors are renamed.

Write $r_\lambda(A_\lambda)$ and
$r'_\lambda(A_\lambda)$ for the lengths of the two
outputs of a finite system of linear equations with
auxiliary variables. Count the parameters once per variable
constrained to belong to them, with multiplicity for
independent uses. For $\alpha_\lambda\ge0$ one has
\begin{equation}\label{ambientmove}
 \begin{split}
 &\sum_\lambda\alpha_\lambda
      |r_\lambda(A_\lambda)-r'_\lambda(A_\lambda)|\\
 &\qquad\le\sup_{g\in H}\sum_\lambda\alpha_\lambda
                 \sum_i\delta(A_{\lambda i},gA_{\lambda i}).
 \end{split}
\end{equation}
Here $\delta$ is the length of the sum less that of
the intersection, in the units of the test. In particular
every such joint rank is preserved with arbitrary
$H$-fixed parameters from $\mathcal D_p$.

First suppose the parameters have finite presentations
in the integral intervals. Choose $g\in H$ moving their support
outside $U$ off both copied lists. Replace only $A_\lambda$
by $gA_\lambda$. The lists need not be fixed by $g$. All the
additional tags, including the coordinates in $U$,
now belong to one more block of multiplicity one.
Lemma~\ref{mixedwindows} applies to the enlarged system.

In fact substitute the equations for the new parameters
into the test, retaining their auxiliary variables, and use
\eqref{presdimension} twice, once on each side. The
two matrix values in the difference agree separately
by \eqref{precision} and \eqref{reptest}. The retained
denominators are identical. For the pure lifts and
reductions use \eqref{uniformpresentation} at fixed
output depth before taking its limit. Thus
$r_\lambda(gA_\lambda)=r'_\lambda(gA_\lambda)$.

For general parameters take approximations $C_{\lambda i}$
by finite presentations. In $\mathcal D_p$ first work
at a common finite scalar stage for the approximations
and the coefficients. Expand the equations in a field
basis, including $B_\iota$ for any reductions, and divide
lengths by the extension degree. In these coordinates
approximate the parameter subobjects by finite integral
presentations in $O_0/O_1$ as in Section~\ref{localmodel}.
These latter approximations need not be stable under
the extension field.

Include in this finite stage all coefficients of the two
lists and of their reduction maps. For elements of the
closures of the lists first use the finite comparisons
and then pass to the limit in rank distance. The supports
to be moved are those of the finite presentations over
the prime field.

We use them only as constraints
in the expanded equations, which are defined on all
subobjects of the indicated powers over the prime field.
Thus the preceding equality applies to the moved
approximations in those equations. Both approximation
errors can be arbitrarily small by the construction
preceding \eqref{frobregular}. Only finitely many
supports have to be moved at a time.

For either system, restricting the parameter variables
to smaller spaces loses at most the sum of their
codimensions. Indeed intersect first with the solution
space, then project. We suppress $\lambda$ on the
individual parameters and write $e$ for restriction of
scalars.
For each test over the residue field let $C_i$ approximate
$A_i$ at a common
finite scalar stage $E$, and let $B_i$ approximate its
restriction $e C_i$ in the prime-field presentation space.
Write $d=[E:\mathbb F_p]$ and put
\[
 \epsilon_\lambda=\sum_i\delta(A_i,C_i)
              +d^{-1}\sum_i\delta_p(e C_i,B_i).
\]
Here $\delta_p$ is the unnormalized prime-field distance.
For an integral interval take just the first sum, with
$C_i$ given by finite presentations. Choose one $g\in H$
moving the finite presentations for all the tests off the
two lists outside $U$.

Let $\widetilde r_\lambda$ denote the output length of the
expanded equations divided by $d$. Then
\[
 \begin{aligned}
 |r_\lambda(gA)-r_\lambda(gC)|
       &\le\sum_i\delta(A_i,C_i),\\
 r_\lambda(gC)&=\widetilde r_\lambda(g e C),\\
 |\widetilde r_\lambda(g e C)-\widetilde r_\lambda(gB)|
       &\le d^{-1}\sum_i\delta_p(e C_i,B_i).
 \end{aligned}
\]
The primed equations give the same estimates. The two expanded
lengths on $gB$ agree by the finite presentation argument.
No scalar stability of $B_i$ is required. In the integral
case the two lengths agree directly on $gC$.
For each of the original and primed tests the two output
lengths on $A$ and $gA$ lie between the output length on
$(A_i\cap gA_i)_i$ and that number plus
$\tfrac12\sum_i\delta(A_i,gA_i)$. Consequently
\[
 |r_\lambda(A)-r'_\lambda(A)|
 \le\sum_i\delta(A_i,gA_i)+2\epsilon_\lambda .
\]
Sum with weights $\alpha_\lambda$, take the supremum
over $g\in H$ on the right and let the errors tend to zero.
This proves \eqref{ambientmove}.

In particular the assertion on distances and projections
in \eqref{retainedprojection} holds in the whole extended
residue space for the corresponding lists and their closures.
Apply \eqref{ambientmove} to intersections with each
fixed cut and pass to the flag metric. For an unramified
$\iota$ one may take $A_{\lambda i}=R_\iota V$
for any global $V$ fixed over $U$, by \eqref{fieldred}.
If $V$ is replaced by $V_0$ within rank distance $\eta$,
the corresponding summand on the right is at most
$2\eta$ before weighting, simultaneously at every
such embedding. This conclusion uses no density of
signed observations in $\mathcal D_p$.

\begin{corollary}[Finite computation of the invariant projection]\label{finitegram}
In the field model one fixed list of word subobjects
$T_1,\ldots,T_k$ suffices to recover the invariant
projection of any finite word flag by finite rank
calculations. Write $T'_j$ for a copy of the list
disjoint from the first, and put both lists off the
flag $x$. With $e_T$ the indicator of $T$ put
\begin{equation}\label{copygram}
       G_{ij}=r_L(T_i\cap T'_j),\qquad
       b_i=(x,e_{T_i})_0 .
\end{equation}

Then $G$ is positive definite and
\[
   \Pi x=\sum_j (G^{-1}b)_j\,\Pi e_{T_j},\qquad
                 |\Pi x|^2=b^{\mathsf t}G^{-1}b .
\]
For centered $x$, a finite flag $\phi$ off its support
with $\Pi\phi=-\Pi x$ and
$R(\phi)+H(\phi)\ll_L|\Pi x|$ can be chosen from
these same data. A single such correction works for
any finite collection of the corresponding flags in
Proposition~\ref{fixedcopy}.
\end{corollary}
\begin{proof}
By \eqref{exactdisjoint} the matrix in \eqref{copygram}
is the Gram matrix of the vectors $v_i=\Pi e_{T_i}$,
and $b_i=(\Pi x,v_i)_0$.

Take the list approximating
the invariant atoms in Section~\ref{fixedproj}. Its matrix
of component means is invertible there, so these
vectors form a basis. Equivalently, once the dimension
$k$ is known, any list of length $k$ with positive
Gram determinant works. The pairings in $b$ use just
the ranks of the intersections of the steps of $x$
with the $T_i$. This proves the formulas.

Put $c=-G^{-1}b$. To realize $\sum_j c_jv_j$ with
nonnegative coefficients up to translation use
\[
 \sum_{\sigma\in\operatorname{Gal}(L/\Q)}
                \Pi e_{\sigma T_j}=d\,r_L(T_j)\mathbf1 ,
\]
where $\mathbf1$ denotes the constant unit weight.
Indeed the left side is constant by transitivity
on the atoms, and its mean gives the constant.
For $c_j\ge0$ take $c_j e_{T_j}$. For $c_j<0$ take
$|c_j|e_{\sigma T_j}$ for every $\sigma\ne1$.
Add these flags with fixed parentheses and center.

The resulting $\phi$ has the required projection
by \eqref{projcoord} since $\Pi x$ has mean zero.
All coefficients are $O_L(|\Pi x|)$ for the fixed
basis. The possible steps form a finite set as
in Section~\ref{fixedproj}, giving both height bounds.
The list may be moved off the union of all supports
beforehand, and \eqref{retainedprojection} gives the
same right side $b$ for every substitution.
\end{proof}

\begin{lemma}[Opposite observations in a fixed product]\label{framecuts}
Fix one product decomposition of a finite uniform
alphabet. For each factor $i$ take the full observation
$A_i$ and its opposite $A_i^-$ in this decomposition.
For finitely many continuity cuts in each factor the
joint cells split the rational space and every quotient
at $p$ of length $m>0$. On the Boolean algebra of these
cells the pure lift followed by projection to precision
$m$ respects all finite lattice operations.

The normalized
length of each cell is the product of its marginal masses.
The conclusion holds after a common permutation of the
alphabet.
\end{lemma}
\begin{proof}
Discard singleton factors. If the specified factors are not coordinate blocks of the
original product, take fresh coordinate blocks of their respective
sizes. Via the specified product identification, exchange the
entire original alphabet with this fresh product on the enlarged
box. By the extension rule preceding \eqref{experimentinvariance},
this one permutation transports all the positive and negative
filtrations, including their complements, to the coordinate
ones. We may therefore calculate there and transport back.
Write $U_i(t)=A_i(t)$ and
$V_i(t)=A_i^-(-t)$. These steps are complementary by
the chain law, including in the quotient by
\eqref{twogridpure}. For $s<t$ in the chosen mesh let
\[
 C_i(s,t)=U_i(s)\cap V_i(t).
\]
Include the exterior intervals using the full space at
the unbounded ends. Modularity gives
$U_i(s)=C_i(s,t)\oplus U_i(t)$, and iteration splits
each axis.

By \eqref{indarray} each cut in factor $j\ne i$
splits over $U_i(t),V_i(t)$, since the two intersection
ranks sum to the rank of the cut. The projections of
axis $i$ therefore preserve both summands of each cut
of axis $j$, so the two projections commute. On one
axis they commute by nesting in opposite orders. These
calculations can be made with graphs as in
Section~\ref{rankgraphs}. Explicitly, let $E$ denote projection onto $U_i(t)$ along
$V_i(t)$ and $F$ projection onto $U_j(u)$ along $V_j(u)$.
The splitting just proved implies that $E$ preserves both
$\operatorname{im}F$ and $\ker F$. Hence
\[
 FE=FEF+FE(1-F)=EF .
\]
For two cuts $s<t$ of one axis we have
$E_sE_t=E_t$ by inclusion of images and
$E_tE_s=E_t$ by inclusion of kernels. The interval
projections $E_s-E_t$ therefore commute on the whole
finite list. Their products give the cell projections. Thus the rational cells
\[
 C_{\alpha}=\bigcap_i C_i(s_{i,\alpha_i},t_{i,\alpha_i})
\]
give a direct decomposition. Iterating \eqref{indarray}
with the union of the preceding factors as the first
box gives
\[
 r(C_\alpha)=\prod_i r(C_i(s_{i,\alpha_i},t_{i,\alpha_i})).
\]

Write $[S]_m$ for the projected pure lift. The same
commutations hold at precision $m$, since for two cuts
all four intersection ranks divided by $m$ are unchanged
by \eqref{twogridpure}. Hence the corresponding cells
$D_\alpha$ in the quotient again give a direct decomposition.
Now
\[
 [C_\alpha]_m\le D_\alpha,\qquad
 \sum_\alpha\dim [C_\alpha]_m
 =m\sum_\alpha r(C_\alpha)=m=\sum_\alpha\dim D_\alpha .
\]
Faithfulness gives equality term by term. For any
subset of cells the sum of their images lies in the
image of the sum and has its full length, proving the
claim. A common permutation acts on the two sets of
presentations by \eqref{experimentinvariance} and
Lemma~\ref{mixedwindows}.
\end{proof}

In particular for a grouping of factors $I,J$ the
identities
\[
 A_{I\cup J}=A_I\boxplus A_J,\quad
 A_{I\cup J}^-=A_I^-\boxplus A_J^-,\quad
 A_{I\cup J}^-\boxplus A_J=A_I^-
\]
hold on the same spaces. For the first two use
the signed product rule of Proposition~\ref{commonranks},
with the negative full partition filtration on each factor for
the second. For the third, round the positive and
negative weights by opposite roundings on each common
cell.

The two weights on $J$ cancel there. Pass to
the limit by clipping and the quadratic mesh bound.
The same proof gives the other cancellation with
signs exchanged. This calculation fixes the complement
before transport. A permutation preserving the observed
factor can change the opposite by changing its complement.

\subsection{Chains and independent cuts}
\label{chainwindows}
\sectionopening{In this subsection, we give a second verification for a larger class of
simultaneous cuts. This also computes the integral image
before saturation, including at primes dividing a
nonzero minor. We work with the rational and local
objects of Proposition~\ref{commonranks}.}

\begin{proposition}[The local index on chains of partitions]\label{chainwordindex}
On each factor of a fixed finite product take a chain
of partitions, including equality and the trivial
partition. Use any finite number of signed partition filtrations
on each chain. Allow sums on disjoint factors. Write
$U_j=F_j(s_j)$ for steps of the resulting flags and
$S=W((U_j)_j)$ for a rational linear expression in
these steps of output arity $b$.

Let $G$ be centered Gaussian with covariance the Gram
matrix of the entropy functions on the orthogonal
sum of the factors. For an outcome put
\[
 L=W\big((\Q\,1_{\{G_j\ge s_j\}})_j\big)\ \le\Q^b,
 \qquad L_{\Z}=L\cap\Z^b.
\]
Then $r(S)=\mathbb E\dim_{\Q}L$. The projected pure
lift $[\,\cdot\,]_m$ preserves the lattice of the
one-coordinate steps at every precision $m>0$.
For every integral matrix $T$ with $b$ columns,
\begin{equation}\label{exactchainindex}
 \begin{aligned}
 [(TS)^\circ:T(S^\circ)]_p
   &=\mathbb E\,v_p\big([(TL)_{\Z}:T L_{\Z}]\big),\\
 l(T,S)&=\mathbb E\log [(TL)_{\Z}:T L_{\Z}] .
 \end{aligned}
\end{equation}
The index on the right is the usual positive integer
index inside the induced lattice, taken as one for
the zero image.
\end{proposition}
\begin{proof}
On a given chain the nonincreasing entropy functions
are closed under addition and nonnegative scaling.
Indeed read off the new breakpoints from their values
on successive entropy intervals, dropping repeated
values.

For a vector $a=(a_\nu)_\nu$ of such functions let $X(a)$
be the flag of the product of the corresponding paths.
First compute each pairing on its own factor by
\eqref{normalrank} and Proposition~\ref{commonranks}.
Apply \eqref{signedmetric} to the disjoint factors, first
with one vector zero and then with both vectors arbitrary.
Polarization gives
\[
 (X(a),X(b))_0=\sum_\nu\int a_\nu b_\nu\,\dd h .
\]
This calculation uses comparability only on the original
factor.  Put $X=X(a)$, $Y=X(b)$ and $Z=X(a+b)$.
Applying the formula to all three pairs gives
\[
 d(Z/2,X)^2=d(Z/2,Y)^2=\tfrac14 d(X,Y)^2 .
\]
Thus \eqref{flagmid} gives $Z=X\boxplus Y$.
Each of the three flags is an original signed flag.
With rank $\ell/m$ on the target, \eqref{twogridpure}
preserves every pair of their step tables.
The same midpoint calculation therefore gives the sum
identity for the projected flags. In particular the
projection is isometric on this entire cone.

Apply the cut argument of Lemma~\ref{flatcuts}.
Until the scalar matrix calculation that argument
uses only an inclusion and rank preserving map on
one-coordinate subobjects, isometric on the cone.
Indeed \eqref{weakgain} there uses just the ranks of
intersections, and the grading at one cut uses the
two sections below and above it. Both are available
also in a finite integral interval. Hence all lattice
operations in the cuts are preserved, at every $m$.

Indeed for a cut $A$ the grading sends $U$ to
$(U\cap A,(U+A)/A)$. Its two ranks add to $r(U)$.
On grading, addition of $t1_A$ shifts the first section
by $t$ and fixes the second, by the two-chain grid.
For $A=B(s)$ the cone pairing gives
$d(x\boxplus rB,y\boxplus rB)=d(x,y)$ for $r\ge0$.
Hence \eqref{cutmetric} and contraction give equality
of distances after grading, in either lattice.
The section shifts give the upper bound in
\eqref{adjoincut}, and \eqref{super} gives the reverse
bound. Thus the successive adjunctions of step indicators
in Lemma~\ref{flatcuts} apply with these ranks.
We use \eqref{flatword} over $\Q$ only.

Take the join-irreducibles $P$ for the finite list
as in \eqref{flatword} and put $\delta_P=r(P)-r(P^-)$.
These are the probabilities of the simultaneous
patterns $P\le U_j$. More precisely, give each $P$
mass $\delta_P$ and put a one at $j$ precisely when
$P\le U_j$. Every joint upper tail then has the
prescribed intersection rank by distributivity and
telescoping. Refining the cuts preserves the tables
by inclusion-exclusion.

Take nested dyadic grids of mesh $2^{-n}$ clipped to
$[-n,n]$. The finite tables on their union are consistent
by the preceding calculation, so we may realize the cut
indicators on a single probability space. They are nested
in each coordinate. Their threshold variables $V_j$
have the prescribed Gaussian marginals, since the dyadic
upper tails determine each marginal. At any further
threshold take limits from below, using left continuity
of the steps, so that equality is included even at an atom.
Write $V_{j,n}$ for the clipped lower roundings. Then
\[
 \|V_{j,n}-V_j\|_2\le 2^{-n}+\|(|V_j|-n)_+\|_2\longrightarrow0.
\]
For $c_j>0$ the weight of the sum of the rounded flags at
each pattern is $\sum_j c_jV_{j,n}$, by the step formula
and preservation of joins and meets by the pattern.
By contraction in each summand the flag distance from
the sum of the original flags is at most
$\sum_j c_j\|V_{j,n}-V_j\|_2$. For any two flags the joint rank measure couples their weight
laws with mean squared displacement equal to the squared flag
distance. In particular the integrals of a bounded Lipschitz
function against the two laws differ by at most its Lipschitz
constant times this distance. On the common probability space
the rounded scalar sums converge in $L^2$ to $\sum_j c_j V_j$.
Thus the scalar limit and the limiting flag have the same law. Hence $\sum_j c_jV_j$
has the law of the flag with entropy vector $\sum_j c_j a_j$,
where $a_j$ is the vector for $F_j$.
The Gaussian marginal bounds and H\"older's inequality
make $\mathbb E\exp(\sum_j z_j V_j)$ entire in each variable.
It agrees with $\exp(z^{\mathsf T}\operatorname{Cov}(G)z/2)$
on the positive orthant, hence everywhere by continuation
in one variable at a time. Taking imaginary arguments
identifies the joint law, also for singular covariance.
Consequently \eqref{flatword} gives the asserted
rational rank with scalar spaces $L_P$ obtained by
evaluating $W$ at the pattern of $P$.

Fix a prime and a positive integer $m$. For a
$\Z_p$-submodule $M\subset\Z_p^d$ let $M[P]_m$
denote the matrix image using generators of $M$
on copies of $[P]_m$. Write $\ell$ for length in
the quotient, without division by $m$. If
$M_Q\supseteq M_P$ for $Q<P$, then
\begin{equation}\label{smithcell}
 \ell\left(\sum_P M_P[P]_m\right)
   =\sum_P\delta_P\,
       \operatorname{length}_{\Z_p}
            \big((M_P+p^m\Z_p^d)/p^m\Z_p^d\big).
\end{equation}

First adjoin $0,\top$ to the generated lattice if necessary.
Order its nonzero join-irreducibles by a linear extension
of inclusion. At integer precision $m$ take representatives
of all coefficients modulo $p^m$. Different generating
lists of $M$ give the same image, since each factors through
the other by an integral matrix over $\Z_p$.

To prove this let $E$ be the join of the earlier
indices. When adding the $P$ term, the preceding
sum lies in $[E]_m^d$ and contains $M_P[P^-]_m$.
A change $g\in{\rm GL}_d(\Z_p)$ acts on the entire output
at this stage. It fixes $[E]_m^d$, preserves length and takes
the preceding sum to a subobject containing $(gM_P)[P^-]_m$.
Thus it suffices to diagonalize $M_P$ alone.

Apply Smith reduction over $\Z_p$ to a finite generator matrix
$B_P$ of $M_P$~\cite[Theorem~2.1(4)]{stanley}. Write $gB_Ph$ in
diagonal form. Right multiplication by the invertible matrix $h$
changes only the generators of $M_P$, while $g$ acts on the
entire output as above. For each nonzero entry $p^a$,
$0\le a<m$, we have
\[
 p^a[P]_m\cap[E]_m
   \subset [P^-]_m\cap p^a[\,\top\,]_m
   =p^a[P^-]_m .
\]
The inclusion follows from preservation of the
meet. The equality follows by purity in
Section~\ref{satproof}, since the precision floor is
contained in $p^aO$. The reverse inclusion is
immediate. This coordinate thus contributes
$(m-a)\delta_P$ by projection to precision $m-a$
and translation. Entries with $a\ge m$ contribute
zero. This proves \eqref{smithcell}.

Use $M_P=(L_P\otimes\Q_p)\cap\Z_p^b$. It is the
$\Z_p$-span of $(L_P)_{\Z}$, by a unimodular basis
adapted to the primitive lattice. The scalar spaces
are nested as required since the word operations are
monotone. We have
\[
                  [S]_m=\sum_P M_P[P]_m.
\]
Indeed, for $v\in(L_P)_{\Z}$ take a rational scalar solution
of the presentation of $W$ at the pattern of $P$ with output
$v$. Multiplying its entries by a common argument in $P$
satisfies the original restrictions, since a restricted entry
can be nonzero only when $P\le U_j$. Hence $vP\le S$.
The column $v$ itself is integral, so $v[P]_m\le[S]_m$ by
the integral image inclusion. This gives inclusion of the
right side without lifting the auxiliary scalar solution.
Each $M_P$ is a direct
summand, so its contribution in \eqref{smithcell}
is $m\delta_P\dim L_P$. The lengths therefore agree.

Apply $T$ to this equality and use \eqref{smithcell}
with $TM_P$. Subtract this length from the length
for $(TS)^\circ$, using $(TL_P\otimes\Q_p)\cap\Z_p^d$
in the output of arity $d$. For each $P$ the difference
divided by its mass is $\sum_i\min(m,a_{P,i})$,
where the $a_{P,i}$ are the valuations of the nonzero
Smith factors of $T$ on $(L_P)_{\Z}$ in the induced
output lattice.
In particular for every integer $m\ge1$ we have
\[
 m\,r(TS)-\ell(T[S]_m)
   =\sum_P\delta_P\sum_i\min\{m,a_{P,i}\}.
\]
For a fixed prime it suffices to take $m$ greater than
all the exponents in this finite sum.
Taking the supremum over integer precisions gives the first
equality of \eqref{exactchainindex}. There are only finitely
many patterns and each has finite index. The sum
over primes gives the second equality.
\end{proof}

For example take nested steps $U\subset V$ and
$S=U\oplus V$, with $T(x,y)=x+py$. At a pattern
where both columns are present the index is one.
Where only the second is present the index is $p$.
Thus $l(T,S)=(r(V)-r(U))\log p$. Counting the
second column on all of $V$ would overcharge the
intersection. This calculation concerns the specified
chains. In the comparisons for unrelated partitions
we retain the entropy bound.

\par{We prove an integral analogue of \eqref{oneprod}. One
side may now use any lattice expression in chain cuts.
On the other side even a matrix image before saturation
is allowed. This gives a direct compatibility test for
the simultaneous construction.}

\begin{proposition}[Independent cuts at finite depth]\label{windowproduct}
Use the systems of Proposition~\ref{commonranks}. On a
finite block $I$ let $C$ be a one-coordinate lattice
expression in the steps of Proposition~\ref{chainwordindex}.
Put $u=r(C)$, $E=O/p^m O$ for $m>0$, $C_m=[C]_m$, and
write $\ell$ for length in this quotient. Outside $I$ use
arbitrary rational words $W$ in signed steps, including
their rank limits. In powers of $E$ generate subobjects
from
\[
                 p^a[W]_{m-a},\qquad 0\le a<m ,
\]
where translation places the indicated object in the last
$m-a$ layers. Allow products, sums, intersections, images
and inverse images by $\Z_p$-matrices, and length limits.

For every resulting $S\le E^k$,
\begin{equation}\label{indwindow}
  \ell(S\cap C_m^k)=u\ell(S),\qquad
  [W\cap C^k]_m=[W]_m\cap C_m^k
        \quad(W\text{ of arity }k).
\end{equation}
Restriction to $C_m$ commutes with all the indicated
operations, with inverse images taken inside the restricted
source. For every $T\in\operatorname{Mat}_{k'\times k}(\Z)$,
\begin{equation}\label{indwindowindex}
 \begin{aligned}
 d_m(T,W\cap C^k)&=u\,d_m(T,W),\\
 D_p(T,W\cap C^k)&=u\,D_p(T,W),\\
 l(T,W\cap C^k)&=u\,l(T,W).
 \end{aligned}
\end{equation}
Use $0\cdot\infty=0$ for a rank limit.
\end{proposition}
\begin{proof}
Take $n$ disjoint copies $C_i$ of $C_m$, including the
original, and put $D_i=C_i^k$, $M=km$.

We may assume
$k>0$. By Proposition~\ref{chainwordindex} on the enlarged
product, these objects generate a distributive lattice and
\[
 \ell(D_i)=Mu,\qquad \ell(D_i\cap D_j)=Mu^2\quad(i\ne j).
\]
In the joint Gaussian law of Proposition~\ref{chainwordindex},
let $X,Y$ be the blocks belonging to two different copies.
Their entropy vectors lie in distinct orthogonal summands,
so their cross covariance vanishes. Their joint characteristic function satisfies
\[
 \varphi_{X,Y}(s,t)
 =\exp\bigl(-\tfrac12\operatorname{Var}(s^{\mathsf T}X)
            -\tfrac12\operatorname{Var}(t^{\mathsf T}Y)\bigr)
 =\varphi_X(s)\varphi_Y(t).
\]
The joint law and the product of its marginals have the same
characteristic function. By uniqueness~\cite[Theorem~3.10.4]{durrett}
they agree, even for singular covariance. We use the same cut on each block. For arbitrary
$S\le E^k$, $s=\ell(S)$, we claim the following form of
\eqref{rankbessel} in this integral interval,
\begin{equation}\label{windowvariance}
 \sum_{i=1}^n\big(\ell(S\cap D_i)-us\big)_+^2
                \le s(M-s)u(1-u).
\end{equation}
No complements of the $D_i$ are needed.

Adjoin zero and the whole space to the finite lattice.
List the join-irreducibles $P_j$ in a linear extension
of inclusion, and put $B_j=\sum_{l\le j}P_l$, $B_0=0$.
Write
\[
 \Delta_j X=\ell(B_j\cap X)-\ell(B_{j-1}\cap X).
\]
On the indices $j$ take the probabilities and functions
\[
 \mu_j=\frac{\Delta_j E^k}{M},\qquad
 f(j)=\frac{\Delta_j S}{\Delta_j E^k},\qquad
 Y_i(j)=1_{\{P_j\le D_i\}}.
\]
The increments of $E^k$ are positive by join-irreducibility
and distributivity. Modularity gives
$0\le\Delta_j(X\cap Z)\le\Delta_j X$ for any $X,Z$.
Indeed intersection with $Z$ contracts the length difference
of the nested objects $B_{j-1}\cap X\le B_j\cap X$.

If $Y_i(j)=0$, then $P_j\cap D_i<P_j$ lies in $B_{j-1}$,
so $B_j\cap D_i=B_{j-1}\cap D_i$. If $Y_i(j)=1$, adjoining
$P_j$ to $B_{j-1}\cap D_i$ gives $B_j\cap D_i$ with
increment $\Delta_j E^k$. Thus
\[
 \Delta_j D_i=Y_i(j)\Delta_j E^k,\qquad
 \Delta_j(S\cap D_i)\le Y_i(j)\Delta_j S .
\]
The first identity also applies to $D_i\cap D_l$ with
indicator $Y_iY_l$. Consequently $0\le f\le1$,
$\mathbb E f=s/M$, and the $Y_i-u$ are orthogonal of
squared norm $u(1-u)$.

For $w_i\ge0$ we obtain
\begin{align*}
 \sum_i w_i\big(\ell(S\cap D_i)-us\big)
 &\le M\mathbb E\left[(f-s/M)\sum_i w_i(Y_i-u)\right]\\
 &\le\left(s(M-s)u(1-u)\sum_i w_i^2\right)^{1/2}
\end{align*}
by Cauchy--Schwarz and $f^2\le f$. Taking
$w_i=(\ell(S\cap D_i)-us)_+$ proves \eqref{windowvariance}.

If exchanges of $I$ with arbitrarily many fresh copies
fix $S$, the left side is $n(\ell(C_m^k\cap S)-us)_+^2$.
Let $n\to\infty$. The bound
$\ell(C_m^k\cap S)\le u\ell(S)$ thus holds throughout
the stated system, by finite approximation if needed.
For example each finite rational word outside $I$ is
fixed by all exchanges avoiding its finite support,
and its pure lift is equivariant. Intersection is
continuous and passage from $W$ to $[W]_m$ is
$m$-Lipschitz by Lemma~\ref{mixedwindows}.

Here we use the assertion of Proposition~\ref{commonranks}
about the two separately generated closures. In the notation
of \eqref{indarray}, $W\odot C=W\cap C^k$ after identifying
a single column with its entries. For a finite word take as
the second block the union of its supports off $I$. For a
rank limit use
\[
 \delta(W_j\cap C^k,W\cap C^k)\le\delta(W_j,W),\qquad
 \delta_p([W_j]_m,[W]_m)\le m\,\delta(W_j,W).
\]
Thus the complementary block may vary with $j$. The precision
$m$ is fixed throughout this limit.

For $S=[W]_m$ the reverse bound follows from
\[
 [W\cap C^k]_m\le [W]_m\cap C_m^k,\qquad
 \ell([W\cap C^k]_m)=m r(W)u
\]
by \eqref{indarray} and purity. This proves the second
identity in \eqref{indwindow}. At precision $m-a$
translate this inclusion by $a$. Its left side still
lies in $C_m^k$ by purity and has length $(m-a)r(W)u$.
Hence equality holds for each translated generator too.

The function $S\mapsto\ell(S\cap C_m^k)-u\ell(S)$ is
supermodular and nonpositive. Two zeros therefore give
zeros for their sum and meet, and for two such zeros
$A,B$ equality of lengths gives
\[
 (A\cap C_m^k)+(B\cap C_m^k)=(A+B)\cap C_m^k .
\]
Products give
zeros by addition. A matrix graph on the full source
is the projection of its integral graph, or directly
the graph of the given $\Z_p$-matrix on $E$. Its
intersection with the corresponding power of $C_m$
is the graph on $C_m$, of the requisite length since
the matrix preserves $C_m$. Intersecting with graphs,
adding eliminated coordinates and taking the meet with
the retained coordinates proves both assertions for
images and inverse images. Continuity finishes the
proof of \eqref{indwindow}.

In the rational space let $k'$ be the output arity.
The inclusion $T(W\cap C^k)\le TW\cap C^{k'}$ is an equality,
since \eqref{indarray} applied also to the kernel gives
\[
 r(T(W\cap C^k))
 =u\big(r(W)-r(W\cap\ker T)\big)
 =u\,r(TW)=r(TW\cap C^{k'}).
\] Apply \eqref{indwindow} to the saturated target and
to the actual image. This gives the first line of
\eqref{indwindowindex},
\[
 \begin{aligned}
 d_m(T,W\cap C^k)
 &=\ell([TW]_m\cap C_m^{k'})
     -\ell(T[W]_m\cap C_m^{k'})\\
 &=u\big(\ell([TW]_m)-\ell(T[W]_m)\big).
 \end{aligned}
\]
Take the supremum over integer precisions, then sum with
weights $\log p$. This compares the index terms of
\eqref{weightedrowcost} on the original system.
\end{proof}

The distributivity used in \eqref{windowvariance} is essential.
In $\mathbb F_2^4$ take four distinct planes containing
the same line $S$. Their dimensions are $2$ and every
pair meets in dimension $1$, as required for $M=4$ and
$u=1/2$. But the two sides of \eqref{windowvariance} are
$4(1-1/2)^2=1$ and $3/4$. Indeed in the quotient by $S$
the four lines are pairwise disjoint outside zero, whereas
their sum has dimension at most three.

For instance, at precision two the image of multiplication
by $p$ meets the last layer in that whole layer, whereas
the image of the last layer is zero. For a cut on a fresh
block the two images agree after restriction, even though
multiplication by $p$ still loses one layer. In a quotient
of two nested cuts $C'\le C$ on the same independent block
the length formula follows by subtraction with factor
$r(C)-r(C')$.

\begin{corollary}[Scaling the loss after extension of scalars]\label{cutfieldloss}
Keep $C$ and $I$ as above. In Section~\ref{reductionwords}
use any fixed integral presentation supported off $I$,
writing $A$ for its constraint matrix to distinguish
it from the cut. Add a superscript $C$ for the presentation
obtained by intersecting each input with $C_L$, the
extension of $C$ to $L$.
At every prime the subscript $\iota$ on a presentation
means to impose its displayed equations on the reduced
inputs and then take the displayed image. We make no
simplifications over $L$ before this operation. In particular,
if the presentation was obtained by clearing denominators,
its identification with the original expression after
reduction uses the exclusions of \eqref{wordreductionloss}.
For every $\mathfrak p\mid p$
and every integer $m\ge1$,
\begin{align}
 \Delta_*(Q_m^C,P_m(T^C))
   &=u\,\Delta_*(Q_m,P_m(T)),\notag\\
 \delta(T^C_\iota,R_\iota(T^C))
   &=u\,\delta(T_\iota,R_\iota(T))
                  \quad(\iota\mid\mathfrak p).
 \label{cutscale}
\end{align}
Thus for these restricted presentations one may use
$u(H(A)+H(W))$ on the right of \eqref{alllayerloss},
even at a ramified prime.
\end{corollary}
\begin{proof}
In rational coordinates $C_L$ is $d$ copies of $C$.

The rational graph argument in Proposition~\ref{windowproduct}
gives $T^C=T\cap C_L^b$ for $b$ outputs. At precision $p^q$
with $q e_{\mathfrak p}\ge m$, use that proposition in
restriction of scalars on all the inputs and on $T$.
The projector to $\mathfrak p$ and the multiplication
by $\pi^m$ on that component are $\Z_p$-matrices.

In the projected quotient let $B$ be the image of
multiplication by $\pi^m$ on the ambient object.
Pass to the section by $B$, which gives the required
precision by \eqref{uniformizerpure}. Concretely,
write $J$ for the component projector, $Y$ for the
output matrix, $a$ for the number of constraints and
$k$ for the number of inputs.

The representatives of
the two terms in the distance are
\[
 B^b+Y\big((J[eU]_q+B^k)\cap A^{-1}B^a\big),\qquad
 B^b+J[eT]_q .
\]
Here each $B$ refers to one scalar coordinate over $L$.
All sums, meets and matrix operations restrict as in
\eqref{indwindow}, including the denominator. Subtract
the restricted denominator length and divide by
$f_{\mathfrak p}$ to obtain the first formula.

For a chosen embedding use precision $p$ and
\eqref{fieldred} directly. Work over a finite field
containing the entries of $B_\iota$ and all coefficients
of the test. In the regular representation over
$\mathbb F_p$ the cut is repeated once per basis
element. Every scalar matrix is an ordinary matrix
on the enlarged list, to which \eqref{indwindow}
applies by lifting entries to $\Z_p$. Divide lengths
by the extension degree.

Thus intersection with the
repeated cut preserves both constructions of the
output and multiplies their distance by $u$. This
argument applies to every finite scalar extension
and persists on the rank completion. In particular,
taking $C$ to be a single signed step gives another
proof of \eqref{oneprod} for the generated residue
systems. The proof of Proposition~\ref{windowproduct}
uses only rational independence and the prescribed
chain laws in the quotients.
For a residue word on disjoint coordinates, expand all
its coefficients in a common finite field over $\mathbb F_p$.
Its generators are repeated depth-one pure steps and its
matrices lift entrywise to integral matrices. Thus
\eqref{indwindow} applies before division by the extension
degree. For the assertion \eqref{oneprod} with a single signed step and
a point of $\mathcal D_p$ fixed over the complementary block,
use instead the finite presentations of \eqref{layerproduct},
including the truncations of their inputs. This distinction
avoids any assertion that reductions of rational words are
generated by reductions of their individual steps.

\end{proof}

\Needspace{8\baselineskip}

\begin{proposition}[Sufficient conditions for the two height bounds]\label{operationscriterion}
Assume Input~\ref{crossing} and use the numerical data
of Proposition~\ref{crossmodel}. Suppose the following
hold in their simultaneous realization.
\begin{enumerate}
\item In every finite power the rational objects and the
finite integral quotients have the presentation rules of
Section~\ref{rankgraphs}, with faithful modular dimension
after identification at distance zero.

The pure lifts
and shifts obey the integral image, truncation and length
rules of Sections~\ref{ranklift}, \ref{localmodel} and
\ref{localrays}, with the same indices as in
Proposition~\ref{commonfield}.
\item The signed observations and their substitutions in
Proposition~\ref{commonranks} act on these same powers
and quotients. Use the independent product and compatible
opposite identities there for the specified coordinate systems and
the finite refinements in Sections~\ref{experimenttransport}
and \ref{oneopposite}. At an unramified prime the
reduction of an extended word is \eqref{fieldred}.
\end{enumerate}
Then the two height bounds and the structural rules in
Proposition~\ref{gridtofinite} are available for this
realization.

In particular \eqref{mainbound} follows
under these assumptions.
\end{proposition}
\begin{proof}
We retain the conclusion of Proposition~\ref{commonfield},
including the invariant splitting and the specified opposite
identities. The height is fixed on words before the choice of
the sampled primes. In particular, for the restriction of
scalars determined by $\omega$ we use throughout
\[
 h_L(S)=d^{-2}\sum_{\tau\in G}h_\Q(e(\tau S)),\qquad
 \mathcal L_L(T,S)=d^{-1}\mathcal L_\Q([T]_\omega,eS).
\]
The second identity follows by integral conjugation of the
two image lattices and \eqref{fieldweights}. The index sum includes
the ramified places. At a sampled unramified place we reduce
the whole word by \eqref{fieldred}. The independent choices
of multiplicities in \eqref{reptest} are used only to compare
ranks, indices and the fixed parameters of \eqref{ambientmove}.
The height equality \eqref{allcopyheight} uses a single
multiplicity on the whole supporting box.

First complete each power for its rank distance.
Equations with finitely many auxiliary variables remain valid by
the distance bounds of Section~\ref{rankgraphs}. On a section
$A/B$ use $[B^m,A^m]$ in power $m$, with the original
rank units. This is also how the residue space at depth
one is obtained.

Extension through the fields of degrees
$j!$ preceding \eqref{frobregular} gives one infinite
perfect field for all finite systems at the given prime.
The signed generators define the closed submodel
$\mathcal C_p$ in $\mathcal D_p$ of Section~\ref{commonheight}.
Only $\mathcal C_p$ is used for density of words in the
proof of \eqref{boxparallel}.

For the invariant and opposite directions we use
parts~2 and~3 of Proposition~\ref{commonfield} on this
realization. More precisely, restriction of scalars
on disjoint words and \eqref{indarray} give
\eqref{galsum}, so Lemma~\ref{invdecomp} applies on
the completed global space. At a fixed unramified
embedding the two signs of each designated observation
reduce to the original residue pair by \eqref{fieldred}.
For a sum $J$ as in Proposition~\ref{simultaneousopposite}
set
\[
 d_\pm=(R_\iota J,R_\iota A^\pm)_0-(J,A^\pm)_0 .
\]
Order and rank preservation give $d_\pm\ge0$, while
\eqref{super} and global splitting give
$d_++d_-\le0$. This argument uses the reduction of $J$
itself. For finite roundings $x,y$ of the two designated flags,
write $y+s$ for translation of the weights by $s$.
At each weight $a$, \eqref{stepjoins} identifies the pure
lift of $x(a)+y(a-s)$ with the sum of the two lifts.
Taking the join over the common list of translated weights
gives
\[
 M(x)+M(y+s)=M(x\vee(y+s)).
\]
Hence both inequalities of \eqref{localraycontract} are
equalities, by modularity and integration in both directions.
Apply this also to positive dilates and pass to the limit
by quadratic approximation and contraction of $\jmath$.
Lemma~\ref{oppositeraypair} now applies to the specified pair.

The metric flag operations now follow from
\eqref{gridflag} and \eqref{flagcn}. In the polynomial
calculation apply \eqref{genmod} before identifying
objects of generic distance zero. The generic flag
space thus has the same metric rules.
For a saturated family $A$ write $E_x A$ for its full
evaluation. The rank of the image in degree length $j$
is $r(A_j)-r(A_{j-1})$, increasing to $\rho(A)$ by
Lemma~\ref{saturation}. Hence $r(E_x A)=\rho(A)$.
Since $E_x(A\wedge B)\le E_xA\wedge E_xB$,
\[
 [E_xA:E_xB]\le \rho(A)-\rho(A\wedge B).
\]
This proves contraction on subobjects. For finite flags the
marginal ranks are unchanged and every intersection rank
increases weakly. Writing each weight as its minimum plus
the sum of its positive successive differences times the
corresponding upper step indicators shows that the pairing
increases weakly. Thus the squared distance decreases.
Pass to the metric completion by continuity.
For integral interpolants use \eqref{finitepreimage}
and \eqref{finitejetlength} at each fixed precision.
The Frobenius embeddings preserve the maximal
representatives by \eqref{pullmax}. This supplies
the hypotheses for \eqref{integralpull} and the
metric extension of Section~\ref{realinterp}.

There are three distinct uses of auxiliary objects.
\begin{enumerate}
\item On a finite decomposition by an opposite pair
the projections are maps by \eqref{graphdistance}.
The full box identities follow by \eqref{projectordefect}
and the projection argument of Section~\ref{boxsplitres}.
On each bounded quotient of Section~\ref{slbuild} the
polynomial matrices are formed there from finitely many
graphs on coefficient lists, after clearing scalar
denominators. An ambient coefficient map descends only
when it preserves the kernel in the corresponding powers.
We first finish the calculation on that quotient.
For the return to the original space,
\eqref{quotientjeterror} bounds the error in the ordinary
saturated evaluation of the input flags, including at a
prescribed node. Use \eqref{quotienttail} for fixed
square-integrable lists and the two-node case for sums.
For the jet pairing use \eqref{sectionjetpair} in the
original rank units. None of these estimates requires
commuting the auxiliary polynomial kernels with the
quotient.
\item Grading a finite chain uses a sum of sections.
Its weak image comparison gives \eqref{weakinterpol}.
At equality in \eqref{gradecontact} all section errors
vanish, by restriction and quotient, or by
\eqref{gradeerror} for bounded data.

For an arbitrary
grading the distance converges by \eqref{finitegradebound}.
In the proof of Proposition~\ref{invariantgrades},
take the closed system generated by the transported
finite compatible list at the minimum. Grading at an
invariant flag preserves opposition of the specified
pairs there. Neither matrix rank, with or without
the zero output constraint, can decrease under this
further admissible map since both occur with positive
coefficients in the minimized sum. Subtraction gives
preservation of finite presentations on this generated
system.
\item On a fixed list of coordinate flags the distributions
are preserved by the successive weak maps. For their
centers use the finite averages of Section~\ref{planelimits}
before passing to the limit.

In the auxiliary system
of Section~\ref{digitlift} take the difference on the fixed
block first and use \eqref{fixedblocktail}. Thus the
limit operations in Propositions~\ref{commonscalar}
and \ref{commonarrays} use \eqref{uitail} on the inputs
that pass to the limit, as in Lemma~\ref{ultrafamily}
and the approximation following it. An embedding permits using the
node kernel. For a weak map the norm comparison
\eqref{sourceequals} alone does not identify this kernel. Lemma~\ref{weaknode}
illustrates the extra loss at an original node.

In particular, the norm test \eqref{offequal} in the
digit argument is used away from the nodes.
\end{enumerate}
For a fixed list, the preceding argument gives the operations
on its coefficient spaces. To commute evaluation with a grading
we still need the equality in \eqref{gradecontact} for that list.
For an embedding, Lemma~\ref{nodeformula} applies directly,
since the embedding preserves the joint kernel and its image
under the last Taylor functional. For a weak map, equality in
\eqref{weakinterpol} suffices away from the prescribed points.
At a prescribed point one must also control the losses in
Lemma~\ref{weaknode}. In the descent, \eqref{sourceequals}
compares the norms. For the full centered pencil use
\eqref{weakprofiles}, which identifies its directions at
all $p+1$ nodes. For a subset, \eqref{subsetdefect} gives
equality of the defects in addition to equality of the norms.
Thus \eqref{normjetequality} gives \eqref{subsettransport},
including the jets at the prescribed nodes. For the grading
by the initial block use \eqref{prefixcontacts} at finite $d$
before passing to the limit.

Return to $\mathcal C_p$ and
then include it in $\mathcal D_p$ before comparing with
arbitrary rational reductions. The fixed projections
on inputs from $\mathcal C_p$ agree by the last argument
of Section~\ref{commonheight}.

For the global words use Proposition~\ref{commonpolynomial}
and Lemma~\ref{finitecostflags}. At the fixed places
use \eqref{finitejetbudget}, Lemma~\ref{jointnewton}
and \eqref{raydegree}. These give the local calculations
of Sections~\ref{jets}--\ref{poly} for the very same finite
coefficient spaces. The pullbacks used in
Lemma~\ref{samemoves} are \eqref{powerjet} on this
residue model.

At this stage we have the structural hypotheses of
Propositions~\ref{commonscalar} and~\ref{commonarrays}.
In the latter take $p\ge7$ and $3\le K\le p+1$.
For applications of Input~\ref{indjets} take $K\le p$,
so that there is a direction outside the $K$ nodes.
Proposition~\ref{samecosts} now gives \eqref{roughrect}
and Input~\ref{threecost} with the same height and sample.
This step precedes the choice of normalized points.

With these estimates apply Lemma~\ref{onegridchoice}
and Proposition~\ref{samegrid} as in the proof of
Proposition~\ref{gridtofinite}. It is on these grids that
Proposition~\ref{sameinterpolation} and then
Lemma~\ref{samemoves} apply, by the polynomial and local
rules just verified. Thus both conditions of
Proposition~\ref{gridtofinite} hold in their order of use.
\end{proof}

\subsection{Compatibility and transport of the two constructions}
\sectionopening{In this subsection, we show that the two conditions of Proposition~\ref{operationscriterion} hold simultaneously for the realization of Proposition~\ref{crossmodel}.}

\additionalresult
\begin{lemma}[A common precision for finitely many local sums]\label{commonprecisionlimit}
Let $I$ be finite. For $i\in I$, a prime $p$ and $1\le m\le n$,
suppose $0\le a_{i,p,m,n}\uparrow a_{i,p,m}$ as $n\to\infty$.
Write
\[
 e_{i,p,n}=\max_{1\le m\le n}a_{i,p,m,n},\qquad
 e_{i,p}=\sup_{m\ge1}a_{i,p,m},\qquad
 E_i=\sum_p(\log p)e_{i,p}<\infty .
\]
Then $E_{i,n}=\sum_{p\le n}(\log p)e_{i,p,n}\uparrow E_i$ and
\[
 \sup_{|c_i|\le1}
 \left|\sum_{i\in I}c_i(E_i-E_{i,n})\right|
 =\sum_{i\in I}(E_i-E_{i,n})\longrightarrow0 .
\]
\end{lemma}
\begin{proof}
For $n\ge m$,
$a_{i,p,m,n}\le e_{i,p,n}\le e_{i,p,n+1}\le e_{i,p}$.
Take the limit in $n$ and then the supremum over $m$.
Monotone convergence applied to
$\mathbf1_{p\le n}(\log p)e_{i,p,n}$ gives the first assertion.
The triangle inequality is an equality for $c_i=1$ throughout.
Now use the finiteness of $I$.
\end{proof}\endgroup

\begin{proposition}[Compatibility of the rational and local constructions]\label{jointrankcriterion}
Assume Input~\ref{crossing}. Fix the family $J^*,(J_p^*)_p$
of Proposition~\ref{crossmodel} with its tests on enlarged lists.
For this family take the ranks and pure lifts of
Proposition~\ref{commonranks} and the degree of
Proposition~\ref{commonfield} over $L$. Both conditions of
Proposition~\ref{operationscriterion} can then be imposed simultaneously.
\end{proposition}
\begin{proof}
Fix the numerical data of Proposition~\ref{crossmodel}.
Here Input~\ref{crossing} enters through the choice of the
valuation and the comparisons on enlarged lists in that
proposition. In this proof write $J=J^*$ and $J_p=J_p^*$
for the final replicated functions.
In particular the rational ranks in \eqref{preindex} must
be those recovered from this $J$ by \eqref{recoverstep}.

More explicitly, retain the binary realization and all the
choices of limits made in Proposition~\ref{crossmodel} when
applying Proposition~\ref{commonranks}. In particular the
functions on a list and on an enlarged list are restrictions
of this one family. The comparison of indices used before
choosing the height can also be read directly from the
three kernel images computed below. Their finiteness uses
\eqref{preindex} on products of steps, and their invariance
uses only \eqref{recoverstep}, \eqref{precision} and
\eqref{reptest}. Thus neither the choice of the height nor
the subsequent choice of places enters that comparison.

We use the same rational height in \eqref{hregular}
for both lists and all their conjugates.
The construction in Proposition~\ref{copyheightlaw}
uses one replication number for the entire box in
\eqref{allcopyheight}. For \eqref{reptest} with
different replication numbers on different blocks we
use the preservation of the ranks and local indices.
No invariance of an arbitrary word height under these
more general substitutions is required.

For example, additivity allows distinct replication numbers
on separate direct summands. For a word mixing their
coordinates we use \eqref{allcopyheight} only with one
number on the union. The independent copies of the
digit experiments are instead put on new product
coordinates, without the factors $q_j^{-1/2}$ of
\eqref{reptest}. The height comparison for their sums
is the one in Theorem~\ref{linearcopies}.

For the first condition take the rational powers of
Section~\ref{tagsystems} with the same filters in all arities.
Passing to the signed system uses successive sections
and sums of sections.

On a section, adding the whole
denominator to a matrix image gives the section image
by Section~\ref{rankgraphs}. On a direct sum of sections
with weights $w_j$ the same operation is componentwise
and length is $\sum_j w_j r_j$. For varying sections use
Lemma~\ref{movingsection} and its consequences below.
At a limit all the operations have their original distance bounds and
the modular identity passes to the limit. In particular
the graphs of the coordinate matrices and the diagonal
still give the same auxiliary variable operations.

For a finite collection of presentations include the powers of
all auxiliary variables and all their products. At each limit
take the same indices for these powers, in the order used to
construct the flags. On a weighted sum of sections use the
same nonnegative weights in each power. A variable occurring
twice has one lift and two incidence maps. By \eqref{sectloss}
in both directions the outputs of each fixed presentation
and their lengths are independent of the representatives.
The same applies to the sum of any two such outputs.
Thus their distances, and hence all identifications at distance
zero, agree on overlapping finite collections. Completing each
power extends these operations by the same distance bounds.

Take the closure
of the generated words after the last replication.
For the integral powers use Lemma~\ref{mixedwindows}
on the final prime functions. Take their simultaneous
realization by Proposition~\ref{localmodule} and
Corollary~\ref{cylinderlength}. In particular sums and
intersections here are actual submodule operations,
with lengths computed by \eqref{completeclength} on
the compatible families.

The map from rational
words to pure objects of Section~\ref{ranklift} takes the
designated steps to the ray limits in these quotients.
To see precisely what is determined on the closure, let
$P_m(S)$ denote the projection of $S^\circ$ to depth $m$.
For words $S,U$ the intersection of $P_m(S)$ and $P_m(U)$
contains $P_m(S\cap U)$. Purity therefore gives
\[
 \delta_p(P_m(S),P_m(U))\le m\,\delta(S,U).
\]
For a product of generators the bound \eqref{preindex}
gives $0\le d_n(V)\le C(V,U)/\log p$ for every $n$,
where $C(V,U)$ denotes the right side of \eqref{preindex}.
Thus \eqref{digitinput} holds at each prime. Fix $m$.
For a word $S=B(U\cap\ker A)$ the blocks $D^m_{s,t}$
of Theorem~\ref{middledigits} are integral relations
of Lemma~\ref{mixedwindows}, with the equation at $s+m+t$
and the output congruence at $s+m$.

Hence the identification
of the generated quotients carries these blocks to one
another. By \eqref{digitbounds} it carries their limit
$P_m(S)$ to the corresponding limit, for every word
in the same finite diagram. By the distance formula in
the proof of Theorem~\ref{middledigits},
\[
 \delta(S,U)=\sup_{n\ge1} n^{-1}\delta_p(P_n(S),P_n(U)).
\]
Indeed, for the addition map $C=(I,I)$ on $S\times U$,
the saturation of the image of the product lift is the lift
of $S+U$. Consequently \eqref{satlimit} gives
\[
 \lim_{n\to\infty}n^{-1}|P_n(S)+P_n(U)|_p=r(S+U).
\]
Subtract $r(S)+r(U)$ from twice this equality and use the
preceding upper bound at every depth.

In particular let $S_j$ be rank Cauchy and set
$P_m=\lim_j P_m(S_j)$ at each fixed depth. Projection is
nonexpanding, so these limits are compatible. Purity passes
to the limit in the finite quotients. Indeed fix $t\ge0$ and an integer $n>t$. Modulo $L_n$
the identity $S_j^\circ\cap L_t=p^tS_j^\circ$ reads
\[
 P_n(S_j)\cap (L_t/L_n)
   =p^t\big((S_j^\circ+L_{n-t})/L_{n-t}\big).
\]
Here the right side is the translated section in $L_t/L_n$.
Reduction to $n-t$ factors through depth $n$. Both sides are
continuous for the rank distance at this fixed depth. Passing
to the limit and then using all $n>t$ proves purity. More precisely, for $j\ge J$,
\[
 \sup_{m\ge1}\frac{\delta_p(P_m(S_j),P_m)}m
 \le\sup_{i,k\ge J}\delta(S_i,S_k)\longrightarrow0
 \qquad(J\to\infty).
\]
Indeed the bound holds at each $m$ by taking $k\to\infty$
in the preceding distance estimate. It gives convergence in
the normalized distance and independence of the approximating
sequence, without interchanging a supremum and a limit. For $T\in\operatorname{Mat}_{d\times k}(\Z)$ with reductions $T_n$ the
closed restricted inverse image has projections
\[
 (S^\circ\cap T^{-1}U^\circ)_m
   =\bigcap_{n\ge m}\pi_{nm}
      \big(P_n(S)\cap T_n^{-1}P_n(U)\big).
\]
Indeed, the projected conditions decrease with $n$.
In the fixed interval at $m$ the distance of two
nested conditions is the difference of their lengths,
so their intersection is their metric limit. Projecting
the corresponding limit from $m+1$ to $m$ gives the
same limit after omission of the initial term. This
argument uses all larger precisions. For example, the
kernel of multiplication by $p$ modulo $p$ is the whole
first quotient, while the image there of its integral
kernel is zero.
Consequently the right sides form a compatible family,
and every family satisfying the two constraints lies in it.
Conversely the term with $n=m$ places the limiting object
inside $P_m(S)\cap T_m^{-1}P_m(U)$ for every $m$.
By \eqref{compatibleC}, its compatible tuples therefore
satisfy both closed constraints. Surjectivity onto the
prescribed components in Proposition~\ref{localmodule}
identifies their projections with the displayed limits.

Let $V=S\times U$, $C=(T,-I)$ and
$K=V\cap\ker C$. Put $H=V^\circ\cap\ker C$ in the
complete module. Indeed for words $V_j\to V$ put $K_j=V_j\cap\ker C$.
As $\delta(K_j,K)\le\delta(V_j,V)$, we can pass to the limit
in $P_n(K_j)\subseteq P_n(V_j)\cap\ker C_n$ at each fixed $n$.
The resulting inclusions at all depths give $K^\circ\subseteq H$. Here $H_n$ denotes the projection of $H$ to depth $n$.
For words $V_j\to V$,
\[
 \left|n^{-1}|C P_n(V)|_p-r(CV)\right|
 \le 2\delta(V,V_j)
       +\left|n^{-1}|C P_n(V_j)|_p-r(CV_j)\right|.
\]
For fixed $j$ the last term tends to zero by
\eqref{satlimit} and the saturated image rule on words.
First let $n\to\infty$ and then $j\to\infty$. Since
$H_n\subseteq\ker(C|_{P_n(V)})$,
\[
 nr(K)\le |H_n|_p\le nr(V)-|C P_n(V)|_p .
\]
Hence $r(H)=r(K)$. By \eqref{incsat} the quotients
$|H_n|_p/n$ are nondecreasing, so equality holds in
the first inequality at every depth. Faithfulness gives
$H=K^\circ$. Projection to the first factor gives
$(S\cap T^{-1}U)^\circ=S^\circ\cap T^{-1}U^\circ$,
since on this graph the second coordinate is the
integral linear function $Tx$ of the first.

More explicitly, let $D=S\cap T^{-1}U$, $Jx=(x,Tx)$
and let $P$ denote first projection. At each fixed depth $m$
the inclusions $M P_m(V)\subseteq P_m(MV)$ for integral $M$
pass from words to the completion by continuity of the two
finite images. Since $JD=K$, $PK=D$, $PJ=I$, they give
\[
 P_m(D)\subseteq P P_m(K)\subseteq P_m(D).
\]
This proves the projection assertion without identifying
the reduction of a kernel with the kernel of a reduction.

For the ordinary image use $T_mP_m(S)$, which can be
smaller than $P_m(TS)$. At each fixed $m$ pass from
words to their rank limits by continuity of the finite
image and length. This gives the same numbers on both
realizations,
\[
 m\,r(TS)-|T P_m(S)|_p
   =|P_m(TS)|_p-|T P_m(S)|_p.
\]
By \eqref{completeclength} their supremum over $m$ is
$[(TS)^\circ:T S^\circ]_p$. Here the supremum is
taken after passage to the rank limit at each depth.
For the pure image inclusion one also obtains
\[
 0\le [P_1(TS):T P_1(S)]_p
 \le\sup_{m\ge1}[P_m(TS):T P_m(S)]_p
 =[(TS)^\circ:T S^\circ]_p .
\]
The first term is the loss at the residue level, unchanged
by a normalized extension of the residue field.

This argument allows an infinite index on the closure.
Finiteness for the words used below follows separately.
Over $L$ apply this argument to
$eS$ and $[T]_\omega$ before using \eqref{fieldweights} and
averaging over conjugates in \eqref{hregular}. This recovers
the full index in \eqref{commoncut} from the images before
saturation.

Explicitly the matrices of $\sigma\in\operatorname{Gal}(L/\Q)$
and $\sigma^{-1}$ in the integral basis give inverse inclusions
on the pure lifts. They carry both the ordinary image and its
saturation to the corresponding objects for $\sigma T,\sigma S$.
Thus, after the finiteness calculation below,
\[
 \frac1{d^2}\sum_\sigma
     \mathcal L_\Q([\sigma T]_\omega,e(\sigma S))
   =\frac1d\mathcal L_\Q([T]_\omega,eS)
   =\sum_{\mathfrak p}\frac{\log N\mathfrak p}{d}
                         \ell_{\mathfrak p}(T,S).
\]
The last equality uses \eqref{fieldweights} also at ramified
places. It does not use the decomposition of the first residue
layer at an unramified prime.

For the second condition, the two substitutions
\eqref{experimentinvariance} and \eqref{reptest}
both preserve the zero partition filtration on each column. They act
on a whole tuple with repetitions and allow every
common positive dilation. The shift vector is arbitrary
and unchanged, so the same identities apply after replacing
each tag $(x,h)$ by $(x,h-t)$.

In \eqref{reptest} use one replication number $q_j$
and the same renamings for every occurrence of block $j$
in the whole diagram. Include missing factors with weight zero. Thus the
identity columns in \eqref{precision} stay unchanged
even when the tests have different precisions.
Lemma~\ref{mixedwindows} applies to both substitutions.
Equivalently use \eqref{uniformpresentation} on a finite
list of words.

In \eqref{uniformpresentation} fix the retained depth $m$
first. Take the maximum of the finitely many constants
$C(A,U)+C(W,U)$ for both lists and the maximum of the
sums of reciprocal nonzero norms there. The copied
partition filtrations have the same marginal variances.
With $n=2s+m$ both error terms then tend to zero uniformly
in the prime, using a single $s$ for the finite list.

For uniformity in $p$ we must remove $p^s$ from the
coefficient matrices of \eqref{precisionword}. Put $h=s+m$.
For the numerical approximation put $\xi=n^3$ and let
$U_{n,\xi}^{+}$ be the product of the upper images at
precision $n$ from \eqref{uniformpresentation}.
Use one variable $w\in O_s/O_h$ for each retained output
coordinate and impose
\[
 z\in U_{n,\xi}^{+},\qquad Az=0\bmod O_n,\qquad
 Bz-w=0\bmod O_h .
\]
Replacing $U_{n,\xi}^{+}$ by $U_n$ gives $p^s Q$ at this
finite precision. Indeed, the condition $w\in O_s/O_h$
imposes $Bz=0\bmod O_s$, and the class of $Bz$ modulo
$O_h$ then determines $w$. In particular
\[
 \delta_p(p^s Q_\xi,p^s S_m)=\delta_p(Q_\xi,S_m),
\]
where the left side is computed in the translated interval.
The comparison with $S_m$ uses \eqref{uniformpresentation}.
The shift $y\mapsto p^s y$ identifies $O/O_m$ with
$O_s/O_h$ and preserves length by \eqref{completecshift}
and the shift rule for intervals. Apply this identification
to every retained coordinate with the same $s$. It commutes
with integral matrices and carries congruences at depth
$j\le m$ to congruences at depth $s+j$. The shifted output
is exactly $p^s Q_\xi$. More precisely, lift the subsequent homogeneous diagram
to precision $m$ and shift all its variables, including its
auxiliary variables, by the same $s$. A condition
$Cy=0\bmod O_j$ becomes $Cw=0\bmod O_{s+j}$
for $w=p^s y$, with $w$ in $O_s/O_{s+m}$.
The internal variables $z$ defining each word are left at
precision $n$. This removes the prime-dependent coefficient
even when one retained variable occurs in several equations. Thus Lemma~\ref{mixedwindows}
uses only fixed matrices on the two lists, with the shift
in the interval endpoints. Coefficients specified at a
single prime, including component projectors, are treated
at that prime after the common functions have been chosen.

To realize the same calculation by the approximations in
\eqref{replicadiagonal}, fix $s$ before choosing the stage.
The dilation $n^3$ changes the level bound. Include in a finite
set $I_s$ both presentations, their stacked matrices and all
terms subtracted in computing their lengths. Use an integer
bound exceeding $n^3$ times the largest absolute level on the
two lists. Let $M_s$ bound the sums of the absolute coefficients
in these length formulas. Choose $j(s)>j(s-1)$ such that
\[
 \max_{i\in I_s}\mathcal E_{i,j(s)}
          \le\frac1{s(1+M_s)}\qquad(s\ge1).
\]
Here $\mathcal E_{i,j}$ is the error in the proof of
Proposition~\ref{crossmodel}. This adds at most $1/s$ to
each length error uniformly in the prime. Now let $s\to\infty$
in \eqref{uniformpresentation}.

Here the approximations are numerical. In particular the
columns appended at the finite stage use $z_{j(s)}(0)$.
They need not represent the standard intervals at that
stage. If the two lengths are approximated separately,
their difference has additional error at most $2/s$.
The identifications of subobjects are made in the final
quotients, using equality of the limiting lengths also
for the sums of the outputs.

On the rational side use \eqref{recoverstep} and
\eqref{rowpresentation}. The two transports commute
with taking the pure lift since this holds on steps
and then on every word by the closed kernel and
saturation formulas of Section~\ref{satproof}. The first
substitution is invertible. The second identifies
the generated systems on its two lists, which suffices
for the two embeddings of Section~\ref{resrep}.

If a comparison also retains a reduction fixed over
an unchanged independent block, include its cuts as
parameters in \eqref{ambientmove}. Use a common block
$U$ disjoint from the copied blocks and the group $H$
acting on its complement alone. For the retained cuts
$A_{\lambda i}$ one has $gA_{\lambda i}=A_{\lambda i}$
for all $g\in H$. With every $\alpha_\lambda=1$ the
right side is zero, so each mixed test agrees separately
at the finitely many places. This argument does not give
an identity with arbitrary moving parameters.

For the passage beyond bounded boxes one can use
Corollary~\ref{generatedfloor} below. This works
also for the integral matrices of the component
projections at a given prime. Take the same bounded
tests on the original and substituted lists before
passing to the limit. The depth of the output is
fixed during this passage.

We record the resulting comparison of the local volumes.
Let $\Phi$ denote the identification on the two generated
systems. At a fixed $p$ use the same integral basis for
restriction of scalars. For $\alpha\in\mathcal O_L$ the
ordinary image of $(eS)^\circ$ under $[\alpha]_\omega$
lies in $(eS)^\circ$, by the integral image inclusion.
This stability passes to $\mathcal O_L\otimes\Z_p$ at
each precision. On $L_{-a}/L_a$, for integral $a>0$,
represent the component idempotents by matrices modulo
$p^{2a}$, since $p^{2a}L_{-a}=L_a$.
By Corollaries~\ref{generatedfloor} and~\ref{placeprojection}
$\Phi$ commutes with these projectors and preserves
the directed lengths on each component. This holds before
and after division by $f_{\mathfrak p}$.

Now fix an unramified component and write $X_t=p^{-t}X$
as in Section~\ref{localrays}. Its unit lattice $O$ is
preserved. For corresponding generated lattices of finite
volume we have
\[
 \nu(\Phi X)=[\Phi X:O]-[O:\Phi X]=\nu(X),\qquad
 [\Phi X:(\Phi Y)_t]=[X:Y_t]\quad(t\in\R).
\]
The first equality uses the two finite directed lengths
separately. In the second one may first clip each lattice
between $p^a O$ and $p^{-a}O$. At fixed $t$ the change
in the directed length is bounded by the sum of the two
$d_1$ errors, which tend to zero by the lattice tails.
Integrating the resulting exact identities in both
directions on $0\le t\le R$ and then taking $R\to\infty$
in \eqref{energydef} proves
\[
                 D(\Phi X,\Phi Y)=D(X,Y).
\]
Here the equality of the two energy integrals is also valid
with value $+\infty$. For the metric statement restrict to
the component of finite energy about $O$. Indeed, taking
$Y=O$ shows that this component is preserved in both
directions.

For a finite flag the expression for $\jmath$ as a sum
of translated pure terms commutes with $\Phi$.
For a square-integrable flag in the generated system,
clip and round in quadratic distance and apply
Proposition~\ref{flaglatticeray}. Thus the same identification
preserves the rays and their volumes. For centered local tests
in the corresponding systems the pairing formula follows
from \eqref{raydegree} and Lemma~\ref{unboundeddegree}.
No extension of a replication to unrelated local tests is used.

For a fixed correspondence take on each side the system
generated by the indicated tags, their shifts, all standard
intervals, and the finite relations on them in every power.
Close these systems in each bounded interval. By
Lemma~\ref{mixedwindows} the length of every output and of
the sum of two outputs is preserved. Hence the correspondence
descends through distance zero, preserves sections and commutes
with projection. For the integral quotients put $L_n=p^nL_0$ for
$n\in\mathbb N$. On a component this fixed floor is
$O_{-n}$ in the moving notation of Section~\ref{localrays}.
Since $pL_n=L_{n+1}$, the same correspondence transports
the graph $x\bmod L_n\mapsto px\bmod L_{n+1}$.
For a decreasing sequence of projected conditions in one
bounded interval the intersection is their limit in length
distance. Thus the attainable homogeneous output subobjects
correspond at each depth. If individual outputs are specified,
use the compatible representations of these two generated
systems in Lemma~\ref{vectorscalar} and
Corollary~\ref{parametertransport}. Solvability is then
reflected for parameters carried by the induced injection.
The numerical comparisons below use only the subobjects.

In particular if $P$ is the pure lift of a word, $T$
an integral matrix and $Q$ the pure lift of the rational
image, the two quantities to transport at depth $m$ are
\[
 r(TP_m),\qquad r(Q_m)-r(TP_m).
\]
The first uses ordinary elimination on $P_m$. For $Q_m$
take the rank join in \eqref{vectorsat} after transporting
each fixed division test. The supremum of the second
quantity over $m$ gives the index used for the height.
In this argument the injections start on the generated
systems for the two lists. No extension of a replication
to a symmetry of the whole ambient module is needed.

In fact the first quantity alone, taken at all depths,
determines the index. Put $A=TP$. Since $A\subseteq Q$
and $Q$ is pure, $\widehat A\subseteq Q$. The kernel
calculation in the proof of Theorem~\ref{middledigits} gives
\[
 r(\widehat A)=r(P)-r(P\cap\ker T)=r(Q),
\]
where the last equality uses preservation of kernels by the
lift. Faithfulness on pure objects gives $\widehat A=Q$.
Lemma~\ref{twodepthindex} therefore yields
\[
 [Q:TP]_p=\sup_{m\ge1}\big(r(TP_{2m})-2r(TP_m)\big).
\]
Here $P_j$ is the projection of the same closed $P$ for
every $j$. Solving the equations anew at depth $j$ may
enlarge the image, as in Corollary~\ref{parametertransport}.
Equality of the image lengths suffices for equality of the
index. Subsequent equations still require transport of the
pure objects.

\proofstep{Computing the index on a word before transporting its lift}
In fact three comparisons on the generating steps suffice
for the index itself. Work first over $\Q$. Write a word
as in \eqref{rowpresentation},
\[
  U=\prod_i F_{x_i}(b_i),\qquad K=U\cap\ker A,\qquad S=BK,
 \qquad L=K\cap\ker(TB),
\]
with $A,B,T$ integral. Denote the index of the image
of the kernel by
\[
 e_p(A,B)=[S^\circ:BK^\circ]_p .
\]
The product $U$ is fixed in this notation.

We claim
\[
 D_p(T,S)
  =e_p(A,TB)-e_p(A,B)+e_p\left(\binom A{TB},B\right).
\]
Indeed put
\[
 P=S^\circ,\qquad M=BK^\circ,\qquad N=P\cap\ker T.
\]
Preservation of restricted inverse images gives
\[
 N=(BL)^\circ,\qquad M\cap N=BL^\circ .
\]
For the second identity take $z\in K^\circ$. Then
\[
 Bz\in N\iff TBz=0\iff z\in K^\circ\cap\ker(TB)=L^\circ .
\]
No inverse image of a solution modulo $p^m$ is used here. These equations are
in the complete modules. By \eqref{completecmap} and
the modular identity,
\[
 \begin{aligned}
 [TP:TM]_p&=[P:M+N]_p,\\
 [P:M]_p&=[TP:TM]_p+[N:M\cap N]_p,\\
 [(TS)^\circ:TM]_p&=D_p(T,S)+[TP:TM]_p .
 \end{aligned}
\]
To justify subtraction, for each of the three pairs
$(C,D)$ put $W=\binom C D$, $H=U\cap\ker C$,
$H_m=(H^\circ)_m$ and $R_m=\ker(C|_{U_m})$.
By purity and projection of $WU_m$ onto $CU_m$,
\[
 \begin{aligned}
 |R_m|_p-|H_m|_p &= d_m(C,U),\\
 |DR_m|_p&=|WU_m|_p-|CU_m|_p\\
   &=m r(DH)+d_m(C,U)-d_m(W,U).
 \end{aligned}
\]
Since $H_m\subseteq R_m$, we have
$|DR_m|_p-|DH_m|_p\le d_m(C,U)$. Hence
\[
 0\le m r(DH)-|DH_m|_p\le d_m(W,U).
\]
The middle terms increase to $e_p(C,D)$ by
\eqref{completeclength}. Their sums
with weights $\log p$ are bounded independently of $m$
by \eqref{preindex}. Monotone convergence gives
$\sum_p(\log p)e_p(C,D)<\infty$ in all three cases.
The displayed equalities can therefore be subtracted,
proving the claim. For example, on two full
coordinates with $A=0$, $B=\operatorname{diag}(p^i,p^j)$
and $T=(p^k,0)$, the three terms give
$(i+k)-(i+j)+j=k$. Without the kernel term the result would be
$k-j<0$ whenever $j>k$.

We now approximate the three nonnegative terms at a common
precision. The order of the two limits matters. For an integer $n\ge1$
use the upper ray images $U_n^+$ at precision $n$
and dilation $n^3$ in Theorem~\ref{finiteraygraph}.
Use cuts $-1,1$ for a full or zero constant step.
For $1\le m\le n$ put
\[
 Z^+_{n,m}=\pi_{nm}\ker(A|_{U_n^+}),\qquad
 e_{p,n}(A,B)=\max_{1\le m\le n}
       \big(mr(S)-|BZ^+_{n,m}|_p\big)_+ .
\]
If $B$ has $b$ output coordinates, the length being subtracted is
\[
 |BZ^+_{n,m}|_p
     =bm+J_p(W_{A,B}^{n,m})-J_p(W_A^n).
\]
Here use the graph tests of Theorem~\ref{finiteraygraph}
at $c=0$ with output matrix $\binom A B$ at depths
$n,m$, and with $A$ alone at depth $n$. Projecting
the first image to the $A$ output coordinates leaves exactly
$BZ^+_{n,m}$ in the kernel. The input contribution
$C_0$ cancels. In particular this computation uses
no local test on the sought lift $P$.

Write $K_m=P_m(U\cap\ker A)$.
For the pure input, with $R_n=\ker(A|_{U_n})$, one has
\[
 K_m\subseteq\pi_{nm}R_n\subseteq Z^+_{n,m},\qquad
 |\pi_{nm}R_n|_p-|K_m|_p=d_n(A,U)-d_{n-m}(A,U)
\]
by \eqref{exactkernelgap}. Only the first of these three
objects is defined by projecting the closed kernel.

For fixed $m$, projection of $U_{n+1}^+$ to depth
$n$ lies in $U_n^+$ by compatibility at fixed dilation
and nesting in the dilation. Thus $Z^+_{n,m}$ decreases
and contains $K_m$. Moreover
\[
 0\le |BZ^+_{n,m}|_p-|BK_m|_p
 \le \frac{m\,C(A,U)}{n\log p}
 +\frac1{2n\sqrt{2\pi}}
        \sum_{i:\|x_i\|>0}\frac1{\|x_i\|}.
\]
Indeed the second term bounds $|U_n^+|_p-|U_n|_p$
by the ray calculation in Proposition~\ref{commonranks}.
Intersecting with the kernel, projecting and applying $B$
cannot increase this excess. For the pure inputs use
\eqref{exactkernelgap}. Concavity of $d_j=d_j(A,U)$ from
the proof of Theorem~\ref{middledigits}, $d_0=0$ and
\eqref{preindex} give
\[
 d_n-d_{n-m}\le (m/n)d_n\le m\,C(A,U)/(n\log p).
\]
Thus the convergence for fixed $m$ is uniform in $p$.
For summation over the primes we use the separate bound
on each of the three sums proved above.

Apply Lemma~\ref{commonprecisionlimit} to the three
pairs $(C,D)$, with
\[
 a_{(C,D),p,m,n}
 =\big(mr(D(U\cap\ker C))-|DZ^+_{n,m}(C)|_p\big)_+ ,
 \qquad Z^+_{n,m}(C)=\pi_{nm}\ker(C|_{U_n^+}).
\]
By \eqref{completeclength} the supremum of the limiting
defects is $e_p(C,D)$. In particular
\[
 e_{p,n}(A,B)\uparrow e_p(A,B),\qquad
 \sum_{p\le n}(\log p)e_{p,n}(A,B)
     \uparrow\sum_p(\log p)e_p(A,B).
\]
For each pair set $E_n(C,D)=\sum_{p\le n}(\log p)e_{p,n}(C,D)$,
and let $E(C,D)$ denote its finite limit. With $A'=\binom A{TB}$
write
\[
 I_n=E_n(A,TB)-E_n(A,B)+E_n(A',B).
\]
Then
\[
 \left|I_n-\sum_p(\log p)D_p(T,S)\right|
 \le \sum_{(C,D)}\big(E(C,D)-E_n(C,D)\big)\longrightarrow0,
\]
where the sum counts the three indicated occurrences, even
if two coincide. Each difference decreases to zero, so one
$n$ suffices for a finite list of words. This proves invariance
of the index under the given substitutions directly from the
rational ranks and the graph tests on the generators.

One can use a single sequence of numerical approximations
also for the weighted expression. Fix $n$ and put
\[
 W_n=\sum_{p\le n}\log p,\qquad
 \eta_n=\frac1{n(n+2)(1+W_n)} .
\]
For the three occurrences and all $m\le n$, approximate the
rational ranks and each of the two graph values in the length
formula to within $\eta_n$. For the ranks first fix a sufficiently
small left increment in Lemma~\ref{cutderivative} so that the
oscillation is at most $\eta_n/4$, then require the two integral
errors to be at most $\eta_n$ times that increment divided by
eight. This gives error at most $\eta_n/2$ in each matrix rank,
hence at most $\eta_n$ in a difference of two ranks. The list is finite at this $n$. With the level bounds for
dilation $n^3$, Proposition~\ref{crossmodel} therefore supplies
one stage $j(n)>j(n-1)$ for all these approximations.

Write $\widetilde I_n$ for the resulting signed expression.
Since the positive part and the finite maximum are
$1$-Lipschitz in the supremum norm, each local error is at
most $(n+2)\eta_n$. Hence
\[
 |\widetilde I_n-I_n|\le 3W_n(n+2)\eta_n\le 3/n .
\]
This argument requires no convergence in a weighted norm
over all primes at once.

The same choice works for a finite family of expressions
$\sum_i c_i I_{i,n}$. Include both lists, their substitutions
and all restrictions of scalars of the conjugate words.
Let $M$ be the largest $\sum_i|c_i|$ in this family.
Replace $\eta_n$ by $\eta_n/(1+M)$ and take the union
of the finite tests before choosing $j(n)$. The resulting
numerical error in each expression is at most $3/n$.
For the tails choose one cutoff by taking the largest
of the finitely many cutoffs for the nonnegative terms.
This argument concerns the local indices. The choice
of height is made only once, on the whole generated system.

\proofstep{A single retained depth for all three terms}
We can dispense with the maximum over $m$.
For $k\ge2$ take $m=k$, $n=k^2$ and dilation $k^6$.
For each pair $(C,D)$ write $H=U\cap\ker C$ and put
\[
 \begin{aligned}
 a_{p,k}&=k r(DH)-|DH_k|_p,\\
 z_{p,k}&=|DZ^+_{k^2,k}(C)|_p-|DH_k|_p,\\
 R_U&=\frac1{2\sqrt{2\pi}}\sum_{i:\|x_i\|>0}\|x_i\|^{-1}.
 \end{aligned}
\]
Keep $d_n(C,U)$ in the concavity estimate before applying
\eqref{preindex}. Then
\[
 0\le z_{p,k}\le k^{-1}d_{k^2}(C,U)+k^{-2}R_U,\qquad
 0\le a_{p,k}-(a_{p,k}-z_{p,k})_+\le z_{p,k}.
\]
Consequently, with $w_p=\log p$,
\[
 0\le\sum_{p\le k}w_p\big(a_{p,k}-(a_{p,k}-z_{p,k})_+\big)
 \le \frac{C(C,U)}k+\frac{R_U\log k}k .
\]
Here $C(C,U)$ denotes the bound in \eqref{preindex}
for the matrix $C$. We used $\sum_{p\le k}w_p\le k\log k$
only for the second term. The first uses the bound for the
whole weighted sum of the defects at depth $k^2$.

Now $a_{p,k}\uparrow e_p(C,D)$, so monotone convergence
applied to the pure images gives
\[
 \sum_{p\le k}w_p
   \big(k r(DH)-|DZ^+_{k^2,k}(C)|_p\big)_+\longrightarrow E(C,D).
\]
All three occurrences use the same primes and depths.
The graph tests have output precisions $k^2,k$ and the
rank coefficient is $k$. Hence the preceding approximation
with accuracy $\eta_k$ still contributes at most $3/k$
to the signed sum if the level bound is chosen for dilation
$k^6$. The estimate leaves the tails of the pure indices
without a prescribed rate.

The signed sums $I_n$ formed with the maximum over $m$
need not be monotone. On two full coordinates take
\[
 A(u,v)=4v,\qquad B(u,v)=(2u,v),\qquad T(x,y)=x.
\]
Here $S$ is the first coordinate line and $T$ has index zero on
its pure lift. At odd primes all three defects vanish. At $p=2$
the equation imposed at depth $n$ is $4v=0\bmod 2^n$.
The first term has defect one since $TB(u,v)=2u$.
The third is zero since $B(\ker A\cap\ker(TB))=0$ over $\Q$.
For $1\le m\le n$ the second image has length
\[
 |BZ^+_{n,m}|_2=(m-1)+\bigl(m-(n-2)_+\bigr)_+ .
\]
Indeed $v$ ranges over the multiples of $2^{(n-2)_+}$ before
projection to depth $m$. Thus $e_{2,n}(A,B)=0$ for $n\le2$
and $e_{2,n}(A,B)=1$ for $n\ge3$, by taking $m=1$ in the latter
case. With the prime cutoff $p\le n$ this gives
\[
 I_1=0,\qquad I_2=\log 2,\qquad I_n=0\quad(n\ge3).
\]

The same phenomenon occurs for the single retained depth.
Take $A(u,v)=3^9v$, $B(u,v)=(3u,v)$ and $T(x,y)=x$.
With $m=k$, $n=k^2$ and primes $p\le k$, the only
possible contribution is at $3$. It is absent at $k=2$.
At $k=3$ the congruence on $v$ is vacuous. The first
defect is one and the other two positive parts vanish.
At $k\ge4$ we have $k^2-9\ge k$, so $v$ vanishes
at the retained depth and the second defect is one
as well. The signed weighted values are therefore
$0,\log 3,0,0,\ldots$.

Alternatively, once the pure lifts are given, one can
use \eqref{kernelindex}. The pure projection $H$ there
is transported by the same closed image and saturation
operations. The remaining tests are intersections in
ordinary quotients followed by an increasing limit.

At an unramified $p$, let $S$ be a word over $L$ on the
given list and $S'$ the word on the substituted list.
By \eqref{regularmodel} the restrictions $eS,eS'$ are
corresponding rational words. Transport at depth one
therefore identifies $P_1(eS)$ with $P_1(eS')$.

Choose
one finite residue field $E$ containing the entries of
all the linear forms $B_\iota$ over $p$ and all coefficients in
the finite test. In a basis of $E/\mathbb F_p$ scalar
extension repeats the depth-one object $[E:\mathbb F_p]$
times and $B_\iota$ acts by a matrix over $\mathbb F_p$.
Thus the same identification, applied to these powers
and their matrix images, carries
\[
 R_\iota(S)=B_\iota R_p(eS)
 \quad\text{to}\quad
 R_\iota(S')=B_\iota R_p(eS')
\]
by \eqref{fieldred}. Both lengths are normalized by the
same extension degree. This computation reduces the pure
lift of the entire word, so it requires no commutation of
reduction with elimination.

For a larger field $E'/E$ the prime-field matrix description
is a direct sum of $[E':E]$ copies in a basis of $E'$ over $E$.
The length and its normalizing divisor therefore acquire the
same factor.  Thus one may enlarge the field for the union of
the two finite lists and their conjugates at $p$, independently
at each unramified prime.

Use \eqref{indarray} on the rational boxes and
Lemma~\ref{framecuts} on each prescribed decomposition.
For a rational step extended to $L$, restriction of
scalars gives $d$ copies. The linear form $B_\iota$ maps their
reductions onto one copy since it has a nonzero entry. The disjoint product assertion needed
against a generated residue word is \eqref{oneprod}.

Its proof uses the two original flag laws and disjoint
copies before any spectral weight functions are constructed.
Alternatively take the last assertion in the proof of
Corollary~\ref{cutfieldloss}, which allows arbitrary
finite residue coefficients in the same residue spaces.

Thus the splitting argument of Section~\ref{boxsplitres}
is available for the original pairs. For the pairing
of an arbitrary bracketed sum in \eqref{simopp} one
uses the two opposite inequalities there, without
assuming that reduction preserves arbitrary sums.

We make explicit how independence is used in choosing
the coordinates. Let $I$ be uniform and $Y$ a finite
tuple of rational observations jointly independent of $I$.
On a finite uniform box $T$ carrying both, put
$m=|T|/|\operatorname{im} I|$. Then
\[
 \#\{t\in T:I(t)=i,\ Y(t)=y\}=m\Pr(Y=y)
 \quad(i\in\operatorname{im} I).
\]
Thus one may number each fibre by the same set $K$ of
$m$ indices, reserving the same $m\Pr(Y=y)$ indices for
$y$ in each fibre. In the resulting decomposition
$T=(I,K)$, every flag fixed over $Y$ is fixed over $K$,
since a permutation fixing $K$ fixes $Y$. This chooses
one opposite for the entire tuple. Pairwise independence
of its entries from $I$ would not suffice.

For a previously chosen decomposition $T=(I,K)$ and a
permutation $g$ of $T$ fixing $I$, the identity after
Lemma~\ref{framecuts} gives
\[
 g[I]^-=[gK]\boxplus[T]^- .
\]
Indeed $g$ preserves the full signed observation of $T$.
If $H$ is a fresh independent uniform factor, the same
cancellation on the three factors $I,K,H$ gives
\[
 [(K,H)]\boxplus[(T,H)]^-=[I]^-=[K]\boxplus[T]^- .
\]
Thus one first enlarges the complement and then transports
it under permutations of the enlarged box. In particular the two
uses in the proof of Proposition~\ref{gridtofinite} allow
separate choices, for $W$ against $(Z,U,Y)$ and for $G'$
against $Z$, respectively. In the latter case the vanishing
against the positive observation alone for $X$ does not
require $X$ to be a function of the chosen complement.
For example let $X,Y$ be independent fair bits and
$Z=X+Y\bmod 2$. Write $N_Y,N_Z$ for the two negative
observations of $X$ with complements $Y,Z$, respectively.
Translation of the levels by one on the full box sends
them to $[Y],[Z]$, and sends $[Z]$ to
$[Y]\boxplus 2[Z]$ in the coordinates $(Y,Z)$.
By the translation isometry and \eqref{signedmetric},
\[
 d(N_Y,N_Z)^2=2\log2,\qquad
 d(N_Y,[Z])^2=4\log2 .
\]
Thus $(N_Y,[Z])_0=-\log2$, whereas $(N_Z,[Z])_0=0$.

Fix $I$ and its negative full flag in the chosen product.
For every finite family of rational conditional tables
on otherwise separate coordinates with a common conditioning marginal, apply
Lemma~\ref{rationalmarginals}. For two tables with additional shared entries and identical
joint law there and on $I$, first glue over the full common tuple
as in Section~\ref{oneopposite}, and then over $I$.
Use one fresh uniform coordinate clearing all resulting
conditional denominators. Enlarge the complement by this
coordinate before applying any permutation. On this
refinement \eqref{sampletransport} holds for every subgroup
fixing $I$ as an observation. The refinement may depend
on the family of tables.

In particular
it remains true when those tables are chosen using
the weight functions of Proposition~\ref{commonarrays}.
The jet estimates and the approximation of projections
by the subgroup average enter only in estimating the
resulting sample. They are not needed to define the
action or to prove \eqref{sampletransport}. This
establishes the asserted compatibility.
\end{proof}

\Needspace{4\baselineskip}\proofstep{Equations when the section varies}
In passing from the binary realization to the signed one,
both ends of a section can depend on the approximation.
The following bound lets us use presentations in that
situation. Throughout, lengths in a section are measured
in the units of its ambient interval. Write
$[U:V]=r(U)-r(U\cap V)$.

\begin{lemma}[Varying a section in a finite interval]\label{movingsection}
Let $B\le A$ and $B'\le A'$ be in a common finite
interval with the operations of Section~\ref{tagsystems}.
Consider a system with $n$ variables in $A/B$,
including its auxiliary variables. Impose finitely many conditions
$L_i x\in C_i/B^{k_i}$, where
$B^{k_i}\le C_i\le A^{k_i}$ and $L_i$ is a scalar
matrix with $k_i$ output coordinates. Retain $r$ linear combinations
$Mx$. Take a second system with the same matrices
in $A'/B'$ and use primes for its data.

Write $Y,Y'$ for the full representatives of the solutions
and $l,l'$ for their lengths in the two sections. Then
\begin{align}
 [Y:Y']&\le n[A:A']+\sum_i[C_i:C'_i]+r[B:B'],\notag\\
 l-l'&\le n[A:A']+\sum_i[C_i:C'_i]+r[B':B].
                                                   \label{sectloss}
\end{align}
In the second inequality the direction of the last loss
is essential even for one variable and no conditions.
\end{lemma}
\begin{proof}
The two computations in the ambient power are
\[
 X=A^n\cap\bigcap_i L_i^{-1}C_i,\qquad
 Y=MX+B^r,\qquad l=r(Y)-r\,r(B)
\]
and their primed versions, where $r(\cdot)$ denotes
rank. Indeed changing a lift by $B^n$ changes each
test by an element of $B^{k_i}$ and the output by an
element of $B^r$.

Thus one lift suffices for a variable
shared by several conditions. The directed loss contracts
under each inverse image and each meet with a fixed
term by Lemma~\ref{tagfiniteinterval} and modularity.
Changing the factors one by one gives
\[
 [X:X']\le n[A:A']+\sum_i[C_i:C'_i].
\]
Apply the image and join bounds for the first line
of \eqref{sectloss}. For the second use
\[
 l-l'=[Y:Y']-[Y':Y]-r\big([B:B']-[B':B]\big).
\]

Take $A=A'$, $B<B'$, $M=1$ with no tests.
Then $Y=Y'=A$ but $l-l'=[B':B]>0$.
Taking $n$ unconstrained variables and $M=I_n$ gives
equality with coefficient $n$ for $A'\le A$ at a
fixed denominator, and with coefficient $r=n$ for
$B\le B'$ at a fixed numerator. For a single membership
test take $L_1=M=1$ and $C'_1\le C_1$ at fixed ends.
\end{proof}

Here are two consequences for the compatibility argument.
First, in a metric limit of the finite intervals, every
finite system in a section can be computed on sections
before taking the limit. Indeed, approximate the ends
and the conditions simultaneously. Starting with arbitrary
representatives $A_j,B_j,C_{ij}$ replace them in order by
\[
 B_j^*=B_j\cap A_j,\qquad
 C_{ij}^*=(C_{ij}\cap A_j^{k_i})+(B_j^*)^{k_i}.
\]
These are admissible at every index, with the same
limits by the two inclusions at the limit.

The two
directions of \eqref{sectloss} identify the resulting
representative and length independently of all choices.
This works for a metric completion and for a bounded
metric ultraproduct, with an ultralimit in the latter.
For different sections introduce a variable for each
intermediate output and retain a coordinate projection.
Use a relation for each graph, with full representative
$C$ in the product of the incident sections. At each
approximating index replace its representative by
\[
 \left(C_j\cap\prod_{a\ {\rm incident}}A_{aj}\right)
            +\prod_{a\ {\rm incident}}B^*_{aj}.
\]
The incident factors are counted with multiplicity.
The constraint map now only selects or repeats variables,
so preserves the corresponding denominators at every
index. In \eqref{sectloss} the input product ranges over
all variables, including those introduced for graphs.
The two endpoint terms in the length bound become
\[
                  \sum_a[A_a:A'_a]+\sum_b[B'_b:B_b].
\]
Only the relation is used at the approximating
indices, even when the limit graph represents an
invertible map.

Second, in the countable sum of sections of
Section~\ref{gradedlimit}, let $m_j$ be the mass of section
$j$ in the sum. Dropping the sections outside a finite
set $J$ changes the length of any image by at most
$r\sum_{j\notin J}m_j$, irrespective of the number of
auxiliary variables.

Indeed equations and projections in this
sum are componentwise and the retained power has length
$r m_j$ on section $j$. One may therefore use finite
sums first at each mesh. The choice of $J$ can depend
on the mesh. The same argument applies to the two
successive quotients in \eqref{doublesection} with
the products of interval masses.

In particular the following order of construction works
in Proposition~\ref{jointrankcriterion}. At a fixed
finite list take the sections in Section~\ref{signed}, using
the zero flag for each zero variance. Form the word
relations in all finite powers and then pass to the
limit on the meshes. A finite list of their sums,
intersections, graphs and images is one system of the
preceding kind for each retained output, with repeated
arguments where required.

For each projection of the solution relation its class in the
rank metric is therefore the class computed from the limiting
steps. In fact the two directed losses tend to zero by
\eqref{sectloss}, after the tail of the retained power has
been discarded. For prescribed individual vectors one uses
Corollary~\ref{parametertransport} separately. Use
\eqref{recoverstep} for independence of the initial
box, and repeat on the lists of weighted copies in
Section~\ref{replica}. At a further section of the resulting
model use the first consequence above.

For the local
systems apply it inside the common quotient of
Lemma~\ref{mixedwindows}, after appending the variables
for the different precisions. Only then take the limit
of the projected kernels at fixed output precision.
In this order every denominator correction is on a
retained output. No rank loss from an eliminated
coordinate has to be included in the local index.

\par{In Proposition~\ref{localmodule} the equations are
imposed to increasing precision. A bound on the
variables can be removed independently of this
precision. The output depth in the limit below
is fixed.}

\begin{theorem}[Interchanging the precision and the bound on the variables]\label{floorexchange}
Use the systems of Proposition~\ref{localmodule}
with the coefficient action of Proposition~\ref{padictail}.
Fix $S\in\mathcal C_r$, $U\in\mathcal C_d$ and
matrices $T,B$ over $\Z_p$ from $r$ coordinates to
$d,b$ coordinates respectively. Let $m\ge0$ be an
integer. Let $\pi_m$ denote projection modulo $L_m$.
For integers $n\ge m$ and $a\ge0$, put
\[
 \begin{aligned}
 H&=S\cap T^{-1}U,& H(n)&=S\cap T^{-1}(U+L_n),\\
 Q&=\pi_m BH,& Q_n&=\pi_m BH(n),
 \end{aligned}
 \qquad Q_{n,a}=\pi_m B(H(n)\cap L_{-a}).
\]
All three images lie in $(BS+L_m)/L_m$. Write $|\cdot|$
for length there and $\delta$ for the sum of the directed losses.

Then
\[
 \begin{aligned}
 Q_n&\downarrow Q,\qquad
 0\le |Q_n|-|Q_{n,a}|\le e_a:=[S+L_0:L_{-a}],\\
 \delta(Q_{n,a},Q)&\le e_a+|Q_n|-|Q|,\qquad
 e_a\longrightarrow0,\\
 Q&=\bigvee_a\bigcap_{n\ge m}Q_{n,a}
      =\bigcap_{n\ge m}\bigvee_a Q_{n,a}.
 \end{aligned}
\]
If $T,B$ are replaced in $Q_n$ by matrices congruent
to them modulo $p^{n+a}$, the resulting $Q'_n$ satisfies
\[
             \delta(Q'_n,Q)\le 2e_a+|Q_n|-|Q| .
\]

For this assertion take the distance in a common
finite upper object. For a prescribed sequence of integers $k_n\ge0$, the following
property is equivalent to $k_n-n\to\infty$. For every
fixed system of data as above and every sequence of
replacements congruent modulo $p^{k_n}$, one has
$\delta(Q'_n,Q)\to0$ at the fixed output depth $m$.
\end{theorem}
\begin{proof}
The test defining $H(n)$ is on
the reductions at $n$ since $TL_n\subseteq L_n$.
By \eqref{closedtestC} the projections of $H(n)$
to depth $m$ decrease to that of $H$. Applying $B$
at $m$ is continuous there, so $Q_n\downarrow Q$.

For a bound on the input, use the image inequality
and the length of the removed part to obtain
\[
 \begin{aligned}
 |Q_n|-|Q_{n,a}|&\le[H(n):H(n)\cap L_{-a}]\\
   &=[H(n):L_{-a}]\le [S:L_{-a}]
      =[S+L_0:L_{-a}] .
 \end{aligned}
\]
The last equality holds since $L_0\le L_{-a}$.
The lattice $S+L_0$ has vanishing upper tail by
Lemma~\ref{windowcategory}. Thus the error is
independent of $n$ and no tail bound for $U$ is needed.

In fact for $x\in L_{-a}$, membership of
$Tx$ in $U+L_n$ uses just $(U\cap L_{-a})+L_n$
by modularity. The same argument applies at the
input. All finite tests defining $Q_{n,a}$ can
therefore be made in $L_{-a}/L_n$ with the output
subsequently projected to $m$.

The triangle inequality proves the distance bound.
At fixed $a$ the decreasing limit of $Q_{n,a}$ lies
in $Q$ and loses at most $e_a$ in length. At fixed
$n$ the increasing limit is $Q_n$. This proves the
two identities, with joins in the rank metric.
The same $Q_{n,a}$ is obtained for the changed matrices,
since $p^{n+a}L_{-a}=L_n$.

It lies in both $Q_n$
and $Q'_n$ with loss at most $e_a$ on each side.
For a common upper object put $D=(S+L_m)/L_m$
and take $E=\sum_{i=1}^r\pi_iD$, where $\pi_i$
are the single coordinate projections. Each projection
is a $\Z_p$-submodule by Proposition~\ref{padictail}.
Consequently all the images, including the perturbed
ones, lie in $E^b$ of length at most $br|D|$. Hence
\[
 \delta(Q'_n,Q)\le\delta(Q'_n,Q_{n,a})
          +\delta(Q_{n,a},Q_n)+\delta(Q_n,Q)
       \le 2e_a+|Q_n|-|Q|.
\]
Taking $a=k_n-n$
for sufficiently large $n$ proves sufficiency.

For necessity suppose $k_n-n\le c$ on a subsequence,
where $c$ is a fixed nonnegative integer. In one coordinate
take $S=L_{-c-1}$, $U=0$, $T=0$, $B=B'_n=1$ and $m=0$.
Set $T'_n=p^{n+c}$ on the subsequence and $T'_n=0$
elsewhere. These are allowed replacements. On the subsequence
\[
 H'(n)=L_{-c-1}\cap p^{-n-c}L_n=L_{-c},\qquad
 \delta(Q'_n,Q)=[L_{-c-1}:L_{-c}]=1 .
\]
Even with exact coefficients the output depth cannot in general
be replaced by $n$. Take $S=L_0$, $U=0$, $T=p$ and $B=1$.
Then $H=0$, whereas for $n\ge1$ the approximate output
modulo $L_n$ is $L_{n-1}/L_n$, of length one.
\end{proof}

\begin{corollary}[Transport of the generated integral systems]\label{generatedfloor}
Suppose a correspondence of generating tags, with
all shifts and the zero partition filtration included, preserves
\eqref{precision} on every finite list with repetitions.
Suppose translation of tags commutes with the correspondence.
On each side use the closed intervals generated by
these tags and the standard boxes in every arity.
Then substitution induces an isometry of their lattice
completions and an identification of the corresponding
compatible families \eqref{compatibleC}.

This identification
preserves directed lengths, products, sums, intersections,
real shifts, integral images and restricted inverse images
over $\Z_p$. It preserves pure saturation on integral
objects and the lengths of the integral images before
saturation.
\end{corollary}
\begin{proof}
Use all finite coefficient equations on the indicated
tags, together with their projections, in forming the
intervals. Here only the finite presentation calculation in
Lemma~\ref{mixedwindows} is needed. For outputs $X,Y$
in one section, $[X:Y]=|X+Y|-|Y|$. Apply the calculation
to $X,Y,X+Y$ on the union of their lists, using the same
substitution on all repetitions and denominators.
The standard boxes are distinguished by these tests.
Indeed the image of the tag $(0,-a)$ has rank zero
at precision $a$ and rank $E-a$ at precision $E\ge a$.
At the latter precision it is therefore contained in the
kernel $O_a/O_E$ of projection to $a$ and has its full
length. Thus it equals $O_a/O_E$ by faithfulness.

This gives both directed distances. The two assignments
therefore descend through zero distance and extend by
completion, inversely on the two generated systems.
The projection equations and the shifts agree on
presentations by \eqref{prectower} and translation
of tags. They agree on their closures by contraction
and isometry respectively. Use the same identification
on every bounded lattice, enlarging the box on both
sides for comparisons.

Write $\Phi$ for these identifications. For a lattice $D$ put
$D^{(a)}=(D\cap L_{-a})+L_a$, $a=1,2,\ldots$.
The two lattice tails give
\[
 d_1(D,D^{(a)})\le [D:L_{-a}]+[L_a:D]\longrightarrow0.
\]
Indeed this is immediate for bounded lattices, and the
directed triangle inequality gives it on their completion.
The identifications on bounded intervals agree under enlargement,
so $\Phi D=\lim_a\Phi D^{(a)}$ is independent of the approximation.
The inverse correspondence gives its inverse on the generated
completion. In particular $\Phi$ preserves $L_n$ and $D\mapsto D+L_n$.
It therefore sends $(S_n)_n$ in \eqref{compatibleC} to
$(\Phi S_n)_n$. Equation~\eqref{completeclength} gives equality
of both directed lengths, including infinite values. Products
and sums commute with projection. For real $b,t$ use
\[
 (p^t S)+L_b=p^t(S_n+L_{b-t})\qquad(n\ge\max(0,b-t))
\]
and the translated interval identity of Lemma~\ref{mixedwindows}.

Fix the output depth $m$. For $n\ge\max(1,m)$ choose integral
representatives of $T,B$ modulo $p^{2n}$. In $L_{-n}/L_n$
these give precisely the original maps. Form the bounded test
$Q_{n,n}$ of Theorem~\ref{floorexchange} using
$(S_n\cap L_{-n})/L_n$ and $(U_n\cap L_{-n})/L_n$.
At this fixed $n$ the test commutes with $\Phi$ by continuity of
finite equations on the interval. In the notation of that theorem,
\[
 \delta(Q_{n,n},Q)\le [S+L_0:L_{-n}]+|Q_n|-|Q|\longrightarrow0.
\]
Thus $\Phi$ preserves $\pi_m B(S\cap T^{-1}U)$.
This holds at every fixed $m$, hence for the compatible family.
Taking $B=I$ or imposing no equation yields the two operations
separately. For $T=I$ we obtain the closed intersection.

Finally transport
$A\cap p^s\Lambda$ and shift back before taking the
increasing join at each depth in \eqref{incsat}.
For a pure input $P$ the length lost by an integral
image $TP$ in its saturation is consequently the
same supremum of finite differences on both sides.
This argument compares the generated subobjects
without choosing representatives of individual vectors.
\end{proof}

\Needspace{21\baselineskip}
\begin{corollary}[Criterion for the finite prime sum]\label{arithmeticcriterion}
Fix $L/\Q$ as in the introduction. If Input~\ref{crossing}
holds, then Input~\ref{finite} holds for $L$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{crossmodel} to Input~\ref{crossing}.
Its construction uses \eqref{uniformrawprime} before
averaging. Fix the resulting replicated functions on all
enlarged lists. Retain the realization of Proposition~\ref{commonranks}
used in that construction, together with its rational
system and pure lifts. In particular
the two matrices $A,\binom A B$ for a presentation
$B(U\cap\ker A)$ use the same $U$ and the same local
products at every depth.

Retain also the underlying preliminary functions, filters and simultaneous limits throughout.

Now apply Proposition~\ref{commonfield}
to this system. The degree is chosen on its words and
the local indices are computed on their lifts. This is
the realization used in Proposition~\ref{jointrankcriterion}.
No further choice of ranks or local comparisons is made.

The transport of the generated intervals in
Corollary~\ref{generatedfloor} uses only the finite
presentation calculation in Lemma~\ref{mixedwindows}
and the local module operations. In particular the
transport of the indices precedes any averaging of the
word height. The additional opposite identities in
Proposition~\ref{commonfield} are used only for the
specified complements. In \eqref{bopptwo} with
$x=P_2$, $u=C$, the pairing condition is on $P_2$
by \eqref{simopp}. For $y=J$ the separate equality
$(J,C)_0=0$ removes the linear term.

For this choice of the data,
Proposition~\ref{jointrankcriterion} supplies both
conditions of Proposition~\ref{operationscriterion}.
The latter gives the estimates and rules for
Proposition~\ref{gridtofinite} in the same systems.
By that proposition and Proposition~\ref{commonq} we may take
\[
 A=b+b'+3,\qquad N=2b+8
\]
before choosing $B$. As in Proposition~\ref{gridtofinite}, for each admissible $q$ take
\[
 v=\exp\!\left(\eta\left\lfloor
        \eta^{-1}\log(q(1-5/m))\right\rfloor\right).
\]
As $\eta\le m^{-40}$, we have
$1-6/m\le(1-5/m)(1-\eta)\le v/q\le1-5/m$.
The approximants may depend on $c$, while $v$ is fixed.
Take the maximum of the error constants and thresholds
over the finite group $G$.
\end{proof}

\paperpart{The analytic argument}\label{part:analytic}

\section{The smooth prime transform}\label{analyticstart}
\sectionopening{In this section, we compute the Mellin transform associated
with \eqref{kernel}~(\S\ref{intro}) and pass from the integer scale $m^2$ in
Input~\ref{finite} to a real variable $x$. The nonvanishing of
the multiplier in \eqref{mult} will be used in the proof of
Theorem~\ref{main}.}

Put $F(y)=4-W(y)/y$ and $b(y)=yF'(y)$ for $y>0$.

\additionalresult
\begin{lemma}[The Mellin multiplier of the prime weight]\label{primekernelmultiplier}
We have $b(y)\ge0$ and, for $|\Re z|<1$,
\begin{equation}\label{mult}
 M(z):=\int_0^\infty b(y)y^{-z}\frac{\dd y}{y}
 =\frac{24}{(1+z)^2(1-z)(2-z)(3-z)} .
\end{equation}
In particular $M$ is holomorphic and nonvanishing in this strip,
with $M(0)=4$ and $M'(0)=-2/3$.
\end{lemma}
\begin{proof}
Direct integration in \eqref{kernel} gives
\[
 F(y)=
 \begin{cases}
 3y-\frac43y^2+\frac14y^3,&0<y\le1,\\
 4-(\log y+25/12)/y,&y\ge1 .
 \end{cases}
\]
Since $W'(y)=4\int_0^1(1-ry)_+^3\dd r$, we have
\begin{align*}
 4-F(y)&=4\int_0^1\int_0^1(1-ruy)_+^3\dd r\dd u,\\
 b(y)&=12y\int_0^1\int_0^1ru(1-ruy)_+^2\dd r\dd u\ge0 .
\end{align*}
Setting $v=ruy$ for $ru>0$,
we obtain
\[
\begin{aligned}
 M(z)
 &=12\int_0^1\int_0^1\int_0^\infty
       ru(1-ruy)_+^2 y^{-z}\dd y\dd r\dd u\\
 &=12\left(\int_0^1 r^z\dd r\right)^2
       \int_0^1 v^{-z}(1-v)^2\dd v\\
 &=\frac{12}{(1+z)^2}
       \left(\frac1{1-z}-\frac2{2-z}+\frac1{3-z}\right).
\end{aligned}
\]
For $|\Re z|<1$ the second integral expression is finite with
$z$ replaced by $\Re z$. This also justifies the interchange
of the integrals.
The rational expression in \eqref{mult} has neither
zeros nor poles in the strip, and
\[
 M(0)=4,\qquad
 \frac{M'(0)}{M(0)}=-2+1+\frac12+\frac13=-\frac16 .
\]
\end{proof}\endgroup

It follows that $K_X(p)=(4-F(X/p))/p$ is nonincreasing in $X$.

For a bounded real function $a$ on primes and a real $\alpha$ define
\[
 T_a(t)=\sum_p a(p)\frac{\log p}{p}F(\e^t/p),\quad
 S_{a,\alpha}(t)=T_a(t)-4\alpha t,\quad
 D_a(s)=\sum_p a(p)(\log p)p^{-s}\quad(\Re s>1).
\]
The series for $T_a$ and its derivative converge locally uniformly since
$F(y),b(y)\ll y$ for $y\le1$. Both are $O_a(\e^t)$ for $t\le0$.
For $X=\e^t\ge1$ the elementary Chebyshev estimate
$\sum_{p\le u}\log p\ll u$~\cite[Theorem~9]{rosser} gives
\begin{align*}
 |T_a'(t)|&\ll_a
 X^{-1}\sum_{p\le X}\log p\,(1+\log(X/p))
 +X\sum_{p>X}\frac{\log p}{p^2}\ll_a1 .
\end{align*}
Indeed, writing $\vartheta(u)=\sum_{p\le u}\log p$, we have
\begin{align*}
 \sum_{p\le X}(\log p)\log(X/p)
 &=\int_1^X\vartheta(u)\frac{\dd u}{u}\ll X,\\
 \sum_{p>X}\frac{\log p}{p^2}
 &\le\sum_{j\ge0}\frac{\vartheta(2^{j+1}X)}{(2^jX)^2}\ll X^{-1}.
\end{align*}
Thus $S_{a,\alpha}$ is Lipschitz.

\begin{lemma}[Laplace transform of the centered sum]\label{transfer}
For $0<\Re z<1$,
\begin{equation}\label{lap}
 \int_0^\infty S_{a,\alpha}(t)\e^{-zt}\dd t
 =\frac{M(z)}{z}D_a(1+z)-\frac{4\alpha}{z^2}-J_a(z),
 \qquad
 J_a(z)=\int_{-\infty}^0 T_a(t)\e^{-zt}\dd t .
\end{equation}
Here $J_a$ is holomorphic for $\Re z<1$.
\end{lemma}
\begin{proof}
Put $\sigma=\Re z$. Since $F(y)\ll\min(y,1)$ and $0<\sigma<1$,
\[
 \sum_p\frac{|a(p)|\log p}{p^{1+\sigma}}
           \int_0^\infty |F(y)|y^{-\sigma}\frac{\dd y}{y}<\infty .
\]

Thus we may integrate term by term. Substituting $y=\e^t/p$ and
integrating by parts, we obtain
\[
\begin{aligned}
 \int_{-\infty}^\infty T_a(t)\e^{-zt}\dd t
  &= D_a(1+z)\int_0^\infty F(y)y^{-z}\frac{\dd y}{y}\\
  &= \frac{D_a(1+z)}z\int_0^\infty b(y)y^{-z}\frac{\dd y}{y}
   =\frac{M(z)}zD_a(1+z).
\end{aligned}
\]
Here $F(y)y^{-z}$ tends to zero at both endpoints.
In fact, for $t\le0$ every argument $\e^t/p$ is below one.
The first polynomial for $F$ therefore gives
\[
 T_a(t)=3\e^tD_a(2)-\frac43\e^{2t}D_a(3)
                   +\frac14\e^{3t}D_a(4).
\]
Consequently, for $\Re z<1$,
\[
 J_a(z)=\frac{3D_a(2)}{1-z}
       -\frac{4D_a(3)}{3(2-z)}
       +\frac{D_a(4)}{4(3-z)} .
\]
Subtracting $J_a(z)$ and the transform $4\alpha/z^2$ of
$4\alpha t$ on the positive half-line gives \eqref{lap}.
\end{proof}

\begin{proposition}[Prime sum increments at real scales]\label{realx}
Under Input~\ref{finite}, fix $0<\delta<1/2$ and one
integer $B\ge A$. Put $A_0=A-1/4$. Uniformly for $x$
sufficiently large and $q\in\mathcal Q_L\cap[x^{A_0},x^B]$,
\[
 S_{a_c,1/d}(\log x+\log q)-S_{a_c,1/d}(\log x)
 \le C_{L,B,\delta}x^{-\delta}.
\]
\end{proposition}
\begin{proof}
Put $m=\lceil\sqrt x\rceil$. For large $x$,
\[
 \frac{m^{2A-1}}{x^{A_0}}=x^{-1/4}(1+O_A(x^{-1/2}))<1,
 \qquad x^B\le m^{2B}.
\]
Choose $v$ by Input~\ref{finite}. For $m\ge12$ we have
$1\le q/2\le v\le q$. Since $m-1<\sqrt x\le m$,
\[
 0\le\log(m^2/x)\le\frac2{m-1},\qquad
 0\le\log(q/v)\le-\log(1-6/m)\le\frac{12}m .
\]
The two changes of argument in $T_{a_c}$ therefore contribute
at most $\|T'_{a_c}\|_\infty(4/(m-1)+12/m)$ in total.
The centering term remains $4\log q/d$.
Since $0\le a_c(p)\le1$, Lemma~\ref{incrementtail} with
$X=m^2$ and $Y=qm^2$ bounds the omitted sum by $O((qm^2)^{-1})$.
Thus the derivative estimate and \eqref{mainbound} give
\begin{align*}
 &S_{a_c,1/d}(\log(qx))-S_{a_c,1/d}(\log x)\\
 &\quad=T_{a_c}(\log(vm^2))-T_{a_c}(\log m^2)
             -\frac4d\log q+O(m^{-1})\\
 &\quad\le C_{L,B}\frac{(\log m)^N}{m}\ll_{L,B,\delta}x^{-\delta}.
\end{align*}
\end{proof}

\section{Intermediate fields and a limiting constant}
\sectionopening{In this section, we express the number of degree-one primes
of $K$ above $p$ in terms of the weights $a_c(p)$. We then
determine the limiting constant for the centered prime sum
using the transform of Section~\ref{analyticstart}.}

For $H\le G$ put $K=L^H$, $n=[G:H]$ and
$r_K(p)=\#\{\mathfrak p\subset\mathcal O_K:N\mathfrak p=p\}$.
Write $S_K=S_{r_K,1}$ and $D_K(s)=D_{r_K}(s)$.
As in Section~\ref{notationprelim}, $D_L$ without an
argument denotes the discriminant of $L$.
For $\mathfrak p\mid p$ let $f_{\mathfrak p}$ be the residue degree.

\additionalresult
\begin{lemma}[Frobenius on cosets and the degree-one Euler terms]\label{coseteuler}
For $p\nmid D_L$ and $g=\Frob_{\mathfrak P}$ at any $\mathfrak P\mid p$,
\begin{equation}\label{cosets}
 r_K(p)=\#(G/H)^g=n\sum_{c\in H}a_c(p),\qquad
 n-r_K(p)=n\sum_{c\notin H}a_c(p).
\end{equation}
For $\Re s>1$ we have
\begin{equation}\label{euler}
 \begin{aligned}
 -\frac{\zeta_K'}{\zeta_K}(s)&=D_K(s)+E_K(s),\\
 E_K(s)&=\sum_p\sum_{\mathfrak p\mid p}
 \sum_{\substack{j\ge1\\ jf_{\mathfrak p}\ge2}}
 f_{\mathfrak p}\log p\,p^{-jf_{\mathfrak p}s}.
 \end{aligned}
\end{equation}
The series for $E_K$ converges normally on $\Re s>1/2$.
\end{lemma}
\begin{proof}
Lemma~\ref{initialcosets} gives the first identity of
\eqref{cosets}. Subtract it from $n\sum_{c\in G}a_c(p)=n$
to obtain the second.

By unique factorization of ideals, for $\Re s>1$ we have
\[
 \zeta_K(s)=\exp\left(
   \sum_p\sum_{\mathfrak p\mid p}\sum_{j\ge1}
   \frac{p^{-jf_{\mathfrak p}s}}{j}\right).
\]
Indeed $\sum_{\mathfrak p\mid p}f_{\mathfrak p}\le n$
by \cite[Theorem~3.34]{milne}. On $\Re s\ge\sigma>1$
the absolute sums at $p$ in the exponent and its derivative
are together bounded by
\[
 n(1+\log p)\frac{p^{-\sigma}}{1-p^{-\sigma}}.
\]
Thus we may differentiate term by term. In the negative
logarithmic derivative the terms with $jf_{\mathfrak p}=1$
give $D_K(s)$, including those at ramified primes.
For $\Re s\ge\sigma>1/2$ the remaining
terms at $p$ have absolute sum at most
\[
 \sum_{\mathfrak p\mid p}f_{\mathfrak p}\log p
       \frac{p^{-2\sigma}}{1-p^{-\sigma}}
 \le n\log p\,\frac{p^{-2\sigma}}{1-p^{-\sigma}} .
\]
This is summable over $p$.
\end{proof}\endgroup

\begin{lemma}[The limiting constant and completely split primes]\label{limit}
Unconditionally,
\[
 b_K=\lim_{z\to0}\left(D_K(1+z)-\frac1z\right),\qquad
 \lim_{t\to\infty}S_K(t)=\ell_K=4b_K-\frac23 .
\]
For every fixed $B>A>0$ there is a prime $q\in\mathcal Q_L$ in $[x^A,x^B]$
for all sufficiently large $x$.
\end{lemma}
\begin{proof}
We use Lemmas~\ref{primekernelmultiplier}, \ref{transfer} and
\ref{coseteuler}, the elementary estimate for $\vartheta$
and the classical continuation and pole of $\zeta_K$. No bound
on increments of the centered prime sum is needed.

We apply the classical $3,4,1$ argument
(cf.~\cite[p.~7]{sutherland}) to the prime ideals of $K$.
For $\sigma>1$ the Euler product gives
\[
 |\zeta_K(\sigma)|^3|\zeta_K(\sigma+i\tau)|^4
 |\zeta_K(\sigma+2i\tau)|\ge1
\]
by $3+4\cos u+\cos(2u)=2(1+\cos u)^2$. A zero at $1+i\tau$, $\tau\ne0$,
would make the product tend to zero, since the pole at $1$ is simple.
By Hecke's continuation theorem~\cite{hecke}
(see \cite[Chapter~VII, Corollary~5.11(i)--(ii)]{neukirch})
and \eqref{euler},
$D_K(1+z)-1/z$ is holomorphic near each point of $i\R$.
Indeed, put $A_K(z)=z\zeta_K(1+z)$, so that $A_K(0)\ne0$.
Then near zero
\[
 D_K(1+z)-\frac1z=-\frac{A_K'(z)}{A_K(z)}-E_K(1+z).
\]
In particular $b_K=-A_K'(0)/A_K(0)-E_K(1)$ is real,
as is seen by taking $z>0$.
At zero, Lemma~\ref{primekernelmultiplier} gives
\[
 \frac{M(z)}zD_K(1+z)
 =\frac{4-\frac23 z+O(z^2)}{z}
    \left(\frac1z+b_K+O(z)\right)
 =\frac4{z^2}+\frac{\ell_K}z+O(1).
\]
Thus by Lemma~\ref{transfer} the Laplace transform $U$ of
$f(t)=S_K(t)-\ell_K$ on $[0,\infty)$ extends holomorphically
across $i\R$.

Extend $f$ by zero to $t<0$. Use
$\widehat\phi(u)=\int_\R\phi(v)\e^{-iuv}\dd v$.
Choose $\chi\in C_c^\infty(\R)$ with $\chi(0)=1$ and let
$\phi$ be its inverse Fourier transform. Then $\phi$ is
Schwartz and $\int_\R\phi=1$. Fourier inversion
\cite[Theorem~8.26]{folland} gives
\[
 (f*\phi)(t)=\frac1{2\pi}\int_\R
 U(iu)\widehat\phi(u)\e^{iut}\dd u\longrightarrow0 .
\]
Indeed first replace $f(v)$ by $f(v)\e^{-\epsilon v}$ on $v\ge0$.
Pass to the limit using linear growth on the left and uniform convergence
on the compact frequency support on the right. The integrand without $\e^{iut}$ is continuous with compact
support, so the limit follows from the Riemann--Lebesgue
lemma~\cite[Theorem~8.22]{folland}.
For $\phi_R(v)=R\phi(Rv)$, Lipschitz continuity on $[0,\infty)$ gives
\[
 \limsup_{t\to\infty}|f(t)-(f*\phi_R)(t)|
 \le \frac{\operatorname{Lip}(S_K)}{R}\int_\R |v\phi(v)|\dd v .
\]
The omitted tail $v>t$ is $O((1+t)\int_t^\infty|\phi_R(v)|\dd v)=o(1)$.
Let $R\to\infty$.

For $K=L$, $r_L(p)=d\,\mathbf1_{\mathcal Q_L}(p)$ away from
ramification. Suppose that $[x^A,x^B]$ contains no split
prime for arbitrarily large $x$. Fix $A<a<b<B$ and put $U=x^A$.
All ramified primes are below $U$ for large $x$. By monotonicity,
the formula for $4-F$ above one, and the estimates for $\vartheta$,
\[
\begin{aligned}
0&\le T_{r_L}(b\log x)-T_{r_L}(a\log x)\\
&\ll_L x^{-a}\left(
  (1+(a-A)\log x)\vartheta(U)
  +\int_1^U\vartheta(v)\frac{\dd v}{v}\right)
  +x^b\sum_{p>x^B}\frac{\log p}{p^2}\\
&\ll_L x^{A-a}(1+(a-A)\log x)+x^{b-B}=o(1).
\end{aligned}
\]
Here we used $\log(x^a/p)=(a-A)\log x+\log(U/p)$
for $p<U$. The limit just proved gives
$4(b-a)\log x+o(1)$ for the same difference, a contradiction.
\end{proof}

\section{From a one-sided bound to nonvanishing}\label{analyticend}
\sectionopening{In this section, we prove Theorem~\ref{main}. We first sum
the estimates of Proposition~\ref{realx} over a subgroup and
its complement. Lemma~\ref{landau} gives the integrability
needed for the passage to the logarithmic derivative of
$\zeta_K$.}

\additionalresult
\begin{proposition}[Comparison with the rational prime sum]\label{rationalcomparison}
Assume Input~\ref{finite} for $L$ and fix $0<\delta<1/2$.
For $R_F=S_F-\ell_F$ with $F=K,\Q$, and $n=[K:\Q]$,
there exists $C>0$ such that for all $t\ge0$,
\[
 -C\e^{-\delta t}\le R_K(t)\le nR_\Q(t)+C\e^{-\delta t},
 \qquad nR_\Q(t)\ge-2C\e^{-\delta t}.
\]
\end{proposition}
\begin{proof}
Take $B=A$ in Proposition~\ref{realx} and put $A_0=A-1/4>0$.
Write $H=\operatorname{Gal}(L/K)$. For $J=H,G\setminus H$,
respectively, put
\[
 (w_J,\alpha_J)=(r_K,1),\quad (n-r_K,n-1),
 \qquad U_J=S_{w_J,\alpha_J}.
\]
Since $\alpha_J=n|J|/d$, Lemma~\ref{coseteuler} gives
\[
 U_J(t)=n\sum_{c\in J}S_{a_c,1/d}(t)
     +\sum_{p\mid D_L}w_J(p)\frac{\log p}{p}F(\e^t/p).
\]
Thus $U_H=S_K$ and $U_{G\setminus H}=nS_\Q-S_K$.
Write $\Delta_q U(t)=U(t+\log q)-U(t)$. For large $t$
and $q\ge1$, each ramified prime satisfies
\[
 0\le F(q\e^t/p)-F(\e^t/p)
 \le p\e^{-t}(t-\log p+25/12).
\]
Thus for any $q\in\mathcal Q_L\cap[\e^{A_0t},\e^{At}]$,
Proposition~\ref{realx} gives
\begin{equation}\label{oneside}
 \Delta_q U(t)\le C\e^{-\delta t}
       \qquad(U=S_K,\ nS_\Q-S_K).
\end{equation}

Starting at any sufficiently large $t_0=t$ take
$t_{j+1}=t_j+\log q_j$ using Lemma~\ref{limit} with
exponents $A_0,A$. Then $t_{j+1}\ge(1+A_0)t_j$
and hence
\[
 \sum_{j\ge0}\e^{-\delta t_j}
 \le \e^{-\delta t}\sum_{j\ge0}\e^{-j\delta A_0t}
 =\frac{\e^{-\delta t}}{1-\e^{-\delta A_0t}}\ll_\delta\e^{-\delta t}.
\]
Apply \eqref{oneside} successively. For $U=S_K$ or
$U=nS_\Q-S_K$, Lemma~\ref{limit} gives
\[
 \lim_{j\to\infty}U(t_j)-U(t)
 \le C\sum_{j\ge0}\e^{-\delta t_j}\ll\e^{-\delta t}.
\]
With $R_K=S_K-\ell_K$ this gives
\begin{equation}\label{sandwich}
 -C\e^{-\delta t}\le R_K(t)\le nR_\Q(t)+C\e^{-\delta t}.
\end{equation}
Adding the two one-sided lower bounds for $R_K$ and
$nR_\Q-R_K$ gives $nR_\Q(t)\ge-2C\e^{-\delta t}$, also when
$H=G$. Enlarge $C$ to include this bound and the bounded
initial interval.
\end{proof}\endgroup

\begin{lemma}[Exponential integrability over $\Q$]\label{landau}
Assume Input~\ref{finite} for $L$ and fix $0<\delta<1/2$.
With $R_\Q=S_\Q-\ell_\Q$ one has
\[
 \int_0^\infty |R_\Q(t)|\e^{\sigma t}\dd t<\infty
 \qquad(\sigma<\delta).
\]
\end{lemma}
\begin{proof}
By Proposition~\ref{rationalcomparison}, after increasing $C$,
$g(t)=R_\Q(t)+C\e^{-\delta t}\ge0$.
By \eqref{lap}, for $0<\Re z<1$ we have
\[
 \int_0^\infty g(t)\e^{-zt}\dd t
 =\frac{M(z)}z D_\Q(1+z)-\frac4{z^2}-J_{r_\Q}(z)
 -\frac{\ell_\Q}z+\frac C{z+\delta}.
\]
This extends across every real point in $(-\delta,1)$. At zero use
Lemma~\ref{limit}. For $-\delta<z<0$ use \eqref{euler} and the strict
positivity, for real $0<s<1$, of
\[
 (1-2^{1-s})\zeta(s)
 =\sum_{j\ge1}\big((2j-1)^{-s}-(2j)^{-s}\big)>0 .
\]
Indeed $(2j-1)^{-s}-(2j)^{-s}=s\int_{2j-1}^{2j}u^{-s-1}\dd u$,
so the paired series converges normally on $\Re s>0$.
The identity therefore extends from $\Re s>1$,
with the singularity at $1$ removed.

Since $A(t)=\int_0^t g(u)\dd u$ is nondecreasing, the
Laplace--Stieltjes transform of $A$ has a singularity at its real
abscissa of convergence if that abscissa is finite
\cite[Chapter~II, \S5, Theorem~5b]{widder}.
For completeness put
\[
 \beta=\inf\left\{u\in\R:
       \int_0^\infty g(t)\e^{-ut}\dd t<\infty\right\}.
\]
Since $g$ is bounded and nonnegative, $\beta\le0$ and the
integral converges for every $u>\beta$. If $\beta=-\infty$
there is nothing to prove. Otherwise the transform is holomorphic
for $\Re z>\beta$. Indeed on a compact subset $E$ choose
$\beta<u<\min_{z\in E}\Re z$. For every $j\ge0$,
\[
 |t^j g(t)\e^{-zt}|\ll_{E,u,j}g(t)\e^{-ut}\qquad(t\ge0).
\]
Suppose $\beta>-\delta$. In the displayed formula for the
transform use $D_\Q(1+z)=-\zeta'(1+z)/\zeta(1+z)-E_\Q(1+z)$
to define a meromorphic continuation to $-\delta<\Re z<1$.
On $\beta<\Re z<1$ it agrees with the integral by the
meromorphic identity theorem. By the real nonvanishing and the
cancellation at zero just proved it is holomorphic in a disk
$|z-\beta|<4h$ for some $h>0$.
The Taylor series about $\beta+h$ has radius at least
$3h$, so evaluation at $\beta-h$ gives a finite value for the series
\[
 \sum_{j\ge0}\frac{(2h)^j}{j!}
 \int_0^\infty t^j g(t)\e^{-(\beta+h)t}\dd t
 =\int_0^\infty g(t)\e^{-(\beta-h)t}\dd t .
\]
Differentiation follows from convergence at $\beta+h/2$, and the exchange
uses monotone convergence. This contradicts the definition of $\beta$.
The conclusion follows from $|R_\Q|\le g+C\e^{-\delta t}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
\proofstep{Continuation of the logarithmic derivative}
By Hecke's theorem~\cite{hecke}
(see \cite[Chapter~VII, Corollary~5.11(i)--(ii)]{neukirch}),
$\zeta_K$ is holomorphic on $\C\setminus\{1\}$ and has a
simple pole at $1$. Thus $Z_K(s)=(s-1)\zeta_K(s)$ extends
to an entire function with $Z_K(1)=\Res_{s=1}\zeta_K(s)\ne0$.
Fix $0<\delta<1/2$. By \eqref{sandwich}, for $\sigma<\delta$ we have
\[
 \int_0^\infty |R_K(t)|\e^{\sigma t}\dd t
 \le n\int_0^\infty |R_\Q(t)|\e^{\sigma t}\dd t
       +\frac C{\delta-\sigma}<\infty,
\]
where the last inequality follows from Lemma~\ref{landau}.
For a compact subset $E\subset\{\Re z>-\delta\}$ choose
$\max_{z\in E}(-\Re z)<\sigma<\delta$. The integrable majorant
$|R_K(t)|\e^{\sigma t}$ gives holomorphy of
$\mathcal R_K(z)=\int_0^\infty R_K(t)\e^{-zt}\dd t$
on that half-plane. Solving \eqref{lap} gives
\[
 D_K(1+z)-\frac1z
 =\frac{z(\mathcal R_K(z)+J_{r_K}(z))+\ell_K}{M(z)}
 +\frac{4-M(z)}{zM(z)}.
\]
By Lemma~\ref{primekernelmultiplier}, $M(0)=4$ and $M(z)\ne0$ for
$-\delta<\Re z<1$. Thus the apparent singularity at $z=0$
is removable. Let $F_K(z)$ be the right side of this formula plus
$E_K(1+z)$. By \eqref{euler} it is holomorphic on
$-\delta<\Re z<1$, and on $0<\Re z<1$ we have
\[
 Z'_K(1+z)+F_K(z)Z_K(1+z)=0.
\]
By the identity theorem this equality holds throughout
the strip. Thus the meromorphic function $-Z'_K/Z_K$
agrees with $F_K(s-1)$ for $1-\delta<\Re s<2$.
The absolutely convergent Euler product covers $\Re s>1$.
Consequently $-\zeta'_K/\zeta_K(s)-1/(s-1)$ is holomorphic
on $\Re s>1-\delta$.

\proofstep{Exclusion of zeros}
If $\rho\ne1$ were a zero of order $r\ge1$ with $\Re\rho>1-\delta$,
then
\[
 \Res_{s=\rho}\left(-\frac{\zeta'_K(s)}{\zeta_K(s)}
                     -\frac1{s-1}\right)=-r,
\]
contrary to holomorphy. Letting $\delta\uparrow1/2$, we obtain
$Z_K(s)\ne0$ for $\Re s>1/2$, including $s=1$. In $0<\Re s<1$ the factors
multiplying $Z_K$ in
\[
 \xi_K(s)=s\,|D_K^{\rm disc}|^{s/2}
 \Gamma_\R(s)^{r_1}\Gamma_\C(s)^{r_2} Z_K(s)=\xi_K(1-s)
\]
are finite and nonzero. Here $(r_1,r_2)$ is the signature of $K$,
$D_K^{\rm disc}$ is its discriminant, and
\[
 \Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2),\qquad
 \Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s).
\]
Here we have multiplied the completed zeta function in
\cite[Chapter~VII, Corollary~5.10]{neukirch} by $s(s-1)$,
up to a nonzero constant independent of $s$.

The gamma function has no zeros and has poles only at
the nonpositive integers~\cite[\S5.2(i)]{dlmf}.
If $0<\Re\rho<1/2$ and $Z_K(\rho)=0$, the functional equation
gives $Z_K(1-\rho)=0$ with $\Re(1-\rho)>1/2$, a contradiction.
\end{proof}


\par\Needspace{4\baselineskip}
\bigskip
\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA
\par\smallskip
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}
\end{document}